\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\IfFileExists{lmodern.sty}{\usepackage{lmodern}}{}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,enumitem,tikz}
\usepackage[hidelinks,hyperfootnotes=false,pdftitle={The Cost of a Missing Stable Pair},pdfauthor={Tohid Atashbar}]{hyperref}
\makeatletter
\renewcommand\@biblabel[1]{}
\renewenvironment{thebibliography}[1]{\section*{References}%
  \list{}{\usecounter{enumiv}\setlength{\labelwidth}{0pt}\setlength{\labelsep}{0pt}\setlength{\leftmargin}{1.5em}%
  \setlength{\itemindent}{-1.5em}\setlength{\itemsep}{3pt}\setlength{\parsep}{0pt}}%
  \sloppy\clubpenalty4000\widowpenalty4000\sfcode`\.=\@m}{\endlist}
\makeatother
\setlist{topsep=3pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\cost}{\operatorname{cost}}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\gbase}{2.475842407}
\newcommand{\pp}[1]{\left[#1\right]_{+}}
\newcommand{\stable}{\mathcal S}
\newcommand{\dn}{\mathord{\downarrow}}
\newcommand{\up}{\mathord{\uparrow}}

\newcommand{\ind}{\mathbf 1}

\title{The Cost of a Missing Stable Pair\\[6pt] \large 248 Stable Matchings at Order Eight, and Fewer than $\gbase^n$ in General}

\author{Tohid Atashbar\thanks{The views expressed in this paper are those of the author and do not necessarily
represent the views of the IMF, its Executive Board, or IMF management.}}
\date{Version 1.7, 17 December 2026\\[4pt] \small This is work in progress; the latest version is kept at \url{https://github.com/tatashbar/cost-of-a-missing-stable-pair} and on Zenodo.}
\begin{document}
\maketitle
\begin{abstract}
How many stable matchings can a marriage market have if some man and some woman are matched to each other in no stable matching? For eight men and eight women with complete strict preferences we give a computer-assisted proof that the maximum is 248, attained by a profile with exactly 62 stable pairs; the unrestricted maximum is 268, and the bound known before was 262. The only counts above 248 are 250, 254 and 268, and then every pair is stable; the profiles with at least 248 stable matchings form 4,920 classes under relabeling, listed in a data file (also computer-assisted). For every power of two $n$, the Irving--Leather profile with $I_n$ stable matchings can be changed into a profile with two missing pairs and $I_n-D_n$ stable matchings, where $D_n$ is the product of the counts at smaller powers of two. No change of a single preference list does better, and the changes attaining $I_n-D_n$ are classified. We conjecture that $I_n-D_n$ is the maximum with a missing pair and prove it for changes of lists on both sides in which demoted pairs that share a person never lie on adjacent levels of the profile (computer-assisted), and for several classes of histories, among them recursively split histories (from $n=32$ on under a condition on the inner blocks), whose only counts above $I_n-D_n$ are three values with every pair stable (computer-assisted).

We prove that every market with $n$ men and $n$ women has fewer than $\gbase^n$ stable matchings, below the bound $2.575^n$ of Abdul-Hadi; the proof combines Abdul-Hadi's branching on linked initial swaps with an accounting of early arrivals. At sixteen couples, a market in which every man ranks the women of his half first and every woman the men of the other half first has at most 195,472 stable matchings, and at most 190,112 if some pair is missing; both bounds are attained (computer-assisted). A separate computer-assisted argument shows that there are at most 189,234 stable matchings when $n=15$ and at most 445,299 when $n=16$. A companion paper shows that a budget of $B_n$ stable pairs keeps the exponential growth rate of the largest number of stable matchings exactly when $B_n/n\to\infty$.

\end{abstract}



\section{Introduction}\label{sec:intro}
In the marriage model of Gale and Shapley (1962), $n$ men and $n$ women rank all members of the other side, and a matching is \emph{stable} if no man and woman both prefer each other to their partners. A market can have many stable matchings: the set of stable outcomes, between the outcome that is best for all men and the outcome that is best for all women, measures how much room the market leaves for choosing among stable outcomes. Knuth (1976) asked how large this set can be. The known extremal examples, the profiles of Irving and Leather (1986), are very symmetric: every man can be matched to every woman in some stable matching.

This paper asks what happens when this symmetry fails in the weakest possible way. Call a pair (man, woman) a \emph{stable pair} if the two are partners in at least one stable matching, and call it \emph{missing} otherwise. How many stable matchings can a market have if at least one pair is missing? Write $s(I)$ for the number of stable matchings of a profile $I$ and $b(I)$ for its number of stable pairs, so that $n\le b(I)\le n^2$. Let
\[
 M_n=\max_I s(I),\qquad H_n=\max_{I:\,b(I)<n^2}s(I),
\]
the maxima over complete strict profiles with $n$ men and $n$ women, without restriction and with at least one missing pair. Prescribing which pair is missing does not change $H_n$, since the two sides can be relabeled separately.

\begin{theorem}[computer-assisted]\label{thm:main}
For complete strict preference profiles with eight men and eight women,
\[
       H_8=\max_{I:\,b(I)<64}s(I)=248,\qquad
       M_8=\max_{I} s(I)=268.
\]
The first maximum is attained by a profile with exactly 62 stable pairs.
\end{theorem}

The second equality is earlier work: Johnson (2026a) gives a computer-assisted proof of the upper bound 268, and Abdul-Hadi (2026a, 2026b, 2026d) gives further proofs and determines the profiles that attain it. For profiles with a missing stable pair, Abdul-Hadi (2026d) derives the upper bound 262. Theorem~\ref{thm:main} lowers this bound to 248, which is attained. In particular, every profile with at least 249 stable matchings has all 64 pairs stable. A missing pair therefore lowers the largest possible number of stable matchings by 20, and the loss of 20 is attained when two women of the Irving--Leather profile each move their first choice to the bottom of their lists. Theorem~\ref{thm:spectrum8} in Section~\ref{sec:spectrum8} goes further (computer-assisted): the only numbers of stable matchings above 248 at order eight are 250, 254 and 268, every profile with one of them has all 64 pairs stable, and so the second largest number at order eight is 254. Theorem~\ref{thm:census8} lists all profiles with at least 248 stable matchings: up to relabeling there are 6, 32, 34 and 4,848 classes with 268, 254, 250 and 248 stable matchings; above 248 the rotations form seven rounds of four disjoint swaps.

The proof has three parts. First, every profile is reduced to a history of cyclic exchanges of partners, in which the number of individual partner changes is exactly $b(I)-n$, and the stable matchings inject into the order ideals of the history (Proposition~\ref{prop:cost}). A missing pair thus lowers this budget at order eight from 56 to at most 55. Second, a dynamic program over layers of exchanges bounds the number of ideals for every budget (Sections~\ref{sec:local}--\ref{sec:results}). Its central step is a rule for discarding a record that is replaced by another one with the same small data; the rule is valid against every remainder of a real history, although the retained record need not itself come from a preference profile. Third, explicit profiles show that the bounds 268 and 248 are attained.

\textbf{A general upper bound:} The second headline result concerns all markets.

\begin{theorem}[general bound; proved by hand, finite comparisons checked by computer; the case $n=16$ computer-assisted, \code{bound/few16.py}]\label{thm:general}
For every $n\ge1$, every complete strict profile with $n$ men and $n$ women has fewer than $\gbase^n$ stable matchings. For $n=16$ it has at most $193{,}957$ stable matchings if at most $160$ pairs are stable.
\end{theorem}

The best bound by others is $M_n<2.575^n$, proved by N.~Abdul-Hadi in a note made public on 17 December 2026 (Abdul-Hadi, 2026p; not yet peer reviewed), after the bound $M_n<2.614^n$ of the same author, with $M_{16}\le1{,}032{,}648$ (Abdul-Hadi, 2026e), which builds on the method of Ghorbani and Mnich (2026). Theorem~\ref{thm:general} is below both. Its proof combines Abdul-Hadi's branching on linked initial swaps (2026p) with the meeting-time lemma and delay allocation of Abdul-Hadi (2026e) and with an accounting of early arrivals; versions 1.0 to 1.3 of this paper proved $2.586559^n$ without this branching, version 1.4 proved $2.5268651^n$, version 1.5 proved $2.504227622^n$, and version 1.6 proved $2.479088514^n$ (Section~\ref{sec:general}). The lower bound $M_n\ge I_n$ at powers of two gives growth rate at least $2.2801\ldots$, so a gap remains.

\textbf{Opposite half orders at sixteen couples:} A further main result settles the missing-pair question at sixteen couples for markets split into two halves with opposite orders.

\begin{theorem}[opposite half orders; computer-assisted, \code{halves/seven.cpp}, \code{low.py}, \code{prefix.cpp}, \code{small.cpp}, \code{kernels.cpp}, \code{lift.cpp}, \code{shapes.cpp}, \code{triples.py}]\label{thm:halves}
Split the sixteen men and the sixteen women into two classes of eight. Suppose every man prefers all women of his own class to all women of the other class, and every woman prefers all men of the other class to all men of her own class; the preferences inside the classes are arbitrary. Then:
\begin{enumerate}[label=(\alph*)]
\item the market has at most $I_{16}=195{,}472$ stable matchings;
\item if some pair is in no stable matching, it has at most $I_{16}-D_{16}=190{,}112$ stable matchings;
\item both bounds are attained, by the Irving--Leather profile with the highest bit of the labels as the class, and by the same profile with one first swap deleted;
\item if $190{,}112$ is attained, exactly two pairs are missing; any maximal chain of stable matchings gives, up to commuting disjoint events, two genuine histories on the two cells of equal classes, one layer of eight swaps between the classes and two genuine histories on the two other cells, its event order is that of the Irving--Leather history with one outer swap removed, and one initial or final swap completes it to a history with $195{,}472$ ideals; so a market of this kind with exactly one missing pair has fewer than $190{,}112$ stable matchings;
\item if $195{,}472$ is attained, the history of a maximal chain as in (d) has the event order of the Irving--Leather history.
\end{enumerate}
The same holds with the two classes of one side exchanged. If both sides prefer their own class, or both prefer the other class, there are at most $268^2$ stable matchings.
\end{theorem}

At order eight the corresponding statement with classes of four, the decomposition into four rectangular markets and the completion on visited partners of Corollary~\ref{cor:bits} below are due to Abdul-Hadi (2026r); Theorem~\ref{thm:halves} is the statement at order sixteen, and it allows arbitrary interaction between the four cells, in particular pairs that are stable in the market but in none of the stable matchings of their cell. The proof (Appendix~\ref{app:halves}) assigns to each cell a share of the mixed term $51{,}824=I_{16}-2\cdot268^2$, bounds each cell by a finite computation over the histories of its departures and internal cycles, and treats the cells whose histories are long by a refinement on directed multigraphs in which deleted participations are restored only where a local contradiction requires them; it uses the cases of equality of Theorem~\ref{thm:equalitydeletion}.

\textbf{Companion paper:} The companion paper \emph{Stable Partners and the Growth of Stable Matching Counts} (Atashbar, 2026b) asks how many stable pairs the largest counts need. Its Theorem~A shows that a budget of $B_n$ stable pairs keeps the exponential growth rate of $M_n$ exactly when $B_n/n\to\infty$: $n\lfloor\log\log n\rfloor$ pairs suffice, while $Cn$ pairs for a fixed $C$ force a strict loss; for given preferences the stable matchings split into intervals of the lattice in which every person has at most $D$ partners, and for $1\le D\le n/2$ the logarithm of the number of intervals needed in the worst case has order $n\log(D+1)/D$. Its Theorem~B shows that a fixed cap on the number of stable partners of each person, even on one side only, strictly lowers the growth rate, and that raising the cap by one strictly raises it; for caps one to four the rates are $1$, $2^{1/2}$, $7^{1/4}$ and $10^{1/4}$. With Proposition~\ref{prop:growth} below, by which one missing pair does not change the growth rate, the two papers describe how the growth rate depends on the number of stable pairs.

\textbf{Fifteen and sixteen couples:} At small orders a finite computation gives much stronger bounds. Theorem~\ref{thm:sixteen} in Section~\ref{sec:sixteen} shows (computer-assisted) that $M_{16}\le445{,}299$ and $M_{15}\le189{,}234$, with bounds for $9\le n\le14$, and Corollary~\ref{cor:disconnected} shows that at sixteen couples a profile whose graph of stable pairs is not connected has at most $189{,}234$ stable matchings. If a history of Proposition~\ref{prop:cost} of the profile has width at most six, Theorem~\ref{thm:widthsix} gives at most $262{,}727$, and at most $194{,}644$ with at most $95$ rotations; Theorems~\ref{thm:widthseven} and~\ref{thm:widtheight} treat widths seven and eight, and by Corollary~\ref{cor:rotations16} a profile on sixteen couples with at least $195{,}472$ stable matchings has at least $65$ rotations. The Irving--Leather profile gives $M_{16}\ge195{,}472$, so a factor of about $2.28$ remains at sixteen. These bounds hold at the stated orders only and give no bound on the growth rate.

\textbf{Powers of two:} The Irving--Leather profile exists at every power of two $n=2^k$. Its number of stable matchings $I_n$ satisfies $I_1=1$, $I_2=2$ and $I_{2m}=3I_m^2-2I_{m/2}^4$ (Irving and Leather, 1986). Put
\[
 D_n=\prod_{j=0}^{k-1}I_{2^j},\qquad\text{so that } D_1=1,\ D_{2m}=I_mD_m .
\]
We show that $D_n$ is exactly the number of stable matchings of the Irving--Leather profile in which a given man has his first choice, and also the number in which he has his last choice, and that every other partner of a given man occurs in at least $3D_n/2$ stable matchings (Lemma~\ref{lem:freq}). Moving the first choice of each of two women to the bottom of her list removes exactly $D_n$ stable matchings and creates none, so $H_n\ge I_n-D_n$ at every power of two, with a profile that has exactly two missing pairs (Proposition~\ref{prop:witness}). The second main result is that no change of a single preference list does better.

\begin{theorem}[one changed list; computer-assisted base]\label{thm:onelist}
Let $n\ge2$ be a power of two. If one person's list in the Irving--Leather profile is replaced by any other order, the resulting profile has at most $I_n-D_n$ stable matchings. Exactly $n-1$ changes of a given list attain this value: those that move the first entry to a later position and keep the order of the other entries. Each of them leaves exactly $n^2-2$ stable pairs.
\end{theorem}

At order eight this is contained in Abdul-Hadi's computation in which one man's list and one woman's list may be changed simultaneously (Abdul-Hadi, 2026c); that computation does not cover orders sixteen and above. The proof is by hand except for a finite base at orders up to sixteen, computed by a short program. These results suggest the following conjecture, which holds at $n=2,4,8$.

\begin{conjecture}\label{conj}
For every power of two $n\ge2$, $H_n=I_n-D_n$.
\end{conjecture}

Table~\ref{tab:values-intro} lists the numbers. The conjecture compares $H_n$ with the Irving--Leather count $I_n$, not with $M_n$; whether $M_n=I_n$ at every power of two is itself open from $n=16$ on. We prove the conjecture for every history whose largest set of pairwise independent exchanges has at most $n/6$ elements (Section~\ref{sec:width}), for any interchanges of the first two entries of lists and any permutations of the first eight entries of lists in the Irving--Leather profile, with exact maxima (Theorems~\ref{thm:topbudget} and~\ref{thm:top8}), for changes of lists on both sides in which marked pairs that share a person never have consecutive values, for doubled words, and for profiles in which one side keeps its Irving--Leather lists and at most three pairs are missing (Theorems~\ref{thm:spacing}, \ref{thm:doubled} and~\ref{thm:holes3}, Section~\ref{sec:reflect}), and for recursively split histories under a reach condition, for which the only counts above $I_n-D_n$ are $I_n$, $I_n-\tfrac7{10}D_n$ and $I_n-\tfrac9{10}D_n$ (Theorem~\ref{thm:recspectrum}, computer-assisted; Section~\ref{sec:manylists}), and balanced split histories at sixteen couples, whose transfer may contain cycles of any length (Theorem~\ref{thm:balanced16}, computer-assisted). We also show that $I_n-D_n$ is not the second largest possible count: at order eight a profile in which all 64 pairs are stable has 250 stable matchings (Section~\ref{sec:xor}), and the counts above 248 at order eight are exactly 250, 254 and 268 (Theorem~\ref{thm:spectrum8}). Section~\ref{sec:growth} explains why the conjecture matters beyond small orders: if $H_n\le I_n$ held for infinitely many powers of two, the growth rate of $M_n$ would equal the growth rate of the Irving--Leather construction, which is the main open question about $M_n$.

\begin{table}[ht]
\centering\small
\caption{Irving--Leather counts $I_n$, the loss $D_n$, and what is known about $H_n$. The upper bound at sixteen is the bound for $M_{16}$ of Theorem~\ref{thm:sixteen}.}\label{tab:values-intro}
\begin{tabular}{@{}rrrrl@{}}
\toprule
$n$ & $I_n$ & $D_n$ & $I_n-D_n$ & $H_n$\\
\midrule
2 & 2 & 1 & 1 & $1$\\
4 & 10 & 2 & 8 & $8$\\
8 & 268 & 20 & 248 & $248$ (Theorem~\ref{thm:main})\\
16 & 195{,}472 & 5{,}360 & 190{,}112 & between $190{,}112$ and $445{,}299$\\
32 & 104{,}310{,}534{,}400 & 1{,}047{,}729{,}920 & 103{,}262{,}804{,}480 & at least $I_{32}-D_{32}$\\
\bottomrule
\end{tabular}
\end{table}

\textbf{What the results do not say:} The upper bound 248 and Theorem~\ref{thm:spectrum8} are computer-assisted and have not been formalized in a proof assistant. With exactly one missing pair there are at most 247 stable matchings (Corollary~\ref{cor:onemissing}, computer-assisted); whether 247 is attained, and which counts below 248 occur at order eight, is not known; nothing is claimed about the second largest count at sixteen couples or above, except within the recursive class of Theorem~\ref{thm:recspectrum}. At order sixteen and above, the upper bound $I_n-D_n$ is proved only for the changes of lists of Sections~\ref{sec:onelist}, \ref{sec:manylists} and~\ref{sec:reflect} and Appendix~\ref{app:many} and for the classes of histories described in Sections~\ref{sec:manylists}, \ref{sec:reflect}, \ref{sec:width} and~\ref{sec:sixteen}. The upper bounds at fifteen and sixteen couples are far above the known lower bounds. Section~\ref{sec:limits} lists the limits in detail.

\textbf{Organization:} Section~\ref{sec:related} relates the results to earlier work. Section~\ref{sec:history} gives the reduction to histories at every order, Section~\ref{sec:xor} the Irving--Leather profiles, the loss $D_n$ and the attaining profiles. Sections~\ref{sec:local}--\ref{sec:results} prove Theorem~\ref{thm:main} and Theorem~\ref{thm:spectrum8}. Section~\ref{sec:onelist} proves Theorem~\ref{thm:onelist} and states the results on changes of many lists, on recursive histories, on full layers and reflection, on marked pairs and on holes opposite a fixed side, Section~\ref{sec:width} treats histories of small width, Section~\ref{sec:sixteen} order sixteen, with the bounds at fifteen and sixteen couples, Section~\ref{sec:growth} the growth rate, Section~\ref{sec:general} the general upper bound and Section~\ref{sec:limits} the limits. The appendices contain the second comparison rule, the computed base of Theorem~\ref{thm:onelist}, a result on simultaneous changes of many lists, the proofs for order sixteen, the proof of the upper bounds at fifteen and sixteen couples, the proofs for changes of many lists, for recursive histories and for full layers, reflection and holes, the proofs for opposite half orders and doubling, for families near an aligned family, and for the antichain expansion and separation, and the programs.

\section{Relation to earlier work}\label{sec:related}
\textbf{Stable matchings and their structure:} Gale and Shapley (1962) proved that stable matchings exist. Knuth (1976) asked for the largest number of stable matchings. Irving and Leather (1986) represented the stable matchings as the order ideals of the rotation poset and showed that counting them is \#P-complete; Gusfield and Irving (1989) give a systematic account of the lattice of stable matchings, and Cai and Thomas (2019) derive the representation by walking along a maximal chain. Eppstein (2021) studies which bipartite graphs arise as graphs of stable pairs. The question here concerns the number of stable matchings when this graph misses at least one edge.

\textbf{Constructions:} The construction of Irving and Leather (1986) at powers of two gives the counts $I_n$ and the recurrence $I_{2m}=3I_m^2-2I_{m/2}^4$; it gives 268 stable matchings at order eight. Thurber (2002) extends the construction to all orders; for this we rely on the summary of Ghorbani and Mnich (2026, Section~1), and for the attribution to Thurber of the conjecture $M_{2^k}=I_{2^k}$ on Abdul-Hadi (2026f, Section~1). Benjamin, Converse and Krieger (1995) count the stable matchings of Latin constructions. Eilers (2022) records the maximum in the On-Line Encyclopedia of Integer Sequences (A357269), with lower bounds in A357271. Borodin et al.\ (2021) give sequences for several classes of profiles, and Ishida (2026) studies templates built from finite groups, among them the elementary abelian group behind the Irving--Leather profile. Abdul-Hadi (2026f) uses a boundary function on binary trees that factors over the two halves; our product rule for the Irving--Leather history (Lemma~\ref{lem:bridge}) is the same factorization written for ideals, and the numbers 250 and 190{,}648 appear in Section~6 of that paper as the largest values of the alignment sum outside the automorphisms of the tree, at orders eight and sixteen; we give profiles with all pairs stable and exactly these numbers of stable matchings (Section~\ref{sec:250}). Yu (2026) describes the stable matchings of the Irving--Leather profile through nested sets of men with a given rank or more, invariant under the exchange of each round; Section~\ref{sec:onelist} and Appendix~\ref{app:many} use these sets.

\textbf{Small orders:} At order six, Jo (2026a) proves that the maximum is 48 and Xiu (2026) gives a formally verified certificate proof of the same value; at order seven, Jo (2026b) proves that the maximum is 85, with a Lean proof in Jo (2026c). The reduction in Section~\ref{sec:history} uses the projection argument of Xiu (2026, Proposition~2.5), and the recurrence of Section~\ref{sec:local} is a layer version, written for the omitted events, of Xiu's frontier update (2026, Lemma~3.1). Lower bounds at orders nine and eleven are given in Atashbar (2026a); the best public lower bounds known to us at orders nine to eleven and thirteen to fifteen are listed in Table~\ref{tab:upper}.

\textbf{Bounds for all orders:} Karlin, Oveis Gharan and Weber (2018) proved the first singly exponential upper bound. Palmer and P\'alv\"olgyi (2021) obtained $3.55^n+O(1)$, and Kawarabayashi, Wada and Yoneda (2026) and Ghorbani and Mnich (2026) obtained $2.999^n$ and $2.81^n$. Abdul-Hadi (2026e) proves $2.614^n$ with a meeting-time lemma and a delay argument, and Abdul-Hadi (2026p) proves $2.575^n$ by branching on initial swaps; Section~\ref{sec:general} builds on both. Ghorbani and Mnich bound the number of stable matchings in terms of each person's number of stable partners; when every person has at most four stable partners, Abdul-Hadi (2026g) bounds it by $10^{n/4}$ at every order, with equality whenever $4\mid n$. Their normalization of exchange histories (Ghorbani and Mnich, 2026, Lemma~2.4, Proposition~2.5, Lemma~3.2 and Proposition~3.5) contains Propositions~\ref{prop:cost} and~\ref{prop:real} below, and they note that the number of exchanges of a person equals his or her number of stable partners minus one; summed over the men, this is the identity $t=b(I)-n$ of Proposition~\ref{prop:cost}. We include proofs to keep the argument self-contained. That $M_{m+\ell}\ge M_mM_\ell$, by placing two markets side by side, is elementary; Section~\ref{sec:growth} uses it with its proof.

\textbf{Order eight:} Johnson (2026b) proves that Latin profiles at order eight have at most 268 stable matchings. Johnson (2026a), first deposited on 30 November 2026 and revised on 2 December 2026, proves the bound 268 for all complete strict profiles. The proof considers antichains of four swaps (frontiers); when ten frontiers form a chain it enumerates the histories, and otherwise there are at most seventeen frontiers and it combines local counts on overlapping windows of each man's events with exact rational certificates. Abdul-Hadi (2026a, 2026b, 2026d) gives further proofs by marked intervals, weighted antichains and changes of a cut of four swaps. Abdul-Hadi (2026d; see also 2026b) shows that, up to separate relabeling of the men and of the women, six profiles attain 268, and Abdul-Hadi (2026d) shows that all 64 pairs are stable in each of them. Abdul-Hadi (2026d) observes that a missing stable partnership lowers the total cost of the history to at most 55, and deduces at most $\lfloor16+47\cdot21/4\rfloor=262$ stable matchings when the history contains an antichain of four swaps, and at most 230 otherwise. The determination of the profiles that attain 268 leaves the range from 249 to 267 open for profiles with a missing stable pair; Theorem~\ref{thm:main} closes it. For the counts just below the maximum, Abdul-Hadi (2026h) shows that among profiles in which the two ranks of every pair sum to nine the only counts above 250 at order eight are 254 and 268, attained by 32 and by six classes up to separate relabeling of the men and of the women, and that for all complete strict profiles whose history has cut rank ten, eleven or twelve in the normalization used there the maxima are 250, 254 and 268. So 250 and 254 occur already in that work, and the classifications in these restricted classes are due to Abdul-Hadi; Theorem~\ref{thm:spectrum8} treats all complete strict profiles.

\textbf{Nine to sixteen couples:} At finite orders the degree bound of Ghorbani and Mnich (2026, Theorem~1 and Table~2) gives, as computed by Abdul-Hadi (2026i), $M_9\le1{,}485$, $M_{10}\le4{,}063$ and $M_{11}\le11{,}155$, and Abdul-Hadi (2026e) gives $M_{16}\le1{,}032{,}648$. Counting the antichains of the event order by their size, with the width bounded because incomparable events move disjoint sets of men, is the approach of Jo (2026a) at order six and is used at order eight by Johnson (2026a) and Abdul-Hadi (2026a, 2026b); Theorem~\ref{thm:sixteen} applies it at orders nine to sixteen. Abdul-Hadi (2026i) bounds a profile by the product of the maxima for the components of its graph of stable pairs and shows that at order sixteen a profile all of whose components have at most eleven men has at most $195{,}024$ stable matchings; Corollary~\ref{cor:disconnected} uses the same decomposition with the bounds of Theorem~\ref{thm:sixteen} and has no condition on the size of the components.

\textbf{Missing pairs at powers of two:} Under the conditions of complete reach and of components whose sizes are powers of two on every interval of the history, Abdul-Hadi (2026j, Theorem~4.1) shows that at $n=2^k$ a profile whose history visits $E$ distinct partnerships has at most $I_nE/n^2$ stable matchings; so a profile of this kind with $\mu$ missing pairs has at most $I_n(1-\mu/n^2)$ stable matchings. Abdul-Hadi (2026m) allows idle men and adds an estimate for prefixes of the history; this estimate is proved in Appendix~\ref{app:reflect} and used for Theorems~\ref{thm:roundloss}, \ref{thm:treereflect} and~\ref{thm:doubled}. Proposition~\ref{prop:deficits} and the results of Section~\ref{sec:sixteen} on missing pairs need no such condition but restrict the shape of the history. For recursively split schedules in which every pair meets, Abdul-Hadi (2026l) proves the bound $I_n$; Theorem~\ref{thm:recspectrum} allows blocks with missing pairs, under a reach condition, and determines the counts above $I_n-D_n$.

Restricted calculations in Abdul-Hadi (2026c) already find the number 248: if one man's list and one woman's list of the Irving--Leather profile may be replaced by arbitrary lists and at least one of them changes, the maximum is 248; and in a specified family of profiles that keep seven of the eight rounds of a Latin schedule (30 seed schedules and their variants by one intercalate trade), the maximum among profiles in which some pair's two ranks do not sum to nine is 248. Yu (2026) proves that one adjacent transposition in one person's list of an Irving--Leather profile creates no stable matching and destroys exactly the stable matchings that pair this person with the preferred one of the two exchanged partners; at order eight this gives profiles with 248 stable matchings. These results give the lower bound at order eight. The upper bound must also hold for profiles far from the construction. Table~\ref{tab:compare} lists the different hypotheses.

\begin{table}[ht]
\centering\small
\caption{Hypotheses behind the numbers 268, 262 and 248 at order eight.}\label{tab:compare}
\begin{tabular}{@{}p{.56\linewidth}p{.14\linewidth}p{.24\linewidth}@{}}
\toprule
Class of profiles & Result & Source\\
\midrule
All complete strict profiles & $268$, exact & Johnson (2026a); Abdul-Hadi (2026a, b, d)\\[3pt]
Profiles with a missing stable pair & at most $262$ & Abdul-Hadi (2026d)\\[3pt]
One man's and one woman's lists of the Irving--Leather profile replaced, at least one changed & $248$, exact & Abdul-Hadi (2026c)\\[3pt]
Profiles in the specified seed and trade families with a pair whose ranks do not sum to nine & $248$, exact & Abdul-Hadi (2026c)\\[3pt]
Profiles with a missing stable pair & $248$, exact & Theorem~\ref{thm:main}\\
\bottomrule
\end{tabular}
\end{table}

\section{Partner histories and the exact budget}\label{sec:history}
Let $X$ be the set of $n$ men and $Y$ the set of $n$ women. A matching is a bijection $p:X\to Y$. A pair $(i,j)$ blocks $p$ if $i$ prefers $j$ to $p(i)$ and $j$ prefers $i$ to $p^{-1}(j)$; $p$ is stable if no pair blocks it. Matchings are counted as labeled bijections. Write $\stable(I)$ for the set of stable matchings of a profile $I$, $s(I)=|\stable(I)|$, and $b(I)$ for the number of stable pairs.

An \emph{event} permutes the current partners of a set $B\subseteq X$ of men by one cyclic permutation, with $|B|\ge2$. Its \emph{support} is $B$ and its \emph{cost} is $|B|$, the number of men who change partner. A \emph{history} is an initial matching followed by a finite sequence of events. It is \emph{genuine} if no man returns to a woman after leaving her. Then no woman returns to a man after leaving him either, since that would mean that he returns to her. The cost $t$ of a history is the sum of the costs of its events, the total number of partner changes of the men. In a genuine history each man changes partner at most $n-1$ times, so $t\le n(n-1)$, and there are at most $n(n-1)/2$ events.

The \emph{word} of a history is the sequence of supports of its events. A word defines a partial order on its events: order the events containing a given man by time, and take the transitive closure over all men. Occurrences of the same support at different times are different events. An \emph{ideal} is a downward closed set of events; equivalently, a set whose intersection with each man's chain of events is an initial segment of that chain. A \emph{filter} is the complement of an ideal. Write $J(W)$ for the number of ideals of the word $W$. An \emph{antichain} is a set of pairwise incomparable events; an ideal is determined by its set of maximal events, which is an antichain, so $J(W)$ is also the number of antichains.

\begin{proposition}[reduction with exact cost]\label{prop:cost}
For every profile $I$ with $n$ men and $n$ women there is a genuine history with word $W$ such that
\[
                    t(W)=b(I)-n,\qquad s(I)\le J(W).
\]
\end{proposition}
\begin{proof}
Identify a matching with the vector of the men's ranks of their partners, where a smaller rank is preferred.

\emph{Lattice.} Let $M,M'$ be stable. Let each man select the better of his two partners $M(i)$ and $M'(i)$ (they may coincide). Suppose man $i$ strictly prefers $j=M(i)$ to $M'(i)$. Since $(i,j)$ does not block $M'$, the woman $j$ prefers her partner in $M'$ to $i$. Hence a woman who is selected by a man that is her partner in only one of the two matchings is selected by the one she likes less. If two different men selected the same woman, both would be the one she likes less, which is impossible. So the selection is a bijection $u$, and it gives each woman the worse of her two partners. The bijection $u$ is stable: if $(i,j)$ blocked $u$, then $i$ would prefer $j$ to both $M(i)$ and $M'(i)$, and $j$ would prefer $i$ to $u^{-1}(j)$, which is her partner in $M$ or in $M'$; in the first case $(i,j)$ blocks $M$, in the second $M'$. The same argument with the roles of the two sides exchanged shows that the matching $v$ in which each man receives the worse of his two partners is stable. In rank vectors $u$ and $v$ are the coordinatewise minimum and maximum, so the stable matchings form a lattice under the coordinatewise order with meet $\wedge$ (minimum) and join $\vee$ (maximum). It is nonempty by Gale and Shapley (1962) and finite, so it has a least and a greatest element.

\emph{History.} Fix a maximal chain $P_0<P_1<\cdots<P_h$ of stable matchings; it starts at the least and ends at the greatest element. For each step $P_{k-1}<P_k$ decompose the permutation of partners $P_{k-1}\to P_k$ into disjoint cycles on the men that change, and record each nontrivial cycle as an event, in any order within the step. Each man is in at most one event of a step and strictly worsens at each change, so his partners along the history are distinct; the history is genuine. Its intermediate matchings inside a step need not be stable.

\emph{Injection.} Let $Z$ be stable and let $A=P_{k-1}<B=P_k$ be a step. The matching $A\vee(B\wedge Z)$ is stable and lies between $A$ and $B$, so by maximality of the chain it equals $A$ or $B$. In the coordinate of a man $i$ who changes in this step ($A_i<B_i$) its value is $\max(A_i,\min(B_i,Z_i))$. If it equals $B_i$ then $Z_i\ge B_i$; if it equals $A_i$ then $\min(B_i,Z_i)\le A_i<B_i$, so $Z_i\le A_i$. Select all events of the step in the first case and none in the second. Let $r_0<r_1<\cdots<r_m$ be the ranks of the successive partners of man $i$ along the chain. The step that takes him to $r_k$ is selected if and only if $Z_i\ge r_k$, so the selected steps of man $i$ form an initial segment of his chain, and the selected events form an ideal of $W$. If the steps to $r_1,\ldots,r_k$ are selected and the step to $r_{k+1}$ is not, then $r_k\le Z_i\le r_k$. If no step is selected then $Z_i\le r_0$, and $Z_i\ge r_0$ because $P_0$ is the least element; if all are selected then $Z_i\ge r_m$, and $Z_i\le r_m$ because $P_h$ is the greatest element. In every case $Z_i=r_k$, where $k$ is the number of selected events of man $i$. Hence the ideal determines $Z$, and $s(I)\le J(W)$.

\emph{Cost.} The last paragraph shows that every stable partner of man $i$ occurs on the chain, and every partner on the chain is a stable partner. If man $i$ has $d_i$ stable partners, he changes partner $d_i-1$ times, and $t=\sum_i(d_i-1)=b(I)-n$.
\end{proof}

\subsection{Recovering preferences from a history}\label{sec:realize}
The converse construction shows that the profiles built below have no further stable matchings. It is the normalization of Ghorbani and Mnich (2026, Lemma~2.4, Lemma~3.2 and Proposition~3.5), written for histories.

\begin{proposition}[realization]\label{prop:real}
Given a genuine history, let each man rank the women he holds in the order in which he holds them, and each woman rank the men she holds in the reverse order; each person then ranks the other partners below these, in any strict order. In the resulting profile the stable pairs are exactly the pairs that occur in the history, and the stable matchings correspond bijectively to the ideals of its word.
\end{proposition}
\begin{proof}
\emph{Reordering.} Two incomparable events have disjoint supports. They also involve disjoint sets of women. Suppose a woman is held by a man of the earlier event $e$ and by a man of the later event $f$. After $e$ she is held by a man of $e$, and each later event that involves her contains the man who holds her at that time, who belongs to the previous event that involved her. So the events that involve her from $e$ to $f$ form a sequence in which consecutive events share a man, and $e<f$, a contradiction. So two adjacent incomparable events can be exchanged without changing any person's sequence of partners. Every linear extension of the order can be reached by such exchanges (move its first event to the front, then repeat with the rest), and every ideal is the set of events of a prefix of some linear extension.

\emph{Ideals give stable matchings.} Run the events of an ideal first and let $p$ be the matching at that point. A pair that never occurs in the history does not block $p$: each of the two ranks the other below every partner held in the history, including the current one. Let $(i,j)$ be a pair that occurs but is not in $p$. Either both have already left each other, and then $j$ holds a man she prefers to $i$; or both will meet later, and then $i$ holds a woman he prefers to $j$. So $p$ is stable. Different ideals differ in the number of events of some man and give him different partners, because he never returns. Every pair of the history occurs at some cut of the original order and is therefore stable.

\emph{Stable matchings give ideals.} Let $p_r$ be the matching after event $r$, with $p_0$ the initial matching, and let $p_{\mathrm{end}}$ be the final matching. Let $Z$ be stable. Suppose that $Z$ matches a man $i$ to a woman he never holds in the history, and let $j=p_{\mathrm{end}}(i)$ be his last partner. Then $i$ prefers $j$ to $Z(i)$, because he ranks the women he holds above all others. The man $j$ holds last is $i$, so she ranks $i$ first, and $Z^{-1}(j)\ne i$ because $Z(i)\ne j$. So $(i,j)$ blocks $Z$, a contradiction. Hence every pair of $Z$ occurs in the history, and it has a unique first time of occurrence (time $0$ for pairs of $p_0$), because nobody returns.

For each $r$ let $F_r$ be the set of men and $G_r$ the set of women whose edge in $Z$ first occurs after time $r$. If $i\in F_r$, then $i$ prefers $p_r(i)$ to $Z(i)$, since he ranks women in the order he holds them. Stability of $Z$ forces $p_r(i)$ to prefer $Z^{-1}(p_r(i))$ to $i$; since she ranks men in reverse order of holding, her partner in $Z$ comes after time $r$, so $p_r(i)\in G_r$. Thus $p_r(F_r)\subseteq G_r$, and since $|F_r|=|G_r|$ we get $p_r(F_r)=G_r$. Adding the edges that first occur at time $r$, which belong to $p_r$, gives
\[
               p_r(F_{r-1})=G_{r-1}=p_{r-1}(F_{r-1}).
\]
So the permutation $p_{r-1}^{-1}p_r$, which is a single cycle on the support of event $r$, maps $F_{r-1}$ to itself. Hence the support of event $r$ lies inside $F_{r-1}$ or is disjoint from it. Select event $r$ in the first case. For each man the selected events are exactly his events up to the arrival of his partner in $Z$, so the selected events form an ideal, and running them gives $Z$.
\end{proof}

By Propositions~\ref{prop:cost} and~\ref{prop:real}, the largest number of stable matchings among profiles with exactly $b$ stable pairs equals the largest value of $J(W)$ over genuine histories on $n$ men of cost $b-n$, when such histories exist. In particular
\begin{equation}\label{eq:Hhist}
 H_n=\max\{J(W): W \text{ the word of a genuine history on $n$ men with } t(W)\le n(n-1)-1\}.
\end{equation}
For $n=2$ a history with a missing pair is empty, so $H_2=1$. For $n=4$, the program \code{order4.py} enumerates all 1,859 sequences of events of genuine histories that start from the identity matching (every profile has such a history after relabeling the women) and finds that the largest number of ideals at cost at most 11 is 8, and at cost 12 it is 10. So $H_4=8$ and $M_4=10$.

\section{The Irving--Leather profiles}\label{sec:xor}
\subsection{The profile and its history}
Let $n=2^k$, label both sides $0,\ldots,n-1$ and write $\oplus$ for bitwise exclusive or. In the \emph{XOR profile}, man $i$ ranks the women $j$ by increasing $i\oplus j$ and woman $j$ ranks the men $i$ by decreasing $i\oplus j$; this is the profile of Irving and Leather (1986). We call $i\oplus j$ the \emph{rank} of the pair $(i,j)$; it is the man's rank of the woman, counted from $0$, and $n-1$ minus the woman's rank of the man. Start with $p_0(i)=i$. For $r=1,\ldots,n-1$, round $r$ pairs each man $i$ with $i\oplus\delta_{r-1}$, where $\delta_t=t\oplus(t+1)$, and swaps the partners of the two men, using the $n/2$ disjoint pairs of the round. After round $r$ man $i$ holds $i\oplus r$, so he holds the $n$ women in turn in the order of his list. Each pair occurs in exactly one interval of time, so the history is genuine, and the lists of Proposition~\ref{prop:real} are exactly the lists of the XOR profile. Hence the stable matchings of the XOR profile correspond to the ideals of this history, all $n^2$ pairs are stable, and a stable matching gives man $i$ the partner of rank $q$ if and only if the corresponding ideal contains exactly the first $q$ swaps of man $i$. We write $I_n$ for the number of stable matchings. The masks satisfy $\delta_t=2^{j+1}-1$ where $2^j$ is the largest power of two dividing $t+1$, so $\delta_{2^j-1}=2^{j+1}-1$ and $\delta_{n-2-t}=\delta_t$. Figure~\ref{fig:xor} shows the history at $n=8$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.96cm,y=.77cm,
 box/.style={draw=black!60,fill=white,rounded corners=2pt,minimum width=9mm,minimum height=5.4mm,font=\small\sffamily},
 edge/.style={draw=black!45,line width=.55pt}]
 \foreach \j in {0,...,6} \node[font=\sffamily\small,text=black!70] at (\j,.86) {\the\numexpr\j+1\relax};
 \foreach \i in {0,1,2,3}{
   \foreach \j in {0,1,4,5}{
     \pgfmathtruncatemacro{\oth}{\i+1-2*mod(\i,2)}
     \draw[edge] (\j,-\i)--(\j+1,-\i);
     \draw[edge] (\j,-\i)--(\j+1,-\oth);
   }
   \pgfmathtruncatemacro{\pair}{int(\i/2)}
   \draw[edge] (2,-\pair)--(3,-\i)--(4,-\pair);
   \draw[edge] (2,-3+\pair)--(3,-\i)--(4,-3+\pair);
 }
 \foreach \j in {0,2,4,6}{
   \foreach \i/\lab in {0/01,1/23,2/45,3/67}{
     \node[box] at (\j,-\i) {\lab};
   }
 }
 \foreach \j in {1,5}{
   \foreach \i/\lab in {0/03,1/12,2/47,3/56} \node[box] at (\j,-\i) {\lab};
 }
 \foreach \i/\lab in {0/07,1/16,2/25,3/34}
   \node[box,fill=black!10] at (3,-\i) {\lab};
 \node[box,densely dashed,thick] at (6,-3) {67};
\end{tikzpicture}
\caption{The seven rounds of swaps of the XOR history at $n=8$. A node $ij$ swaps the partners of men $i$ and $j$. Time runs from left to right, and a line joins consecutive events that share a man. The four shaded swaps form the middle round. Deleting the dashed swap gives the profile with 248 stable matchings.}
\label{fig:xor}
\end{figure}

\subsection{The bridge formula and the recurrence}
Let $n=2m$ with $m\ge1$. Rounds $1,\ldots,m-1$ have masks below $m$, so they consist of swaps inside the first half $\{0,\ldots,m-1\}$ and inside the second half $\{m,\ldots,2m-1\}$, and on each half they form a copy of the XOR history of size $m$ (the \emph{leading halves}). Round $m$, the \emph{bridge}, has mask $2m-1$ and swaps man $i<m$ with man $2m-1-i$. Rounds $m+1,\ldots,2m-1$ have the masks $\delta_1,\ldots,\delta_{m-1}$ again and form two further copies (the \emph{trailing halves}). Translation of all labels by a fixed mask, $i\mapsto i\oplus c$, maps every round to itself, so it is an automorphism of the history; the translation $i\mapsto (2m-1)\oplus i$ identifies the second half with the first in a way that takes the bridge partner of $i$ to $i$.

For a set $T$ of labels in $[m]=\{0,\ldots,m-1\}$ let $F_m(T)$ be the number of ideals of the XOR history of size $m$ that contain every event of every man in $T$. Thus $F_m(\varnothing)=I_m$ and $F_m([m])=1$.

\begin{lemma}[bridge formula and product rule]\label{lem:bridge}
For $n=2m$,
\begin{equation}\label{eq:xbridge}
 I_{2m}=\sum_{T\subseteq [m]} F_m(T)^2 F_m([m]\setminus T)^2 .
\end{equation}
If $m=2s$ and $T\ne\varnothing$, then $F_m(T)=F_s(T_0)F_s(T_1)$, where $T_0=T\cap[s]$ and $T_1=\{i-s:i\in T,\ i\ge s\}$. Consequently
\begin{equation}\label{eq:recurrence}
 I_1=1,\quad I_2=2,\qquad I_{2m}=3I_m^2-2I_{m/2}^4\quad(m\ge2).
\end{equation}
\end{lemma}
\begin{proof}
\emph{Bridge formula.} Condition on the set $T$ of indices $i<m$ whose bridge swap $(i,2m-1-i)$ belongs to the ideal. The bridge swap of $i$ is the successor of the last leading event of $i$ and of $2m-1-i$, so the ideal contains every leading event of the men $i$ and $2m-1-i$, $i\in T$; apart from this, the part of the ideal in each leading half is an arbitrary ideal of that half. In the first half this gives $F_m(T)$ choices, and in the second half, after the identification $i\mapsto (2m-1)\oplus i$, again $F_m(T)$. A trailing event can belong to the ideal only if the bridge swaps of its men do; so the part of the ideal in a trailing half is an ideal of that half supported on the men of the selected bridge swaps, that is, its complement (a filter) contains every event of every man outside them. Reading a trailing half backwards gives again an XOR history of size $m$, because $\delta_{m-2-t}=\delta_t$, and filters become ideals; so each trailing half contributes $F_m([m]\setminus T)$. The four choices are independent given $T$, which proves~\eqref{eq:xbridge}.

\emph{Backward closure.} In the XOR history of size $s$, the last event of any man $a$ lies above the first event of every man. Indeed, following the order downwards from the last event of $a$, at each round one may stay on the current man or move to his partner in that round; so the men reached at the first round form the set $a\oplus\operatorname{span}\{\delta_0,\ldots,\delta_{s-2}\}$ (span over the binary field), and this span contains $\delta_{2^j-1}=2^{j+1}-1$ for every $2^{j+1}\le s$, hence all of $[s]$.

\emph{Product rule.} Let $m=2s$ and $T\ne\varnothing$, say with a man $a\in T$ in the first half (the other case is the same). The ideals counted by $F_m(T)$ contain the last event of $a$, which lies in a trailing half of the size-$m$ history. By backward closure inside that trailing half they contain the first event of every man of the trailing half, hence every bridge swap of the size-$m$ history, hence both of its leading halves. What remains free are the two trailing halves of size $s$, in which the ideal must contain all events of the men of $T_0$, respectively $T_1$, and is otherwise arbitrary, because all their predecessors outside are already included. So $F_m(T)=F_s(T_0)F_s(T_1)$.

\emph{Recurrence.} If the product rule also held for $T=\varnothing$, it would give $F_s(\varnothing)^2=I_s^2$ in place of $I_m$; and with it the sum~\eqref{eq:xbridge} would split into a product of two sums of the same form, each equal to $I_m$ by~\eqref{eq:xbridge} at size $m$, so it would equal $I_m^2$. Only the terms $T=\varnothing$ and $T=[m]$ use $F_m(\varnothing)$; the true value of each is $I_m^2$, and the value given by the product rule is $I_s^4$. So $I_{2m}=I_m^2+2(I_m^2-I_s^4)$.
\end{proof}

The recurrence is that of Irving and Leather (1986), and the factorization is the boundary function of Abdul-Hadi (2026f, equation~(5.1)), written for ideals. It gives $I_4=10$, $I_8=268$, $I_{16}=195{,}472$ and $I_{32}=104{,}310{,}534{,}400$. The two extreme terms alone give $I_{2m}\ge 2I_m^2$, so $I_n^{1/n}$ increases with $n$.

At order eight the bridge formula reads as follows. The leading half on men $0,1,2,3$ consists of three rounds of two swaps, each swap of a round sharing a man with both swaps of the next round, so its ideals are the empty ideal and, for each of the three rounds, the ideals that contain all earlier rounds and a nonempty subset of this round: $1+3\cdot3=10$. If $\varnothing\ne T\subseteq\{0,1\}$ or $\varnothing\ne T\subseteq\{2,3\}$, one third-round swap is forced with everything before it and the other is optional, so $F_4(T)=2$; otherwise $F_4(T)=1$. Hence
\begin{equation}\label{eq:xor}
 I_8=2\cdot100+8\cdot4+2\cdot16+4\cdot1=268,
\end{equation}
from the empty and full sets, the eight sets of size one or three, the two sets $\{0,1\},\{2,3\}$ and the four other sets of size two.

\subsection{How often each partner occurs}
Let $\nu_n(q)$ be the number of stable matchings of the XOR profile that give a fixed man the partner of rank $q$. Translation by a mask shows that it does not depend on the man, and reading the history backwards gives $\nu_n(q)=\nu_n(n-1-q)$.

\begin{lemma}[frequency]\label{lem:freq}
For every power of two $n\ge2$, $\nu_n(0)=\nu_n(n-1)=D_n$, and $\nu_n(q)\ge\frac32D_n$ for $0<q<n-1$.
\end{lemma}
\begin{proof}
At $n=2$, $\nu_2(0)=\nu_2(1)=1=D_2$. Let $n=2m\ge4$ and consider man 0; his partner has rank $q$ exactly when the ideal contains his first $q$ swaps.

\emph{Rank zero.} If the ideal omits the first swap of man 0, it contains no bridge swap: a bridge swap $(i,2m-1-i)$ with $i<m$ lies above the last leading event of $i$, which by backward closure lies above the first event of every man of the first half, including man 0. With no bridge swap the trailing halves are empty and the two leading halves are independent, so $\nu_{2m}(0)=\nu_m(0)I_m=D_mI_m=D_{2m}$. Rank $n-1$ follows by reversal.

\emph{Interior ranks.} The ideals with no bridge swap give $\nu_{2m}(q)\ge I_m\nu_m(q)$ for $0\le q<m$. By induction and reversal, $\nu_{2m}(q)\ge\frac32 I_mD_m=\frac32D_{2m}$ for $1\le q\le m-2$, and it remains to treat $q=m-1$, where $\nu_m(m-1)=D_m$ gives only $D_{2m}$ from these ideals. Add the ideals whose set $T$ of bridge swaps contains index 1 but not index 0. Since the last leading round has mask $\delta_{m-2}=1$, its swap $\{0,1\}$ precedes the bridge swap of man 1, so man 0 has made all $m-1$ leading changes; his bridge swap is absent, so his rank is exactly $m-1$. These ideals number
\[
 B_m=\sum_{T\subseteq[m],\ 1\in T,\ 0\notin T}F_m(T)^2F_m([m]\setminus T)^2 .
\]
For $m=2$, $B_2=F_2(\{1\})^2F_2(\{0\})^2=1=D_4/2$. For $m=2s\ge4$, both $T$ and its complement are nonempty, so the product rule applies to both; writing $T=T_0\cup(T_1+s)$, the factor coming from $T_1$ sums to $I_m$ by~\eqref{eq:xbridge} at size $m$, and the factor coming from $T_0$, which contains $1$ but not $0$, is $B_s$. So $B_m=B_sI_m$, and by induction $B_m=D_mI_m/2=D_{2m}/2$. Hence $\nu_{2m}(m-1)\ge D_{2m}+B_m=\frac32D_{2m}$.
\end{proof}

At $n=16$ the frequencies are $5360, 8040, 11256, 11256, 14616, 16296, 16296, 14616$ for $q=0,\ldots,7$ (and symmetric), so the constant $3/2$ is attained at $q=1$.

\subsection{Profiles that attain \texorpdfstring{$I_n-D_n$}{I(n)-D(n)}}
\begin{proposition}[attainment at every power of two]\label{prop:witness}
For every power of two $n\ge2$ there is a complete strict profile with exactly $n^2-2$ stable pairs and $I_n-D_n$ stable matchings: in the XOR profile, move man $n-2$ from the top to the bottom of the list of woman $1$, and man $n-1$ from the top to the bottom of the list of woman $0$.
\end{proposition}
\begin{proof}
Delete the last swap of the XOR history, which exchanges the partners of men $n-2$ and $n-1$ (the last round has mask $\delta_{n-2}=1$). It is a maximal event, so the ideals of the shortened history are exactly the old ideals that do not contain it, and these are the old ideals in which man $n-2$ does not reach his last partner. By Lemma~\ref{lem:freq} there are $D_n$ of the latter, so $I_n-D_n$ ideals remain. The deleted swap gave woman 1 to man $n-2$ and woman 0 to man $n-1$; these two pairs no longer occur, and every other pair still occurs. In the lists of Proposition~\ref{prop:real} the women 1 and 0 were the last choices of men $n-2$ and $n-1$, and unmet partners are appended at the end, so every man's list is unchanged; in the lists of women 0 and 1 the first entry moves to the bottom. Proposition~\ref{prop:real} gives the counts.
\end{proof}

At $n=8$ this is the profile of Table~\ref{tab:witness}: deleting the last swap loses the ideals that contain it, which contain rounds 5 and 6 of the second half and hence everything up to the middle round; in the last round of the second half the swap $\{4,5\}$ is optional and in rounds 5 to 7 of the first half all 10 ideals are available, so exactly $2\cdot10=20=D_8$ ideals are lost. The program \code{xor\_family.py} checks Lemma~\ref{lem:freq} and Proposition~\ref{prop:witness} at $n=2,4,8,16$ directly from the definition of stability, without the history argument; at $n=16$ it finds the 190,112 stable matchings and the two missing pairs $(14,1)$ and $(15,0)$.

\begin{table}[ht]
\centering\small
\caption{The two profiles at order eight. Each list is read from best to worst. The modified profile agrees with the XOR profile except for the lists of women 0 and 1.}\label{tab:witness}
\begin{tabular}{@{}lcc@{}}
\toprule
& XOR profile & Modified profile\\
\midrule
Woman 0 & $7,6,5,4,3,2,1,0$ & $6,5,4,3,2,1,0,7$\\
Woman 1 & $6,7,4,5,2,3,0,1$ & $7,4,5,2,3,0,1,6$\\
Pairs $(i,j)$ in no stable matching & none & $(6,1),(7,0)$\\
Stable matchings & 268 & 248\\
\bottomrule
\end{tabular}
\end{table}

\textbf{A one-list example:} In the XOR profile exchange the first two choices of man 0. By Yu (2026), exactly the old stable matchings that contain the pair $(0,0)$ disappear. These correspond to the ideals that omit the first swap of men 0 and 1, and by Lemma~\ref{lem:freq} there are $D_n$ of them. At order eight the programs \code{witnesses.py} and \code{additional.py} check both profiles by visiting all $8!=40{,}320$ bijections.

\subsection{A full-support profile with 250 stable matchings}\label{sec:250}
The value $I_n-D_n$ is not the second largest number of stable matchings. At order eight, let man $i$ hold the women $i\oplus 0,\ i\oplus2,\ i\oplus1,\ i\oplus3,\ i\oplus4,\ \ldots,\ i\oplus7$ in turn, that is, the XOR schedule with the second and third positions exchanged. Consecutive matchings differ by the masks $2,3,2,7,1,3,1$, so the history consists of seven rounds of four disjoint swaps, and each man meets each woman once. Realized by Proposition~\ref{prop:real}, it gives a profile in which all 64 pairs are stable. Conditioning on the middle round as in~\eqref{eq:xor}, the leading halves now force a third-round swap exactly when $T$ is a nonempty subset of $\{0,2\}$ or of $\{1,3\}$, while the trailing halves still use the pairs $\{0,1\},\{2,3\}$; since these two pairings have no common pair, the count is $200+8\cdot4+4\cdot4+2\cdot1=250$. The program \code{full250.py} confirms the 250 stable matchings and the 64 stable pairs from the definition of stability. Abdul-Hadi (2026f, Section~6) reports 250 as the best value of the alignment sum outside the tree automorphisms at this size. By Theorem~\ref{thm:spectrum8} the counts above 248 at order eight are exactly 250, 254 and 268, and all pairs are stable in every profile with one of these counts; 250 and 254 occur already in Abdul-Hadi (2026h).

The same change works at every larger power of two.

\begin{proposition}[proved by hand]\label{prop:second}
Let $n\ge8$ be a power of two. In the XOR schedule of size $n$ interchange the positions $1$ and $2$ for the men $0,\ldots,7$ only, so that these men hold $i\oplus0,i\oplus2,i\oplus1,i\oplus3$ and then $i\oplus4,\ldots,i\oplus(n-1)$. The profile given by Proposition~\ref{prop:real} has all $n^2$ pairs stable and exactly $I_n-\tfrac9{10}D_n$ stable matchings.
\end{proposition}
\begin{proof}
At positions $1$ and $2$ the men $0,\ldots,7$ hold women in $\{0,\ldots,7\}$ and the other men hold women outside it, so every position is a matching; consecutive matchings differ by disjoint swaps, every man holds each woman exactly once, and the history is genuine. Hence all pairs are stable, and the number of stable matchings is the number $J'$ of ideals of the new history. Let $Y$ and $Y'$ be the sets of events of the men $0,\ldots,7$ in the first three rounds of the old and of the new history. Both are ideals (these swaps stay inside $\{0,\ldots,7\}$), and after removing them the two histories have the same events; their orders also agree, because a chain between two remaining events cannot pass through an ideal. An ideal is determined by its antichain of maximal events, so the ideals whose maximal events avoid $Y$, respectively $Y'$, are equal in number.

Now let $n=2m\ge16$. Every event of the bridge round and every later event lies above all of $Y$ and of $Y'$: following the order downwards from the bridge swap of a man of the first half through the rounds $4,\ldots,m-1$ reaches every man of the first half, because the masks $\delta_3=7$, $\delta_4=1$, $\delta_5=3$ and $\delta_{2^j-1}=2^{j+1}-1$ for $8\le2^j<m$ span all labels below $m$, and each of these men has an event in round 4 above his events in rounds 1 to 3. So an antichain that contains an event of $Y$ or $Y'$ lies in the two leading halves, which are independent; it consists of such an antichain of the first leading half and an arbitrary antichain of the second, which has $I_m$ choices. Hence the loss $I_n-J'$ equals $I_m$ times the loss at size $m$, and by induction it equals $\ell_8\prod_{8\le2^j<n}I_{2^j}$, where $\ell_8=268-250=18=\tfrac9{10}D_8$. By $D_{2m}=I_mD_m$ the loss is $\tfrac9{10}D_n$.
\end{proof}

At $n=16$ and $n=32$ this gives $190{,}648$ and $103{,}367{,}577{,}472$ stable matchings; the program \code{full250.py} confirms the value $190{,}648$ and the $256$ stable pairs at $n=16$ from the definition of stability.

\section{Order eight: information at a layer boundary}\label{sec:local}
Sections~\ref{sec:local} to~\ref{sec:results} prove Theorem~\ref{thm:main}. Lemma~\ref{lem:cap} and the layer update hold at every order, and so does the cut identity of Lemma~\ref{lem:cut} with the sum taken over all sets $S$; the restriction to $|S|\le6$ in~\eqref{eq:total} and~\eqref{eq:cut}, and everything from Lemma~\ref{lem:tail} on, is for $n=8$.

\subsection{What a genuine history rules out}
A set of events is \emph{order-convex} if it contains every event that lies between two of its events. Its support is the union of the supports of its events, and its cost is the sum of their costs.

\begin{lemma}[capacity]\label{lem:cap}
In a genuine history, an order-convex set of events supported on at most $p$ men has cost at most $p(p-1)$. An order-convex set supported on at most three men contains at most two events.
\end{lemma}
\begin{proof}
Let $C$ be the set and $D$ the set of events outside $C$ that lie below some event of $C$. If $x\in D$ and $y<x$, then $y\notin C$, since $y<x<c$ with $y,c\in C$ would put $x$ in $C$; so $y\in D$, and $D$ is an ideal. Every event below an event of $C$ is in $C$ or in $D$, so $D\cup C$ is an ideal too. Take a linear extension that lists $D$, then $C$, then the remaining events. By the reordering step in the proof of Proposition~\ref{prop:real}, every person has the same sequence of partners as in the original history, so the new history is genuine, and it runs $C$ as a consecutive block. During this block only the men of the support of $C$ change partner, and they exchange the at most $p$ women they hold at the start of the block among themselves. A man who never returns holds at most $p$ of these women, so he changes at most $p-1$ times in the block. The cost of $C$ is at most $p(p-1)$.

On three men, two events always share a man, so three events of $C$ form a chain and are consecutive in the block. Their cost is at most six, so all three are swaps. Two consecutive swaps on the same pair would return both men to their partners, so up to relabeling the first two swaps are $AB$ and then $AC$; they take the partners $(a,b,c)$ of $A,B,C$ to $(c,a,b)$. A third swap $AB$ returns $a$ to $A$, $AC$ undoes the second swap, and $BC$ returns $b$ to $B$. So there is no third event.
\end{proof}

Two three-cycles on three men have cost six. For this reason the proof excludes three swaps on three men separately instead of using the cost bound four.

\subsection{Layers and rows}
Give each event a \emph{height}: one plus the largest height of the latest earlier events of its men, with the maximum of the empty set equal to zero. Heights increase strictly along each man's chain. So two events of equal height have disjoint supports, sorting by height gives a linear extension, and the events of height at most $k$ form an ideal. An event of height $k+1\ge2$ has a man whose latest earlier event has height $k$. The events of one height form a \emph{layer}.

For a prefix $P$ that consists of complete layers, let $V_P=J(P)$, which is also the number of filters of $P$. For every set $S$ of men record
\begin{align*}
 a_P(S)&=\#\{F:F\text{ is a filter of }P,\ \supp F=S\},\\
 c_P(S)&=\max\{\cost F:F\text{ is a filter of }P,\ \supp F=S\}
                  \quad\text{when }a_P(S)>0.
\end{align*}
The empty filter has support $\varnothing$ and cost zero; at the start $V=a(\varnothing)=1$. We omit the index $P$ when the prefix is fixed. Multiplicities refer to exact supports: a filter with support $S$ is not counted at a proper superset or subset of $S$. A \emph{row} is a set $S$ with $a(S)>0$.

The union of two filters is a filter, and its support is the union of their supports. So the union of all filters with support $S$ is a filter with support $S$, and it has the largest cost among them; the maximum $c(S)$ is attained by this filter. A test below rejects a layer if one filter on a tested support would violate Lemma~\ref{lem:cap}, and the filter of largest cost is the one to test.

\subsection{Appending a layer}
Let $L$ be the next layer, a set of events with pairwise disjoint supports. For an old filter $F$ with support $S$ let $D_L(S)=\{B\in L:B\cap S\ne\varnothing\}$. A new filter that restricts to $F$ on the old prefix must contain the events of $D_L(S)$: an event of $L$ that shares a man with $F$ lies above an event of $F$ on that man's chain. It may contain any further events of $L$, since every order relation between $L$ and the old events comes from a shared man, and the events of $L$ are pairwise incomparable. With $k_L(S)=|L\setminus D_L(S)|$, every choice
\[
 D_L(S)\subseteq H\subseteq L,\qquad U=S\cup\bigcup_{B\in H}B,
\]
gives a new filter with support $U$, and it contributes
\begin{align}
 a'(U)&\gets a'(U)+a(S),\label{eq:aup}\\
 c'(U)&\gets\max\Bigl(c'(U),\,c(S)+\sum_{B\in H}|B|\Bigr),\label{eq:cup}
\end{align}
where all new rows start at zero. Every filter of the longer word arises from exactly one old filter and one choice $H$, so no filter is counted twice. The events of $H$ lie inside $U$ and the events of $L\setminus H$ avoid $U$, so the added cost in~\eqref{eq:cup} equals the number of men of $U$ that belong to events of $L$.

At order eight, if $|S|\ge7$, every event of $L$ meets $S$, because an event has at least two men and the complement of $S$ has at most one. Such a filter has $k_L(S)=0$: it extends in exactly one way, and its support can only grow. Rows of size seven or eight therefore never contribute to rows of size at most six later, and only their number matters. Each old filter of support $S$ extends in $2^{k_L(S)}$ ways, so
\begin{equation}\label{eq:total}
            V'=V+\sum_{|S|\le6}a(S)\bigl(2^{k_L(S)}-1\bigr).
\end{equation}

\begin{example}
Take the prefix that consists of the swaps $01$ and $23$, and append the layer $\{02,13\}$. The old rows are $\varnothing,\{0,1\},\{2,3\},\{0,1,2,3\}$, each with multiplicity one. The empty filter extends in four ways and each of the other three filters in one way, since it meets both new swaps. So $V'=7$. The support $\{0,1,2,3\}$ now has multiplicity four (the four old filters, each with both new swaps added), and its largest cost is eight.
\end{example}

\subsection{Local rejection tests}\label{sec:tests}
For every old row $S$ with $p=|S|\le4$ let $d_L(S)=\sum_{B\in L,\,B\subseteq S}|B|$. Reject the layer if, for some such row,
\begin{equation}\label{eq:reject}
 c(S)+d_L(S)>p(p-1)
 \quad\text{or}\quad (p,c(S),d_L(S))=(3,4,2).
\end{equation}
Also reject it if a new row $U$ with $|U|\le4$ has $c'(U)>|U|(|U|-1)$.

These tests are necessary for a layer of a genuine history. Take an old filter of support $S$ and cost $c(S)$. It is an order-convex set of the history. The events of $L$ contained in $S$ are incomparable with each other and are not below any old event, so the filter together with these events is again order-convex: an event between an old filter event and an event of $L$ inside $S$ is either an old event above a filter event, hence in the filter, or an event of $L$, which is not comparable to another event of $L$. Its support is $S$ and its cost is $c(S)+d_L(S)$, so the first test follows from Lemma~\ref{lem:cap}. This holds also when another event of $L$ meets $S$ and men outside $S$. If $p=3$ and $c(S)=4$, the old filter consists of two swaps on three men (a three-cycle and a further event would cost at least five), and $d_L(S)=2$ adds a third swap, which Lemma~\ref{lem:cap} excludes. A new filter is order-convex as well, which gives the test on $c'$. Testing only the new rows would miss some violations, because another new event can enlarge the support beyond four men.

The tests use only rows of size at most four. Since supports never shrink, the new rows of size at most four are determined by the old rows of size at most four and the layer. At order eight the special test $(p,c(S),d_L(S))=(3,4,2)$ does not change any of the computed bounds (a separate program run without it gives the same table, Appendix~\ref{app:audit}); the second part of Lemma~\ref{lem:cap} is still needed for Lemma~\ref{lem:tail}.

\section{Comparing prefixes against a common remainder}\label{sec:dominance}
To keep the search finite, records with the same small data are compared, and some are discarded. A larger total alone does not justify this: one prefix may leave more room than another for the remaining events. The following identity separates the two effects.

For a word $R$ and a set $D$ of men let $b_R(D)$ be the number of nonempty ideals of $R$ whose support lies in $D$. (This function of sets of men is unrelated to the number of stable pairs $b(I)$.) Write $\overline S=X\setminus S$.

\begin{lemma}[cut identity]\label{lem:cut}
For words $P$ and $R$ with concatenation $PR$,
\begin{equation}\label{eq:cut}
     J(PR)=V_P+\sum_{|S|\le6}a_P(S)\,b_R(\overline S).
\end{equation}
\end{lemma}
\begin{proof}
The order of $PR$ restricted to $R$ is the order of $R$, because a chain of relations from one event of $R$ to another moves forward in time and cannot pass through $P$. Let $I$ be an ideal of $PR$. Then $F=P\setminus I$ is a filter of $P$ and $G=I\cap R$ is an ideal of $R$, and their supports are disjoint: a man in both would have an omitted event in $P$ before an included event in $R$. Conversely, let $F$ be a filter of $P$ and $G$ an ideal of $R$ with disjoint supports, and put $I=(P\setminus F)\cup G$. The order is generated by consecutive events of one man, so it suffices to check these relations. If the later event is in $P\setminus F$, so is the earlier one, because $P\setminus F$ is an ideal of $P$. If the later event is in $G$ and the earlier one in $R$, the earlier one is in $G$. If the later event is in $G$ and the earlier one in $P$, their man is in $\supp G$, hence not in $\supp F$, and the earlier event is in $P\setminus F$. So $I$ is an ideal, and the correspondence is a bijection. For a filter $F$ with support $S$ there are $1+b_R(\overline S)$ choices of $G$: the empty ideal and the nonempty ideals supported in $\overline S$. A nonempty ideal uses at least two men, so $b_R(\overline S)=0$ when $|S|\ge7$. Summing over $F$ gives~\eqref{eq:cut}.
\end{proof}

\begin{lemma}[continuation bounds]\label{lem:tail}
Let $R$ be the remainder of a genuine history after a prefix of complete layers. Then
\[
\begin{array}{c|ccccc}
|D|&0&1&2&3&4\\ \hline
\text{upper bound on } b_R(D)&0&0&1&2&9
\end{array}
\]
\end{lemma}
\begin{proof}
Let $U$ be the union of all ideals of $R$ supported in $D$; it is an ideal of $R$ supported in $D$, and the ideals of $R$ supported in $D$ are exactly the ideals of $U$. Together with the prefix, $U$ forms an ideal of the whole history, so $U$ is order-convex in the history and Lemma~\ref{lem:cap} applies to it. If $|D|\le1$, $U$ is empty. If $|D|=2$, $U$ has cost at most 2, so it has at most one event and one nonempty ideal. If $|D|=3$, $U$ has at most two events, and they share a man, so they are comparable and there are two nonempty ideals.

If $|D|=4$, $U$ has cost at most 12, so at most six events. Events in an antichain have disjoint supports of at least two men, so an antichain has at most two events. For a fixed event $e$ of $U$, the events of $U$ incomparable with $e$ avoid the men of $e$, because events that share a man are comparable; so they lie on at most two men. They form an order-convex set: if $x<y<z$ with $x,z$ incomparable with $e$, then $y<e$ would give $x<e$ and $y>e$ would give $z>e$, and $y\ne e$ for the same reason. By Lemma~\ref{lem:cap} there is at most one such event. So every event is incomparable with at most one other event, and there are at most three incomparable pairs. A nonempty ideal is determined by its set of maximal events, a nonempty antichain, so there are at most $6+3=9$ nonempty ideals.
\end{proof}

\subsection{The key of a record}
Group the men according to their latest event in $P$: men whose latest event is the same event form a group, and the men who have no event in $P$ form one further group. Mark the men of the last layer of $P$; at the root, before any event, all eight men are marked. A group lies entirely inside or entirely outside the marked set. The groups are stored as an ordered partition, in the coordinates defined in Section~\ref{sec:coverage}. Two records with the same total cost have the same \emph{key} if
\begin{enumerate}[label=(\roman*)]
 \item they have the same ordered sequence of group sizes and the same marking, and
 \item they have the same rows of size at most four, with the same values $a(S)$ and $c(S)$ on each of them.
\end{enumerate}
A record consists of its key, the total $V$ and the multiplicities of the rows of size five and six.

\begin{lemma}[replacement]\label{lem:dom}
Let $P$ and $Q$ be records with the same key at the same cost, and let
\begin{equation}\label{eq:loss}
 L(Q,P)=\sum_{5\le |S|\le6}(7-|S|)\,\pp{a_Q(S)-a_P(S)},
 \qquad [z]_+=\max\{z,0\}.
\end{equation}
If $V_P-V_Q\ge L(Q,P)$, then $J(PR)\ge J(QR)$ for every word $R$ that is the remainder of a genuine history after a prefix with the key of $Q$, in the same coordinates. Moreover, every layer is available at $P$ if and only if it is available at $Q$, it passes the tests at $P$ if and only if it passes them at $Q$, and if it passes, the two new records again have the same key.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:cut},
\[
 J(PR)-J(QR)=V_P-V_Q+\sum_{|S|\le6}\bigl(a_P(S)-a_Q(S)\bigr)\,b_R(\overline S).
\]
The terms with $|S|\le4$ vanish because the keys agree. For $|S|=5$ and $|S|=6$ the factor $b_R(\overline S)$ is nonnegative and, by Lemma~\ref{lem:tail} applied to $|\overline S|=3$ and $|\overline S|=2$, at most $2=7-5$ and $1=7-6$. Dropping the positive terms and bounding the negative ones gives $J(PR)-J(QR)\ge V_P-V_Q-L(Q,P)\ge0$. Which layers can be appended depends only on the partition and the marking (Section~\ref{sec:coverage}). The tests depend only on the rows of size at most four, and so do the new rows of size at most four, by the last remark of Section~\ref{sec:tests}. The new partition and marking are determined by the old ones and the layer.
\end{proof}

For example, a shortfall of two filters on a set of five men and of one filter on a set of six men is covered if the total of $P$ is larger by five. The test charges each shortfall at its largest possible value, even if these values cannot occur together, so it is sufficient but not necessary.

The relation is transitive, because $[x+y]_+\le[x]_++[y]_+$. A record may therefore be discarded in favour of a record that is itself discarded later. The comparison is made against the remainder of a fixed genuine history. Neither record needs to correspond to an assignment of partners.

\section{Layer generation and coverage}\label{sec:coverage}
\subsection{Permuting men inside groups}
A filter contains some event of a man if and only if it contains his latest event, because a filter is closed upward along his chain. So the support of a filter contains a man exactly when his latest event in $P$ is in the filter, a man without events is in no support, and every row is a union of groups. A permutation of the men that maps every group to itself therefore fixes the whole record, including the rows of size five and six.

The groups $G_0,\ldots,G_{g-1}$ are stored as consecutive intervals of labels, marked groups first. By Section~\ref{sec:local}, every event of the next layer contains a man of the last layer, that is, a marked man (at the root every man is marked). To generate the next layer, consider nonempty sets of pairwise disjoint sets of at least two men, each meeting the marked set, listed in nondecreasing order of
\[
                  r(B)=\sum_{i=0}^{g-1}8^i |B\cap G_i|.
\]
When an event takes a given number of men from a group, it takes the first available men of the group. After the transition the new groups are the supports of the new events, in the order of generation, followed by the nonempty remainders of the old groups in their old order; within each new group the men are ordered by their old labels. Exactly the new events are marked.

\begin{lemma}[layer coverage]\label{lem:layers}
For every prefix $Q$ of complete layers of a genuine history and its next layer $L$, there is a permutation of the men that maps every group of $Q$ to itself, after which $L$ is a generated layer. Applying this permutation and the relabeling after the transition to the remainder of the history gives a genuine history with the same number of ideals.
\end{lemma}
\begin{proof}
Sort the events of $L$ by $r$, breaking ties arbitrarily. In each group, relabel the men so that the men of the first event come first, then those of the second event, and so on, followed by the men of the group in no event of $L$. This permutation maps each group to itself, so it fixes every value $r(B)$ and the record. After it, each event takes the first available men of each group, and the events appear in nondecreasing order of $r$; since events with equal $r$ may appear consecutively in any order, the generator produces this layer. A permutation of the men maps a genuine history to a genuine history with an isomorphic order, and it maps filters to filters; the coefficients $a_P(S)$ in~\eqref{eq:cut} are invariant under permutations that fix the record. The relabeling after the transition is another permutation of the men, applied to the whole history.
\end{proof}

\subsection{The search}
Under each key, keep all records that are not discarded by Lemma~\ref{lem:dom}. At cost zero there is one record: one marked group of eight men, $V=1$ and the row $(\varnothing,1,0)$. Each layer has positive cost, so every table is complete before it is expanded.

\begin{center}\begin{minipage}{.96\linewidth}
\hrule\smallskip
\small\textbf{Algorithm 1.} Upper bounds for every number of partner changes\par\vspace{-2pt}
\begin{tabbing}
\qquad\=\qquad\=\qquad\=\qquad\=\kill
Put the root record in $\mathcal T_0$ and let $\mathcal T_1,\ldots,\mathcal T_{56}$ be empty.\\
\textbf{for} $t=0,\ldots,56$ \textbf{do}\\
\> $U_t\gets\max(\{0\}\cup\{V_P:P\in\mathcal T_t\})$.\\
\> \textbf{for each} $P\in\mathcal T_t$ and generated layer $L$ with $u=t+|\bigcup L|\le56$\\
\>\> Form the candidate $C$ by \eqref{eq:aup}--\eqref{eq:total} and relabel its rows.\\
\>\> Skip $C$ if a local test fails.\\
\>\> Let $\mathcal B$ be the list of records of $\mathcal T_u$ with the key of $C$.\\
\>\> Skip $C$ if a member of $\mathcal B$ can replace $C$ by Lemma~\ref{lem:dom}.\\
\>\> Remove the members of $\mathcal B$ that $C$ can replace, and insert $C$.\\
\> Release $\mathcal T_t$.\\
\textbf{return} $(U_0,\ldots,U_{56})$.
\end{tabbing}
\hrule
\end{minipage}\end{center}

\subsection{Every genuine history is covered}
\begin{theorem}[coverage]\label{thm:coverage}
For every genuine history of cost $t$ and word $W$, Algorithm~1 gives $J(W)\le U_t$.
\end{theorem}
\begin{proof}
Fix the history and relabel it step by step by Lemma~\ref{lem:layers}, so that every layer is a generated layer. At each layer boundary write $Q$ for the actual prefix and $R$ for the actual remainder, both in the current labels; then $J(QR)=J(W)$. We show that, when the table of cost $t(Q)$ is about to be expanded, it contains a record $P$ with the key of $Q$ and $J(PR)\ge J(W)$.

At the root $P=Q$. Suppose the claim holds at $Q$ with record $P$, and let $L$ be the next actual layer, so that $R=LR'$. By Lemma~\ref{lem:dom}, $L$ is available at $P$, and it passes the tests at $P$ because it passes them at $Q$, where they are necessary conditions for a genuine history (Section~\ref{sec:tests}). The candidate $PL$ has the same key as $QL$, and
\[
                    J((PL)R')=J(P(LR'))=J(PR)\ge J(W),
\]
since moving the boundary does not change the word. The relabeling after the transition is applied to both. The word $R'$ is still the remainder of the original genuine history, up to relabeling. If the candidate is discarded at insertion, or a record that replaced it is discarded later, the record that replaces it has the same key and, by Lemma~\ref{lem:dom} applied to this $R'$, at least as many ideals against $R'$. All insertions at a given cost happen before that table is expanded, so the claim holds at the next boundary. At the last boundary $R$ is empty and $V_P=J(P)\ge J(W)$, so $U_t\ge J(W)$.
\end{proof}

The induction does not assert that a retained record follows the original partners, or that every record comes from a genuine history. It uses only that the records have the same small rows at the next transition and that the comparison is made against the remainder of the fixed genuine history.

\subsection{A check at the layer boundaries of the XOR history}
Let $W_k$ consist of the first $k$ rounds of Figure~\ref{fig:xor}. Each $W_k$ is a genuine history, and by Proposition~\ref{prop:real} it gives a profile with $8(k+1)$ stable pairs. Counting ideals gives
\[
\begin{array}{c|rrrrrrrr}
k & 0&1&2&3&4&5&6&7\\ \hline
t(W_k)&0&8&16&24&32&40&48&56\\
J(W_k)&1&16&49&100&133&184&217&268
\end{array}
\]
For example, at $k=4$ the rounds after the middle are absent and the count is $\sum_T F_4(T)^2=100+6\cdot4+9=133$, with $F_4$ as in~\eqref{eq:xor}. The program \code{ideals.py} counts each column directly: at each event it either omits the event and forbids all later events of its men, or takes it if neither man is forbidden. These two choices partition the ideals.

\section{Computational results}\label{sec:results}
\begin{lemma}[computed]\label{lem:finite}
Algorithm 1 gives $\max_{0\le t\le55}U_t=248$ and $U_{56}=268$.
\end{lemma}
\begin{proof}[Computation]
The program \code{all.cpp}, started at the root and run through cost 56, gives the values in Table~\ref{tab:values}. The largest value up to cost 49 is 217. At costs 50 to 55 the values are $224,224,238,232,248,248$, and $U_{56}=268$. The second program, \code{verify.cpp}, with the comparison rule of Appendix~\ref{app:verify}, gives the same value at every cost. A third program, \code{UpperBound.cs}, written separately in C\#, generates the layers in another way (all labeled layers, one representative for each multiset of group histograms) and uses the rule of Lemma~\ref{lem:dom}; it gives the same value at every cost, and the same value again when the special three-man test is omitted.
\end{proof}

\begin{table}[ht]
\centering\small
\caption{The computed upper bounds $U_t$. The cost $t$ is the row label plus the column heading. At $t=1$ there is no history.}\label{tab:values}
\begin{tabular}{@{}r@{\quad}rrrrrrrrrr@{}}
\toprule
Base & $+0$ & $+1$ & $+2$ & $+3$ & $+4$ & $+5$ & $+6$ & $+7$ & $+8$ & $+9$\\
\midrule
0  & 1 & 0 & 2 & 2 & 4 & 4 & 8 & 8 & 16 & 12\\
10 & 20 & 20 & 28 & 26 & 36 & 35 & 49 & 42 & 56 & 56\\
20 & 70 & 64 & 80 & 80 & 100 & 86 & 104 & 104 & 112 & 110\\
30 & 119 & 119 & 133 & 126 & 140 & 140 & 154 & 148 & 164 & 164\\
40 & 184 & 170 & 188 & 188 & 196 & 194 & 203 & 203 & 217 & 210\\
50 & 224 & 224 & 238 & 232 & \textbf{248} & \textbf{248} & \textbf{268} & -- & -- & --\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $I$ be a profile. Proposition~\ref{prop:cost} gives a genuine history with word $W$ and cost $b(I)-8$, and Theorem~\ref{thm:coverage} gives
\[
          s(I)\le J(W)\le U_{b(I)-8}.
\]
If $b(I)\le63$, the cost is at most 55, and Lemma~\ref{lem:finite} gives $s(I)\le248$; the profile of Proposition~\ref{prop:witness} attains 248 with $b=62$. If $b(I)=64$, the cost is 56 and the bound is 268, attained by the XOR profile by~\eqref{eq:xor}.
\end{proof}

\begin{corollary}[computer-assisted]\label{cor:threshold}
At order eight, every profile with at least 249 stable matchings has all 64 pairs stable, and every profile with at least 239 stable matchings has at least 62 stable pairs. The maximum among profiles with at most 62 stable pairs, and the maximum among profiles with exactly 62 stable pairs, are both 248.
\end{corollary}
\begin{proof}
The first statement restates the first equality of Theorem~\ref{thm:main}. For the second, profiles with at most 61 stable pairs have cost at most 53, and the largest value of $U_t$ for $t\le53$ is 238. For the third, $U_t\le248$ for $t\le54$, and the modified profile has exactly 62 stable pairs and 248 stable matchings.
\end{proof}

\begin{corollary}[computer-assisted]\label{cor:eight}
At order eight and for every $b\in\{8,16,\ldots,64\}$, the largest number of stable matchings among profiles with exactly $b$ stable pairs is $J(W_{b/8-1})$, that is $1,16,49,100,133,184,217,268$. It is attained by the profile of Proposition~\ref{prop:real} for the history $W_{b/8-1}$, the XOR history stopped after $b/8-1$ rounds.
\end{corollary}
\begin{proof}
By Proposition~\ref{prop:cost} and Theorem~\ref{thm:coverage}, a profile with $b$ stable pairs has at most $U_{b-8}$ stable matchings, and $J(W_k)=U_{8k}$ for $k=0,\ldots,7$ by Table~\ref{tab:values}. The profile of $W_k$ has $8(k+1)$ stable pairs and $J(W_k)$ stable matchings by Proposition~\ref{prop:real}.
\end{proof}

Prescribing one particular missing pair does not change the maximum 248: relabel the profile of Proposition~\ref{prop:witness} so that one of its two missing pairs becomes the prescribed pair.

\subsection{All counts above 248 at order eight}\label{sec:spectrum8}

\begin{theorem}[computer-assisted]\label{thm:spectrum8}
Let $I$ be a complete strict profile with eight men and eight women. If $s(I)>248$, then
\[
                 s(I)\in\{250,\ 254,\ 268\},
\]
and all $64$ pairs are stable in $I$. Each of the three values occurs. In particular, no profile at order eight has a number of stable matchings in $\{249,251,252,253\}\cup\{255,\dots,267\}$, and the second largest number of stable matchings at order eight is $254$.
\end{theorem}

\begin{proof}
\emph{Reduction.} By Proposition~\ref{prop:cost}, $I$ has a genuine history $W$ of cost $b(I)-8$ with $s(I)\le J(W)$. By Lemma~\ref{lem:finite}, that is, by the table of Section~\ref{sec:results} computed by three programs that agree at every cost ($U_t\le248$ for $t\le55$), $s(I)>248$ forces cost $56$, so $b(I)=64$. Then every man meets all eight women along the maximal chain, in strictly worsening order, and every woman meets all eight men in strictly improving order. Hence the lists of $I$ are exactly the lists that Proposition~\ref{prop:real} builds from $W$, and $s(I)=J(W)$. Conversely every genuine history of cost $56$ is realized in this way. So the counts above $248$ are exactly the values $J(W)>248$ over genuine histories $W$ of cost $56$, that is, histories in which every man changes partner seven times and never returns to an earlier partner.

\emph{Finite computation.} The program \code{high.cpp} builds, for every key of Section~\ref{sec:local} and every cost, an upper bound on the numbers of filters inside each set of men, by the exact update rule for adding a layer and the coordinatewise maximum over all words reaching the key. From every key at cost $56$ whose bound exceeds $248$ it goes back through all possible predecessor keys, replays the fixed later layers from the predecessor's bound and intersects with the stored bounds, and discards a branch as soon as the bound on $J$ is at most $248$. A branch that reaches the empty history is a single word, for which $J$ is recounted exactly. It remains to decide whether the word comes from a genuine history; since the men whose latest exchange is the same exchange can be permuted without changing the order of events, the program tries every assignment of the outgoing partners of each exchange to its men (every word that survives consists of $28$ swaps, which the program checks). Result: $1{,}807$ words with $J>248$ ($J=250$: $1{,}483$; $252$: $96$; $254$: $216$; $268$: $12$); exactly $87$ of them are genuine, with $J=250$ ($51$), $254$ ($24$) and $268$ ($12$). In particular the count $252$ is excluded only by the condition that no man returns to an earlier partner.

A second program, \code{spectrum\_check.cpp}, written separately from \code{high.cpp} and sharing no code with it, repeats the search with weaker means. Its keys record the groups of men with the same latest event and, for every set of at most four men, the number and the largest cost of the filters supported on it ($24{,}868$ keys and $7{,}084{,}381$ transitions by a layer). It uses only the capacity tests of Lemma~\ref{lem:cap} and no bound computed at a smaller order, so its bound on $J$ at cost $56$ is $277$ instead of $268$. From the $1{,}134$ keys at cost $56$ whose bound is at least $249$ it searches backwards with replay and intersection as above, drops a branch as soon as its fixed later part cannot be genuine, and for every word reached tests genuineness over all directions of the cycles and all assignments of the outgoing partners (exchanges of any length are allowed) and recounts $J$ by a separate count of ideals. Run in two halves of the keys, it finds $24+27=51$ genuine words with $J=250$, $24$ with $J=254$ and $12$ with $J=268$, and no other value of at least $249$.

\emph{Attainment.} Let man $i$ be matched at stage $k=0,\dots,7$ with woman $i\oplus\sigma_i(k)$. With $\sigma_i(k)=k$ for all $i$ this is the Irving--Leather history, with $268$ stable matchings. Exchanging the values at stages $1$ and $2$ ($\sigma_i=(0,2,1,3,4,5,6,7)$) for the men $i\le3$ only gives $254$; for all eight men it gives $250$, the profile of Section~\ref{sec:250}. The three histories are given in \code{code/spectrum8\_words.txt}; the program \code{verify\_profiles.py} checks that they are genuine, counts their ideals, builds the profiles of Proposition~\ref{prop:real} and counts their stable matchings directly over all $8!$ bijections ($268$, $254$, $250$, each with $64$ stable pairs).
\end{proof}

\begin{corollary}[one missing pair at order eight; computer-assisted, \code{spectrum\_check.cpp}]\label{cor:onemissing}
A complete strict profile with eight men and eight women and exactly $63$ stable pairs has at most $247$ stable matchings.
\end{corollary}
\begin{proof}
By Proposition~\ref{prop:cost} the profile has a genuine history $W$ of cost $55$ with $s(I)\le J(W)$. The program \code{spectrum\_check.cpp}, run with terminal cost $55$ and threshold $248$ (fourth and first arguments), refines backwards every key at cost $55$ whose bound allows $J\ge248$, exactly as at cost $56$ in the proof of Theorem~\ref{thm:spectrum8}, and finds no genuine history (output \code{results/spectrum\_check\_cost55\_0.out} and \code{\_1.out}). So $J(W)\le247$.
\end{proof}

Whether $247$ is attained with exactly $63$ stable pairs is not known; Theorem~\ref{thm:main} gives $248$ with $62$.

\textbf{Scope and credits:} The value $268$ as the maximum at order eight is due to Johnson (2026a) and to Abdul-Hadi (2026a, 2026b, 2026d); the theorem above does not use their proofs, since the computation yields the bound $268$ again. The values $250$ and $254$ occur already in Abdul-Hadi (2026h), with the classifications for profiles in which the two ranks of every pair sum to nine and for profiles of cut rank ten to twelve; the history with $250$ is one of the alignment examples of Abdul-Hadi (2026f, Section~6). The theorem says nothing about which counts below $248$ occur (those at least $248$ are described in Theorem~\ref{thm:census8}), nor about profiles of other sizes. It is computer-assisted and has not been formalized in a proof assistant.

\subsection{The profiles with at least 248 stable matchings}\label{sec:census8}

A \emph{round} of a history is the set of its events of one height.

\begin{theorem}[at least 248 at order eight; computer-assisted, \code{census/catalogue.cpp}, \code{perfect8.cpp}, \code{layers.cpp}, \code{replay.cpp}, \code{structure.py}, \code{orbits8.py} and \code{completions.cpp}]\label{thm:census8}
Let $I$ be a complete strict profile with eight men and eight women and $s(I)\ge248$.
\begin{enumerate}[label=(\alph*)]
\item $s(I)\in\{248,250,254,268\}$.
\item If $s(I)>248$, then all $64$ pairs are stable, and every history of $I$ given by Proposition~\ref{prop:cost} consists of seven rounds of four disjoint swaps; in particular the two ranks of every pair sum to nine.
\item Up to separate relabeling of men and women there are exactly $6$, $32$, $34$ and $4{,}848$ classes of profiles with $268$, $254$, $250$ and $248$ stable matchings, $4{,}920$ in all. They contain $1{,}625{,}702{,}400$, $13{,}005{,}619{,}200$, $10{,}567{,}065{,}600$ and $7{,}507{,}493{,}683{,}200$ labeled profiles.
\item A profile with $248$ stable matchings has either all $64$ pairs stable or exactly $62$. In the first case its class is one of $64$: $52$ whose histories consist of seven rounds of four disjoint swaps, and $12$ whose histories arise from a history with $268$ ideals by replacing two swaps of round $2$, $4$ or $6$, whose men are those of two swaps of the round before, by a four-cycle. In the second case ($4{,}784$ classes) its history arises from a history with $268$ ideals by deleting one swap of the first or of the last round, and for each such labeled history exactly $575$ of the $8^4$ ways of inserting the two missing partners into the four lists concerned give a profile with $248$ stable matchings and these $62$ stable pairs.
\end{enumerate}
\end{theorem}

Part~(a) and the first statement of~(b) are Theorem~\ref{thm:spectrum8}; with exactly $63$ stable pairs Corollary~\ref{cor:onemissing} gives at most $247$. The proof is in Appendix~\ref{app:census}. To the computation of Theorem~\ref{thm:spectrum8} it adds the shapes of the rounds above $248$, an enumeration of all histories of seven rounds of four disjoint swaps, the histories with $248$ ideals at costs $54$--$56$, and the completions of the histories with two missing pairs; Proposition~\ref{prop:completions} in Section~\ref{sec:sixteen} gives the number $575$ by hand. The catalogue, one profile of each of the $4{,}920$ classes, is the file \code{code/census/profiles.txt}.

\textbf{Credits:} The value $268$ is due to Johnson (2026a) and to Abdul-Hadi (2026a, 2026b, 2026d). The $6$ and $32$ classes with $268$ and $254$ stable matchings were found by Abdul-Hadi (2026h) for profiles in which the two ranks of every pair sum to nine; part~(b) shows that above $248$ this assumption holds for every profile.

\section{One changed list at every power of two}\label{sec:onelist}
This section proves Theorem~\ref{thm:onelist}. Exchanging the two sides and translating one side by $n-1$ maps the XOR profile to itself and changes each rank $q$ into $n-1-q$; translating both sides by a common mask maps it to itself. So we may suppose that man 0 changes his list. Throughout, the \emph{rank} of a pair $(i,j)$ is its original XOR value $i\oplus j$, also for man 0 after the change. Man 0's partner of rank $x$ is woman $x$.

Changes of one list can create new stable matchings. For example, at order four let man 0 rank the women $0,3,1,2$, best first. The matching that gives men $0,1,2,3$ the women $3,1,0,2$ is then stable, although before the change it was blocked by $(0,1)$ and $(0,2)$. The proof therefore has to compare gains and losses.

\subsection{Records and lower blockers}
Call a matching \emph{admissible} if no pair $(i,j)$ with $i\ne0$ blocks it; admissibility does not depend on man 0's list. For an admissible matching with man 0 at rank $x$ and a rank $t$, let $A_t$ and $A_t^+$ be the sets of men whose partners have rank at least $t$, respectively greater than $t$, and let $C_t$ and $C_t^+$ be the corresponding sets of women, each woman $j$ represented by the index $j\oplus t$. A pair of rank $t$ joins man $i$ and the woman of index $i$, so $|A_t^+|=|C_t^+|$ and $C_t=C_t^+\cup(A_t\setminus A_t^+)$.

\begin{lemma}\label{lem:surplus}
A matching is admissible if and only if $A_t^+\setminus\{0\}\subseteq C_t^+$ for every $t$. In that case either $C_t^+=A_t^+$, and we put $z_t=0$; or $0\in A_t^+$ and $C_t^+=(A_t^+\setminus\{0\})\cup\{z_t\}$ for a unique index $z_t\ne0$ that is not in $A_t$. Moreover $z_0=z_{n-1}=0$, and $z_t=0$ for $t\ge x$.
\end{lemma}
\begin{proof}
Man $i$ whose partner has rank greater than $t$ prefers the woman $i\oplus t$, of index $i$, whose rank with him is $t$. She prefers $i$ to her partner exactly when her partner's rank with her is below $t$ (women prefer larger values); rank $t$ itself would make $i$ her partner. So the pair does not block exactly when $i\in C_t^+$. Every pair $(i,j)$ arises in this way with $t=i\oplus j$, which proves the first statement. If $C_t^+\ne A_t^+$, equal sizes and $A_t^+\setminus\{0\}\subseteq C_t^+$ force $0\in A_t^+$ and one extra index $z_t\notin A_t^+$; it is not the index of a man of rank $t$ either, since that index already belongs to $C_t\setminus C_t^+$. At $t=0$ all men and all women have rank at least $0$, so $C_0=A_0$ and $z_0=0$; at $t=n-1$ both sets are empty. For $t\ge x$, $0\notin A_t^+$.
\end{proof}

A rank $y$ of man 0 is a \emph{record} of the changed list if it appears in the list before every larger rank; otherwise it is a \emph{nonrecord}. The identity list is the only list without nonrecords, and the rank $n-1$ is always a record. A rank $t<x$ with $z_t\ne0$ is a \emph{lower blocker} of the matching.

\begin{lemma}\label{lem:records}
Let man 0 change his list.
\begin{enumerate}[label=(\roman*)]
\item A matching is stable after the change if and only if it is admissible, man 0's rank $x$ is a record, and every lower blocker appears after $x$ in the changed list.
\item An originally stable matching remains stable if and only if it gives man 0 a record. A matching that is stable after the change but not before has a first lower blocker $a$; then $a\ge1$, $a+1$ is also a lower blocker, and $a$ and $a+1$ are nonrecords.
\item For every nonrecord $y$, the pair $(0,y)$ is in no stable matching after the change.
\end{enumerate}
\end{lemma}
\begin{proof}
Only pairs $(0,t)$ remain to be checked in an admissible matching. For $t>x$, $0\notin A_t^+$, so $z_t=0$, $0\notin C_t^+$, and woman $t$ (index 0) has rank below $t$, hence prefers man 0. For $t<x$, $0\in A_t^+$, and woman $t$ prefers man 0 exactly when $0\notin C_t^+$, that is, when $z_t\ne0$. So $(0,t)$ blocks after the change exactly when man 0 ranks $t$ above $x$ and either $t>x$ or $t$ is a lower blocker. This gives (i). An originally stable matching is admissible and has no lower blocker (man 0 originally prefers every $t<x$), so it stays stable exactly when $x$ is a record. A matching that is newly stable is admissible and has a lower blocker; let $a$ be the first. Then $a\ge1$ because $z_0=0$, and $z_a=z_{a-1}\oplus\delta_{a-1}=\delta_{a-1}$ by Lemma~\ref{lem:paths} below. The next value $z_{a+1}$ is $z_a$ or $z_a\oplus\delta_a$, and neither is zero because $\delta_a\ne\delta_{a-1}$; so $a+1<x$ is a lower blocker. Both appear after the record $x$ in the list and are smaller than $x$, so both are nonrecords. Part (iii) follows from (i), since man 0's rank in a stable matching is a record.
\end{proof}

So if $\nu_n(y)$ denotes the original frequency (Lemma~\ref{lem:freq}) and $G_n(a)$ the number of admissible matchings whose first lower blocker is $a$, the changed profile has at most
\begin{equation}\label{eq:netcount}
 I_n-\sum_{y\ \text{nonrecord}}\nu_n(y)+\sum_{a:\ a,\,a+1\ \text{nonrecords}}G_n(a)
\end{equation}
stable matchings. Theorem~\ref{thm:onelist} will follow from $G_n(a)\le\nu_n(a)$ for all $a$.

\subsection{Admissible matchings as paths}
\begin{lemma}[transitions]\label{lem:paths}
Admissible matchings correspond bijectively to sequences $A_0\supseteq A_1\supseteq\cdots\supseteq A_{n-1}$ with $A_0=X$, together with indices $z_0=0,z_1,\ldots,z_{n-1}=0$, such that for every $t<n-1$ the set $A_{t+1}=A_t^+$ satisfies the following, where pairs are the sets $\{i,i\oplus\delta_t\}$ and a pair is available if both members are in $A_t$:
\begin{enumerate}
\item if $z_t=z_{t+1}=0$, $A_{t+1}$ is a union of available pairs;
\item if $z_t=z_{t+1}\ne0$, then $z_t\ne\delta_t$, the set $A_{t+1}$ contains $0$ and $z_t\oplus\delta_t$ but not $\delta_t$, and is otherwise a union of available pairs;
\item if $z_t\ne z_{t+1}$, then $z_{t+1}=z_t\oplus\delta_t$, the set $A_{t+1}$ contains $0$ and no other member of the pairs of $0$ and of $z_t$, and is otherwise a union of available pairs.
\end{enumerate}
The men of $A_t\setminus A_{t+1}$ get rank $t$ and the men of $A_{n-1}$ rank $n-1$.
\end{lemma}
\begin{proof}
The women of rank greater than $t$ are the women of rank at least $t+1$; in the indexing of rank $t+1$ their indices are translated by $\delta_t$. If $0\in A_t^+$, Lemma~\ref{lem:surplus} gives
\[
  \{u\oplus\delta_t:\ u\in (A_t^+\setminus\{0\})\cup\{z_t\}\}=(A_t^+\setminus\{0\})\cup\{z_{t+1}\},
\]
where $z_t$ or $z_{t+1}$ may be $0$. If $0\notin A_t^+$, both are $0$ and the translation maps $A_t^+$ to itself, which is rule~1. In the first case put $T=(A_t^+\setminus\{0\})\cup\{z_t\}$. If $z_{t+1}=z_t$, the translation fixes $T$, so $T$ is a union of pairs; for $z_t=0$ this is rule~1, and for $z_t\ne0$ it gives $z_t\oplus\delta_t\in A_t^+$, $0\notin T$, hence $\delta_t\notin T$ and $z_t\ne\delta_t$, which is rule~2. If $z_{t+1}\ne z_t$, the translate of $T$ differs from $T$ exactly by removing $z_t$ and adding $z_{t+1}$; a translation by $\delta_t$ fixes or exchanges the members of each pair, so $z_{t+1}=z_t\oplus\delta_t\notin T$ and all other pairs lie inside or outside $T$. If $z_t=0$ the pair of $0$ contributes only $0$; if $z_t\ne0$, neither $z_t$ nor $z_{t+1}$ is in $A_t^+$, and $\delta_t\in T$ would give $0=\delta_t\oplus\delta_t\in T\oplus\delta_t$, that is $z_{t+1}=0$ and the pair of $0$ is the pair of $z_t$. This is rule~3. Conversely, given a sequence satisfying the rules, give each man of $A_t\setminus A_{t+1}$ the woman $i\oplus t$; by Lemma~\ref{lem:surplus} these women are among those of rank at least $t$ (for man 0 this needs $z_t=0$, which holds because rule~1 is the only rule that drops $0$), and the rules pass exactly the remaining women to the next rank. The matching determines the sequence and conversely.
\end{proof}

\subsection{Open matchings and the vacancy}
Call a matching \emph{open} if it is a stable matching of the market obtained by removing man 0 and one woman $w$, with the induced lists. We regard $w$ as unmatched and of rank above every actual rank. The argument of Lemma~\ref{lem:surplus} applies to the men $i\ne0$: if $A_t$ now denotes the set of men $i\ne0$ of rank at least $t$, the women of rank at least $t$ form $A_t\cup\{z_t\}$ for one index $z_t$, the \emph{vacancy}, with $z_0=0$ and $z_{n-1}=w\oplus(n-1)$. From one rank to the next the vacancy stays at $z_t$, and then the other member $z_t\oplus\delta_t$ of its pair is retained, or moves to $z_t\oplus\delta_t$, and then neither member of its pair is retained; every other pair is retained or dropped as a whole. This is the rule of Lemma~\ref{lem:paths} with man 0 removed and the vacancy never consumed. Let $R_n$ be the number of open matchings (over all $w$), $L_n$ and $K_n$ the numbers whose final vacancy lies in the lower and in the upper half of the labels, and $R_n(a)$ the number whose vacancy moves for the first time at the transition into rank $a\ge1$. The open matchings whose vacancy never moves number $D_n$: they are the original stable matchings that give man 0 his last partner, with that pair removed. Put $R_n(0)=0$. Exchanging the two sides and translating the two new sides by $w$ and $w\oplus(n-1)$ maps the open matchings for $w$ to open matchings and exchanges the two terminal halves, so $L_n=K_n=R_n/2$ for $n\ge2$. Call the admissible matchings \emph{closed}; their number is $P_n$.

\begin{lemma}[availability]\label{lem:avail}
Let $s$ be a power of two. In an aligned interval of $s$ consecutive ranks and an aligned cell of $s$ labels, if a man $i\ne0$ of the cell is still present at the last rank of the interval, then every woman index of the cell was available at its first rank.
\end{lemma}
\begin{proof}
For $s=1$ there is nothing to show, and for $s=2$ a man who survives a swap needs both indices of the pair. For $s=2u$ with $u\ge2$, by induction the survivor needs all women of his half of the cell at the start of the second half of the interval. These women come through the middle transition, which translates the two halves of the cell into each other; so immediately before it the other half retains all its women and at least $u-1$ men, and the survivor's own half retains at least $u-1$ men, since that many are available there after the transition. Applying the induction hypothesis to both halves in the first half of the interval proves the claim.
\end{proof}

\subsection{Three boundaries}
Let $n=2m=4h$ with $h\ge2$. Split the ranks into four aligned intervals of length $h$ and call the three transitions between them $B_1$ (into rank $h$), $B_2$ (into rank $m$) and $B_3$ (into rank $3h$). Call the four aligned cells of $h$ labels $A,B,C,D$, with $0\in A$ and high bits $00,01,11,10$. The translations at $B_1$ and $B_3$ (mask $2h-1$) pair $A$ with $B$ and $C$ with $D$; the translation at $B_2$ (mask $n-1$) pairs $A$ with $C$ and $B$ with $D$. Number the labels inside each cell by translation from $A$, so that paired labels agree; this is consistent because translations commute. Then the two middle intervals form two independent schedules of size $m$, one on $A\cup C$ and one on $B\cup D$, once their inputs and exits are fixed, and the transitions inside each cell are those of a schedule of size $h$. An ordinary path of size $s$ with exactly one forbidden input label has $D_s$ completions: this is the number of original stable matchings that give that man his first partner (Lemma~\ref{lem:freq}).

The vacancy can change halves only at $B_2$: a closed path, or an open path ending in the lower half, does not move it there, and an open path ending in the upper half must. A boundary is \emph{full} if every woman index is retained; a full $B_2$ forces the vacancy to stay at $0$, because every other index is occupied by an ordinary man. An \emph{ordinary crossing} at a boundary is a pair without the vacancy whose two members are both retained.

\emph{Central boundary without ordinary crossing.} A closed path then either has already consumed its vacancy (the boundary is empty) or carries a single stationary vacancy pair. In the latter case the lower leading half is an arbitrary open path of size $m$, the upper leading half must deliver the one specified partner, in $D_m$ ways, and the continuation is unique: the lone woman of the lower half meets man 0 at her only remaining rank (for closure), or continues (for an open path ending low). For an open path ending high the vacancy moves at $B_2$, no upper partner is needed, and the multiplier is $I_m$. A full $B_2$ requires full earlier boundaries with the vacancy at $0$, because no ordinary man can have been dropped; the two trailing halves are then independent. For an open path ending high there is one more case with all lower women retained and all ordinary lower men crossing but no upper man paired with $0$: the vacancy stays at $0$ until $B_2$, the upper leading half delivers all but one man at its last rank (which forces all of its inputs and transitions), the lower trailing half has the single forbidden input $0$ ($D_m$ ways), and the upper trailing half is an open path of size $m$; here the first move is at rank $m$.

\emph{Central boundary with an ordinary crossing.} If $T$ is the set of retained ordinary lower labels at $B_2$, the retained women on the two sides, identified by the translation, are $T,T$ (no vacancy), $T\cup\{z\},T\cup\{z\}$ (stationary vacancy) or $T\cup\{z\},T$ (moving vacancy); so neither half has full input to its trailing schedule. At $B_1$ the cells $C,D$ are fully retained, because an ordinary man surviving to $B_2$ needs this by Lemma~\ref{lem:avail}. For $A,B$: an ordinary survivor in $A$ needs full input to his cell in the second quarter, which forces every index of $B$ and then of $A$ to cross; a survivor in $B$ forces all women of $A$ to cross, hence all ordinary men of $A$ and the vacancy at $0$ to be retained, and their partners in $B$. So $B_1$ is full unless the vacancy moves from $A$ to $B$ at $B_1$, which leaves one missing ordinary label in $B$ and one missing woman index in $A$; even then all earlier transitions are full, because the cell $B$ must deliver at least $h-1$ of its $h$ labels at its last step. At $B_3$ there is no ordinary crossing, since it would need an ordinary survivor in each of the two preceding cells of that half, contradicting their incomplete input by Lemma~\ref{lem:avail}. So $B_3$ is empty or carries only the vacancy, with its partner if it stays, and the continuation after a nonempty $B_3$ is unique, subject to the vacancy returning to $0$ for closure.

\emph{Exceptional first boundary.} If the vacancy moves at $B_1$, its first move is at rank $h$. In the middle two intervals the cells $B,D$ form an open path of size $m$ (with the missing ordinary label translated to $0$), ending in $B$ for closure or a low end and in $D$ for a high end. In $A$ the first middle interval has every ordinary label except $0$ available and no vacancy, giving $D_h$ possibilities; $C$ has $I_h$. Neither cell crosses $B_2$, both are empty in the next interval, and at $B_3$ the vacancy moves to the opposite cell. The common multiplier is $I_hD_h=D_m$. For low open ends the $D_hR_h$ open paths of $B,D$ with no ordinary crossing at their midpoint were already counted with the stationary central pair, so the contribution to $L_n$ is $D_m(L_m-D_hR_h)$.

\emph{Full first boundary.} With $B_1$ full the first quarter is forced. If $B_3$ is empty, the middle strip consists of a closed path of size $m$ on $A,C$ and an ordinary path on $B,D$, minus the overlaps in which $B_2$ is empty or full. For a prescribed rank $b\ne h$ in the middle strip exactly one overlap is possible, consisting of an anomalous closed path in the corresponding quarter of $A$ and three ordinary paths of size $h$; a stationary central singleton can also occur in the middle count, which we allow when we only need upper bounds. If $B_3$ is nonempty, the path on $A,C$ is open, ending in $A$ for closure or a low end and in $C$ for a high end. A stationary vacancy at $B_3$ needs its partner from the ordinary path on $B,D$ ($D_m$ choices), a moving vacancy needs none ($I_m$ choices); for closure the vacancy cannot move, because it would end in $B$. For the exact low open count, the stationary case gives $D_m(L_m-I_hR_h)$, removing the full central boundary, and the moving case gives $I_mL_m-I_h^3R_h-I_h^2D_hR_h$, removing the full central boundary ($I_h^3R_h$) and the stationary central singleton ($D_hR_h$ on $A,C$ and $I_h^2$ on $B,D$).

\begin{lemma}[open count]\label{lem:open-count}
For $n=2m=4h$ with $h\ge2$,
\[
 R_n=(3I_m+4D_m)R_m-2\bigl(I_h^3+D_m(2I_h+D_h)\bigr)R_h .
\]
\end{lemma}
\begin{proof}
Adding the low-ending contributions found above (empty and full central boundary with stationary pair or full boundary, the exceptional first boundary, and the two cases of a full first boundary) gives
\[
 L_n=D_mR_m+I_mR_m+D_m(L_m-D_hR_h)+D_m(L_m-I_hR_h)+I_mL_m-I_h^3R_h-I_h^2D_hR_h .
\]
Use $2L_s=R_s$ and $D_m=I_hD_h$.
\end{proof}

With $R_2=2$ and $R_4=12$ the lemma gives $R_8=384$, $R_{16}=304{,}896$ and $R_{32}=168{,}260{,}997{,}120$; the program \code{window\_check.py} counts $R_4$, $R_8$ and $R_{16}$ directly from the definition of an open matching.

\subsection{Bounds for the first move and the first blocker}
Put $d_n=D_n/I_n$, $u_n=R_n/I_n$, $r_n(a)=R_n(a)/I_n$, $\rho_n=I_n/I_{n/2}^2$ and $\lambda=I_h^2/I_m=1/\rho_m$. By~\eqref{eq:recurrence}, $\rho_2=2$, $\rho_{2s}=3-2/\rho_s^2$, so $\rho_s$ increases to $1+\sqrt3$ and $\rho_s\ge\rho_{16}>2.7$ for $s\ge16$; also $d_{2s}=d_s/\rho_{2s}$.

\begin{lemma}\label{lem:open-small}
For every power of two $n\ge16$, $u_n<1.8$ and $r_n(a)\le0.15$ for all $a$.
\end{lemma}
\begin{proof}
At $n=16$, $u_{16}=304{,}896/195{,}472<1.56$, $d_{16}<0.028$ and the first-move counts in Appendix~\ref{app:window} give $r_{16}(a)\le0.15$. Let $n=2m\ge32$. Dividing Lemma~\ref{lem:open-count} by $I_n=\rho_nI_m^2$ and using $I_h^4=I_m^2/\rho_m^2$ gives
\[
 u_n-u_m=\frac{2}{\rho_n\rho_m^2}(u_m-u_h)+\frac{4d_mu_m}{\rho_n}-\frac{2D_mI_h(2I_h+D_h)u_h}{I_n},
\]
so, while $u_m\le2$, $(u_n-u_m)_+\le0.102\,(u_m-u_h)_++3d_m$, because $2/2.7^3<0.102$ and $8/2.7<3$. Since $d_m\le0.028\cdot2.7^{-j}$ at $m=2^j\cdot16$, the first $n$ with $u_n\ge1.8$, if any, would satisfy
\[
 u_n\le u_{16}+\frac{0.102(u_{16}-u_8)+3\cdot0.028/(1-1/2.7)}{1-0.102}<1.73,
\]
a contradiction. For the first move the case analysis above gives, with $j=a\bmod m$,
\begin{align}
 r_n(a)&\le\frac{1+d_m}{\rho_n}\,r_m(j) &&(0<a<h\ \text{or}\ 3h<a<n),\label{eq:outer-open}\\
 r_n(a)&\le\frac{1+d_m}{\rho_n}\bigl(r_m(j)+r_m(a-h)\bigr) &&(h<a<3h,\ a\ne m),\label{eq:inner-open}
\end{align}
and $\rho_nr_n(h)\le(1+d_m)r_m(h)+d_mu_m$, $\rho_nr_n(m)\le d_m+(1+d_m)r_m(h)+d_mu_m$, $\rho_nr_n(3h)\le r_m(h)+d_m$. Indeed, a central boundary without ordinary crossing contributes the multiplier $D_m$ or $I_m$ to the first open path, and starts the first move itself only when $a=m$; a full central boundary contributes $I_m$ times the second open path with shifted index; the exceptional first boundary has $a=h$; a free middle strip contributes at most $(I_m+D_m)$ times the open path at rank $a-h$, both terminal classes together; and a first move on the way out occurs at $a=3h$, with $D_m$ ordinary open paths on $A,C$ without a move and $I_m$ choices on $B,D$. Two delayed first moves are already counted: a stationary central singleton with no earlier move has full $B_1$ (its two leading paths must deliver $0$ and its partner) and its vacancy moves at $B_3$, so a first move at $m+1$ is counted in the middle-strip term $I_mR_m(1)$; a stationary singleton at $B_3$ with no earlier move needs full $B_2$, so a first move at $3h+1$ is counted in $I_mR_m(h+1)$. The two extra terms at $a=m$ are the lone moving central vacancy and the special moving case with all lower women retained. Since $(1+d_m)/\rho_n<0.381$, $d_m<0.028$ and $u_m<1.8$, all these bounds preserve $r_n(a)\le0.15$.
\end{proof}

To compare gains and losses put
\[
 E_n(a)=\frac{\nu_n(a)-G_n(a)}{D_n}.
\]
For original stable matchings the decomposition is exact: with $j=a\bmod m$ and $q=a\bmod h$,
\[
 \nu_n(a)=I_m\nu_m(j)+\mathbf1_{\{h\le a<3h\}}\bigl(I_m\nu_m(a-h)-I_h^3\nu_h(q)\bigr),
\]
from the empty or full central boundary and from the middle strip, in which the mixed central case forces $B_1$ full and $B_3$ empty, minus its one overlap with an empty or full central boundary. For a first lower blocker at $a$, the empty or full central boundary contributes at most $I_mG_m(j)$, a first move at $m$ cannot close, and for $h<a<3h$, $a\ne m$, the middle strip contributes at most $I_mG_m(a-h)-I_h^3G_h(q)$; at $a=h$ the ordinary middle-strip term of $\nu_n$ is $D_n(1-\lambda)$, and a closed middle strip cannot start with a blocker. The remaining gains come from three sources: a stationary central singleton contributes at most $D_mR_m(a)$ for $a<m$ and nothing otherwise; a stationary singleton at $B_3$ after a full $B_1$ contributes at most $D_mR_m(a-h)$ in the inner intervals (if the vacancy has not moved before, it gives man 0 rank $3h$ and no gain); and the exceptional first boundary contributes at most $D_mL_m$, only at $a=h$. Dividing by $D_n=I_mD_m$ gives
\begin{align}
 E_n(a)&\ge E_m(j)-r_m(j) &&(0<a<h),\label{eq:win-left}\\
 E_n(a)&\ge E_m(j) &&(3h\le a<n),\label{eq:win-right}\\
 E_n(h)&\ge E_m(h)+1-\lambda-r_m(h)-u_m/2,\label{eq:win-quarter}\\
 E_n(m)&=\nu_n(m)/D_n,\label{eq:win-middle}\\
 E_n(a)&\ge E_m(q)+E_m(h+q)-\lambda E_h(q)-r_m(q)-r_m(h+q) &&(h<a<3h,\ a\ne m).\label{eq:win-inner}
\end{align}
The program \code{window\_check.py} computes $\nu_n$, $G_n$, $P_n$, $R_n$ and $R_n(a)$ at $n=4,8,16$ directly from the definitions of admissible and open matchings and confirms Lemma~\ref{lem:open-count}, the identity $2P_n-I_n=R_n$, and all the inequalities \eqref{eq:outer-open}--\eqref{eq:win-inner} together with the three bounds at $a=h,m,3h$, at $n=8$ and $n=16$.

\begin{lemma}\label{lem:win-ind}
For every power of two $n\ge16$ and every rank $a$,
\[
 E_n(a)\ge 0.45+1.65\,r_n(a),\qquad E_n(a)\ge 0.70\,E_{n/2}(a\bmod(n/2)).
\]
\end{lemma}
\begin{proof}
At $n=16$ both inequalities are checked in exact arithmetic from the base tables (Appendix~\ref{app:window}). Let $n\ge32$ and assume both at $m$ and at $h$ when $h\ge16$, and the base values otherwise. We have $\lambda\le1/2.7$ and $(1+d_m)/\rho_n<0.381$.

\emph{First outer interval, $0<a<h$.} By~\eqref{eq:win-left}, $E_n(a)\ge0.45+0.65\,r_m(j)$, and by~\eqref{eq:outer-open} $1.65\,r_n(a)\le1.65\cdot0.381\,r_m(j)<0.65\,r_m(j)$. Also $E_m(j)-r_m(j)\ge0.7E_m(j)$ because $0.3(0.45+1.65r)\ge r$ for $r\le0.15$.

\emph{Last outer interval, $3h<a<n$.} Use~\eqref{eq:win-right} and~\eqref{eq:outer-open}.

\emph{The ranks $0,h,m,3h$.} $E_s(0)=1$ for every $s$ and $r_n(0)=0$. By~\eqref{eq:win-middle} and Lemma~\ref{lem:freq}, $E_s(s/2)\ge3/2$ for every $s\ge4$, which gives the claims at $a=m$ (the first-move bound above gives $r_n(m)<0.09$). At $a=3h$, $E_n(3h)\ge E_m(h)\ge3/2$ and $r_n(3h)<0.07$. At $a=h$,~\eqref{eq:win-quarter} gives $E_n(h)\ge E_m(h)-(1/2.7+0.15+0.9-1)>E_m(h)-0.421\ge1.07$, while $r_n(h)<0.08$; and $E_m(h)-0.421\ge0.7E_m(h)$ because $E_m(h)\ge1.5$.

\emph{Inner ranks, $h<a<3h$, $a\ne m$.} Here $q\ge1$. For $i\in\{q,h+q\}$ the second inequality at size $m$ gives $E_h(q)\le E_m(i)/0.7$, so
\[
 E_m(i)-\lambda E_h(q)\ge\Bigl(1-\frac{1}{2.7\cdot0.7}\Bigr)\bigl(0.45+1.65\,r_m(i)\bigr)\ge0.15+r_m(i),
\]
the last inequality being affine in $r_m(i)\in[0,0.15]$ and true at both ends. Inserting this for one $i$ in~\eqref{eq:win-inner} gives $E_n(a)\ge0.15+E_m(i')-r_m(i')\ge E_m(i')$ for the other $i'$, so $E_n(a)\ge\max(E_m(q),E_m(h+q))$. This gives the second inequality, since $j\in\{q,h+q\}$, and the first by~\eqref{eq:inner-open}, since $2\cdot0.381<1$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:onelist}}
\begin{corollary}[all maximizing changes]\label{cor:onemax}
Let $n\ge2$ be a power of two. Suppose the changed list of man 0 has $b>0$ nonrecords, forming $c$ maximal runs of consecutive ranks. Then the changed profile has at most
\[
 I_n-\bigl(c+0.45\,(b-c)\bigr)D_n
\]
stable matchings. Exactly the $n-1$ lists that move the first entry to a later position and keep the order of the other entries attain $I_n-D_n$, and each of them has exactly $n^2-2$ stable pairs.
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:win-ind} for $n\ge16$ and by the base values for $n=2,4,8$ (Appendix~\ref{app:window}), $\nu_n(a)-G_n(a)\ge0.45D_n$ for every $a\ge1$. In~\eqref{eq:netcount} a gain with first blocker $a$ requires $a+1$ to be a nonrecord, so the largest rank of each run carries no gain and costs its full frequency, at least $D_n$ by Lemma~\ref{lem:freq}; every other nonrecord $a$ costs at least $\nu_n(a)-G_n(a)\ge0.45D_n$. This gives the bound. Equality with $I_n-D_n$ forces $b=c=1$ and a single nonrecord of frequency $D_n$, that is, rank $0$ or $n-1$; the last rank is always a record, so the only nonrecord is $0$, which means that the ranks $1,\ldots,n-1$ appear in increasing order and $0$ is not first. For these lists no gain is possible and the loss is $\nu_n(0)=D_n$. The surviving stable matchings are the original ones in which the first swap of men $0$ and $1$ has taken place; the pairs $(0,0)$ and $(1,1)$ disappear, the matching just after this swap contains every other initial pair, and the matchings after each complete later round contain all pairs of higher rank.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:onelist}]
For man 0 this is Corollary~\ref{cor:onemax}, since $b\ge1$ for every nonidentity list. Every other person's list is reduced to this case by the symmetries at the beginning of the section.
\end{proof}

The program \code{onelist\_check.py} tests the corollary directly from the definition of stability for all 23 nonidentity lists of man 0 at order four and all 40,319 at order eight: the bound holds for every list, the maximum is $8$, respectively $248$, attained by exactly $3$, respectively $7$, lists of the stated form, each with $n^2-2$ stable pairs.

\subsection{Changes of many lists and recursive histories}\label{sec:manylists}
Theorem~\ref{thm:onelist} concerns a single list. This subsection states results at every power of two for changes of many lists and for a recursive class of histories; the proofs are in Appendices~\ref{app:toplists} and~\ref{app:recursive}. Theorems~\ref{thm:topbudget} and~\ref{thm:top8}, Lemmas~\ref{lem:split} and~\ref{lem:latin} and Corollary~\ref{cor:cellcounts} are stated for preference profiles and have no hypothesis on a history. Throughout, $n=2^k$, and changes are made in the XOR profile of Section~\ref{sec:xor}.

\textbf{Interchanging the first two entries:} On one side call the two labels $2i,2i+1$ an \emph{adjacent pair}; there are $n/2$ adjacent pairs on each side. If some lists have their first two entries interchanged, call an adjacent pair \emph{affected} if at least one of its two members has an interchanged list. A set of adjacent pairs is \emph{packed} if in every aligned dyadic interval of labels of size at least four, one of its two halves contains either no pair of the set or only pairs of the set. Put $\phi_2(0)=2$, $\phi_2(1)=1$, and for $n=2m\ge4$ and $0\le q\le m$, with $p=m/2$,
\[
 \phi_n(q)=I_n-I_m^2+\phi_m\bigl(\min(q,p)\bigr)\,\phi_m\bigl(\max(0,q-p)\bigr).
\]

\begin{theorem}[first-choice interchanges; proved by hand]\label{thm:topbudget}
Let $n\ge4$ be a power of two. In the XOR profile interchange the first two entries of any set of lists, on either side, and let $u$ and $v$ be the numbers of affected adjacent pairs on the men's and on the women's side.
\begin{enumerate}[label=(\alph*)]
\item The number of stable matchings is at most $\phi_n(u)+\phi_n(v)-I_n$, with equality if and only if both sets of affected pairs are packed.
\item If only $w=u+v$ is prescribed, the maximum is $\phi_n(\min(w,n/2))+\phi_n(\max(0,w-n/2))-I_n$; equality requires in addition that one side has $0$ or $n/2$ affected pairs.
\item If exactly $c$ lists are changed, $1\le c\le 2n$, the maximum is the value in (b) at $w=\lceil c/2\rceil$, attained only when both members of every affected pair are changed, except for one pair with a single change when $c$ is odd.
\end{enumerate}
Each maximum in (a) and (b) decreases strictly when one prescribed number increases by one. Every affected pair produces two missing pairs.
\end{theorem}

Theorem~\ref{thm:topbudget} gives the exact largest number of stable matchings when any set of lists on both sides interchange their first two entries, where Theorem~\ref{thm:many} gives only the bound $I_n-D_n$ for changes on one side. For instance, two affected pairs cost at least $\tfrac32D_n$, since $\phi_n(2)=I_n-\tfrac32D_n$ for $n\ge4$; at order eight the maxima for $c=0,1,\ldots,8$ changed lists are $268,248,248,238,238,224,224,217,217$.

\textbf{Splitting a market:} Let a market have $2m$ men and $2m$ women, and split each side into two classes of $m$, indexed by $0$ and $1$. Suppose every man prefers all women of his own class to all women of the other class, and every woman prefers all men of the other class to all men of her own class. Restricting the lists to a class of men and a class of women gives four \emph{cells}; call the two cells with equal classes \emph{leading} and the two others \emph{trailing}. Suppose that in each leading cell the women's first choices inside the cell are distinct, and in each trailing cell the men's first choices inside the cell are distinct. Let $\sigma(i)$ be the woman whose first choice in the leading cell of man $i$ is $i$, and $\tau(i)$ the first choice of $i$ in his trailing cell; $\sigma$ and $\tau$ are bijections, and $\pi=\sigma^{-1}\tau$ maps each class of men onto the other. Call a reduction as in Proposition~\ref{prop:cost} \emph{index preserving} if the number of selected events on the chain of each man equals the index of his partner among his stable partners, counted from $0$ for the best. The reduction constructed in the proof of Proposition~\ref{prop:cost} is index preserving.

\begin{lemma}[splitting; proved by hand]\label{lem:split}
In such a market the stable pairs are exactly the pairs that are stable in one of the four cells. If each cell has an index-preserving reduction, the word consisting of the words of the two leading cells, then one layer of $m$ disjoint swaps $\{i,\pi(i)\}$ ($i$ in class $0$), then the words of the two trailing cells, is the word of a genuine history and gives an index-preserving reduction of the whole market; its cost is $b(I)-2m$.
\end{lemma}

Lemma~\ref{lem:split} reduces such a market to its four cells. At order sixteen with classes of eight the reduction is a split history in the sense of Section~\ref{sec:split16}, so Theorem~\ref{thm:split16} gives at most $190{,}112$ stable matchings for every profile with a missing pair that satisfies the conditions above, with no condition on the lists inside the four cells. Theorem~\ref{thm:halves} removes the condition on the first choices at order sixteen. It also gives a test that uses only the partners visited along one maximal chain; on a visited pair put the bit $0$ if the two people have the same class and $1$ otherwise.

\begin{corollary}[visited partners; computer-assisted through Theorem~\ref{thm:halves}]\label{cor:bits}
Give each man and each woman of a profile on sixteen couples a class. Suppose some maximal chain of stable matchings gives a history in which the bits of every person's partners are nondecreasing in time, start at $0$ and end at $1$. Then the profile has at most $195{,}472$ stable matchings, and at most $190{,}112$ if some pair is missing; the same bounds hold for the number of ideals of any genuine history on sixteen men with this property, and the second for deficient histories.
\end{corollary}

The same completion on visited partners at order eight is in Abdul-Hadi (2026r). One can test the hypothesis by giving each initial couple a bit: the terminal permutation must join opposite bits, so it has only even cycles; one tries the alternating colourings of the cycles in all combinations that give eight couples of each bit, and checks monotonicity along every personal history.

\begin{lemma}[Latin arrays; proved by hand]\label{lem:latin}
Suppose the women's lists form a Latin array: for every rank $q$, every man is at rank $q$ in exactly one woman's list. Then all $n^2$ pairs are stable if and only if every man ranks the women by decreasing rank of himself in their lists (the woman who ranks him worst is his first choice). The same holds with the sides exchanged.
\end{lemma}

Lemma~\ref{lem:latin} is the step that shows that a cell of the next theorem in which some list changed has a missing pair.

\textbf{Permuting the first eight entries:} On each side call the sets $\{8c,\ldots,8c+7\}$ of labels \emph{eight-cells}.

\begin{theorem}[first eight entries; computer-assisted, \code{split16.cpp}]\label{thm:top8}
Let $n\ge16$ be a power of two. Starting from the XOR profile, let every man and every woman permute the first eight entries of his or her list independently, and keep all later entries. Every profile obtained in this way other than the XOR profile has a missing pair and at most $I_n-D_n$ stable matchings. The bound is attained.
\end{theorem}

Theorem~\ref{thm:top8} proves Conjecture~\ref{conj} for a family of $(8!)^{2n}$ labeled profiles that is defined by the preferences alone. The first eight entries of a list are the members of the person's own eight-cell (for a man) or of an eight-cell of the other half (for a woman), so they lie in the preferred half at every split; this is what the proof uses. Call an eight-cell \emph{changed} if one of its members changed the list. Let $\Theta_8(\varnothing)=268$, $\Theta_8(\{\ast\})=248$, and for $n=2m\ge16$ and a set $S$ of eight-cells of one side,
\[
 \Theta_n(S)=I_n-I_m^2+\Theta_m(S_0)\Theta_m(S_1),
\]
with $S_0,S_1$ the restrictions of $S$ to the two halves of the labels.

\begin{corollary}[changed cells; computer-assisted, \code{split16.cpp}]\label{cor:cellcounts}
In the family of Theorem~\ref{thm:top8} let $S$ and $S'$ be the sets of changed eight-cells of men and of women. The largest number of stable matchings with these sets is exactly
\[
 \Theta_n(S)+\Theta_n(S')-I_n .
\]
For prescribed numbers of changed cells on the two sides the maximum is attained exactly when each set is packed in the sense of Theorem~\ref{thm:topbudget}, with eight-cells as units; if only the total number is prescribed, one side must have no changed cell or only changed cells. Two or more changed cells cost at least $(2-\tfrac{20}{268})D_n$ stable matchings, and this is sharp.
\end{corollary}

Corollary~\ref{cor:cellcounts} gives the exact maximum for every pattern of changed cells; at order sixteen the maximum is $248^c268^{2-c}+248^{c'}268^{2-c'}+51{,}824$ for $c$ and $c'$ changed cells on the two sides (Appendix~\ref{app:toplists}).

\textbf{Four-person blocks:} Call the positions $4c,\ldots,4c+3$ of a list, counted from $0$, its \emph{aligned block} $c$. In the XOR profile the entries of the aligned block $c$ of man $i$ are the four women $j$ with $\lfloor j/4\rfloor=\lfloor i/4\rfloor\oplus c$, and similarly on the women's side. So permuting the entries inside aligned blocks gives a market in which every person of the XOR profile of order $n/4$ is replaced by a group of four people who keep the order between the groups of the other side and order the members of each such group in any way.

\begin{theorem}[four-person blocks; proved by hand]\label{thm:fourblocks}
Let $n\ge8$ be a power of two. Starting from the XOR profile, let every man and every woman permute the entries in each aligned block of four of his or her list, arbitrarily and independently. Every profile obtained in this way has at most $I_n$ stable matchings, and every family of its stable matchings that misses a pair has at most $I_n-D_n$ members. Both bounds are attained.
\end{theorem}

Like Theorem~\ref{thm:top8}, Theorem~\ref{thm:fourblocks} is a statement on the preferences alone; neither theorem contains the other. It is a special case of an exact formula for markets made of groups of four. Let $Q$ be a complete strict profile with $m$ men and $m$ women, and replace every person of $Q$ by a group of four people, each of whom ranks the groups of the other side as the person of $Q$ does and orders the four members of each of these groups arbitrarily (the \emph{internal orders}). For stable matchings $A,B$ of $Q$ write $A\le B$ if every man weakly prefers his partner in $A$. Let $\mathcal C$ be the set of pairs $A\le B$ of stable matchings of $Q$ such that
\begin{equation}\label{eq:groupcompat}
 \text{no man $i$ and woman $j$ of $Q$ satisfy both}\quad j\succ_iB(i)\quad\text{and}\quad i\succ_jA^{-1}(j).
\end{equation}
For $(A,B)\in\mathcal C$ let $p$ be the number of pairs common to $A$ and $B$, and let $a_1,\ldots,a_r$ be the numbers of men of the alternating cycles of the other pairs of $A$ and $B$. Put $C_a=2\cdot4^a+8\cdot2^a+4$,
\[
 W(Q)=\sum_{(A,B)\in\mathcal C}10^p\prod_{e=1}^rC_{a_e},
\]
and let $W_{ij}(Q)$ be the same sum over the pairs with $A(i)=B(i)=j$.

\begin{theorem}[exact maximum for four-person groups; proved by hand]\label{thm:fourexact}
For every complete strict profile $Q$, the largest number of stable matchings of the market of four-person groups over all internal orders is exactly $W(Q)$. For any internal orders, a family of stable matchings that misses a pair whose two people lie in the groups of the man $i$ and the woman $j$ of $Q$ has at most $W(Q)-W_{ij}(Q)/5$ members.
\end{theorem}

For example, if $Q$ has two stable matchings that differ by one cycle on all $a$ men and satisfy~\eqref{eq:groupcompat}, then $W(Q)=2\cdot10^a+C_a$; for $a=2$ this is $200+68=268$. The proofs are in Appendix~\ref{app:groups}. They compare the market with a history of the groups and give an event of an antichain with $a$ men the weight $x_a=1+C_a/10^a$, which is $1.68=268/100-1$ for a swap; the same weighting of the antichains of a history of groups, with weight $b_{i+1}/b_i^2-1$ for an event, is used by Abdul-Hadi (2026q) to bound the unrestricted count, and here it is combined with a discount for a missing pair.

To \emph{demote} an entry of a list means to remove it and reinsert it strictly later among the first eight entries, without changing the order of the others.

\begin{theorem}[rigidity; computer-assisted, \code{top\_rigidity.py}]\label{thm:firstrigidity}
In the family of Theorem~\ref{thm:top8}, for any prescribed sets of changed eight-cells the maximum of Corollary~\ref{cor:cellcounts} is attained exactly as follows: in each changed cell one adjacent pair is chosen, one or both of its members demote their first entry, and nothing else changes ($252$ choices per changed cell). Over the whole family the three largest counts are $I_n$, $I_n-D_n$ and $I_n-\frac32D_n$, attained by $1$, $63n$ and $5289n/2$ labeled profiles. The value $I_n-\frac32D_n$ occurs exactly when, on one side and with no other change, one of the following holds: (1) one person demotes the second entry; (2) in one aligned four-person cell, in each of its two adjacent pairs one or both members demote the first entry; (3) in one aligned four-person cell all four members demote the second entry.
\end{theorem}

Theorem~\ref{thm:firstrigidity} describes all profiles of the family of Theorem~\ref{thm:top8} that attain $I_n-D_n$ or the next value $I_n-\frac32D_n$ (proof in Appendix~\ref{app:toplists}).

\textbf{Recursive histories:} A \emph{recursive history} on $n=2^k\ge8$ men is defined as follows. For $n=8$ it is any genuine history on the eight men, called a \emph{block}. For $n=2m\ge16$ the men are split into two halves of $m$; the history consists of recursive histories $A$ and $B$ on the two halves, then a layer of $m$ disjoint swaps matching the two halves by an arbitrary bijection (the \emph{bridge}), then recursive histories $C$ and $D$ on the same two halves. The splits of $A,B,C,D$ and of all their parts, and all bridge bijections, are arbitrary and independent. Since every bridge exchanges the two sets of women held by the halves, a recursive history is genuine. It has full cost $n(n-1)$ if and only if every block has cost $56$. A block is an \emph{initial block} if it is reached from the whole history by taking leading parts ($A$ or $B$) only, and a \emph{final block} if it is reached by taking trailing parts ($C$ or $D$) only. A block has \emph{end-to-end reach} if, for any two of its men $i,j$, some event of $j$ lies below the last event of $i$ (in particular every man has an event). At $n=16$ a recursive history is a split history in the sense of Section~\ref{sec:split16} with genuine histories on eight men as its four parts.

\begin{theorem}[upper spectrum of recursive histories; computer-assisted, \code{split16.cpp}, \code{gram.cpp}, \code{discount.cpp}, \code{high.cpp}]\label{thm:recspectrum}
Let $P$ be a recursive history on $n=2^k\ge16$ men; if $n\ge32$, assume that every block that is neither initial nor final has end-to-end reach. If $J(P)>I_n-D_n$, then every block has cost $56$ and more than $248$ ideals, $P$ has full cost, and
\[
 J(P)\in\Bigl\{I_n,\ I_n-\tfrac7{10}D_n,\ I_n-\tfrac9{10}D_n\Bigr\}.
\]
All three values occur. The same holds for $s(I)$ for every profile $I$ that has a reduction as in Proposition~\ref{prop:cost} to such a history, and then all $n^2$ pairs are stable.
\end{theorem}

Theorem~\ref{thm:recspectrum} proves Conjecture~\ref{conj} for every profile with a reduction to a recursive history that satisfies the reach condition, and it shows that above $I_n-D_n$ such profiles have only the three counts that occur at order eight (Theorem~\ref{thm:spectrum8}), carried to every power of two. At $n=16$ the values are $195{,}472$, $191{,}720$ and $190{,}648$, and at $n=32$ they are $104{,}310{,}534{,}400$, $103{,}577{,}123{,}456$ and $103{,}367{,}577{,}472$. At $n=16$ the only structural assumption is the bridge layer: a profile at order sixteen with a reduction of this form cannot have between $190{,}113$ and $190{,}647$ stable matchings. By Lemma~\ref{lem:reach} in Appendix~\ref{app:recursive}, a block of cost at least $55$ has end-to-end reach, so for $n\ge32$ the reach condition restricts only blocks with at least two missing pairs that are neither initial nor final. The proof also gives $J(P)\le I_n$ for every such recursive history, and $J(P)\le I_n-D_n$ if some block has cost below $56$ (Theorem~\ref{thm:blocks}); for histories of full cost the bound $I_n$ is due to Abdul-Hadi (2026l). Nothing is claimed for histories without this recursive structure.

By Theorem~\ref{thm:equalitydeletion} in Appendix~\ref{app:recursive}, a recursive history with $I_n$ ideals has the event order of the XOR history, and one with deficient cost and $I_n-D_n$ ideals is the XOR order with one outer swap removed.

\textbf{Families close to an aligned family:} Let $n\ge8$ be a power of two. Call the family of ideal matchings of a genuine history on $n$ men whose event order is that of the XOR history (with any routing, for instance the family of stable matchings of the XOR profile) an \emph{aligned family} of order $n$, and the family obtained from it by deleting one initial or one terminal swap an \emph{outer deletion family}; it has $I_n-D_n$ members. The following results compare the stable family $\mathcal S$ of an arbitrary complete strict profile on the same people with such families. Their proofs are in Appendix~\ref{app:overlap}.

\begin{theorem}[overlap thresholds; proved by hand, base case checked by \code{overlap/overlap.py}]\label{thm:overlap}
Let $\mathcal A$ be an aligned family of order $n\ge8$ and $\mathcal F$ an outer deletion family of $\mathcal A$, and let $\mathcal S$ be the stable family of any complete strict profile on the same people.
\begin{enumerate}[label=(\alph*)]
\item If $|\mathcal S\cap\mathcal A|>I_n-D_n$, then $\mathcal S=\mathcal A$.
\item If $|\mathcal S\cap\mathcal F|>I_n-\frac32D_n$, then $\mathcal S\subseteq\mathcal F$ or $\mathcal S=\mathcal A$; in particular $\mathcal S\subseteq\mathcal F$ if the profile has a missing pair.
\end{enumerate}
Both thresholds are sharp: $\mathcal F$ meets $\mathcal A$ in $I_n-D_n$ matchings, and the deletion families of two initial swaps in one initial quartet meet in $I_n-\frac32D_n$ matchings.
\end{theorem}

\begin{theorem}[next count near an aligned family; proved by hand]\label{thm:nextcount}
Let $n=2m\ge8$ be a power of two, and let $\mathcal S$ be the stable family of a complete strict profile with a missing pair that shares more than $I_n-\frac32D_n$ matchings with an aligned family $\mathcal A$. Then $\mathcal S$ is contained in one outer deletion family $\mathcal F$ of $\mathcal A$, and either $\mathcal S=\mathcal F$ or $|\mathcal S|\le I_n-D_n-D_m^2$. The second bound is attained for every such $n$; at $n=16$ the two values are $190{,}112$ and $189{,}712$, and at $n=8$ they are $248$ and $244$.
\end{theorem}

Theorems~\ref{thm:overlap} and~\ref{thm:nextcount} say that near the Irving--Leather family the missing-pair conjecture holds with room to spare: a stable family that shares more than $I_n-\frac32D_n$ matchings with an aligned family and misses a pair is the outer deletion family or has at most $I_n-D_n-D_{n/2}^2$ members. At order sixteen the hypothesis can be replaced by an overlap with a market of the class of Theorem~\ref{thm:halves}. Say that a family of matchings is \emph{represented} by a profile if all its members are stable in it (the profile may have further stable matchings).

\begin{theorem}[overlap with opposite half orders; computer-assisted, \code{overlap/export.cpp}, \code{upper.cpp}, \code{overlap.py}, \code{beyond.cpp}, \code{exceptions.py}]\label{thm:near16}
Let $\mathcal S$ be the stable family of a complete strict profile on sixteen couples with a missing pair. Suppose that some $\mathcal T\subseteq\mathcal S$ with more than $187{,}432=I_{16}-\frac32D_{16}$ members is represented by a profile with opposite half orders as in Theorem~\ref{thm:halves}. Then $\mathcal S$ is contained in an outer deletion family of an aligned family ($190{,}112$ members) or in an exceptional family of $187{,}968$ members, the ideal family of a split history whose third layer from one end lacks one swap. In particular $|\mathcal S|\le190{,}112$, and if $|\mathcal S|>187{,}968$ only the first case occurs.
\end{theorem}

\begin{corollary}[computer-assisted]\label{cor:gap16}
Under the hypotheses of Theorem~\ref{thm:near16}, either $\mathcal S$ is an outer deletion family of an aligned family and has $190{,}112$ members, or $|\mathcal S|\le189{,}712$. Both counts occur.
\end{corollary}

It suffices for the hypothesis of Theorem~\ref{thm:near16} that some balanced colouring of each side has the opposite class orders when each list is restricted to the partners that occur in $\mathcal T$. The class of Theorem~\ref{thm:halves} also behaves well under passing to subfamilies.

\begin{theorem}[subfamilies; computer-assisted through Theorem~\ref{thm:halves}]\label{thm:subfamily}
Let $\mathcal T$ be a set of stable matchings of a complete strict profile on sixteen couples with opposite half orders. If some pair occurs in no member of $\mathcal T$, then $|\mathcal T|\le190{,}112$, even if that pair is stable in the profile; the bound is sharp. More generally, the bounds $195{,}472$, and $190{,}112$ if some pair occurs in no member, hold for every family of matchings that are stable in one complete strict profile, if for some balanced two-colouring of each side every man ranks his own class first and every woman the other class first on the pairs used by the family.
\end{theorem}

\subsection{Reflection, doubled words and holes}\label{sec:reflect}
This subsection states further results at every power of two $n=2^k$; the proofs are in Appendix~\ref{app:reflect}. Values (the levels of the abstract) are those of the XOR profile of Section~\ref{sec:xor}: the pair $(i,j)$ has value $i\oplus j$, man $i$ prefers smaller values and woman $j$ larger values.

\textbf{Full layers:} Consider words on $n=2^k$ wires made of layers, each a set of events with disjoint supports, in which every layer moves every wire. The \emph{length} of such a word is its number of positions, one more than the number of layers. The word satisfies the \emph{capacity inequality} if on every interval of positions the length is at most the size of each component (Section~\ref{sec:participation}); a genuine word does, since a man meets distinct women inside his component. Write $X_n(t)$ for the ideal count of the first $t$ positions of the XOR word on $n$ wires, and put
\[
 L_2=1,\qquad L_{2m}=L_m(2I_m-L_m).
\]

\begin{theorem}[full layers; proved by hand, arithmetic checked by \code{round\_check.py}]\label{thm:roundloss}
Let $P$ be a word with full layers on $n=2^k\ge2$ wires that satisfies the reach hypotheses of Section~\ref{sec:participation} and the capacity inequality, and let $t$ be its length. If $n/2\le t\le n$, then $J(P)\le X_n(t)$; if $t\le n/2$, then $J(P)\le I_{n/2}^2$. In particular $J(P)\le I_n-L_n$ if $t<n$. The bounds for $n/2\le t\le n$ are attained by prefixes of the XOR word.
\end{theorem}

Theorem~\ref{thm:roundloss} gives the exact largest count of such words at every length from $n/2$ to $n$; the values of $I_n-L_n$ begin $1$, $7$, $217$ and $170{,}737$. The interval method is that of Abdul-Hadi (2026j, 2026m), and Abdul-Hadi (2026n) treats full layers without the condition on component sizes; for layers of even cycles at sixteen couples Abdul-Hadi (2026f) obtains the bound $195{,}472$ at full length without a reach condition.

\textbf{Words on a cube:} Let the vertices of a binary cube of dimension $c$ index $2^c$ \emph{slots}, each containing $b$ labeled wires (men). A word of this kind has arbitrary events inside a slot, and every other event is an \emph{external operation} between two slots that differ in one coordinate, consisting of $b$ disjoint swaps that match the wires of the two slots by an arbitrary bijection. The \emph{record} of a slot lists its internal events (on local wire labels) and, for each external operation at it, only the coordinate used, in chronological order. For a record $R$ let $U(R)$ be the \emph{uniform word} in which every slot runs $R$, external operations become simultaneous rounds on all edges of the given direction, and all bijections are the identity.

\begin{theorem}[reflection on a cube; proved by hand]\label{thm:cubereflect}
For every word $P$ of this kind with slot records $R_1,\ldots,R_{2^c}$,
\[
 J(P)^{2^c}\le\prod_iJ(U(R_i)).
\]
\end{theorem}

The count of a word on a cube is at most the geometric mean of the counts of the uniform words of its slots; this is a finite form of the chessboard estimate from reflection positivity (Biskup, 2009).

\textbf{Words with a tree:} Let $P$ be any word on $n=2^k$ wires, with events of any size; genuineness is not needed. The wires may first be rerouted: at each event the continuations of its wires may be permuted arbitrarily, which changes neither the order of events nor the ideal count. Fix a balanced binary tree whose leaves are the wires, with the root at depth $0$. For a leaf $i$ and an event $E$ on its wire let $S_i(E)$ be the set of depths of those ancestors of $i$ at which $E$ meets both children; it is nonempty, and for a swap it is the depth of the lowest common ancestor. The \emph{record} of $i$ is the sequence of these sets along its wire, and its length $t_i$ is one more than the number of events on the wire. For a node $B$ at depth $c$ let $P_B$ be the word on the wires $B\times\{0,1\}^c$ in which every event $E$ of $P$ that meets $B$ becomes the events $(E\cap B)\times C$, where $C$ runs over the cosets in $\{0,1\}^c$ of the span of the coordinates $j<c$ such that $E$ meets both children of the ancestor of $B$ at depth $j$. At a leaf $B=\{i\}$ this is the word $U_i$ on the cube $\{0,1\}^k$ with one layer for each entry $S$ of the record, consisting of one event on each coset of the span of $S$. A record passes the \emph{record test} if
\[
 r+1\le2^{|S_1\cup\cdots\cup S_r|}\qquad\text{for every $r$ consecutive entries $S_1,\ldots,S_r$.}
\]

\begin{theorem}[reflection along a tree; proved by hand]\label{thm:treereflect}
For every word $P$, routing and tree as above and every depth $0\le c\le k$,
\[
 J(P)^{2^c}\le\prod_BJ(P_B),
\]
the product over the $2^c$ nodes $B$ at depth $c$; in particular $J(P)^n\le\prod_iJ(U_i)$. If every record passes the record test, then
\[
 \frac{J(P)}{I_n}\le\Bigl(\prod_i\min\Bigl\{\frac{t_i}n,\ 1-\frac{L_n}{I_n}\mathbf1_{t_i<n}\Bigr\}\Bigr)^{1/n};
\]
so $J(P)\le I_n$, and $J(P)\le I_n-D_n$ if at least five records have $t_i<n$, or at least four if $n\le128$.
\end{theorem}

Theorem~\ref{thm:treereflect} extends the cut of Theorem~\ref{thm:cubereflect} to arbitrary words and trees. For a history of Proposition~\ref{prop:cost} with the original routing on men, a record with $t_i<n$ belongs to a man who misses at least one stable partner, and the sum of the numbers $n-t_i$ is the number $h$ of missing pairs. If every man's walk through the cube, flipping the coordinates of his record, visits distinct vertices, the record test holds, and the theorem gives $J(P)\le I_n(\prod_it_i/n)^{1/n}\le I_n(1-h/n^2)$. At $n=16$ four men missing a stable partner, with records that pass the test, already force $J(P)\le I_{16}-D_{16}$.

\begin{corollary}[arbitrary bijections at tree depths; proved by hand]\label{cor:arbitrarylayers}
Let $P$ be a word of layers of swaps on $n=2^k$ wires with a balanced binary tree on the wires, in which every layer has a depth such that the layer consists of swaps joining the two children of every node at that depth, by any bijection, chosen independently at each node and layer. If every $r$ successive layers use at least $\lceil\log_2(r+1)\rceil$ different depths and $P$ has length $t$, then $J(P)\le X_n(t)$ if $t\ge n/2$; so $J(P)\le I_n$, and $J(P)\le I_n-L_n$ with fewer than $n-1$ layers. These bounds are attained by prefixes of the XOR word.
\end{corollary}

Abdul-Hadi (2026j) shows that every ordering of the translations gives at most $I_n$; Corollary~\ref{cor:arbitrarylayers} allows arbitrary bijections between children but counts depths of the tree, and neither statement contains the other.

\textbf{Doubled words:} Let $n=2m$. A \emph{doubled word} on $n$ wires has $m$ slots $s\in\{0,\ldots,m-1\}$ with wires $2s,2s+1$. It is obtained from the XOR word on the $m$ slots (rounds $t=0,\ldots,m-2$ with masks $\delta_t$) as follows: every swap of slots $s,s\oplus\delta_t$ becomes two disjoint swaps between their wires, by either of the two bijections, chosen independently; and at each of the $m$ \emph{positions} $p=0,\ldots,m-1$ (before round $0$, between rounds $p-1$ and $p$, after round $m-2$) each slot independently has or does not have the \emph{optional} swap of its two wires. With all optional swaps present and all bijections crossing, the doubled word is the XOR word on $n$ wires, since $\delta_{2t}=1$ and $\delta_{2t+1}=2\delta_t+1$.

\begin{theorem}[doubled words; computer-assisted through Theorem~\ref{thm:blocks}, with \code{reach8.py} and \code{doubled4.py}]\label{thm:doubled}
Every doubled word is genuine and has at most $I_n$ ideals. If at least one optional swap is absent, it has at most $I_n-D_n$ ideals. Both bounds are attained.
\end{theorem}

Every doubled word is the word of a genuine history, so Theorem~\ref{thm:doubled} proves Conjecture~\ref{conj} for every profile with a reduction as in Proposition~\ref{prop:cost} to a doubled word with an absent optional swap.

Theorems~\ref{oh-th:blank} and~\ref{oh-th:weighted} in Appendix~\ref{app:halves} extend Theorem~\ref{thm:doubled}: the projected word may be any genuine history on eight slots, the transfers may use arbitrary bijections, and the omitted internal swaps may form several components, each with at most ten (or eight) projected events, all swaps; under repeated doubling the bounds $I_n$ and $I_n-D_n$ hold at every order $n=8\cdot2^k$ (computer-assisted, \code{halves/gaps.cpp} and \code{weighted.cpp}).

For repeated doubling without any condition on the omissions, the restriction can be put on the starting word instead. A \emph{routing} of a history permutes the continuations at each event among its participating wires; it does not change the multiset of links between events, so it does not change the number of ideals. Give the routed wires a balanced binary tree and record, at each event on a wire, the set of depths at which the event meets both children of the node on the path to that wire. A genuine history on eight wires \emph{passes} if for some routing and some tree every interval of $a$ entries of a record involving $s$ distinct depths has $a+1\le2^s$ (the record test of Theorem~\ref{thm:treereflect}); the XOR history passes. A \emph{doubling} replaces each slot by two wires, transfers the partners of each participating slot of an event, as a pair, to the next slot of its cycle by an arbitrary bijection, and at each visit of a slot inserts one swap of the pair or none.

\begin{theorem}[iterated doubling with arbitrary omissions; proved by hand from Theorems~\ref{thm:treereflect}, \ref{thm:roundloss}, \ref{thm:doubled}, \ref{thm:spectrum8} and~\ref{thm:equalitydeletion}, with \code{halves/iterate.py} and \code{halves/tails.cpp}, and the weighted comparison in the proof of Theorem~\ref{oh-th:weighted}]\label{thm:iterate}
Start with a genuine history on eight wires that passes and double it any number of times, with arbitrary transfer bijections and arbitrary sets of omitted swaps at every scale. The final history on $n$ wires has $J\le I_n$, and $J\le I_n-D_n$ if it is deficient; both bounds are attained. If a swap is omitted strictly before the last doubling, then $J\le I_n-\frac54D_n$.
\end{theorem}

Theorem~\ref{thm:iterate} contains Theorem~\ref{thm:doubled} for $n\ge16$ as the case of one doubling of the XOR history with omissions only at the last step, and the whole iterated class that starts with the XOR history; for full schedules without omissions the bound $I_n$ in recursively split schedules is due to Abdul-Hadi (2026l). The proof is in Appendix~\ref{oh-sec:iterate}.

\textbf{Demotions on both sides:} After changes of any lists on both sides of the XOR profile call a pair \emph{marked} (demoted, in the words of the abstract) if one of its two members now ranks it below an entry that was originally worse for that member.

\begin{theorem}[separated marked values at common participants; computer-assisted through Theorem~\ref{thm:doubled}]\label{thm:spacing}
Change any lists of men and of women of the XOR profile on $n=2^k\ge2$ couples, and suppose that no two marked pairs that share a man or a woman have consecutive values. Then every marked pair is in no stable matching. If at least one list changes, the number of stable matchings is at most $I_n-D_n$, and an interchange of the first two entries of one list attains this bound. If there are no interior value $q$ and man $x$ such that the pairs of value $q$ of $x$ and of $x\oplus\delta_{q-1}\oplus\delta_q$ are both marked, the stable matchings are exactly the XOR stable matchings that avoid the marked pairs.
\end{theorem}

Theorem~\ref{thm:spacing} proves Conjecture~\ref{conj} for a family defined by the preferences alone that allows changes on both sides. Only marked pairs at a common man or woman are compared, so marks may sit at consecutive values on disjoint people, and even at every value: for example every man may interchange his entries of values $q$ and $q+1$ for any set of even values $q$, and every woman her entries of values $q$ and $q-1$ for any set of positive even values $q$, which already gives $2^{n(n-1)}$ profiles; at order four $606{,}050$ profiles satisfy the hypothesis although some marked values on disjoint people are consecutive, $45{,}000$ of them with marks at all four values. Theorem~\ref{thm:many} required changes on one side and separation four.

\textbf{Prescribed support with one side fixed:} Fix the men's complete strict lists, for any number $n$ of couples, and prescribe a set $S$ of pairs that are to be exactly the stable pairs; the pairs outside $S$ are \emph{holes}. The \emph{graph test} requires that every man have a pair in $S$, that giving every man his favourite partner in $S$ define a matching $P_0$, and that in the directed graph on the women with an arc from $j$ to $P_0(i)$ for every man $i$ who prefers $j$ to $P_0(i)$ (an \emph{applicant} at $j$) every woman can reach a woman without outgoing arcs. The \emph{walk test} starts at $P_0$; at each step every man who has a further partner in $S$ points to the current holder of his next partner in $S$ in his order of preference, and any directed cycle of pointers is executed by moving its men to the requested women; the test passes if all these walks are completed. Let $W$ be the word of executed cycles; each ideal of $W$ gives the matching reached by executing its cycles.

\begin{theorem}[prescribed support with one side fixed; proved by hand]\label{thm:supportfixed}
For the given men's lists a profile whose set of stable pairs is exactly $S$ exists if and only if both tests pass. In that case the stable matchings of every such profile are ideal matchings of $W$, and for one choice of the women's lists all ideal matchings of $W$ are stable; so the largest number of stable matchings is $J(W)$. The tests and this choice of lists take polynomial time.
\end{theorem}

Theorem~\ref{thm:supportfixed} reduces, for fixed men's lists, the largest number of stable matchings with a prescribed set of stable pairs to the ideal count of one word; Theorems~\ref{thm:holes3} and~\ref{thm:separatedholes} below compute $J(W)$ for the XOR men and special sets of holes. The maximum over the women's lists for fixed men's lists is also reduced to exchange paths, with lists realized by the reverse order of visits, by Abdul-Hadi (2026o).

\textbf{Holes opposite a fixed XOR side:} Let the men keep their XOR lists and let the women's lists be arbitrary. A \emph{hole} is a pair that lies in no stable matching.

\begin{theorem}[at most three holes; computer-assisted, \code{holes3.py}]\label{thm:holes3}
Let $n\ge2$. If the men have XOR lists and the set $H$ of holes satisfies $|H|\le3$, then the stable matchings are exactly the XOR stable matchings that avoid $H$. Consequently $1\le|H|\le3$ implies $s(I)\le I_n-D_n$, with equality exactly when $H$ consists of the two pairs of value $n-1$ of one adjacent pair of men $\{i,i\oplus1\}$; a hole of a value $0<q<n-1$ costs at least $\frac32D_n$ stable matchings, and this is sharp for $n\ge4$. The same holds with the two sides exchanged.
\end{theorem}

With one side fixed and at most three missing pairs, Theorem~\ref{thm:holes3} proves Conjecture~\ref{conj} and identifies the profiles that attain it.

\begin{theorem}[prescribed separated holes; proved by hand, using Theorem~\ref{thm:holes3}]\label{thm:separatedholes}
Let the men keep XOR lists. Prescribe a set $H$ of pairs with values in $\{1,\ldots,n-2\}$ such that distinct values used differ by at least two and, for each such value $q$ with $d=\delta_{q-1}$ and $e=\delta_q$, every coset of the span of $d,e$ contains at most two pairs of $H$ of value $q$, and two only if their men differ by $d$ or by $e$. Then the profiles whose set of holes is exactly $H$ are exactly those in which every woman keeps her other entries in their XOR order and places each pair of $H$ of value $q$ that contains her anywhere below her entry of value $q-1$. For all of them the stable matchings are the XOR stable matchings that avoid $H$.
\end{theorem}

Theorem~\ref{thm:separatedholes} describes, for prescribed separated holes, every profile with these holes and its stable matchings.

\begin{corollary}[one missing pair; computer-assisted through Theorem~\ref{thm:holes3}]\label{cor:onehole}
For $n\ge4$ there are exactly $n(n-1)(n-2)/2$ profiles in which the men have XOR lists and exactly one pair is missing. Their largest number of stable matchings is $I_n-\frac32D_n$.
\end{corollary}

With the men's lists fixed, a single missing pair always costs at least $\frac32D_n$ stable matchings, more than the two missing pairs of Proposition~\ref{prop:witness}.

\section{Histories of small width}\label{sec:width}
Let $P$ be the event order of a genuine history on $n$ men, $w$ its width (the largest size of an antichain), and $a_k$ its number of antichains with $k$ elements, so that $a_0=1$ and $J(P)=\sum_{k=0}^wa_k$. Incomparable events have disjoint supports, so $w\le n/2$. We use Lemma~\ref{lem:cap} in the form: an order-convex set of events supported on $x$ men has at most $\binom x2$ events, since every event costs at least two.

\begin{theorem}[counting by width]\label{thm:width}
For $0\le k\le w$,
\[
 a_k\le\binom wk\Bigl(\frac9{32}\Bigr)^k\binom{2n-1}{k}^{2},
 \qquad\text{hence}\qquad
 J(P)\le(1+z)^{4n-2}\Bigl(1+\frac9{32z^2}\Bigr)^w\quad\text{for every }z>0.
\]
\end{theorem}
\begin{proof}
By Dilworth's theorem fix a partition of $P$ into $w$ chains. Let $1\le k\le w$ and choose a marked antichain $(A,e)$ uniformly, with $|A|=k$ and $e\in A$. Put $B=A\setminus\{e\}$, let $C$ be the chain of $e$, let $L$ be the number of elements of $C$ incomparable with every element of $B$, and let $r$ be the position of $e$ among them, counted from the bottom. For $e\in A$ let
\[
 Q_e=\{f\in P:\ f\le e,\ f \text{ incomparable with every element of } A\setminus\{e\}\}.
\]
The set of elements incomparable with a fixed element is order-convex (as in the proof of Lemma~\ref{lem:tail}), so $Q_e$ is order-convex. For $e\ne e'$ in $A$ the sets $Q_e$ and $Q_{e'}$ are mutually incomparable: $f\le g$ with $f\in Q_e$, $g\in Q_{e'}$ would give $f\le e'$. So their supports are disjoint, and if $x_e$ is the number of men in the support of $Q_e$, then $\sum_{e\in A}x_e\le n$. The first $r$ of the $L$ elements lie in $Q_e$, so $r\le|Q_e|\le\binom{x_e}2$ and $x_e\ge\frac12+\sqrt{2r}$. Given $(B,C)$, $e$ is uniform among the $L$ eligible elements, so $r$ is uniform on $\{1,\ldots,L\}$, and $\frac1L\sum_{i\le L}\sqrt i\ge\frac23\sqrt L$. Averaging,
\[
 \frac nk\ge\mathbb E\,x_e\ge\frac12+\frac{2\sqrt2}{3}\,\mathbb E\sqrt L,\qquad
 \mathbb E(1/L)\ge(\mathbb E\sqrt L)^{-2}\ge\frac{8}{9(n/k-1/2)^2},
\]
the second by Jensen's inequality for $u\mapsto u^{-2}$. There are $ka_k$ marked antichains, and in the sum of $1/L$ over them each eligible pair $(B,C)$ contributes exactly one, since it has $L$ extensions. A $(k-1)$-element antichain misses exactly $w-k+1$ chains, so $ka_k\,\mathbb E(1/L)\le(w-k+1)a_{k-1}$, and
\[
 a_k\le\frac{w-k+1}{k}\cdot\frac{9}{32}\Bigl(\frac{2n-k}{k}\Bigr)^2a_{k-1}.
\]
Iterating from $a_0=1$ gives the first claim, because $\prod_{j\le k}(2n-j)/j=\binom{2n-1}k$. For the second, $\binom{2n-1}k\le(1+z)^{2n-1}z^{-k}$, and the binomial theorem sums $\binom wk(9/(32z^2))^k$.
\end{proof}

A second marking improves the constant. Designate two men in every event, once and for all; the events that designate a given man form a chain. Choose $(A,e)$ as before and then one of the two designated men $i$ of $e$ uniformly. Given $(B,i)$, let $L$ be the number of events designating $i$ that are incomparable with $B$, and $r$ the position of $e$ among them. The first $r$ of them lie in $Q_e$ and involve $i$; since $i$ never returns to a partner inside the convex block $Q_e$, $x_e\ge r+1$, so $n/k\ge(\mathbb EL+3)/2$. At least $2(k-1)$ men are in the support of $B$ and cannot be designated, so counting the pairs $(B,i)$ gives $2ka_k/(2n/k-3)\le2ka_k\mathbb E(1/L)\le(n-2k+2)a_{k-1}$.

\begin{lemma}[both markings]\label{lem:bothmarks}
For $0\le s\le k\le w$,
\[
 a_k\le\binom wk\Bigl(\frac9{32}\Bigr)^k\binom{2n-1}k^2\frac{(8/9)^s}{\binom ws},
 \qquad
 J(P)\le(1+z)^{4n-2}\Bigl[\frac{\sqrt{8/9}}2\Bigl(1+\frac9{32z^2}\Bigr)\Bigr]^w\quad(0<z\le\tfrac12).
\]
\end{lemma}
\begin{proof}
Use the second recurrence for the steps $1,\ldots,s$ and the first for the others. At step $j$ the ratio of the second factor to the first is
\[
 \frac{16j(n-2j+2)(2n-3j)}{9(w-j+1)(2n-j)^2}\le\frac89\cdot\frac{j}{w-j+1},
\]
because $n-2j+2\le n$ and $2n(2n-3j)\le(2n-j)^2$; the product over $j\le s$ is $(8/9)^s/\binom ws$. For the second claim put $\lambda=8/9$, $R=9/(32z^2)$, $F=\sqrt\lambda(1+R)/2$ and $p_k=\binom{2n-1}kz^k(1+z)^{-(2n-1)}$, a binomial point mass, so $\sum_kp_k\le1$ and $\binom{2n-1}k^2=(1+z)^{4n-2}z^{-2k}p_k^2$. It suffices to show $p_k\binom wkR^k\lambda^s/\binom ws\le F^w$ with $s=\min(k,\lceil w/2\rceil)$. For $k\le w/2$ the left side is at most $(\lambda R)^k\le(\lambda R)^{w/2}\le F^w$, because $\lambda R\ge1$ for $z\le1/2$ and $2\sqrt R\le1+R$. For $k>w/2$, $p_k\le\binom{2k}k4^{-k}\le\binom w{\lceil w/2\rceil}2^{-w}$: the largest point mass at $k$ over all success probabilities is attained at probability $k/N$ and does not increase with the number $N\ge2k$ of trials, since its ratio from $N$ to $N+1$ is $(1+1/(N-k))^{N-k}/(1+1/N)^N\le1$; and the largest point mass of a fair binomial distribution does not increase when a trial is added, since each new mass is the average of two old ones. Then use $\binom wkR^k\le(1+R)^w$ and $\lambda^s\le\lambda^{w/2}$.
\end{proof}

\begin{corollary}[width at most $n/6$]\label{cor:width}
Let $n\ge4$ be a power of two. Every genuine history on $n$ men of width at most $n/6$ has fewer than $I_n-D_n$ ideals. Hence a profile with a missing pair and at least $I_n-D_n$ stable matchings has, in every history given by Proposition~\ref{prop:cost}, an antichain of more than $n/6$ events.
\end{corollary}
\begin{proof}
Write $W_m=I_m-D_m$. For powers of two $m\le n$, $W_n\ge W_m^{n/m}$: the first $m-1$ rounds of the XOR history of size $n$ consist of $n/m$ independent copies of the history of size $m$; deleting the last swap of each copy leaves a set of events that is an ideal of the XOR history with its last swap deleted, and its own ideals number $W_m^{n/m}$. Take $z=1/11$ in Lemma~\ref{lem:bothmarks}: $F^2=1121^2/4608$ and $J(P)\le(12/11)^{4n-2}F^{w}$. For $n\ge128$ and $w\le n/6$ this is below $\bigl((12/11)^4F^{1/6}\bigr)^n<W_{128}^{n/128}\le W_n$; for $n=32,64$ integrality gives $w/n\le5/32$ and $(12/11)^4F^{5/32}<W_{32}^{1/32}$ with $W_{32}=103{,}262{,}804{,}480$. These inequalities are checked in exact arithmetic by \code{width\_check.py}, after raising them to integer powers. For $n=16$ the width is at most two, there are at most 120 events, and two chains give at most $61^2<190{,}112$ ideals; at $n=8$ a chain has at most 29 ideals, and at $n=4$ the history is empty.
\end{proof}

Taking $z=w/(2n)$ in Theorem~\ref{thm:width} gives $J(P)\le e^{2w}(1+\frac98(n/w)^2)^w$, so $\log J(P)\le2w\log(n/w)+O(w)$; in particular $\log J(P)=o(n)$ when $w=o(n)$. A history with a large number of ideals must therefore have linear width.

\section{Order sixteen}\label{sec:sixteen}
At fifteen and sixteen couples a finite computation gives upper bounds that hold without any hypothesis on the profile.

\begin{theorem}[computer-assisted]\label{thm:sixteen}
Every complete strict profile with sixteen men and sixteen women has at most $445{,}299$ stable matchings, and every complete strict profile with fifteen men and fifteen women has at most $189{,}234$. For $9\le n\le14$, every complete strict profile with $n$ men and $n$ women has at most the number of stable matchings given in Table~\ref{tab:upper}.
\end{theorem}

The proof is given in Appendix~\ref{app:upper}. It applies to the history of Proposition~\ref{prop:cost} and writes the number of ideals as $1+m+a_2+a_3+\sum_{k\ge4}a_k$, where $m$ is the number of events and $a_k$ the number of antichains with $k$ events. The numbers $a_2$ and $a_3$ are bounded by counting, for windows of consecutive events of one man, the events that are incomparable with the whole window; at sixteen couples with at least $117$ events the ranks of the events give smaller bounds. The sum $\sum_{k\ge4}a_k$ is bounded by a fixed multiple of $a_3$ through integer charges that are passed from each antichain to the larger antichains containing it; the charges are checked by a program on every small history that can occur next to an antichain of three or more events. At sixteen couples the bound also contains a multiple of the number of antichains of eight events, which is bounded through the order of the steps by which these antichains change; a separate count treats histories in which every event lies in such an antichain, and two further certificates use the men left unused next to an antichain.

{\sloppy The programs are \code{sixteen/bounds/strengthen.py} (with \code{active.py}), \code{sixteen/complete/check.py}, \code{eightcuts/verify\_density.cpp}, \code{verify\_general.cpp}, \code{verify\_swaps.cpp}, \code{verify\_exact.cpp}, \code{verify\_phi.cpp} with \code{fibers.py}, \code{sixteen/rooted}, \code{sixteen/windows/check.py}, \code{sixteen/triples/verify.py}, \code{eightcuts/gates.py}, \code{eightcuts/bound.py}, \code{eightcuts/combine.py} and the programs in the folder \code{covered} for sixteen couples, and \code{fifteen/verify\_fifteen.cpp} and \code{fifteen/bounds/counts.py} for $n\le15$.\par}

\begin{table}[ht]
\centering\small
\caption{Upper bounds of Theorem~\ref{thm:sixteen} and the best public lower bounds known to us (sources in the note below the table; a dash means that no value is given).}\label{tab:upper}
\begin{tabular}{@{}rrrl@{}}
\toprule
$n$ & upper bound for $M_n$ & lower bound for $M_n$ & source of the lower bound\\
\midrule
9 & 817 & 420 & Atashbar (2026a)\\
10 & 2{,}391 & 1{,}008 & V3R1T4S, pull 1288\\
11 & 5{,}402 & 1{,}883 & V3R1T4S, pull 1500\\
12 & 14{,}432 & -- & \\
13 & 30{,}295 & 9{,}836 & V3R1T4S, pull 190\\
14 & 86{,}901 & 24{,}992 & V3R1T4S, pull 156\\
15 & 189{,}234 & 30{,}362 & V3R1T4S, pull 151\\
16 & 445{,}299 & 195{,}472 & Irving and Leather (1986)\\
\bottomrule
\end{tabular}
\end{table}

\emph{Note to Table~\ref{tab:upper}.} The lower bounds at ten, eleven, thirteen, fourteen and fifteen couples are the numbers of stable matchings of preference lists given in pull requests to the public GitHub repository elder-plinius/V3R1T4S: pull 1288 by the account greedy-dog (opened 29 November 2026, head commit 64be163; open and not reviewed there) at ten couples; pull 1500 by greedy-dog (opened 15 December 2026, head commit 4a6c364; open and not reviewed there) at eleven; pull 190 by r-nikhil (merged 17 November 2026, commit ae601d1) at thirteen; pull 156 by r-nikhil (15 October 2026, head commit c15384f; closed without merging, the maintainer confirming the count and describing the instance as a composition of Jo's instance at order seven with Knuth's instance at order two) at fourteen; and pull 151 by r-nikhil (merged 15 October 2026, commit 4522db9) at fifteen. These five numbers were recounted here from the published lists (program \code{count\_stable.py}). The count $1{,}008$ at ten couples, with the same numbers of rotations ($43$) and stable pairs ($96$), is also given in the Lean file \code{proofs/oeis-a357271.lean} of the repository lefttosolve2/open-math-agents (4 December 2026). At twelve couples A357271 (Eilers, 2022) lists further lower bounds; no value is given here for that order.

The \emph{graph of stable pairs} of a profile has the $2n$ people as vertices and the stable pairs as edges (Eppstein, 2021, studies which graphs arise in this way). A man and a woman form a \emph{fixed couple} if they are partners in every stable matching; equivalently, one of them has only one stable partner.

\begin{corollary}[computer-assisted]\label{cor:disconnected}
Let $I$ be a complete strict profile with sixteen men and sixteen women whose graph of stable pairs is not connected. Then $s(I)\le189{,}234$. If in addition $I$ has no fixed couple, then $s(I)\le173{,}802$.
\end{corollary}

So a profile on sixteen couples with more than $189{,}234$ stable matchings has a connected graph of stable pairs. The proof (Appendix~\ref{u-sec:assembly}) restricts the stable matchings to two groups of components and multiplies the bounds for the two smaller orders; it uses the bounds of Theorem~\ref{thm:sixteen} for $9\le n\le15$ and the bounds for $n\le8$ proved in the same appendix.

Together with Proposition~\ref{prop:witness} and the Irving--Leather profile, Theorem~\ref{thm:sixteen} gives
\[
 190{,}112\le H_{16}\le M_{16}\le445{,}299,\qquad 195{,}472\le M_{16}.
\]
Version~1.6 of this paper had $M_{16}\le450{,}681$; the improvement comes from a fourth certificate for the antichains of four or more events (Proposition~\ref{w8-prop:retained}) and from triple caps that follow the lines of the men and of the women at once (Lemma~\ref{u-lem:triples21}). Both are computer-assisted, and both use machinery of Appendix~\ref{app:upper} that is described there but not proved line by line: the enumeration with the signed singleton and group transfers of Proposition~\ref{w8-prop:charges}, as used for the third certificate of Proposition~\ref{w8-prop:retained}, and the row families of Lemma~\ref{u-lem:windows} together with the random choice of the sides of the lines in Lemma~\ref{u-lem:triples21}. The author's unpublished draft \emph{Stable matchings at sixteen couples} (Atashbar, 2026c), version~21 (17 December 2026), obtains the smaller bound $M_{16}\le442{,}016$ by a longer route through bounds on the number of antichains of eight events that this paper does not contain; we have not checked that route here.
Abdul-Hadi's earlier bound is $M_{16}\le1{,}032{,}648$ (Abdul-Hadi, 2026e, Section~6).

For histories of small width the same objects give more. Here the number of events of a history of Proposition~\ref{prop:cost} is the number of rotations of the profile: each step of a maximal chain of stable matchings moves the partners of the men along a single cycle, called a rotation, so it gives one event, and every rotation occurs exactly once along every maximal chain (Irving and Leather, 1986; Gusfield and Irving, 1989).

\begin{theorem}[computer-assisted]\label{thm:widthsix}
Let a complete strict profile on sixteen couples have a history of Proposition~\ref{prop:cost} whose order has width at most six. Then it has at most $262{,}727$ stable matchings, and at most $194{,}644$ if this history has at most $95$ events. Consequently a profile of this kind with at least $195{,}472$ stable matchings has at least $96$ rotations.
\end{theorem}

\begin{theorem}[computer-assisted]\label{thm:widthseven}
Let a complete strict profile on sixteen couples have a history of Proposition~\ref{prop:cost} whose order has width exactly seven. Then it has at most $376{,}413$ stable matchings, and at most $194{,}993$ if this history has at most $74$ events. Consequently a profile of this kind with at least $195{,}472$ stable matchings has at least $75$ rotations; if it has exactly $75$ rotations, at least $1{,}555$ pairs of events of the history lie in antichains of seven events, and at least $61$ events lie in such antichains.
\end{theorem}

\begin{theorem}[computer-assisted]\label{thm:widtheight}
Let a complete strict profile on sixteen couples have a history of Proposition~\ref{prop:cost} whose order has width eight. If this history has at most $64$ events, the profile has at most $191{,}003$ stable matchings. Consequently a profile of this kind with at least $195{,}472$ stable matchings has at least $65$ rotations; if it has exactly $65$ rotations, the history has at least $868$ antichains of eight events, and at least $64$ of its events lie in such antichains.
\end{theorem}

\begin{corollary}[computer-assisted]\label{cor:rotations16}
A complete strict profile on sixteen couples with at least $195{,}472$ stable matchings has at least $65$ rotations.
\end{corollary}

\begin{proof}
Incomparable events have disjoint supports with at least two men each, so the history of Proposition~\ref{prop:cost} has width at most eight; apply Theorems~\ref{thm:widthsix}, \ref{thm:widthseven} and~\ref{thm:widtheight}.
\end{proof}

The proofs are in Appendices~\ref{u-sec:widthsix}, \ref{u-sec:widthseven} and~\ref{u-sec:widtheight}. At widths six and seven they use charges of the kind used for Theorem~\ref{thm:sixteen}, with certificates for these widths, add credits for the antichains contained in an antichain of six, respectively seven, events, and price these credits through the changes between such antichains (programs in the folders \code{sixcuts} and \code{sevencuts}); at width six they also compare the antichains of four and of three events that lie in no antichain of six events. At width eight the bound of Theorem~\ref{thm:sixteen} is evaluated with the number of events (programs in the folder \code{eightcuts}). Only the order of the history is used. The number of antichains of six events does not by itself decide the bound: two genuine histories of width six with $118$ and $120$ swaps have $5{,}525$ and $4{,}587$ antichains of six events but only $77{,}120$ and $64{,}624$ ideals, which are the numbers of stable matchings of the profiles given with them in the folder \code{sixcuts/examples} (program \code{verify.py} there).

\textbf{The numbers of antichains:} The following identity holds at every order. Put $P=1+3x$, $Q_j=1$ for $j\le0$, $Q_1=1+x$, $Q_2=1+2x$, $Q_3=P$, $Q_4=1+4x+2x^2$, $Q_5=1+5x+5x^2$ and $Q_j=PQ_{j-3}$ for $j\ge6$.

\begin{theorem}[antichain expansion; proved by hand]\label{thm:expansion}
Let a genuine history on $n$ men be given, let $\prec$ be any partial order on its events that extends the event order (for instance the rotation order of a profile), and let $v_k$ be the number of antichains of $\prec$ with $k$ events. Put $r=\lfloor n/2\rfloor$ and $d=3r-n$. There are unique nonnegative integers $g_0,\ldots,g_r$ with
\[
 \sum_{k=0}^rv_kx^{r-k}=\sum_{i=0}^rg_ix^iQ_{d-3i}(x).
\]
In particular at $n=16$, $v_7\ge8v_8$, $v_6\ge5v_7-20v_8$ and $v_5\ge2v_6-5v_7+15v_8$.
\end{theorem}

The first inequality is an equality for the Irving--Leather history ($v_8=1{,}713$, $v_7=13{,}704$). The proof (Appendix~\ref{app:expansion}) groups the ideals by their maximal events: with the ideal below the maximal events fixed, the possible sets of maximal events are the independent sets of a hypergraph in which every vertex lies in at most two edges, and the independence polynomials of such hypergraphs are nonnegative combinations of the polynomials $x^iQ_{f-3i}$. The same grouping gives the signed inequality behind the fourth certificate of Proposition~\ref{w8-prop:retained}.

\textbf{Separation by full layers:} Write a genuine history on sixteen men as a concatenation $LCR$ of three consecutive parts, and let $P_X(y)=\sum_kv_k(X)y^k$ be the antichain polynomial of the event order of a part $X$ (with its induced order). A \emph{full layer} is a block of consecutive disjoint events whose cycles cover all sixteen men; a \emph{covering block} is a block of consecutive events in which every man changes partner at least once. Put $D(y)=P_{LCR}(y)-P_{LC}(y)-P_{CR}(y)+P_C(y)$, which counts the antichains that meet both $L$ and $R$.

\begin{theorem}[separation; proved by hand, finite checks \code{separation/check20.py} and \code{separation/check.py}]\label{thm:separation}
Let $LCR$ be a genuine history on sixteen men.
\begin{enumerate}[label=(\alph*)]
\item If $C$ contains ten disjoint full layers (other events may lie between them), every event of $L$ precedes every event of $R$, so that $J(LCR)=J(LC)+J(CR)-J(C)$ and $v_k(LCR)=v_k(LC)+v_k(CR)-v_k(C)$ for every $k$. Nine full layers suffice if the first three or the last three of them consist of swaps. Both thresholds are sharp, the first even when all cycles have even length.
\item If $C$ contains nine disjoint full layers, at most one pair of an event of $L$ and an event of $R$ is incomparable, and $0\le D(y)\le y^2(1+y)^2$ coefficientwise; if $C$ consists of these nine layers only, $D(y)\in\{0,y^2\}$. Both upper bounds are attained.
\item If $C$ contains eleven disjoint covering blocks, every event of $L$ precedes every event of $R$; with ten covering blocks there is at most one incomparable pair and $D(y)\in\{0,y^2\}$, and ten covering blocks of swaps separate. The thresholds eleven, even with even cycles only, and ten for swaps are sharp.
\end{enumerate}
\end{theorem}

The proof is in Appendix~\ref{app:separation}. It follows the people reached from an event $e$ of $L$ through the layers: after the $i$th layer they fill at least $|e|+\sum_{j\le i}r_j+\sum_{j>i}(2r_i-r_j)_+$ cells of their $r_i\times r_i$ square of partners, where $r_j$ is the number of men reached by layer $j$, and the reach sets from $e$ and from an incomparable event of $R$ are disjoint. A finite test over the possible vectors $(r_j)$ leaves nothing at ten layers and one vector at nine. The bounds also hold for any order that extends the event order (for instance the rotation order) if the orders of the parts are the induced ones; the sharpness examples concern the event order.

\textbf{Further computer-assisted results at sixteen couples:} The author's unpublished drafts \emph{Stable matchings at sixteen couples} (Atashbar, 2026c; versions 16 to 21, December 2026) contain further computer-assisted results on genuine histories at sixteen couples, under structural hypotheses. They are not proved in this paper and none of its proofs uses them; we list them with their hypotheses in short. (i) Full cuts: every genuine history on sixteen men has at most $1{,}713$ antichains of eight events; the two largest values are $1{,}713$ and $1{,}663$, each forcing the whole vector of antichain counts, $56$ direct binary gates and a balanced split (so a profile with more than $195{,}472$ stable matchings has at most $1{,}662$); this rests on bounds for gates of any arity of the earlier drafts. (ii) Histories made only of full layers, with any cycles and incidences, have at most $233{,}078$ ideals, at most $209{,}165$ with at most fourteen layers and at most $191{,}720$ with at most thirteen; a swap history with thirteen consecutive full layers anywhere has at most $195{,}472$ ideals, and more than $195{,}442$ forces a balanced split; full layers of even cycles followed at one end by two partial layers, the first of swaps and the second of any cycles, force a balanced split above $191{,}376$; and without a balanced split, a core of full layers of even cycles between two arbitrary outer layers gives at most $187{,}352$, and adjacent odd layers under spacing conditions at most $187{,}957$. (iii) Two arbitrary middle histories on the two groups of eight men, with layers of transfers between the groups at both ends and every earlier transfer before every later one, give at most $195{,}472$ ideals and, without a balanced split and alignment, at most $191{,}720$; mixed crossings around two such groups give at most $191{,}699$ if some event precedes the crossings. (iv) One-way crossings: if each woman changes group at most once and every event involving both groups moves all its women across, then a local condition on the markers of the crossings gives at most $195{,}472$ ideals, more than $191{,}717$ forces a balanced split, and comparable markers on both sides give at most $191{,}443$; further local tests with ordered markers (a bound $191{,}132$ on a local sum of squares) give the same conclusions. (v) Deleting cross swaps of a split, so that each side is still a history without returns, with at most one deleted swap in each gap of a line and at most three interior incidences on each side, leaves at most $188{,}553$ ideals, and filling omitted swaps simultaneously into a doubled history strictly increases the number of ideals when each component of the omitted swaps is a chain, a tree, small, or an ordinal sum of antichains.

\textbf{Width five and few swaps:} Two further restrictions concern any profile on sixteen couples with a missing pair.

\begin{theorem}[width five; proved by hand, finite checks computer-assisted, \code{widthfive/four.py}, \code{score8.cpp}, \code{score12.py}]\label{thm:widthfive}
Every genuine history on sixteen men whose largest antichain has at most five events has at most $189{,}900$ ideals, and at most $188{,}163$ if it has at most $119$ events.
\end{theorem}

\begin{theorem}[few swaps; computer-assisted, \code{swaps/check.py}, \code{local\_score.cpp}]\label{thm:fewswaps}
Every genuine history on sixteen men with at most thirteen swaps, the other events being rotations of at least three men, has at most $189{,}426$ ideals.
\end{theorem}

Both bounds are below $I_{16}-D_{16}=190{,}112$; for Theorem~\ref{thm:widthfive} the bound for at most $119$ events is not needed for this.

\begin{corollary}[necessary conditions at sixteen couples; computer-assisted]\label{cor:necessary16}
Let a complete strict profile on sixteen couples have a missing pair and more than $190{,}112$ stable matchings. Then it has at least $159$ stable pairs, every history of Proposition~\ref{prop:cost} of the profile has width at least six and at least fourteen swaps, and the profile is not obtained from the XOR profile by permuting entries inside aligned blocks of four (Theorem~\ref{thm:fourblocks}).
\end{corollary}
\begin{proof}
With at most $158$ stable pairs Corollary~\ref{g-cor:few} gives at most $188{,}143$ stable matchings (\code{bound/few16.py}). The number of stable matchings is at most the number of ideals of a history of Proposition~\ref{prop:cost}, so Theorems~\ref{thm:widthfive} and~\ref{thm:fewswaps} give the next two conditions, and Theorem~\ref{thm:fourblocks} the last.
\end{proof}

The proofs of Theorems~\ref{thm:widthfive} and~\ref{thm:fewswaps} are in Appendix~\ref{app:widthfive}. These are necessary conditions only; they do not bound the number of stable matchings of a profile with a missing pair in general.

The gap between $190{,}112$ and $445{,}299$ is wide, and for the missing-pair bound we can close it only for restricted classes of histories. In each case below the hypothesis is on a history of Proposition~\ref{prop:cost}; a missing pair lowers its cost $b(I)-16$ to at most $255-16=239$, below the cost $240$ of the XOR history. Theorem~\ref{thm:onelist} covers single changed lists and Corollary~\ref{cor:width} histories of width at most two.

\textbf{Split histories:} Take two groups of eight men, run an arbitrary genuine history inside each group, exchange partners across the groups by eight disjoint swaps under any bijection, and finish with an arbitrary genuine history inside each group. Theorem~\ref{thm:split16} in Appendix~\ref{app:sixteen} shows (computer-assisted) that such a history has at most $195{,}472=I_{16}$ ideals, and at most $190{,}112=I_{16}-D_{16}$ if its cost is below $240$. Both bounds are attained, by the XOR history and by the history of Proposition~\ref{prop:witness}. The four component histories may have any cycle lengths; only the middle crossing layer is assumed.

\textbf{Balanced splits:} A \emph{balanced split history} on sixteen men consists of arbitrary genuine histories inside two fixed groups of eight men, then one layer of disjoint cyclic exchanges in which every man receives a woman held before by a man of the other group (the \emph{transfer}), then arbitrary genuine histories inside the same two groups. If the transfer consists of eight swaps, this is a split history. A recursive history (Section~\ref{sec:manylists}) is \emph{recursive down to single men} if each of its blocks is split in the same way into two parts on four men before and after a bridge of four swaps, and each part on four men into two parts on two men (a part on two men is a single swap, and a part on one man has no event). For a part oriented towards a bridge, its \emph{tree} is the ordinary tree whose top split is the split of the part and whose two halves carry the trees of its two trailing parts. A history recursive down to single men is \emph{aligned} if it has full cost and at every bridge the four parts, oriented towards the bridge, have the same tree on the bridge labels. The XOR history is aligned. The same definitions apply to any number $n=2^k$ of men: a history on one man has no event, and a history on $n=2m\ge2$ men is recursive down to single men if it consists of two such histories on two halves of $m$ men, then a bridge of $m$ swaps each joining the two halves, then two such histories on the same halves; it is aligned if it has full cost and at every bridge the four parts, oriented towards the bridge, have the same tree on the bridge labels.

\begin{theorem}[balanced splits; computer-assisted, \code{census/split16\_bounds.py}, \code{blocks72.py}, \code{fourcycle16.py} and \code{count16.cpp}, with the programs of Theorems~\ref{thm:recspectrum} and~\ref{thm:census8}]\label{thm:balanced16}
Let $P$ be a balanced split history on sixteen men.
\begin{enumerate}[label=(\alph*)]
\item If $J(P)>190{,}112$, then the transfer consists of eight swaps, $P$ has full cost, its four histories on eight men are recursive down to single men and have $268$, $254$ or $250$ ideals, and $J(P)\in\{195{,}472,\ 191{,}720,\ 190{,}648\}$.
\item The four largest values of $J(P)$ are $195{,}472$, $191{,}720$, $190{,}648$ and $190{,}112$. The value $190{,}112$ is attained by a history of full cost with a four-cycle in its transfer, and by histories with missing pairs.
\item If $P$ has cost below $240$, then $J(P)\le190{,}112$, with equality if and only if the transfer consists of eight swaps and $P$ arises from an aligned history by deleting one swap of its first or of its last round.
\end{enumerate}
The same holds for $s(I)$ for every profile $I$ with a reduction as in Proposition~\ref{prop:cost} to a balanced split history: above $190{,}112$ only the three values of~(a) occur, and then all $256$ pairs are stable; with a missing stable pair $s(I)\le I_{16}-D_{16}=190{,}112$, and for each history in~(c) exactly $6{,}399$ profiles with this history attain $190{,}112$.
\end{theorem}

\begin{proposition}[completions; proved by hand, checked by \code{census/ranks.py}]\label{prop:completions}
Let $n=2^k\ge4$, let $P$ be an aligned history on $n$ men, and let $H$ arise from $P$ by deleting one swap of its first or of its last round (in the first case $H$ starts from the matching of $P$ after this swap). Consider the profiles in which each man ranks the women he holds in $H$ in the order in which he holds them and each woman ranks the men she holds in $H$ in the reverse order; four persons miss one partner each, which can take any of $n$ positions, so there are $n^4$ such profiles. Exactly $(n+n^2/4)^2-1$ of them have as stable matchings exactly the matchings of the ideals of $H$, and then the stable pairs are the pairs of $H$. For $n=4$, $8$ and $16$ this number is $63$, $575$ and $6{,}399$.
\end{proposition}

Theorem~\ref{thm:balanced16} extends Theorem~\ref{thm:recspectrum} at $n=16$ and Theorem~\ref{thm:split16}: the transfer may contain cycles of any length, the fourth value is determined, and so are the equality cases of the missing-pair bound. In particular the missing-pair bound $I_{16}-D_{16}$ holds for every profile with a reduction to a balanced split history. The proofs are in Appendix~\ref{app:census}. A cycle of length at least four in the transfer is compared with the swaps that give its men of the first group the same women; for the excluded case the program \code{split16\_bounds.py} bounds the number of antichains through one swap of the transfer from below. In Proposition~\ref{prop:completions} the missing partners are ranked by a test on the down-sets of the events of one man, and the count follows from a recurrence over the bridges.

\textbf{Incomplete outer layers:} Theorem~\ref{thm:fullend} in Appendix~\ref{app:sixteen} shows (computer-assisted) that a genuine history on sixteen men consisting of full layers of even cycles, preceded and followed by at most one arbitrary layer of disjoint cyclic exchanges each, has at most $195{,}472$ ideals, and at most $190{,}112$ if a pair is missing.

\textbf{One missed swap:} Theorem~\ref{thm:gap} in Appendix~\ref{app:sixteen} shows (computer-assisted) that a genuine history with fifteen layers of swaps, fourteen of them with eight swaps and one with seven, has at most $190{,}112$ ideals, attained when the incomplete layer is the first or the last, and at most $189{,}989$ when it is any other layer.

The three theorems extend the method of Abdul-Hadi (2026f, Sections~3 and~4), who proves the bound $195{,}472$ for histories made of full layers of even cycles: the outer layers may now contain odd cycles and idle men, and one layer may be incomplete. Abdul-Hadi (2026k, Theorem~1.1), made public on 17 December 2026, proves the bound $195{,}472$ under a different condition, which does not ask for full layers: in the order generated by the events on the men's lines there is a chain of sets of eight incomparable swaps in which each set arises from the one before by exchanging exactly two swaps, possibly through an intermediate four-cycle, and every event lies on or between the first set and the last. The condition holds in particular when there is a chain of $56$ strict steps between sets of eight incomparable swaps, and the profiles that attain the bound are characterized there. We cite these results and have not checked the proofs.

\textbf{Ordered omissions:} Theorem~\ref{thm:flexend} in Appendix~\ref{app:sixteen} treats a genuine history on sixteen men that arises from a schedule of exchanges between pairs of slots (a square skeleton) by leaving out a chain of swaps, with at most one omitted input and one omitted output at each exchange, while the two idle men may change several times. If, within each interval with idle men, the real output of each step strictly precedes the real input of the next, then the history has at most $190{,}112$ ideals when a pair is missing (computer-assisted); with exactly two omitted swaps the bound is $187{,}452$, with three or more it is $187{,}849$, and equality at $190{,}112$ requires a single omitted swap. Corollary~\ref{cor:flexend} gives the same bound when every maximal antichain has seven or eight swaps and the comparisons hold along one saturated chain of maximal antichains. By Theorem~\ref{thm:runs} the bound $190{,}112$ remains when the strict comparisons are replaced by weak ones, and it falls to $187{,}561$ if one of them is an equality. Without a missing pair the bound for two omitted swaps is $193{,}212$, above $190{,}112$, and histories that violate the comparisons on every saturated chain are not covered.

A deficit in every maximal antichain does not by itself reduce the count much.

\begin{proposition}[proved by hand; the limit interval evaluated in exact arithmetic]\label{prop:deficits}
For every power of two $n\ge4$ and every integer $1\le d\le n/4$ there is a genuine history on $n$ men consisting of $\binom n2-d$ swaps, with exactly $2d$ missing pairs and exactly $n/2-d$ swaps in every maximal antichain, whose number of ideals $y_{n,d}$ satisfies
\[
 \tfrac32\bigl(\tfrac25\bigr)^d\le\frac{y_{n,d}}{I_n}\le\tfrac89\bigl(\tfrac34\bigr)^d .
\]
By Proposition~\ref{prop:real} it is the number of stable matchings of a profile with exactly $n^2-2d$ stable pairs. For $d=1$ one has $y_4=6$, $y_8=168$ and $y_{2m}=3I_my_m-2I_{m/2}^3y_{m/2}$ for $m\ge8$, so $y_{16}=123{,}072$, and $y_n/I_n$ increases to a limit between $0.62991597125$ and $0.62991597127$.
\end{proposition}

These histories are far from extremal for a given number of missing pairs: deleting $d$ terminal swaps of the XOR history also leaves $2d$ missing pairs and keeps a fraction close to one of $I_n$. Their point is the structure of their maximal antichains: a deficit in every maximal antichain, even a growing one with $d=o(n)$, does not lower the exponential growth rate, since then $(y_{n,d}/I_n)^{1/n}\to1$. The upper bound concerns this construction only. The proof is in Appendix~\ref{sec:deficits}.

\textbf{Few stable pairs:} By Corollary~\ref{g-cor:few} in Section~\ref{sec:general}, a profile on sixteen couples with at most $160$ stable pairs has at most $193{,}957$ stable matchings (at most $188{,}143$ with at most $158$, and at most $100{,}265$ with at most $123$); so a profile with more than $I_{16}=195{,}472$ stable matchings, if one exists, has at least $161$ stable pairs.

Histories of small width are covered by the weighted form of the first marking of Section~\ref{sec:width}.

\begin{proposition}[computer-assisted]\label{prop:width16}
A genuine history on sixteen men of width at most four has at most $180{,}481$ ideals, with or without a missing pair.
\end{proposition}
\begin{proof}
For $q\ge3$ let $C(q)$ be the largest score of a chain in a genuine word on at most $q-1$ men, where an event $e$ has weight $q-u_e$ and $u_e$ is the number of men that appear in the word up to and including $e$. The program \code{width16.py} gives $C(5)=8$ and $C(7)=27$ (below). Partition $P$ into four chains, some possibly empty. For a $k$-antichain $A$ the supports of the sets $Q_e$ are disjoint, so $\sum_{e\in A}(q-x_e)_+\ge kq-16$. Fix a $(k-1)$-antichain $B$ and a chain missed by $B$. Within the order-convex set of events incomparable with $B$, the eligible extensions $e$ on this chain are linearly ordered, and their principal ideals in this set are the sets $Q_e$ for $A=B\cup\{e\}$; they are nested. Keep those with $x_e<q$ and list their events smallest ideal first, then each successive difference, each in a linear extension. Every kept $e$ ends its ideal, so the prefix ending at $e$ has support of exactly $x_e$ men, and the largest kept ideal is order-convex in the whole order, so the listed events form a genuine history on at most $q-1$ men in which the kept $e$ form a chain of score $\sum(q-x_e)$. So the contribution of $(B,\text{chain})$ is at most $C(q)$, also when nothing is kept, and summing gives $(kq-16)a_k\le(5-k)C(q)a_{k-1}$. There are at most $120$ events, and pairs from distinct chains give $a_2\le6\cdot30^2=5400$, since equal lengths maximize the sum of the six cross products. With $(k,q)=(3,7)$ and $(4,5)$, $a_3\le58{,}320$ and $a_4\le116{,}640$, and $1+120+5400+58{,}320+116{,}640=180{,}481$.

\emph{Computation of $C(q)$.} The program starts with equal partner and man labels and appends all cycles that avoid previous partners, numbering new men in order of first appearance and writing each cycle from its smallest label; this covers all words up to relabeling. For each man it stores the largest score of a chain ending at his last event; a new cycle takes the maximum over its men plus its weight. With $u$ men used and cost $t$ so far, the total weight of all future events is at most $\sum_{j=u}^{q-1}\lfloor(j(j-1)-t)/2\rfloor$, because a future event is counted once for each threshold $j$ at least its prefix support and Lemma~\ref{lem:cap} bounds the number of events up to each threshold; branches that cannot exceed the bound are cut. At $q=5$ and $q=7$ the runs visit $34$ and $101{,}024$ prefixes and attain the two values.
\end{proof}

So a profile at order sixteen with a missing pair and more than $190{,}112$ stable matchings would need, in every history of Proposition~\ref{prop:cost}, an antichain of at least five events.

\section{What the conjecture would say about growth}\label{sec:growth}
\begin{proposition}[growth rate]\label{prop:growth}
The limits $\gamma=\lim_mM_m^{1/m}$ and $\lim_mH_m^{1/m}$ exist and are equal, and $\gamma\ge\gamma_X=\lim_kI_{2^k}^{1/2^k}$. If $H_{2^k}\le I_{2^k}$ for infinitely many $k$, then $\gamma=\gamma_X$.
\end{proposition}
\begin{proof}
Given profiles on $m$ and on $\ell$ couples, let every person rank all partners of his or her own market first, in the original order, and the others afterwards. A product of stable matchings of the two markets is stable. In a matching that matches some man of the first market to a woman of the second, equally many women of the first market are matched outside it; any such man and any such woman prefer each other, because both rank their own market first, so they block. Hence $M_{m+\ell}\ge M_mM_\ell$, and since no cross pair is stable, also $H_{m+\ell}\ge M_mM_\ell$. Fekete's lemma applied to $\log M_m$ gives the limit $\gamma=\sup_mM_m^{1/m}$, finite by Karlin, Oveis Gharan and Weber (2018). Adding one couple to a maximizer at order $m-1$ gives $M_{m-1}\le H_m\le M_m$, so $H_m^{1/m}\to\gamma$. The roots $I_{2^k}^{1/2^k}$ increase because $I_{2m}\ge2I_m^2$, and they are at most $\gamma$. Along the subsequence of the hypothesis $H_{2^k}^{1/2^k}\le I_{2^k}^{1/2^k}$, and the left side tends to $\gamma$.
\end{proof}

Conjecture~\ref{conj} would give $H_{2^k}<I_{2^k}$ at every power of two, so it would identify the growth rate of $M_n$ with that of the Irving--Leather construction, $\gamma_X=2.2801\ldots$, a question that is open; the best upper bound is $\gbase$ (Theorem~\ref{thm:general}); the best bound by others is $2.575$ of Abdul-Hadi (2026p), after $2.614$ (Abdul-Hadi, 2026e). The same comparison is not affected by the unknown relation between $M_n$ and $I_n$: it only needs the restricted maximum $H_n$ to stay below $I_n$. Conversely, $H_n$ is never far below $M_n$.

\begin{proposition}\label{prop:HM}
For every $n\ge2$, $H_n\ge(1-1/n)M_n$.
\end{proposition}
\begin{proof}
If some profile with $M_n$ stable matchings has a missing pair, $H_n=M_n$. Otherwise take a profile $I$ with $M_n$ stable matchings and all pairs stable, and a pair $(i,j)$ of least frequency. The frequencies of the $n^2$ pairs sum to $nM_n$, so $(i,j)$ is in at most $M_n/n$ stable matchings.

We use the following standard fact. If $Z$ and $Z'$ are stable and man $i_1$ prefers $Z(i_1)$ to $Z'(i_1)$, then on the cycle of $Z\cup Z'$ through $i_1$ every man prefers $Z$ and every woman prefers $Z'$: the woman $Z(i_1)$ prefers $Z'$, since otherwise she and $i_1$ block $Z'$; her partner in $Z'$ then prefers $Z$, since otherwise he and she block $Z$; and so on around the cycle.

The woman $j$ is not last on $i$'s list or $i$ is not last on $j$'s list: otherwise take a stable matching $Z'$ without the pair (it exists because the other pairs at $i$ are stable) and a stable matching $Z$ with it; on their common cycle both $i$ and $j$ would prefer $Z'$, which contradicts the fact. Suppose $j$ is not last on $i$'s list, and let $k$ be the woman just below $j$; exchange $j$ and $k$ on $i$'s list (the other case is symmetric). A stable matching $Z$ of $I$ with $Z(i)\ne j$ stays stable: the only comparison that changed is between $j$ and $k$; a new blocking pair would have to be $(i,k)$ with $Z(i)=j$, and if $Z(i)=k$ the man $i$ now likes $j$ even less. So at least $(1-1/n)M_n$ stable matchings remain. No stable matching of the new profile contains $(i,j)$: the change only lowers $j$ on $i$'s list, so such a matching would have been stable before; take a stable matching $Z'$ of $I$ with $Z'(i)=k$; man $i$ preferred $Z(i)=j$ to $k$, so by the fact woman $k$ prefers $Z'(k)=i$ to $Z(k)$, and after the change $(i,k)$ blocks $Z$. So the new profile has a missing pair.
\end{proof}

\textbf{Stable pairs and the growth rate:} Proposition~\ref{prop:growth} shows that one missing pair does not change the growth rate. The companion paper (Atashbar, 2026b) answers the question of how many stable pairs can be missing: by its Theorem~A the growth rate $\gamma$ is kept with $B_n$ stable pairs exactly when $B_n/n\to\infty$, and by its Theorem~B a fixed cap on the number of stable partners of each person strictly lowers it. Conjecture~\ref{conj} concerns the other end of this range, a single missing pair at a power of two.

\section{A general upper bound}\label{sec:general}
This section proves Theorem~\ref{thm:general}: for every $n\ge1$,
\[
 M_n<\gbase^{\,n}.
\]
Versions 1.0 to 1.3 of this paper proved $M_n<2.586559^n$, version 1.4
proved $M_n<2.5268651^n$, version 1.5 proved $M_n<2.504227622^n$ and
version 1.6 proved $M_n<2.479088514^n$. The
best bound by others is $M_n<2.575^n$ of Abdul-Hadi (2026p), after the
bound $M_n<2.614^n$ of the same author (Abdul-Hadi, 2026e); the
branching on linked initial swaps (Lemma~\ref{g-lem:list} and
Section~\ref{g-sec:links}) is used below.

\textbf{Notation:} The notation of this section is local, and letters introduced within a
proof or a subsection are local to it. The symbols
$h_i$, $g_i$, $b_i$, $r_i$, $k_i$, $a_{i,j}$, $\mu_t$, $\nu_t$, $B_i$, $W$,
$F$, $L$, $J$, $p_e$, $q_e$, $\pi_e$, $z_e$, $\widehat z_A$, $v_C$,
$R_a$, $B_a$, $S(e)$, $s(e)$, $H(o)$, $D(o)$, $U_i$, $Z$, $Z_*$,
$V$, $V_0$, $\lambda_t$, $J_a$, $B(T)$, $B_6(T)$, $c(t,y)$, $D_i(s)$, $L_{i,u}(w)$, $\omega$, $e(d)$, $e_5(d)$, $\tau$, $\tau_6$, $\varphi$, $G_i$, $H_t^0$, $H_t$,
$A_i(s,u)$, $Q_s$, $U_i(s)$, $R_i(s)$, $X_i(s)$, $E$, $\mathcal E$,
$\mathcal R(t,y)$, $\mathcal R_*(t,y)$, $P_t$, $C_t$, $O_t$, $I_t$, $T(q,t)$, $\sigma_d$,
$C$, $N$, $K$, $D$, $\rho$, $\rho_0$ and the letters of the local
computations have no relation to symbols of the same name elsewhere in the
paper (in particular $H_t$ is unrelated to $H_n$, and $s(e)$ to $s(I)$), and
$M_n$ is the largest number of stable matchings of a complete strict profile
with $n$ men and $n$ women. The letters $\mathrm A,\mathrm P,\mathrm S,
\mathrm F,\mathrm D,\mathrm L,\mathrm C,\mathrm T,\mathrm O$ in roman type
name the types of a line in Section~\ref{g-sec:prefix}.

\textbf{How the estimates fit together:}
We use the degree potential and the support identity of Ghorbani and
Mnich (2026), the two directions and the meeting inequality of
Abdul-Hadi (2026e), the early-arrival and donor arguments of
versions 1.0 to 1.3 of this paper, and the branching on initial
swaps of Abdul-Hadi (2026p). All the necessary results are proved below.
The estimate applies to the number of ideals of any history of cyclic
exchanges without returns.

The key question is how much a person's first event has to pay
when that person has few partners but receives a partner who has many.
We test a second event after including an initial swap. On two
exceptional outputs we go one step further and test the two events in
sequence. The gaps left by these tests also pay for some of the changes
on four labels. If two outputs on a single link are exchanged and
everyone on them stops, we use the gap at that exchange in reverse time.
For supports of sizes five and six we work with all events supported on
a fixed set of labels. They form an ideal. This allows transfers between
different lines on that set.

We divide the support sum by recording when each possible partner
first became available. For small supports a finite recursion keeps
the arrival times of all the partners a person has yet to meet.
For larger supports we use a bound on the two arrival times at
a meeting. Some of the deposits made for future partners can never
be collected. They give a credit to the first event in the opposite
direction. For short lines we check the two final support sizes together
before merging prefixes. For a child and its parent we also use the fact
that they share two consecutive events, so that the credit from their
two lines can be bounded jointly. On larger supports the cost of a
meeting is divided according to the change numbers of its two
endpoints, and late arrivals on a nearly exhausted support give
additional savings. The potential itself is unchanged.

When two initial swaps send both outputs to each other and all eight
people on them change three times on those four labels, we test the
entire second layer. When two events have the same strict future, the
branching tests retain part of the parent's cost, depending on how many
children reach a third change; this pays some extra allowances on five
and six labels and some extra payments to parents. The final table
has $414$ weights followed by $h_i=1.430/(i(i-1))$. When two long
lines are compared we retain both the previous change on the longer
line and unused deposits on the shorter one; together they pay for a
deficit at the start of the tail.

\textbf{Certificate:}
All terminating decimals are rational. The weights form a table with
$414$ rows in the file \code{code/bound/weights.txt} of the repository;
the further amounts are in \code{accounts.txt}, \code{credits.txt}, \code{five.txt} and \code{six.txt}
(Section~\ref{g-sec:cert}). The computations in the proof use only integer
and rational arithmetic. The tables were found by numerical optimization;
only their exact verification enters the proof. We write
$\pp{x}=\max(x,0)$ and use natural logarithms.

\subsection{Histories and the induction}\label{g-sec:hist}

\textbf{The order of the events:}
A matching is a bijection between the men and the women. It is stable
if no man and woman both prefer each other to their assigned partners.
A \emph{history} starts with a matching. Each event chooses at least
two men and permutes their current partners in a single cycle. Once
a partnership ends, it may never recur. An event of length two is a
\emph{swap}. The \emph{line} of a person is the list of events involving
that person, in chronological order. Write $d_v$ for the length of
person $v$'s line.

Order the events by the transitive closure of precedence along the
men's lines. The order also respects each woman's line, since two
successive events on her line share the man she holds between them.
An ideal contains every predecessor of each of its events. Write $J$
for the number of ideals, including the empty one. Two incomparable
events use disjoint people. Adjacent incomparable events can therefore
be interchanged, preserving the lines and all the partnerships on them.
In particular an ideal can run first, by moving its events to the front
in their original order. A filter, the complement of an ideal, can run
last. After cutting off an ideal at the start or a filter at the end,
the remaining interval is a history with the induced order. Indeed,
no chain between retained events can pass through a removed event.
To remove an initial segment we use the matching reached at the cut
as the new starting matching.

Reversing the history means starting at its final matching and undoing
the cycles in reverse order. The order is reversed, the degrees are
unchanged and complementation preserves the ideal count. In either
direction a swap minimal in that order is an \emph{initial swap}.
Its two new couples are its \emph{outputs}. An output is \emph{terminal}
if its two members never move again. Otherwise they make their second
change together.

\textbf{From stable matchings to ideals:}
We give the entry and exit argument of versions 1.0 to 1.3 of this paper,
following Abdul-Hadi (2026e) and the rotation representation of
Irving and Leather (1986).

\begin{lemma}[reduction; proved by hand]\label{g-lem:reduction}
For every complete strict profile there is a history into whose ideals
the stable matchings inject. Each person $v$ has exactly $d_v+1$ distinct
partners among the stable matchings.
\end{lemma}
\begin{proof}
There is a stable matching. Indeed, let each unengaged man propose
to his favorite woman among those he has yet to ask. Each woman holds
the best proposal she has received so far and rejects the rest.
An unengaged man cannot have exhausted his list, since then every woman
would be holding a proposal. The procedure terminates after finitely
many proposals, and a man who prefers another woman has already been
rejected by her in favor of someone she likes better.

Let $\mathcal S$ denote the set of stable matchings. A pair is stable
if it occurs in some member of $\mathcal S$. List each man's stable
partners from best to worst and each woman's from worst to best.
For $\mu,\nu\in\mathcal S$, let $X$ consist of the men who prefer
their partners in $\mu$ and $Y$ of the men whose partners in $\mu$
prefer their partners in $\nu$. Stability of $\nu$ gives $X\subseteq Y$.
For each $m\in Y$, stability of $\mu$ forces the man $\nu^{-1}(\mu(m))$
to prefer his partner in $\mu$. This injects $Y$ into $X$, whence
$X=Y$.

At a position in a list the \emph{entry set} consists of the matchings
of $\mathcal S$ assigning that person a partner at that position or
later. The \emph{exit set} uses strictly later positions. For a stable
pair, take $\mu$ containing that pair and vary $\nu$. The equality
$X=Y$ says precisely that $\nu$ goes strictly beyond that pair on one
list if and only if it does so on the other. Equality at the pair also
holds on both lists together, so the two entry sets agree as well.
On any list the entry sets decrease strictly, since every listed
partner occurs. The first is $\mathcal S$, and each subsequent one
is the preceding exit set. The final exit set is empty.

The first positions thus form a matching. Process the distinct
nonempty proper exit sets in decreasing order of cardinality, breaking
ties arbitrarily. At a set $C$ advance by one position all people
whose list has exit set $C$. Their current positions have this exit
set, since all earlier exits on their lists have larger cardinality
and all later ones have smaller cardinality. Each incoming pair has entry set $C$ on both lists, so
these advances match exactly the same men and women who leave their
current pairs. The permutation of partners has no fixed points.
Execute its cycles as separate events. All lists are traversed in order,
giving a history without returns.

For $\nu\in\mathcal S$, select the cycles at the sets $C$ containing
$\nu$. These cycles form an initial segment on each man's line, hence
an ideal. The number selected on each such line is the number of
positions preceding his assignment in $\nu$, which recovers $\nu$.
\end{proof}

\textbf{Branching:}
Let $h_1,h_2,\ldots$ be positive nonincreasing weights of finite sum.
Following Ghorbani and
Mnich (2026), put
\[
 W(d)=\sum_{i=1}^d h_i,\qquad F=\frac12\sum_v W(d_v),\qquad
 L(x)=-\log(1-e^{-x})\quad(x>0).
\]
Here $W(0)=0$ and the sum over people includes both sides. The function
$L$ is decreasing and convex, since $L'(x)=-1/(e^x-1)$ and
$L''(x)=e^x/(e^x-1)^2$.

We aim to show $J\le e^F$ for every history. The empty history has
$J=1$ and $F=0$. Suppose for contradiction that a counterexample has
been chosen with the fewest events. For an event $e$ let $p_e$ be the
drop in $F$ on deleting its inclusive past (all events $f\le e$), and
$q_e$ the drop on deleting its inclusive future (all $f\ge e$).
Ideals containing $e$ must contain its past, and those omitting $e$
must omit its future. Each class is in bijection with the ideals after
the corresponding deletion. Applying the induction bound to both
shorter histories gives
\begin{equation}\label{g-eq:gap}
 e^{-p_e}+e^{-q_e}>1,\qquad
 \pi_e=e^{-p_e},\qquad z_e=L(p_e)-q_e>0 .
\end{equation}
In particular $e^{-q_e}=(1-\pi_e)e^{z_e}$. We use the gaps $z_e$ as in
Abdul-Hadi (2026p). The same argument works in reverse, with the
two drops interchanged.

\subsection{Supports and meetings}
Fix a time direction and give each starting couple a distinct label
shared by its two members. A label $x$ is active if the couple moves.
Its first event $e_x$ is the same for both members. The \emph{support}
$S(e)$ consists of the starting labels of people moving in the
inclusive past of $e$. The men and women there give the same set of
labels, since this past can run first. Put $s(e)=|S(e)|$ and write
$S(v,i)$ and $s(v,i)$ for the support and its size at change $i$ of
person $v$. Supports on a line are nested, and $s(v,i)\ge i+1$ because
$v$ has held $i+1$ distinct partners by then.

The support identity of Ghorbani and Mnich (2026) is
\begin{equation}\label{g-eq:money}
 2\sum_{x\ \mathrm{active}}q_{e_x}
   =\sum_v\sum_{i=1}^{d_v}s(v,i)h_i .
\end{equation}
In fact $x\in S(e)$ exactly when $e_x\le e$. Deleting the future
of $e_x$ cuts a suffix from each line, and the drop in $W(d_v)$ is
the sum of the $h_i$ on that suffix. Counting the labels that cut
each occurrence gives the identity.

\begin{lemma}[meeting times; Abdul-Hadi, 2026e, 2026p; proved by hand]\label{g-lem:meeting}
Suppose a man and a woman become partners at changes $i,j$ on their
lines, at an event of support size $s$. Let $i^*\le i$ and $j^*\le j$
be the first indices at which their respective supports contain the
other person's starting label. Then $i^*+j^*\le s$. If $s\ge3$ and the
man's first event is an initial swap, then $j^*\le s-2$. The analogous
restriction holds with the sexes exchanged.
\end{lemma}
\begin{proof}
Write $a,b$ for the two starting labels, distinct by nonrecurrence.
Take the union of the two inclusive pasts through changes $i^*-1$ and
$j^*-1$, with zero meaning an empty past. This union is an ideal in the
past of the meeting. Its first part omits $b$ and its second omits $a$,
so no event in it has both labels in its support. Run the ideal first.
The man and woman have then made exactly $i^*-1$ and $j^*-1$ changes,
since the other part of the union cannot move them. Let $X$ be the
$i^*$ women the man has held, and $Y$ the $j^*$ men the woman has held.

No current pair joins $X$ to $Y$. Indeed, the indicated man is not
in $Y$ and the indicated woman is not in $X$, since their meeting
is still to come. A current pair between the sets would therefore
have formed after both members had left their respective partners
among the indicated two, possibly at the very event of leaving.
It could not be an unchanged initial pair. Its formation would have
both labels in its support, a contradiction. Thus $X$ and the current
partners of $Y$ are disjoint and all their labels lie in the support
of the meeting. This proves $i^*+j^*\le s$.

Now let the man's first event be an initial swap, and let $a'$ be its
other label. A label lies in a support $S(f)$ exactly when its first
event is at or below $f$. The labels $a,a'$ have the same first event,
so every support contains both or neither. If the woman's label is
$a'$, her first change is this swap, whose support contains $a$, so
$j^*=1$. If $j^*>1$, the support of the woman's change $j^*-1$ omits
$a$ by the choice of $j^*$, hence also $a'$, and it has at least $j^*$
labels. The support of the meeting contains it together with $a$ and
$a'$, so $s\ge j^*+2$. For $j^*=1$ the claim is $s\ge3$.
\end{proof}

\subsection{First events on at most four labels}\label{g-sec:local}
In either direction, the active labels with the same first event form
a \emph{group}. We call these labels new at that event. A group of
size one is a \emph{singleton}. A singleton of support size three is
\emph{exceptional}. We call a group \emph{ordinary} if it is neither
exceptional nor the group of an initial swap. We use the small
configurations of Ghorbani and Mnich (2026) and
Abdul-Hadi (2026e, 2026p).

\begin{lemma}[three and four labels; proved by hand]\label{g-lem:three}
An exceptional event swaps a new couple with one output of an initial
swap. These two events are its entire inclusive past. Call the two people
on this output \emph{parents} and the two people in the new couple
\emph{children}. A child who changes again has second support size at
least four. The same holds for a person in an initial swap who changes
again and is not a parent.

An ordinary group of one or two labels has support size at least four.
At a singleton of support size four each old participant is at personal
index two or three.
\end{lemma}
\begin{proof}
Run the relevant past first. On three labels, if the first event is a
swap, each of its men can next take only the third woman. Thus the only
possible continuation swaps one output with the third couple. The man
on that output has now seen every woman, and swapping the remaining men
would return one to his initial partner. If the first event is a
three-cycle, each man has just one unseen woman left, and the only
possible continuation repeats the cycle. This exhausts all pairs.

A first event with support size two is an initial swap. At support size
three a singleton must therefore be the second swap in the first case.
For the second changes, write the initial swap as an exchange of men
$1,2$ and the exceptional swap as an exchange of men $1,3$, labeling
people by their starting labels. Then man $1$ has held women $1,2,3$,
men $2,3$ hold women $1,2$, and an exchange of men $2,3$ would return
man $2$ to woman $2$. So no further event has its inclusive past on
these three labels, and the next change of a child has support size at
least four. A person of an initial swap whose second change has support
size three has a past on three labels containing the swap. By the
classification that change is the exceptional swap, so the person is
a parent. Support size two is impossible after the initial swap. Two new labels at
support size three would leave just one earlier label to have moved
alone. For a singleton of support size four the strict past uses exactly
the three old labels, so each old participant has made one or two
changes by the classification above.
\end{proof}

\begin{lemma}[assignment of outputs; Abdul-Hadi, 2026p; proved by hand]\label{g-lem:assignment}
Consider each nonterminal output of an initial swap $A$ whose next event
$e$ has support size four.
\begin{enumerate}
\item If the past of $e$ contains a second initial swap $B$, pair the
outputs of $A$ and $B$ making their next change at $e$ bijectively.
Call each such pair a \emph{link}. If there is only one link in total
between $A$ and $B$, every person on its outputs who changes a third
time does so at support size at least five.
\item Otherwise assign the output to an ordinary group of support size
four in the inclusive past of $e$. An assigned group of size $m$ has
$m\in\{1,2\}$ and receives at most $m$ outputs.
\end{enumerate}
In particular the links form a loopless multigraph on initial swaps
with degree at most two.
\end{lemma}
\begin{proof}
In the first case run the two swaps first within the past. Their men
are $a,a'$ and $b,b'$, respectively. In the first event after these
swaps the two sets must alternate around the cycle, since each man has
already seen both women of his own set. A four-cycle uses all outputs.
Otherwise let $a,b$ exchange. Within the four labels the only woman
$a$ can now take is held by $b'$, and the only woman $b$ can take is
held by $a'$. A next event omitting $b'$ must omit $a$, leaving only
$a',b$, who cannot exchange since $a'$ has already held the woman now
with $b$. The symmetric argument rules out omitting $a'$. Thus any
next event takes both remaining outputs. This proves the equality of
the two counts at $e$. Each output has a unique next event, so it
can enter only one link.

Suppose now that there is only one link between $A$ and $B$, given by
the exchange $f$ of men $a,b$. Consider the events other than $A$, $B$
and $f$ whose inclusive past lies on the four labels, and take a
minimal one. If it is incomparable with $f$, it moves neither $a$ nor
$b$, so it exchanges $a'$ and $b'$. Otherwise its past consists of
$A$, $B$, $f$ and itself. Man $a$ can then take only woman $b$, who is
held by $b'$, man $b$ can take only woman $a$, who is held by $a'$,
and the pairs $\{a',b\}$ and $\{a,b'\}$ cannot exchange without a
return. In both cases the event moves $a'$ and $b'$, so it is the next
change of the two outputs not used by $f$, and it gives a second link.
A third change at support size four of a person on an output of $f$
is an event of this kind, so it does not occur.

In the second case suppose that both labels outside $A$ first appear
at support size three. Each first event is then an exceptional swap
whose inclusive past consists of $A$ and itself. They cannot use the
same output, since both would be the second change of its man and
would coincide. So both outputs of $A$ make their second change at
support size three, and none at $e$. Hence some label outside $A$ first
appears at support size four, and its group lies in the past of $e$.
Its support is the entire set of four labels, and $A$ is the only
initial swap in its past. If both labels outside $A$ first appear at
support size four, they appear at the same event, since otherwise the
earlier event would omit the other label and have support size at most
three. So the group is unique and ordinary, it has $m\in\{1,2\}$
labels, and only the two outputs of $A$ can be assigned to it. If it is
a singleton, the other label outside $A$ entered earlier by an
exceptional swap on one output, leaving at most one output to assign.
\end{proof}

\subsection{Branching on linked initial swaps}\label{g-sec:links}

We use the first-omission argument of Abdul-Hadi (2026p). We keep the degrees
on each linked output and use additional orders of the same three swaps.
Throughout this section we work under the minimal-counterexample
hypothesis, so $z_a=L(p_a)-q_a>0$. We assume
\[
 0.34657\le h_1\le 0.34658,\qquad 2h_1\ge\log 2,\quad
 0.139904\le h_2\le 0.13994,\qquad 0.08912\le h_3\le 0.08918 .
\]
We further require $0.055\le h_4\le 0.0585$, $0.040\le h_5\le 0.042$ and $h_6\le 0.032$.
Write $Z=L(2h_2)-2h_1-4h_2$ and suppose $Z\le 0.15746$ and $4(h_1+h_2)\ge\log7$.
Use the links at support size four in Lemma~\ref{g-lem:assignment}.
Each link joins two outputs of distinct initial swaps with the same
next event, using each output at most once. They give a multigraph
on the swaps with degrees at most two. For a nonterminal output $o$
whose two members have degrees $d,d'$, write
\[
 H(o)=(h_d+h_{d'})/2,\qquad D(o)=h_1-H(o).
\]
Put $H(o)=h_1$ for a terminal output. The degrees on a nonterminal
output are both at least two.

\begin{lemma}[first omitted swap; Abdul-Hadi, 2026p; proved by hand]\label{g-lem:list}
Write $R_a=r_a=e^{-p_a}$ and $B_a=(1-R_a)(e^{z_a}-1)$ in this section.
For any list of distinct initial swaps $a_1,\ldots,a_m$, let $U_i$
be the sum of $D(o)$ over the outputs $o$ of earlier list members
linked to $a_i$. Then
\[
 \sum_{i=1}^m\left(\prod_{j<i}R_{a_j}\right)
 (1-R_{a_i})(e^{z_{a_i}-U_i}-1)>0 .
\]
Each summand's $U_i$ may be decreased. More generally we may
count any distinct outputs of earlier list members whose next
events are at or above $a_i$.
\end{lemma}
\begin{proof}
Partition the ideals by the first omitted list member, allowing
also the case where all are present. In this last case the potential
decreases by $\sum_j p_{a_j}$, since the swaps are disjoint and
minimal. At a first omission $a_i$, delete its future, then the earlier
list members. The earlier swaps remain minimal, and deleting them
costs at least $\sum_{j<i}p_{a_j}$ by monotonicity of the weights.
For each output counted in $U_i$ its two members now have just one
change left before the earlier swaps are deleted. The cost on that
output therefore increases from $H(o)$ to $h_1$. All such outputs
are disjoint. The total decrease is at least
$q_{a_i}+\sum_{j<i}p_{a_j}+U_i$. In each case the remaining
history is order-convex, and induction applies. Divide the resulting
bound by $e^F$, use $e^{-q_a}=(1-R_a)e^{z_a}$, and subtract
$\prod_jR_{a_j}+\sum_i(1-R_{a_i})\prod_{j<i}R_{a_j}=1$.
\end{proof}

\textbf{Testing another event after an initial swap:}

For each initial swap $A$, we consider events $C$ of two kinds,
each associated to a distinct output $o$ of $A$.
\begin{enumerate}
\item An exceptional event on $o$ in which both children change
again.
\item An ordinary singleton to which $o$ is assigned by
Lemma~\ref{g-lem:assignment}.
\end{enumerate}
In either case $A<C$, and deleting the future of $C$ leaves both
members of $o$ with only their first change. For the second case,
let $f$ be the second change on $o$. The assignment requires
$C\le f$, even when $C$ itself does not move $o$. The strict past
of $C$ uses three labels and contains $A$, so by
Lemma~\ref{g-lem:three} it consists of $A$ and an exceptional event
on the other output of $A$. Hence $A$ has no links in this case.

Write $H=H(o)$, and let $K$ be the average of the two
weights $h_d$ at the respective degrees on the other output of $A$, allowing $K=h_1$ if
that output is terminal. Define
\[
 u=p_C-p_A,\qquad v_C=q_C-L(u)+D(o).
\]
Here $p_A=H+K$. In the first case $u$ is the average of $h_{a-1}+h_t$ over the
two parent-child pairs, with $a$ the parent's degree and $t$ the
child's. Hence $a\ge3$, $t\ge2$, and $u\le2h_2$. We require
$h_{i-1}\le1.8h_i$ for $i\ge3$, so $u\le1.8H+h_2$.

For each initial swap put
\[
 \widehat z_A=z_A-\frac12\sum_C (v_C)_+,
\]
where the sum is over the events just described on its outputs.
This modification allows the charge $2q_C$ to be replaced by
$2L(u)-2D(o)$ at a cost of at most $4(z_A-\widehat z_A)$ in total
over those events. Indeed the sum of $2q_C$ minus the sum of
the new charges equals $2\sum_C v_C\le4(z_A-\widehat z_A)$.

\begin{lemma}[reduced gaps; proved by hand]\label{g-lem:extend}
Every $\widehat z_A$ is positive. Lemma~\ref{g-lem:list} remains true
with $\widehat z$ in place of $z$ on the following lists.
Take at most three swaps, all incident to links and all with
$\widehat z\le 0.532$, relaxed to $0.58$ if no swap has a terminal output. If there is a reduced gap, assume that at most
one swap has a terminal output. On lists of length three assume also
that one swap has links to both others. The more general rule for
$U_i$ also applies on these lists.

We may also take two swaps of gaps $\widehat z\le 0.532$,
each having an output whose second support has size five. Use the more general
rule for $U_i$ from Lemma~\ref{g-lem:list}.
\end{lemma}
\begin{proof}
Fix one of the indicated events with $v=v_C>0$, and write
$r=e^{-p_A}$, $s=e^{-p_C}$ and $T=e^{-h_1-K}=r e^{-D(o)}$.
Refine the test of $A$ by testing $C$ if $A$ is present.
Omitting $C$ deletes its future, after which including $A$ costs
at least $h_1+K$ by the property of $o$ above. Including $C$
deletes its whole inclusive past, which contains $A$. Thus the contribution
$r$ from including $A$ in the original upper estimate decreases by
at least
\[
 \Delta_C=r-s-T e^{-q_C}=(r-s)(1-e^{-v})>0.
\]
In particular $(1-r)(e^{z_A}-1)>\Delta_C$ by minimality.

Since $q_C<L(p_C)$, we have
$T e^v=(r-s)e^{q_C}<(r-s)/(1-s)$. Thus
\[
 \frac{\Delta_C}{1-r}
 = \frac{r-s}{1-r}(1-e^{-v})
 > \frac{T(e^v-1)}{1-T e^v}.
\]
For an assigned singleton $K\le h_2$, so $T>0.60$.
For an exceptional event we show $T>0.656$. Indeed
$T<(r-s)/(1-s)$ gives
\[
 e^{H+K}-1<(e^{h_1+K}-1)(1-e^{-u}).
\]
The left side minus the right side increases with $K$, since
$e^{h_1}(1-e^{-u})<1.5\cdot 0.2926<1\le e^H$.
At $K=0.075$ the left side is at least $H+0.075$, while the right
side is at most $0.525(0.137+1.8H)$. Indeed $e^{h_1+0.075}-1<0.525$, and
$1-e^{-(x+y)}\le(1-e^{-x})+(1-e^{-y})\le(1-e^{-x})+y$ for $x,y\ge0$, so
$u\le h_2+1.8H$ gives $1-e^{-u}\le(1-e^{-h_2})+1.8H\le0.137+1.8H$, as
$h_2\le0.13994$ and $1-e^{-0.13994}<0.137$. Since $0.525\cdot1.8<1$ and
$0.525\cdot0.137<0.075$, the left side is larger.
Hence $K<0.075$ and $T>0.656$.
In either case $T>1/2$, giving
$e^{z_A}-1>\Delta_C/(1-r)>e^v-1$. Thus $z_A>v$ individually.
There are at most two such events for $A$, giving $\widehat z_A>0$.

It remains to check the lists. A linked swap with a reduced gap
has just one linked output and one exceptional event of positive
$v_C$. In the additional two-swap case, an assignment is excluded since it requires second support sizes four and three. Thus again a reduction can only be for a single exceptional event at a swap with both outputs nonterminal. Refine the class in which every swap on the list is present
by testing all these $C$'s in order, stopping at the first omission.
There are at most two, since in a list of three the swap linked to both
others has no exceptional output. Each such $C$ has inclusive past $\{A,C\}$,
and the pairs of events use disjoint people for different $A$.
Hence each $C$ is minimal after the listed swaps. In particular the costs $u$ of
including them after the swaps add. Omitting $C$ and deleting the
earlier included events costs at least $q_C+h_1+K$ plus the costs
$p_B$ for the other listed swaps and $u'$ for the earlier exceptional
events. Indeed deleting the future of $C$ cannot decrease any of
these marginal costs. The remaining histories are order-convex.

Consequently the improvement for each $C$ is at least
$\Delta_C$ times the product of $r_B$ for all other listed swaps
times the product of $e^{-u'}$ for earlier exceptional events.
For one $C$ this factor is at least $0.7463\cdot 0.60>0.447$, as
$r_B\ge 0.7463$ without a terminal output and $r_B\ge 0.60$
otherwise. For two, every listed swap has both outputs nonterminal.
Average the two orders to get a factor of at least
$0.7463^2(1+0.7463)/2>0.447$ for each, since $u'\le 2h_2$.

For a gap with $\widehat z_A\le0.532$, replacing it by its reduced
value decreases the original sum by at most
\[
 (1-r)e^{\widehat z_A}(e^{v/2}-1)
 < 0.447\Delta_C.
\]
Indeed $e^{0.532}<1.703<2\cdot 0.447\cdot 0.656/0.344$ and
$e^v-1\ge2(e^{v/2}-1)$. The simultaneous gains cover all the
decreases. If there are no terminal outputs, one can replace
$0.447$ by $0.48$ and $0.532$ by $0.58$ in this argument, since $0.7463^2(1+0.7463)/2>0.48$
and $e^{0.58}<2\cdot 0.48\cdot 0.656/0.344$. This proves the lemma.
\end{proof}

\textbf{Payments from the links:}

Call a single link \emph{stopped} if everyone on it has degree two.
Here a single link is one between two swaps with no second link
between them. A single link is formed by exchanging just two
outputs, as a longer cycle would give a double link by
Lemma~\ref{g-lem:assignment}. Both new couples contain a person
from each output, and partners stop together or move again
together. Thus the two linked outputs have the same number of
people of degree two.

\begin{lemma}[stopped links; proved by hand, one comparison in \code{bound/linkcheck.py}]\label{g-lem:opposite}
In the sum over both directions one can pay $Z$ per person on
every stopped single link by using the gaps of distinct initial
swaps in the opposite direction. Each swap so used has all
four people of degree two, no gap reduction and no links other
than stopped single links.
\end{lemma}
\begin{proof}
Let $P$ exchange outputs of $A,B$ on a stopped single link.
Each of $A,B$ must have a nonterminal other output. Indeed if
the other output of $A$ is terminal, its inclusive future consists
only of $A,P$, whence $p_A=h_1+h_2$. Deleting $\{A,P\}$ removes $h_1$
from each of the two people on the terminal output, $h_1+h_2$ from each
of the two people on the linked output, and $h_2$ from each of the two
people of $B$ moving at $P$, so $q_A=2h_1+3h_2\ge2(h_1+h_2)$.
But $e^{-(h_1+h_2)}+e^{-2(h_1+h_2)}<1$ at the lower bounds on the weights
(checked by \code{bound/linkcheck.py}), contrary to \eqref{g-eq:gap}. Write $H_A,H_B$ for the averages of
$h_d$ on the other outputs. The inclusive past of $P$ is exactly
$A,B,P$, and $q_P=2h_2$, since $P$ is terminal for its four people;
deleting $\{A,B,P\}$ costs $p_P=2h_1+2h_2+H_A+H_B$. Since
\eqref{g-eq:gap} is symmetric in $p_e$ and $q_e$, every gap
$L(q_e)-p_e$ of the reversed history is positive as well. Thus in reverse $P$ is an initial swap
of gap
\[
 z_P^{\rm rev}=L(2h_2)-(2h_1+2h_2+H_A+H_B)\ge Z .
\]

In reverse the strict future of $P$ consists of the terminal
swaps $A,B$. At the second event $A$ of one output of $P$, the
other incoming couple was formed at some event $F$ in reverse,
since the other forward output was nonterminal. No label of $P$
lies in the reverse support of $F$. Otherwise $P\le F<A$ in reverse.
Here $F\ne B$, since $B$ is maximal in reverse and so cannot precede $A$.
Hence $F=P$, impossible since $P$ uses just one output of $A$.
Thus the reverse support of $A$ has size $2+s(F)$, where $s(F)$
is taken in reverse. If this is four, $F$ is an initial swap and
the two outputs give a link. They cannot give a double edge, for
then $F$ in reverse would supply an output to each of $A,B$,
making $A,B$ doubly linked in the original direction. If the size
is larger there is no link or assignment. In the link case all four
people moving at $A$ have degree two since each enters directly
from an initial swap in reverse and $A$ is terminal there.
Hence the link is stopped. The same reasoning holds for $B$. This proves all the assertions about $P$.
We use $4z_P^{\rm rev}$ only once, since the event $P$ exchanges
exactly the two outputs of the given link; the map from a stopped link
to its exchange event is injective. The two directions use
different copies of the gaps.
\end{proof}

For $t\ge2$ let
\[
 \lambda_t=\begin{cases}
 0.20244 & t=2,3,\\
 0.248  & t=4,\\
 0.264  & t=5,\\
 0.273  & t\ge6.
 \end{cases}
\]

For $t=2,3,4,5,6$, the last index representing every degree at
least six, use the following table. Its rows are lower and upper
bounds on $h_t$, a single-link payment and an increase.
\[
\begin{array}{c|rrrrr}
 t&2&3&4&5&6\\ \hline
 v_t&0.139904&0.08912&0.052&0.040&0\\
 u_t&0.13994&0.08918&0.0585&0.042&0.032\\
 e(t)&Z&0.140&0.163&0.173&0.180\\
 \delta_t&0&0.0075&0.0075&0.0075&0.0025
\end{array}
\]
For $a<b$ in this table put
\[
 T_{ab}=\frac{(1-1/\exp_{21}(v_a+u_b))^2}
 {(1-\exp_{21}(-2v_a))(1-\exp_{21}(-2u_b))},\qquad
 j(a,b)=10^{-6}\left\lfloor10^6\frac{2(T_{ab}-1)}{T_{ab}+1}\right\rfloor .
\]
Here $\exp_{21}(x)=\sum_{j=0}^{21}x^j/j!$. Set $j(a,a)=0$.

\begin{proposition}[payment from links; computer-assisted, \code{bound/linkcheck.py}]\label{g-prop:links}
In either direction delete the stopped single links from the
graph. Let $\mathcal A$ consist of swaps incident to the remaining links
and let $N_T$ count swaps in $\mathcal A$ with a terminal output. Set
$J_a=0$ at these terminal vertices. At the others set $J_a$ as
follows, truncating degrees at six only for the single links.
\begin{itemize}
\item At a double edge use the full saving
$J_a=\sum_{v\in a}L(2h_{d_v})-4L(p_a)$.
\item With just one remaining single link and degrees $i\le j'$
on that output, put $J_a=j(i,j')$.
\item With two single links sort all four degrees $i\le j'\le k\le l$
and put $J_a=j(i,l)+j(j',k)$.
\end{itemize}
Each $J_a$ is available from
$\sum_{v\in a}L(2h_{d_v})-4L(p_a)$.
If $\mathcal A\ne\varnothing$, then
\[
 4\sum_{a\in\mathcal A}\widehat z_a+0.32N_T+\sum_{a\in\mathcal A}J_a
    >\sum_{o\ \mathrm{remaining}}\ \sum_{v\in o}\epsilon_v .
\]
For a person of degree $d=2$, take $\epsilon_v=Z$.
For $d\ge3$ take $\epsilon_v=e(d)$ on a single link.
On a double link at $d\ge3$ take $\epsilon_v=\lambda_d$
if the third support size is four, and $\epsilon_v=e(d)+\delta_d$
otherwise.
The right sum counts the two outputs of each remaining link.
Increase $\epsilon_v$ by $\delta_d$ at \emph{both}
ends of any single link incident to a vertex of degree one
in the remaining graph, hence in particular for any such link in
the original graph. Apply the increase only once per person.
\end{proposition}
\begin{proof}
For two different truncated degrees $a<b$ the saving from
averaging the two charges is at least
$L(2v_a)+L(2u_b)-2L(v_a+u_b)$ by convexity, since $v_a>u_b$.
Taylor's theorem gives the lower bound $\log T_{ab}$ for this
expression, hence also $j(a,b)$ by
$\log t\ge2(t-1)/(t+1)$ for $t\ge1$. In particular $j(2,3)\ge0.047$.
At a swap the indicated pairs are disjoint, and averaging all
four can only increase the saving.

Within this proof abbreviate $\widehat z_a$ to $z_a$ and use
$B_a=(1-R_a)(e^{z_a}-1)$ with this convention.
First take a double edge $a,b$ and the eight people on it.
Both swaps have the same strict future. Indeed, the first
step of any personal chain above either swap is the next
change on one of its outputs, also a change on an output of
the other swap. Deleting the union of the two futures costs
$q+2h_1$ for $q=q_a=q_b$, since either swap has four members
of degree one after deleting the other's future. Write $R$
for the remaining history and let $d$ run over the eight
personal degrees with multiplicity. There are no gap reductions
here. With the full convexity savings the available amount is
\[
                   \sum_d L(2h_d)-8q .
\]
Call a person on this edge full if the third change exists
and has support size four. For degree two we need $Z$. For
a full person we need $\lambda_d$, and for a nonfull person
of degree at least three we need at most $w_d=e(d)+\delta_d$.

First suppose some person is nonfull. In the ideal restricted
to the four labels all eight people make either two or three
changes. The numbers of men and women making three changes
are equal, by counting incidences of events. Thus there are at
most six full people. If at least one swap is absent there
are three choices on the two swaps, and all strict successors
are absent. Otherwise include both, for cost $\sum_d h_d/2$.
Using $e^{-2h_1}\le 1/2$ gives
\[
 1<1.5e^{-q}+\exp(-\textstyle\sum_d h_d/2).
\]
Thus the available amount exceeds
\[
 \sum_d\log\frac{1+e^{-2h_d}}{1.5}
  +\sum_d L(4h_d)-8L\big(\textstyle\sum_d h_d/2\big).
\]
The last difference is nonnegative by convexity. For the
logarithm we check a lower bound of $0.15746$ at degree two,
$\lambda_3$ at degree three, $\lambda_d-0.0175$ for $d\ge4$
and $w_d+0.054$ for $d\ge3$. Hence a deficit is possible
only for a full person of degree at least four. If all nonfull
people have degree at least three, their total surplus covers
$6(0.0175)<2(0.054)$. If there is a degree two and any such
deficit, the last difference alone exceeds $0.108$. To see this,
first average the degree two and one degree at least four,
using
\[
 L(4v_2)+L(4u_4)-2L(2v_2+2u_4)>0.108 .
\]

Now suppose all eight people are full. Inside the four labels
the second changes form either one four-cycle or two disjoint
swaps. Indeed the first event after $a,b$ must alternate between
their outputs. If it uses just one output of each, neither
man who moves there can make his third change before both
other men make their second changes. His last possible partner
also needs to meet the other man of his original swap, who
has not yet met her. Once the first man takes her, he has exhausted his four
partners, so neither can move again on these labels. The two meetings cannot be simultaneous. Thus the other
two outputs must exchange before any third change.
In the two-swap case every third change is above both of these
swaps. Indeed no couple from one alone can exchange with the
other couple from the same swap, which would return a partner.

Test the two initial swaps and then their whole second layer.
If the latter is incomplete, all third changes and hence all
later events on these lines are absent. There are at most six
choices on the two layers, three omitting an initial swap and
at most three after including both. Each leaves at most $J(R)$
possibilities, since the two layers have no outside predecessors.
If both layers are included, the cost is
$\sum_d(h_d+h_{d-1})/2$. Hence
\[
 1<3e^{-q}+\exp\big(-\textstyle\sum_d(h_d+h_{d-1})/2\big).
\]
By convexity of $L$ the available amount now exceeds
\[
 \sum_d\left[L(2h_d)-L(4(h_d+h_{d-1}))-\log 3\right].
\]
Each summand exceeds $\lambda_d$. We check
$1-e^{-4(h_d+h_{d-1})}>3e^{\lambda_d}(1-e^{-2h_d})$
for $3\le d\le20$. For $d>20$ use $h_{d-1}\ge h_d$ and
$(1+e^{-2h_{20}})(1+e^{-4h_{20}})>3e^{\lambda_6}$.
This proves the claim for double edges.

\emph{Single links.}
After removing stopped single links and setting aside the double
edges, let $m_a$ count the remaining neighbors of $a$. Set
$z'_a=z_a+0.08$ if one output is terminal, and $z'_a=z_a$ otherwise.
Write $i$ for the sorted pair of degrees of a linked output,
truncating at six. Let $H_i$ be the mean of the two corresponding
upper bounds $u_t$, and let $W_i$ be the sum of their base payments,
using $0.15746$ in place of $Z$.
The type of the opposite output contains a two exactly when $i$
does. Thus its average weight is at most $H_{i^*}$, where
$i^*=(2,3)$ if $i$ contains a two, $(3,3)$ otherwise.

At each link receiving increases, place all increases for both
ends at one degree-one endpoint, preferring one with a terminal
output when possible. For each remaining vertex we claim
\begin{equation}\label{g-eq:link-star}
 (4-\tfrac54m_a)z'_a+\tfrac54\sum_{b\sim' a}z'_b+J_a >
       \sum_{i\text{ at }a} W_i+\text{increases placed at }a.
\end{equation}
Summing gives coefficient four on each remaining $z'_a$.
No gap used by Lemma~\ref{g-lem:opposite} occurs here.

We use Lemma~\ref{g-lem:extend} on lists of at most three swaps.
A reduced gap on such a list requires a single remaining link and
no terminal output at that vertex. Thus in its presence there is at
most one terminal vertex, since the center with two neighbors has
no terminal output. We may assume gaps are at most $0.58$ in the
absence of a terminal output, and $0.532$ otherwise. Indeed the demand
is at most $4(0.180)=0.72$ when $m_a=2$, and at most
$2(0.180)+4(0.010)=0.40$ when $m_a=1$.
Each coefficient is at least $1.25$, with an additional $0.10$
available if some swap in the comparison has a terminal output.
These bounds imply the claim immediately if a gap exceeds its cutoff;
for the cutoff $0.58$ this is $1.25\cdot0.58=0.725>0.72$.
For later use write $f_C(x)=(1-Ce^x)/(e^x-1)$ when $x>0$.
We use the order inequalities with larger values for any exponentials
of gaps when convenient. This preserves the strict inequalities
since all coefficients of such exponentials are positive.

All exponential bounds in the following tests use
$\exp_{21}(x)=\sum_{j=0}^{21}x^j/j!$ as a lower bound by Taylor's
theorem and $1/\exp_{21}(-x)$ as an upper bound where the denominator
is positive. In the single-link tests round the former down and
the latter up to multiples of $10^{-6}$. Denote the two rounded
functions by $\ell$ and $U$.

\emph{One remaining neighbor.}
Let the center $a$ have linked type $i$ and neighbor $b$.
Let $m,n$ denote the terminal-output indicators at $a,b$.
Write $x=z_a$, $y=z_b$. If \eqref{g-eq:link-star} fails then
$11x+5y\le4w$, where
\[
 w=W_i-J_a-0.22m-0.10n+
 \ind_{\{m=1\text{ or }n=0\}}
 \left(\sum_{t\in i}\delta_t+0.0075\,\#\{t\in i:t\ge3\}\right).
\]
Indeed the two outputs have the same count of members of degree at
least three. Set
\[
 \begin{gathered}
 r=\ell(-H_i-H_{i^*}-(m+n)\cdot0.34658-(2-m-n)\cdot0.13994),\\
 C=U(H_i-0.34657),\qquad D=U(H_{i^*}-0.34657).
 \end{gathered}
\]
Here $r\le R_aR_b$ and $C,D$ bound above the respective factors
$e^{-D(o)}$ for the two outputs.
Cover $0\le x\le 0.6$ by bisection. On an interval $[x_0,x_1]$
discard it if $11x_0\ge4w$. Otherwise use
$X=U(x_1)$, $Y=U((4w-11x_0)/5)$.
If $CY,DX<1$, multiplying the order inequalities for $a,b$ and
$b,a$ gives
\[
             (X-1)(Y-1)> r(1-CY)(1-DX).
\]
When this fails, discard the interval. Otherwise, or when
$\max(CY,DX)\ge1$, bisect. The program discards every interval
by depth 20 in all $14\cdot4$ cases.

In detail, the order $a,b$ gives $(1-R_a)(e^x-1)>R_a(1-R_b)(1-Ce^y)$,
since $C$ bounds $e^{-D(o)}$ on the output of $a$ linked to $b$, and the
order $b,a$ gives $(1-R_b)(e^y-1)>R_b(1-R_a)(1-De^x)$. On the interval
$e^x\le X$ and $e^y\le Y$, since $5y\le4w-11x_0$. When $CY,DX<1$ both
right sides are positive, and the product of the two inequalities gives
$(X-1)(Y-1)>R_aR_b(1-CY)(1-DX)\ge r(1-CY)(1-DX)$. In $w$ the terms
$0.22m$ and $0.10n$ are $2.75\cdot0.08$ and $1.25\cdot0.08$. The
increases are included whenever $m=1$ or $n=0$, which overcounts when
they might be placed at $b$, and the increase at the other end is at
most $0.0075$ per member of degree at least three, since $\delta_t\le0.0075$
for $t\ge3$ and the two counts agree.

\emph{Two remaining neighbors.}
Write $b,c$ for the neighbors of $a$, with output types $i,j$
at $a$ in this order. Put $x=z_a$, $y=z_b$, $z=z_c$ and let
$n=1$ if either neighbor has a terminal output, zero otherwise.
Failure of \eqref{g-eq:link-star} implies
\[
  6x+5y+5z\le 4w,\qquad w=W_i+W_j-J_a-0.10n.
\]
Start with $0\le x,y\le 0.6$. For each square of side $u$ and
lower corner $(x_0,y_0)$, put $z_1=(4w-6x_0-5y_0)/5$.
Discard it if $z_1\le0$. Otherwise take
\[
 X=U(x_0+u),\quad Y=U(y_0+u),\quad Z'=U(z_1).
\]
Set $p=\max(H_{i^*},H_{j^*})$ and put
\[
 \begin{gathered}
 r=\ell(-H_i-H_j),\qquad s=\ell(-p-n(0.34658)-(1-n)(0.13994)),\\
 D=U(H_i-0.34657),\qquad E=U(H_j-0.34657).
 \end{gathered}
\]
Thus $R_a\ge r$ and $R_b,R_c\ge s$.
Start with $b_0=c_0=s$ as lower bounds on $R_b,R_c$,
respectively. We give four successive rounds of improvements.

Use the fixed positive quantities
\[
 P=\frac{(1-R_b)(Y-1)}{R_b(1-R_a)},\qquad
 Q=\frac{(1-R_c)(Z'-1)}{R_c(1-R_a)}.
\]
In a round set
\begin{align*}
 f_b&=\min\{U(p-0.34657),U(-0.34657)/b_0\},&
 f_c&=\min\{U(p-0.34657),U(-0.34657)/c_0\},\\
 k&=1-f_b X,& m&=1-f_c X,\\
 g&=(1-DY)_+,& t&=(1-EZ')_+,\\
 A&=r g b_0/(Y-1),& B&=r t c_0/(Z'-1).
\end{align*}
The bound $f_b$ on the opposite discount factor follows from
$H(o_b)\le p$ and $H(o_b)\le p_b=-\log R_b$, and similarly for $f_c$.
The six orders of $a,b,c$ imply
\begin{align}
 X-1&> AP+b_0 BQ, & X-1&> BQ+c_0 AP,\label{g-eq:twoAF}\\
 P&> k+BQ, & Q&>m+AP,\label{g-eq:twoAM}\\
 P+Q&> L_0=\frac{2s}{1+s}(1-f_b f_c X).&&\label{g-eq:twoAL}
\end{align}
For example, in the order $a,b,c$ omit $b$ or $c$ from the list
when its corresponding $g$ or $t$ is zero. Divide by $1-R_a$ to
bound $X-1$ strictly below by
\[
 \frac{R_a(1-R_b)g+R_a R_b(1-R_c)t}{1-R_a}
 \ge AP+b_0 BQ.
\]
For $b,a,c$, omitting $c$ if $t=0$, division by $R_b(1-R_a)$
gives the first inequality of \eqref{g-eq:twoAM}. Interchange
$b,c$ for the other two orders. Finally use both links on
omitting $a$ last, ignoring any link between $b,c$. The order
$b,c,a$ gives $P/R_c+Q>1-f_b f_c X$. Adding the reverse order
of $b,c$ and using $1+1/R\le(1+s)/s$ for $R\ge s$ proves
\eqref{g-eq:twoAL}. The order $b,a,c$ gives the first inequality of
\eqref{g-eq:twoAM} even when $k<0$.

From the last two lines, lower bounds for $P,Q$ are
\[
 P_0=\max\{0,(k+B L_0)/(1+B)\},\qquad
 Q_0=\max\{0,(m+A L_0)/(1+A)\}.
\]
Also $(1-AB)P> k+B m$ and $(1-AB)Q>m+A k$.
For $AB<1$ use these to raise the two lower bounds where possible.
For $AB>1$ they give upper bounds $P_1,Q_1$. Discard the square
if $P_1<P_0$, $Q_1<Q_0$ or $P_1+Q_1<L_0$.
Otherwise in this case improve $b_0,c_0$ using
\[
 R_b\ge(1+(1-r)P_1/(Y-1))^{-1},\qquad
 R_c\ge(1+(1-r)Q_1/(Z'-1))^{-1}.
\]
Discard the square if either inequality in \eqref{g-eq:twoAF}
fails with $P_0,Q_0$ and the possibly improved $b_0,c_0$.
Otherwise, when $g>0$, the order $a,b,c$ above gives
\[
 R_b\ge 1-(1-r)(X-1-b_0 BQ_0)/(r g).
\]
Improve $b_0$ with this, and likewise $c_0$ when $t>0$ using
$1-(1-r)(X-1-c_0 AP_0)/(r t)$. All improvements of $b_0,c_0$
take the maximum with the old bound and round down to multiples
of $10^{-6}$. The coefficients $A,B$ are valid for any lower bounds
$b_0\le R_b$ and $c_0\le R_c$, so they remain valid after any
such improvement; they are recomputed on the next round. The bounds
$P_0,Q_0,P_1,Q_1$ and the improvements follow from
\eqref{g-eq:twoAF}--\eqref{g-eq:twoAL} by linear algebra. Squares
beyond the gap cutoffs need no list inequality, since the star holds
there immediately; so the inequalities are used only where
Lemma~\ref{g-lem:extend} applies, and the relaxed constants $0.48$ and
$e^{0.58}$ of its proof are asserted in \code{bound/linkcheck.py}.

After four rounds divide any surviving square into four equal squares.
The program \code{bound/linkcheck.py} discards all squares by depth
16 for all $\binom{15}{2}\cdot2$ cases. This proves
\eqref{g-eq:link-star} and the proposition.
\end{proof}

\subsection{Paying children at second support size four}\label{g-sec:cross}

Suppose $0\le V\le 0.190$. We show how to give $V$ to each child
whose second change has support size four.
We use the donor idea of versions 1.0 to 1.3 of this paper and a further application
of the first-omission argument. We will verify in Section~\ref{g-sec:pay}
that an exceptional event with exactly one child stopping can
supply $V$ if needed, or $2V$ if the other output of the initial
swap leads to a second exceptional event. No such reserve is used
more than once.

Let $A$ be the initial swap, $C$ the exceptional event and $y$
the fourth label in the second support of the child. If $y$'s first
event has support size four, it is an ordinary singleton. If the other
child stops, use the single payment $V$ from $C$. Otherwise use
the ordinary singleton calculation below. The past on the
other three labels consists of just $A,C$, so the exceptional
event associated to this singleton is unique. The two children
of $C$ can give rise to distinct singletons.

Otherwise $y$ must have entered by an exceptional event $D$ on
the other output of $A$. Run $A,C,D$ first within these four
labels. In men's notation these are $(u,v),(u,x),(v,y)$.
The resulting couples, man first, are
\[
 (u,x),\quad (v,y),\quad (x,v),\quad (y,u).
\]
Man $u$ can next take only woman $y$ and man $v$ only woman $x$.
Thus a further event using either must swap the first two couples.
An event using neither must swap the last two. After either swap,
two of the participants have exhausted the four labels and cannot
move again within them. Consequently the second changes of children
at support size four occur in $k\in\{1,2\}$ swaps, each joining one
output of $C$ and one of $D$, with different swaps using disjoint
outputs. These swaps are the next change on both outputs. They
require at most $2kV$ together. If any child stops at $C$ or
$D$, then $k=1$, and an exceptional event with exactly one child
stopping supplies the payment. Each such event belongs to only
one pair $C,D$, determined by $A$.

Suppose now all four children change again. Neither output of $A$
is linked in the graph on initial swaps. In the notation of
Lemma~\ref{g-lem:extend}, put $z=z_A$, $r=e^{-p_A}$ and
\[
 u_i=p_i-p_A,\qquad R_i=e^{-u_i},\qquad
 n_i=\frac{1-R_i}{e^{p_A}-1}
 \qquad(i=C,D).
\]
\begin{lemma}[children at second support four; proved by hand, with two comparisons checked by \code{bound/checkcash.py}]\label{g-lem:donor}
In this case
\begin{equation}\label{g-eq:residual}
 4z-2v_C-2v_D>2kV.
\end{equation}
\end{lemma}
\begin{proof}
The left side is the gap for $A,C,D$ together after the two charges
$2L(u_i)-2D(o_i)$ have been substituted. We use the signed $v_i$,
since a negative value leaves a surplus in the corresponding charge.

Set $B=e^z$, $x_i=e^{v_i}$, $P=e^{0.34658+0.08918}$.
From $q_i<L(p_i)$ as in
Lemma~\ref{g-lem:extend}, with $T_i=e^{-h_1-H(o_j)}$ for the
other output $o_j$, we have
\[
 \frac{x_i}{P}\le T_i x_i
 <\frac{r-rR_i}{1-rR_i}=\frac{n_i}{1+n_i},
 \qquad \frac{1}{n_i}<\frac{P}{x_i}-1 .
\]
Here every parent has degree at least three, so $H(o_j)\le h_3$.
Write $x=x_C$, $y=x_D$, $G=\sqrt{R_C R_D}$ and suppose
\eqref{g-eq:residual} fails, so $xy\ge B^2 e^{-0.190k}$.

\textbf{One shared swap:}
First we show $G>e^{-0.25}$. Put $p=p_A$,
$u=(u_C+u_D)/2$ so $G=e^{-u}$. From the two bounds on $T_i x_i$,
\[
 e^{-0.095}\le\sqrt{xy}<
 e^{h_1+p/2}\sqrt{\frac{(1-R_C)(1-R_D)}
 {(e^p-R_C)(e^p-R_D)}}
 \le e^{h_1+p/2}\frac{1-G}{e^p-G}.
\]
The last fraction under the radical is decreasing in $R_C+R_D$
at fixed product, by differentiation. For every parent degree
$j\ge3$ we have $h_{j-1}\le1.48h_j+0.00806$, directly for
$j=3,4,5$ and by $h_{j-1}\le0.042$ and the ratio $1.8$ thereafter.
Averaging over the four parents and four children yields
$u\le 0.148+0.74p$. Thus $u\ge0.25$ implies
$0.1378<p<0.179$. The last bound on $\sqrt{xy}$ then gives
\[
 e^{p/2}-e^{-0.148-1.24p}
 -e^{0.44158}(1-e^{-0.148-0.74p})<0,
\]
since $(1-G)/(e^p-G)$ increases with $u$.
But the left hand side is positive at $0.1378$ and its derivative is
at least $0.5+1.24e^{-0.148-1.24(0.179)}-0.74e^{0.44158}>0$.
This proves the claim.

Test $A,C,D$ in this order, stopping at the first omission. Once $A$ is included,
$C,D$ are disjoint minimal swaps. Omitting $C$ gives the bound
$r(1-R_C)e^{-v_C}$ as in Lemma~\ref{g-lem:extend}. If $D$ is
omitted after both $A,C$ are included, deleting the future of $D$
first gives the same saving $D(o_D)$ on $A$. Moreover the
indicated output of $C$ has only the change $C$ left after that
deletion and the removal of $A$. Its two members had degrees at
least two after removal of $A$ alone. Deleting $C$ therefore costs
at least $u_C+h_1-h_2$. On that output's parent, deleting $A$
after the cut also costs $h_2$ in place of at most $h_3$ before
the factor $1/2$. This is separate from $D(o_D)$, which uses
only the other output of $A$. The extra saving is therefore
at least $h_1-h_2+(h_2-h_3)/2\ge0.23199$.
The case where all three are present has factor $rR_CR_D$.
By induction,
\[
 1<(1-r)e^z+r(1-R_C)e^{-v_C}
       +rR_C(1-R_D)e^{-v_D-0.23199}+rR_CR_D .
\]
Put $a=e^{-0.095}$, $t=e^{-0.23199}$ and $R=e^{-0.25}$.
Then $xy\ge B^2a^2$. Since $v_i<z$ by Lemma~\ref{g-lem:extend}
and its proof, both $x,y$ exceed $Ba^2>t$.
Subtract the expansion of $1$ from the list inequality and
divide by $(1-r)n_C$ to get
\[
 R_C\frac{n_D}{n_C}(1-t/y)
 <\frac{B-1}{n_C}-1+1/x
 \le B(m/x-1),
 \qquad m=\frac{1+P(B-1)}{B} .
\]
Interchanging $C,D$ gives the other order. Hence $x,y<m$ and
multiplication, using $G>R$, yields
\[
 R^2<B^2\frac{(m-x)(m-y)}{(x-t)(y-t)}
 \le B^2\left(\frac{m-Ba}{Ba-t}\right)^2.
\]
Indeed $P<2$ implies $m\le B$, so $xy>mt$.
For fixed product $xy$ the fraction decreases with $x+y$,
as its derivative has the sign of $(t-m)(xy-mt)$.
Thus we can replace $x,y$ by $\sqrt{xy}$, then decrease
this common value to $Ba$.

Consequently
\[
 0<1+P(B-1)-a B^2-R(aB-t).
\]
But this expression is decreasing for $B\ge1$ and negative
at $B=1$, since the certificate checks
$P<(2+R)a$ and $1+Rt<(1+R)a$ (program \code{bound/checkcash.py},
which also checks $a^2>t$).

\textbf{Two shared swaps:}
Here $C,D$ have the same strict future, as each output next moves
at one of the two shared swaps. Cutting off this future leaves
each event with deletion cost $h_1+h_2$, counting the parents
at their second changes and the children at their first.
Thus $q_C=q_D=q$. Test $A$, then both $C,D$ if $A$ is present.
For each of the three outcomes where at least one of $C,D$ is
omitted, the common strict future is absent. Cut it off and fix
the decisions on $A,C,D$. These three events are an ideal, so
the remaining history is order-convex. The total decrease in $F$
is $q+3h_1+h_2$, since after removing that future the three
events together cost $4h_1+2h_2$. Consequently
\[
 1<(1-r)B+3e^{-q-3h_1-h_2}+rR_C R_D .
\]
Put $M=\sqrt{(1-R_C)(1-R_D)}\le1-G$ and
$U=3e^{-2(0.34657)-0.139904+0.08918}$. We have
\[
 \sqrt{xy}=M e^{q+h_1-p_A/2}\ge Be^{-0.190},\qquad
 \frac1{\sqrt{n_C n_D}}<\sqrt{(P/x-1)(P/y-1)}
 \le P e^{0.190}/B-1 .
\]
The second inequality uses $x+y\ge2\sqrt{xy}$.
Subtracting $1-r$ and $rR_CR_D$ from the branching comparison
and dividing by $rM$ now gives
\[
 1+e^{-2(0.13994)}\le1+G\le\frac{1-G^2}{M}
 <(B-1)(P e^{0.190}/B-1)+U e^{0.190}/B .
\]
Here $u_i\le2h_2$ and $p_A/2\le h_3$. The right hand side is
decreasing for $B\ge1$, since $(P-U)e^{0.190}<1$, and is smaller
than the left hand side at $B=1$. This is a contradiction.
\end{proof}
Thus after paying the children,
a strictly positive gap remains at this unlinked swap together
with its exceptional events. All reserves and gaps are used in
just the direction in which they were defined.

\subsection{Paying through a fourth label}\label{g-sec:chain4}

Assume $0\le V\le 0.190$. Let $A$ be an initial swap followed on
one output by an exceptional event $C$ at which both children
change again. Suppose a child's second support has size four and
its fourth label first moves at an ordinary singleton $Y$.
We will pay $V$ to each such child.

Write $K$ for the average of $h_d$ on the other output of $A$
and $H$ for the average on the parent output. The strict past
of $Y$ consists of $A,C$, since these are the only events on
the first three labels and both have to precede $Y$. Indeed its
support has size four and is contained in the indicated four
labels. Conversely every ordinary singleton whose strict past
is $A,C$ moves at least one output of $C$ directly and gives a
second support of size four to its child. Count by $k_Y$ all
children having this fourth label in a second support of size
four. Their next changes after $C$ are at or above $Y$, and
$\sum_Y k_Y\le2$.

Put $D_Y=h_1-K$ if the other output of $A$ is assigned to $Y$,
and $D_Y=0$ otherwise. There is at most one assigned $Y$. An
unassigned $Y$ has $k_Y=1$ and is a swap. To see this, run
$A,C$ first in these four labels. In a notation listing the man
first the couples now are
\[
 (u,x),\quad (x,v),\quad(v,u),\quad (y,y).
\]
The output $(v,u)$ cannot move in this four-label ideal, as its
next change there would give an assignment to $Y$. Indeed the
only possible other next change of support below four there
would use the fourth label before $Y$. Of the remaining men
$u,x$, each can take only woman $y$, so exactly one of their
couples swaps with $(y,y)$ and the other cannot move there.

For this subsection write
\[
 p=p_C,\qquad x=p_C-p_A,\qquad
 y=p_Y-p_C,\qquad
 w_Y=q_Y-L(y)+D_Y+k_Y V/2.
\]
In particular $0<y\le2h_1$ when $Y$ is unassigned, by counting the new couple and the one output
moved by $Y$. For all these $Y$ we use the charge
\begin{equation}\label{g-eq:chaincharge}
               2L(p_Y-p_C)-2D_Y
\end{equation}
in place of any previous charge for the singleton.
The difference between this charge and $2q_Y$, after also
paying $k_Y V$, is $-2w_Y$.

\begin{lemma}[fourth labels; proved by hand, with the numerical comparisons checked by \code{bound/chaincheck.py}]\label{g-lem:chain4}
\begin{align}
 4z_A-2v_C-2\sum_Y w_Y&>0 &&\text{if there is an assigned }Y,
       \label{g-eq:chainassigned}\\
 -v_C-\sum_Y w_Y&\ge-(v_C)_+
                &&\text{otherwise}.\label{g-eq:chainfree}
\end{align}
\end{lemma}
\begin{proof}

Deleting the future of $Y$ and then including $C$ costs at least
\[
 q_Y+p+D_Y+k_Y(h_1-h_2).
\]
In fact deleting $A,C$ after this cut gives the extra $D_Y$ on
the assigned output if any. Each indicated output of $C$ now
has no later change. Its two members cost $h_1$ together in
deleting $C$ after $A$, in place of $(h_t+h_{a-1})/2\le h_2$,
where $t,a$ are the child and parent degrees. On each such
output the gain is also at least $h_1-p$.

First suppose some unassigned $Y$ has $w=w_Y>0$. Then
$q_Y>L(y)-V/2$, and since $q_Y<L(p+y)$ we have $L(y)-V/2<L(p+y)$, that is
\[
 1-e^{-p}<(e^{V/2}-1)(e^y-1).
\]
Using first $y\le 2h_1$ gives $p<0.106$. Write $t,a$ for the
degrees on the output moved by $Y$. Its contribution to $y$ is
$(h_{t-1}+h_{a-2})/2$, whereas $p\ge(h_t+h_{a-1})/2$.
The ratio $h_1/h_2\le2.48$ and all other successive ratios
are at most $1.8$. Also $t=2$ and $a=3$ cannot occur together,
since then $p\ge h_2$. Hence at least one member of this output
changes again after $Y$, as does the new partner received at $Y$.
The two new people therefore contribute at most
$(h_1+h_2)/2<0.244$ to $y$. Using $y\le0.244+2.48(0.106)$
gives $p<0.069$. Now both $t$ and $a-1$ exceed two, since
$h_2/2>0.069$. Both members of the output change again after $Y$,
so both people received at $Y$ change again, and each contributes at
most $h_2/2$ to $y$. Using $y\le 0.14+1.8(0.069)$ gives $p<0.031$.
Set $s=e^{-p}$, $t'=e^{-p-y}$. From
$q_Y<L(p+y)$ we get
\[
 (s-t')/(1-t')>e^{-p-V/2+w}>e^{-0.126},
 \qquad (s-t')/(1-s)>7.4,
\]
the second because $(s-t')/(1-s)=x'/(1-x')$ with $x'=(s-t')/(1-t')$, and
$x'/(1-x')>1/(e^{0.126}-1)>7.4$.
Test $C$ and, if present, $Y$. Omitting $Y$ after including
$C$ saves at least $h_1-p>V/2+0.220$ beyond $p+q_Y$.
Since $e^{-p-q_Y}=(s-t')e^{V/2-w}$, the extra saving of $V/2+0.220$
gives the middle term below. Consequently
\[
 1<e^{-q_C}+(s-t')e^{-w-0.220}+t',
 \qquad e^{-q_C}>(1-s)\bigl(1+7.4(1-e^{-0.220})\bigr).
\]
The bracket exceeds $e^{0.34658+0.54}$. As
$L(p)\le L(x)$, this gives $v_C<-0.88658+D(o)\le-0.54$, using
$D(o)\le h_1$. Meanwhile
$\sum_Y w_Y<h_1+V<0.54$ by $q_Y<L(p+y)$, proving both claims.

We may now drop the nonpositive $w_Y$ on unassigned events.
If there is an assigned event, take that $Y$ and write
$k=k_Y$, $w=w_Y$, $v=v_C$, $z=z_A$, $r=e^{-p_A}$,
$s=e^{-p}$, $t'=e^{-p-y}$. Put
\[
 n=(r-s)/(1-r),\quad m=(s-t')/(1-r),\quad
 d=k(0.206-0.095),\quad T=e^{-0.716-0.095k}.
\]
Test $A,C,Y$ in that order, stopping at the first omission.
For $C$ use Lemma~\ref{g-lem:extend}, and for $Y$ use the gain
above and $h_1-h_2\ge0.206$. We obtain
\[
 e^z-1>n(1-e^{-v})+m(1-e^{-w-d}).
\]
Suppose $2z\le v+w$. Since $v<z$ by Lemma~\ref{g-lem:extend},
we have $w>z>0$ and $v>-w$. Furthermore
$p+D_Y=H+x+h_1\le h_3+2h_2+h_1<0.716$.
Thus $q_Y<L(p+y)$ gives $(s-t')/(1-t')>Te^w$ and hence
\[
 \frac m{1+n}>\frac{Te^w}{1-Te^w}.
\]
For $k=1,2$ we have $4T(1-Te^{-d})>1$, so that
$T e^{2w}-e^w+1-Te^{-d}>0$. Equivalently,
\[
 \frac{Te^w}{1-Te^w}(1-e^{-w-d})>e^w-1 .
\]
The list inequality now gives
$e^z-1>-n(e^w-1)+(1+n)(e^w-1)$, a contradiction.
This proves \eqref{g-eq:chainassigned} and \eqref{g-eq:chainfree}.
\end{proof}

In \eqref{g-eq:chainassigned} the two outputs of $A$ have second
support sizes three and four, with an assignment. The swap has
no link and no second support of size five. It cannot supply
a stopped link in the opposite direction, since $C$ is a
nonterminal strict successor. Thus its full gap is available.
In \eqref{g-eq:chainfree} the reduced gap at $A$ is unchanged,
even if it is used for links or a five-label payment. The use
of $(-v_C)_+$ in Lemma~\ref{g-lem:common} requires both children
to have second support size five and cannot occur here.
There is one simultaneous case. Suppose two exceptional events on
$A$ both have continuing children, and $k'$ of their output pairs
meet at support size four, requiring $2k'V$ in
\eqref{g-eq:residual}. Ordinary fourth labels for other children
of these two events necessarily have unassigned singletons.
If all their $w_Y$ are nonpositive, the residual bound suffices.
Otherwise one exceptional event has $v_C<-0.54$, while the
other has $v<z_A$. The joint difference before these payments
therefore exceeds $1.08$, whereas $2k'V+2\sum_Y w_Y\le4V$,
as each of the four children is counted at most once.

\subsection{An extra payment at support size five}\label{g-sec:extra5}
Call a line \emph{initial} if it starts with an initial swap. On any
line write $s_i$ for the support size at its $i$th change. In
Section~\ref{g-sec:pay} we shall provide at least $0.20244$ for each member of
an assigned output. Fix one direction and put $\omega=0.010$. Set aside $2\omega$
from each person whose first support has size five. For a person
of degree $d\ge3$ put $e_5(d)=e(d)+\delta_d-\omega$, so the values
for $d=3,4,5,\ge6$ are $0.1375,0.1605,0.1705,0.1725$, respectively.

\begin{lemma}[support five; proved by hand]\label{g-lem:extra5}
On each initial line with second support size four and third
support size five, the payment $e_5(d)+\omega$ is available from
the links, the assigned outputs and these set-asides, simultaneously.
\end{lemma}
\begin{proof}
For an assigned output the payment of at least $0.20244$ per
person suffices, since $0.1725+\omega<0.20244$. For a double link
the payment is exactly $e(d)+\delta_d$. For a single link with
a degree-one endpoint, Proposition~\ref{g-prop:links} already pays
at both ends since $e(d)+\delta_d=e_5(d)+\omega$ by the definition
of $e_5(d)$. The isolated link treated in
Lemma~\ref{g-lem:second5} below will be paid separately, including
this same increase once.

In this argument we can take degrees after removing stopped
single links. A link with a third change survives that removal,
and no person uses both an increase from the proposition and
a singleton payment for the same third change.

It remains to consider a single link between two swaps $A,B$ of
graph degree two. At the third change of a person in question,
the five labels comprise those of $A,B$ and one more label $x$.
The first event of $x$ lies in this past, and no label of $A,B$
is new there. The support of that event consists of $x$ and
one or both of the two label pairs, since the two labels of
each swap have the same first event. If its size were three,
the event would be exceptional and would consume one output
of $A$ or $B$, impossible since both outputs of each are linked.
Thus $x$ is a singleton of first support size five.

The two members of $x$ supply $4\omega$. Their first event
determines the two initial swaps in its past, hence the unique
single link between them. At most the four people on that link
can draw $\omega$ each from this singleton. Each such person
has just one third change. This proves the simultaneous claim,
with all payments and set-asides indexed by direction.
\end{proof}

\subsection{Transfers within a set of five labels}\label{g-sec:second5}
For a person making change $i$ at support size five, use a key
$(q,i,w,u)$. Here $q$ is the type of the preceding prefix in the
table of Section~\ref{g-sec:prefix}, with a dash for the empty prefix.
A potential partner enters the support when that person's starting
label first appears in it. The multiset $w$ records the entry indices
of people already in the support but never yet met, just before
change $i$. The starting partner counts as met. Finally $u$ is the
entry index of the partner acquired at $i$, possibly $i$ itself.
All this information depends only on the past through change $i$.

For each set $T$ of five labels count occurrences at support
exactly $T$ with previous type $\mathrm A$ or $\mathrm F$, writing
their respective counts as $a_T,f_T$. Let $b_T$ be true if some
previous type is $\mathrm P$ or $\mathrm C$ there. Let $k_T$ count keys with type $\mathrm P$ at $i=3$. Let $l_T$ count keys of type $\mathrm P$ at $i=4$ and
$m_T$ count keys of type $\mathrm S$ at $i=3$. Put
\[
 B(T)=
 \begin{cases}
 1.20 & a_T=8,\\
 0.80 & a_T=6\text{ and }b_T,\\
 0.24 & a_T=4\text{ and some }\mathrm C\text{ key has }u=1,\\
 0.24+0.08k_T & a_T=2,\ f_T=2\text{ and }b_T,\\
 0.34+0.08k_T & a_T=2,\ f_T=4\text{ and }b_T,\\
 0 & \text{otherwise}.
 \end{cases}
\]
If $a_T=2$, $f_T=4$ and $k_T=m_T=2$, increase
the last positive entry to $0.536+0.044l_T$.
In that starred case define $j$ to be the number of
$\mathrm S$ keys at index four, and $k$ to be the number of
$\mathrm L$ keys there at index four. Put $l=(k-2)_+$. Add
$A_{l_T,j,l}/1000$, where the rows and columns are
$l_T,j=0,1,2$ respectively and the three matrices are indexed
from left to right by $l=0,1,2$.
\[
 \begin{pmatrix}0&8&15\\3&13&22\\5&16&26\end{pmatrix},\qquad
 \begin{pmatrix}22&31&38\\25&35&44\\27&38&49\end{pmatrix},\qquad
 \begin{pmatrix}44&53&61\\47&58&67\\49&61&72\end{pmatrix}.
\]
Further changes to this bound in Lemmas~\ref{g-lem:cffp}, \ref{g-lem:common}
and~\ref{g-lem:assignedextra} will be made separately.
\begin{lemma}[five labels; computer-assisted, \code{bound/checkfive.py}, \code{bound/checkplus.py} and \code{bound/payments.py} called by \code{bound/verify.py}, and by hand]\label{g-lem:second5}
Give each key on five labels a signed number $\tau(q,i,w,u)$.
Suppose the sum over all changes at support size five in each
history on five labels is at most $B(T)$ for its label set $T$.
Then every key at size five in an arbitrary history occurs in
the table, and the sum of the signed payments is at most
$\sum_T B(T)$ in that direction. In a minimal counterexample the
reduced gaps of pairs of initial swaps pay all positive
$B(T)$ with strict surplus. These same gaps can simultaneously
pay the link charges incident to the pairs, including the
increase in Lemma~\ref{g-lem:extra5}. A pair with $a_T=4$ may also use a convexity saving as described below. No gap used in
Lemma~\ref{g-lem:opposite} or \eqref{g-eq:residual} is needed.
\end{lemma}
\begin{proof}
Fix a direction and any set $T$ of five starting labels. The
events $e$ with $S(e)\subseteq T$ form an ideal $I$, since $f\le e$
implies $S(f)\subseteq S(e)$. If a person with label in $T$ takes
part in an event $f$ outside $I$, every later event of that person has
support containing $S(f)\not\subseteq T$, so all of that person's
events in $I$ precede all of his or her events outside $I$. Running $I$
first, in the original order, and discarding all later events therefore
gives every participant of a retained event the same current partner,
the same set of earlier partners and the same supports. Each retained
event is still a cycle without returns, and the couples outside $T$
never move, so deleting them leaves a history on five couples. The key
data of a retained occurrence are read from the person's own past,
which lies in $I$, so they are unchanged, and so are the counts and the
flag. Its support has size five precisely when the original support was
$T$. Summing the comparisons over $T$ uses each occurrence of support
size five once. Every partial history on five couples occurs in the
enumeration below, so every key of an actual history is in the table.
The reverse of a history without returns is again one, so the same
holds in the other direction.

Suppose $B(T)>0$. Each $\mathrm A$ occurrence comes from a person
on an output of an initial swap, making a second change at $T$.
These occur in pairs. Each $\mathrm F$ comes from a person on
such an output making a third change at $T$ after a second
change at support size four. These two kinds are disjoint among
people. The flag $b_T$ requires an exceptional event, hence two
additional parents on an initial output of second support size
three. Counting these two people when the flag is true, there
are at least six distinct participants in initial swaps. Thus
there must be exactly two initial swaps in $T$, say $a,b$.
Their four labels occur together in pairs in any event support
that meets them, because the first event of either label of a
pair is that swap. Any event of support $T$ lies above both
swaps. If $b_T$ is true, an exceptional event in this ideal
has used one output of one swap and the fifth label.
Call that swap $a$.

For now exclude $a_T=4$. For $a_T=8$ all four outputs make their second changes at $T$.
For $a_T=6$ with $b_T$ three do and the fourth has the exceptional
event. There are no links incident to these swaps. For $a_T=2$
in the two other positive cases, one output has the exceptional event,
another makes its second change at $T$, and at least one person has
second support of size four and third support $T$.
The support of size four must contain both swaps, since there is just
one extra label. By Lemma~\ref{g-lem:assignment} it gives a link
between $a,b$, using up the two remaining outputs. This single
link is an isolated component. The output with second support
$T$ is on $b$. When $f_T=4$ all four linked people have degree
at least three. When $f_T=2$ at least one person on each linked
output has degree at least three, since the link exchanges them
and the resulting partners move together.

Neither swap has two exceptional outputs. The linked cases
are disjoint from the unlinked ones. Either endpoint of the
isolated link determines the other and hence the unique second
support of size five on their outputs. This fixes $T$. Both
endpoints have a member of degree at least three, excluding
the use of either swap in Lemma~\ref{g-lem:opposite}.

In the unlinked cases each swap has at least one output with
second support $T$, and every output with second support of
size five has that same support. Thus neither swap can occur in
another of these four cases. Neither can be the swap whose gap is
spent by Lemma~\ref{g-lem:opposite}.
Indeed, such a swap has only two strict successors, terminal
swaps each taking one of its outputs directly. The other swap
of our pair has an output whose second event has support $T$.
This is a strict successor of both, so would have to take an
output directly from each. Its support would have size four.

For the ordered pair of swaps $a,b$, put $x=\widehat z_a$ and
$y=\widehat z_b$.  We claim $x+y>z$, with the constants in the
following table.  Here $p$ bounds $p_a+p_b$ from above and
$c,d$ bound the additional savings upon omitting $a,b$, respectively,
when they occur second in the list.
\[
\begin{array}{cc|cccc}
 a_T&f_T&p&c&d&z\\ \hline
 8&0&0.55976&0.413&0.413&0.30\\
 6&0&0.55976&0.413&0.206&0.20\\
 2&2&0.509-0.025k_T&0.438&0.232+0.025k_T&0.225+0.020k_T\\
 2&4&0.45824-0.025k_T&0.463&0.257+0.025k_T&0.25+0.020k_T\\
 2&4^*&0.35824-0.015l_T&0.513&0.307+0.015l_T&0.299+0.011l_T
\end{array}
\]
In the first two rows use $D(o)\ge 0.34657-0.13994$ on each
forced output, with both outputs forced in at least one order.
In the third row each linked output has average weight at
most $(0.13994+0.08918)/2=0.11456$, hence saves at least $0.232$.
Omitting $a$ after $b$ saves at least another $0.206$ on the
other output of $b$. For the sum of the two $p$'s we have
$2(0.11456+0.13994)=0.509$.
In the fourth row every linked participant has degree at least
three. Thus $p_a+p_b\le2(0.13994+0.08918)$, a forced link
saves at least $0.34657-0.08918$, and there is a second forced
output in one order.

In both linked cases each of the $k_T$ parents on $a$ makes a third change
at support $T$, so $0\le k_T\le2$. This lowers the bound on
$p_a+p_b$ by at least $(h_2-h_3)/2\ge 0.025$ per such parent
relative to the degree-two upper bound (or use
$(0.13994-0.08918)/2$). If $b$ is omitted second, that third
change is deleted. Including $a$ then costs at least $h_2/2$
on that person in place of $h_d/2$, a saving of at least $0.025$.
The parent output is distinct from the linked output. This simply
improves the omission term of Lemma~\ref{g-lem:list}, by the same
deletion calculation. The proof of Lemma~\ref{g-lem:extend} changes
only the all-present term and bounds the reduction of omission
terms even with any extra nonnegative savings. This proves the improvements in rows three and four.
The starred row applies when $f_T=4$ and $k_T=m_T=2$.
Both members of the other output on $b$ have also made
third changes, lowering the sum bound by at least $0.050$ and
raising its saving by the same amount. Each of the $l_T$
parents making a fourth change at $T$ now counts with $h_4$
in place of $h_3$ in an upper bound on weight. In addition to
the $0.025$ already used, this lowers the sum bound and raises
the saving on $a$ by at least $(h_3-h_4)/2\ge 0.015$ per person.
The two parents are the only possible contributors to $l_T$.

To prove the claim, suppose $x+y\le z$. Both order inequalities
apply, since $x,y\le 0.532$. In the first row neither gap
is reduced, in the second use the additional two-swap case of
Lemma~\ref{g-lem:extend}, and in the remaining rows use its linked case with the savings just proved. Put $r=\exp_{21}(-p)$,
$C=1/\exp_{21}(c)$ and $D=1/\exp_{21}(d)$, so $r\le R_aR_b$ and
$C,D$ bound the two exponential discount factors from above.
Multiplying the two order inequalities and canceling the
positive factors gives
\[
 r f_C(x) f_D(y)<1.
\]
Increase one argument to make $x+y=z$. The two functions stay
positive and are decreasing, since $e^z\max(C,D)<1$. Set
$X=e^x,Y=e^y$. Multiplying out gives
\[
 (1-rC)X+(1-rD)Y < (1-r)+(1-rCD)e^z.
\]
By the arithmetic--geometric mean inequality the left side is
at least $2\sqrt{(1-rC)(1-rD)e^z}$. In all rows the
program \code{bound/verify.py} checks, with directed $\exp_{21}$ bounds,
\[
 4(1-rC)(1-rD)\exp_{21}(z)>
 \left((1-r)+(1-rCD)/\exp_{21}(-z)\right)^2,
\]
a contradiction.

The first two rows give $4(x+y)>1.20,0.80$, respectively. In the third and
fourth rows $4(x+y)$ is strictly greater than $0.90+0.08k_T$ and $1+0.08k_T$,
respectively. In the starred case it exceeds $1.196+0.044l_T$. For a linked person of degree three
we need at most $0.1475$ if the third support is $T$. Every
linked person needs at most $0.1825$ including any increase.
Let $m$ be the number among the $f_T$ people who have degree
at least four. We record a refinement of the last three rows.
If at least $l$ of these higher degrees occur on each of the
two linked outputs, in addition to the bounds used in a row
we may decrease $p$ by $0.030l$ and increase both $c,d$ by
$0.015l$. Indeed each such person was counted using $0.08918$
instead of $0.0585$, with coefficient one half in the weight
and in the saving. These changes concern only the linked people,
disjoint from the previous refinements. The program repeats the
same comparisons with the following increases in $z$.

For $f_T=2$, if the other new couple after the link also
moves again, the fourth row applies and
$0.24+4(0.1825)<1$ suffices. Otherwise that couple costs at most
$2(0.15746)$. If $m\le1$, the total cost is at most
$2(0.15746)+0.1475+0.1825<0.66$. If $m=2$, the two people
having third support $T$ come from different linked outputs.
Use $l=1$ in the third row and increase $z$ by $0.005$, which
covers $2(0.15746)+2(0.1825)\le0.66+4(0.005)$.

For $f_T=4$ take $l=(m-2)_+$, which is at most two and
guaranteed on each output. In the fourth and starred rows
increase $z$ by $0.00875l$. The resulting amount covers the
link since $2(0.1475+0.1825)=0.66$ and $0.1825-0.1475=4(0.00875)$.
For the starred row with additional payments, instead use
$l=(k-2)_+$ from the key counts. The four linked people made
their third changes at $T$ and $k$ of them make a fourth
there. Hence at least $l$ of these higher degrees occur on
each linked output. For the actual demand if a linked person
has no fourth change at $T$, a later fourth change outside
$T$ is still possible. Accordingly in this comparison take
$l'=(m-2)_+\ge l$ using all degree-four-or-higher members of
the link. The two $\mathrm S$ lines on $b$ are distinct from
the link and the parents. On $j$ of them the fourth change
at $T$ lowers the weight bound from $0.08918$ to $0.0585$,
saving at least $0.015$ per member in both $p$ and $c$.
Check all 27 choices of $l_T,j,l'$ for
\[
\begin{aligned}
 p&=0.35824-0.015(l_T+j+2l'),&
 c&=0.513+0.015(j+l'),\\
 d&=0.307+0.015(l_T+l'),&
 z&=(1.196+0.044l_T+0.035l'+A_{l_T,j,l'}/1000)/4.
\end{aligned}
\]
These comparisons cover the actual demand since
$A_{l_T,j,l'}\ge A_{l_T,j,l}$ and the link needs at most
$0.66+0.035l'$. The program checks the monotonicity too.
Thus in every case we can pay both the bound $B(T)$ and
the isolated link. Remove this
component before applying Proposition~\ref{g-prop:links} to the
others. Its proof adds the inequalities component by component,
so this removal does not affect any other payment.

Consider now $a_T=4$ with a $\mathrm C$ key of $u=1$.
As above there are two initial swaps $a,b$ in $T$ and the
exceptional event on an output of $a$ using the fifth label.
The indicated child acquires someone whose label was in the
child's first support but whom the child did not meet then or
at the start. This person belongs to the other output of $a$.
That output must therefore have moved by the change at $T$.
Its second support cannot have size three, by
Lemma~\ref{g-lem:three}. If it had size four, both swaps would
belong to this support and it would give a link between them.
Together with the exceptional event this leaves only one output
for the two required second changes at $T$. Thus $a$ has one
such output and $b$ has the other.

Neither $a$ nor $b$ has two exceptional events. The same
strict-successor argument as in the unlinked cases excludes
Lemma~\ref{g-lem:opposite} for both swaps. Neither occurs in
the preceding four cases. Indeed, the isolated link cases
require each swap to have a link and only one swap to have
second support size five, with both swaps present in that
support. The other cases require all outputs of second support
size five at either swap to have the same support, with
$a_T\ge6$. In the present case $a$ has no link, and $b$
has at most one. The swap $a$ occurs here only once, since
its unique output of second support size five fixes $T$.
A swap used as $b$ can occur twice only if both of its
outputs have second support size five, once for each output.

Put $x=\widehat z_a$, $y=\widehat z_b$. If $b$ has no remaining
link after stopped links are removed, we have
$p_a+p_b\le h_1+3h_2\le0.767$. Each omission forces the second
event at $T$ on the other swap, saving at least $0.206$.
We use just $4x+2y>0.24$, leaving half of $b$'s gap available
for its possible second use.

Otherwise $b$ has precisely one remaining link and no terminal
output. Both $a,b$ have a member of degree at least three,
respectively the parent moving with a child and a person on a
nonstopped link. Thus $p_a+p_b\le3h_2+h_3\le0.509$.
The parent in question has third support $T$. Indeed the child
moves again by the indicated meeting, and any change beyond the
exceptional event in the ideal on $T$ must introduce both labels
of $b$. As in the linked rows, omitting $b$ after $a$ contributes
an additional saving of $(h_2-h_3)/2\ge0.025$ at the parent.

In the proof of Proposition~\ref{g-prop:links} replace the
comparison~\eqref{g-eq:link-star} centered at $b$
by a joint comparison with $a$. The demand at $b$, including
all increases placed there, is at most $2(0.1825+0.0075)=0.38$.
If $a$ has a member of degree two, use a convexity saving
$J=0.047$ at this unlinked swap, since at least one parent has
degree at least three. In this case the savings on omitting
$a,b$ after the other swap are at least $0.206,0.231$, respectively.
Otherwise put $J=0$. Both members of the output of $a$ with
second support $T$ now have degree at least three, so the
corresponding savings are at least $0.206,0.282$.
We have $4x+(11/4)y+J>0.38+0.24$.
All coefficients in neighboring comparisons are unchanged.

Here are the details of the three numerical comparisons just used.
For any of them, let $p$ denote the upper bound on $p_a+p_b$ and
$c,d$ the savings when omitting $a,b$, respectively. If either
gap is above $0.532$, the claims are immediate. Otherwise the
two orders give the necessary inequality
$(X-1)(Y-1)>\ell(-p)(1-U(-c)X)(1-U(-d)Y)$ whenever the two
factors on the right are positive, for upper bounds
$X\ge e^x$, $Y\ge e^y$. This is the same test as for one
neighbor in Proposition~\ref{g-prop:links}. For a hypothetical
$A x+B y\le w$ with $A,B>0$ bisect $[0,0.6]$ for $x$,
discarding $[x_0,x_1]$ when $A x_0\ge w$, and otherwise
testing $X=U(x_1)$, $Y=U((w-Ax_0)/B)$. The program
\code{bound/checkplus.py} discards all intervals by depth 18.
\end{proof}
\begin{lemma}[one more five-label allowance; proved by hand, with the cases checked by \code{bound/checkplus.py}]\label{g-lem:cffp}
When the four keys at $T$ have types $\mathrm C,\mathrm F,
\mathrm F,\mathrm P$, increase $B(T)$ by $0.060$. Assume $V\ge0.060$.
\end{lemma}
\begin{proof}
There are exactly four personal changes at support $T$, hence
one swap. The five-label enumeration also checks that the
$\mathrm C$ and $\mathrm P$ entries have indices two and three
respectively. One incoming couple consists of the child and the
parent. The other consists of the two $\mathrm F$ people. These
two cannot have started at the same initial swap, since all four
possible partnerships on its two labels have already occurred by
that swap, whereas this couple was formed at their second change.
There are therefore two initial swaps $a,b$, each contributing
one output to a link between them. The exceptional event $C$ must
use the fifth label and one output of $a$, say. Thus the link
is single and $a$ has exactly one neighbor. So does $b$ unless
its other output also has a remaining link. The link is not
stopped since two of its people move again.

The swap $a$ fixes $T$ by its exceptional event and its link.
It has no output with second support of size five. Thus it is not
a peer in the $a_T=4$ case of Lemma~\ref{g-lem:second5}. Its link
also cannot be removed as an isolated pair there. Such a removal
would require either that $a$ have an output with second support
of size five or that $b$ have one with support $T$, while $a_T=0$.
Our new payment changes only the comparison centered at $a$,
keeping all coefficients of gaps in \eqref{g-eq:link-star} unchanged.

If the other child stops, use the reserve $V$ of the mixed case
in Section~\ref{g-sec:pay}. Its only continuing child moves at
support size five, so no size-four payment uses this reserve.
Otherwise write $i$ for the linked degree pair at $a$ and
$j=(j_1,j_2)$ for the parent pair, both sorted and truncated at
six. In particular $j_1\ge3$. Put $n=1$ if $b$ has a terminal
output, zero otherwise. In the notation of the one-neighbor
comparison use $m=0$, replacing the bound on $p_a+p_b$ by
\[
 p=H_i+H_j+H_{i^*}+n(0.34658)+(1-n)(0.13994).
\]
If $b$ is omitted after $a$, the third change of the indicated
parent is deleted. Hence as in Lemma~\ref{g-lem:second5}, in addition
to the saving $0.34657-H_i$ on the linked output use
$(v_2-u_{j_1})/2$ on the parent output. The saving in the other
order is at least $0.34657-H_{i^*}$.

We replace $J_a$ in the one-neighbor comparison as follows.
When $j_2=6$ retain the original saving on the linked output.
Also take $0.04$ if $j_1=3,4$ or $0.005$ if $j_1=5$ from averaging
the two parents. The program \code{bound/verify.py} checks these amounts against
$j(j_1,j_2)$, where the function $j(\cdot,\cdot)$ is that of
Proposition~\ref{g-prop:links}. No signed balance of $C$ is used
in this case.

For $j_2\le5$ use the two pairs of extreme degrees on $i,j$
as in the two-neighbor comparison, in place of the single pair
used there for a one-neighbor vertex. Also take a lower bound
for $(-v_C)_+$, half the available surplus from the substitution
at $C$. Indeed $a$ is linked, so it does not enter
\eqref{g-eq:residual}. Its other child could use an unassigned
singleton in Section~\ref{g-sec:chain4}, but an assigned one is
impossible since $a$ is linked. In the unassigned case
$w_Y>0$ would require $p_C<0.031$. Here
$p_C\ge h_5+h_4\ge0.09$ from the two parents, so the signed
surplus remains available. The child moving here shares the swap with
two $\mathrm F$ people, so neither the case with $a_T=4$ and both
children moving next at $T$ nor its counterpart at a different
support can use this same event $C$.

To compute the lower bound put
\[
 H_0=(v_{j_1}+v_{j_2})/2,\qquad
 K_0=(v_{i_1}+v_{i_2})/2,\qquad
 U_0=u_2+(u_{j_1-1}+u_{j_2-1})/2.
\]
Then $p_a\ge H_0+K_0$, $u=p_C-p_a\le U_0$ and the parent
output has average weight at least $H_0$.
By $q_C<L(p_C)$ and the definition of $v_C$,
\[
 e^{v_C}<
 e^{0.34658-H_0}\frac{1-e^{-U_0}}{1-e^{-U_0-H_0-K_0}}.
\]
Here $(1-e^{-u})/(1-e^{-u-p_a})$ increases with $u$ and decreases
with $p_a$. Using the exponential bounds of
Proposition~\ref{g-prop:links} let $R$ be an upper bound on the
right side. We can therefore take
$\max\{0,2(1-R)/(1+R)\}$.

Finally increase the demand by $0.060$. In each of the
$14\cdot10\cdot2$ cases \code{bound/checkplus.py} verifies the
resulting comparison by the same bisection as for one neighbor,
to depth at most 18. The gap cutoffs still suffice since total
demand here is at most $0.40+0.060$.
\end{proof}

\begin{lemma}[assigned outputs on five labels; proved by hand, with the bounds checked by \code{bound/verify.py}]\label{g-lem:assignedextra}
If $b_T$ holds and at least one key has type $\mathrm O$, one may
add $0.040$ per key of type $\mathrm D$ to the five-label bound.
These payments come from assignments and are internal to the
charge comparison in Section~\ref{g-sec:pay}.
\end{lemma}
\begin{proof}
The exceptional event required by $b_T$ uses one initial swap
$A$ and a third label. A person of type $\mathrm O$ has first
support of size at least four, so its label belongs to none of
these three and cannot be part of another initial swap. Hence
there is just one initial swap in $T$. No earlier positive case
of $B(T)$ occurs here. A key of type $\mathrm D$ must have
$i=4$ since its first three supports have sizes $2,4,4$.
Thus its person belongs to the other output of $A$. That output
has an assignment inside $T$ by Lemma~\ref{g-lem:assignment}. No
second output can be assigned to the same group, since the first
output of $A$ went to the exceptional event, and the group's past
uses only labels in $T$.

If the group is a singleton, it pays $h_1-h_d$ per assigned
person, as shown in Section~\ref{g-sec:pay}. At $d=4,5,\ge6$
the differences $0.34657-u_d-\lambda_d$ are at least $0.040$ by
the degree bounds in Section~\ref{g-sec:links}. A two-label group
has four payments of $0.273$ for this single output. Each person
has just one fourth change and can make this claim at just one
$T$. These extra amounts thus coexist with the base payments.
\end{proof}
\textbf{Exhaustion on five labels:}
The program \code{bound/checkfive.py} starts the five couples with
labels $0,\ldots,4$. It takes the first cycle to be
$(0,\ldots,k-1)$ for $2\le k\le5$, which is exhaustive up to
renaming the couples. Thereafter draw an arc from man $x$ to man
$y$ if $x$ has never held the current partner of $y$. The allowed
events are exactly the simple directed cycles, enumerated by
starting at their least label, extending to unused labels above that minimum
and trying every possible closing arc. Each step creates new
partnerships, so the recursion terminates. Every prefix is counted,
including the empty history.

A current couple stores the support of its most recent event, or
its singleton label if unchanged. The union over the couples in
a cycle is exactly the new support, since the past is obtained
through their preceding events. On each personal line store for
each opposite label $-1$ if met, $0$ if still outside the support,
and its entry index otherwise. The positive entries give $w$.
For the new partner read the entry, using $i$ for zero, then give
each newly visible label index $i$ and mark the new partner met.
The type updates by the prefix table. At first support size three
the cycle length distinguishes a child from a participant in a
minimal three-cycle by Lemma~\ref{g-lem:three}.

The enumeration gives $517\,320$ histories with the stated
normalization, $51$ keys and $8\,442$ distinct nonempty multisets
of keys. The program checks that the table in \code{bound/five.txt} has exactly
these keys and checks the bound $B(T)$ with all the stated additions on every such multiset,
retaining multiplicities. The empty multiset gives zero.

\textbf{An initial swap and an exceptional event with the same strict future:}

The next allowance augments $B(T)$ in Lemma~\ref{g-lem:second5}.
Consider a multiset of keys at support $T$, with $a_T=4$, two
$\mathrm C$ keys at index two, no $\mathrm C$ key with $u=1$
and no $\mathrm S$ key at index four. Let $j$ count the
$\mathrm C$ keys at index three and set $(b_0,b_1,b_2)=(0.300,0.360,0.428)$.
\begin{lemma}[common strict future; proved by hand, with the comparison checked by \code{bound/payments.py}]\label{g-lem:common}
One may add $b_j$ to the allowance on every such multiset,
simultaneously. This leaves strict surplus whenever used.
\end{lemma}
\begin{proof}
Restrict to the ideal on $T$ as in Lemma~\ref{g-lem:second5}.
Four members of initial swaps make their second change at $T$,
and a separate two are parents. Thus there are two initial swaps
$A,B$ and the fifth label enters at an exceptional event $C$
on an output of $A$. Both children change a second time at $T$,
so both outputs of $C$ next move there. No output of the initial
swaps has second support of size four inside this ideal. Such
a support would contain both swaps and use two outputs, whereas
only one output is unaccounted for.

Both outputs moving from an initial swap directly to $T$ must
come from $B$. Otherwise one comes from each swap. In that case
all six people on the labels of $A,C$ move at $T$. Each move
of such a person at $T$ acquires someone from $B$. Indeed all
pairs within $A$ have met, and a child can never acquire a member
of $A$ at $T$, since that would have $u=1$. The two children
were original partners. But the only moving output of $B$ gives
two people changing at most twice each at $T$, by the absence
of $\mathrm S$ at index four. This cannot account for six moves.

Return to the whole history. Both outputs of each of $B,C$
move next at support $T$. Each of these next events has support $T$,
which contains the fifth label and so lies above $C$, and which contains
the labels of $B$ and so lies above $B$. The strict future of either
event is the union of the futures of the next events on its outputs.
Thus $B,C$ have the same strict future. After its deletion, deleting $B$ costs
$2h_1$ and deleting $C$ costs $h_1+h_2$, the parents having made
two changes and the children one. Thus $q_C=q_B-h_1+h_2$.
Partition ideals by omitting $B$, including $B$ but omitting
$C$, or including both. The inclusive pasts of $B$ and $C$ use
disjoint people. As in Lemma~\ref{g-lem:list}, induction gives
\[
 1<e^{-q_B}(1+e^{-h_1-h_2})+e^{-p_B-p_C}.
\]
Write $H$ for the average weight on the parent output of $A$,
$u=p_C-p_A$, $x=p_B$, $w=1-e^{-x}$, $z=z_B$ and
$y=(-v_C)_+$. Then
\[
 1-e^{-u}\ge w e^{z-h_2+H-y},
\]
since $v_C=L(x)-z+h_2-H-L(u)$. Write $n$ for the number
of positive payments on the two outputs of $C$ in
Section~\ref{g-sec:grants}. We prove
\[
                    4z+2y>b_j+0.024n .
\]
This also suffices for all the additional payments on these
outputs. We need only the facts that each payment is at most
$0.024$, and a recipient child has degree at least four.

Put $D=b_j/2+0.012n$, $a=0.344-D$, $b=0.13994-0.02538j-0.015n$.
Each child has degree at least two and $j$ have degree at least
three. For children with positive payments the bound on their
weight, whether $0.13994$ or $0.08918$, can be decreased by at
least $0.030$ since $h_4\le 0.0585$. Averaging and using
$h_{d-1}\le1.8h_d$ on the parents gives $u\le b+1.8H$.
Suppose $2z+y\le D$. Then
\[
 1-e^{-x}\le (1-e^{-u})e^{D+0.14}
 \le (1-e^{-b}+1.8H)e^{D+0.14}.
\]
We check $(1-e^{-b})e^{D+0.14}<1-e^{-a}$ for all nine choices of $j,n$.
Since $x\le0.28$ and $1.8e^{0.378+0.28}<3.5$, the derivative
of $1-e^{-x}$ gives $x\le a+3.5H$.

Now retain the term $H$ in $p_C\ge u+H$. Dividing the
branching inequality by $we^z$ gives
\[
 1+e^{-h_1-h_2}>
 e^{-z}+e^{-x-h_2+H-y}
 +\frac{(1-e^{-H})e^{-u-z}}{e^x-1}.
\]
The first two terms total at least
$1-z+e^{-x-h_2+H-D}(1+2z)\ge1+e^{-0.484}(1-2.5H)$.
Indeed $x+h_2+D\le0.658<\log2$ and $a+0.14+D=0.484$.
The parents have degree at least three, so $H\le0.09$ and
$1-e^{-H}\ge H-H^2/2\ge 0.95H$. Since $u\le 0.28$ and $z\le0.119$, the last term
is at least $0.95He^{-0.399}/(e^{0.28}-1)>2.5He^{-0.484}$.
This contradicts $h_1+h_2>0.484$ and proves the stronger claim.

To pay it, $B$ has neither a link nor an exceptional or assigned
output, so $\widehat z_B=z_B$. Both its second supports determine
$T$. It cannot fund a stopped single link in the opposite direction.
Otherwise its strict successors are two terminal swaps each taking
one output of $B$. They must take the two outputs of $C$ as well.
In reverse, $B$ and $C$ would form a double link between them.
The additional $2y$ is the unused negative part from replacing
the charge of $C$ in Lemma~\ref{g-lem:extend}. No part of
$\widehat z_A$ is used. The exception in \eqref{g-eq:residual}
requires a child of $C$ moving next at support size four, which
is impossible here. The next events on $C$ determine $T$ uniquely.
Consequently neither source can be used twice, and this payment
can coexist with claims on the other output of $A$.
\end{proof}

\subsection{An additional credit from an exceptional event}\label{g-sec:grants}

Here we use the two convexity inequalities for an initial swap
and an exceptional event together with the signed difference in
Lemma~\ref{g-lem:extend}. We may add $c(t,d)$ to the right hand
side of \eqref{g-par}, independently of the reverse credit.
Use zero except on selected pairs with $4\le t<d$, $d\ge7$.
On such a pair we may choose any column satisfying
$h_t+h_{d-1}\le r h_d$ in the following table.
\[
\begin{array}{c|rrrrrrrrrrrr}
100r&372&380&385&390&395&400&405&410&415&420&430&440\\
1000c&24&20&18&16&14&12&11&9&8&7&5&3
\end{array}
\]
The following triples give the complete list of choices
$(t,d,100r)$. Use zero off this list.
\[
\begin{array}{ccccc}
(4,7,372) & (4,8,430) & (5,8,372) & (5,9,400) & (6,9,372)\\
(6,10,380) & (6,11,420) & (7,11,372) & (7,12,390) & (7,13,430)\\
(8,12,372) & (8,13,372) & (8,14,390) & (8,15,430) & (9,14,372)\\
(9,15,380) & (9,16,400) & (9,17,440) & (10,16,372) & (10,17,380)\\
(10,18,405) & (10,19,440) & (11,18,372) & (11,19,395) & (11,20,420)\\
(12,20,380) & (12,21,400) & (12,22,430) & (13,22,385) & (13,23,410)\\
(13,24,430)\\
\end{array}
\]
The choices and all numerical checks of this subsection are in
\code{bound/grants.py}. We use $h_7\le0.025$ in addition to the
bounds of the link comparisons.

Let $C$ be exceptional on an output of $A$, with both children
continuing. On the two outputs of $C$ write $t_i,d_i$ for the
child and parent degrees. Put
\[
 x_i=h_{d_i},\quad a_i=h_{t_i}+h_{d_i-1},\quad
 H=(x_1+x_2)/2,\quad u=(a_1+a_2)/2,\quad K=p_A-H.
\]
Thus $p_C=p_A+u$ and $v_C=q_C-L(u)+h_1-H$.
Write $W=c(t_1,d_1)+c(t_2,d_2)$, and suppose $W>0$.
Define the following convexity savings.
\begin{align*}
 J_H&=L(2x_1)+L(2x_2)-2L(2H),\\
 J_u&=L(a_1)+L(a_2)-2L(u),\\
 J_0&=2L(2H)+2L(2K)-4L(H+K),\\
 J&=J_H+J_u+\ind_{\{H>K\}}J_0 .
\end{align*}
These come from first averaging on each output of $A$ and then
between outputs, and from averaging the two terms at $C$.
At most one output uses $J_0$. We claim
\begin{equation}\label{g-eq:grant}
                 W\le J+2(-v_C)_+ .
\end{equation}

For $0<z\le2h_1$ we have $L''(z)\ge0.95/z^2$ by monotonicity
of $\sinh(z/2)/z$ and the check at $0.69316$. Hence
$L(z)+0.95\log z$ is convex. The difference between the sum of
two $L$ values and twice the value at the average is at least
$-0.95\log(1-b^2)\ge0.95b^2$, with $b$ the absolute difference
of the arguments divided by their sum. Set
\[
 b_1=\frac{|a_1-a_2|}{2u},\qquad
 b_2=\frac{|x_1-x_2|}{2H},\qquad
 b_3=\frac{(H-K)_+}{H+K},\qquad q=\sqrt{J/0.95}.
\]
Then $b_1^2+b_2^2+2b_3^2\le q^2$.
If $J<W$ call $C$ active. Since $q_C<L(p_C)$, replacing $K$ by
$\min(K,H)$ and using the same monotonicity of $\sinh(z/2)/z$
gives
\[
 -v_C>L(u)-L(u+H+K)-h_1+H
 \ge\log\left(1+\frac{2H}{u(1+b_3)}\right)-h_1 .
\]
Indeed $L(u)-L(u+p)\ge\log(1+p/u)-p/2$ for $p>0$.
Thus for active $C$ it suffices that
$u(1+b_3)E<2H$, where $E=\exp(0.34658+(W-J)/2)-1$.

With one positive payment having ratio $r$,
$u/H\le r(1+b_2)/(1-b_1)$. Put $z=rE/2$. By Cauchy's inequality,
\[
 b_1+z(1+b_2)(1+b_3)\le
 q\sqrt{1+1.5z^2}+z(1+0.354q^2)<1.
\]
With two positive payments of ratios $r,r'$ we have
$u/H\le(r+r'+|r-r'|q)/2$ and use
\[
 (1+0.708q)(r+r'+|r-r'|q)E<4.
\]
The final strict comparisons are verified by splitting
$0\le J\le W$ into 50 equal intervals for each column or
unordered pair of columns. Use $q$ at the right endpoint and
$E$ at the left, rounding square roots up on a grid of mesh
$10^{-10}$. This proves \eqref{g-eq:grant}.

For active $C$ with one payment, $q<0.16$, and the paid pair
has $a_i\le h_4+h_6\le0.0905$ and $x_i\le0.025$.
Consequently $u\le0.0905/0.84<0.11$ and $H\le0.025/0.84<0.031$.
With two positive payments both pairs satisfy these individual
bounds, in particular $u\le0.0905$. In either case on \emph{each}
output we have
\begin{equation}\label{g-eq:grantgain}
 h_1-a_i/2+(h_2-x_i)/2\ge 0.320,
\end{equation}
using $a_i\le0.11(1.16)$ and $x_i\le0.031(1.16)$.

\textbf{Overlap with other convexity savings:}
There is at most one link at $A$, on its other output. Its
one-neighbor comparison uses only the averaging on that output.
A mixed exceptional event on that output likewise uses only
its own pair. In Lemma~\ref{g-lem:cffp} the larger parent degree
is at least seven, so the only additional demand on $J_H$ is
$0.04$ for the other degree three or four, $0.005$ at five.
The other output then has parent degree at most five, so it is not
on the list and $W\le0.024$.
In these cases $J_H$ alone pays that amount and $W$,
by $0.95((l-0.025)/(l+0.025))^2$ with $l=0.055,0.040$ respectively.
The $0.047$ in the unlinked two-swap case of
Lemma~\ref{g-lem:second5} requires a degree two, necessarily on
the other output. If it has just one degree two, average on
that output. If it has two, $K=h_2$ and
$H\le(0.025+0.08918)/2<0.058$, so $J_0$ is unused and exceeds
$0.047$. The ordinary link and mixed cases do not occur at
this unlinked swap with second support of size five.
These checks leave the claimed savings available, using only
the direction in which each charge occurs.

\textbf{Overlap with signed differences:}
Only an active event needs anything further, at most $0.048$
per event. Outside the following cases, the unused
$2(-v_C)_+$ in Lemma~\ref{g-lem:extend} suffices.
Lemma~\ref{g-lem:common} already includes $0.024$ per positive
payment. Its two children have no claim on the payments at support
size four.

In Section~\ref{g-sec:chain4}, if some unassigned $Y$ has $w_Y>0$,
the bound $p<0.031$ there implies $y\le0.14+1.8p\le0.1958$ and
then $p<0.022$. Thus $(s-t')/(1-s)>8$ and
$h_1-p>V/2+0.229$. Its proof gives $v_C<-0.60$, since
$1+8(1-e^{-0.229})>e^{0.34658+0.60}$. This leaves more than
$0.024$ beyond $\sum_Y w_Y<h_1+V$ in half units. With a simultaneous
shared swap, the joint difference is then greater than $1.20$,
and $4V+0.096$ suffices for all payments.

If no unassigned $w_Y$ is positive and there is an assigned
$Y$, use the notation there. In fact $2z-v-w>0.024$.
Otherwise $w>z-0.024$ and $v\ge-w-0.024$, so $w+d>0$.
The check $4T(1-Te^{-d})>e^{0.024}$ gives, by the same
quadratic argument,
\[
 \frac{Te^w}{1-Te^w}(1-e^{-w-d})>e^{w+0.024}-1 .
\]
Now the list inequality gives $e^z-1>e^{w+0.024}-1$, impossible.

Finally consider \eqref{g-eq:residual} with $j=1,2$ active
events among $C,D$. We show the right side can be increased
by $0.048j$. Use the notation in Section~\ref{g-sec:cross}.
A failure would imply
\[
 xy\ge B^2e^{-0.190k-0.024j},\qquad
 G\ge G_0:=e^{-0.055j-0.14(2-j)} .
\]
For two shared swaps apply the proof there with $0.190$ replaced
by $0.190+0.012j$ in the bounds on $\sqrt{xy}$ and its inverse.
The final comparison holds since
$(P-U)e^{0.190+0.012j}<1$ and $Ue^{0.190+0.012j}<1+G_0$.

For one shared swap, label $C$ active and put $t_C=e^{-0.320}$,
$t_D=e^{-0.23199}$ if $j=1$, $t_D=t_C$ otherwise.
Indeed \eqref{g-eq:grantgain} is the extra saving when $C$ is
included before omitting $D$, counting its shared output and
its parent on $A$ just as in Section~\ref{g-sec:cross}.
Set $a=e^{-0.190-0.024j}$, $l=x/B$, $w=y/B$. We have
$lw\ge a>\max(t_C,t_D,P-1)$ and $l,w<1$.
Multiplying the inequalities for the two orders as there gives
\[
 G^2(l-t_D/B)(w-t_C/B)<(m-Bl)(m-Bw),
 \qquad m=P-(P-1)/B,
\]
with positive factors. Both right factors decrease with $B$,
so we may put $B=1$ and $G=G_0$. We can also decrease one
variable until $lw=a$. On expanding we get
\[
 (1-G_0^2t_C)l+(1-G_0^2t_D)w
 <1+a-G_0^2(a+t_Ct_D),
\]
contradicting the arithmetic-geometric mean inequality because
\[
 4a(1-G_0^2t_C)(1-G_0^2t_D)>
 (1+a-G_0^2(a+t_Ct_D))^2 .
\]
For the rational check use lower bounds on $a,G_0$ and upper
bounds on $t_C,t_D$ before the product reduction. This proves
the strengthened residual comparison.

\subsection{Allowances at support six}\label{g-sec:sixpay}
For a set $T$ of six labels use the multiset of keys
$(q,i,w,u)$ on changes of support exactly $T$, as in
Section~\ref{g-sec:second5}. Denote the previous support size by
$p=i+|w|$. We write $Q_i(p)$ for keys of type $Q$ at index $i$
with this previous size. If $w$ and $u$ are specified we use
$Q_i[w;u]$ instead, writing $*$ for an unrestricted arrival.
All the arguments are in one direction. We may run the ideal on
$T$ first, as for five labels.

The allowance $B_6(T)$ is zero except in the following cases.
The cases are disjoint. The function \code{fee} in
\code{bound/earn.py} returns $1000B_6(T)$.
\begin{enumerate}
\item There are four $A_2(2)$, at least one $S_3(6)$ and
$d>0$ keys $D_4(4)$. Among the keys with $p=4$, more than
half have type $D,F$ or $P$. Use the last applicable row.
\[
\begin{array}{c|cccccc}
\text{condition}&B_6(T)&d_0&\gamma&\Lambda&u_0&t_0\\ \hline
\text{always}&0.10&2&0.030&7&0.755&0.755\\
d\ge4&0.19&4&0.061&5&0.786&0.755\\
d\ge4,\ \#D_5(6)\ge4,\ \#S_3(6)\ge4&0.32&4&0.094&4&0.833&0.836
\end{array}
\]
Here every $D_5(6)$ has $w=(4)$, since a type $D$ has met
all four available partners by its third change.
\item There are two $P_4(4)$, two $P_4(5)$, and four
$S_3(5)$. Pay $0.14$.
\item The entire multiset consists of two $P_4[(3);3]$
and two $S_3[(2,2);2]$. Pay $0.08$.
\item The entire multiset consists of two $C_3[(2,2);*]$
and two $L_4[(2);*]$. Pay $0.08$.
\end{enumerate}

\begin{lemma}[allowances at support six; proved by hand, with the scalar comparisons checked by \code{bound/exactfee.py}]\label{g-lem:sixpay}
All positive $B_6(T)$ can be paid simultaneously with strict
surplus from initial swaps and the comparisons already used for
their links and exceptional events. The adjustments to those
comparisons are as follows.
\end{lemma}
\begin{proof}
We use the first-omission argument of Lemma~\ref{g-lem:list}.
Each scalar comparison below is checked with $\exp_{21}$ and
$1/\exp_{21}(-\,\cdot\,)$ by \code{bound/exactfee.py}.

\textbf{Case 1:}
The input couples at previous size four give pairs of keys with
$p=4$. Hence one such couple consists of two members of initial
swaps. Those swaps are distinct, since people in one initial
swap have already met both opposite members. The support of
size four contains exactly these two swaps' labels. Each swap
therefore uses at least one output with second support at most
four. Two further outputs have second support six. There must in
fact be three initial swaps. Otherwise the two outputs used at
size four would be the only ones with second support below six.
A $D$ line would then have to be among these outputs, but its
second and third changes at size four would force a double link
by Lemma~\ref{g-lem:assignment}.

With three initial swaps the $D$ line forces a double link, say
between $A,D$, while both outputs of the remaining swap $B$
make their second change at $T$. At least two people on $A,D$
move from previous support four to $T$. Each such person has
type $D$ at index four or $F$ at index three. In the first row
select two, including one of type $D$. In the second row select
four of type $D$. In the third row select four of type $D$
having also made their fifth change at $T$. Thus the number
selected is $d_0$. For every selected person deletion of the
future of $B$ leaves at most three changes. The increase in the
subsequent cost of including $A,D$ is at least $\gamma$ in total.
Indeed, on a $D$ line it is at least $(h_3-h_4)/2$, or
$(h_3-h_5)/2$ in the third row, and on an $F$ line at least
$(h_2-h_3)/2$.

Set $u=\exp(-(p_A+p_D)/2)$, $t=e^{-p_B}$,
$Z=(z_A+z_D)/2$, $q=z_B$, $b=B_6(T)$, and $l=(1-t)/(1-u)$.
There are no gap reductions. We have $u\ge u_0,t\ge t_0$
by the degree bounds just given, since in the third row all four
members of $B$ have degree at least three.
Testing in the orders $B,A,D$
and $A,D,B$ respectively gives
\begin{align*}
 1&<(1-t)e^q+0.75(1-u)e^Z+u^2t,\\
 1&<1.5(1-u)e^Z+u^2(1-t)e^{q-\gamma}+u^2t.
\end{align*}
We derive them, dividing every term by $e^F$ as in
Lemma~\ref{g-lem:list}: omitting an initial swap $X$ leaves at most
$e^{F-q_X}$ ideals, including it at most $e^{F-p_X}$, and
$e^{-q_X}=(1-R_X)e^{z_X}$. Here $R_A R_D=u^2$ and $R_B=t$. First,
$A$ and $D$ form a double link, so their strict futures coincide and
$q_A=q_D$; by the arithmetic--geometric mean inequality
$e^{-q_A}=((1-R_A)(1-R_D))^{1/2}e^Z\le(1-u)e^Z$. Second, both outputs
of $B$ make their second change at an event of support $T$, which has
$A$ and $D$ in its past. So omitting $A$ or $D$ removes every change
strictly after $B$, and by the first fact every change strictly after
the other of $A,D$. The people of each remaining initial swap then have
only that one change, and including such a swap costs $4h_1/2=2h_1$,
with $e^{-2h_1}\le1/2$. Third, the three swaps are disjoint, so including
all three costs $p_A+p_B+p_D$.

In the order $B,A,D$, sorted by the first omitted swap, the four
outcomes are: $B$ omitted, at most $(1-t)e^q$; $B$ included and $A$
omitted, at most $e^{-q_A-2h_1}\le\frac12(1-u)e^Z$; $B,A$ included and
$D$ omitted, at most $e^{-q_D-4h_1}\le\frac14(1-u)e^Z$; none omitted,
$R_AR_BR_D=u^2t$. Their sum exceeds one, which is the first inequality.
In the order $A,D,B$ the outcomes are: $A$ omitted, at most $(1-u)e^Z$;
$A$ included and $D$ omitted, at most $\frac12(1-u)e^Z$; $A,D$
included and $B$ omitted, where omitting $B$ shortens the selected
lines of $A$ and $D$, so that including $A$ and $D$ costs at least
$p_A+p_D+\gamma$, at most $u^2e^{-\gamma}(1-t)e^q$; none omitted, $u^2t$.
This gives the second inequality. Dividing by $1-u$ and using
$1-(1-t)e^q-u^2t=t(1-u^2)-(1-t)(e^q-1)$ and
$1-u^2t-u^2(1-t)e^{q-\gamma}=(1-u^2)+u^2(1-t)(1-e^{q-\gamma})$ gives
the two displayed forms below.

If $4q\ge b$, use $B$ alone and keep the strict double-link
comparison. Otherwise the two inequalities imply
\[
 0.75e^Z>t(1+u)-l(e^q-1),\qquad
 1.5e^Z>1+u+u^2l(1-e^{q-\gamma}).
\]
We claim $Z+4q/d_0>0.285+b/d_0=:a$.
For $l\le\Lambda$ we check
$t_0(1+u_0)-\Lambda(e^{b/4}-1)>0.75e^a$.
Otherwise $u>v=1-(1-t_0)/\Lambda$. Check
\[
 e^{4q/d_0}\{1+v+v^2\Lambda(1-e^{q-\gamma})\}>1.5 e^a
\]
at $q=0,b/4$. These checks suffice since a function
$e^{c q}(a_1-a_2e^q)$ for $a_1,a_2,c>0$ has no interior
minimum. This proves the claim as $b/4<\gamma$.

The total gap contribution of the double link is $8Z$ and its
total demand is at most $8(0.285)$. Use the fraction $d_0/8$
of its surplus together with $4q$. This gives strictly more
than $b$ whenever $4q<b$. For the same double link, different
sets $T$ use disjoint selected people, since each line leaves
support size four at most once. Thus the fractions total at
most one. In particular when any such fraction is used the
unallocated part of the double link also covers the corresponding
fraction of its demand.

\textbf{Cases 2 and 3:}
In case 2 four distinct parents and four distinct people on
outputs with second support size five require two initial swaps
and two exceptional labels. The $P_4(4)$ entries require both
exceptional events to be on one swap $A$. Indeed, the additional
label at a parent's third change of support size four cannot come
from the other initial swap $B$, which would add two labels.
If the exceptional event of the additional label used $B$, that too
would add both its labels. Call the exceptional events $C,D$.
The two $P_4(4)$ entries come from one change joining their outputs
as in Section~\ref{g-sec:cross}. The two other parents change a
third time at support size five, one with labels of $A,B,C$
and one with those of $A,B,D$, where an exceptional event here
stands for its new label. Each of these two supports must receive
one output of $B$ directly, since both its outputs move next at
support size five.

In case 3 the only full event is a swap. Its input couples must
each join a parent to a person of type $S$. Two parents cannot
be current partners: if from the same initial swap this repeats
a partnership, and if from different ones the common support
would already contain both swaps and both exceptional labels.
Likewise, each parent and the type $S$ partner come from distinct
swaps. Their previous support of size five consists of those
two swaps and the parent's exceptional label. The two such
supports are different since their union is $T$. Therefore
there are exactly two swaps and two exceptional labels. If
the exceptional events are on different swaps, each swap forces
one second change on the other on omission. Each has one
exceptional output and one output of second support size five.
Apply the two-swap comparison of Lemma~\ref{g-lem:second5}
with $(p,c,d,z)=(4h_2,0.206,0.206,0.14)$, using
$e^{-4(0.13994)}(1-e^{0.07-0.206})^2>(e^{0.07}-1)^2$.
This yields $4(\widehat z_A+\widehat z_B)>0.56$, more than
sufficient. Use only the reduced gaps.

It remains to consider the common configuration in which $A$
has both exceptional events and $B$ has two outputs with
distinct second supports of size five. In each exceptional
event one specified parent changes a third time at one of
these supports, and a fourth time at $T$. In case 2 all
members of $A$ have degree at least four, and all members of
$B$ at least three. In case 3 we know two members of $A$
have degree at least four and two of $B$ at least three.

Call the configuration shared if a swap joining outputs of
$C,D$ at size four occurs, as in \eqref{g-eq:residual}.
Only the two unspecified parents can take part, and there
is exactly one such swap in this case. Case 2 is shared.
In a shared configuration both children of each exceptional
event continue, with second supports of sizes four and five.
Thus the only payment in Section~\ref{g-sec:cross} is $2V$,
with no other fourth label to consider in Section~\ref{g-sec:chain4}.

Put $Z=z_A$, $q=z_B$, $r=e^{-p_A}$, $t=e^{-p_B}$,
$l=(1-t)/(1-r)$ and $b=B_6(T)$. If $4q\ge b$, pay from
$B$ and retain the usual strict comparisons at $A$.
Otherwise deleting the future of $B$ leaves only two changes
on each specified parent. This increases the subsequent cost
of $A$ by at least $h_2-h_4$. In case 2 the remaining two
parents each lose their fourth change too, giving a total
increase at least $h_2+h_3-2h_4$. Conversely omitting $A$
leaves $B$ with only its first change. Testing $B,A$ and $A,B$
as above yields
\[
 e^Z>2t-2l(e^q-1),\qquad e^Z>1+rl(1-e^{q-\gamma}),
\]
where $\gamma$ bounds the increase from below.

For each positive $v_i$ at $i=C,D$ the estimate for $\Delta_i$
in Lemma~\ref{g-lem:extend} implies
\[
 e^{v_i}-1 < (e^{h_1+K_i}-1)(1-e^{-Z}),
\]
where $K_i$ is the mean weight on the other output. Hence
$(v_i)_+\le\rho Z$ if $e^{h_1+K_i}-1\le\rho$.
In the shared configuration the two unspecified parents make their
third change at the shared swap. So all members of $A$ have degree at
least three, and two have degree at least four. Hence
$p_A\le h_3+h_4$; in the nonshared configuration $p_A\le h_2+h_4$.
We use the following bounds.
\[
\begin{array}{c|ccccc}
 &r_0&t_0&\gamma&\rho&\Lambda\\ \hline
 2&0.889&0.836&0.111&0.500&5\\
 3\text{ shared}&0.862&0.795&0.081&0.525&6\\
 3\text{ otherwise}&0.819&0.795&0.081&0.570&5
\end{array}
\]
Indeed $r\ge r_0$, $t\ge t_0$ by the degrees above, and
$K_i$ is bounded by $h_4,(h_3+h_4)/2,(h_2+h_4)/2$
respectively. Since $q<b/4<\gamma$, splitting at $l=\Lambda$
gives
\[
 e^Z>\min\{2t_0-2\Lambda(e^q-1),\
           1+r_0\Lambda(1-e^{q-\gamma})\}.
\]
For the shared rows \code{bound/exactfee.py} checks that both arguments
of this minimum exceed
$\exp((0.380+0.096+b-4q)/(4(1-\rho)))$ at $q=0,b/4$.
The same endpoint argument used in case 1 applies.
Consequently
\[
 4Z-2v_C-2v_D+4q\ge4(1-\rho)Z+4q>0.380+0.096+b.
\]
This replaces the residual comparison and covers both
$2V\le0.380$ and up to $0.048$ for each exceptional event in
Section~\ref{g-sec:grants}. It uses no convexity savings from the
parents or the exceptional events. In the nonshared case
$Z>0.20$ by the test at $q=b/4$. Thus
$4\widehat z_A\ge4(1-\rho)Z>0.16$.
Each claim uses half of $4\widehat z_A>0.16$, and with two claims
all of it. No other comparison uses $\widehat z_A$ here.
Each use of $A$ requires a different parent from each of $C,D$
to make a fourth change at that $T$. A shared swap uses the
other two parents at third support size four, so permits only
one claim. In the nonshared case there are at most two.

\textbf{Case 4:}
Here again there is just one full swap. A child of type $C_3$
with waiting list $(2,2)$ has met the remaining person of
arrival one at its second change. That person is a member of
the other output of the initial swap that supplied the child's
parent. Thus each input couple consists of such a child and
a member of that swap, of type $L_4$. The child's label entered
the latter's support at change three, since the first two
changes left one waiting label of arrival two and this label
is still waiting. The two children cannot be from the same
exceptional event. Otherwise both type $L$ lines come from
the same other output, have identical second supports and
each adds the same child's label at change three. Their
third supports would coincide, contradicting the full swap.
Nor can distinct exceptional events on one initial swap leave
an output with second support size four.

Consequently we have two initial swaps $A,B$, each with one
exceptional output. The other two outputs are singly linked
to one another, since their supports of size four must consist
of the two swaps. This is an isolated component.
The two indicated type $L$ lines, one from each swap, have
distinct third supports and so were on different couples just
after the link. All four linked people therefore change a third
time at support size five. On each swap the linked output has
one degree at least four and the other at least three, and
the exceptional output has one degree at least three.
We have $p_A+p_B\le h_2+2h_3+h_4<0.377$. Omitting $B$ after
$A$ gives the saving on the linked output, and the parent who
moved again with the indicated child loses that third change.
The saving is at least
$h_1-(h_4+h_3)/2+(h_2-h_3)/2>0.297$ in either order.
Use the two-swap comparison of Lemma~\ref{g-lem:second5} with
$(p,c,d,z)=(0.377,0.297,0.297,0.244)$, verified by
$e^{-0.377}(1-e^{0.122-0.297})^2>(e^{0.122}-1)^2$.
We obtain $4(\widehat z_A+\widehat z_B)>0.976$.
Remove this component before the ordinary link comparisons.
This amount pays all four linked people at most $0.1875$ each
including the increase for support five, the allowance $0.08$
here, and up to $0.067$ for each endpoint from
Section~\ref{g-sec:second5}. Use this joint calculation in
place of the endpoint comparisons in that section.

\textbf{Disjointness:}
A swap of case 1 is either doubly linked or has both second
supports equal to $T$, which fixes the set. In cases 2 and 3,
the two second supports of $B$ determine $T$ by their union
in the common configuration. In the split configuration the
second support of size five at either swap determines both
swaps, whose exceptional labels then determine $T$. In case 4
the unique link and the two exceptional labels fix $T$.
The patterns of second supports separate these cases. In
particular the only repeated uses are the fractional uses
explicitly described. All swaps used have a member of degree
at least three, excluding Lemma~\ref{g-lem:opposite}.

In cases 2 and 3, at each of the indicated supports of size
five there is only one output making its second change there,
and neither swap has second support size four. No positive
five-label allowance from the gaps occurs there. The same is
true in case 1 since no member has second support size five.
Case 4 has no outputs of second support size five and the
extra endpoint amounts have been included explicitly.
At an exceptional event used in cases 2--4 at least one
child has second support size five, precluding the paired
size-four comparison except for the shared case already
addressed. The ordinary fourth-label calculation, if needed,
leaves the reduced gap intact, since none of these swaps can
have an assigned output. This proves the simultaneous claim.
\end{proof}

\subsection{Transfers on six labels}\label{g-sec:six}
Use a second table of signed numbers $\tau_6(q,i,w,u)$ with the same keys
as in Section~\ref{g-sec:second5}, now at support size six. The two
tables apply at disjoint sets of changes.

\begin{lemma}[six labels; computer-assisted, \code{bound/checkdeep.py} called by \code{bound/verify.py}]\label{g-lem:six}
Suppose that in every history on a set $T$ of six labels the sum of
$\tau_6$ over all changes at support size six is at most the allowance
$B_6(T)$ of Lemma~\ref{g-lem:sixpay}. Then every key at support size six
in an arbitrary history occurs in the table, and for every set $T$ of six
labels the sum of the amounts $\tau_6$ over all changes with support $T$
is at most $B_6(T)$, in either direction.
\end{lemma}
\begin{proof}
The restriction argument in the proof of Lemma~\ref{g-lem:second5}
applies to each set of six labels. The events of a person inside the set
precede that person's other events, the past of each retained event is
unchanged, and each occurrence at support size six is counted once. This
covers histories in which other labels are interleaved, and partial
histories. The allowance $B_6(T)$ is computed from the restricted history.
\end{proof}

It remains to describe how \code{bound/checkdeep.py} establishes the
hypothesis on all histories on six labels. Call an event \emph{full} if
its support has size six and \emph{proper} otherwise. The proper events
form an ideal. They can be placed first without changing any personal
line, so after the first full event every change has support size six.
The program uses the same directed cycles, support masks and personal
records as \code{bound/checkfive.py}. At every full event it visits it
asserts that the running sum is at most $B_6(T)$ for the word up to that event.

\textbf{Reductions in the enumeration:}
Write each directed cycle starting from its least man, and order cycles
first by length and then lexicographically. In a word of cycles with the
proper events first, we may rename the six starting couples
simultaneously on both sides. We may also interchange adjacent cycles
with disjoint sets of men within either of the two parts (proper and
full); the sets of women are then disjoint as well, so the interchange
changes neither admissibility nor any personal record or support. These
operations preserve the multiset of keys. A lexicographically least
word in the orbit of a history under these operations exists, and each
of its prefixes passes both of the following tests.
\begin{enumerate}
\item When a cycle is appended, only a least image under the
permutations fixing every earlier cycle as a directed cycle is retained.
The program starts with all $6!$ permutations and at each step keeps the
subgroup fixing the chosen cycle. A smaller image would lower the word
without affecting any earlier position.
\item The program scans the earlier cycles of the same part backwards,
stopping at the first that shares a man with the new cycle. No cycle
passed before stopping may be larger than the new cycle, since the new
cycle could then be moved to its left, giving a smaller word.
\end{enumerate}
Hence some prefix of the least word is either pruned by the bound below,
which is valid for all its extensions, or enumerated to the end. The
first cycle may start at men $0,\ldots,4$ only, since a cycle whose least
man is $5$ would have length one. The word of the full part is reset at
the first full event, so interchanges stay within the parts. The
enumeration gives $47{,}526$ proper prefixes, including the empty one,
and $767{,}233$ choices of a proper prefix and its first full event.

\textbf{Bounding the rest of the history:}
After a full event, let $P=(q,i,w)$ be the previous type, next change
index and waiting multiset of any person, including a person who has yet
to take part in a full event. The person has already met $i$ partners,
counting the starting partner. At the next full change the new arrivals
number $6-i-|w|$, so the multiset of possible arrival indices is
\[
 U(P)=w\uplus\{i\}^{6-i-|w|},
\]
where the superscript counts copies. After that change the support stays
full, so no further arrivals occur. For $u\in U(P)$ put
$P_u=(q',i+1,U(P)\setminus\{u\})$, removing one copy, where the type
update at size six takes $-$ to $\mathrm O$, $\mathrm A$ to
$\mathrm S$, $\mathrm F$ to $\mathrm L$ and fixes the other types. Define
\[
 E_6(P)=\max_{u\in U(P)}
 \big(\tau_6(q,i,w,u)+\max\{0,E_6(P_u)\}\big),
 \qquad \max\varnothing=-\infty ;
\]
a person who has met all six labels cannot move. By descending induction
on $i$, $E_6(P)$ bounds every nonempty continuation on the line in the
full part, of any length and with any later partners. The table need
only supply keys from the proper prefixes and their successors in this
recursion, possibly including choices that cannot be realized
simultaneously. The program obtains $145$ keys and checks that the table
in \code{six.txt} has exactly these keys.

Suppose that the sum already incurred in the full part is $y$. Both
members of a current couple change at the same event or neither does, so
a couple with records $P,Q$ contributes at most $\max\{0,E_6(P)+E_6(Q)\}$
in the future, whatever the later partners. Current couples partition
the people. The program checks $y\le B_6(T)$ at each full event, computing the
allowance for the word up to that point; it does not use the allowance
to bound continuations. It stops a branch if
\[
 y+\sum_{\text{current couples }(P,Q)}\max\{0,E_6(P)+E_6(Q)\}\le0 .
\]
It updates the bound exactly as old couples are dissolved and new ones
formed. Otherwise it tries all possible next full events subject to the
two reductions. Every step creates new partnerships, so the test
terminates. A history with no
full event has sum zero. The test uses integer arithmetic throughout.

\subsection{How to divide the support sum}\label{g-sec:funds}
We give a finite set of sufficient conditions. The numerical values and
the checks for the unbounded ranges are in Section~\ref{g-sec:cert}.
Here $K=9$ is the small support cutoff, $D=62$ is a cutoff on
degrees, and $N=414$. Letters local to the proof of
Proposition~\ref{g-prop:links} are no longer in use.

\textbf{Arrivals and unused deposits:}
Fix a direction and a person of degree $t>0$. Write $s_i=s(v,i)$,
$s_0=1$, and $u_i$ for the first index at which the label of the
partner acquired at change $i$ entered this person's support.
We use the early-arrival accounting of versions 1.0 to 1.3 of this paper with
a separate calculation at small supports. Choose
\[
 0\le g_i\le h_i,\quad g_1=g_2=0,\quad
 g_i\ge g_{i+1}\ (i\ge14),\qquad b_i\ge0,\quad b_1=b_2=b_3=0.
\]
Put $G_j=\sum_{i=1}^j g_i$ and $H_t^0=\sum_{i=1}^t((i+1)h_i+b_i)$.
Keep from the support sum on this line the amount
\begin{equation}\label{g-baseH}
 H_t^0+h_1\min(s_1-2,2)+h_2\ind_{\{t\ge2,\ s_2\ge4\}} .
\end{equation}
We allow signed balances during the calculation.

Just after change $i$, there are $s_i-i-1$ opposite people in the
support never yet met. Deposit $g_i$ for each of them. At a meeting
release all prior deposits for that person. Each such label can be
met at most once. The remaining amount at change $i$ is
\begin{equation}\label{g-arrival}
 A_i(s_i,u_i)=(s_i-\max(4,i+1))_+(h_i-g_i)
                       +G_{i-1}-G_{u_i-1}-b_i .
\end{equation}
Indeed the two low indices where the coefficient of $h_i$ was
truncated have zero deposit. At $s_i\le4$ this whole expression
vanishes. At the end each still unmet label of arrival $u$ releases
$G_t-G_{u-1}$. These final amounts are separate from \eqref{g-arrival}.

For $5\le s\le K$ add $\varphi(s,u)$ to \eqref{g-arrival}, requiring
\begin{equation}\label{g-phicheck}
 \varphi(s,u)+\varphi(s,v)\le0\qquad (u,v\ge1,\ u+v\le s).
\end{equation}
For $s>K$ the deduction may depend on the person's change
number, even at the same meeting. Define $D_i(s)$ for $1\le i<s$.
For $10\le s\le28$ take the values of the file \code{bound/accounts.txt} (Section~\ref{g-sec:cert}), and require
\begin{equation}\label{g-eq:cost}
 0\le D_1(s)\le\cdots\le D_{s-1}(s),\qquad
 D_u(s)+D_{s-u}(s)\ge G_{u-1}+G_{s-u-1}\quad(1\le u<s).
\end{equation}
For $s\ge29$ put
\[
 Q_s=\max\{G_{s-2},G_{\lfloor s/2\rfloor-1}
                            +G_{\lceil s/2\rceil-1}\},\qquad D_i(s)=Q_s/2.
\]
In place of \eqref{g-arrival} at $s>K$ take
\begin{equation}\label{g-U}
 U_i(s)=(s-\max(4,i+1))(h_i-g_i)+G_{i-1}-b_i-D_i(s).
\end{equation}

We prove that these rules do not increase the total. At a new
pair with change numbers $i,j$ and arrivals $u,v$, use
Lemma~\ref{g-lem:meeting}. For $s\le K$ the assertion follows
from \eqref{g-phicheck} or the absence of a transfer.
For $10\le s\le28$, the second test in \eqref{g-eq:cost} controls arrivals
adding to $s$. We also check directly that
\begin{equation}\label{g-eq:crosscost}
 D_u(s)+D_v(s)\ge G_{u-1}+G_{v-1}
       \quad(u+v\le s).
\end{equation}
Then $i\ge u,j\ge v$ give the assertion. In particular we do not
assume that actual arrivals always add up to $s$.

For $s\ge29$ an arrival of one or two has zero prefix sum.
Otherwise we may increase an arrival until $u+v=s$. When both
arrivals are at least 14, balancing them cannot decrease the sum
of prefix sums, by monotonicity from index 14. For each
$3\le j\le13$ we check
\[
 G_{j-1}+G_{28-j}\le G_{13}+G_{14}.
\]
This proves the balanced bound at $s=29$ for smaller arrival $j$.
When $s$ increases by one from any $s\ge29$, the unbalanced
sum at this $j$ grows by $g_{s-j}$, at most the increase
$g_{\lfloor s/2\rfloor}$ in the balanced sum. Thus
\eqref{g-eq:crosscost} holds here too. The comparison uses only
the actual partnership, so a longer cycle causes no extra use of
any amount.

\textbf{Allowances at the last two changes:}
For a line of degree $t\ge2$ reserve an amount $\mathcal R(t,y)$
if its last two supports have sizes at least $y-1,y$, respectively.
The amount will be nonnegative and nondecreasing in the integer $y$.
Take $\mathcal R(1,y)=0$. We use different calculations for
$t>K$ and $t\le K$.

\textbf{Degrees greater than $K$:}
Take $R_i(s)=r_i(s-k_i)_+$ with $r_i\ge0$ and $k_i\ge4$ for
$K\le i\le N$, taking $R_i=0$ otherwise. Choose constants $B_i$
vanishing for $i\ge K$. Require
\begin{equation}\label{g-large}
 X_i(s):=U_i(s)-R_i(s)-B_i\ge0
 \qquad(s>K,\ i\ge1,\ s\ge i+1).
\end{equation}
At any change $i$ at least $(s_i-t-1)_+$ of the then present
labels remain unmet at the end, since the complete list has length
$t+1$. This gives at least $g_i(s_i-t-1)_+$ from the final deposits
made at index $i$. Reserve these amounts and the $R_i$ at the last
two indices, both of which are at least $K$.

We improve this estimate when $K\le i\le t\le D$. These indices
always have $s_i>K$. Put $J_*=2D+2$ and require
$2(h_i-g_i-r_i)\ge g_{D+1}$ here. For $s\ge J_*$ each of the
two expressions in $Q_s$ grows by at most $g_{D+1}$ per step.
Thus $X_i$ is nondecreasing from $J_*$ on. Define
\begin{equation}\label{g-envelope}
 E(i,t,y)=\min_{\substack{s\in\mathbb Z\\s\ge\max(i+1,y)}}
 \left\{X_i(\min(s,J_*))+g_i(s-t-1)_+\right\}.
\end{equation}
This minimum is attained by $s\le\max(J_*,y)$ and is nondecreasing
in $y$. At $s_i\ge y$ its value is covered by the excess in
\eqref{g-large} and the final deposits from index $i$.

For $K<t\le D$ put $H_t=H_t^0+\sum_{i=K}^t E(i,t,0)$,
and otherwise use $H_t=H_t^0$. For $t>K$ set
\begin{align}
 \mathcal R(t,y)={}&R_{t-1}(y-1)+R_t(y)
 +\mathcal E(t,t,y)+\mathcal E(t-1,t,y-1),\label{g-credit}\\
 \mathcal E(i,t,z)={}&
 \begin{cases}
 E(i,t,z)-E(i,t,0)&t\le D,\\
 g_i(z-t-1)_+&t>D.
 \end{cases}\notag
\end{align}
This spends each increment only after subtracting what went into $H_t$.
No deposit from a small support is needed here.

\textbf{Degrees at most $K$:}
For $2\le t\le K$ take the values of $\mathcal R(t,y)$ in
\code{bound/credits.txt} for $t<y\le32$. Take zero at $y\le t$,
and use the last value at $y>32$. Check monotonicity including
the zero boundary. We will pay this table by testing each possible
end of the line, while keeping track of the preceding support.

At a large support on such a line we may use
$U_i(s)+g_i(s-t-1)$ since $s\ge K+1\ge t+1$. Set $m_i=\max(4,i+1)$. For any $y\le32$
with $s\ge y$ this gives at least
\begin{align}
 Z(i,t,y)={}&\min_{\max(K+1,y)\le v\le32}
 \big\{(v-m_i)h_i+G_{i-1}-b_i-D_i(v)\big\}
 -g_i(t+1-m_i).\label{g-shortZ}
\end{align}
Indeed the expression being minimized is nondecreasing from 32 on,
as we check $2h_i\ge g_{16}$ for $i\le K$. In particular no bound
on actual support sizes is assumed. Only the deposits made at index
$i$ itself enter the additional term here.

\subsection{The finite check on a line}\label{g-sec:prefix}
We use signed numbers $P_t,C_t,O_t,I_t$ for $t\ge2$, constant
from $K$ on, with $I_2\le 0.15746$. These numbers divide up the
amounts according to what the first event must pay. The following
table specifies a type $q$ for a nonempty prefix of the line.
The degree in the table is the length of the prefix when we stop.
The right column is a required amount $T(q,t)$, set to zero for
\emph{all} types at $t=1$.
\[
\begin{array}{cll}
\toprule
 q&\text{condition}&T(q,t)\ (t\ge2)\\\midrule
 \mathrm A&s_1=2,\ t=1&\text{--}\\
 \mathrm P&s_1=2,\ s_2=3&P_t\\
 \mathrm S&s_1=2,\ s_2\ge5&I_t\\
 \mathrm F&s_1=2,\ s_2=4,\ t=2&0\\
 \mathrm D&s_1=2,\ s_2=s_3=4&I_t-\lambda_t\\
 \mathrm L_5&s_1=2,\ s_2=4,\ s_3=5&I_t-e_5(t)\\
 \mathrm L&s_1=2,\ s_2=4,\ s_3\ge6&I_t-e(t)\\
 \mathrm C&\text{child}&C_t\\
 \mathrm T&\text{first event a minimal three-cycle}&O_t-0.12\\
 \mathrm O&s_1\ge4&O_t+V_0\\
 \bottomrule
\end{array}
\]
Here $e(t)$ and $e_5(t)$ are defined in Sections~\ref{g-sec:links}
and~\ref{g-sec:extra5}, respectively. In every transfer key the type
$\mathrm L_5$ is represented by $\mathrm L$, with the two kept
separate in the prefix check itself. No child can
have $s_2=3$. All possibilities for $s_1=3$ follow from
Lemma~\ref{g-lem:three}. A line of type $\mathrm O$ sets aside $V_0=0.020=2\omega$,
using \eqref{g-baseH} directly at degree one and the $V_0$ in
its required amount otherwise. Only a singleton at first support
five needs to spend this reserve (Section~\ref{g-sec:extra5}).

The check uses states $(q,w)$ with $w$ the sorted multiset of
arrival indices of still unmet labels. Start with the empty type,
empty multiset and value zero. Just before change $i$, the previous
support size is $p=i+|w|$. Perform the following steps for $i=1,\ldots,K$.
\begin{enumerate}
\item For each $s$ from $\max(i+1,p)$ through $K$, add $s-p$
copies of $i$ to $w$ and remove any one entry $u$ as the new meeting.
Update the type by the table, allowing both types at $s_1=3$ and
forbidding $s_2=3$ for a child. From the previous value add
\eqref{g-arrival} and, at $s\ge5$, $\varphi(s,u)$.
Add $V$ at $i=2$ for a child with $s=4$, as justified by
Section~\ref{g-sec:cross}. Also add $\omega$ if $i=3$, the old type
is $\mathrm F$ and $s=5$, using just the increment in
Lemma~\ref{g-lem:extra5}. At $s=5$ require the key
$(q,i,w,u)$ to appear in the table of Lemma~\ref{g-lem:second5},
and add $\tau(q,i,w,u)$, using $q,w$ from before this step.
At $s=6$ impose the same requirement with the table of
Section~\ref{g-sec:six} and add $\tau_6(q,i,w,u)$ there.
\item Let $a$ be the resulting value, $w'$ the new multiset, and $q'$
the new type. Before retaining the minimum for each resulting
state check
\begin{equation}\label{g-stop}
 a+\sum_{u\in w'}(G_i-G_{u-1})
   \ \ge\ T(q',i)+\mathcal R(i,\min(s,p+1)).
\end{equation}
This is exactly the required test for a stop here, with the
complete refund. It matters that we still know $p$.

\item From each state \emph{before} change $i$ also consider the
first support $s>K$. The updated type $q'$ is determined as for
$s=K+1$ and then stays fixed. Let $a$ be the previous minimum.
For $t>K$ check
\begin{equation}\label{g-exit}
 a+\sum_{j=i}^{K-1}B_j\ \ge\ T(q',K).
\end{equation}
All these changes exist and have large support. At later indices
the remaining amount was already handled by \eqref{g-large}
and \eqref{g-credit}. The type requirement is constant from $K$ on.

\item At the same exit, consider every $i\le t\le K$ instead.
Drop the first $t-i+1$ entries of the sorted $w$ (or all if
there are fewer) to get $w_0$. Put
\[
 a_0=a+\sum_{u\in w_0}(G_{i-1}-G_{u-1}).
\]
At most $t-i+1$ of the waiting labels can still be met, at changes
$i,\ldots,t$, and we dropped the largest deposits; $w$ stays sorted,
since new arrivals carry the largest index. The sum counts only deposits made
before $i$. If $i=t$ check
\[
 a_0+Z(t,t,0)\ge T(q',t)+\mathcal R(t,p+1).
\]
Otherwise for $t<y\le32$ check
\[
 a_0+\sum_{j=i}^{t-2} Z(j,t,0)+Z(t-1,t,y-1)+Z(t,t,y)
 \ \ge\ T(q',t)+\mathcal R(t,y).
\]
These checks suffice by \eqref{g-shortZ} and monotonicity. The
deposits made before $i$, which enter $a_0$, and those made at indices
$j\ge i$, which enter $Z$, are disjoint. At $i=t$ the last two supports
are $p$ and some $s>K$, so $y=p+1$ there.
For $y\le t$ the comparison at $t+1$ applies since both final
supports in this last case are at least $K+1$.
\end{enumerate}
Every actual small prefix occurs in this calculation. The support
only grows, so the multiset before removal lists precisely the
available unmet partners. After a stop has been checked, the cost
of any continuation depends only on the updated state. Induction
on prefix length therefore justifies keeping the minimum. Since
$s_K\ge K+1$ every line either stops at a small support or has
one of the exits considered above.

\textbf{Using both directions:}
When a child or a new person in an ordinary singleton of degree
$t\ge2$ receives a partner of degree $a$ making change $j\ge2$,
put $y=a-j+2$. The two people make their next change together. In reverse order the old partner has indices
$y-2,y-1$ at that event and at formation of the pair, respectively.
Thus the last two reverse support sizes of the new person are at
least $y-1,y$. Use $\mathcal R(t,y)$ from that reverse line. For a
child $j=2$, giving $y=a$. No person makes two draws in one direction
since the first event is unique. A draw in the opposite direction
uses a different copy of the support identity.

\begin{lemma}[accounts; proved by hand, the finite check by \code{bound/verify.py}]\label{g-accounts}
Suppose \eqref{g-phicheck}, \eqref{g-large}, the slope condition for
\eqref{g-envelope}, the monotonicity of the table $\mathcal R(t,y)$ and
the finite check of this section hold. Then in each direction the right
side of \eqref{g-eq:money} supplies, summed over all people,
simultaneously: for each nonempty line of degree $t$ and type $q$ the
amount \eqref{g-baseH} with $H_t$ in place of $H_t^0$, plus $T(q,t)$,
subject to the set-asides stated with the table; and the credits
$\mathcal R(t,y)$, or $\mathcal R_*(t,y)$ of
Section~\ref{g-sec:rank}, for the draws from the opposite direction.
The incoming payments $V$, $\omega$, $\tau$ and $\tau_6$ added in the
finite check come from Lemmas~\ref{g-lem:donor}, \ref{g-lem:chain4},
\ref{g-lem:extra5}, \ref{g-lem:second5} and~\ref{g-lem:six}.
\end{lemma}
\begin{proof}
The amounts at meetings cannot increase, as shown above. The finite
check covers every small prefix, with the stop tested before merging
states, and \eqref{g-large} covers the large supports. The deposits
made before an exit and those at later indices are disjoint, and the
reserves $R_i$ and the final deposits are used only in the credits of
the opposite direction, once per person, after subtracting what entered
$H_t$. The reserve $V_0$ of a line of type $\mathrm O$ is spent only by
Lemma~\ref{g-lem:extra5}. All statements concern the sum over people and
both directions. In particular transfers between the members of a
meeting need not be feasible on either line in isolation.
\end{proof}

\subsection{A joint reverse credit for a child and its parent}\label{g-sec:rank}

Consider an exceptional event $C$ where both children continue.
Let $x$ be one child of degree $t$ and $v$ the parent of degree $d$
paired with $x$ at $C$. Only in the range
\[
 K+2\le d\le44,\qquad 2\le t\le\min(D,d-1)
\]
do we change the credit used in \eqref{g-par}. All supports in the
following calculation are in reverse order. Let $s$ be the support
size at $C$ and $p$ the support size at the preceding reverse change
of $x$ and $v$. The two lines share both events. At $C$ their
indices are $t,d-1$ respectively, so $s\ge d$ and $p\ge d-1>K$.

We first give a lower bound $B(t,s,p)$ from the child's last two
supports when their respective sizes are at least $p,s$. For $t>K$ use
\[
 B(t,s,p)=R_t(s)+R_{t-1}(p)+
        \mathcal E(t,t,s)+\mathcal E(t-1,t,p)
\]
by the argument of \eqref{g-credit}. For $t\le K$ let $M_t$ be the
minimum of
\[
 a_0+\sum_{j=i}^{t-2} Z(j,t,0)-T(q',t)
\]
over the exits $i<t$ in the last item of the prefix check.
Such an exit occurred since $p>K$. Use
\[
 B(t,s,p)=M_t+Z(t,t,\min(s,32))+Z(t-1,t,\min(p,32)).
\]
Both definitions are nondecreasing in each support bound.

On the parent's reverse line put
\[
 F(i,d,r)=X_i(r)+R_i(r)+g_i(r-d-1)_+
                   -\ind_{\{d\le D\}} E(i,d,0),
 \qquad K\le i\le d,
\]
where an absent $E$ term is zero. This nonnegative remainder is
available at index $i$ of actual support $r$. The last term
subtracts what was included in $H_d$. Define
\[
 A(d,s,p)=F(d-1,d,s)+
 \ind_{\{d\le D\}}\left[
 F(d-2,d,p)+\sum_{i=\max(K,d-7)}^{d-3}\min_{i+1\le r\le p} F(i,d,r)
 \right].
\]
Indeed the previous support at index $d-2$ has size $p$, and
all earlier support sizes are at most $p$.

\textbf{The last two partners:}
For a change at index $i$ with support size $w$ and arrival $u$
satisfying $u\le i<w<2u$ put
\[
 L_{i,u}(w)=D_i(w)-G_{u-1}
       +\min_{1\le j\le w-u}\{D_j(w)-G_{j-1}\}.
\]
This is nonnegative by \eqref{g-eq:crosscost} and monotonicity of
the deductions. Indeed the other arrival is at most $w-u$,
and its change index is at least its arrival. Thus the unused
amount on this partnership is at least $L_{i,u}(w)$. Allocate it
to this endpoint. The other endpoint cannot make such a claim
since both arrivals would have to exceed $w/2$.

Suppose $d\le s<d+6$. If $p=d-1$, the parent has already met
all $d-1$ previously visible labels before $C$. Both remaining
partners therefore have arrival at least $d-1$. If $p=d$,
only one previously visible label is unmet, so at least one of
these two partners has arrival at least $d-1$. Also if $s=d$,
the final partner has arrival exactly $d$.

At $C$ an arrival $d-1$ thus provides
$\Delta(d,s)=L_{d-1,d-1}(s)$, since $s<2(d-1)$.
For the final change set $m=d$ when $s=d$ and $m=d-1$ otherwise.
When its arrival is known to be at least $m$, we can use
\[
 T(d,s)=\min\left\{R_d(2m)+E(d,d,2m)-E(d,d,0),\quad
  \min_{\substack{\max(s,d+1)\le w<2m\\ m\le u\le d}}
       \{F(d,d,w)+L_{d,u}(w)\}\right\}
\]
for $d\le D$, setting $T(d,s)=0$ for $d>D$. When the final
size is at least $2m$, the first term suffices by monotonicity
in \eqref{g-envelope}. Otherwise the second term applies.
These two possible extra claims are at distinct events and
$F$ at index $d$ has not yet been used. Thus the additional
amount is at least
\[
 J(d,s,p)=\begin{cases}
 \Delta(d,s)+T(d,s)&p=d-1,\\
 T(d,s)&p=d=s,\\
 \min\{\Delta(d,s),T(d,s)\}&p=d<s,\\
 0&p>d.
 \end{cases}
\]
Now put
\[
 P(t,d)=\min\left\{ B(t,d+6,d-1),\quad
 \min_{\substack{d\le s<d+6\\d-1\le p\le s}}
 [B(t,s,p)+A(d,s,p)+J(d,s,p)]\right\}.
\]
At $s\ge d+6$ the first term suffices by monotonicity, without
any withdrawal on the parent.

Use $\mathcal R_*(t,d)=\max\{\mathcal R(t,d),P(t,d)\}$ in
\eqref{g-par}, leaving $\mathcal R_*=\mathcal R$ outside the indicated
range. The maximum selects just one calculation on the child.
The parent has an initial swap in the forward direction and therefore
requests no credit of its own from the reverse line. Each parent
belongs to a single exceptional output and pays for just its own
child. On the parent's reverse line the reserves $R_i$ at indices
$K\le i\le d$ are free, because the parent's forward first event is an
initial swap and so draws no credit; the excess of $X_i$ and the final
deposits are free beyond $E(i,d,0)$, which is subtracted because it lies
in $H_d$; and the $B_i$ vanish for $i\ge K$. Thus all these withdrawals coexist with those for ordinary
singletons, stopped children and the other direction. The finite
comparison is implemented in \code{bound/rank.py}.

\subsection{Paying the first events}\label{g-sec:pay}
Let $\sigma_d=H_d-L(2h_d)$.
For $d\ge2$ impose
\begin{align}
 \sigma_d+h_2+I_d&\ge0,\qquad \sigma_d+P_d\ge-0.460,\notag\\
 \sigma_d+C_d&\ge-0.279,\qquad \sigma_d+O_d\ge-0.560,\qquad
 C_d\ge-0.19 .\label{g-sg}
\end{align}
For $2\le t<y$ put $x=h_t+h_{y-1}$ and
$Y=H_t+2h_1+h_2+\mathcal R(t,y)$.
Define $Y_*$ by using $\mathcal R_*(t,y)$ in place of
$\mathcal R(t,y)$ in this expression. Require
\begin{align}
 L(x)&\le Y+O_t,\label{g-sn}\\
 L(x)+h_y&\le Y_*+C_t+\sigma_y+P_y+c(t,y).\label{g-par}
\end{align}
We also use
\begin{align}
 h_1-h_2&\ge\lambda_2,\quad h_1-h_4\ge 0.273,\quad
 2h_1+h_2\ge 0.560+0.273,\notag\\
 &
 2h_1+h_2-h_3\ge 0.739,\notag\\
 4h_1-V_0&\ge2h_1+0.273,\quad
 L(2h_1)+L(2h_2)-2L(h_1+h_2)>0.16,\label{g-small1}\\
 L(2h_2)-L(3h_2)&>0.680-h_1,\qquad
 C_3\ge0,\qquad H_4-0.19\ge H_3.\label{g-small3}
\end{align}
Put $H_*=\min(H_4+C_4,H_5-0.19)$. With $Z_*=3h_1-h_2-0.15746+P_2$ require
\begin{align}
 L(2h_1+h_2)&\le Z_*,\notag\\
 2L(h_1+h_2/2)+2V&\le Z_*+H_*+h_1+h_2-0.460.\label{g-stopped}
\end{align}
For $t=2,3$ and $a\ge3$, put $J(3)=0.047$, $J(a)=0.097$ for
$a\ge4$. Require
\begin{align}
 2L\big((2h_1+h_2+h_t+h_a+h_{a-1})/2\big)
   +\max(V,2V-J(a))\qquad&\notag\\
 \le Z_*+H_t+h_1+h_2+C_t+\mathcal R(t,a)+\sigma_a+P_a.&\label{g-mixed}
\end{align}

\begin{theorem}[criterion; proved by hand]\label{g-induct}
Under the stated conditions every history satisfies $J\le e^F$.
\end{theorem}
\begin{proof}
Return to the nonempty counterexample with the fewest events.
In each direction the support sum is $2\sum_x q_{e_x}$ over active
labels by \eqref{g-eq:money}. Charge $2L(p_{e_x})$ per active label,
initially giving a positive difference $2z_{e_x}$ between the charge
and the corresponding part of the sum.

For an exceptional event $C$ in Lemma~\ref{g-lem:extend} or
an assigned singleton there, replace the charge by
$2L(p_C-p_A)-2D(o)$, subject to the following refinement.
The difference from $2q_C$ becomes $-2v_C$. Subtracting the
positive parts of the $v_C$ in the definition of $\widehat z_A$
leaves at least $4\widehat z_A>0$ from the swap and these events.

For the ordinary singletons in Section~\ref{g-sec:chain4} use
\eqref{g-eq:chaincharge} instead. Use the full signed differences
when an assigned singleton occurs there, and otherwise the bound
\eqref{g-eq:chainfree}. When both exceptional events on $A$
supply a pair of children as in \eqref{g-eq:residual}, use that
signed calculation together with the simultaneous case at the
end of Section~\ref{g-sec:chain4}. These rules pay the indicated
children with a strict surplus from the unlinked swaps in the
signed calculations. All other initial swaps retain their
reduced gaps. The ordinary singletons of Section~\ref{g-sec:chain4}
have a unique preceding exceptional event. In particular the
two rules for the charge of a singleton are never added together.

Use Lemmas~\ref{g-lem:second5}, \ref{g-lem:cffp} and \ref{g-lem:common}
for the payments on five labels and Lemma~\ref{g-lem:sixpay} for
those on six. Use the joint comparison in case 4 of the latter
before applying the separate endpoint comparisons. Remove that
isolated component, just as for the isolated pair in
Lemma~\ref{g-lem:second5}. Pay stopped single links by
Lemma~\ref{g-lem:opposite} and the remaining components by
Proposition~\ref{g-prop:links} with the indicated modifications.
Section~\ref{g-sec:grants} gives the additional payments $c(t,d)$
when both children continue. Its joint comparisons leave the
required payments to children and links available. All these
rules apply in each direction.

A positive payment from the gaps on five or six labels leaves
strict surplus, either in its own group or in an adjusted component
comparison. The same holds for the signed comparisons on unlinked
swaps. A mixed-event reserve used in Lemma~\ref{g-lem:cffp} is
internal to the charge comparison and has a remaining link unless
case 4 of Lemma~\ref{g-lem:sixpay} applies. If no such payments from gaps occur
and there is a remaining link in either direction, the strict
inequality of Proposition~\ref{g-prop:links} gives that difference.
If there is no such link, each initial swap not used for
Lemma~\ref{g-lem:opposite} has a positive difference left. This
also holds if its signed difference is used in \eqref{g-eq:residual}.
Hence we need consider only the case where all initial swaps on
both sides are those used by Lemma~\ref{g-lem:opposite}. They have no
gap reductions. Since no other charges have been substituted, any
active label whose first event is not an initial swap leaves
a positive difference too.

If all active labels in both directions start with these swaps,
every active person has degree two. The initial and final swaps
therefore form disjoint cycles of alternating minima and maxima,
as each swap sends or receives two couples. No minimum sends both
outputs to the same maximum since this repeats a partnership.
For a cycle with $m\ge2$ minima, sum over the indicators of membership
of the minima in an ideal. Each intervening maximum has two choices
if both adjacent minima are present and one otherwise. Hence the ideal
count of this component is
\[
 \operatorname{tr}\left(\begin{pmatrix}1&1\\1&2\end{pmatrix}^{m}\right)
 =a^m+b^m\le (a^2+b^2)^{m/2}=7^{m/2}\le e^{2m(h_1+h_2)},
 \qquad a,b=(3\pm\sqrt5)/2 .
\]
The inequality follows by dividing $a,b$ by $\sqrt{a^2+b^2}$.
There are $4m$ people in the component, each of degree two.
Multiplication over components gives $J\le e^F$ directly, since
disjoint components multiply and inactive labels contribute the factor
one; this holds for every $n$, including the empty history. The
assumption $4(h_1+h_2)\ge\log7$ is verified by the test $(2,4,7)$ of
\code{bound/verify.py}, see Section~\ref{g-sec:cert}.

Here is the total comparison that remains to be proved.
Write $Q_0$ for the two support sums added together and $C_0$
for the sum of charges after the substitutions. Denote by $T_0$
the convexity savings actually reserved for the link and
five-label comparisons (the terminal savings, $J_a$ with the
indicated replacements, and the $0.047$ at an unlinked swap when
used). For each event in Section~\ref{g-sec:grants}, include in
$T_0$ also the part of its payment $W$ supplied by convexity.
Use at most $W$ and at most the available saving after all prior
reservations, as proved there. The rest of $W$ comes from the
signed comparisons. All savings in $T_0$ are disjoint.
Let $M_0$ consist of
\begin{itemize}
\item the payments on links, including the increases charged to
links but excluding any increase supplied by a singleton,
\item the amounts $B(T)$ and $B_6(T)$, including the additional
amounts in Lemmas~\ref{g-lem:common} and \ref{g-lem:cffp}, except for
internal assignment transfers of $\mathrm D$ and payments from
the mixed-event reserve,
\item the payments $2kV$ from \eqref{g-eq:residual} and $k_Y V$ from
Section~\ref{g-sec:chain4}, and all the payments $W$.
\end{itemize}
Sum these quantities in both directions. Outside the direct
cycle case the preceding strict comparison reads
$C_0-Q_0+T_0>M_0$. We will show that the support sums plus these
payments suffice for the charges even with the convexity savings
set aside, giving $C_0+T_0\le Q_0+M_0$. All other transfers below
are internal to this last comparison.

\emph{No amount is used twice.} The positive cases of $B(T)$ are paid
as follows: for $a_T=8$ or $6$ by the reduced gaps of the unlinked pair;
in the linked rows by the gaps of the pair, which also pay the isolated
link and its increase once; for $a_T=4$ with $u=1$ by $4\widehat z_a$
and half of the gap of $b$ (when $b$ has a remaining link, the joint
comparison replaces the star of $b$); in Lemma~\ref{g-lem:common} by
$4z_B$ and $2(-v_C)_+$; in Lemma~\ref{g-lem:assignedextra} by the
assignment deduction $2D(o)$. These cases exclude one another at a given
$T$: the counts $a_T$ differ, Lemma~\ref{g-lem:common} requires that no
$\mathrm C$ key has $u=1$, and Lemma~\ref{g-lem:assignedextra} has only
one initial swap; \code{bound/checkfive.py} uses exactly this case split.
No swap is used twice across the cases. An unlinked pair, or the swap
$a$ of the case $u=1$, is used once, since its output of second support
five fixes $T$; the swap $b$ of that case may be used once per output
and pays half of $4y$ each time; the swap $B$ of
Lemma~\ref{g-lem:common} has both outputs at $T$. None of these swaps is
used by Lemma~\ref{g-lem:opposite}, since each has a successor of
support five, or by \eqref{g-eq:residual}, which needs two exceptional
outputs. None is in the link graph except $b$ with one remaining link,
which uses the joint comparison in place of its star, so the coefficient
on $z_b$ is still $2.75+1.25=4$ in total.

The negative part $2(-v_C)_+$ is used by Lemma~\ref{g-lem:common} only
when both children of $C$ next move at support five, by
\eqref{g-eq:chainfree} only when a child has second support four, and in
\eqref{g-eq:residual} only when $k\ge1$, again support four. In the
simultaneous case of Section~\ref{g-sec:chain4} only $v_C<z_A$ is used,
which also holds for $(v_C)_+$. The convexity gap at an unlinked swap has
two possible uses, the $0.047$ in the case $a_T=4$ (at the swap $a$,
whose other output moves directly to $T$) and $J(a)$ in
\eqref{g-mixed}, which applies only when the other output of $A$ has a
second exceptional event; these are disjoint, neither is in $T_0$, and
when both outputs of $A$ need $J$ the two parent pairs are disjoint. At
a singleton the assignment deduction
$2D(o)=\sum_{v\in o}(h_1-h_{d_v})$ is at least
$\sum_{v\in o}(\lambda_{d_v}+0.040)$ for degrees at least four, with
margins $0.34657-u_d-\lambda_d$ of $0.04007$, $0.04057$ and $0.04157$; a
two-label group pays $4(0.273)>2(0.273+0.040)$ for one output; in
Section~\ref{g-sec:chain4} the deduction $2D_Y$ remains in the charge,
and $w_Y$ only measures the cost to the gap; each person of type
$\mathrm D$ has one fourth change and claims $0.040$ at most once. The
reserve $V_0=2\omega$ is spent only by Lemma~\ref{g-lem:extra5}. The $V$
for a child at second support four comes from exactly one of a stopped
sibling (through \eqref{g-stopped} or \eqref{g-mixed}),
\eqref{g-eq:residual} as $2kV$, and Section~\ref{g-sec:chain4} as
$k_YV$, and all of these are in $M_0$. The additional $0.060$ of
Lemma~\ref{g-lem:cffp} is paid inside the one-neighbor comparison centered at $a$ or from the
mixed-event reserve, as shown there; the allowances $B_6(T)$ and the payments $W$ of
Section~\ref{g-sec:grants} are disjoint from the uses above by the disjointness paragraphs of
Lemma~\ref{g-lem:sixpay} and of Section~\ref{g-sec:grants}.

In the calculations below, a person of degree $a$ with $j$ occurrences
in the past of $e$ contributes $\sum_{\ell=0}^{j-1}h_{a-\ell}$ to
$2p_e$. For positive $X_1,X_2$ with $X_1+X_2\le2p_e$, convexity
and monotonicity give
$2L(p_e)\le L(X_1)+L(X_2)$. The same reasoning applies to
$p_C-p_A$. We can group the terms by the partners at formation,
as in the exchange of child terms of Abdul-Hadi (2026e).

\textbf{Ordinary groups with $m\ge2$ labels:}
Using just the weights of the $2m$ new people and averaging gives
\[
              2mL(p_e)\le\sum_{v\ \mathrm{new}} L(mh_{d_v}).
\]
For $m=2$ each new person of degree $d\ge2$ has
$H_d+2h_1+h_2+O_d$ after setting aside $V_0$ and any reverse credit.
This pays $L(2h_d)+0.273$ by \eqref{g-sg} and \eqref{g-small1}.
At degree one $4h_1-V_0$ suffices, since $L(2h_1)\le 2h_1$.
Thus the four new people can each spare $0.273$. There are at
most two assigned outputs by Lemma~\ref{g-lem:assignment}, so each
member of an assigned output can receive the $\lambda_d$ for
that member's own degree $d$. If only one output is assigned,
there is also room for the extra $0.040$ per member in
Lemma~\ref{g-lem:assignedextra}, since $4(0.273)>2(0.273+0.040)$.

For $m\ge3$ a person of degree $d\ge2$ has at least
$H_d+h_1+O_d-0.12$, even for a minimal three-cycle followed by
another change of support three. This pays $L(3h_d)$ by
\eqref{g-sg} and \eqref{g-small3}, since $L(2x)-L(3x)$ decreases
for $x>0$ by differentiation of $w/(e^w-1)$. At degree one
$3h_1$ for the three-cycle or $4h_1-V_0$ otherwise suffices.

\textbf{Ordinary singletons:}
At such an event $C$, for each new person let $t$ be that person's
degree, $a$ the degree of the partner received and $j\ge2$ the
index on the latter's line. Put $y=a-j+2$. Their two weights
$h_t,h_{y-1}$ count towards $2p_C$. If $C$ has an assignment from
$A$, they still count towards $2(p_C-p_A)$, since the removal
of $A$ uses at most the term $h_a$ on the partner's line.
When using \eqref{g-eq:chaincharge} the terms still count towards
twice its argument, since only the previous events on each
participant have been removed. The new event has just one new
label, so it moves the received partners at the indicated indices.
The two new people receive distinct old partners, even in a longer
cycle. Hence we can charge each new person $L(h_t+h_{y-1})$.
In the assigned case use
$2D(o)=\sum_{v\in o}(h_1-h_{d_v})\ge\sum_{v\in o}\lambda_{d_v}$.
This follows from the two difference bounds in \eqref{g-small1}
and monotonicity. At degrees four and higher this also covers the extra $0.040$ of Lemma~\ref{g-lem:assignedextra}, by the bounds there.

After the separate reserve $V_0$, at $t=1$ we have $4h_1-V_0$.
The old partner also stops, so $y=2$ and this is enough for
$L(2h_1)$. At $t\ge2$ we have
$H_t+2h_1+h_2+O_t+\mathcal R(t,y)$. Use \eqref{g-sn} when $y>t$.
Otherwise $h_{y-1}\ge h_t$, and \eqref{g-sg} and \eqref{g-small1}
suffice. No assignment uses the singleton's reserve $V_0$.

\textbf{Initial swaps:}
For each swap $A$, separate the charge $4L(p_A)$ into the four
charges $L(2h_d)$ by convexity. At a swap with one terminal and
one linked output, average first on each side. On a side with
degrees $1,d$ this saves at least
$L(2h_1)+L(2h_2)-2L(h_1+h_2)>0.16$ by convexity and $d\ge2$.
This provides $0.32$ per such swap. The $J_a$ saving at other
specified swaps was proved in Proposition~\ref{g-prop:links}.
In the case of Lemma~\ref{g-lem:second5} using $0.047$, use
$j(2,3)$ on the specified unlinked swap. On a double link take the full convexity saving
from both swaps as in Proposition~\ref{g-prop:links}, unless
the full gaps alone are used in case 1 of Lemma~\ref{g-lem:sixpay}.
Use the replacement savings
of Lemma~\ref{g-lem:cffp} when applicable, except in case 4 of
Lemma~\ref{g-lem:sixpay}. Also reserve the specified parts of
$J_H,J_u,J_0$ in Section~\ref{g-sec:grants}, taking $J_u$ at
the exceptional event. These uses of the convexity gaps are disjoint.

A degree-one member pays the separate charge from $H_1=2h_1$.
A parent pays its charge and carries the signed balance
$\sigma_d+P_d$ to the exceptional event. Every other member
of degree $d\ge2$ has $s_2\ge4$, so has $H_d+h_2$ plus the
table amount. For type $\mathrm S$ this suffices by \eqref{g-sg}.
For type $\mathrm F$ the table amount is zero. Exactly $Z$ more
is required, since $H_2+h_2=2h_1+4h_2$. Every link pays $Z$ at degree two, using
Lemma~\ref{g-lem:opposite} for a stopped single link. An assignment
gives $\lambda_2\ge 0.15746\ge Z$.
For type $\mathrm D$ there is no single link by
Lemma~\ref{g-lem:assignment}, so $\lambda_d$ is available.
For type $\mathrm L$ at least $e(d)$ is available.
On a type $\mathrm L_5$ line the $\omega$ included in the
prefix check is separate from $e_5(d)$ by Lemma~\ref{g-lem:extra5}.
For double links this is exactly the specified payment. For assignments both fit in $\lambda_d$ together.
In all three cases the result is at least $H_d+h_2+I_d$.
At size five the positive allowances
$B(T)$ have already been reserved, and the size-six transfers use only the allowances reserved for them.
These statements use the total payment inequality of
Proposition~\ref{g-prop:links} for the remaining components,
summed over the incident swaps, together with the two separate
payments for stopped links and special pairs.

\textbf{Parents and children:}
For a parent of degree $a$ and the child of degree $t$ received
at the exceptional event $C$, we have the parent's balance
$\sigma_a+P_a$ and the child's $H_t+h_1$, supplemented at
$t\ge2$ by $h_2+C_t+\mathcal R(t,a)$. The pair changes again
together or stops together, so $a=2$ exactly when $t=1$.
A stopped pair has at least $Z_*$ by \eqref{g-sg} at $d=2$
and $I_2\le 0.15746$.

If at least one child stops we pay $2L(p_C)$.
Each stopped pair contributes $2h_1+h_2$ to $2p_C$.
If both stop the first comparison in \eqref{g-stopped} suffices.
Otherwise write $t,a$ for the degrees on the continuing pair.
We have $2p_C\ge 2h_1+h_2+h_t+h_a+h_{a-1}$.
We need $V$ beyond the charge for a possible payment to the
continuing child (or for the internal payment in
Lemma~\ref{g-lem:cffp} if that child moves next at support size
five), or $2V$ if the other output of $A$ has a
second exceptional event. In this latter case $A$ is unlinked
and has no second support of size five. Its two parents on
this output have degrees $2,a$. Averaging their charges saves
at least $J(a)$ by the same convexity estimate as in the link
proof, since $j(2,3)\ge0.047$ and $j(2,4)\ge0.097$.
The two outputs use disjoint people if both need this saving.
It is internal to this comparison and was never included in $T_0$.
Thus \eqref{g-mixed} suffices at $t=2,3$. At $t\ge4$ use
$H_t+C_t\ge H_*$ since $H_5=H_5^0$ and $H_t^0$ increases with $t$
(\code{bound/verify.py} asserts $H_t^0+C_t\ge H_*$ for $4\le t\le4N$;
$C_t$ is constant from $K$ on). Also use $p_C\ge h_1+h_2/2$ and \eqref{g-sg} for
the parent. The last comparison of \eqref{g-stopped} gives $2V$
without needing any convexity saving.

If both children continue we pay the substituted charge.
Here $2(p_C-p_A)$ is the sum of the two $h_{a-1}+h_t$ terms.
Averaging and distributing $-2D(o)$, it suffices per pair to pay
\[
                L(h_{a-1}+h_t)-h_1+h_a .
\]
For $a>t$ take the joint credit of Section~\ref{g-sec:rank}
and the additional $c(t,a)$ from Section~\ref{g-sec:grants}, and
use \eqref{g-par}. For $3\le a\le t$ the $L$ term is at
most $L(2h_t)$, and
\[
 (\sigma_a+P_a)+(\sigma_t+C_t)+2h_1+h_2-h_a
 \ge -0.460-0.279+2h_1+h_2-h_3\ge0 .
\]
This pays all charges. Every reserve used by another line has
been included at its source. Thus $C_0+T_0\le Q_0+M_0$ as claimed,
contradicting the strict comparison.
\end{proof}

\subsection{An exact certificate for all degrees}\label{g-sec:cert}
Take $N=414$, $K=9$, $D=62$, and
\[
 V=0.189999997,\quad V_0=0.020,\qquad C=1.430 .
\]
For $1\le i\le N$ the file \code{bound/weights.txt} gives the rows
$(i,h_i,g_i,b_i,r_i,k_i)$; the entries $h_i,g_i,b_i,r_i$ are integers in
units of $10^{-15}$ and the thresholds $k_i$ are unscaled. In the same
units the file \code{bound/accounts.txt} gives the roles
$P_d,C_d,O_d,I_d$ for $2\le d\le9$, the constants $B_i$, the rows
$\varphi(s,u)$ for $5\le s\le9$ and the deductions $D_i(s)$ for $10\le s\le28$
(rows \code{cost}, one for each $s$, with the values $D_1(s),\ldots,D_{s-1}(s)$); \code{bound/credits.txt} gives the
credits $\mathcal R(t,y)$ for $2\le t\le K$ and $t<y\le32$; and
\code{bound/five.txt} and \code{bound/six.txt} give the $51$ values
$\tau$ and the $145$ values $\tau_6$. The SHA-256 hashes of these five
files begin with \code{c13659fbf346e4cf}, \code{c0932eac4e065fd2},
\code{ba5c07a19ce90c9d}, \code{b6d3094268d5004f} and
\code{3b3bc715c0794f0e}, respectively. For $i>N$ take the continuation
of Abdul-Hadi (2026e, 2026p),
\[
 h_i=\frac{C}{i(i-1)},\quad g_i=\frac{h_i}{2},\quad
 b_i=(\rho i-\rho_0)h_i,\quad R_i(s)=0,\qquad
 \rho=0.414,\quad\rho_0=0.23 .
\]
The checks include all signs, monotonicities and ratios at $N,N+1$.
We impose $D\ge16$ and $N\ge50$, so all slope checks below
are beyond the finite change-dependent deductions.
The continuation has $h_i/h_{i+1}=(i+1)/(i-1)\le1.8$ and
decreasing $g_i$.

\textbf{Support comparisons:}
The program \code{bound/verify.py} runs the recursion of Section~\ref{g-sec:prefix} and
checks \eqref{g-phicheck} over the indicated ranges. It checks
\eqref{g-large} for $i\le N$ through $s=2N+2$ and checks
$2(h_i-g_i-r_i)\ge g_{N+1}$ for all these $i$.
As $s$ increases by one from $s\ge2N+2$, the two expressions in
$Q_s$ increase by $g_{s-1}$ and $g_{\lfloor s/2\rfloor}$ respectively.
Both increments are at most $g_{N+1}$, which extends \eqref{g-large}
for these indices. The stronger slope condition at $K\le i\le D$
is checked for \eqref{g-envelope}.

For $i>N$, the first expression $G_{s-2}$ is at most
$G_N+C/(2N)$. Before subtracting $Q_s/2$ the amount in
\eqref{g-U} is at least $G_N-b_{N+1}$.
Here $b_i$ decreases throughout the tail, since $\rho(N+1)>2\rho_0$.
We check $G_N\ge2b_{N+1}+C/(2N)$.
For the balanced expression it suffices to have
\begin{equation}\label{g-balance}
 \tfrac12(2j-i-1)h_i+G_{i-1}-G_{j-1}\ge b_i\qquad(j\ge3).
\end{equation}
Take $s=2j$ for even sizes and average the two adjacent even
comparisons for odd sizes. This is legitimate: for $i>N$ we have
$s\ge i+1\ge N+2$, so both even neighbors have $j\ge3$, and $U_i(s)$
and the balanced term of $Q_s$ are affine in $s$ between consecutive
even sizes. Check \eqref{g-balance} directly for
$N<i\le2N$, $3\le j\le N$. Also check $g_j\ge g_N$ for
$3\le j\le13$. For $i>2N$ its left side is
nonincreasing in $j$ through $N+1$ because
$h_i\le h_{2N+1}\le g_N\le g_j$ at each step $3\le j\le N$.
For $i,j>N$ divide the left side by $h_i$ and telescope to obtain
\[
 \tfrac12\left(2j-2i-1+\frac{i(i-1)}{j-1}\right)
 \ge \sqrt{2i(i-1)}+\tfrac12-i\ge\rho i-\rho_0 .
\]
The first inequality is arithmetic-geometric mean in $j-1$.
For the second,
$2i(i-1)-((1+\rho)i-1/2-\rho_0)^2$ has positive quadratic
and linear coefficients, as $1.414^2<2$ and $1.414\cdot1.46>2$, and is
nonnegative at $N$.

\textbf{Degree comparisons:}
For $d\ge N+1$,
\[
 \sigma_{d+1}-\sigma_d
 \ge \frac{(1+\rho)C}{d}
     +\frac{(1-\rho_0)C}{d(d+1)}-\frac{2d}{d^2-1}\ge0.
\]
Indeed the increase in $L$ is at most $\log((d+1)/(d-1))$ by
$|L'(x)|\le1/x$. This is at most $2d/(d^2-1)$ by
$\log x\le(x-1/x)/2$ for $x\ge1$, by differentiation.
For the final inequality use $(1+\rho)C\ge2$ and
$(1-\rho_0)C(d-1)\ge2$.

We use the slightly sharper consequence
\[
 \sigma_t-\sigma_j\ge 0.022\log(t/j),\qquad t\ge j=N+1 .
\]
Indeed $(1+\rho)C\ge2.022$, and the second positive term
in the difference above covers $2d/(d^2-1)-2/d$.
Sum $1/d\ge\log((d+1)/d)$.

Thus \eqref{g-sg} need only be checked through $j$.
For $2\le t\le N$ check \eqref{g-par} up to $y=4N$, there
replacing $x$ by $h_t$. The joint credit is the ordinary
one and $c(t,y)=0$ from $4N$ onward. Monotonicity of
$\mathcal R(t,y),\sigma_y$ and $-h_y$ in this range
proves the rest. Check \eqref{g-sn} for $t<y<4N$ directly.
For $r=4,\ldots,11$ use the credit at $rN$ and the argument
$h_t+h_{(r+1)N-1}$ of $L$ to cover $rN\le y\le (r+1)N$.
Use the credit at $12N$ and the argument $h_t$ thereafter.

\textbf{Balancing the two savings at large degrees:}
We check at $j=N+1$ only that
\[
  \sigma_j+h_2+O_j\ge-0.0375,\qquad
  2\sigma_j+h_2-h_j+C_j+P_j\ge0.
\]
Here $N=414$. The second bound proves \eqref{g-par} at
$y>t>N$ by monotonicity of $\sigma$, constancy of the roles,
nonnegativity of the credit and
$L(h_t)-L(2h_t)=\log(1+e^{-h_t})\le\log2\le2h_1$.
For \eqref{g-sn} we must recover the $0.0375$.
If $y$ is close to $t$, the term $h_{y-1}$ in the argument of $L$
helps. Otherwise the unused deposits give a large credit.

Precisely, put $r=y/t$ and $z=h_{y-1}/h_t\le1$.
Since $(1-e^{-x})/x$ decreases for $x>0$,
\[
 2h_1+L(2h_t)-L(h_t+h_{y-1})\ge\log(1+z).
\]
By \eqref{g-credit} and $g_{t-1}\ge g_t=h_t/2$,
\[
 \mathcal R(t,y)\ge h_t(y-t-2)
        \ge Cr/t-1.45/t .
\]
The last estimate uses $C(t+2)/(t-1)\le1.45$.
Also $z\ge(1-1/t)/r^2$. For $r\le3$ already
$\log(1+z)\ge z/2\ge(1-1/t)/18>2.112/t^{2/3}$.
For $r\ge3$, apply $\log(1+w)\ge w-w^2/2$ at
$w=(1-1/t)/r^2\le1/9$ to get $\log(1+z)\ge0.93/r^2$.
Applying arithmetic-geometric mean to the first term and two
equal halves of the second gives
\[
 \log(1+z)+\mathcal R(t,y)
 \ge 0.93/r^2+Cr/t-1.45/t
 \ge 2.33/t^{2/3}-1.45/t\ge2.112/t^{2/3}.
\]
With $v=(t/512)^{2/3}$, the combined saving is at least
\[
 0.022\log(t/j)+2.112/t^{2/3}
 =0.022\log(512/j)+0.033(\log v+1/v)>0.0375 .
\]
Indeed $512>415e^{0.205}$ and $\log v+1/v\ge1$.
This proves \eqref{g-sn} at every remaining pair of degrees.

\textbf{Reproducing the comparisons:}
The program \code{bound/verify.py} reads the five tables through
\code{bound/account.py} and \code{bound/envelope.py} and runs all
comparisons of this section with assertions enabled. It calls
\code{bound/linkcheck.py} for Section~\ref{g-sec:links},
\code{bound/checkcash.py} for Lemma~\ref{g-lem:donor},
\code{bound/chaincheck.py} for Lemma~\ref{g-lem:chain4},
\code{bound/checkplus.py} and \code{bound/payments.py} for the
additional five-label bounds and Lemma~\ref{g-lem:cffp},
\code{bound/grants.py} for Section~\ref{g-sec:grants},
\code{bound/exactfee.py} and \code{bound/earn.py} for
Lemma~\ref{g-lem:sixpay}, \code{bound/checkfive.py} for
Lemma~\ref{g-lem:second5}, \code{bound/checkdeep.py} for
Lemma~\ref{g-lem:six}, and \code{bound/rank.py} for the joint credits of
Section~\ref{g-sec:rank}. All inputs are integers or exact fractions.
Besides the polynomial $\exp_{21}$, the program uses this lower bound on
$e^x$ for $x\ge0$. Round $x/32$ down to the grid $10^{-25}$, evaluate the
degree-24 exponential polynomial by Horner's rule, then square five
times, rounding down on the same grid at each step. Positivity makes
this a lower bound. To check $L(x)+L(y)\le z$ test
\[
 (1-1/e^x)(1-1/e^y)e^z>1
\]
with the three positive exponentials replaced by lower bounds, omitting
one factor for a single $L$; a lower bound for $e^x$ makes this test
harder to pass than the true inequality. This applies also when a
$\sigma$ on the right is expanded. For \eqref{g-small3} test
$(1-e^{-3h_2})>(1-e^{-2h_2})e^{0.680-h_1}$, bounding the left side down
and the right side up. For the terminal convexity comparison the test is
\[
 (1-e^{-h_1-h_2})^2 e^{-0.16}> (1-e^{-2h_1})(1-e^{-2h_2}).
\]
For \eqref{g-mixed}, square the factor for the first $L$. The program
checks $3\le a<32$ directly. To cover $a\ge32$ it sets $h_a+h_{a-1}$ to
zero on the left and uses the credit at $32$, which is constant from
there on, and the lower bound $\sigma_a+P_a\ge-0.460$ on the right. The
comparisons for the five-label savings use the same $\exp_{21}$ bounds as
the links. For double links the program checks the individual inequalities for
incomplete layers and for two complete layers, including the degree-20
comparison used at all higher degrees. The program also
checks six necessary conditions on $W$, among them the test $(2,4,7)$,
that is $4W(2)\ge\log7$; this test verifies the assumption
$4(h_1+h_2)\ge\log7$ of Section~\ref{g-sec:links}, which the direct count
in the proof of Theorem~\ref{g-induct} needs. All comparisons pass
(output \code{results/bound\_verify.out}).

The program \code{bound/checkshort.py} tests the structure used in
Lemma~\ref{g-lem:common} on every normalized history on five labels; it
is not called by \code{bound/verify.py}, and the proof does not use it.
The structural lemmas and the payments are also tested, in both
directions, on all histories through four couples, on random histories
and on Irving--Leather histories by the program \code{bound/histories.py},
and the five-label structure by \code{bound/special5.py} (outputs
\code{results/bound\_histories.out} and \code{results/bound\_special5.out});
these tests play no role in the proof by induction.

\begin{proof}[Proof of Theorem~\ref{thm:general}]
Apply Lemma~\ref{g-lem:reduction} and Theorem~\ref{g-induct}.
Every degree is at most $n-1$. The exact sum is
\[
 W^+=\sum_{i=1}^N h_i+\frac C N=\frac{46915551458471431}{51750000000000000}.
\]
The terms of the series of $e^{-W^+}$ decrease in absolute value, since
$W^+<1$, and $\exp_{21}(-W^+)$ ends with a negative term, so
$\exp_{21}(-W^+)\le e^{-W^+}$. The polynomial test
$\gbase\,\exp_{21}(-W^+)>1$ therefore proves $e^{W^+}<\gbase$.
Hence $M_n\le\exp(nW(n-1))<\gbase^{\,n}$ for every $n\ge1$.
This includes the empty history at $n=1$.
\end{proof}

The same table gives $M_{16}\le\exp(16W(15))<451{,}360$, and an auxiliary
table with $N=295$, $D=58$, $C=1.418$ (program \code{bound/sixteen/run.py})
gives $M_{16}\le451{,}347$; both are weaker than $M_{16}\le445{,}299$ of
Theorem~\ref{thm:sixteen}.

\textbf{Order sixteen:} The same weights give a bound in terms of the
number of stable pairs.

\begin{corollary}[few stable pairs at sixteen couples; computer-assisted, \code{bound/few16.py}]\label{g-cor:few}
At $n=16$, a profile with at most $160$ stable pairs has at most
$193{,}957$ stable matchings, a profile with at most $158$ stable pairs
has at most $188{,}143$, and a profile with at most $123$ stable pairs
has at most $100{,}265$. So a profile on sixteen couples with more than
$I_{16}=195{,}472$ stable matchings, if one exists, has at least $161$
stable pairs.
\end{corollary}
\begin{proof}
Let the profile have $m$ stable pairs. By Lemma~\ref{g-lem:reduction}
its stable matchings inject into the ideals of a history in which each
person $v$ has $d_v+1$ stable partners, so on each side the degrees sum
to $m-16$. By Theorem~\ref{g-induct} the number of stable matchings is at
most $e^F$ with $F=\frac12\sum_vW(d_v)$. Since the weights are
nonincreasing, $W$ is concave, and moving one unit from a larger to a
smaller degree when the two differ by at least two does not decrease
$\sum_vW(d_v)$. Hence, writing $m-16=16a+r$ with $0\le r<16$,
$F\le(16-r)W(a)+rW(a+1)$, and this bound is nondecreasing in $m$. The
program \code{bound/few16.py} encloses its exponential from both sides
in rational arithmetic (Taylor polynomial of degree $30$ at $F/64$ with
remainder, then six squarings rounded outward); at $m=160$ ($a=9$, $r=0$) the integer part is $193{,}957$, at $m=158$ it
is $188{,}143$, at $m=123$ it is $100{,}265$, and at $m=161$ it is
$196{,}398$ (output
\code{results/bound\_few16.out}).
\end{proof}

\textbf{Limits of this calculation:} The tables were found by a
numerical optimization with the cutoffs $N=414$, $K=9$, $D=62$, the
comparison cutoff $4N$, the tail $1.430/(i(i-1))$, the thresholds $k_i$,
the payment rules of this section, the $2{,}722$ six-label inequalities
and some auxiliary box constraints fixed. For this fixed problem the
infimum of $\exp W^+$ is at least $2.475842378$, while the tables above
give $\gbase$. The lower end is proved by \code{bound/dual/dual.py}
(output \code{results/bound\_dual.out}), which sums the constraints of
the problem with nonnegative rational multipliers (file
\code{dual/dual.txt}), using the tangent bound
$L(x)\ge\log(1+y)+y\log(1+1/y)-yx$ for rational $y>0$ and lower estimates
of the logarithms. This is a limit of the calculation with these
choices, not a bound on $M_n$ or on its growth rate; other cutoffs,
thresholds or payment rules may give a smaller base.

\section{Limits of the results}\label{sec:limits}
\textbf{Why the loss is twenty:} In the XOR history at order eight the last swap can be included only after rounds 1 to 3 of both halves, the whole middle round and rounds 5 and 6 of its half; deleting it loses two choices in its own half times ten in the other. The computation shows that no profile with a missing stable pair comes closer to 268. This compares maxima; it does not say that every change of a profile that removes a stable pair loses 20 matchings. The profiles attaining 248 are not only those of Section~\ref{sec:xor}: Theorem~\ref{thm:census8} lists $4{,}848$ classes of them.

\textbf{Exactly one missing pair:} For $b=63$ the table gives $s\le248$ ($U_{55}=248$), and the computation of Corollary~\ref{cor:onemissing} lowers this to $247$; it rests on the single program \code{spectrum\_check.cpp}, run with Microsoft C++. Whether $247$, or any particular value, is attained with exactly 63 stable pairs is not determined.

\textbf{Counts at order eight:} Theorem~\ref{thm:spectrum8} determines the counts above 248, and Theorem~\ref{thm:census8} all profiles with at least 248 stable matchings. Which counts below 248 occur is not determined, and nothing is said about the second largest count at sixteen couples or above, except within the recursive class of Theorem~\ref{thm:recspectrum} and the balanced splits of Theorem~\ref{thm:balanced16}.

\textbf{Other orders:} The cut identity (with the sum over all sets of men) and the reduction to a maximal chain hold at every order, but the charges in~\eqref{eq:loss} are effective at order eight because a set of five or six men leaves a remainder on at most three men. At orders five and seven the same computation gives upper bounds above the known maxima (20 and 96, against 16 and 85), so it is not sharp in general; the sharpness at order eight rests on the two profiles of Section~\ref{sec:xor}. At order sixteen the missing-pair bound $I_{16}-D_{16}$ is proved only for the classes of Sections~\ref{sec:onelist}, \ref{sec:manylists}, \ref{sec:reflect}, \ref{sec:width} and~\ref{sec:sixteen}, and Conjecture~\ref{conj} is open from order sixteen on.

\textbf{Powers of two:} For $n\ge16$ Conjecture~\ref{conj} is proved for the following profiles only: those obtained from the Irving--Leather profile by changing one list (Theorem~\ref{thm:onelist}), by changes of the men's lists or of the women's lists at ranks that differ by at least four (Theorem~\ref{thm:many}), by interchanges of the first two entries or permutations of the first eight entries of any lists on both sides (Theorems~\ref{thm:topbudget} and~\ref{thm:top8}), by changes of lists on both sides in which marked pairs that share a person never have consecutive values (Theorem~\ref{thm:spacing}), and with one side unchanged and at most three missing pairs (Theorem~\ref{thm:holes3}); at order sixteen those whose preferences split into four cells as in Lemma~\ref{lem:split}; and those with a history of width at most $n/6$, with a recursive history satisfying the reach condition (Theorem~\ref{thm:recspectrum}), with a doubled word (Theorem~\ref{thm:doubled}), with a word whose records along a balanced binary tree pass the record test and in which at least five men, or four if $n\le128$, miss a stable partner (Theorem~\ref{thm:treereflect}), or, at order sixteen, with a history of one of the classes of Section~\ref{sec:sixteen}. A general profile need not have a history with a layer of swaps that splits the men into two halves, and none of these results bounds such a profile by $I_n-D_n$. For $n\ge32$ Theorem~\ref{thm:recspectrum} also needs end-to-end reach for blocks with at least two missing pairs that are neither initial nor final; changes of the Irving--Leather profile beyond the first eight entries are covered only in the cases of Theorems~\ref{thm:onelist}, \ref{thm:many}, \ref{thm:spacing} and~\ref{thm:holes3}. Theorems~\ref{thm:doubled} and~\ref{thm:spacing} rest on Theorem~\ref{thm:blocks} and on \code{reach8.py}, and Theorem~\ref{thm:holes3} on \code{holes3.py}; with more than three missing pairs opposite a fixed Irving--Leather side the stable matchings need not be Irving--Leather matchings (\code{holes3.py} records an inversion with four holes). Theorem~\ref{thm:recspectrum} rests on the programs \code{split16.cpp}, \code{high.cpp}, \code{gram.cpp} and \code{discount.cpp} at order eight; \code{gram.cpp} and \code{discount.cpp} were run with Microsoft C++ only. Whether $H_{16}=190{,}112$ remains open; the general bound at sixteen couples is $445{,}299$.

\textbf{The computations:} The two programs for the order-eight table use different comparison rules and enumerate the optional events differently, but they share the reduction, the local tests and the cut identity, so an error in these shared parts would affect both; the third program, written separately in another language, generates the layers in a different way but uses the same reduction. The direct enumeration of the profiles uses none of them. Theorems~\ref{thm:split16}, \ref{thm:fullend} and~\ref{thm:gap} rest on single C++ programs, and Theorems~\ref{thm:flexend} and~\ref{thm:runs} on \code{flexend.cpp} and \code{runs.cpp}, with \code{squares.cpp}, \code{zero.cpp} and \code{windows.cpp} for one omitted swap; their local tables are recomputed by \code{audit\_flex.cpp} and \code{run\_audit.cpp}. Each of these programs was run with two compilers. Theorem~\ref{thm:sixteen} rests, at each order from eight on, on one C++ program for the charges, run with Microsoft C++ on Windows, and one Python program for the pair and triple caps; at sixteen couples also on \code{sixteen/complete/check.py}, \code{eightcuts/verify\_general.cpp}, \code{verify\_swaps.cpp} and \code{gates.py} and, for histories with $56$ gates, on \code{covered/check.py} and \code{covered/short\_binary.py}. Theorem~\ref{thm:widthsix} rests on one C++ program, \code{sixcuts/verify\_sixcuts.cpp}, run with Microsoft C++ on Windows, on the Python programs in the folder \code{sixcuts}, and on the caps for width six computed in \code{sixteen/bounds}. Theorem~\ref{thm:census8} rests, besides the computations of Theorem~\ref{thm:spectrum8} and Corollary~\ref{cor:onemissing}, on the programs in the folder \code{census}, whose C++ programs were run with Microsoft C++ only; Theorem~\ref{thm:balanced16} rests in addition on Theorem~\ref{thm:recspectrum} and on the Python programs \code{split16\_bounds.py} and \code{blocks72.py}. None of the computer-assisted proofs has been formalized in a proof assistant.

\textbf{Fifteen and sixteen couples:} The bounds of Theorem~\ref{thm:sixteen} are far from the lower bounds: $445{,}299$ against $195{,}472$ at sixteen couples. Theorems~\ref{thm:widthsix}, \ref{thm:widthseven} and~\ref{thm:widtheight} exclude histories with few rotations at each width, but for histories with many rotations their bounds are $262{,}727$, $376{,}413$ and $445{,}299$ at widths at most six, seven and eight. The bounds of Theorem~\ref{thm:sixteen} treat the pairs, triples and larger antichains separately, each by its own maximum, and nothing in the proof requires that these maxima are attained by one history. The argument is a finite computation tied to each order (its certificates are checked on local histories with at most ten men and rest on linear-programming witnesses for one value of $n$); it does not extend to larger orders and gives no bound on the growth rate of $M_n$. The certificates were found by linear programming; they are only checked, and no claim is made that they are optimal.

\textbf{Opposite half orders and near families:} Theorem~\ref{thm:halves} needs two classes of eight on each side with the same class order for all men and the opposite one for all women. A market in which some person breaks the class order is covered only through Corollary~\ref{cor:bits}, that is, if some maximal chain changes the class of every person's partner exactly once; classes of unequal size, more than two classes and other orders are not covered. Theorems~\ref{thm:overlap} to~\ref{thm:subfamily} need a large overlap with an aligned family or with a market of opposite half orders. Theorems~\ref{thm:expansion} and~\ref{thm:separation} concern event orders and give no bound on $M_{16}$ by themselves; the further results of the drafts listed in Section~\ref{sec:sixteen} are not proved in this paper.

\textbf{Growth rate:} The growth rate $\gamma$ of $M_n$ lies between $\gamma_X=2.2801\ldots$ and $\gbase$. Theorem~\ref{thm:general} rests on the conditions of Section~\ref{sec:general}; for the fixed numerical search that produced its tables the base cannot go below $2.475842378$ (\code{bound/dual/dual.py}). This is a limit of that calculation, not of $\gamma$. The bound for few stable pairs at sixteen couples (Corollary~\ref{g-cor:few}) is far from the lower bound and says nothing about other orders. The companion paper (Atashbar, 2026b) does not determine $\gamma$ either.

\appendix
\section{The second comparison rule}\label{app:verify}
The second program, \code{verify.cpp}, discards more records. It keeps the partition and the marking identical and requires that the same sets of size at most four be rows. It replaces $Q$ by $P$ if
\begin{align*}
 c_P(S)&\le c_Q(S) && \text{on rows of size at most four},\\
 a_P(S)&\ge a_Q(S) && \text{for } |S|\le3,\\
 V_P-V_Q&\ge \sum_{4\le |S|\le6}\gamma_{|S|}\pp{a_Q(S)-a_P(S)},
 && (\gamma_4,\gamma_5,\gamma_6)=(9,2,1).
\end{align*}
Write $P\preceq_*Q$ if $P$ and $Q$ have the same partition, marking and rows of size at most four and satisfy the first two inequalities.

\begin{proposition}
Theorem~\ref{thm:coverage} holds when the search uses the second comparison rule.
\end{proposition}
\begin{proof}
First, the last inequality and~\eqref{eq:cut} give $J(PR)\ge J(QR)$ for every remainder $R$ of a genuine history: rows of size at most three contribute nonnegative terms because $a_P\ge a_Q$ there, and rows of sizes four, five and six are charged at most $9$, $2$ and $1$ by Lemma~\ref{lem:tail}.

Second, let $P\preceq_*Q$, and let $L$ pass the tests at $Q$. The layer is available at $P$, because availability depends only on the partition and the marking. The first test in~\eqref{eq:reject} is monotone in $c(S)$. For $p=3$ and $d_L(S)=2$ the first test allows $c(S)\le4$ and the second test excludes $c(S)=4$, so together they require $c(S)\le3$, which is again monotone. So the tests on the old rows pass at $P$. In~\eqref{eq:aup} and~\eqref{eq:cup} the new rows of size at most four receive contributions from the same old rows and the same choices at $P$ and at $Q$, because supports never shrink. Taking maxima preserves $c'_P\le c'_Q$, and summing preserves $a'_P\ge a'_Q$ on sets of size at most three. So the tests on the new rows pass at $P$, and $PL\preceq_*QL$ after the common relabeling.

Now repeat the induction in the proof of Theorem~\ref{thm:coverage}, with $P\preceq_*Q$ in place of equality of keys. The relation $\preceq_*$ is transitive, and each replacement keeps the inequality against the actual remainder, so the inequality on totals need not be carried through an extension.
\end{proof}

\textbf{Indexing:} The second program groups records by an unsigned fingerprint of the small rows and some counts, which holds the partition and the marking exactly in its low twelve bits. Within a group it checks all required conditions on the sorted rows. A collision of fingerprints cannot lead to a wrong deletion; it can only cause a comparison to be skipped, which keeps more records.

\section{The computed base of Theorem~\ref{thm:onelist}}\label{app:window}
The program \code{window\_base.py} computes, directly from Lemma~\ref{lem:paths} and the open-path rules, the frequencies $\nu_n(a)$, the numbers $G_n(a)$ of admissible matchings with first lower blocker $a$, and the numbers $R_n(a)$ of open matchings whose vacancy first moves at rank $a$. For $n=2,4,8$:
\[
\begin{array}{l|l|l|l}
n&\nu_n&G_n&R_n(a)\\\hline
2&1,1&0,0&0,1\\
4&2,3,3,2&0,1,0,0&0,3,4,3\\
8&20,30,42,42,42,42,30,20&0,16,16,14,0,12,0,0&0,36,60,60,72,54,52,30
\end{array}
\]
with $R_2=2$, $R_4=12$, $R_8=384$. In each case $\nu_n(a)-G_n(a)\ge0.45D_n$ for $a\ge1$. Table~\ref{tab:window16} gives the values at $n=16$, where $R_{16}=304{,}896$, $I_{16}=195{,}472$ and $D_{16}=5{,}360$; the last three columns are $E_{16}(a)$, the bound $0.45+1.65\,r_{16}(a)$ and $0.7\,E_8(a\bmod8)$, so Lemma~\ref{lem:win-ind} holds at $n=16$, and $r_{16}(a)\le28{,}896/195{,}472<0.15$. The comparisons are made in exact rational arithmetic by \code{window\_base.py}; the program \code{window\_check.py} recomputes all these numbers at $n=4,8,16$ from the definitions of admissible and open matchings, without the path rules.

\begin{table}[ht]
\centering\small
\caption{Base values at order sixteen. Decimals are rounded; the comparisons are exact.}\label{tab:window16}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$a$ & $\nu_{16}(a)$ & $G_{16}(a)$ & $R_{16}(a)$ & $E_{16}(a)$ & $0.45+1.65r_{16}(a)$ & $0.7E_8(a\bmod 8)$\\
\midrule
0 & 5{,}360 & 0 & 0 & 1.000 & 0.450 & 0.700\\
1 & 8{,}040 & 5{,}008 & 10{,}368 & 0.566 & 0.538 & 0.490\\
2 & 11{,}256 & 5{,}488 & 17{,}280 & 1.076 & 0.596 & 0.910\\
3 & 11{,}256 & 4{,}952 & 17{,}280 & 1.176 & 0.596 & 0.980\\
4 & 14{,}616 & 4{,}800 & 25{,}536 & 1.831 & 0.666 & 1.470\\
5 & 16{,}296 & 7{,}104 & 22{,}320 & 1.715 & 0.638 & 1.050\\
6 & 16{,}296 & 4{,}848 & 27{,}456 & 2.136 & 0.682 & 1.050\\
7 & 14{,}616 & 4{,}032 & 22{,}320 & 1.975 & 0.638 & 0.700\\
8 & 14{,}616 & 0 & 28{,}896 & 2.727 & 0.694 & 0.700\\
9 & 16{,}296 & 6{,}984 & 21{,}600 & 1.737 & 0.632 & 0.490\\
10 & 16{,}296 & 4{,}528 & 26{,}256 & 2.196 & 0.672 & 0.910\\
11 & 14{,}616 & 3{,}752 & 21{,}120 & 2.027 & 0.628 & 0.980\\
12 & 11{,}256 & 0 & 22{,}656 & 2.100 & 0.641 & 1.470\\
13 & 11{,}256 & 3{,}216 & 14{,}472 & 1.500 & 0.572 & 1.050\\
14 & 8{,}040 & 0 & 13{,}936 & 1.500 & 0.568 & 1.050\\
15 & 5{,}360 & 0 & 8{,}040 & 1.000 & 0.518 & 0.700\\
\bottomrule
\end{tabular}
\end{table}

\section{Simultaneous changes of many lists}\label{app:many}
This appendix is stated in terms of the preference lists; it has no hypothesis on a history. In the XOR profile call a rank $q$ \emph{demoted} for man $i$ if some originally later entry precedes the woman $i\oplus q$ on his new list. This includes inversions that do not change the position of the entry. Let $L_q$ be the set of men who demote $q$. The last rank cannot be demoted.

\begin{theorem}[separated ranks; proved by hand]\label{thm:many}
Change any of the men's lists, leaving the women's lists unchanged, and suppose that distinct elements of $\{q:L_q\ne\varnothing\}$ differ by at least four. Then every demoted pair is in no stable matching. If at least one list changes, the number of stable matchings is at most $I_n-D_n$, with equality exactly when the only demoted rank is $0$ and the men who demote it form a nonempty subset of one pair $\{i,i\oplus1\}$. The same holds for changes of the women's lists.
\end{theorem}

For example, all men may independently exchange the entries at positions $4j$ and $4j+1$ for any set of $j$ (positions counted from zero), or move one entry of a common rank arbitrarily far down. New stable matchings may appear. The program \code{separated\_check.py} tests the theorem on random changes of this kind at orders four and eight against the definition of stability.

\emph{What can change near a demoted rank.} Fix a matching, use the original ranks on both sides, and let $A_t$ and $C_t$ be the sets of men and of women of rank at least $t$, the woman $j$ indexed by $j\oplus t$, as in Section~\ref{sec:onelist}. Put $\Delta_t=\mathbf1_{A_t}-\mathbf1_{C_t}$. Removing the pairs of rank $t$ removes the same indices from both sets, so a positive entry of $\Delta_t$ at $i$ means that man $i$ has rank above $t$ while woman $i\oplus t$ has rank below $t$: the pair $(i,i\oplus t)$ blocks in the original profile. The entries sum to zero, and $\Delta_0=\Delta_{n-1}=0$. In a matching that is stable after the change such a pair must not block, so man $i$ must now rank his partner above $i\oplus t$, and $i\in L_t$. Hence $\Delta_t=0$ whenever $L_t=\varnothing$.

Let $i\in L_q$. Then $q+1$ precedes $q$ on his new list: otherwise some rank $r>q$ precedes $q$ and $q$ precedes $q+1$, so $r>q+1$ and $q+1$ would be demoted, against the separation. If man $i$ gets rank $q$ in a stable matching, then $i\notin A_{q+1}=C_{q+1}$ (as $L_{q+1}=\varnothing$), so the woman $i\oplus(q+1)$ has rank below $q+1$ and prefers $i$; he prefers her too, and they block. This proves the first claim.

Write $\delta_t=t\oplus(t+1)$. If $\Delta_t=\Delta_{t+1}=0$, then $A_{t+1}\subseteq A_t$ is a union of $\delta_t$-pairs, as in rule~1 of Lemma~\ref{lem:paths}. For $1\le q\le n-2$ with $L_q\ne\varnothing$ put $d=\delta_{q-1}$, $e=\delta_q$, $U=A_q$, $V=A_{q+1}$. Since $\Delta_{q-1}=\Delta_{q+1}=0$, the women of rank at least $q$ have indices $U\oplus d$ and those of rank greater than $q$ have indices $V\oplus e$ at rank $q$, so
\[
 \Delta_q=\mathbf1_U-\mathbf1_{U\oplus d}=\mathbf1_V-\mathbf1_{V\oplus e}.
\]
On each coset $Q$ of the span of $d$ and $e$ (four men) the common difference changes sign under both translations, so it is either zero on $Q$ or equal to $\pm1$ on the two elements of a diagonal $\{x,x\oplus d\oplus e\}$. This gives two cases on $Q$: (1) $U\cap Q$ is a union of $d$-pairs and $V\cap Q\subseteq U\cap Q$ a union of $e$-pairs, the men of $(U\setminus V)\cap Q$ getting rank $q$, none of them in $L_q$ by the first claim; (2) $U\cap Q=V\cap Q$ is a diagonal, whose two men are positive entries and so lie in $L_q$. We now count all sequences $(A_t)$ that satisfy these rules, ignoring all other blocking pairs. Such a sequence determines the matching (the men of $A_t\setminus A_{t+1}$ get rank $t$), so the count is an upper bound on the number of stable matchings after the change. Without demotions the sequences are exactly the original stable matchings. With a single marked pair $(i,q)$ the diagonal case is impossible, and the sequences are the original stable matchings in which man $i$ does not have rank $q$.

\emph{A local comparison.} Let $q$ be a demoted rank. Suppose first that $q$ is odd; then $d=\delta_{q-1}=1$ and $\delta_{q+1}=1$. Fix everything outside the ranks $q-1,q,q+1$, including $A_{q+2}$, which on $Q$ is a union $B$ of $d$-pairs contained in $V$. If $B\ne\varnothing$, case (2) is impossible and case (1) forces $V\cap Q=U\cap Q=Q$, so no mark matters. Let $B=\varnothing$ and let $R=A_{q-1}\cap Q$, so that $U\cap Q\subseteq R$. The numbers of choices of $(U\cap Q,V\cap Q)$ are as follows.
\begin{center}
\small
\begin{tabular}{@{}lcc@{}}
\toprule
Marks on $Q$ at rank $q$ & $R\subsetneq Q$ & $R=Q$\\
\midrule
none ($O$) & $1+\#\{d\text{-pairs contained in }R\}$ & 7\\
one specified man ($S$) & $1+\mathbf1[\text{the other }d\text{-pair}\subseteq R]$ & 4\\
all four men ($X$) & $1+\#\{\text{diagonals contained in }R\}$ & 4\\
\bottomrule
\end{tabular}
\end{center}
Indeed, without marks a proper $U\cap Q$ is empty or a $d$-pair, and then $V\cap Q=\varnothing$ since a $d$-pair is not a union of $e$-pairs; if $U\cap Q=Q$ there are four choices for $V\cap Q$ (empty, one of two $e$-pairs, or $Q$). With one marked man the choices that give him rank $q$ are removed: the $d$-pair containing him with $V\cap Q=\varnothing$, and for $U\cap Q=Q$ the two choices of $V\cap Q$ that omit him. A set of marks without a marked diagonal admits at most the choices of $S$ for any one of its marks, since case (2) is impossible. A set of marks containing a diagonal meets both $d$-pairs and both $e$-pairs, so the only choices of case (1) are $U\cap Q=V\cap Q=\varnothing$ or $Q$, and case (2) adds at most the two diagonals; this is bounded by $X$. For $q=1$, $R=Q$ always, and the table alone gives the comparison below; this includes $n=4$.

For odd $q\ge3$ put $f=\delta_{q-2}$. The masks $d=1$, $e$ and $f$ are linearly independent: $\delta_t=2^{j+1}-1$ where $2^j$ is the largest power of two dividing $t+1$, and of $q-1$ and $q+1$ one is divisible by four and the other is twice an odd number, so $e$ and $f$ are distinct and both at least $3$. Hence $f$ maps $Q$ to a disjoint coset $Q'$; identify the two by this translation. As $\Delta_{q-3}=\Delta_{q-2}=0$ (separation by four), $A_{q-2}$ is a union of $\delta_{q-3}$-pairs, that is of $d$-pairs; as $\Delta_{q-2}=\Delta_{q-1}=0$, $A_{q-1}$ is a union of $f$-pairs inside $A_{q-2}$. So the same set $R$ enters $Q$ and $Q'$, and $R$ ranges over all subsets of the union of $d$-pairs $(A_{q-2}\cap Q)\cap((A_{q-2}\cap Q')\oplus f)$. If either exit $B$ is nonempty only $R=Q$ contributes, as above; if the common availability is a proper subset of $Q$ no diagonal is possible and every mark reduces the count. In the remaining case the availability is $Q$, both exits are empty, and the number of choices on $Q\cup Q'$ is the sum over the sixteen sets $R\subseteq Q$ of the product of the two local counts:
\[
\begin{array}{c|ccc}
 &O&S&X\\ \hline
 O&82&55&59\\
 S&55&40\text{ or }37&42\\
 X&59&42&49
\end{array}
\]
(for example, $O\cdot O$: $49$ from $R=Q$, $4$ from each of the six proper $R$ that contain exactly one $d$-pair, and $1$ from each of the nine that contain none). The two entries for $S\cdot S$ distinguish marks on the same or on different $d$-pairs. With any marks the count is at most $59$, and with a single specified mark it is $55$; so the loss relative to no marks is at least $(82-59)/(82-55)=23/27$ of the loss caused by a single mark.

For even $q>0$ reverse the rank axis and complement: $A'_t=\{0,\ldots,n-1\}\setminus A_{n-t}$ with $A_n=\varnothing$. Since $\delta_{n-2-t}=\delta_t$, this sends $q$ to $n-1-q$, interchanges the roles of $d$ and $e$ and replaces $(U,V)$ by $(Q\setminus V,Q\setminus U)$, leaving $U\setminus V$ unchanged; a diagonal is complemented into a diagonal. The rank $q=0$ has $\Delta_0=0$ and only the exclusion of marked pairs.

\emph{Summing over the exterior.} For a fixed exterior the counts multiply over the disjoint cosets $Q$ (or pairs $Q,Q'$), and each factor is at most its unmarked value. Separation by four ensures that the ranks $q-3,\ldots,q+2$ used above carry no other demotion, so the varying sets belong to no other marked transition. Hence removing all marks at ranks other than $q$ does not decrease the count, and at rank $q$ the count with all its marks is at most $I_n-\frac{23}{27}\,\nu_n(q)$, where $\nu_n(q)$ is the loss of a single marked pair $(i,q)$.

\begin{proof}[Proof of Theorem~\ref{thm:many}]
Choose a demoted rank $q$. If $q=0$, at least $\nu_n(0)=D_n$ original matchings are lost and none is gained. If $q$ is interior, Lemma~\ref{lem:freq} gives $\nu_n(q)\ge\frac32D_n$, so at least $\frac{23}{27}\cdot\frac32D_n>D_n$ are lost. So the count is at most $I_n-D_n$, strictly unless rank $0$ is the only demoted rank. In that case all ranks $1,\ldots,n-1$ keep their relative order on every list, every $\Delta_t$ vanishes, and the count is the number of original stable matchings that give no man of $L_0$ his first partner; these matchings are still stable, because the changes only lower first partners. A man has rank $0$ exactly when his first-round swap is omitted. If $L_0$ lies in one pair $\{i,i\oplus1\}$, the lost matchings are those omitting the swap of this pair, $D_n$ of them. If $L_0$ meets two first-round swaps $e\ne f$, the ideals omitting $e$ and those omitting $f$ are lost, and the ideal $\{e\}$ omits $f$ but not $e$, so more than $D_n$ are lost. For the women's lists exchange the two sides and translate one side by $n-1$.
\end{proof}

\section{Proofs for order sixteen}\label{app:sixteen}
This appendix proves Theorems~\ref{thm:split16}, \ref{thm:fullend} and~\ref{thm:gap} summarized in Section~\ref{sec:sixteen}, Theorems~\ref{thm:flexend} and~\ref{thm:runs} with Corollary~\ref{cor:flexend}, and Proposition~\ref{prop:deficits}. Its letters $A,B,C,D$, $S$, $T$, $V$ and $N$ are local to it, and Subsections~\ref{sec:flexend} and~\ref{sec:deficits} fix their own meanings; in no case does $D$ denote the number $D_n$. The proofs of the theorems combine reductions proved here with finite calculations by C++ programs; Proposition~\ref{prop:deficits} is proved by hand, and its numerical constants are evaluated in exact arithmetic by \code{thin.py}. The programs and their saved outputs are listed in Appendix~\ref{app:audit}.

\subsection{A sharp theorem for a decomposition at sixteen}\label{sec:split16}

Take two disjoint groups of eight men. Run arbitrary genuine histories
within the two groups, then exchange the partners across the groups by
eight disjoint swaps using any bijection. Finish with two further
arbitrary genuine histories, each confined to its own group. Each of
these four histories may have any cycle lengths, and no relation between
them is required. We refer to this as a \emph{split history}. The women
in each group after the crossing are disjoint from those before it.

\begin{theorem}[split histories; computer-assisted, \code{split16.cpp}]\label{thm:split16}
A split history on sixteen men has at most $195{,}472=I_{16}$ ideals.
If its total cost is less than $240$, it has at most
$190{,}112=I_{16}-D_{16}$ ideals. Both bounds are sharp. In particular,
the missing-pair bound holds for any profile admitting the reduction
to such a split history with cost equal to its number of stable pairs
minus sixteen.
\end{theorem}

The middle layer is an assumption. The result does not require the
four component histories to be XOR histories, or even to contain a
complete layer of swaps.

\subsubsection*{The finite inequality on eight men}
Label the men in each group by the same set $X$ of eight crossing
positions. If $H$ is a history on $X$, let $E_H(D)$ count the filters
of its event order supported inside $D\subseteq X$, including the
empty filter. By complementation this counts ideals containing all events
that meet $X\setminus D$. Write $V_H=E_H(X)$ and
\[
 a_H=\begin{cases}268&\text{if the cost is }56,\\
                    248&\text{if the cost is below }56.
      \end{cases}
\]
For any two such histories, with any identification of their labels, set
\[
 Z(H,G)=\sum_{\varnothing\ne D\subsetneq X}
                   E_H(D)^2E_G(X\setminus D)^2.
\]
\begin{lemma}[weighted comparison; computer-assisted, \code{split16.cpp}]\label{lem:weighted16}
For any two genuine histories on eight men, $V_H\le a_H$ and
\[
 2\bigl(Z(H,G)-51{,}824\bigr)
 \le \bigl(a_H^2-V_H^2+a_G^2-V_G^2\bigr).
\]
\end{lemma}

Here $51{,}824=I_{16}-2I_8^2$ is the mixed contribution for XOR.
The comparison allows excess in this contribution when one or both
individual counts are small. The verification below bounds all
identifications of the labels at once.

\begin{proof}[Proof of Theorem~\ref{thm:split16} given Lemma~\ref{lem:weighted16}]
Let $A,B$ denote the first two histories. Let $C,D$ denote the last two
read backwards, reversing the cycles. Reversal preserves the no-return
property and interchanges ideals and filters. For a given ideal let
$S$ be the crossing swaps it omits. Its exact count, summed over $S$,
is
\[
 \sum_{S\subseteq X}E_A(S)E_B(S)E_C(X\setminus S)E_D(X\setminus S).
\]
Indeed, every included crossing requires all its earlier events on
both men. Every excluded crossing forbids all later events on those
men. These are exactly the conditions needed on the four independent
parts, since the order is generated by the individual chains.

The empty and full subsets contribute $V_AV_B+V_CV_D$. For the
remaining terms use $2uv\le u^2+v^2$ on the products from $A,C$
and $B,D$, respectively. Their sum is at most
$\tfrac12(Z(A,C)+Z(B,D))$. For $0\le x\le a$, $0\le y\le b$
and $a,b\in\{248,268\}$,
\[
 ab-xy\ge\tfrac12\left(\frac ba(a^2-x^2)+\frac ab(b^2-y^2)\right)
 \ge\frac{62}{2\cdot67}(a^2-x^2+b^2-y^2).
\]
The first inequality follows from $(bx-ay)^2\ge0$, and the second from
$248/268=62/67$. Applying this to each endpoint product absorbs both
deficits in Lemma~\ref{lem:weighted16}. The answer is at most
$51{,}824+a_Aa_B+a_Ca_D$. This is at most $195{,}472$.
The crossing costs sixteen, so a cost below $240=16+4\cdot56$
forces at least one cap to be $248$. This subtracts at least
$20\cdot268=5{,}360$. The XOR history and its variant with a single
terminal swap removed have the required decomposition and attain
the two bounds.
\end{proof}

\subsubsection*{Verification of Lemma~\ref{lem:weighted16}}
We give the complete reduction to finite tables. A filter is an upward
closed subset of events. Its support is the union of its event supports,
and its cost is the sum of their sizes. A genuine history never returns
an individual to an earlier partner. Its events have size at least two.
On $m$ men its cost is at most $m(m-1)$. The event order is generated
by the chronological chains of the men. Incomparable events act on
disjoint men and commute, so any linear extension preserves the
personal histories.

\paragraph{Local data.}
Give each event height one greater than the largest height of a
predecessor, starting at one. A layer of equal height consists of
disjoint supports. Above height one every event meets the preceding
layer. At any boundary group the men by their latest event, keeping
unused men together. Mark the participants of the last layer, or all
men at the root. Every filter support is a union of entire groups, since
a man belongs to it exactly when his latest event does.

At each cost a key records the ordered group sizes, the marking, and
all positive rows of support size at most four. The row for $S$ gives
the number $a(S)$ of filters of exact support $S$ and their maximum
cost $c(S)$. Initially the only row is $(\varnothing,1,0)$.
To append a layer $L$, for every old row choose any subcollection
$P\subseteq L$ containing all blocks meeting $S$. Put
$U=S\cup\bigcup P$. Add $a(S)$ to the new multiplicity at $U$
and maximize its cost against $c(S)+\sum_{B\in P}|B|$. These choices
give all extensions exactly once. Since supports never shrink, the small
rows update exactly without larger rows.

Write $p=|S|$ and $d=\sum_{B\in L,\, B\subseteq S}|B|$. Reject a
transition if $c(S)+d>p(p-1)$ or $(p,c(S),d)=(3,4,2)$. Reject also
if a new small row exceeds its own cost limit. For the first test,
place a maximizing old filter at the end of the old prefix and then
place the new blocks contained in $S$ first. Only $p$ current partners
can circulate in this consecutive segment. The exceptional case would
give three consecutive swaps on three men. After two distinct swaps,
say $12$ and $13$, partners $(a,b,c)$ become $(c,a,b)$ and every
third swap returns some man to a previous partner. Two identical
consecutive swaps are themselves impossible. The new-row test uses
the same argument with a final filter.

\paragraph{Generating layers.}
Order the current groups $G_0,G_1,\ldots$ as contiguous intervals
with marked groups first. Generate disjoint blocks of size at least
two meeting the marking, in nondecreasing order of
$\sum_i 8^i|B\cap G_i|$. Choose the first available men of each group.
Place the new blocks first, then the nonempty residual groups in their
old order, sorting each block internally by old label. Mark precisely
the new blocks. Every proposed layer can be put in this form by sorting
its blocks with ties allowed and permuting within groups. These
permutations fix all rows as well as all $E$ coordinates. Relabel the
remaining history consistently. Thus every genuine history has an
enumerated path through these keys.

\paragraph{Upper bounds for all domains.}
For each key $K$ store an upper bound $u_K(R)$ for each $E_H(R)$
of histories reaching it. At the root all entries are one. Replace
any domain by its largest union of whole groups. On domains of size
at most four the exact answer is $\sum_{S\subseteq R}a(S)$, with
absent multiplicities zero. For larger $R$ that are unions of new
groups, work in old coordinates and put
$L_R=\{B\in L:B\subseteq R\}$. The update is
\begin{equation}\label{eq:splitupdate}
 E_{HL}(R)=\sum_{Q\subseteq L_R}
              E_H\left(R\setminus\bigcup Q\right).
\end{equation}
Indeed $Q$ consists of the new events inside $R$ omitted by the filter.
Events outside $R$ are automatically omitted and the old support must
avoid every omitted event. These conditions suffice. Apply this sum
to the old upper bounds and relabel. Merge arrivals at a common key
by coordinatewise maxima. Positivity of the update proves coverage by
induction on cost, even if the maxima come from different histories.

\paragraph{Using smaller orders.}
Run the calculation in order on $m=5,6,7,8$ men. At each smaller
order store the largest bound on $V$ over all costs for each signature.
The signature depends only on the multiset of group sizes and the
multiset of triples $(|S|,a(S),c(S))$ of small rows. The implementation
sums fixed integer functions of these entries modulo $2^{64}$.
Collisions can only increase an upper bound.

For a union $R$ of groups with $5\le p=|R|<m$, let $U$ be the union of
all filters supported inside $R$. It is a filter. If its support is
smaller than $R$, it misses an entire group $G\subseteq R$ and
$E_H(R)=E_H(R\setminus G)$. Otherwise move $U$ to the end of a
linear extension. It is a genuine history on $p$ men with the $p$
partners held at its start. Its filters are precisely the original
filters supported in $R$, since $U$ is upward closed. Each man of
$R$ has his latest event in $U$, so its groups are the groups inside
$R$. Its small rows are exactly the original rows on subsets of $R$.
Hence $E_H(R)$ is bounded by the stored order-$p$ value for that
signature. Take the maximum over this lookup and the bounds for all
$R\setminus G$, then the minimum with the previous bound for $R$.
Process domains in increasing inclusion order. A missing signature
excludes only the full-support case for $U$. This step uses no
previously asserted small-order extrema.

\paragraph{Comparison and refinement.}
At order eight sort the entries of each upper vector increasingly
within each domain size. For two sorted vectors $r,s$ let
$Z^*(r,s)$ sum the products of squared entries paired in this order,
matching size $k$ with size $8-k$ for $1\le k\le7$. The rearrangement
inequality gives $Z(H,G)\le Z^*(r,s)$ for every identification of the
labels. Denote the full-domain entries by $v_r,v_s$ and the corresponding
caps by $a,b$. Check the integer inequality
\begin{equation}\label{eq:paircheck}
 2(Z^*(r,s)-51{,}824)+(v_r^2+v_s^2-a^2-b^2)\le0.
\end{equation}
It is monotone in every entry. Keep two lists by cap. A vector covered
coordinatewise by a retained vector in its list needs no further check.
Otherwise insert it if it satisfies \eqref{eq:paircheck} against itself
and every retained vector in either list, removing vectors it dominates
in its own list. For efficiency both lists start with a comparison
vector from the XOR formula, with the full entry set to the corresponding
cap. The seeds undergo the same comparisons. No realizability of these
vectors is needed.

If a vector fails a comparison, subdivide its histories according to the
last transition. Enumerate every predecessor key and canonical layer
of matching cost that gives exactly the current small rows and group
data. For each possibility apply \eqref{eq:splitupdate} to the stored
predecessor vector and intersect the result coordinatewise by minimum
with the stored destination bound. In deeper subdivisions keep the
already fixed suffix of transitions and repeat this operation forward
along it. The test always concerns the original terminal cost and cap.
Every genuine history follows one of the predecessor paths, and both
vectors at each intersection are upper bounds along that path.
A branch with no predecessor cannot represent a genuine history.
The program aborts on an unresolved root or depth limit. Thus successful
termination and the final pairwise check prove the comparison for every
genuine history. The elementary bounds $V_H\le a_H$ are checked directly
at every order-eight key.

\paragraph{Finite results.}
The order-eight pass visited $1{,}785{,}797$ keys across all costs and
attempted $509{,}329{,}826$ transitions. The run makes 2,137 backward
subdivisions, none deeper than five layers. The final lists had $2{,}129$
and $1{,}365$ vectors for caps 248 and 268 respectively. The largest left
side of \eqref{eq:paircheck} was zero for each of the three cap pairs.
With the same vector on both sides before sorting, the maximum bound
on $\sum_R E_H(R)^2E_H(X\setminus R)^2$ was $174{,}832$ through
cost 55 and $195{,}472$ at cost 56.

The program \code{split16.cpp} needs no input data and requires assertions; \code{code/README.md} gives the command. The output column named width specifies the number of men in a subproblem. It checks
the byte multiplicities and 16-bit domain bounds before storage.
Each order-eight coordinate is less than $4096$ before comparison, so
even $2\cdot256\cdot4096^4$ fits a signed 64-bit integer. The final
line reports \texttt{weighted bound verified}. Comparison order can
change the intermediate list sizes. This is a computer-assisted proof.

\subsection{Incomplete outer layers at order sixteen}\label{sec:fullend}

We next assume simultaneous movement in the interior of a history, that is, full layers of even cycles,
and allow arbitrary outer layers. The argument extends the degree-two
refinement and finite recurrence of Abdul-Hadi (Abdul-Hadi, 2026f, Sections~3--4).
That bound applies to full layers of even cycles. We allow both outer
layers to have odd cycles and idle participants. This includes histories
with sixteen nonempty layers, even though no man can change partners
more than fifteen times.

\begin{theorem}[arbitrary outer layers; computer-assisted, \code{ends.cpp}]\label{thm:fullend}
Consider no-return histories on sixteen men consisting of any number
of full layers of even cycles, preceded and followed by at most one
additional layer each. These two additional layers may consist of
arbitrary disjoint cyclic exchanges on subsets of the men. The maximum
of $J(P)$ in this class is $195{,}472$. Under the restriction of a
missing partnership the maximum is $190{,}112$.
\end{theorem}
The same upper bounds apply to profiles admitting such a history in
the exact-cost reduction. The XOR history and the history with one
terminal swap removed attain the two bounds, respectively.
The proof below gives the upper bounds.

\subsubsection*{Internal transfers and pairs}

Absorb any full outer layer of even cycles into the interior. Let $t$
be the resulting number of interior layers. Each interior layer moves
all men, so $t\le15$. When $t\le1$ each antichain has size at most
eight, since its exchanges are disjoint. Dilworth's theorem gives a
partition into at most eight chains. Each chain has at most three
events, giving at most $4^8$ ideals. Assume $t\ge2$.

A set $S$ of $s$ men is closed in a layer if no exchange crosses its
boundary. When it is closed for $L$ consecutive interior layers, its
members circulate a fixed set of $s$ women. Let $c,d$ be the numbers
of partner transfers internal to $S$ in the two adjoining layers,
using zero at absent boundaries. Idle men count as zero. Counting
distinct visits to those women before, during and after the run gives
\begin{equation}\label{eq:endtrue}
                   s(L+1)+c+d\le s^2 .
\end{equation}
Indeed each internal transfer immediately before the run contributes
the woman held by the transferor just before that layer, and similarly
each internal transfer just after the run contributes the newly
received woman. These are distinct visits by no return.

At an end of an interval of interior layers protect each set $S$ of
size $s\ge4$ closed for at least $s-2$ consecutive interior layers
from that end. Also protect each two-man swap in the layer at that end.
These sets are laminar. For two meeting sets with smaller size
$s\ge4$, their intersection is closed in at least $s-2$ layers, so
has size at least $s-1$ by \eqref{eq:endtrue}. A singleton difference
is impossible since every interior layer is full. The additional
pairs are whole cycles in the first layer of the run.

\begin{lemma}\label{lem:endpair}
For each exchange of length $d$ in an adjoining layer one can select
$\lfloor d/2\rfloor$ disjoint pairs of its men such that, for each
protected $S$, twice the number of selected pairs inside $S$ is at
most the number of internal transfers made by the exchange.
\end{lemma}
\begin{proof}
Write $C$ for the men of the exchange and $a=|S\cap C|$. The transfer
count is at least $\max(0,2a-d)$. For each cut of $C$ defined by a
protected set, choose its smaller side, choosing just one side in a
tie. The chosen sides remain laminar. Indeed two nested or disjoint
cuts can cease to be laminar after changing sides only if their chosen
sides cover $C$, and the size bounds then force disjointness.

If $d=2h$, color by maximal chosen sides and remaining singletons.
Each color has size at most $h$. List equal colors consecutively
and pair opposite positions. No pair lies within a chosen side.
The number of pairs in $S$ is exactly $\max(0,a-h)$.

If $d=2h+1$, remove one man lying in every strict majority set
$S\cap C$. This is possible because these sets form a chain. If
there are no such sets, remove any man. Color the remaining $2h$
men as above using the sides chosen \emph{before} removal. No color
has size more than $h$. The opposite pairing has zero internal pairs
when $a\le h$ and exactly $a-h-1$ when $a>h$, as required.
\end{proof}

\subsubsection*{A graph with partial ends}

Use one vertex per exchange and join successive layers by the men they
share, one edge per man, directed forward. The directed paths give the
event order because only the two extremities can have idle men.
For the $t$ interior layers we recall the even-cycle construction
of (Abdul-Hadi, 2026f, Section~3). Between each two adjacent interior
layers, at every vertex pair the incident edges using the colors
in Lemma~\ref{lem:endpair} for the protected runs on the opposite
side of this step. Take a pairing into different colors at each
vertex. Following the pairs gives closed trails. If two such trails
meet, switch their pairings at a common vertex to join them. Of the
two reconnections one respects different colors in both pairs, since
the original two pairs each had different colors. Hence a single
closed trail per connected component is possible.

Split each vertex into the visits of this trail. The new graph between
the layers is simple and $2$-regular, since a component of only two
edges would have been two consecutive swaps of the same men. Identify
the incoming and outgoing copies of each interior exchange by any
bijection. At an interior end facing an additional layer, apply
Lemma~\ref{lem:endpair} to that additional layer, keeping just its
selected pairs. A man outside the selected pairs supplies no edge
there. At each adjacent interior vertex of size $2h$, group its men
into pairs so the two men of any selected outer pair are never grouped
together. For $h\ge2$ color by the selected pairs and singleton
leftovers, then pair opposite positions. For $h=1$ the interior swap
is protected, and \eqref{eq:endtrue} with $s=2,L=1$ allows no internal
transfer in the outer layer. Thus no selected pair coincides with it.
Identify the resulting copies with the interior ones in any order.

There are eight vertices per interior layer. Each outer layer has
between zero and seven vertices after pairing, since a full layer of
even cycles would already have been absorbed. Each outer vertex has two
distinct neighbors, and no interior vertex has more than two neighbors
on that side. Selecting one copy of each original exchange injects
antichains into those of the new order because paths project to
original precedences. Every exchange has a copy, including an odd
exchange of length three.

Route the two edges on each side of an interior vertex bijectively
through it, adding free ends wherever necessary. This gives sixteen
strands. For a set of $2r$ strands closed for $L\ge2$ interior layers,
let $u,v$ count the internal pairs of strands in the two adjoining
layers. In a partial layer count only its selected pairs. We have
\begin{equation}\label{eq:endcap}
                  rL+u+v\le r(2r-1).
\end{equation}
Indeed closure over each successive step selects a union of complete
bipartite cycles. Since one trail was used per original component,
this selects every copy of each selected original vertex. Hence the
entire run comes from a fixed set of $2r$ original men. At either
boundary the corresponding incident edges carry precisely these men.
The case $r=1$ is excluded by simplicity. At $L\ge2r-2$ the original
set is protected at each adjoining layer and Lemma~\ref{lem:endpair}
gives $2u\le c$, $2v\le d$. Apply \eqref{eq:endtrue}.
For shorter runs \eqref{eq:endcap} follows from $u,v\le r$.

\subsubsection*{Enumeration and verification}

On the latest full layer use labels in $D=\{0,\ldots,7\}$.
Each vertex of the preceding full layer specifies an edge between
two latest vertices. The resulting loopless multigraph has degree
two. Its components are cycles, allowing double edges, with lengths
forming a partition of eight into parts at least two. For $S\subseteq D$
let $e(S)$ count edges contained in $S$. We have $e(S)=|S|$
precisely for unions of components.

For each union $S$ of size $r=2,3,4$ record the longest closed run
length $L$ ending here and its preceding count $u$. Keep both
complementary four-sets, since their preceding counts can differ
at a partial first layer. Omitting larger sets is a relaxation.
For an added layer let $N(j)$ be the two predecessors of vertex $j$,
and $N(T)=\bigcup_{j\in T} N(j)$. For every record compute
$v=|\{j:N(j)\subseteq S\}|$ and reject a violation of
\eqref{eq:endcap}. For an added full layer and a new recorded union
$T$, set $S=N(T)$. The two sets have equal cardinality. If $S$ was
recorded, increase $L$ by one and keep $u$. Otherwise the new record
is $(2,e(S))$. Indeed the two latest layers are closed on these
strands, and $e(S)$ counts the preceding internal pairs. At the first
two full layers use $(2,u)$ with $u$ given by the actual pairs of
the initial partial layer.

For each state and $B\subseteq D$ retain an upper bound $V(B)$ on
the number of ideals containing $B$ in the latest layer. To append
a full layer use
\begin{equation}\label{eq:endtransfer}
                   V'(B)=\sum_{T\supseteq B} V(N(T)).
\end{equation}
Indeed fixing the entire selected set in the new layer to be $T$
requires just its predecessors. At a partial final layer only the
sum for $B=\varnothing$ is needed. At the first full layer, let
$a(S)$ count pairs of the initial partial layer having both
successors in $S$. The initialization is
\[
                    V(B)=\sum_{T\supseteq B} 2^{a(D\setminus T)},
\]
since exactly those earlier pairs are optional. The formula includes
an empty initial layer. All transfers are monotone, so taking separate
maxima for different coordinates within a state preserves the bound.

For clarity we describe the enumeration in \texttt{ends.cpp}.
For full steps place each cycle in order on consecutive labels
and take its successive pairs as the predecessor columns. Permute
all eight predecessor labels and retain one column ordering per
multiset. These $6{,}202$ maps cover all simple $2$-regular
bipartite graphs up to relabeling the new vertices. At the ends,
enumerate all multisets of at most seven two-element subsets of
$D$ in which no label occurs more than twice. There are $207{,}596$
including the empty one. Interpret them as pairs of successor
labels for the initial end, or predecessor labels for the final
end. Permutations of the first full layer reduce the initial
possibilities to $68$ types, each followed by all $6{,}202$ maps.

For later full steps permute equal-length components to make the
record vector lexicographically least. Include all permutations
attaining that least vector when taking coordinate maxima. Also
maximize over all symmetries within each cycle, since these fix the
recorded sets. These operations exhaust the automorphisms of the
cycle multigraph. Thus a single next map per orbit under the old
internal cycle symmetries suffices. For each full transition the sum in \eqref{eq:endtransfer} is
evaluated by adding the value with a label present to the value
with that label absent, for each of the eight labels in turn.
Stored bounds are checked to be at most $10^6$ before expansion.
Each sum has at most $256$ terms, so signed 32-bit arithmetic is
sufficient.

Write $p,q$ for the numbers of selected pairs at the two ends.
The following upper bounds are obtained with the stated ranges,
using reversal where indicated. The first line is a single
calculation merging all possible initial sizes, and maximizing
over all lengths from two to thirteen.
\[
\begin{array}{c|c|c|r}
 t&p&q&\text{Upper bound}\\ \hline
 2\text{--}13&0\text{--}7&0\text{--}7&184{,}752\\
 14&0&0\text{--}7&190{,}112\\
 14&1&1\text{--}6&188{,}618\\
 14&2&2\text{--}5&186{,}758\\
 14&3&3\text{--}4&184{,}438\\
 14&1\text{--}4&8-p&190{,}512\\
 15&0&0&195{,}472
\end{array}
\]
For $t=14$ reverse if necessary so $p\le q$.
The interior alone costs $224$, so $2(p+q)\le16$, with strict
inequality if a partnership is missing. Thus the penultimate row
is unnecessary for the deficient bound. For $t=15$ all partners
have been encountered. This exhausts the possibilities and proves
Theorem~\ref{thm:fullend}. \hfill$\square$

\subsection{One missed swap at any position}\label{sec:gap}

An incomplete layer inside a schedule creates a difficulty absent at
either end. The men who sit out still link their earlier and later
exchanges. Treating them as absent from the order discards information.
Treating them as having exchanged their partners can impose extra
precedences. The following calculation keeps the two continuations
separate and uses the identities of their missing partners.

\begin{theorem}[one incomplete swap layer; computer-assisted, \code{gap.cpp}]\label{thm:gap}
Consider any genuine history on sixteen men with fifteen layers of
swaps. Fourteen layers have eight swaps each and one layer has seven.
Then $J\le190{,}112$. The bound is attained. If the incomplete layer
is internal, $J\le189{,}989$.
\end{theorem}

\subsubsection*{Two missing partnerships}

Let $g$ be the incomplete layer, numbered from one. The outer cases
$g=1,15$ are covered by Theorem~\ref{thm:fullend}, and deleting one
last XOR swap gives equality. Suppose $2\le g\le14$. Denote the two
idle men by $i,j$ and the women they hold across the gap by $a,b$,
respectively. Each other man changes partners fifteen times.
So does each other woman, since every swap moves both partners.
The only two missing pairs are therefore
\[
                             (i,b),\qquad (j,a).
\]
The men $i,j$ cannot have swapped with one another just before or
just after $g$. More generally, the two missing pairs consume two
places in any upper bound on visits that includes their two men
and two women.

Here and below a port is one vertex per swap, together with two
separate singleton vertices at $g$, one for each idle man. A singleton
records a continuation of the man's chain and is never counted as an
event. Join successive layers by the sixteen men. Adjacent genuine
swaps cannot share both men. Consequently a transition between full
layers is a disjoint union of bipartite cycles as in
Section~\ref{sec:fullend}. At the gap there is also a path with the
singletons as ends. If the path meets just one vertex on the full
side, then $i,j$ swap with one another there, already excluded.

We give two further restrictions. They use the actual swaps throughout
the history. The pair refinement for longer exchanges used in the
preceding section is not assumed here.

\paragraph{The first step after the gap.}
Suppose $i$ swapped with $x$ just before the gap. At the gap $x$
swaps with some $y$. In the next layer $i$ cannot swap with $x$
or $y$. Exchanging with $x$ returns $a$ to $x$, and exchanging with
$y$ returns to $i$ the woman he held immediately before swapping
with $x$. The same holds with $j$ in place of $i$.

\subsubsection*{Visit counts at the gap}

As before, a set of $2r$ men is closed in a run if exchanges in each
of its layers stay on their respective sides of the set. We only use
runs of at least two layers. Such a run contains a full layer, so
the size must be even. If it contains the gap it includes both idle
men or neither. The initial partners use $2r$ of the $(2r)^2$
available pairs within the set. Thus all subsequent internal visits,
together with extra visits immediately before the run and pairs
known to be missing, have budget $2r(2r-1)$.

Measure charges in units of two visits. For a closed run ending at
the current layer, record its swaps and the swaps internal to the
set in the preceding layer, if present. Charge one extra unit if both idle men belong to the set and the gap
either belongs to the run or immediately precedes it. In the latter case the idle men still
hold the same women at the beginning of the run. When checking the next
layer, charge all its internal swaps and, if it is the gap and both idle
men are present, the two missing pairs. The total must be at most
$r(2r-1)$. Only sets with $r\le4$ are tested.

\paragraph{A saturated prefix.}
Let $X$ be a recorded set at $g-1$ for which the budget is exhausted
upon charging the gap. Suppose $i\in X$. In the next full layer
$i$ cannot swap with any man from a gap port meeting $X$.
Indeed, such a man either belongs to $X$ or holds a woman of $X$
after the gap. In the former case he would receive $a$, and in the
latter case $i$ would receive that woman. Either gives an additional
visit within the exhausted budget. This also explains why the rule
works if a gap swap takes just one man from $X$.

\paragraph{An extra visit before a run.}
Consider a closed run beginning at $g+1$ whose set $X$ was not
closed at the gap. Suppose $i\in X$ and $X$ also includes at least
one of the two men $x,y$ identified above. Write $c$ for the woman
held by $i$ immediately before swapping with $x$. Just after the gap
$i$ holds $a$ and $y$ holds $c$. If $x\in X$, the earlier visit
$(x,a)$ is within these men and women. If $y\in X$, so is $(i,c)$.
Neither could have been counted as a visit in the run, by no return.
Neither is one of the extra visits counted for internal gap swaps,
which use the assignments just before layer $g$. Both are distinct
from any missing pair. Thus there is at least one further visit.
Since the budget and all charges made so far are even in visits, we
may charge one further unit. Apply this once if either idle man
qualifies, without adding two separate charges.

\subsubsection*{The finite calculation}

We provide the enumeration details for \texttt{gap.cpp}.
At an ordinary layer let $V(S)$ have the meaning used in
\eqref{eq:endtransfer}. At $g$, define it on nine bits. Seven bits
require inclusion of the corresponding swaps. The last two require
the previous swaps on the corresponding idle wires. Writing $N$
for predecessor union as before, use
\[
 V_g(S)=
   \sum_{T\supseteq S\cap D} V_{g-1}\bigl(N(T\cup(S\setminus D))\bigr),
          \qquad T\subseteq D,\quad |D|=7.
\]
Only actual swaps are summed over. On exit from the gap use
\eqref{eq:endtransfer} with this nine-bit input. The initial values
are $V_1(S)=2^{8-|S|}$. All these updates have nonnegative coefficients.

The transition shapes are determined by the cycle sizes on the full
side, with a distinguished path size when there are singleton ports.
For each such shape the code places the cycles and path on consecutive
labels. Permute all full predecessor labels, or the seven predecessor
swaps and the two singleton labels separately. Keep one representative
per multiset of predecessor masks, distinguishing the two types of
port. Before excluding paths with only one vertex on their full side
this gives $6{,}202$, $52{,}552$ and $12{,}316$ maps for ordinary steps,
entry and exit respectively.

A union of ports is closed for the latest two layers exactly when
its predecessor union covers the same number of strands, counting a
singleton once. For each such set of size $2r\le8$ retain the charge
of the longest closed suffix. If its predecessor set was already
recorded, extend that charge by the current swaps and any missing
pair unit at the gap. Otherwise initialize from the two layers
and the internal swaps immediately preceding them. The latter count
is available from the previous transition shape. Apply the extra
visit test when initializing a run beginning at $g+1$. All budget
tests are necessary conditions on actual histories, so using only the
longest such suffix is sufficient for an upper bound.

At the gap keep, for each idle man, a mask of forbidden partners
from saturated prefixes. At $g+1$ keep the two current ports occupied
by the men $x,y$ of his associated gap swap. This supplies the extra
visit test at $g+2$. To reduce the loss from taking separate maxima
we also distinguish records by the number of idle men in a set as
it passes the gap, refreshing the tag on the next two steps. The tag
is zero for an initialization elsewhere. For $g=7$ the keys formed
at $g+1,g+2$ further distinguish the integer part of the preceding
empty-demand bound divided by $4096$. These extra tags only partition
the calculations. No record is rejected on the basis of a tag.

As in Section~\ref{sec:fullend}, merge bounds after relabeling
components of equal size and applying symmetries within components.
The two special masks are relabeled with their owners. In particular,
any permutation of the singleton predecessors when choosing an exit
representative also permutes ownership of the companion masks, before
applying any further symmetries of the path. The next maps can thus be
taken up to internal symmetries of the old shape. At the first
transition the initial bound depends only on cardinality, so one
map per shape suffices. The stored bounds are checked to be at most
four million. Each update sums at most $256$ terms, within signed
32-bit range.

The results below use reversal for the reflected position $16-g$; position $5$ is computed as its
reflection $11$, and positions $9$ to $14$ follow from $7$ to $2$.
These are upper bounds, with no assertion of attainability in the
interior.
\[
\begin{array}{c|rrrrrrr}
g&2&3&4&11&6&7&8\\\hline
\text{Bound}&185608&188688&185072&185480&184073&189989&186138
\end{array}
\]
In particular every interior position gives at most $189{,}989$,
proving Theorem~\ref{thm:gap}. \hfill$\square$

\paragraph{A consequence for profiles.}
Suppose a profile with exactly two missing stable pairs at sixteen
admits a history from Proposition~\ref{prop:cost} consisting only of
swaps and having height at most fifteen. It has $238/2=119$ events.
Layering by height gives at most eight events per layer, hence exactly
fifteen layers with a single vacancy. The theorem applies. If the count
reaches $190{,}112$, the incomplete layer in this layering must be an
outer one.

\subsection{Ordered omissions with transfers}\label{sec:flexend}

This subsection treats genuine histories on sixteen men that arise from a schedule of exchanges between pairs of slots when some swaps of the schedule are left out. Through Corollary~\ref{cor:flexend} it also treats histories in which every maximal antichain has seven or eight swaps and the two men outside a maximal antichain of seven swaps change several times, provided that the comparisons defined below hold along one saturated chain of maximal antichains. In this subsection the letters $A$, $C$, $D$, $E$, $S$, $T$ and $V$ have the meanings given below, and in Lemma~\ref{o-lem:covers} and its proof $A$, $S$, $T$ denote a frontier and two sets of events; they are unrelated to the letters of the same names in the preceding subsections. For an order $P$ on a finite set, $J(P)$ is its number of ideals.

\subsubsection*{Square skeletons}

Fix $p\ge1$ \emph{slots} and $2p$ men. A \emph{square skeleton} on $p$ slots consists of a matching of the $2p$ men to $2p$ women, of $p$ disjoint swaps covering all men, one in each slot (the \emph{initial swaps}), and of a finite sequence of \emph{switches}. A switch chooses two slots; if $a$ and $b$ are the swaps currently in them, it replaces them by two disjoint swaps, each consisting of one man of $a$ and one man of $b$, and puts one of them in each of the two slots. The swaps $a,b$ are the \emph{inputs} and the two replacing swaps the \emph{outputs} of the switch. A swap is the output of at most one switch (of none if it is initial) and the input of at most one switch. After any number of switches the $p$ swaps in the slots are the \emph{current} swaps. Let $P$ be the order on all swaps generated by the chains of the men, as for the word of a history in Section~\ref{sec:history}, and let $Q$ be the order on the switches generated by their succession in time on each slot. An input of a switch shares a man with each of its outputs, and two consecutive swaps of one man are an input and an output of one switch. So $P$ is generated by the relations ``each input of a switch precedes each of its outputs''. A skeleton is not required to be genuine. Unless another number is given, a skeleton has eight slots and sixteen men. The \emph{support} of a set of switches is the set of slots they use.

\begin{lemma}[square skeletons; proved by hand]\label{o-lem:skel}
In a square skeleton on $p$ slots the following hold.
\begin{enumerate}[label=(\alph*)]
\item Switches that are incomparable in $Q$ use disjoint pairs of slots. For every ideal $H$ of $Q$ one can execute the switches of $H$ first and then the others, in any linear extension of $Q$; every switch then has the same inputs and outputs.
\item After the switches of an ideal $H$ of $Q$ have been executed, the $p$ current swaps form an antichain of $P$. Every antichain of $P$ is contained in the set of current swaps after some ideal of $Q$.
\item For a filter $F$ of $Q$ let $b(F)$ be the number of its minimal elements. Then
\begin{equation}\label{o-eq:square}
 J(P)=2^p\sum_{F\text{ filter of }Q}(3/4)^{b(F)} .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Two switches on a common slot are comparable in $Q$. A switch acts on the swaps current in its two slots, which are the outputs of the preceding switches on the same slots, or initial swaps; they do not depend on the linear extension of $Q$.

(b) A chain of relations $c=c_0<c_1<\cdots<c_l=c'$ of $P$ in which each $c_i$ is an input of a switch $g_i$ producing $c_{i+1}$ gives $g_0<g_1<\cdots<g_{l-1}$ in $Q$, because $c_{i+1}$ stays in one slot from $g_i$ to $g_{i+1}$. So if two current swaps satisfied $c<c'$, the switch consuming $c$ would precede or equal the switch producing $c'$, which lies in $H$, and $c$ would be consumed in $H$. Now let $A$ be an antichain of $P$ and let $H$ be the ideal of $Q$ generated by the switches producing the members of $A$ that are not initial. If a switch $g\in H$ consumed a member $a\in A$, it would precede or equal the switch producing some $a'\in A$, and the same chains would give $a<a'$. So every member of $A$ is current after $H$.

(c) Let $I$ be an ideal of $P$ and mark a switch if both its inputs belong to $I$. If $g$ is marked and $h$ precedes $g$ immediately on a slot, the output of $h$ in that slot is an input of $g$, hence in $I$, and both inputs of $h$ precede it; so the marked switches form an ideal $H$ of $Q$. Put $F=Q\setminus H$. Every swap consumed in $H$ lies in $I$, and no output of a switch of $F$ lies in $I$, since it would force both inputs. Among the current swaps after $H$ the only restriction is that the two inputs of a minimal element of $F$ are not both in $I$: the predecessors of a current swap are consumed in $H$, and a non-minimal element of $F$ has an immediate predecessor in $F$ on one of its slots, whose output there is an input outside $I$. Conversely each choice of current swaps obeying these restrictions, together with the swaps consumed in $H$, is an ideal whose marked set is exactly $H$. The minimal elements of $F$ use disjoint pairs of slots, so there are $3^{b(F)}2^{p-2b(F)}=2^p(3/4)^{b(F)}$ choices.
\end{proof}

\paragraph{The Irving--Leather history.} The XOR history of Section~\ref{sec:xor} on sixteen men is a square skeleton with $56$ switches. Indeed the masks $\delta_{r-1}$ and $\delta_r$ of two consecutive rounds $r,r+1$ are different: one of $r-1$ and $r$ is even and gives the mask $1$, the other gives a mask of at least $3$. On each coset $\{i,\ i\oplus\delta_{r-1},\ i\oplus\delta_r,\ i\oplus\delta_{r-1}\oplus\delta_r\}$ of the group generated by the two masks, round $r$ has the swaps $\{i,i\oplus\delta_{r-1}\}$ and $\{i\oplus\delta_r,i\oplus\delta_r\oplus\delta_{r-1}\}$, and round $r+1$ has the swaps $\{i,i\oplus\delta_r\}$ and $\{i\oplus\delta_{r-1},i\oplus\delta_{r-1}\oplus\delta_r\}$; each of the latter uses one man of each swap of round $r$. So the passage from round $r$ to round $r+1$ consists of four switches, one on each coset, and the eight swaps of round $1$ are the initial swaps. The word has $I_{16}=195{,}472$ ideals.

\subsubsection*{Omitted swaps}

Let a square skeleton and a set $X$ of its swaps be given. The swaps in $X$ are \emph{omitted} and the others are \emph{real}. The \emph{real history} starts from the matching of the skeleton and performs the real swaps in the order of the skeleton: first the real initial swaps, then the real outputs of each switch in turn. We write $P'$ for its event order and consider the conditions
\begin{enumerate}[label=(O\arabic*)]
\item no switch has two omitted inputs or two omitted outputs;
\item $X$ is a chain of $P$;
\item the real history is genuine.
\end{enumerate}
A switch is \emph{ordinary}, a \emph{loss}, a \emph{transfer} or a \emph{repair} if its numbers $(i,o)$ of real inputs and real outputs are $(2,2)$, $(2,1)$, $(1,1)$ or $(1,2)$, respectively; the last three kinds are \emph{exceptional}. A slot whose current swap is omitted is \emph{idle}, and so are the two men of that swap; idle men keep their partners until the slot is used again. Under (O2) there is at most one idle slot at any time, by Lemma~\ref{o-lem:skel}(b). At a loss with inputs $\{a,a'\}$, $\{b,b'\}$ and real output $\{a,b\}$ the men $a'$ and $b'$ become idle. At a transfer with omitted input $\{u,v\}$ and real input $\{c,d\}$ the real output pairs one idle man with one man of the real input, say $\{u,c\}$, and the omitted output $\{v,d\}$ is the next idle pair; so a transfer exchanges one of the idle men. At a repair both idle men are paired, each with one man of the real input. The \emph{real output} of a loss or a transfer is its real output swap, and the \emph{real input} of a transfer or a repair is its real input swap.

An omitted swap that is consumed by a transfer is followed by the omitted output of that transfer. These links divide $X$ into \emph{intervals}. An interval begins with an omitted swap produced by a loss or with an omitted initial swap (an \emph{idle entrance}), and it ends with an omitted swap consumed by a repair or with one that is never consumed (an \emph{idle exit}). The \emph{list} of an interval consists of its loss, if present, its transfers in their order, and its repair, if present. We write
\begin{equation}\label{o-eq:k}
 k=\#\{\text{intervals}\}+\#\{\text{transfers}\}=|X| ,
\end{equation}
since every interval contributes its first omitted swap and every transfer one more. The \emph{strict comparisons} hold if for any two consecutive entries of the list of an interval the real output of the first precedes strictly the real input of the second in $P'$. The \emph{weak comparisons} hold if it precedes or equals it.

A history has a \emph{missing partnership} if some man and some woman are never partners in it, the initial matching included. On sixteen men the initial matching and the $m$ swaps of a genuine history give exactly $16+2m$ distinct partnerships, so a genuine history has a missing partnership if and only if $m\le119$.

A \emph{frontier} of a genuine history is a maximal antichain of its event order. For a frontier $A$ write ${\dn}A$ for the ideal generated by $A$, and order frontiers by inclusion of these ideals. The minimal events form the least frontier and the maximal events the greatest one. A \emph{saturated chain} of frontiers is a sequence $A_0<A_1<\cdots<A_N$ from the least to the greatest frontier in which each $A_{j+1}$ covers $A_j$.

\subsubsection*{The results}

\begin{theorem}[ordered omissions with transfers; computer-assisted, \code{flexend.cpp}, with Proposition~\ref{o-prop:one} for $k=1$]\label{thm:flexend}
Let a genuine history on sixteen men be the real history of a square skeleton with a set $X$ of omitted swaps that is a chain of $P$, such that no switch has more than one omitted input or more than one omitted output, and suppose that the strict comparisons hold in every interval. If the history has a missing partnership, then it has at most $190{,}112$ ideals; at most $187{,}432$ if $k=0$, at most $187{,}452$ if $k=2$, at most $187{,}849$ if $k\ge3$, and at most $177{,}533$ if $k\ge4$. Equality at $190{,}112$ requires $k=1$, and it is attained by the XOR history with its last swap deleted.
\end{theorem}

Here $k$ is the number~\eqref{o-eq:k} of omitted swaps, and the bounds for all $k$ are given in Table~\ref{o-tab:flex}. Without a missing partnership the bound for $k=0$ is $195{,}472$, attained by the XOR history, and the bound for two omitted swaps is $193{,}212$, which is above $190{,}112$. Theorem~\ref{thm:flexend} concerns one restricted class of histories at sixteen couples, not all histories with a missing partnership. Its finite part rests on the program \code{flexend.cpp}, and for exactly one omitted swap on the programs of Proposition~\ref{o-prop:one}. By Proposition~\ref{prop:cost}, the bound $190{,}112$ holds for a profile with a missing stable pair that has a history of Proposition~\ref{prop:cost} in this class, since that history has at most $119$ swaps.

Along a saturated chain of frontiers of a genuine swap history whose frontiers have seven or eight swaps, each step is a switch, a loss, a transfer or a repair in the sense of Lemma~\ref{o-lem:covers} below. An \emph{interval} of the chain is a maximal run of consecutive frontiers of size seven. Its \emph{list} consists of the loss that enters it (absent if it contains the least frontier), the transfers within it, and the repair that leaves it (absent if it contains the greatest frontier); real inputs, real outputs and the strict and weak comparisons are defined as above.

\begin{corollary}[frontiers of sizes seven and eight; computer-assisted, \code{flexend.cpp}]\label{cor:flexend}
Let every frontier of a genuine history on sixteen men consist of seven or eight swaps, and let the history have a missing partnership. Suppose that on some saturated chain of frontiers the strict comparisons hold within every interval of frontiers of size seven. Then the history has at most $190{,}112$ ideals. More precisely, the bounds of Theorem~\ref{thm:flexend} hold with $k$ equal to the number of intervals of the chain plus the number of transfers on it.
\end{corollary}

So a history with a missing partnership whose frontiers all have seven or eight swaps, and which has more than $190{,}112$ ideals, violates a strict comparison on every saturated chain of frontiers. Histories with a frontier of six or fewer events are not covered.

\begin{theorem}[weak comparisons; computer-assisted, \code{runs.cpp} and \code{flexend.cpp}]\label{thm:runs}
Replace the strict comparisons in Theorem~\ref{thm:flexend} and in Corollary~\ref{cor:flexend} by weak comparisons, and keep the other hypotheses. Then a history with a missing partnership has at most $190{,}112$ ideals, and at most $187{,}561$ if at least one of the comparisons is an equality.
\end{theorem}

\begin{example}[two transfers; checked by \code{two\_transfers.py}]\label{o-ex:two}
Number the men $0,\ldots,15$ and start with the identity matching. Execute the eight swaps $(2i,2i+1)$, $0\le i<8$, and then the following seven steps, with simultaneous swaps grouped:
\[
 (0,2),\ \{(0,4),(2,5)\},\ (1,2),\ \{(1,6),(2,7)\},\ (3,6),\ \{(3,8),(6,9)\},\ \{(1,9),(5,6)\}.
\]
The swap $(0,2)$ is a loss leaving $1,3$ idle; $(1,2)$ is a transfer with real input $(2,5)$, after which $3,5$ are idle; $(3,6)$ is a transfer with real input $(1,6)$, after which $1,5$ are idle; and $\{(1,9),(5,6)\}$ is the repair with real input $(6,9)$. So $k=3$. The program \code{two\_transfers.py} checks that there is no return, finds exactly eight frontiers, which form a chain with sizes $8,7,7,7,7,7,7,8$, checks the three strict comparisons $(0,2)<(2,5)$, $(1,2)<(1,6)$ and $(3,6)<(6,9)$, and counts $928$ ideals.
\end{example}

\begin{example}[an equality; checked by \code{run\_example.py}]\label{o-ex:run}
With the same start, the seven steps
\[
 (0,2),\ \{(0,4),(2,5)\},\ (2,1),\ (1,3),\ \{(1,6),(3,7)\},\ \{(6,8),(1,9)\},\ \{(8,5),(6,2)\}
\]
contain the transfers $(2,1)$, with real input $(2,5)$, and $(1,3)$, whose real input is the real output $(2,1)$ of the first; the idle pairs are $\{1,3\}$, $\{3,5\}$ and $\{2,5\}$. The program \code{run\_example.py} checks that there is no return, finds eight frontiers forming a chain with sizes $8,7,7,7,7,7,7,8$, checks the comparisons $(0,2)<(2,5)$ and $(1,3)<(6,8)$, and counts $928$ ideals. Theorem~\ref{thm:runs} applies with one equality.
\end{example}

\subsubsection*{The real order and the count}

\begin{lemma}[the real order; proved by hand]\label{o-lem:real}
Let a square skeleton on $p$ slots with omitted set $X$ satisfy (O1) and (O3), and let the weak comparisons hold.
\begin{enumerate}[label=(\alph*)]
\item The order $P'$ is the restriction of $P$ to the real swaps, and it is generated by the relations ``each real input of a switch precedes each real output of the same switch''.
\item For an ideal $H$ of $Q$ let $r(H)$ be the number of real current swaps after $H$, and for a switch $g$ let $i_g$ be its number of real inputs. Then
\begin{equation}\label{o-eq:gate}
 J(P')=\sum_{H\text{ ideal of }Q}2^{r(H)}\prod_{g\in\min(Q\setminus H)}\bigl(1-2^{-i_g}\bigr).
\end{equation}
\item If also (O2) holds, the exceptional switches form a chain of $Q$: within an interval they follow the order of its list, and the intervals follow the order of $X$, the repair of each interval preceding the loss of the next one.
\end{enumerate}
The same holds for the skeleton formed by the switches of any ideal of $Q$.
\end{lemma}

\begin{proof}
For an entry $e_j$ of a list write $Y_j$ for its real output and $Z_j$ for its real input, when they exist.

(a) Let $R$ be the order generated by the stated relations. A real input and a real output of one switch share a man, for whom they are consecutive swaps of the skeleton and hence of the real history; so $R\subseteq P'$. For the converse it suffices to prove $e<_Rf$ for two consecutive real swaps $e,f$ of one man $\mu$, and we use induction on the position of $f$ in the real history. If no omitted swap of $\mu$ lies between $e$ and $f$ in the skeleton, then $e$ is an input and $f$ an output of one switch. Otherwise the switch consuming $e$ produces an omitted swap containing $\mu$, so it is a loss or a transfer; the switch producing $f$ consumes an omitted swap containing $\mu$, so it is a transfer or a repair; and the omitted swaps of $\mu$ between them are linked by transfers. So these two switches are entries $e_a$ and $e_b$, $a<b$, of the list of one interval. Since $\mu$ is not idle before $e_a$, $e$ is a real input of $e_a$, and $f$ is a real output of $e_b$; so $e<_RY_a$, $Z_j<_RY_j$ for $a<j<b$, and $Z_b<_Rf$. Each comparison $Y_j\le Z_{j+1}$ in $P'$ is an equality or a chain of relations between consecutive swaps of men, all ending no later than $Z_{j+1}$; since $Z_{j+1}$ is consumed by $e_{j+1}$, which comes no later than $e_b$, they end before $f$, and by induction they hold in $R$. Hence $e<_Rf$, and $P'=R$.

Clearly $R$ is contained in the restriction of $P$. Conversely let $c_0<c_1<\cdots<c_l$ be a chain of input-to-output relations of $P$ between real swaps $c_0,c_l$, and let $c_i,\ldots,c_j$ be a maximal run of omitted swaps in it, $0<i\le j<l$. Consecutive omitted swaps in the run are an input and an output of one switch, which is then a transfer; so the run consists of consecutive omitted swaps of one interval, produced by an entry $e_a$ and consumed by an entry $e_b$. Then $c_{i-1}$ is a real input of $e_a$ and $c_{j+1}$ a real output of $e_b$, so $c_{i-1}<_RY_a\le Z_{a+1}<_R\cdots\le Z_b<_Rc_{j+1}$, and the run can be bypassed. So the restriction of $P$ is contained in $R$.

(b) Let $I$ be an ideal of $P'$ and mark a switch if all its real inputs belong to $I$; every switch has a real input. If $g$ is marked and $h$ precedes $g$ immediately on a slot, let $w$ be the output of $h$ in that slot. If $w$ is real it is a real input of $g$, so $w\in I$, and the real inputs of $h$ precede $w$; so $h$ is marked. If $w$ is omitted, $h=e_a$ and $g=e_{a+1}$ are consecutive entries of a list, $Z_{a+1}\in I$, hence $Y_a\in I$, and the real inputs of $h$ precede $Y_a$; so $h$ is marked. Thus the marked switches form an ideal $H$ of $Q$. Every real swap consumed in $H$ lies in $I$, and no real output $y$ of a switch $g\notin H$ lies in $I$, since the real inputs of $g$ precede $y$. A minimal element $g$ of $Q\setminus H$ has its inputs current after $H$, and its real inputs are not all in $I$. A non-minimal element $g$ of $Q\setminus H$ has an immediate predecessor $h\notin H$ on one of its slots; if the output $w$ of $h$ there is real, then $w\notin I$ is a real input of $g$, and if it is omitted, then $Y_a\notin I$ for $h=e_a$, so $Z_{a+1}\notin I$; in both cases $g$ cannot be marked. Conversely, given $H$, every set of real current swaps after $H$ that contains not all real inputs of any minimal element of $Q\setminus H$, together with the real swaps consumed in $H$, is an ideal of $P'$: by (a) the immediate predecessors of a real swap are real inputs of the switch producing it, and this switch lies in $H$. Its marked set is $H$, by the same arguments. The real inputs of different switches are different swaps, and each minimal element $g$ of $Q\setminus H$ excludes $1$ of the $2^{i_g}$ choices of its real inputs, which proves~\eqref{o-eq:gate}.

(c) By Lemma~\ref{o-lem:skel}(b) any two swaps that are current at the same time are incomparable in $P$. If $x$ is consumed by a transfer $g$ with real input $z$ and omitted output $x'$, no omitted swap lies strictly between $x$ and $x'$ in $P$: it would lie below an input of $g$ other than $x$, that is $\le z$, and then $x<z$, although $x$ and $z$ are current at the same time. So each interval is a segment of the chain $X$. Within an interval, $Y_a\le Z_{a+1}$ in $P$ gives $e_a<e_{a+1}$ in $Q$ by the chains used in the proof of Lemma~\ref{o-lem:skel}(b). If $x$ is the last omitted swap of an interval and $x'$ the first one of the next, then $x<x'$ in $P$, so $x$ is consumed by a repair $u$ and $x'$ produced by a loss $s'$, and $u\le s'$ in $Q$ by the same chains; $u\ne s'$ because a switch with an omitted input and an omitted output is a transfer.

For the skeleton formed by an ideal of $Q$, all hypotheses are inherited: a comparison between two of its swaps is a chain of relations among swaps below the later one, and these belong to the smaller skeleton.
\end{proof}

For a set $F$ of switches let $\operatorname{supp}F$ be its support. For a skeleton as in Lemma~\ref{o-lem:real}, with (O2), and a set $D$ of slots put
\begin{equation}\label{o-eq:E}
 E(D)=256\sum_{\substack{F\text{ filter of }Q\\ \operatorname{supp}F\subseteq D}}
       \ \prod_{g\in F}2^{i_g-o_g}\prod_{g\in\min F}\bigl(1-2^{-i_g}\bigr),
 \qquad V(D)=2^{-|D\cap S|}E(D),
\end{equation}
where $o_g$ is the number of real outputs of $g$ and $S$ is the set containing the idle slot at the end, empty if there is none. Let $U$ be the set of all slots.

\begin{lemma}[counts on sets of slots; proved by hand]\label{o-lem:update}
In the setting of Lemma~\ref{o-lem:real} with (O2), on eight slots:
\begin{enumerate}[label=(\alph*)]
\item $V(U)=J(P')$, and $E(\varnothing)=E(\{\sigma\})=256$ for every slot $\sigma$.
\item If a switch $g$ on the pair of slots $A$ with numbers $(i,o)$ is appended, the values $E'$ after it are
\[
 E'(D)=\begin{cases}2^{i-o}E(D)+\bigl(1-2^{-o}\bigr)E(D\setminus A),&A\subseteq D,\\
 E(D\setminus A),&A\not\subseteq D.\end{cases}
\]
The pairs $(2^{i-o},1-2^{-o})$ are $(1,\tfrac34)$, $(2,\tfrac12)$, $(1,\tfrac12)$ and $(\tfrac12,\tfrac34)$ for an ordinary switch, a loss, a transfer and a repair.
\item With $S'$ the idle set after $g$, $V'(U)=V(U)+2^{-|S'|}\bigl(1-2^{-o}\bigr)E(U\setminus A)$. If $g$ is a transfer and $A\subseteq D$, then $V'(D)=V(D)+\tfrac14V(D\setminus A)$.
\item If a set $L$ of switches on disjoint pairs is appended, then for every set $D$ of slots
\[
 E'(D)=\sum_{R\subseteq L_D}\ \prod_{g\in L_D\setminus R}2^{i_g-o_g}\prod_{g\in R}\bigl(1-2^{-o_g}\bigr)\,
       E\Bigl(D^\circ\setminus\bigcup R\Bigr),
\]
where $L_D$ is the set of switches of $L$ whose pair lies in $D$, $\bigcup R$ is the set of slots of $R$, and $D^\circ$ is $D$ without the slots of the switches of $L$ that meet $D$ but do not lie in it.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Put $F=Q\setminus H$ in~\eqref{o-eq:gate}. Executing a switch $g$ changes the number of real current swaps by $o_g-i_g$, so $r(H)=r(Q)+\sum_{g\in F}(i_g-o_g)$ with $r(Q)=8-|S|$, and $J(P')=2^{8-|S|}E(U)/256=V(U)$. No switch is supported on fewer than two slots.

(b) The appended switch $g$ is maximal in $Q$, and the filters of the longer skeleton are the old filters whose support avoids $A$ and the sets $F\cup\{g\}$ for all old filters $F$. If $\operatorname{supp}F$ meets $A$, then $F$ contains the last switch on a slot of $A$, which precedes $g$, so $g$ must be added and is not minimal; this multiplies the weight by $2^{i-o}$. If $\operatorname{supp}F$ avoids $A$, then $g$ may be added as a minimal element, with the factor $2^{i-o}(1-2^{-i})$. For $A\subseteq D$ this gives $2^{i-o}E(D)+\bigl(1+2^{i-o}(1-2^{-i})-2^{i-o}\bigr)E(D\setminus A)$, and the coefficient equals $1-2^{-o}$. For $A\not\subseteq D$ the switch $g$ is excluded, and so is every old filter meeting $A\cap D$.

(c) The number of idle slots grows by $i-o$, so $2^{-|S'|}2^{i-o}=2^{-|S|}$, and the first formula follows from (b) at $D=U$. At a transfer the idle slot lies in $A$ before and after $g$, and $D\setminus A$ contains no idle slot.

(d) Apply (b) to the switches of $L$ one after the other; they commute because their pairs are disjoint.
\end{proof}

\begin{lemma}[restriction to fewer slots; proved by hand]\label{o-lem:restrict}
In the setting of Lemma~\ref{o-lem:update}, let $D$ be a set of $p\ge2$ slots and let $F_D$ be the union of all filters of $Q$ supported in $D$.
\begin{enumerate}[label=(\alph*)]
\item $F_D$ is a filter supported in $D$. Execute the other switches first. Then $F_D$, read from the swaps current in the slots of $D$ before it, is a square skeleton $H_D$ on $p$ slots, an omitted swap current at that time being an omitted initial swap. It satisfies (O1)--(O3) and the weak comparisons, and the strict ones if these hold for the whole skeleton; its intervals have the same lists, except that an interval whose earlier entries lie outside $F_D$ starts with an idle entrance.
\item The value $E$ of $H_D$ on all its $p$ slots is $E(D)$, its idle slot at the end is the slot of $S\cap D$, and $V(D)=2^{8-p}J(P'_D)$, where $P'_D$ is the order of the real history of $H_D$. In particular $E(D)$ and $V(D)$ are integers.
\item For each switch of $F_D$ the principal filter, and hence its support, is the same in $Q$ and in $H_D$. The exceptional switches of $F_D$ form a final segment of the chain of exceptional switches, and the last exceptional switch of the skeleton belongs to $F_D$ if and only if the support of its principal filter is contained in $D$.
\item If the two outputs of a switch $g$ are both current, in slots $\sigma,\sigma'$ (an \emph{intact pair}), then every filter whose support meets $\{\sigma,\sigma'\}$ contains $g$. So if $D$ contains exactly one of them, removing it from $D$ does not change $E(D)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A union of filters is a filter, and its complement is an ideal, which can be executed first by Lemma~\ref{o-lem:skel}(a). The partner sequences of the men in the real history of $H_D$ are segments of their sequences in the real history, which is genuine; the order $P'$ restricted to the real swaps of $H_D$ is the order of its real history, since every swap above a swap of $H_D$ belongs to $H_D$. Conditions (O1) and (O2) are inherited. If two consecutive entries of a list lie in $F_D$, every swap on a chain from the real output of the first to the real input of the second lies above that real output, so it belongs to $H_D$, and the comparison holds in $H_D$.

(b) The filters of $H_D$ are the filters of $Q$ supported in $D$, with the same kinds of switches and the same minimal elements. Apply Lemma~\ref{o-lem:update}(a) on $p$ slots: $J(P'_D)=2^{p-|S\cap D|}E(D)/256=2^{p-8}V(D)$.

(c) The principal filter of a switch of $F_D$ is contained in $F_D$. Since $F_D$ is upward closed and the exceptional switches form a chain (Lemma~\ref{o-lem:real}(c)), those in $F_D$ form a final segment. A principal filter lies in $F_D$ if and only if it is supported in $D$.

(d) The last switch on $\sigma$ and on $\sigma'$ is $g$, and a filter containing a switch on one of these slots contains $g$.
\end{proof}

\begin{lemma}[lengths; proved by hand]\label{o-lem:visits}
Let a square skeleton on $p$ slots with $t$ switches satisfy (O1)--(O3) and the strict comparisons, and let $k=|X|$. Then
\[
 2t-k\le2p(p-1),\qquad t\ge2k-3,\qquad 3t\le4p(p-1)+3 .
\]
For $p=5,6,7,8$ the last bound gives $t\le27,41,57,75$. On eight slots the real history has $8+2t-k$ swaps, so a missing partnership forces $k\ge2t-111$, and in every case $k\ge2t-112$.
\end{lemma}

\begin{proof}
The $2p$ men exchange $2p$ women among themselves. Before the initial swaps every man holds one woman, and every real swap gives its two men two partners they have not held, since the real history is genuine. There are $p-[\text{idle entrance}]$ real initial swaps and $2t-\#\{\text{losses}\}-\#\{\text{transfers}\}$ real outputs, and $k$ is the number of idle entrances, losses and transfers. So $2p+2(p+2t-k)\le4p^2$, which is the first inequality.

At least $k-1$ switches produce omitted swaps, namely the losses and transfers, and by Lemma~\ref{o-lem:real}(c) they lie on the chain of exceptional switches. Between two of them that are consecutive on this chain there is a further switch. If they lie in one interval, the second is a transfer $e_{a+1}$ whose real input $Z_{a+1}$ is strictly above the real output $Y_a$ of the first, so $Z_{a+1}$ is produced by a switch strictly between $e_a$ and $e_{a+1}$ in $Q$, which is not exceptional. If they lie in different intervals, the repair of the earlier interval lies between them. These further switches are different for different consecutive pairs, so $t\ge(k-1)+(k-2)$. Eliminating $k$ gives the third inequality. The swaps are the $8-[\text{idle entrance}]$ real initial swaps and the real outputs, $8+2t-k$ in all; a missing partnership means at most $119$ swaps, and every genuine history on sixteen men has at most $120$.
\end{proof}

\subsubsection*{Frontiers and omitted swaps}

\begin{lemma}[covers of frontiers; see Jakub\'{\i}k, 1991]\label{o-lem:covers}
Let $A$ be a frontier of a genuine history. For a minimal event $x$ outside ${\dn}A$ put $N_A(x)=\{a\in A:a<x\}$.
\begin{enumerate}[label=(\alph*)]
\item $N_A(x)$ is nonempty and consists of the members of $A$ that share a man with $x$, and $x$ covers each of them.
\item For every inclusion-minimal set $S$ among the sets $N_A(x)$, put $T=\{x:N_A(x)=S\}$. Then $A'=(A\setminus S)\cup T$ is an upper cover of $A$ with ${\dn}A'={\dn}A\cup T$, and every upper cover of $A$ arises in this way.
\item If every frontier consists of seven or eight swaps, each cover has $(|S|,|T|)$ equal to $(2,2)$ (a \emph{switch}: each member of $T$ uses one man of each member of $S$), to $(2,1)$ from size eight to seven (a \emph{loss}: the member of $T$ uses one man of each member of $S$, and the two other men are outside $A'$), to $(1,2)$ from size seven to eight (a \emph{repair}: the two men outside $A$ are paired separately with the two men of the member of $S$), or to $(1,1)$ at size seven (a \emph{transfer}: one man outside $A$ is paired with one man of the member of $S$, and the other man of $S$ is outside $A'$).
\end{enumerate}
\end{lemma}

The description of the covers in (b) is due to Jakub\'{\i}k (1991); see also Dusart, Habib and Corneil (2016). We include a proof in the form used below.

\begin{proof}
(a) By maximality $x$ is comparable with a member of $A$, and $x\notin{\dn}A$ excludes $x<a$. If $a<y<x$ with $a\in A$, then $y\in{\dn}A$ by minimality of $x$, so $y\le a'$ for some $a'\in A$ and $a<a'$, which is impossible. So $x$ covers every member of $N_A(x)$, and covers of the event order share a man. Conversely a member of $A$ that shares a man with $x$ is comparable with $x$, hence below it.

(b) Let $S$ be any union of sets $N_A(x)$ and let $T$ consist of all minimal events outside ${\dn}A$ whose set $N_A(x)$ lies in $S$. Then $(A\setminus S)\cup T$ is an antichain: an event of $T$ is not below a member of $A$, and it is above only members of $S$. Every event of ${\dn}A$ lies below a member of $A\setminus S$ or of $T$, since every member of $S$ lies below an event of $T$. Every event outside ${\dn}A$ lies above a minimal event outside ${\dn}A$, which is in $T$ or above a member of $A\setminus S$. So $A'$ is a frontier and ${\dn}A'={\dn}A\cup T$. Now let $B>A$ be a frontier. Some minimal event $x$ outside ${\dn}A$ lies in ${\dn}B$, and every member of $A\setminus B$ lies strictly below an event of ${\dn}B\setminus{\dn}A$; so $N_A(x)\subseteq A\setminus B$, because a member of $A\cap B$ is maximal in ${\dn}B$. Choose an inclusion-minimal set $S$ among the sets $N_A(y)$ with $S\subseteq N_A(x)$. Each $y$ with $N_A(y)=S$ lies in ${\dn}B$: otherwise $y$ would lie above some $b\in B$ with $b\in{\dn}A$, hence $b\in A\cap B$ and $b\in N_A(y)\subseteq A\setminus B$. So the replacement for $S$ lies between $A$ and $B$. Taking $B$ to be an upper cover shows that every cover arises in this way; and the replacement for a minimal $S$ is a cover, because any frontier strictly between $A$ and it would contain in its ideal one, hence all, of the events $y$ with $N_A(y)=S$, by the same argument.

(c) Every member of $T$ shares a man with every member of $S$. The members of $S$ are disjoint swaps and a member of $T$ has two men, so $|S|\le2$; similarly $|T|\le2$. A member of $T$ is disjoint from the members of $A\setminus S$, since they lie in the antichain $A'$. If a member $t$ of $T$ used both men of a member $s$ of $S$, it would swap their partners back, a return; so in a switch and a loss every member of $T$ uses one man of each member of $S$, and if $|S|=1$ every member of $T$ uses one man of $s$ and one man outside $A$. At size eight there is no man outside $A$, which excludes $(1,1)$ and $(1,2)$ there, and size six is excluded, which leaves the four types.
\end{proof}

\begin{proposition}[frontiers after omission; proved by hand]\label{o-prop:width}
Let a square skeleton with omitted set $X$ satisfy (O1) and (O3), and let $P'$ be the restriction of $P$ to the real swaps. Then the frontiers of the real history are exactly the sets of real current swaps after the ideals of $Q$, and the least size of a frontier is $8-w$, where $w$ is the largest size of an antichain of $P$ contained in $X$.
\end{proposition}

\begin{proof}
Let $H$ be an ideal of $Q$, let $A$ be the set of current swaps after $H$, an antichain of $P$ by Lemma~\ref{o-lem:skel}(b), and let $A'$ be its set of real members, an antichain of $P'$. A real swap consumed in $H$ precedes the outputs of a maximal switch of $H$ above its consumer; these outputs are current, and one of them is real by (O1). A real swap produced outside $H$ follows the inputs of a minimal switch of $Q\setminus H$ below its producer; these inputs are current, and one of them is real. Since $P'$ is induced, $A'$ is a frontier of the real history. Conversely, by Lemma~\ref{o-lem:skel}(b) every frontier $B$ of the real history is contained in the set of current swaps after some ideal of $Q$, hence in a set $A'$ as above, and $B=A'$ by maximality. So the frontiers have the sizes $8-|A\cap X|$. Every antichain of $P$ contained in $X$ lies in some set $A$, again by Lemma~\ref{o-lem:skel}(b), which gives the least size.
\end{proof}

\subsubsection*{One omitted swap}

In this part the skeleton has exactly one omitted swap $x$. When they exist, $s$ is the switch producing $x$, $y$ its other output, $u$ the switch consuming $x$ and $z$ its other input. For a switch $q$ put
\[
 W(q)=256\sum_{\substack{F\text{ filter of }Q\\ q\in\min F}}(3/4)^{b(F)} ,
\]
the part of~\eqref{o-eq:square} that comes from the filters with $q$ among their minimal elements.

\begin{lemma}[ideals lost at one omitted swap; proved by hand]\label{o-lem:loss}
Let $P'=P\setminus\{x\}$ carry the order induced from $P$, and put $\Delta=J(P)-J(P')$. If $s$ exists then $\Delta\ge\frac23W(s)$, and if $u$ exists then $\Delta\ge\frac23W(u)$. If both exist and $y<z$, then there is a switch $v$ with $s<v<u$ in $Q$, and for every such $v$
\[
 \Delta\ge\tfrac23W(u)+\tfrac12W(v)\ge\min\{W(u),W(v)\}.
\]
\end{lemma}

\begin{proof}
Every ideal of $P'$ is the restriction of one or two ideals of $P$, and of two exactly when it contains all strict predecessors of $x$ and no successor of $x$. So $\Delta$ is the number of ideals of $P$ that omit $x$ and contain all its strict predecessors; adding $x$ maps them bijectively onto the ideals of $P$ in which $x$ is maximal. The second description shows that $\Delta$ does not change when the skeleton is reversed (it is started from the last current swaps and its switches are run backwards, which exchanges $s$ and $u$) and ideals are replaced by their complements; $W$ is unchanged as well, since it counts antichains of $Q$. Use the marking of the proof of Lemma~\ref{o-lem:skel}(c). If $u$ is a minimal unmarked switch, then $s$, which precedes $u$, is marked or absent, so $x$ is current and all its strict predecessors are in the ideal, and two of the three admissible choices for the inputs $x,z$ of $u$ omit $x$; this gives $\frac23W(u)$, and reversal gives the estimate for $s$. If $y<z$, then $z$ is not initial, and the switch $v$ producing $z$ satisfies $s<v<u$, by the chains in the proof of Lemma~\ref{o-lem:skel}(b), with $v\ne s$ because $z\ne y$. If some $v$ with $s<v<u$ is a minimal unmarked switch, then $s$ is marked and $u$ is unmarked but not minimal, so $x$ is current and unrestricted, and exactly half of the choices omit it; this gives $\frac12W(v)$. The two classes are disjoint, since $u$ is minimal unmarked in the first and not in the second.
\end{proof}

A \emph{convex block} is a convex subset of $Q$; its support is the set of slots it uses. If $P'$ is induced from $P$, a convex block $B$ can be run consecutively: the switches below a member of $B$ but outside $B$ form an ideal, which together with $B$ is again an ideal, and executing this ideal, then $B$, then the rest is a linear extension of $P'$, which keeps every partner sequence by the reordering step in the proof of Proposition~\ref{prop:real}.

\begin{lemma}[blocks on three slots; computer-assisted, \code{five\_windows.py}]\label{o-lem:five}
Let a skeleton with exactly one omitted swap $x$ satisfy (O3), and let $P'$ be induced from $P$. Then every convex block supported on $p$ slots has at most $p(p-1)$ switches, every convex block supported on three slots has at most five, and at most one convex block on three slots has five switches. After reversing the skeleton if necessary, this block ends at $s$ and its last two switches use the same two slots.
\end{lemma}

\begin{proof}
Run the block consecutively and read it from its entrance. Its $2p$ men exchange $2p$ women. In a real entrance slot both men have held both women of the slot; for an omitted entrance swap only the two current partnerships are known. Every real output gives two partnerships not held before. With at most one omission among the entrance and the block, $4p-2+4\ell\le4p^2$ for a block of $\ell$ switches, so $\ell\le p(p-1)$.

On three slots the program \code{five\_windows.py} starts from three entrance slots, all real or with one omitted entrance swap, marks the known partnerships, and tries at each step each of the three pairs of slots and both ways to pair their occupants across the slots; while no swap has been omitted it may also omit either output. An output is accepted exactly when both of its partnerships are new; partners and marks are updated, and the two outputs are put in the chosen slots in a fixed order, which loses nothing, since all later choices are tried. Forgetting other earlier partnerships only enlarges the enumeration. The numbers of sequences of switches by depth, by the switch producing the omission ($0$ for an omitted entrance swap), are as follows.
\begin{center}
\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
omission $\backslash$ depth&0&1&2&3&4&5\\
\midrule
none&1&6&30&48&72&0\\
$0$&1&6&30&80&72&16\\
$1$&0&12&48&144&192&0\\
$2$&0&0&60&96&96&0\\
$3$&0&0&0&192&192&0\\
$4$&0&0&0&0&144&0\\
$5$&0&0&0&0&0&48\\
\bottomrule
\end{tabular}
\end{center}
So a block on three slots has at most five switches. Writing $AB$ for a switch on the slots $A,B$, the program checks that the sixteen sequences of length five with an omitted entrance swap have the form $AB,AB,AC,AC,BD$ with $D\in\{A,C\}$ after naming the slots, the first switch consuming $x$, and that the forty-eight sequences in which the fifth switch produces the omission have the reversed form $BD,AC,AC,AB,AB$, the last switch being $s$. It also checks that in the first case each man of $x$ meets the entrance partner of the other man of $x$ during the block, and that in the second case each has met the current partner of the other by the end of the block. Between $s$ and $u$ neither man of $x$ changes partner, so a block of each kind would make a man of $x$ meet the same woman twice; the two kinds do not coexist.

Two blocks of the first kind both start at $u$, and the first switch determines the block: the second switch is the next use of both outputs of $u$; the third and fifth switches are the next uses of the two slots of the second switch, consecutive on each slot by convexity, and the third precedes the fifth in $Q$ because the third precedes the fourth and the fourth the fifth, so the earlier of the two uses is the third switch; and the fourth is the next use of both outputs of the third. Reversal, which reverses every partner sequence and so keeps (O3), gives the same for the second kind.
\end{proof}

\begin{proposition}[one omitted swap; computer-assisted, \code{squares.cpp}, \code{zero.cpp}, \code{windows.cpp}]\label{o-prop:one}
Let a genuine history on sixteen men be the real history of a square skeleton with exactly one omitted swap $x$. If $x$ is produced by a switch $s$ and consumed by a switch $u$, suppose that the real output of $s$ precedes strictly the real input of $u$. Then the history has at most $190{,}112$ ideals.
\end{proposition}

\begin{proof}
The real history satisfies (O1)--(O3) and the strict comparisons, since its only interval has at most a loss $s$ and a repair $u$. By Lemma~\ref{o-lem:real}(a) its order $P'$ is $P\setminus\{x\}$ with the induced order; so Lemmas~\ref{o-lem:loss} and~\ref{o-lem:five} apply, the restriction of ideals from $P$ to $P'$ is onto, and $J(P')\le J(P)$. The hypothesis $y<z$ is used only here: it makes the order induced. If $y$ and $z$ were incomparable, $P'$ could be strictly weaker than the restriction of $P$, and this argument would not apply. Let $t$ be the number of switches; $t\le56$ by Lemma~\ref{o-lem:five}. Reversing the skeleton keeps all hypotheses, since the real history read backwards is genuine and the comparison $y<z$ is symmetric.

\emph{Case 1: no convex block on three slots has five switches.} Then every convex block on $p$ slots has at most $p(p-1)$ switches and at most four on three slots, and the calculation of \code{squares.cpp} described below gives $J(P)\le187{,}432$ for $t\le55$ and $J(P)\le195{,}472$ for $t=56$, for every square skeleton with these capacities, genuine or not. For $t\le55$ we are done. Let $t=56$.

If $x$ is maximal in $P$, it is not an initial swap, since otherwise all $56$ switches would use seven slots, more than $7\cdot6$. If $s$ is not maximal in $Q$, choose a maximal switch $s^*$ above $s$ and an output $y^*$ of $s^*$. Every strict predecessor of $x$ precedes $y$ and hence $y^*$. Map an ideal of $P$ containing $y^*$ to itself if it contains $x$, and otherwise replace $y^*$ by $x$; since $y^*$ is maximal this gives an injection into the ideals containing $x$, so $J(P\setminus\{x\})\le J(P\setminus\{y^*\})$; this also holds with $s^*=s$, $y^*=x$. Put $s^*$ last and remove both its outputs; this leaves a skeleton with $55$ switches, with $J_0\le187{,}432$ ideals, of which $C_0$ contain both inputs of $s^*$. The two outputs of $s^*$ have the same strict predecessors, so $J(P)=J_0+3C_0$ and
\[
 J(P\setminus\{y^*\})=J_0+C_0=\frac{J(P)+2J_0}{3}\le\frac{195{,}472+2\cdot187{,}432}{3}=190{,}112 .
\]
If $x$ is minimal, reverse the skeleton. Otherwise $s$ and $u$ exist, and the real output of $s$ is $y$ and the real input of $u$ is $z$, so $y<z$. Lemma~\ref{o-lem:loss} gives $\Delta\ge\min\{W(u),W(v)\}$ for a switch $v$ between $s$ and $u$, and the calculation of \code{zero.cpp} described below gives $J(P)-W(q)\le190{,}112$ for every switch $q$ of a $56$-switch skeleton with these capacities. Taking for $q$ the one of $u,v$ with the smaller $W$ gives $J(P')=J(P)-\Delta\le190{,}112$.

\emph{Case 2: a convex block on three slots has five switches.} By Lemma~\ref{o-lem:five} it is unique, and after reversal it ends at $s$ and its last two switches use the same two slots. Lemma~\ref{o-lem:loss} gives $J(P')\le J(P)-\frac23W(s)$, and the calculation of \code{windows.cpp} described below gives $J(P)-\frac23W(s)\le190{,}112$ for every such skeleton with $t\le56$.
\end{proof}

\paragraph{The calculation of \code{squares.cpp}.} It bounds the right side of~\eqref{o-eq:square} for square skeletons on $p\le8$ slots whose convex blocks on $q$ slots have at most $q(q-1)$ switches, and at most four on three slots. It uses the layer calculation of the verification of Lemma~\ref{lem:weighted16} with the slots in place of the men and the switches, each on two slots, in place of the events; the layers are the height layers of $Q$, defined as in Section~\ref{sec:local}. The slots are grouped by their latest switch, with unused slots together, and every support of a filter is a union of groups. For every support $M$ of at most four slots that occurs, the key records the largest number $c(M)$ of switches in a filter with support $M$, and for $|M|\le3$ also the number $a(M)$ of such filters, with $(a,c)(\varnothing)=(1,0)$; for $|M|=4$ it records only that such a filter exists. The rows are updated as in~\eqref{eq:aup} and~\eqref{eq:cup}, counting switches instead of men. A layer is rejected if a row exceeds the capacity of its support, or if $c(M)$ plus the number of switches of the layer contained in $M$ exceeds it; the filter can be put last and these switches first, which gives a convex block on $M$. The program stores upper bounds for $E(D)=256\sum_{\operatorname{supp}F\subseteq D}(3/4)^{b(F)}$, which on at most three slots equals $256+192\bigl(\sum_{M\subseteq D}a(M)-1\bigr)$, because any two switches on three slots share a slot and a nonempty filter has one minimal element. For a layer $L$ and a union $D$ of groups after it,
\begin{equation}\label{o-eq:squpdate}
 E'(D)=\sum_{R\subseteq L_D}(3/4)^{|R|}\,E\Bigl(D\setminus\bigcup R\Bigr),
\end{equation}
which is Lemma~\ref{o-lem:update}(d) for ordinary switches: the switches of $L$ meeting the support of an old filter are forced and not minimal, and the other selected switches, those of $R$, are minimal. Coordinatewise maxima are taken at a common key and length. A proper domain is reduced to whole groups and, from four slots on, bounded by the tables for fewer slots, as in the paragraph on smaller orders of that verification: the union of all filters supported in the domain is either missing a group, and then the group can be deleted, or it is a skeleton on fewer slots with the same groups and rows whose filters have the same minimal elements. Where a final bound is too large, the skeletons are subdivided by the preceding key and layer, and~\eqref{o-eq:squpdate} is applied along the fixed suffix, taking minima with the stored bounds, as in the paragraph on refinement of that verification. For a term of~\eqref{o-eq:squpdate} with $h$ removed switches at most $8-2h$ slots remain and at most $4-h$ switches can be minimal, so the scaled value is divisible by $4^h$; the program checks this before dividing. Stored coordinates are checked to be below $10^6$ on at least four slots and below $13\cdot10^6$ on fewer, every update adds at most sixteen terms with coefficients at most one, and signed 32-bit arithmetic suffices. The largest bound through $53$ switches is $186{,}481$; at $54$, $55$ and $56$ switches the bounds $190{,}840$, $192{,}724$ and $198{,}388$ are refined to $187{,}432$, $187{,}432$ and $195{,}472$ with $4{,}155$ subdivisions, none deeper than eight layers.

\paragraph{The calculation of \code{zero.cpp}.} Giving one switch $q$ the weight $0$ instead of $3/4$, that is, dropping the filters with $q$ among their minimal elements, turns~\eqref{o-eq:square} into $J(P)-W(q)$. The program uses the stored bounds of \code{squares.cpp} on unions of groups. It starts at a final key with the expression $256\,E(U)$ and a flag saying that the zero weight has not been placed, and works backwards with expressions $C_0+\sum_Dc_DE(D)$ with nonnegative coefficients. If the stored bounds give at most $256\cdot190{,}112$, the branch ends. Otherwise every predecessor key and layer reaching the current key is tried; if the zero weight has not been placed, it is placed on one switch of that layer or left for an earlier layer. Substituting~\eqref{o-eq:squpdate}, and dropping for a placed weight the terms in which the marked switch is in $R$, gives the expression one layer earlier, since $R$ consists of the minimal switches of the layer in the filter. Old domains are projected to unions of whole groups, and on fewer than four slots the exact value of the prefix without a mark is put into the constant, which can only raise the bound if the mark is still to come. A factor $4^{-h}$ removes $2h$ slots, so the initial factor $256$ makes all coefficients integers, and the program checks divisibility. At the empty word a branch is discarded only if it still needs the mark or exceeds the bound. Branches with equal length, key, flag and coefficient vector are compared exactly, and only the largest constant is continued; since the length decreases, earlier occurrences are already settled. Every expression is at most the weight without a mark of one switch word on scale $256^2$; the switch order has width at most four, so with four chains of lengths $l_1,\ldots,l_4$ this is at most $256^2\prod_i(1+3l_i/4)\le256^2(1+3\cdot56/16)^4=1{,}146{,}228{,}736<2^{31}$, and since $E(D)\ge256$ the sum of the coefficients is at most $4{,}477{,}456$; all products fit signed 64-bit arithmetic. At $56$ switches the program makes $21{,}809{,}354$ comparisons and $6{,}630$ subdivisions, none deeper than fifteen layers.

\paragraph{The calculation of \code{windows.cpp}.} Give $s$ the weight $1/4$ and all other switches the weight $3/4$ in~\eqref{o-eq:square}; the result on scale $256$ is $J(P)-\frac23W(s)$. The program changes the calculation of \code{squares.cpp} as follows. Five switches are allowed on three slots. A bit records whether the exceptional switch $s$ has occurred, and the reduced factor is used in~\eqref{o-eq:squpdate} exactly when $s\in R$. The unweighted rows are kept as before, and on fewer than four slots the value without the reduced weight is kept as an upper bound. To locate $s$, write the block of Lemma~\ref{o-lem:five} as $BD,AC,AC,AB,AB$. The last four switches have consecutive heights, the first $AC$ follows $BD$, the second $AC$ repeats it, the fourth switch takes its $A$ input from the third and its $B$ input from the first, and the fifth repeats the fourth. By convexity, in the prefix through the layer of the third switch the first three switches form a filter on $A,B,C$ with exactly three switches, the last two form a filter on $A,C$ with exactly two, and $B$ is not in the layer of the third switch. So the program may nominate a switch of a layer as the fourth switch if it uses one slot of an intact pair whose two slots carry a filter of two switches and one older slot, with a filter of three switches on the three slots; a temporary state remembers the nominated pair, which must be repeated in the very next layer, and this repeat receives the reduced weight and sets the bit. There is also a mandatory test: if an old filter on three slots has four switches and a switch of the layer lies on these slots, the two together give a block of five, so the mark must be at this switch, and two such tests on different supports reject the layer. A nomination is made only before the bit is set, and the mark is used once. For a domain on fewer slots the same comparisons are used, and the table with the mark takes the maximum with the table without it, since a smaller word may lose the block. The backward comparison uses the same substitutions, with coefficients $3^h$ or, when the marked switch is among the removed ones, $3^{h-1}$, over $4^h$; divisibility and the arithmetic bounds are as before. The largest value with the mark is $180{,}389$ through $54$ switches, and $185{,}096$ and $189{,}821$ at $55$ and $56$; no backward subdivision is needed.

\subsubsection*{The calculation for two or more omitted swaps}

In this part a \emph{history of the class} on $p\le8$ slots is the real history of a square skeleton on $p$ slots satisfying (O1)--(O3) and the strict comparisons; an idle entrance is allowed. By Lemma~\ref{o-lem:restrict} the histories $H_D$ belong to the class. We use the height layers of $Q$: the height of a switch is one more than the largest height of its immediate predecessors (zero for none), the switches of one height form a \emph{layer}, they use disjoint pairs of slots, and every switch above height one uses a slot of the preceding layer; the slots of the latest layer are \emph{active} (at the start all slots are). For a prefix of complete layers the \emph{key} consists of the following data.
\begin{enumerate}[label=(\roman*)]
\item The partition of the slots into the intact pairs of the latest layer, the older intact pairs and the single slots.
\item The idle slot, if any; $S$ is the set containing it.
\item The support $C$ of the principal filter of the last exceptional switch, recorded if $|C|\le3$; otherwise, or if there is no exceptional switch, $C=\varnothing$ is recorded.
\item For every set $M$ of at most four slots the number $c(M)$ of switches whose principal filter has support exactly $M$.
\item A flag for every intact pair of the latest layer, described below.
\end{enumerate}
For a set $D$ of at most four slots, $w(D)=\sum_{M\subseteq D}c(M)$ is the number of switches of $F_D$. By Lemma~\ref{o-lem:restrict}(c), the data (ii)--(iv) of $H_D$ are $S\cap D$, $C$ if $C\subseteq D$ and $\varnothing$ otherwise, and the numbers $c(M)$ for $M\subseteq D$; when $C$ is not recorded because $|C|\ge4$, the history $H_D$ also records $\varnothing$. The \emph{value signature} of $D$ consists of $|S\cap D|$, $|C\cap D|$ if $C\subseteq D$ (else $0$), and the multiset of the quadruples $(|M|,c(M),|M\cap C|,|M\cap S|)$ over the sets $M\subseteq D$ with $c(M)>0$. The \emph{action signature} of $D$ and a pair $A\subseteq D$ adds $|A\cap S|$, $|A\cap C|$ and the number $|M\cap A|$ to each quadruple. Tables are indexed by 64-bit sums of hash values of the entries; equal signatures have equal sums, and a collision can only merge signatures, which enlarges a stored bound or a stored set of roles.

\paragraph{Histories on at most four slots.} For $p=2,3,4$ the program \code{flexend.cpp} enumerates the histories of the class directly. A state gives, for each man of the $p$ slots, his current partner and the set of women he has held; women are named by their places at the entrance, both men of a real entrance slot have held both women of the slot, and the men of an omitted entrance swap have held only their current partners. At each step the program tries every pair of slots and both ways to pair their occupants across the slots. If neither slot is idle, it tries an ordinary switch, with both outputs real, and, if there is no idle slot, a loss with either output real; if one slot is idle, it tries a repair, with both outputs real, and a transfer with either output real. A real output is accepted only if both of its partnerships are new. The program keeps the \emph{live set}: after a loss or a transfer it is the slot of the real output, after a repair the two slots of the repair, and every later ordinary switch that meets it adds both its slots. A loss after an exceptional switch must meet the live set, and a transfer or repair after an exceptional switch must use a slot of the live set and requires the live set to have at least two slots. These tests are necessary: the loss after a repair $u_x$ is the switch producing the next omitted swap $x'$, and $x<x'$ gives $u_x<s_{x'}$ in $Q$; and the real input of a transfer or repair is strictly above the real output $Y$ of the preceding entry exactly when it lies in a slot of the live set and $Y$ has been consumed, which adds a second slot. The first exceptional switch has no test, as an idle entrance allows. For every prefix the program computes the data (ii)--(iv), with $C$ the live set together with the idle slot, and the exact values $E(D)$ by Lemma~\ref{o-lem:update}(b) on scale $256$. It stores the largest $V(U)$ under the value signature of the set of all $p$ slots, and under every action signature the set of roles (ordinary, loss, repair, transfer) of the switches appended to prefixes with that signature. The program checks that $3t\le4p(p-1)+3$ at every prefix (Lemma~\ref{o-lem:visits}) and that every multiplicity is below $16$. The values are exact integers: by Lemma~\ref{o-lem:restrict}(b) $E(D)$ is divisible by $2^{8-|D|}\ge16$, so the divisions in Lemma~\ref{o-lem:update}(b) are exact. The numbers are as follows.
\begin{center}
\small
\begin{tabular}{@{}rrrr@{}}
\toprule
$p$ & prefixes & value signatures & action signatures\\
\midrule
2 & 26 & 8 & 4\\
3 & 3{,}122 & 43 & 47\\
4 & 44{,}550{,}650 & 571 & 1{,}193\\
\bottomrule
\end{tabular}
\end{center}
On three slots, $176$ prefixes of length five end with two switches on the same pair of slots, and the program checks that in each of them the last switch is a loss.

\paragraph{Generating layers.} For $5\le p\le8$ slots the program starts from two roots, without and with an idle entrance, with all slots single and all values $E(D)=256$; the root without idle slot has $V(U)=256$ for $k=0$, the other $V(U)=128$ for $k=1$. A layer is a set of switches on disjoint pairs of slots, each meeting the active slots. The two slots of an intact pair are interchangeable for all data except the idle mark (Lemma~\ref{o-lem:restrict}(d)); so a layer that uses one slot of an intact pair uses the first one, and if the idle slot is in that pair the idle mark is moved to the other slot, and the omitted output of a loss or transfer is put in the first slot of its pair. The pairs of a layer are generated in a canonical order of their groups. At most one switch of a layer is exceptional, since the exceptional switches form a chain (Lemma~\ref{o-lem:real}(c)) and the switches of a layer are incomparable. If there is no idle slot, the exceptional switch may be a loss on any pair of the layer that meets $C$ when $C$ is recorded. If the idle slot lies in an intact pair, the layer does not use both slots of that pair and contains no repair or transfer, since the sibling of the idle slot has to move first by the strict comparison. If the idle slot is single, the exceptional switch may be a repair or a transfer on a pair containing it whose other slot lies in $C$ when $C$ is recorded; this is the test of the live set, since $C$ without the idle slot is the live set. An ordinary switch never uses the idle slot.

\paragraph{Flags.} Before a layer, call a set $D=\{a,b,c\}$ of three slots \emph{eligible} if $w(D)\ge3$, the active slots of $D$ are exactly $a$ and $c$, and $w(\{a,c\})=2$. A switch of the layer on $\{a,b\}$ or on $\{b,c\}$ for an eligible $D$ receives a flag on its pair. If the next layer contains a switch on the same two slots, that switch must be the exceptional switch of its layer and a loss. Indeed $F_D$ is a chain, since any two switches on three slots share a slot; its last three switches form a filter, which can be executed last before the layer. The flagged switch and its repetition can then be executed next, and the other switches of the two layers afterwards, since they avoid the two slots of the flagged pair. These five switches form a convex block on $D$, and the corresponding history of the class on three slots has length five and ends with two switches on the same pair, so its last switch is a loss by the enumeration on three slots. The eligibility conditions only reduce the number of flags. The flag is stored for the pair of slots of the flagged switch, which after the layer is an intact pair of the latest layer; exchanging the two slots of this pair does not change it.

\paragraph{Tests.} A key is continued only if every set $D$ of at most four slots with $w(D)>0$ has its value signature in the table for $|D|$ slots. For every set $D$ of at most four slots with $w(D)\ge2$ and every pair $A\subseteq D$ meeting the active slots, the roles allowed for a switch on $A$ are those recorded under the action signature of $D$ and $A$; the test is omitted when $A$ meets an intact pair containing the idle slot, because of the exchange just described. Indeed $F_D$ can be executed last and the switch on $A$ first in the next layer, which gives a history of the class on $|D|$ slots. A pair for which the ordinary role is not allowed must carry the exceptional switch of the layer. After the layer, every support $M$ with $c(M)>0$ must have its value signature in the table for $|M|$ slots, since $H_M$ belongs to the class.

\paragraph{Updating the data.} A support $M$ that meets a pair of the layer grows by that pair, and every switch of the layer adds one copy of its pair; supports with more than four slots are dropped, which is safe because supports never shrink. At an exceptional switch $C$ becomes its pair; otherwise $C$ grows by every pair of the layer meeting it and is dropped when it has more than three slots. The idle slot becomes the slot of the omitted output of a loss or a transfer, and disappears at a repair. The slots are then relabeled within groups by integer scores of the data, and two arrivals are merged only if their complete labeled keys are equal. Ties of the scores can only produce extra keys.

\paragraph{Coordinates.} For each key and each number $t$ of switches the program stores upper bounds for $E(D)$ for every proper set $D$ that is a union of whole groups, and upper bounds for $V(U)$ separately for $k=0,\ldots,14$ and for $k\ge15$. Appending a layer applies Lemma~\ref{o-lem:update}(d), each old domain being replaced by the union of the whole old groups inside it, which does not change $E$ by Lemma~\ref{o-lem:restrict}(d). For the full set the old full value is set to $0$, the sum is divided by $2^{|S'|}$, and the increment is added to each old full value, in the column $k+1$ at a loss or a transfer and in the column $k$ otherwise (Lemma~\ref{o-lem:update}(c)). Results are rounded down, which keeps upper bounds because the true values are integers (Lemma~\ref{o-lem:restrict}(b)). The coefficients are exact integers on scale $256$: a layer has at most four switches, the factor $256(3/4)^h$ for $h$ removed switches is multiplied by $2$ or $1/2$ for a kept loss or repair, which leaves at most three switches to remove, and by $2/3$ for a removed loss or transfer, which needs $h\ge1$. Coordinatewise maxima are taken at equal keys and lengths.

\paragraph{Smaller domains.} After each layer every stored $E(D)$ is replaced by the minimum of itself and $2^{|S\cap D|}T_{|D|}(D)$, where $T_q(D)$ is the value stored under the value signature of $D$ in the table for $q$ slots, and $0$ if that signature does not occur. For $q\le4$ this is the table of the direct enumeration. For $5\le q\le7$ it is the largest $V(U)$ under that signature over all keys of the calculation on $q$ slots, all lengths $t\le\lfloor(4q(q-1)+3)/3\rfloor$ and all columns $k\ge2t-2q(q-1)$ (Lemma~\ref{o-lem:visits}); these tables are formed in increasing order of $q$, and they use the flags of their own layers. By Lemma~\ref{o-lem:restrict}(b), $E(D)=2^{|S\cap D|}$ times the value $V$ of $H_D$ on all its slots, and $H_D$ is a history of the class on $|D|$ slots whose value signature is that of $D$, so the minimum is still an upper bound. By induction on the number of slots and on the number of layers, every prefix of complete layers of a history of the class reaches a key whose stored bounds are at least its values $E(D)$ for the proper unions of groups $D$ and its value $V(U)$ in its column $k$ (column $15$ if $k\ge15$): each step uses only necessary tests and monotone operations with nonnegative coefficients.

\paragraph{Arithmetic.} The program checks that all values in the tables for five to seven slots are at most $150{,}000$ and that every computed coordinate lies between $0$ and $4{,}200{,}000$ before it is stored as an unsigned 32-bit integer; sums of products are formed in unsigned 64-bit integers with the common denominator $256$. The largest full values before the length requirement are $12{,}640$, $35{,}344$ and $78{,}736$ on five, six and seven slots, and $263{,}632$ on eight.

\paragraph{Results.} On eight slots the calculation stores $233{,}192$ keys and $11{,}785{,}225$ arcs and runs through all lengths $t\le75$. For each $t$ let $\kappa(t)=\max(2,2t-111)$ for a missing partnership (Lemma~\ref{o-lem:visits}) and $\kappa(t)=\max(2,2t-112)$ otherwise. The program checks that no key exceeds $190{,}112$ in a column $k\ge\max(2,2t-111)$, so no refinement is needed. The largest values in the columns $k\ge\kappa(t)$, and in the columns $k\ge\max(3,\kappa(t))$, are as follows.
\begin{center}
\small
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
$t$ & 0--53 & 54 & 55 & 56 & 57 & 58 & 59--75\\
\midrule
$k\ge2$, missing partnership & 171{,}372 & 175{,}776 & 181{,}020 & 187{,}452 & 187{,}849 & 173{,}436 & 177{,}196\\
$k\ge2$, all & 171{,}372 & 175{,}776 & 181{,}020 & 187{,}452 & 193{,}212 & 183{,}089 & 177{,}196\\
$k\ge3$, missing partnership & 166{,}009 & 170{,}029 & 175{,}657 & 182{,}089 & 187{,}849 & 173{,}436 & 177{,}196\\
$k\ge3$, all & 166{,}009 & 170{,}029 & 175{,}657 & 182{,}089 & 187{,}849 & 183{,}089 & 177{,}196\\
\bottomrule
\end{tabular}
\end{center}
The column $k=0$ has the value $195{,}472$ at $t=56$ and at most $187{,}432$ for $t\le55$. The script \code{scan\_transfer.py} reads the output \code{flexend.out} of \code{flexend.cpp}. It checks that every table for five to eight slots covers exactly the lengths $0,\ldots,\lfloor(4p(p-1)+3)/3\rfloor$, that the reported maximum of each line is the maximum of its columns $k\ge\max(2t-2p(p-1),0)$ (on eight slots $k\ge\max(2,2t-111)$), that no key needed refinement and that the entries for five to seven slots are at most $150{,}000$; it computes the rows above and the bounds of Table~\ref{o-tab:flex} for $k=2$ (column $2$ at the lengths with $2t-2\le111$, respectively $112$), for $k=3$ (column $3$ with $2t-3\le111$, respectively $112$) and for $k\ge4$ (the columns $k\ge\max(4,2t-111)$, respectively $\max(4,2t-112)$), and asserts their values.

The program \code{audit\_flex.cpp} recomputes the local tables and, for every prefix on four slots of the direct enumeration, recomputes the support of the principal filter of every switch from the list of switches and compares the multiplicities and the support $C$ with the stored ones. On every set of two or three slots it computes $E$ separately by the recurrence along a chain, since a nonempty filter on at most three slots is a chain, compares it with the stored value, and checks that the signature of the restriction occurs in the value table with at least the restricted value $V$. For every next switch it checks that its role is recorded under the action signature of every set of two or three slots containing it. It also checks that a pair whose previous use followed a filter of at least three switches on three slots containing it is used again, immediately or after switches on the disjoint pair, only as a loss. It recomputes $44{,}550{,}650$ prefixes, $445{,}506{,}500$ restrictions and $133{,}651{,}944$ proposed switches, and $55{,}248$ forced losses, $20{,}448$ of them with other switches in between.

\begin{table}[ht]
\centering\small
\caption{Upper bounds on the number of ideals in the class of Theorem~\ref{thm:flexend}, by the number $k$ of omitted swaps.}\label{o-tab:flex}
\begin{tabular}{@{}lrr@{}}
\toprule
$k$ & all histories & missing partnership\\
\midrule
0 & 195{,}472 & 187{,}432\\
1 & 190{,}112 & 190{,}112\\
2 & 193{,}212 & 187{,}452\\
3 & 187{,}849 & 187{,}849\\
$\ge4$ & 183{,}089 & 177{,}533\\
\bottomrule
\end{tabular}
\end{table}

\subsubsection*{Proofs of Theorem~\ref{thm:flexend} and Corollary~\ref{cor:flexend}}

\begin{proof}[Proof of Theorem~\ref{thm:flexend}]
Let the skeleton have $t$ switches. By Lemma~\ref{o-lem:real} the real history has the order induced from $P$ and its number of ideals is $V(U)$; by Lemma~\ref{o-lem:visits}, $t\le75$, and $k\ge2t-111$ if a partnership is missing, $k\ge2t-112$ in any case. For $k=0$ the column $k=0$ of \code{flexend.cpp} gives at most $195{,}472$, at $t=56$, and at most $187{,}432$ for $t\le55$; a missing partnership forces $8+2t\le119$, that is $t\le55$. For $k=1$ Proposition~\ref{o-prop:one} gives $190{,}112$. For $k=2$ a missing partnership forces $t\le56$, and the column $k=2$ gives at most $187{,}452$; in general $t\le57$ and the bound is $193{,}212$. For $k=3$ the column $k=3$ through $t=57$ gives $187{,}849$ in both cases. For $k\ge4$ the columns $k\ge\max(4,2t-111)$ give $177{,}533$, and the columns $k\ge\max(4,2t-112)$ give $183{,}089$; these are the values computed by \code{scan\_transfer.py}, and they give Table~\ref{o-tab:flex}. With a missing partnership every row except $k=1$ is below $190{,}112$. The XOR history is a square skeleton (the paragraph after Lemma~\ref{o-lem:skel}). Its last swap is an output of a maximal switch, so omitting it leaves one interval with a loss and an idle exit, $k=1$, and no comparison is required. The real history is the one of Proposition~\ref{prop:witness}, with $I_{16}-D_{16}=190{,}112$ ideals.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:flexend}]
Take a saturated chain $A_0<\cdots<A_N$ with the strict comparisons. By Lemma~\ref{o-lem:covers}(b) the sets $T$ of its steps, appended one after the other to $A_0$, give a linear extension of the event order, so the history performed in this order has the same partner sequences. Build a skeleton: the slots hold the members of the current frontier, and at a frontier of size seven one slot holds a formal swap on the two men outside it. If $A_0$ has size seven, the formal swap on its two outside men is an initial swap. By Lemma~\ref{o-lem:covers}(c), a switch step replaces two slots by two swaps as in a switch of a skeleton; at a loss with inputs $\{a,a'\},\{b,b'\}$ and real output $\{a,b\}$ the second output is the formal swap $\{a',b'\}$; at a transfer with formal input $\{u,v\}$, real input $\{c,d\}$ and real output $\{u,c\}$ the second output is the formal swap $\{v,d\}$; at a repair the formal swap and the real input are the two inputs. In each case every output uses one man of each input. So the steps are switches of a square skeleton whose omitted set $X$ is the set of formal swaps and whose real history is the given history. Condition (O1) holds because only one formal swap is current at a time, and (O3) holds by assumption. The intervals of the skeleton are the intervals of the chain, with the same lists, and the strict comparisons hold. By Lemma~\ref{o-lem:real}(a) the order of the history is induced from $P$, so by Proposition~\ref{o-prop:width} its least frontier size is $8-w$, where $w$ is the largest size of an antichain of $P$ inside $X$. Every frontier has at least seven swaps, so $w\le1$ and $X$ is a chain, which is (O2). Theorem~\ref{thm:flexend} applies, with $k=|X|$ equal to the number of intervals plus the number of transfers.
\end{proof}

\subsubsection*{Weak comparisons}

\begin{lemma}[equalities; proved by hand]\label{o-lem:equal}
Let a square skeleton satisfy (O1) and (O3), and let the weak comparisons hold. An equality between the real output of an entry and the real input of the next entry of a list can occur only when both entries are transfers. A maximal sequence of consecutive transfers of a list in which each real input equals the preceding real output, a \emph{run}, acts on one pair of slots, no other switch uses these slots between the first and the last transfer of the run, and the run is a convex chain of $Q$ in which each transfer covers the preceding one.
\end{lemma}

\begin{proof}
Let a loss have inputs $\{a,a'\},\{b,b'\}$ and real output $\{a,b\}$, where before these two swaps $a,a',b,b'$ held $\alpha,\alpha',\beta,\beta'$. Then each of $a,a'$ has held $\alpha$ and $\alpha'$, each of $b,b'$ has held $\beta$ and $\beta'$, and after the loss $a,b,a',b'$ hold $\beta',\alpha',\alpha,\beta$. If the next entry has real input $\{a,b\}$ itself, it pairs $a'$ or $b'$ with $a$ or $b$. Pairing $a'$ with $a$ gives $a$ the woman $\alpha$ again, and pairing $a'$ with $b$ gives $a'$ the woman $\alpha'$ again; the cases of $b'$ are symmetric. This excludes a repair and a transfer after a loss. Reversing the skeleton exchanges losses and repairs and keeps transfers, real inputs becoming real outputs; so a transfer cannot be followed by a repair with equality either. In a run, the real input of each transfer is the real output of the preceding one and its omitted input is the omitted output of the preceding one, so both use the same two slots, and no other switch uses them in between. Each transfer of the run is then the next switch on both slots after the preceding one, so it covers it in $Q$, and nothing lies between them.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:runs}]
Lemmas~\ref{o-lem:real} and~\ref{o-lem:restrict} hold with weak comparisons, so the order is induced and the counts of Lemma~\ref{o-lem:update} apply. If no comparison is an equality, Theorem~\ref{thm:flexend} gives $190{,}112$; so it suffices to prove $187{,}561$ when some comparison is an equality. By Lemma~\ref{o-lem:equal} the equalities lie in runs of transfers. A run of $r$ transfers on the pair $A$ changes the values by
\[
 E'(D)=E(D)+\tfrac r2E(D\setminus A),\qquad V'(D)=V(D)+\tfrac r4V(D\setminus A)\qquad(A\subseteq D),
\]
and $E'(D)=E(D\setminus A)$ if $A\not\subseteq D$, by Lemma~\ref{o-lem:update}(b),(c) applied $r$ times, since $E(D\setminus A)$ is not changed by the transfers. So a run can be treated as one operation of multiplicity $r$ in the layer calculation. All its transfers have the same principal support, so the support records keep one copy of $A$ for a run, and for every set $D$ of slots the union $F_D$ of the filters supported in $D$ (Lemma~\ref{o-lem:restrict}) contains the whole run or none of it. Between consecutive operations of a list, after this compression, all comparisons are strict.

\emph{Lengths.} Let $t$ count the operations, a run counting once, and $k'$ the idle entrance if any, the losses and the runs. The number of real swaps is $m=p+2t-k'+\sum_{\text{runs}}(r-1)$. The argument of Lemma~\ref{o-lem:visits} gives $t\ge2k'-3$, and the count of partnerships gives $2p+2m\le4p^2$, that is $m\le p(2p-1)$; hence $3t\le4p(p-1)+3$. On eight slots a missing partnership means $m\le119$.

\emph{Histories on at most four slots.} The program \code{runs.cpp} changes the direct enumeration of \code{flexend.cpp} as follows. A proposed transfer may be followed by further transfers on the same pair, each tried with all four choices of one man per slot and tested for new partnerships, the comparison test applying only to the first one; a run of $r$ transfers is recorded as one operation of role $r$, so there are seven roles (ordinary, loss, repair and runs of length $1$ to $4$), and after the run the live set is the slot of its last real output. The program checks that no run has a fifth transfer, from any prefix on two to four slots; four transfers occur, for example from the identity on two slots with men $0,1$ idle, the swap $(2,3)$ followed by the transfers $(2,0),(0,1),(0,3),(3,2)$. Multiplicities are checked to be below $32$, and $3t\le4p(p-1)+3$ is checked at every prefix. The numbers are as follows, the length counting each run once.
\begin{center}
\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$p$ & prefixes & largest length & value signatures & action signatures\\
\midrule
2 & 50 & 2 & 8 & 4\\
3 & 8{,}066 & 6 & 43 & 49\\
4 & 75{,}321{,}170 & 13 & 599 & 1{,}271\\
\bottomrule
\end{tabular}
\end{center}
On three slots $240$ prefixes of length five end with two operations on the same pair, and in each of them the last one is a loss, so the flags apply as before.

\emph{Larger numbers of slots.} The layers, data, tests and smaller domains are those of \code{flexend.cpp}, and a potential transfer is tried with every run length from $1$ to $4$. No run has a fifth transfer, on any number of slots: by Lemma~\ref{o-lem:equal} a run moves only the four men of its two slots, among the four women they hold when it starts, and each of its transfers must give two of these men new partners. When the run starts, each man of the live slot has held both women of that slot (its current swap is real), and each idle man holds his partner; further meetings among these sixteen pairs, made earlier in the history, only exclude transfers. The direct enumeration of \code{runs.cpp} on two slots starts from an idle entrance with exactly these meetings (the identity, men $0,1$ idle, and the swap $(2,3)$), tries all four choices of one man per slot at every step, with no comparison test (an idle entrance needs none), and finds no fifth transfer; so it covers the runs on any number of slots. A layer still contains at most one exceptional operation. The bounds are indexed by the number $m$ of real swaps instead of $t$, starting at $p$ or $p-1$ according to the entrance and advancing by two for an ordinary switch or a repair, by one for a loss and by $r$ for a run. Two full values are stored, according to whether a run with $r\ge2$ has occurred; proper coordinates are shared. The tables for five to seven slots take the maximum over both columns and all $m\le p(2p-1)$; their largest values are $9{,}280$, $25{,}888$ and $56{,}416$. The coefficients are exact: a removed run has the factor $256(3/4)^h\cdot\frac{2r}{3}$ with $h\ge1$. The range checks are those of \code{flexend.cpp}.

\emph{Results.} On eight slots the calculation stores $247{,}916$ keys and $14{,}012{,}491$ arcs and stops at $m=119$. The largest values in the column with a run of length at least two are $174{,}667$ for $m\le115$, and $175{,}769$, $179{,}521$, $182{,}201$ and $187{,}561$ at $m=116,117,118,119$. This proves the bound $187{,}561$. The other column reaches $192{,}812$ at $m=119$; that case has only strict comparisons and is covered by Theorem~\ref{thm:flexend}. The program \code{run\_audit.cpp} recomputes the direct enumeration and checks, for every run, that the combined update equals the $r$ updates of single transfers; it also performs the checks of \code{audit\_flex.cpp}, with $75{,}321{,}170$ prefixes, $753{,}211{,}700$ restrictions, $225{,}963{,}504$ proposed operations and $76{,}944$ forced losses, $27{,}360$ of them with other switches in between.

For the class of Corollary~\ref{cor:flexend} with weak comparisons, the proof of that corollary applies without change, since it uses the comparisons only through Lemma~\ref{o-lem:real}.
\end{proof}

\subsection{A deficit in every maximal antichain}\label{sec:deficits}
This subsection proves Proposition~\ref{prop:deficits}. All histories in it consist of swaps, men and women are numbered from $0$, and every history starts from the identity matching. A history is given by its \emph{word}, the sequence of its swaps; $ij$ denotes a swap of the partners of men $i$ and $j$. Its order is the order generated by the chronologies of the men (Section~\ref{sec:history}). The XOR history of size $m$ is denoted $X_m$ and $F_m$ is the function of Lemma~\ref{lem:bridge}; the \emph{reversal} of a word is the word read backwards. In this subsection $A,B,C,D$ denote men and $S,T,U_j,V_j$ sets of men or indices, as defined below; $y_m$ is the number of ideals of $Y_m$.

\subsubsection*{Slots, switches and transfers}
Let a history on $n$ men start with $r$ disjoint swaps. Give these swaps $r$ \emph{slot labels} and give the $n-2r$ men outside them \emph{singleton labels}; at each time every slot label carries one swap, its \emph{current swap}, and every singleton label carries one man. A \emph{switch} takes two slot labels with current swaps $\{a,a'\}$ and $\{b,b'\}$ and adds the two swaps $\{a,b\}$ and $\{a',b'\}$ (or $\{a,b'\}$ and $\{a',b\}$), which become the current swaps of the two labels. A \emph{transfer} takes a slot label with current swap $\{a,a'\}$ and a singleton label carrying the man $c$ and adds the swap $\{a,c\}$, which becomes the current swap of the slot label, while the singleton label now carries $a'$. The swaps a step consumes are its \emph{inputs} and those it adds its \emph{outputs}. We say that the history is \emph{built from switches and transfers} if its word, after the $r$ initial swaps, is the sequence of outputs of a sequence of such steps (the two outputs of a switch need not be adjacent in the word, but both follow both inputs). Every swap then lies on exactly one \emph{slot chain}, the sequence of current swaps of one slot label.

\begin{lemma}[proved by hand]\label{c2-lem:frontier}
Let a genuine history built from switches and transfers start with $r$ disjoint swaps, and suppose that for every three successive transfers on any singleton label, the input of the first strictly precedes the output of the third. Then every maximal antichain of its order has exactly $r$ swaps.
\end{lemma}
\begin{proof}
For an event $x$, every event strictly above $x$ lies at or above an \emph{immediate successor} of $x$, the next event of one of its men, and every event strictly below $x$ lies at or below an \emph{immediate predecessor}, the previous event of one of its men; comparable events occur in the order of time.

\emph{Step 1.} Let $x,y$ be consecutive swaps on a slot chain, $y$ an output of the step $g$ that has $x$ as an input. We show:
\begin{equation}\label{c2-eq:transmit}
 a<y\ \text{and}\ x<z\quad\Longrightarrow\quad a<z .
\end{equation}
If $g$ is a switch with the other input $x'$ and the other output $y'$, the immediate predecessors of $y$ are $x$ and $x'$, and the immediate successors of $x$ are $y$ and $y'$, both above $x'$. So $a\le x$ or $a\le x'$, and $z\ge y$ or $z\ge y'$; in each case $a<z$. If $g$ is a transfer on the singleton label $\ell$, the immediate predecessors of $y$ are $x$ and, if there is one, the input $u$ of the previous transfer on $\ell$ (it is the last event of the man $\ell$ carries at $g$). The immediate successors of $x$ are $y$ and, if there is one, the output $w$ of the next transfer on $\ell$ (the man of $x$ released at $g$ is carried by $\ell$ until then). If $a\le x$, then $a<z$. If $a\le u$ and $z\ge y$, then $a<y\le z$. If $a\le u$ and $z\ge w$, the hypothesis applied to the three successive transfers with inputs $u$ and $x$ gives $u<w$, so $a<z$.

\emph{Step 2.} On a slot chain $c_1,\dots,c_\ell$ the first swap is an initial swap, hence minimal, and the last is maximal, since its men take part in no later step. Consecutive members $c_i<c_{i+1}$ form a cover: an event $u$ with $c_i<u<c_{i+1}$ would lie at or below an immediate predecessor of $c_{i+1}$ other than $c_i$, which occurs before the step of $c_{i+1}$ (it is the other input of the switch, or the input of the previous transfer on the singleton label), while $u$ lies at or above an immediate successor of $c_i$, which occurs at or after that step. So for an event $u$ off the chain, the members of the chain incomparable with $u$ form a nonempty interval: the members below $u$ form an initial segment, those above $u$ a final segment, and the two segments cannot cover the chain, since $u<c_1$, $c_\ell<u$ and $c_i<u<c_{i+1}$ are impossible.

\emph{Step 3.} Let $u,v$ be incomparable events off the chain. If their intervals were disjoint, say with the interval of $u$ ending at $c_i$ before that of $v$ begins, then $u<c_{i+1}$ and $c_i<v$, and~\eqref{c2-eq:transmit} with $x=c_i$, $y=c_{i+1}$ gives $u<v$, a contradiction. So the intervals of the members of an antichain that misses the chain intersect pairwise, and intervals of a chain that intersect pairwise have a common member, which extends the antichain. Hence a maximal antichain meets every slot chain, in exactly one swap, and every swap lies on a slot chain; so it has $r$ swaps.
\end{proof}

\subsubsection*{The histories with one deficit}
Put $Y_4=(01,02,23,21,01)$. For a power of two $m\ge4$ the history $Y_{2m}$ on the men $0,\dots,2m-1$ is defined as follows. Write $A=m-2$, $B=m-1$, $C=2m-1$, $D=2m-2$. First run $X_m$ on the men $0,\dots,m-1$ and $Y_m$ on the men $m,\dots,2m-1$ (labels shifted by $m$); these are the \emph{leading words}. Then run the \emph{bridge}: the $m-2$ swaps $(i,m+i)$ for $0\le i<m-2$, followed by the three swaps $AC$, $CD$, $CB$. Finally run the reversals of the two leading words, on the same men (the \emph{trailing words}). In $X_m$ the first and the last round consist of the swaps $(2j,2j+1)$ (both have mask $\delta_0=1$, Section~\ref{sec:xor}); in particular the last swap of $A$ and of $B$ in the leading copy of $X_m$ is $AB$, and the first one in the trailing copy is $AB$ again.

\begin{lemma}[proved by hand]\label{c2-lem:thin}
For every power of two $n\ge4$ the history $Y_n$ is genuine and has $\binom n2-1$ swaps. Exactly two pairs never occur in it: the last man $n-1$ never holds the initial partner and the terminal partner of the man $n-2$. Every maximal antichain of $Y_n$ has exactly $n/2-1$ swaps.
\end{lemma}
\begin{proof}
\emph{Partners.} For $Y_4$ the matchings (the partners of the men $0,1,2,3$) after the five swaps are $(1,0,2,3)$, $(2,0,1,3)$, $(2,0,3,1)$, $(2,3,0,1)$, $(3,2,0,1)$. So the men $0,1,2$ hold all four women, each once, and man $3$ holds only the women $3$ and $1$; he misses the women $2$ and $0$, the initial and the terminal partner of man $2$. There are $5=\binom42-1$ swaps.

Assume the claim for $Y_m$ and let $\pi$ be the matching just before the bridge and $\rho$ the matching just after it. By the claim for $X_m$ and for $Y_m$, every man of the lower half has held every lower woman once, every man of the upper half other than $C$ has held every upper woman once, and $C$ has held every upper woman except $D$ (the initial partner of $D$) and $\pi(D)$. In the bridge each swap $(i,m+i)$ exchanges $\pi(i)$ and $\pi(m+i)$, and the chain $AC,CD,CB$ gives $C$ successively $\pi(A)$, $\pi(D)$, $\pi(B)$, so that
\[
 \rho(A)=\pi(C),\quad\rho(B)=\pi(D),\quad\rho(C)=\pi(B),\quad\rho(D)=\pi(A).
\]
Thus every lower man holds an upper woman after the bridge and every upper man a lower woman. A word followed by its reversal returns every man to his first partner, and each man meets the same partners in reverse order. Starting the reversed word from $\rho$ instead of $\pi$ renames every woman $w$ by $\tau(w)$, where $\tau(\pi(i))=\rho(i)$ for every man $i$ of the half concerned. So in the trailing words a lower man $i$ holds the women $\tau(w)$ for the lower women $w$ he held in the leading word, which are all the upper women, each once; and an upper man holds all lower women except, for $C$, the women $\tau(D)$ and $\tau(\pi(D))=\rho(D)=\pi(A)$. The first partner of every man in the trailing word is $\rho$ of him, which continues his pair formed in the bridge (or held before it), so this is not a return. Hence: every man other than $C$ holds each of the $2m$ women in exactly one interval of time. The man $C$ holds the upper women other than $D$ and $\pi(D)$ in the leading word, $\pi(A)$, $\pi(D)$ and $\pi(B)$ in the bridge, where $\pi(B)=\rho(C)$ continues into the trailing word, and the lower women other than $\tau(D)$ and $\pi(A)$ in the trailing word; so he holds every woman except $D$ and $\tau(D)$ exactly once, with no return. The woman $D$ is the initial partner of $D$, and $\tau(D)$ is his terminal partner, since the trailing word returns him to $\tau$ of his first partner. As every return of a pair is a return of its man, the history is genuine. The number of swaps is $2\binom m2+2(\binom m2-1)+(m-2)+3=\binom{2m}2-1$.

\emph{Maximal antichains.} We show by induction that $Y_n$ is built from switches and transfers, with $n/2-1$ slot labels (at both ends the current swaps are $(2j,2j+1)$ for $2j<n-2$) and the two singleton labels carrying $n-2$ and $n-1$ at both ends, that the test of Lemma~\ref{c2-lem:frontier} holds, and that on each singleton label there are at least two transfers, the outputs of the first two are strictly ordered and the inputs of the last two are strictly ordered. Reversal of a word preserves all of this, exchanging inputs and outputs, and the test is symmetric under this exchange. In $Y_4$ the initial swap is $01$, and the four further swaps are transfers forming a chain: $02$ takes in man $2$ and releases $1$, $23$ takes in $3$ and releases $0$, $21$ takes in $1$ and releases $3$, $01$ takes in $0$ and releases $2$. Each singleton label has two transfers, and as all swaps of $Y_4$ are comparable the claims hold.

For $Y_{2m}$ the leading words run side by side; $X_m$ is built from switches alone (two successive rounds of $X_m$ pair the men of two swaps of the earlier round). The $m-2$ bridge swaps $(i,m+i)$ form switches of the slot labels of $(2j,2j+1)$ and $(m+2j,m+2j+1)$, and the swaps $(2j,2j+1)$ and $(m+2j,m+2j+1)$ that begin the trailing words form switches of the same labels. The string $AB$ (the last swap of the leading $X_m$), $AC$, $CD$, $CB$, $AB$ (the first swap of the trailing $X_m$) consists of a current swap followed by four transfers on its slot label, which take in successively $C,D,B,A$ and release $B,A,D,C$; the two singleton labels alternate, so each receives two of these four transfers and they end carrying $D$ and $C$, the singleton men at the start of the trailing copy of $Y_m$. So $Y_{2m}$ is built from switches and transfers with $m-1$ slot labels.

Comparabilities between events of one copy of a leading or trailing word are the same in $Y_{2m}$ as in the copy, since a path that leaves the copy cannot return to it. So the test holds for triples of transfers inside one copy. On each singleton label the two middle transfers are comparable (the four transfers form a chain), with strictly ordered inputs and strictly ordered outputs. At the leading junction, the last transfer of the leading copy on the label has released the man that the first middle transfer on the label takes in; so the input of that last transfer strictly precedes the output of the first middle transfer, along this man. In the same way, at the trailing junction the input of the second middle transfer on the label strictly precedes the output of the first trailing transfer on it. A triple of successive transfers meets at most one junction, since there are two middle transfers per label. For a triple with two transfers before the junction, the input of the first precedes the input of the second (the inputs of the last two transfers of the earlier part are strictly ordered), which precedes the output of the third. For a triple with two transfers after the junction, the input of the first precedes the output of the second, which precedes the output of the third (the outputs of the first two transfers of the later part are strictly ordered). The properties at the two ends of $Y_{2m}$ are those of the leading and of the trailing copy of $Y_m$. Lemma~\ref{c2-lem:frontier} gives the claim.
\end{proof}

For a set $T$ of men of $Y_m$ let $G_m(T)$ be the number of ideals of $Y_m$ that contain every event of every man of $T$; so $G_m(\varnothing)=y_m$ and $G_m([m])=1$.

\begin{lemma}[proved by hand]\label{c2-lem:count}
Let $m\ge4$ be a power of two.
\begin{enumerate}[label=(\alph*)]
\item In $Y_m$, and in its reversal, the first event of every man lies at or below the last event of every man.
\item For nonempty $T$ the number of ideals of the reversal of $Y_m$ containing every event of every man of $T$ equals $G_m(T)$. If $T\ne\varnothing$ is a set of men of $Y_{2m}$, $T_0$ its lower part and $T_1$ its upper part in local numbering, then $G_{2m}(T)=F_m(T_0)G_m(T_1)$.
\item With $a=m-2$, $b=m-1$ in local numbering, $U_0=V_0=\varnothing$, $U_1=U_2=\{a\}$, $U_3=\{a,b\}$, $V_1=\{b\}$, $V_2=V_3=\{a,b\}$, and $\beta_j(S)=F_m(S\cup U_j)G_m(S\cup V_j)$,
\[
 y_{2m}=\sum_{S\subseteq[m-2]}\ \sum_{j=0}^3\beta_j(S)\beta_{3-j}([m-2]\setminus S).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(a) For $X_m$ this is the backward closure in the proof of Lemma~\ref{lem:bridge}, and the reversal of $X_m$ is $X_m$. $Y_4$ is a chain. For $Y_{2m}$, a first event lies in a leading copy, below the last leading events of all men of its half (induction), and each of these lies below a bridge event; every bridge swap $(i,m+i)$ lies above the last leading events of $i$ and $m+i$, and the chain $AC<CD<CB$ lies above the last leading events of $A$ and $C$. So every first event lies below every bridge event. Symmetrically every bridge event lies below a first trailing event of a man of each half ($AC$ below the first trailing events $AB$ of $A$ and of $C$, $CD$ and $CB$ below those of $B$ and of $C$), hence below every last event. The reversal of $Y_{2m}$ has the same leading and trailing words and the reversed bridge, and the same argument applies.

(b) Let $T\ne\varnothing$. An ideal containing all events of a man contains his last event, so by (a) it contains every bridge event and hence every leading event (each lies below a bridge event). The remaining choice is an ideal of each trailing copy containing all events of the men of $T$ there; the trailing lower copy is the reversal of $X_m$, which is $X_m$, and gives $F_m(T_0)$; the trailing upper copy is the reversal of $Y_m$ and gives the corresponding count for it. In the reversal of $Y_{2m}$ the trailing copies are the same words, so the two counts agree for $Y_{2m}$ whenever they agree for $Y_m$ and $T_1\ne\varnothing$, and when $T_1=\varnothing$ the upper factor is the number of all ideals in either orientation. For $Y_4$, a chain, the count for nonempty $T$ is the number of prefixes containing the last events of the men of $T$; the last events of the men $0,1,2,3$ are the $5$th, $5$th, $4$th and $3$rd swap in $Y_4$ and also in its reversal $(01,21,23,02,01)$. Hence the counts agree in both orientations at every size, and $G_{2m}(T)=F_m(T_0)G_m(T_1)$.

(c) Condition on the set of bridge swaps in the ideal: a set $S$ of indices $i$ of the swaps $(i,m+i)$, and a prefix of length $j$ of the chain $AC,CD,CB$. The ideal contains every leading event of the men of these swaps, and otherwise its leading part is any ideal of the two leading copies: this gives $F_m(S\cup U_j)$ in the lower copy and $G_m(S\cup V_j)$ in the upper copy (for $j=1$ the lower requirement is the man $A$; for $j=2$ it is $A$; for $j=3$ it is $A,B$; an ideal of $X_m$ containing all events of $A$ contains their last swap $AB$ and so all events of $B$). A trailing event can be in the ideal only if the bridge events of its men are; so the complement of the ideal in each trailing copy is a filter containing all trailing events of the men of the omitted bridge swaps, and filters of the reversal of a word are the ideals of the word read forwards. The omitted chain events $CB$ (for $j=2$), $CD,CB$ ($j=1$) and all three ($j=0$) involve the lower men $B$, $B$, $\{A,B\}$ and the upper men $C$, $\{C,D\}$, $\{C,D\}$; since a filter of the trailing $X_m$ containing all events of $B$ contains their first swap $AB$ and so all events of $A$, this gives $\beta_{3-j}([m-2]\setminus S)$. Every man has a bridge event, so these conditions describe all ideals.
\end{proof}

\begin{proof}[Proof of the claims for $d=1$ in Proposition~\ref{prop:deficits}]
Lemma~\ref{c2-lem:thin} gives the history $Y_{n,1}=Y_n$. For $m=4$ the sum of Lemma~\ref{c2-lem:count}(c) with $F_4$ and with $G_4(\varnothing)=6$ and, for nonempty $T$, $G_4(T)=1$ if $T$ meets $\{0,1\}$, $2$ if $T$ contains $2$ but neither $0$ nor $1$, and $3$ if $T=\{3\}$, gives $y_8=168$. Let $m=2s\ge8$. For nonempty arguments $F_m(T)=F_s(T_0)F_s(T_1)$ (Lemma~\ref{lem:bridge}) and $G_m(T)=F_s(T_0)G_s(T_1)$ (Lemma~\ref{c2-lem:count}(b)). If these product rules held also for empty arguments, every summand of Lemma~\ref{c2-lem:count}(c) would split into a factor $F_s(X_0)^2F_s([s]\setminus X_0)^2$, with $X_0$ the part of $S$ in $[s]$, and a factor that is a summand of the same sum for $Y_m$ (the positions $a,b$ lie in the upper half of $[m]$); summing, \eqref{eq:xbridge} gives $I_m$ for the first factor and Lemma~\ref{c2-lem:count}(c) at size $m$ gives $y_m$ for the second. Only the summands $S=\varnothing$, $j=0$ and $S=[m-2]$, $j=3$ contain an empty argument. Their true value is $I_my_m\cdot1$, and the product rule would give $I_s^3y_s$ for each. Hence $y_{2m}=I_my_m+2(I_my_m-I_s^3y_s)$, which is the recurrence. It gives $y_{16}=3\cdot268\cdot168-2\cdot10^3\cdot6=123{,}072$.

For $a_n=y_n/I_n$, subtracting $a_m$ times~\eqref{eq:recurrence} from the recurrence gives $a_{2m}-a_m=2I_s^4(a_m-a_s)/I_{2m}$. By~\eqref{eq:recurrence}, $I_m\ge\frac52I_s^2$ for $m\ge4$ (by induction, since $3-2/(5/2)^2\ge5/2$), so $I_{2m}\ge(3(5/2)^2-2)I_s^4$ and the multiplier is positive and below $1/8$. As $a_8=168/268>a_4=6/10$, the ratios increase, and the limit exceeds $a_n$ by at most $(a_n-a_{n/2})/7$. The program \code{thin.py} evaluates the recurrences exactly up to $n=4096$, which gives the interval, and checks $y_4,y_8,y_{16}$, the number of swaps and the sizes of all maximal antichains by enumeration for $n\le16$.
\end{proof}

\subsubsection*{Several deficits}
For $n\ge4$ a power of two and $1\le d\le n/4$ define $Y_{n,d}$ by $Y_{n,1}=Y_n$ and, for $n=2m$ and $d\ge2$, with $a=\lfloor d/2\rfloor$ and $b=d-a$ (so $1\le a,b\le m/4$), as follows. Call a pair $(C,D)$ of singleton men of a history at both ends \emph{distinguished} if $C$ misses exactly the initial and the terminal partner of $D$; in $Y_{m,1}$ the last two men form such a pair. Inductively $Y_{m,a}$ has $a$ disjoint distinguished pairs, which use all its singleton men, and $m/2-a$ slot labels, whose current swaps at both ends are the same $m/2-a$ disjoint swaps (\emph{real slots}). Run $Y_{m,a}$ on the lower half and $Y_{m,b}$ on the upper half. In the bridge, pair each distinguished pair $(C,D)$ of a half with its own real slot $(A,B)$ of the other half, which is possible since $m/2-a\ge b$ and $m/2-b\ge a$, and run the chain $AC,CD,CB$; pair the remaining real slots of the two halves bijectively, and for each pair of real slots run two disjoint swaps, each joining one man of each slot. Then run the reversals of the two leading words. The pairings at these steps are arbitrary; at the steps with $d=1$ the history is $Y_n$.

\begin{proof}[Proof of Proposition~\ref{prop:deficits}]
\emph{Partners, swaps and antichains.} The partner argument of Lemma~\ref{c2-lem:thin} applies to each chain $AC,CD,CB$ separately: the reversal renames the women of a half by a bijection $\tau$ onto women of the other half with $\tau(\pi(D))=\pi(A)$, and the only men who meet more than one new partner in the bridge are the men $C$. So $Y_{2m,d}$ is genuine, each distinguished pair of a half remains distinguished, and there are exactly $2d$ missing pairs. The number of swaps is $2(\binom m2-a)+2(\binom m2-b)+2(m/2-d)+3d=\binom{2m}2-d$. As in Lemma~\ref{c2-lem:thin}, each pair of real slots gives two switches in the bridge and two at the start of the trailing words, and each chain with the two adjacent swaps $AB$ gives four transfers on one slot label; the junction argument uses one singleton label at a time and applies unchanged. By Lemma~\ref{c2-lem:frontier} every maximal antichain has $m-d=n/2-d$ swaps.

\emph{Boundary sums.} Let $G_{n,d}(T)$ be the number of ideals of $Y_{n,d}$ containing every event of every man of $T$, so $G_{n,0}=F_n$ for $Y_{n,0}=X_n$, and put
\[
 e_{n,d}=\sum_{T\subseteq[n]}G_{n,d}(T)^2G_{n,d}([n]\setminus T)^2 ;
\]
so $e_{n,0}=I_{2n}$ by~\eqref{eq:xbridge}. Lemma~\ref{c2-lem:count}(a),(b) extends with the same proof, since the two ends of every chain meet both halves: for $T\ne\varnothing$, $G_{2m,d}(T)=G_{m,a}(T_0)G_{m,b}(T_1)$, also for $d=1$ with $(a,b)=(0,1)$, and the counts for nonempty $T$ agree in both orientations. As in the proof for $d=1$, only the terms $T=\varnothing$ and $T=[2m]$ violate the product rule, so
\[
 e_{2m,d}=e_{m,a}e_{m,b}+2\bigl(y_{2m,d}^2-y_{m,a}^2y_{m,b}^2\bigr).
\]
The empty and the full set of bridge events give $y_{2m,d}\ge2y_{m,a}y_{m,b}$. For an upper estimate, write $y_{2m,d}$ as a bridge sum as in Lemma~\ref{c2-lem:count}(c), and replace, for counting only, each chain $AC,CD,CB$ by the two swaps $AC$ and $BD$, mapping the prefixes of lengths $0,1,2,3$ to the selections $\varnothing$, $\{AC\}$, $\{BD\}$, $\{AC,BD\}$. The requirements become no stronger: for length one the leading side requires $A$ and $C$ in both cases, and the trailing side requires $B,C,D$ before and $B,D$ after; for length two the leading side requires $A$ (equivalently $B$) and $C,D$ before and $B,D$ after, and the trailing side requires $B$ (equivalently $A$) and $C$ before and $A,C$ after; for lengths zero and three nothing changes. So every summand does not decrease. The new bridge is a perfect matching between the two halves; with $T'$ the set of partners of $T$,
\[
 y_{2m,d}\le\sum_{T}G_{m,a}(T)G_{m,a}(T^c)G_{m,b}(T')G_{m,b}(T'^c)\le\sqrt{e_{m,a}e_{m,b}}
\]
by the Cauchy--Schwarz inequality.

\emph{Constants.} For $d=1$, $y_n/I_n\ge a_4=3/5$, and by~\eqref{eq:recurrence} $I_{2m}\le3I_m^2$; by induction with $y_{2m,d}\ge2y_{m,a}y_{m,b}$ this gives $y_{n,d}/I_n\ge\frac32(\frac25)^d$. For the upper bound let $c_d=\frac89(\frac9{16})^d$; we show $e_{n,d}\le c_dI_{2n}$. For $d=1$: $e_{4,1}=114\le134=c_1I_8$, computed from the values of $G_4$ above, and for $m\ge4$, using $e_{m,0}=I_{2m}$, $y_{2m}<0.63\,I_{2m}$ and $I_{4m}\ge\frac{67}{25}I_{2m}^2$ (by~\eqref{eq:recurrence}, as $I_k\ge\frac52I_{k/2}^2$ gives $3-2/(5/2)^2=\frac{67}{25}$),
\[
 e_{2m,1}\le\tfrac12I_{2m}^2+2(0.63)^2I_{2m}^2\le\tfrac12I_{4m}=c_1I_{4m}.
\]
For $d\ge2$ both halves have a positive deficit, and $y_{2m,d}^2\le e_{m,a}e_{m,b}$ gives $e_{2m,d}\le3e_{m,a}e_{m,b}\le3c_ac_bI_{2m}^2\le\frac98c_ac_bI_{4m}=c_dI_{4m}$. Then $y_{2m,d}\le\sqrt{c_ac_b}\,I_{2m}=\frac89(\frac34)^dI_{2m}$ for $d\ge2$, and $y_{n,1}/I_n<0.63<\frac23$. In the induction for $d\ge2$ the halves with deficit one are the histories $Y_m$, for which $y_m/I_m\ge3/5$ and $y_m/I_m<0.63$ hold; for other pairings at the steps with $d=1$ the lower bound can fail. Finally Proposition~\ref{prop:real} turns $Y_{n,d}$ into a strict complete profile whose stable pairs are the $n^2-2d$ pairs of the history and whose stable matchings correspond to the ideals. The program \code{deficits.py} builds $Y_{n,d}$ for one choice of the pairings, checks the partners for $n\le128$, and at $n\le16$ the numbers of swaps and ideals and the sizes of all maximal antichains.
\end{proof}

\section{Upper bounds at fifteen and sixteen couples}\label{app:upper}
This appendix proves Theorems~\ref{thm:sixteen}, \ref{thm:widthsix}, \ref{thm:widthseven} and~\ref{thm:widtheight} and Corollary~\ref{cor:disconnected}. The formulation by histories follows Abdul-Hadi (2026d, 2026e) and Ghorbani and Mnich (2026). By Proposition~\ref{prop:cost} it suffices to bound the number $J(P)$ of ideals of the event order $P$ of a genuine history on $n$ men. The proof combines identities and inequalities proved here by hand with finite checks made by programs; the programs and their outputs are listed in Appendix~\ref{app:audit}. Counting on windows of consecutive events of one man is also used by Johnson (2026a) at order eight, and the number of men in the inclusive past of an event is the support of Ghorbani and Mnich (2026) used in Section~\ref{sec:general}.

\textbf{Notation:} Throughout this appendix $n$ is the number of men of a history (men who take part in no event are allowed), $m$ its number of events, $w$ a bound for its width, $C(s)=\binom s2$ for integers $s\ge0$, $(x)_+=\max(x,0)$, and $a_k$ the number of antichains with $k$ events, as in Section~\ref{sec:width}; $U=a_2$ and $V=a_3$. The letters $A$, $B$, $D$, $E$, $F$, $G$, $H$, $I$, $K$, $L$, $N$, $Q$, $R$, $S$, $T$, $W$, $X$, $Y$, $Z$, $\Phi$, $\Pi$, $\alpha$, $\beta$, $\gamma$, $\kappa$, $\lambda$, $\rho$, $\sigma$, $\tau$, $\chi$ and $\omega$ are local to this appendix; they are unrelated to symbols of the same name in Section~\ref{sec:general} and in Appendix~\ref{app:sixteen}. As in Section~\ref{sec:general}, $\dn x$ and $\up x$ are the inclusive past and future of an event $x$, and $\dn E=\bigcup_{x\in E}\dn x$ for a set $E$.

\subsection{Histories, links and windows}\label{u-sec:setting}
Let $P$ be the event order of a genuine history on a set of $n$ men (Section~\ref{sec:history}). Two incomparable events have disjoint supports, and any ideal can be run first without changing any person's sequence of partners (proof of Proposition~\ref{prop:real}). Since the order is the transitive closure of the chronologies of the men, every cover $e<f$ (no event lies strictly between them) consists of two consecutive events of one man. Every man changes partner at most $n-1$ times and every event moves at least two men, so $m\le C(n)$, and $w\le\lfloor n/2\rfloor$. An ideal is determined by its antichain of maximal events, so
\begin{equation}\label{u-eq:J}
 J(P)=\sum_{k\ge0}a_k=1+m+U+V+\sum_{k\ge4}a_k .
\end{equation}

For a set $E$ of events, the \emph{link} $\operatorname{lk}E$ is the set of events incomparable with every event of $E$, and the \emph{hull} of $E$ is the set of events $g$ with $e\le g\le e'$ for some $e,e'\in E$. The \emph{past support} $s_P(x)$ of an event $x$ is the number of men in the support of its inclusive past $\dn x$.

\begin{lemma}[links]\label{u-lem:link}
Let $E$ be a set of events.
\begin{enumerate}[label=(\alph*)]
\item An order-convex set $Y$ of events can be run as a consecutive block. The block is a genuine history on the men of $\supp Y$, starting from their partners at the beginning of the block, and its event order is the order induced by $P$. The women who take part in $Y$ are the partners of the men of $\supp Y$ at the beginning of the block. If $\supp Y$ has $s$ men, then $|Y|\le C(s)$, and $|Y|\le2$ if $s=3$.
\item $\operatorname{lk}E$ is order-convex, and every event of $\operatorname{lk}E$ is incomparable with every event of the hull of $E$; so the support of $\operatorname{lk}E$ is disjoint from that of the hull of $E$.
\item If $E$ is an antichain with $k$ events, then $\operatorname{lk}E$ has width at most $w-k$ and at most $n-2k$ men in its support.
\item The past of an event $y$ of $\operatorname{lk}E$ in the history $\operatorname{lk}E$ is $\dn y\cap\operatorname{lk}E$. If $Q$ is an ideal of $\operatorname{lk}E$, then the past of every $y\in Q$ in $Q$ equals its past in $\operatorname{lk}E$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The block is the one constructed in the proof of Lemma~\ref{lem:cap}, which also gives $|Y|\le C(s)$ (every event costs at least two) and $|Y|\le2$ on three men. A chain of covers between two events of $Y$ stays in $Y$ by convexity, and a cover consists of consecutive events of one man, which are also consecutive among his events in the block; conversely, consecutive events of a man in the block are comparable in $P$. So the two orders agree. During the block only its men change partner, so they exchange among themselves the women they hold at its beginning.
(b) If $f<g<h$ with $f,h\in\operatorname{lk}E$ and $e\in E$, then $g\le e$ would give $f<e$, and $g\ge e$ would give $h>e$. If $f\in\operatorname{lk}E$ and $e\le g\le e'$ with $e,e'\in E$, then $f\le g$ would give $f\le e'$ and $f\ge g$ would give $f\ge e$. Incomparable events have disjoint supports.
(c) An antichain of $\operatorname{lk}E$ together with $E$ is an antichain. The $k$ events of $E$ have pairwise disjoint supports with at least two men each, and these men are not in the support of $\operatorname{lk}E$ by (b).
(d) This is the definition of the induced order; an ideal of $\operatorname{lk}E$ contains the past in $\operatorname{lk}E$ of each of its events.
\end{proof}

When a statement about histories is applied to a link or to an ideal of a link, the link is regarded, by (a), as a genuine history on a set of men that contains its support; we say that it is a history on $n'$ men if $n'$ men are used for it, some of whom may be idle.

\textbf{Designations and windows:} For every event choose two of its men, once and for all, and call them its \emph{designated} men. The events that designate a man $y$ form a chain, the \emph{line} of $y$; its length is $d_y$, and $\sum_yd_y=2m$. A \emph{window of parameter $r$} is a set of $r+1$ consecutive events of one line. When a statement is applied to a link $\operatorname{lk}E$, the designations of $P$ are kept.

\begin{lemma}[windows]\label{u-lem:window}
Let $\omega$ be a window of parameter $r$ on the line of $y$.
\begin{enumerate}[label=(\alph*)]
\item The support of the hull of $\omega$ has at least $r+2$ men. Hence $\operatorname{lk}\omega$ has at most $n-r-2$ men in its support, width at most $w-1$ and at most $C(n-r-2)$ events.
\item For an event $e$ and a man $y$ not designated by $e$, the events of the line of $y$ that are incomparable with $e$ are consecutive events of that line; $e\in\operatorname{lk}\omega$ if and only if $\omega$ consists of such events.
\item In $\operatorname{lk}E$, for any set $E$, the line of each man consists of consecutive events of his line in $P$, and the windows of $\operatorname{lk}E$ are exactly the windows of $P$ contained in $\operatorname{lk}E$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The events of $y$ from the first to the last event of $\omega$ lie in the hull, and in them $y$ changes partner at least $r+1$ times, so he holds at least $r+2$ distinct women during the block of the hull (Lemma~\ref{u-lem:link}(a)). These women are held at the beginning of the block by distinct men of its support. The rest follows from Lemma~\ref{u-lem:link}(a)--(c), applied to $\operatorname{lk}\omega$ and to one event of $\omega$.
(b) The events of the line below $e$ form an initial segment of the line and those above $e$ a final segment. If $y$ were designated by $e$, all events of the line would be comparable with $e$.
(c) By (b) the events of a line in $\operatorname{lk}E$ form an intersection of sets of consecutive events.
\end{proof}

\subsection{Interval identities}\label{u-sec:identities}
For a history with designations and a set of $n$ lines that contains all designated men, and for $r\ge1$, let $B_r$ be the sum of $|\operatorname{lk}\omega|$ over all windows $\omega$ of parameter $r$, and $D_r$ the sum over the same windows of the number of two-element antichains of $\operatorname{lk}\omega$. For an event $e$ and a man $y$ of the $n$ lines not designated by $e$ let $d(e,y)$ be the number of events of the line of $y$ incomparable with $e$, and put
\[
 Z_r=\sum_e\ \sum_{y\text{ not designated by }e}\bigl(r-d(e,y)\bigr)_+ .
\]

\begin{lemma}[pair and triple identities]\label{u-lem:identities}
For every $r\ge1$,
\[
 4U=r(n-2)m+B_r-Z_r,\qquad 6V=r(n-4)U+D_r-\tfrac12\sum_eZ_r(\operatorname{lk}e),
\]
where $Z_r(\operatorname{lk}e)$ is computed in the history $\operatorname{lk}e$ on the $n-2$ lines that $e$ does not designate.
\end{lemma}
\begin{proof}
\emph{Pairs.} Fix $e$. An event $f$ incomparable with $e$ has a support disjoint from that of $e$, so both designated men of $f$ are among the lines not designated by $e$; hence $\sum_y d(e,y)$ over these lines equals twice the number of events incomparable with $e$, and the sum over all $e$ is $4U$. Write $d=r+(d-r)_+-(r-d)_+$. The terms $r$ give $r(n-2)m$. By Lemma~\ref{u-lem:window}(b), $(d(e,y)-r)_+$ is the number of windows of parameter $r$ on the line of $y$ that lie in $\operatorname{lk}e$, that is, with $e\in\operatorname{lk}\omega$; an event of $\operatorname{lk}\omega$ never designates the man of $\omega$, so summing over $e$ and $y$ gives $B_r$. The terms $(r-d)_+$ give $Z_r$.

\emph{Triples.} Apply the pair identity in the history $\operatorname{lk}e$ with the $n-2$ lines not designated by $e$; these contain all designated men of events of $\operatorname{lk}e$, and an event of $\operatorname{lk}e$ leaves $n-4$ of them undesignated. The number of two-element antichains of $\operatorname{lk}e$ is the number of three-element antichains containing $e$, so summing over $e$ gives
\[
 12V=r(n-4)\cdot2U+\sum_eB_r(\operatorname{lk}e)-\sum_eZ_r(\operatorname{lk}e).
\]
By Lemma~\ref{u-lem:window}(c) the windows of $\operatorname{lk}e$ are the windows $\omega$ of $P$ with $e\in\operatorname{lk}\omega$, and the link of $\omega$ in $\operatorname{lk}e$ is $\operatorname{lk}\omega\cap\operatorname{lk}e$. So $\sum_eB_r(\operatorname{lk}e)=\sum_\omega\sum_{e\in\operatorname{lk}\omega}|\operatorname{lk}\omega\cap\operatorname{lk}e|$, which counts each two-element antichain of $\operatorname{lk}\omega$ twice, and equals $2D_r$.
\end{proof}

If the lines of $e$ were included in $Z_r(\operatorname{lk}e)$, every event of $\operatorname{lk}e$ would add $2r$ and the identity would fail; the computations use the $n-2$ lines above.

\subsection{Overlapping windows}\label{u-sec:overlap}
Put $A(s)=(s-1)(s-2)+2$.

\begin{lemma}[two adjacent windows]\label{u-lem:A}
Let $s\ge2$. In a history on at most $s+1$ men let $Y$ be an ideal and $Z$ a filter such that $Y$ and $Z$ each have at most $s$ men in their supports and $K=Y\cap Z$ at most $s-1$. Then $|Y|+|Z|\le A(s)$.
\end{lemma}
\begin{proof}
Add idle men so that the history has exactly $s+1$ men. Put $Y_0=Y\setminus K$, $T=Z\setminus K$ and $G$ the set of events outside $Y\cup Z$. Events below an event of $Y$ are in $Y$ and events above an event of $Z$ are in $Z$; so the blocks can be run in the order $Y_0,K,G,T$, and also in the order $Y_0,G,K,T$, since $G$ is incomparable with $K$. Both are genuine histories with the same sequences of partners for every person, and the matching at the beginning of $T$ is the same in both (it is reached by running the ideal $Y\cup G$).

Some man $a$ takes no part in $Y$; let $\alpha$ be his partner at the start; $a$ and $\alpha$ stay together during $Y$. Some man $b$ takes no part in $Z$; let $\beta$ be his partner at the beginning of $Z$ in the order $Y_0,G,K,T$. Then $b$ and $\beta$ are together at the beginning of $T$, and neither takes part in $K$. Let $\mu$ be the matching at the beginning of $K$ in the order $Y_0,K,G,T$. The men $a$, $b$ and $\mu^{-1}(\beta)$ take no part in $K$ (if the holder of $\beta$ took part in $K$, so would $\beta$).

Choose a square of $s-1$ men and $s-1$ women as follows. If $a$, $b$, $\mu^{-1}(\beta)$ include at most two distinct men, extend them to two distinct men who take no part in $K$ (possible, as $K$ has at most $s-1$ men), omit these two men and their $\mu$-partners, and put $\delta=0$. Otherwise omit $a,b$ and $\alpha,\beta$, and put $\delta=1$. In both cases the square contains all men and women who take part in $K$, and it contains exactly $s-1-\delta$ pairs of $\mu$ (when $\delta=1$: $\mu(a)=\alpha$, and $\mu^{-1}(\beta)\ne b$ is in the square while $\beta$ is not).

Count the distinct pairs (man, woman) of the square that occur in the history. Read $Y_0$ backwards from the beginning of $K$ and $T$ forwards from its beginning. On each of the two sides at most one man and one woman outside the square take part: $a,\alpha$ take no part in $Y_0$ and $b,\beta$ none in $T$, and for $\delta=0$ the omitted women are the $\mu$-partners of the omitted men, among them $\alpha$ and $\beta$. In the direction of reading every event gives each of its men a partner he has not held in that direction. An event that gives no man a partner inside the square has at most one man inside the square (two inside men would receive distinct women, at most one of them outside), so it exchanges the outside man with one inside man, who receives the outside woman; the outside man and woman were together just before the event, in the direction of reading. After it they are apart, and by the absence of returns they are never together again in that direction; so this happens at most once on each side. When $\delta=1$ the outside man and woman on the side of $Y_0$ are $b$ and $\beta$, which are apart at the beginning of $K$ and together at the beginning of $T$; if they had been together during $Y_0$, $b$ would return to $\beta$. So for $\delta=1$ the side of $Y_0$ has no such event.

The following pairs of the square are therefore distinct by the absence of returns: the $s-1-\delta$ pairs of $\mu$; at least $2|K|$ pairs formed by the events of $K$; at least $|Y_0|-1+\delta$ pairs that end at events of $Y_0$; and at least $|T|-1$ pairs formed by events of $T$. With $k=|K|$ this gives
\[
 (s-1-\delta)+2k+(|Y|-k-1+\delta)+(|Z|-k-1)=s-3+|Y|+|Z|\le(s-1)^2,
\]
which is the claim.
\end{proof}

\begin{corollary}\label{u-cor:adjacent}
Let $\omega_1,\omega_2$ be windows of parameter $r$ on one line that share $r$ events, and $s=n-r-2\ge2$. Then $|\operatorname{lk}\omega_1|+|\operatorname{lk}\omega_2|\le A(s)$.
\end{corollary}
\begin{proof}
Let $\omega'$ be the $r$ common events, $e_0$ the other event of $\omega_1$ and $e_1$ that of $\omega_2$, so that $e_0<\omega'<e_1$ on the line. Put $H=\operatorname{lk}\omega'$, a history on at most $n-r-1=s+1$ men by Lemma~\ref{u-lem:window}(a). An event of $H$ comparable with $e_0$ lies above it (if it were below $e_0$ it would be below the events of $\omega'$), so $\operatorname{lk}\omega_1=H\cap\operatorname{lk}e_0$ is an ideal of $H$; likewise $\operatorname{lk}\omega_2$ is a filter of $H$. They have at most $s$ men each, and their intersection $\operatorname{lk}(\omega_1\cup\omega_2)$, the link of a window of parameter $r+1$, at most $s-1$. Lemma~\ref{u-lem:A} applies.
\end{proof}

\begin{lemma}[three windows]\label{u-lem:three}
Let $r\ge3$ and $5\le s=n-r-2\le8$, and let $x_j$ be the size of the link of the window of parameter $r$ that starts at position $j$ of a line. If the windows at positions $i-2$, $i$ and $i+2$ exist, then
\[
 4x_{i-2}+17x_i+4x_{i+2}\le15C(s)+10C(s-2)+50.
\]
\end{lemma}
\begin{proof}
\emph{A bound for two convex sets.} Let $X$ and $Z$ be order-convex sets of events such that $K=X\cap Z$ is a filter of $X$ and an ideal of $Z$, the supports of $X$ and $Z$ have at most $t+2$ men each and that of $K$ exactly $t$ men. We show $|X|+|Z|+3|K|\le5C(t)+10$. Run $X$ as a block with $K$ at its end, and $Z$ as a block with $K$ at its beginning (Lemma~\ref{u-lem:link}(a)). The \emph{core} consists of the $t$ men of $K$ and the $t$ women who take part in $K$; at the beginning and at the end of $K$ the core men hold the core women. Consider the side of $Z$, read forwards from the end of $K$. At most two men and two women outside the core take part in $Z$, and at the end of $K$ the outside men of $Z$ hold outside women. Let $q$ be the number of new pairs of core men and core women formed on this side. A core man who ever holds an outside woman either holds one at the end (at most two men) or later moves to a core woman, forming a new core pair; so at most $2+q$ core men ever hold outside women, each meeting at most two of them. Exchanging the roles of men and women, at most $2(2+q)$ further pairs join a core woman to an outside man. At most two new pairs of outside men and outside women can form, since the outside men start with outside women. Each event forms at least two new pairs, all distinct, so the side has at most $(q+4(2+q)+2)/2=5+\tfrac52q$ events. The same holds for the side of $X$, read backwards from the beginning of $K$, with a number $q'$. On the line of each core man the events of $X\setminus K$ precede those of $K$, which precede those of $Z\setminus K$ ($K$ is a filter of $X$ and an ideal of $Z$); by the absence of returns the $t$ core pairs at the beginning of $K$, the at least $2|K|$ core pairs formed in $K$ and the $q+q'$ core pairs of the two sides are distinct, so $q+q'\le t^2-t-2|K|=2C(t)-2|K|$. Hence $|X|+|Z|\le2|K|+10+\tfrac52(q+q')\le10+5C(t)-3|K|$.

\emph{Two windows two positions apart.} Let $X=\operatorname{lk}\omega$ and $Z=\operatorname{lk}\omega''$ for the windows $\omega,\omega''$ of parameter $r$ starting at positions $j$ and $j+2$, with sizes $x,z$, and let $K=X\cap Z$, of size $k$; $K$ is the link of the window of parameter $r+2$ that is their union, so it has at most $t=s-2$ men. An event of $X$ comparable with one of the two last events of $\omega''$ lies below it, and an event of $Z$ comparable with one of the two first events of $\omega$ lies above it, as in the proof of Corollary~\ref{u-cor:adjacent}; so $K$ is a filter of $X$ and an ideal of $Z$, and $X$ and $Z$ have at most $s=t+2$ men each. If $K$ has exactly $t$ men, the bound above gives $x+z+3k\le5C(s-2)+10$. Otherwise $K$ has at most $t-1$ men; the $r-1$ events common to $\omega$ and $\omega''$ form a window whose link contains $X\cup Z$ and has at most $n-r=t+4$ men, so $x+z-k\le C(t+4)$ and $x+z+3k\le C(t+4)+4C(t-1)=5C(t)+10$.

\emph{Three windows.} Write $a=x_{i-2}$, $x=x_i$, $c=x_{i+2}$, and $p$, $q$ for the sizes of the intersections of the first two and of the last two links. By the previous step $a+x+3p\le5C(s-2)+10$ and $x+c+3q\le5C(s-2)+10$. If $\operatorname{lk}\omega_i$ has at most $s-1$ men, then $4a+17x+4c\le8C(s)+17C(s-1)$, which is at most the claimed right side for $5\le s\le8$. Otherwise let $\sigma_1=\omega_{i-2}\cap\omega_i$ and $\sigma_2=\omega_i\cap\omega_{i+2}$, windows of parameter $r-2$ whose union is $\omega_i$ (as $r\ge3$). Their links $X'=\operatorname{lk}\sigma_1$ and $Z'=\operatorname{lk}\sigma_2$ are order-convex, have at most $n-r=s+2$ men each, contain $\operatorname{lk}\omega_{i-2}\cup\operatorname{lk}\omega_i$ and $\operatorname{lk}\omega_i\cup\operatorname{lk}\omega_{i+2}$ respectively, and intersect in $\operatorname{lk}\omega_i$, which has exactly $s$ men and is a filter of $X'$ and an ideal of $Z'$ (an event of $X'$ that is comparable with one of the two last events of $\omega_i$ lies below it, since it is incomparable with the earlier events of the line; so these events form an ideal of $X'$, and similarly for $Z'$). The bound for two convex sets with $t=s$ gives $(a+x-p)+(x+c-q)+3x\le5C(s)+10$. Three times this inequality plus the two previous ones is the claim.
\end{proof}

\textbf{Line allowances:} For a population $n$, a parameter $r\ge1$ and $s=n-r-2$, write $(d-r)_+=2q+e$ with $e\in\{0,1\}$ and put
\[
 L_{n,r}(d)=qA(s)+e\,C'(s),
\]
where $C'(s)=\min\bigl(C(s),\lfloor(15C(s)+10C(s-2)+50)/25\rfloor\bigr)$ if $r\ge3$, $5\le s\le8$, $e=1$ and $q\ge2$, and $C'(s)=C(s)$ otherwise.

\begin{lemma}[line allowance]\label{u-lem:row}
For every man $y$, the sum of $|\operatorname{lk}\omega|$ over the windows $\omega$ of parameter $r$ on his line is at most $L_{n,r}(d_y)$. Hence $B_r\le\sum_yL_{n,r}(d_y)$.
\end{lemma}
\begin{proof}
Number the $2q+e$ windows of the line from zero and group them as $\{0,1\},\{2,3\},\ldots$, the last one alone if $e=1$. Corollary~\ref{u-cor:adjacent} bounds each pair by $A(s)$ and Lemma~\ref{u-lem:window}(a) the single window by $C(s)$ (if $s\le1$ all links are empty). In the refined case let $S$ be the true sum. Removing any window of even index leaves $q$ adjacent pairs, so every window of even index has a link of size at least $S-qA(s)$; Lemma~\ref{u-lem:three} at the positions $0,2,4$ gives $25(S-qA(s))\le15C(s)+10C(s-2)+50$.
\end{proof}

The programs use the refined value only where stated below; any larger allowance is also valid. At $n=16$ and $r=6$ the refinement lowers $L_{16,6}(d)$ by $4$ for $d=11,13,15$.

\subsection{Events with short pasts and the shortfall inequality}\label{u-sec:short}
For a history $P$ let $m_j$ be the number of events $x$ with $|\dn x|\le j$; these events form an ideal, and $m_0=0$. Let $L(n,w,j)$ be the following upper bound for $m_j$, valid for every history on $n$ men of width at most $w$. For $\ell\le\min(w,\lfloor n/2\rfloor)$ and integers $n_1,\ldots,n_\ell\ge2$ with $\sum n_i\le n$, put $z_i=\min(j,c_i)$ with $c_i=2$ if $n_i=3$, $c_i=5$ if $n_i=4$, and $c_i=C(n_i)$ otherwise; put $h_i=j-z_i$ and
\[
 L(n,w,j)=\min\Bigl(C(n),\ \max_{\ell,(n_i)}\Bigl[\sum_iz_i+\min\Bigl(\Bigl\lfloor\tfrac12\sum_ih_i\Bigr\rfloor,\ \sum_ih_i-\max_ih_i\Bigr)\Bigr]\Bigr),
\]
with $L(n,w,0)=0$.

\begin{lemma}[short pasts]\label{u-lem:short}
For every history on $n$ men of width at most $w$, $m_j\le L(n,w,j)$.
\end{lemma}
\begin{proof}
Let $I$ be the ideal of the events $x$ with $|\dn x|\le j$, assumed nonempty, with maximal events $x_1,\ldots,x_\ell$, $\ell\le w$. Let $E_i$ be the set of events of $I$ that lie below $x_i$ and below no other $x_{i'}$; it contains $x_i$. If $f<g<h$ with $f,h\in E_i$, then $g\le x_i$, and $g\le x_{i'}$ would give $f\le x_{i'}$; so $E_i$ is order-convex. If $f\in E_i$, $g\in E_{i'}$ and $f<g$, then $f<x_{i'}$; so the $E_i$ are mutually incomparable and have disjoint supports, with $n_i\ge2$ men each. Each $E_i$ lies in $\dn x_i$, so $|E_i|\le j$, and $|E_i|\le C(n_i)$, $|E_i|\le2$ if $n_i=3$ (Lemma~\ref{u-lem:link}(a)). If $n_i=4$ and $|E_i|\ge6$, run $E_i$, which is order-convex with greatest event $x_i$, as a block on four men (Lemma~\ref{u-lem:link}(a)); six events take at least twelve changes of partner and four men have at most twelve, so every event is a swap and the block is a genuine history of six swaps on four men in which one event lies above all others. The program \code{sixteen/bounds/strengthen.py} (function \code{four\_men}) enumerates all genuine histories of six swaps on four men from a fixed matching ($48$ of them) and asserts that in none of them is the inclusive past of an event the whole history. So $|E_i|\le5$ if $n_i=4$. Every event of $I$ outside the $E_i$ lies below at least two maxima. With the actual sizes $z_i=|E_i|$ and $h_i=j-z_i$, $\sum_i|\dn x_i|\le\ell j$ gives at most $\frac12\sum h_i$ such events, and for each fixed $i$ every such event lies below some $x_{i'}$ with $i'\ne i$, which gives at most $\sum_{i'\ne i}h_{i'}$ of them. The resulting bound does not decrease when a $z_i$ is raised by one (the minimum drops by at most one), so the caps may replace the actual sizes.
\end{proof}
The program \code{edge.py} uses $c_i=5$ for $n_i=4$ only when $\ell=w$, and $c_i=6$ otherwise; since the bound does not decrease when a cap is raised, its values are still upper bounds for $m_j$.

For $4\le n\le16$ and $1\le j\le16$ the following refinement is used at sixteen couples and in their links.

\begin{lemma}[events below two maxima]\label{u-lem:two}
Let $I$ be an ideal, all of whose events $x$ satisfy $|\dn x|\le j$, in a history on $n$ men of width at most $w$, with maximal events $x_1,\ldots,x_\ell$. There are integers $n_i\ge2$ with $\sum_in_i=n$ such that, with $z_i$ the size of $E_i$ (as above), $h_i=j-z_i$ and $u_i=C(n_i)-z_i$, the following holds. For $i\ne i'$ let $v_{ii'}$ be the number of events of $I$ lying below exactly the maxima $x_i$ and $x_{i'}$. Then there are integers $p_{ii'},p_{i'i}\ge1$ (when $v_{ii'}>0$) with $\sum_{i'}p_{ii'}\le n_i$ for each $i$, $\sum_{i'}v_{ii'}\le h_i$, $v_{ii'}\le C(p_{ii'}+p_{i'i})-(C(p_{ii'})-u_i)_+-(C(p_{i'i})-u_{i'})_+$, and $v_{ii'}\le2$ if $p_{ii'}+p_{i'i}=3$. Consequently
\[
 |I|\le\sum_iz_i+\min\Bigl(\Bigl\lfloor\tfrac12H\Bigr\rfloor,\ H-\max_ih_i,\ \Bigl\lfloor\tfrac13(H+\Pi)\Bigr\rfloor\Bigr),\qquad H=\sum_ih_i,
\]
where $\Pi$ is the largest value of $\sum v_{ii'}$ over all integer families $(p,v)$ satisfying these constraints (several edges between the same two maxima allowed).
\end{lemma}
\begin{proof}
For a nonempty set $S$ of maxima let $I_S$ be the set of events of $I$ lying below exactly the maxima in $S$; $I_{\{i\}}=E_i$. If $f\in I_S$, $g\in I_{S'}$ and $f<g$, then $S'\subseteq S$; so the sets $I_S$ are order-convex, sets of equal size $|S|$ are mutually incomparable, and the union of the $I_S$ with $|S|\ge2$ is an ideal. Run this ideal first and call the matching after it the \emph{cut}. For each man whose last event in $I$ lies in $I_S$, give him a \emph{label} in $S$; give idle men any label, and let $n_i$ be the number of men with label $i$. A man taking part in $E_i$ has his last event above it, in some $I_S$ with $\varnothing\ne S\subseteq\{i\}$, so he has label $i$; in particular $n_i\ge2$. Likewise the men of $I_{\{i,i'\}}$ have labels $i$ or $i'$. Take $f\in I_{\{i,i'\}}$ and a chain of covers from $f$ to $x_i$; the sets of maxima above its events decrease from $\{i,i'\}$ to $\{i\}$, so some cover joins an event of $I_{\{i,i'\}}$ to one of $E_i$ and shares a man, who has label $i$. So $I_{\{i,i'\}}$, if nonempty, contains $p_{ii'}\ge1$ men of label $i$ and $p_{i'i}\ge1$ of label $i'$. The sets $I_{\{i,i'\}}$ are mutually incomparable, so their supports are disjoint and $\sum_{i'}p_{ii'}\le n_i$. The sets $E_i$ and $I_{\{i,i'\}}$ lie in $\dn x_i$, so $\sum_{i'}v_{ii'}\le h_i$.

Let $v=v_{ii'}$, $p=p_{ii'}$, $p'=p_{i'i}$. The set $I_{\{i,i'\}}$ can be run as the last block before the cut, and $E_i$ as the first block after it; each uses the women held at the cut by its men (Lemma~\ref{u-lem:link}(a)). Consider the $p+p'$ men of $I_{\{i,i'\}}$ and their partners at the cut, and the pairs among them other than the cut pairs, $2C(p+p')$ in number. Reading $I_{\{i,i'\}}$ backwards from the cut, each event gives at least two such pairs that end before the cut, all distinct, so $2v$ is at most the number of these pairs that do not occur after the cut. Reading $E_i$ forwards from the cut, its events form at least $2z_i$ new pairs among the $n_i$ men of label $i$ and their partners at the cut, of which at most $2C(n_i)-2C(p)$ lie outside the square of the $p$ men of label $i$ in $I_{\{i,i'\}}$; so at least $2(C(p)-u_i)$ of them lie in that square, and they cannot end before the cut. The same holds for $i'$ with a disjoint square. This gives the bound on $v$; on three men Lemma~\ref{u-lem:link}(a) gives $v\le2$.

Finally, with $X_2=\sum_{i<i'}v_{ii'}\le\Pi$ and $X_3$ the number of events below at least three maxima, $\ell j\ge\sum_i|\dn x_i|\ge\sum_iz_i+2X_2+3X_3$, so $X_2+X_3\le\frac13(H+X_2)$; together with the two bounds of Lemma~\ref{u-lem:short} this proves the claim.
\end{proof}

The bound of Lemma~\ref{u-lem:two} is stated with the actual sizes $z_i$. Let $j\le16$. Raising some $z_i$ by one, as long as $z_i<\min(j,c_i)$, lowers $h_i$ and $u_i$ by one; before the step $z_i\le\min(j,c_i)-1$, so $u_i\ge1$ and $z_i\le15$. The edge bound at an edge with $p$ men of label $i$ drops only if $C(p)\ge u_i$ for the old value of $u_i$. If $n_i\le5$, this forces $p\ge2$ (for $n_i=3$, $u_i\ge2$ and $p=3$), and at most two such edges fit into $n_i$ slots. If $n_i\ge7$, then $u_i\ge C(n_i)-15>C(\lfloor n_i/3\rfloor)$, so three such edges would not fit. If $n_i=6$ and $u_i\ge2$, such edges have $p\ge3$ and at most two fit; if $n_i=6$ and $u_i=1$, then $z_i=14$ and the edges at $i$ carry at most $h_i\le j-14\le2$ events, so at most two of them are nonempty. Lowering each nonempty edge whose bound drops by one, and otherwise one edge at $i$ by one if the incidence budget requires it, gives a feasible family, so $\Pi$ drops by at most two. Hence $\sum z_i+\lfloor(H+\Pi)/3\rfloor$ and $2\sum z_i+\Pi$ do not decrease, and the caps $z_i=\min(j,c_i)$, $h_i=j-z_i$, $u_i=C(n_i)-z_i$ may be used, with the partitions of $n$ into parts $n_i\ge2$. Removing $E_i$ from $I$ leaves an ideal whose events have the same pasts and whose maxima are the other $\ell-1$ maxima; so $|I|$ is also at most $L^\sharp_{\ell-1}+\min_iz_i$, where $L^\sharp_{\ell-1}$ is the largest value obtained with fewer maxima. Let $L^\sharp(n,w,j)$ be the largest resulting bound over all $\ell$ and partitions, capped at $C(n)$.

\begin{lemma}[labels with two men]\label{u-lem:twomen}
In Lemma~\ref{u-lem:two} suppose $n=2\ell$. Let $X_2$ and $X_3$ be the numbers of events of $I$ lying below exactly two, respectively exactly three, of the maxima. Then $2X_2+X_3\le5\ell$, and $\sum_i|\dn x_i|\ge4|I|-8\ell$.
\end{lemma}
\begin{proof}
Use the sets $I_S$, the cut and the labels of the proof of Lemma~\ref{u-lem:two}. Every label has exactly two men, and the two men of label $i$ take part in $E_i=I_{\{i\}}$, which is order-convex on two men and therefore consists of the single swap $x_i$. Call the two women held at the cut by the men of label $i$ the women of label $i$. A man of label $i$ holds one of them at the cut and the other after $x_i$; so, by the absence of returns, every woman he holds before the cut has another label. Run the sets $I_S$ in the order of decreasing $|S|$ (a linear extension, since $f<g$ with $f\in I_S$, $g\in I_{S'}$ gives $S'\subseteq S$) and read the sets with $|S|=2$ and then those with $|S|=3$ backwards from the cut; in this reading every event gives each of its men a woman he has not yet held in the reading, and these partnerships are distinct.

If a man takes part in $e\in I_S$, all later events of his lie in sets $I_{S'}$ with $S'\subseteq S$, and his label lies in $S$. Following a woman held by such a man just after $e$, every man who holds her later, up to the cut, takes part in an event of some $I_{S'}$ with $S'\subseteq S$ or holds her from then on; so she has a label in $S$. In particular, in the backward reading of $I_S$ only women of labels in $S$ occur.

A set $I_{\{i,j\}}$ uses only men of labels $i$ and $j$. At its beginning every participating man holds a woman of the other label, since his woman at the cut has his own label and the block permutes these women; so it uses equally many men of each label: one of each, and then it is a single swap, or two of each, and then we call $\{i,j\}$ a \emph{closed pair}. The sets with $|S|=2$ are mutually incomparable and have disjoint supports, so closed pairs are disjoint and no other set $I_{S'}$ with $|S'|=2$ uses a man of a closed pair. Labels in no closed pair are \emph{ordinary}. A man of a closed pair $\{i,j\}$ who takes part in some $e\in I_S$ with $|S|=3$ also takes part in $I_{\{i,j\}}$, after $e$, so $\{i,j\}\subseteq S$; hence no set $I_S$ with $|S|=3$ uses men of two closed pairs.

Give every man the allowance $\frac52$; the total is $5\ell$.

\emph{Ordinary men.} A swap of a set $I_{\{i,j\}}$ with ordinary $i,j$ has weight two in $2X_2+X_3$; charge one unit to each of its two men. An event of a set $I_S$ with $|S|=3$ that uses only ordinary men has weight one; charge each of its men $\frac12$ for each partnership he forms in the backward reading (at least two per event). A man takes part in at most one set with $|S|=2$ (their supports are disjoint) and at most one with $|S|=3$ (two such sets containing his events would be comparable, hence equal). If he takes part in $I_S$, $|S|=3$, and in $I_{\{i,j\}}$, then $\{i,j\}\subseteq S$; all the women he forms partnerships with in these readings have labels in $S$ other than his own, four women, and they are distinct. So his charge is at most $p+\frac12(4-p)\le\frac52$ with $p\in\{0,1\}$; a man in no such set with $|S|=3$ is charged at most one.

\emph{A closed pair $\{i,j\}$} with $v$ events in $I_{\{i,j\}}$. Among the sixteen pairs of its four men and four women, four are formed at the cut, four by $x_i$ and $x_j$, and at least $2v$ in the backward reading of $I_{\{i,j\}}$; so at most $8-2v$ remain for the sets $I_S$, $|S|=3$, that use men of the pair. Such a set has $S=\{i,j,k\}$; let it use $a$ men of the pair and $b\le2$ men of label $k$. The men of label $k$ take part in no set with $|S'|=2$: it would be $\{i,k\}$ or $\{j,k\}$, which uses a man of the closed pair. After $I_S$ the men of the pair take part only in $I_{\{i,j\}}$, $x_i$, $x_j$, and those of label $k$ only in $x_k$, so in the backward reading of $I_S$ the women are $a$ of labels $i,j$ and $b$ of label $k$; a man of label $k$ forms no partnership with a woman of label $k$, so at most $2ab$ partnerships cross between the two groups. These sets are pairwise disjoint (index sets of equal size), so $\sum a\le4$, and their events number at most $\sum ab+4-v$. With the weight $2v$ of $I_{\{i,j\}}$ we have to pay at most $v+4+\sum ab$ from the allowance $10$ of the four men of the pair and $\frac52\sum b$ of the men of label $k$, who are charged nothing else. If $v\le3$: at most one summand has $a\ge3$, so $\sum(a-\frac52)b\le3$ and $v+4+\sum ab\le7+v+\frac52\sum b\le10+\frac52\sum b$. If $v=4$, no pair of the square is left, so in the backward reading of each such $I_S$ every man of the pair ends with a woman of label $k$ and every man of label $k$ with a woman of the pair; hence $a=b$, $ab\le2b$, and $8+\sum ab\le10+\frac52\sum b$.

Finally $\sum_i|\dn x_i|\ge\sum_iz_i+2X_2+3X_3+4(|I|-\ell-X_2-X_3)=4|I|-3\ell-(2X_2+X_3)\ge4|I|-8\ell$, since $\sum_iz_i=\ell$.
\end{proof}

\begin{lemma}[consecutive thresholds]\label{u-lem:F}
Let $4\le n\le16$ and $1\le t\le16$. For each $\ell\le\min(w,\lfloor n/2\rfloor)$, each partition $(n_i)$ of $n$ into $\ell$ parts $n_i\ge2$ and each $x$ with $\ell\le x\le$ the bound of Lemma~\ref{u-lem:two} for this partition (as capped above, and with $L^\sharp_{\ell-1}+\min_iz_i$ and $C(n)$), put, with the caps $S=\sum_iz_i$ and $\Pi$,
\[
 A=\max\bigl(2x-S,\ 3x-2S-\Pi,\ [4x-8\ell\ \text{if}\ 2\ell=n]\bigr),\qquad b=\min\bigl(x,\ \ell(t-1)+x-A\bigr),
\]
and call the case \emph{permitted} if $b\ge x-\ell$. Let $F_0=0$ and let $F_t(u)$ be the largest of $0$ and the values
\[
 \min_{0\le j<t}\Bigl(F_j(b)+(t-j)x-\bigl(A-\ell(j+1)\bigr)_+\Bigr)
\]
over the permitted cases with $x\le u$, each $F_j$ being extended by its largest value beyond its domain. Then $\sum_{i=1}^tm_i\le F_t(m_t)$ for every history on $n$ men of width at most $w$.
\end{lemma}
\begin{proof}
Let $x=m_t>0$, $I=I_t$ with $\ell$ maxima and the partition of the labels of Lemma~\ref{u-lem:two}; then $x$ is at most the bound of that partition, and $\ell\le x$. Put $D=\sum_i|\dn x_i|$. As in the proof of Lemma~\ref{u-lem:two}, $D\ge2x-S_0$ and $D\ge3x-2S_0-P_0$ with the actual totals $S_0=\sum_i|E_i|$ and $P_0=X_2$, and by the monotonicity shown above (valid for $t\le16$) these are at least $2x-S$ and $3x-2S-\Pi$; if $2\ell=n$, $D\ge4x-8\ell$ by Lemma~\ref{u-lem:twomen}. So $D\ge A$. The $x-m_{t-1}$ events with $|\dn y|=t$ are maximal, so $x-\ell\le m_{t-1}$ and $D\le\ell(t-1)+x-m_{t-1}$, which gives $m_{t-1}\le b$; the case is permitted. For $0\le j<t$, $\sum_{i=j+1}^t(x-m_i)=\sum_{y\in I}(|\dn y|-j-1)_+\ge\sum_i(|\dn x_i|-j-1)_+\ge(D-\ell(j+1))_+\ge(A-\ell(j+1))_+$, since an event with $|\dn y|=d\le t$ is missing from exactly $(d-j-1)_+$ of the ideals $I_{j+1},\ldots,I_t$. By induction $\sum_{i\le j}m_i\le F_j(m_j)\le F_j(b)$ ($F_j$ is nondecreasing and $m_j\le m_{t-1}\le b$), so $\sum_{i\le t}m_i\le F_j(b)+(t-j)x-(A-\ell(j+1))_+$ for every $j<t$.
\end{proof}

For a threshold $T\ge0$ let $\Omega(n,w,T)$ be an upper bound for $\sum_{j<T}m_j$, valid for every history on $n$ men of width at most $w$ and hence also for its reversal. Two choices are used: the \emph{basic} one, $\sum_{j<T}L(n,w,j)$; and, for $4\le n\le16$ and $T\ge2$, the \emph{refined} one, $F_t(\infty)+\sum_{j=t+1}^{T-1}L(n,w,j)$ with $t=\min(T-1,16)$, where $F$ is the function of Lemma~\ref{u-lem:F} (at $n=16$ the refined values at $(w,T)=(6,14)$, $(7,13)$ and $(8,13)$ are $317$, $283$ and $288$; \code{strengthen.py} asserts them). Put
\[
 R(n,w,r,T)=nrT-\tfrac12nr(r+1)-2\,\Omega(n,w,T).
\]

\begin{lemma}[shortfall inequality]\label{u-lem:pad}
For every history on $n$ men of width at most $w$, every $r\ge1$ and every integer $T\ge0$,
\[
 Z_r\ge2R(n,w,r,T)+(m+r+1-2T)\sum_y(r-d_y)_+ .
\]
\end{lemma}
\begin{proof}
Fix a line $y$ of length $d$ with events $y_1<\cdots<y_d$, put $u=(d-r)_+$, and for an event $e$ not designating $y$ let $a_e$ and $b_e$ be the numbers of events of the line below and above $e$; then $d(e,y)=d-a_e-b_e$. We have $(r-d(e,y))_+\ge(r-d)_++(a_e-u)_++(b_e-u)_+$: for $d\le r$ both sides equal $r-d+a_e+b_e$; for $d>r$ the left side is $(a_e+b_e-u)_+$, and the right side is at most this in each of the cases $a_e,b_e\ge u$; $a_e\ge u>b_e$; $a_e,b_e<u$. There are $m-d$ events not designating $y$. The sum over $e$ of $(b_e-u)_+$ counts the pairs $(e,i)$ with $i\le d-u=\min(d,r)$ and $e<y_i$, that is, the events of $\dn y_i$ off the line, $|\dn y_i|-i$ of them. So the line contributes at least
\[
 (r-d)_+(m-d)+\sum_{i\le\min(d,r)}(|\dn y_i|-i)+\sum_{i\le\min(d,r)}(|\up y_{d+1-i}|-i).
\]
Write $|\dn y_i|-i\ge(T-i)-(T-|\dn y_i|)_+$. For $d<r$ add and subtract the terms $T-i$ for $d<i\le r$; since $(r-d)(m-d)-2\sum_{i=d+1}^r(T-i)=(r-d)(m+r+1-2T)$, the line contributes at least $2\sum_{i=1}^r(T-i)+(m+r+1-2T)(r-d)_+$ minus the deficits $(T-|\dn y_i|)_+$ and $(T-|\up y_i|)_+$. The first term summed over the $n$ lines is $2nrT-nr(r+1)$. Every event is on two lines, so the deficits of the pasts sum to at most $2\sum_e(T-|\dn e|)_+=2\sum_{j<T}m_j\le2\Omega(n,w,T)$; the same holds for the futures by reversal of time, which gives again a history on $n$ men of width at most $w$.
\end{proof}

\subsection{Pair caps}\label{u-sec:pairs}
For a function $q$ of line lengths let $\mathcal M_{n,m}(q)$ be the largest value of $\sum_yq(d_y)$ over $n$ integers $0\le d_y\le n-1$ with sum $2m$; it is computed by a max-plus recursion that adds one line at a time. For $r\ge1$ choose $T$ as the largest integer in $[0,\min(\lfloor m/2\rfloor,2n)]$ that maximizes $R(n,w,r,T)$ among the values with $R>0$, and put $p=m+r+1-2T$; if there is no positive value, put $R=p=0$. By Lemmas~\ref{u-lem:identities}, \ref{u-lem:row} and~\ref{u-lem:pad},
\begin{equation}\label{u-eq:pair}
 4U\le r(n-2)m-2R+\mathcal M_{n,m}\bigl(L_{n,r}(d)-p(r-d)_+\bigr).
\end{equation}

\emph{Sixteen couples} (program \code{paircap.py}): $n=16$, refined $\Omega$, $r=5$ and $r=6$, the refined allowance only at $r=6$. A third estimate averages the two: $4U\le\mathcal M_{16,m}((2Q_5+3Q_6)/5)$, where $Q_r(d)$ is the summand of~\eqref{u-eq:pair} including the share $(14rm-2R)/16$ of the constant; in this average alone, at width eight, the threshold for $r=6$ is capped at $14$ and its $R$ and $p$ recomputed (Lemma~\ref{u-lem:pad} holds for every $T$). The pair cap $U_m$ is the least of the three bounds and $C(m)$.

\emph{Eleven couples and fewer, and the links in Section~\ref{u-sec:triples15}} (program \code{fifteen/bounds/counts.py}): basic $\Omega$, $2\le r\le\min(4,n-4)$, the refined allowance for populations up to $11$; the pair cap is the least of the bounds and $C(m)$. For $12\le n\le15$ the pair cap is the one of Lemma~\ref{u-lem:caps15}.

\subsection{Triple caps at sixteen couples}\label{u-sec:triples16}
Here $n=16$ and $w\le8$; the program is \code{cross.py} with the data \code{cross.json}, and $\Omega$ is refined.

\textbf{Tuples of windows:} For a tuple $p=(a_1,\ldots,a_j)$ of parameters let $W_p$ be the number of ordered tuples of windows of these parameters such that every event of each window is incomparable with every event of every other. Then $W_\varnothing=1$, $W_{(0)}=2m$, $W_{(0,0)}=8U$ and $W_{(0,0,0)}=48V$ (each event has two designations). Only $j\le3$ is used. The hulls of the windows of such a tuple are mutually incomparable (Lemma~\ref{u-lem:link}(b)), so by Lemma~\ref{u-lem:window}(a) their supports are disjoint with at least $a_i+2$ men each, and the common link of the tuple is a history on at most $N=16-2j-\sum a_i$ men of width at most $\min(w-j,\lfloor N/2\rfloor)$; if $N<0$ then $W_p=0$. Regard every common link as a history on exactly $N$ lines (adding empty lines). By Lemma~\ref{u-lem:window}(c), $W_{(p,d)}$ is the number of windows of parameter $d$ in these links, summed over the tuples counted by $W_p$. Put
\[
 T_{p,0}=NW_p,\quad T_{p,d+1}=W_{(p,d)}-W_{(p,d+1)},\quad h_{p,d}=T_{p,d}-T_{p,d+1};
\]
$T_{p,d}$ is the number of pairs (tuple, line) with line length at least $d$, and $h_{p,d}$ the number with length exactly $d$. A line of a link on $N$ men has at most $N-1$ events, so $T_{p,N}=0$.

\textbf{Valid forms:} The following linear forms in the numbers $W_p$ are nonnegative for every history with $m\ge m_0$; their names are those of \code{cross.json}.
\begin{itemize}
\item \code{line d p} ($|p|\le2$, $0\le d<N$): $h_{p,d}\ge0$.
\item \code{row r p} ($|p|\le1$): $\sum_dh_{p,d}L_{N,r}(d)-\frac12W_{(p,r,0)}\ge0$, by Lemma~\ref{u-lem:row} in each link ($\frac12W_{(p,r,0)}$ is the sum of $B_r$ over the links).
\item \code{main r j}: with $Z_{\varnothing,r}=\frac12(W_{(r,0)}-W_{(0,0)})+7rW_{(0)}$ and $\Delta_{\varnothing,r}=\sum_d(r-d)_+h_{\varnothing,d}$, the form $Z_{\varnothing,r}-2R(16,w,r,j)-(m_0+r+1-2j)\Delta_{\varnothing,r}\ge0$. Indeed $Z_{\varnothing,r}=Z_r$ by the pair identity, $\Delta_{\varnothing,r}=\sum_y(r-d_y)_+\ge0$, and Lemma~\ref{u-lem:pad} applies with $m\ge m_0$.
\item \code{local b r tau u}: for $p=(b)$ and $N=14-b$, put $Z_{p,r}=\frac12(W_{(p,r,0)}-W_{(p,0,0)}+r(N-2)W_{(p,0)})$, the sum of $Z_r$ over the links of the windows of parameter $b$ by the pair identity in each link, and $\Delta_{p,r}=\sum_d(r-d)_+h_{p,d}$. With $t=\min(w-1,\lfloor N/2\rfloor)$, $R_i=R(N,t,r,i)$ and $\rho=\max_{0\le i\le N}R_i$, let $\gamma$ be the largest number such that
\[
 \max\Bigl(0,\max_{0\le i\le N}\bigl(2R_i+(z+r+1-2i)\kappa\bigr)\Bigr)+\tau f(z)\ge2\rho+\gamma\kappa,\qquad f(z)=(22-z)_+,
\]
for all integers $1\le\kappa\le rN$ and $z\ge\lceil(rN-\kappa)/2\rceil$. In a link with $z$ events and line deficit $\kappa=\sum_y(r-d_y)_+$, the line lengths sum to $2z$, so $\kappa\ge rN-2z$; Lemma~\ref{u-lem:pad} in the link bounds $Z_r$ of the link below by the maximum on the left; for $\kappa=0$ the inequality holds since $Z_r\ge2\rho$; and the left side is nondecreasing in $z$ from $z=22$ on, so finitely many $z$ suffice. Summing over the windows of parameter $b$ gives the form $Z_{p,r}+\tau\Phi_b(\beta)-2\rho W_{(b)}-\gamma\Delta_{p,r}\ge0$, where $\Phi_b(\beta)$ is the bound for $\sum f(z)$ over these windows given below, with $\beta=(u-b)/\lfloor(u-4)/2\rfloor$ and $7\le u\le15$. For $\tau=0$ the term $\Phi$ is absent and $b\le10$.
\end{itemize}

\textbf{The fee:} Let $0\le b\le4$. At $n=16$ and $r=5$, $s=9$, $A(9)=58$ and $C(9)=36$. On a line of length $d$ the windows of parameter $5$ form $g_d=\max(0,\lfloor(d-4)/2\rfloor)$ groups $\{0,1\},\{2,3\},\ldots$, the last one possibly single; group $i$ covers the $\min(7,d-2i)$ events from position $2i$ on. If a window $\omega$ of parameter $b$ with link size $z$ lies inside a window of the group, that window's link lies in $\operatorname{lk}\omega$; so a pair has total at most $z+36=58-(22-z)$ and a single window at most $z$, and the group stays at least $f(z)$ below its allowance. Assign the window of parameter $b$ starting at position $\lfloor(d-b)v\rfloor$ to group $\lfloor g_dv\rfloor$, for $v\in[0,1)$; the program checks on the $(d-b)g_d$ equal subintervals of $[0,1)$ that the group covers the window, and then it lies inside one window of the group, since a window of at most five events inside seven consecutive events lies in the first six or the last six. Each group receives a set of $v$ of measure $1/g_d$, so the line stays below its allowance by at least $g_d/(d-b)$ times the sum of $f$ over its windows of parameter $b$. Since $f\le22$ and the slack of every line is nonnegative, for every $\beta>0$
\[
 \sum_\omega f(z_\omega)\le\Phi_b(\beta)=\beta D_{\varnothing,5}+22\sum_dh_{\varnothing,d}\bigl((d-b)_+-\beta g_d\bigr)_+,
\]
where $D_{\varnothing,5}=\sum_dh_{\varnothing,d}L_{16,5}(d)-B_5$ is the total slack of the row inequality.

\textbf{Complete swap histories:} If $m=120$, every event is a swap and every man has fifteen events, so every man is designated by all his events and his line is his whole chain. For a line $y$ of length $d$ with events $y_1<\cdots<y_d$ and an event $e$ off the line let $a_e$ and $b_e$ be the numbers of events of the line below and above $e$, so that $d(e,y)=d-a_e-b_e$; let $H_r(y)$ be the number of pairs of a set of $r+1$ consecutive events of the line and an event off the line strictly between its first and last event.

\begin{lemma}[line identity; proved by hand]\label{u-lem:lineid}
In a history in which every event is a swap, the contribution of a line $y$ of length $d$ to $Z_r$ is
\[
 (r-d)_+(m-d)+\sum_{i=1}^{\min(r,d)}\bigl(|\dn y_i|+|\up y_{d+1-i}|-2i\bigr)+H_r(y).
\]
Moreover $H_r(y)\ge H_1(y)$ if $d>r$, and $H_r(y)\ge H_1(y)-(m-d)$ otherwise.
\end{lemma}
\begin{proof}
Let $d\ge r$, $u=d-r$, and $e$ off the line. Among the first $r$ events of the line, $(b_e-u)_+$ lie above $e$; among the last $r$, $(a_e-u)_+$ lie below $e$; and the number of sets of $r+1$ consecutive events with $e$ strictly between the first and the last is $(\min(a_e,u)+\min(b_e,u)-u)_+$. These add to $(a_e+b_e-u)_+=(r-d(e,y))_+$, and $|\dn y_i|-i$ (respectively $|\up y_{d+1-i}|-i$) counts the events off the line below the $i$-th event (above the $i$-th event from the end). If $d<r$ there are no such sets, and $r-d(e,y)=(r-d)+a_e+b_e$. If $d>r$, an event counted in $H_1(y)$ lies between two consecutive events of the line, and these lie in a set of $r+1$ consecutive events; this gives an injection. If $d\le r$, then $H_r(y)=0$ and $H_1(y)\le m-d$.
\end{proof}

For a history and $j\ge1$ let $I_j$ be the ideal of the events whose inclusive past has at most $j$ events, $x_j=|I_j|$, and $n_j$ the number of men taking part in $I_j$. For a width cap $w$ let $F(n,w,t,u)$ be the bound computed by the function \code{get} of \code{sixteen/bounds/active.py}: $F=0$ if $t=0$ or $n<2$, and otherwise $F(n,w,t,u)$ is the largest of $F(n-1,w,t,u)$ and the values $2x-n+F(n,w,t-1,b)$ over the permitted cases $(x,b)$ of Lemma~\ref{u-lem:F} with $x\le u$ (for $n=2,3$ the cases with one maximal element and capacities one and two).

\begin{lemma}[active men; proved by hand]\label{u-lem:active}
In a history on at most $n$ men of width at most $w$ in which every event is a swap, $\sum_{j=1}^t(2x_j-n_j)\le F(n,w,t,x_t)$. Hence, if all $n$ men take part, then for $r\ge2$ and $1\le T\le n$, with
\[
 Y(n,w,r,T)=n\Bigl((r-1)T-\tfrac{r(r+1)}2+1\Bigr)-F(n,w,T-1,\infty),
\]
the sum over the lines of $\sum_{i=2}^{r}(\bar p_i-i)$ is at least $Y(n,w,r,T)$, where $\bar p_i=|\dn y_i|$ for $i\le d$ and $\bar p_i=T$ for $i>d$; the same holds for the inclusive futures $|\up y_{d+1-i}|$.
\end{lemma}
\begin{proof}
$2x_j-n_j$ counts the appearances of men in events of $I_j$ other than the first appearance of each man. If $n_t<n$, the ideal $I_t$ is a history on fewer men with the same ideals $I_j$, $j\le t$. If $n_t=n$, the case $(x_t,b)$ is permitted with $x_{t-1}\le b$ by Lemma~\ref{u-lem:F}, whose proof needs all men in $I_t$; the first claim follows by induction on $t$ and $n$. For the second, the terms $T-i$ for $2\le i\le r$ give the first term of $Y$ on each line, and $\sum_{i\ge2}(T-|\dn y_i|)_+=\sum_{j=1}^{T-1}\#\{i\ge2:\ |\dn y_i|\le j\}$, summed over the lines, is $\sum_{j<T}(2x_j-n_j)\le F(n,w,T-1,\infty)$.
\end{proof}

\begin{lemma}[two inequalities at $m=120$; computer-assisted, \code{active.py}]\label{u-lem:tail}
Let $m=120$ and let the width be at most $w\in\{6,7,8\}$. Then $Z_5-Z_1\ge2Y_w$ with $(Y_6,Y_7,Y_8)=(234,219,205)$. For a window $\omega$ of parameter $3$ let $h_d$ be the number of the eleven lines of $\operatorname{lk}\omega$ (the men outside the hull of $\omega$) that have $d$ events in $\operatorname{lk}\omega$; then $Z_3-Z_1$, computed in $\operatorname{lk}\omega$ on these eleven lines, is at least $72-7h_0-15h_1-8h_2-52h_3$.
\end{lemma}
\begin{proof}
By Lemma~\ref{u-lem:lineid}, subtracting the identity for $r=1$ and replacing the missing terms by $T$ as in Lemma~\ref{u-lem:active}, a line of length $d\ge1$ contributes to $Z_r-Z_1$ at least its sums of $\bar p_i-i$ and of the corresponding future terms over $2\le i\le r$, plus $c_r(d,m,T)$, where $c_r=0$ for $d>r$ and $c_r=(r-d)(m+r+1-2T)-(m-d)$ for $1\le d\le r$; a line without events contributes exactly $(r-1)m$. In the whole history all sixteen lines have fifteen events, so $Z_5-Z_1\ge2Y(16,w,5,13)$ by Lemma~\ref{u-lem:active}, and the function \code{best} of \code{active.py} gives the three values. The link of $\omega$ is an order-convex swap history on $q\le11$ men of width at most $\min(5,\lfloor q/2\rfloor)$, with between $\lceil q/2\rceil$ and $\binom q2$ events; the function \code{local} checks, for $q=0,2,\ldots,11$ and the maximizing $T$, that $2Y+2z(11-q)\ge72-7(11-q)$ for the least number $z$ of events, and that $c_3(d,z,T)\ge-15,-8,-52$ for $d=1,2,3$ at the worst end of the range of $z$.
\end{proof}

In the notation of the valid forms the two inequalities are $\frac12(W_{(5,0)}-W_{(1,0)})+28W_{(0)}-2Y_wW_\varnothing\ge0$ and $\frac12(W_{(3,3,0)}-W_{(3,1,0)})+9W_{(3,0)}-72W_{(3)}+7h_{(3),0}+15h_{(3),1}+8h_{(3),2}+52h_{(3),3}\ge0$, by the pair identity in the whole history and in the links of the windows of parameter $3$; they are the forms \code{tail 5} and \code{tail 3 3} of \code{cross.py}, allowed only with $m_0=120$.
\textbf{Complete histories with at least $117$ events:} For the whole event order of a history on sixteen men and $117\le m\le120$ the following lemma gives smaller caps. Here the designations are arbitrary (two men of each event), the line of a man consists of his designated events, the \emph{rank} of an event $e$ is $|\dn e|$ and its \emph{reverse rank} is $|\up e|$. Every man has at most fifteen events, the lines have $2m$ events in all, so every line has at least $d=15-2(120-m)\ge9$ events. Let $H_r$ be the number of pairs of a set of $r+1$ consecutive events of a line and an event off the line strictly between its first and last event, and put $Z_0=H_0=0$.

\begin{lemma}[caps for complete histories; computer-assisted, \code{sixteen/complete/check.py}]\label{u-lem:complete}
Let $P$ be the event order of a genuine history on sixteen men (all its events, not a selection) with $117\le m\le120$ events. Then $a_2\le U'_m$ and $a_3\le V'_m$, where
\begin{center}
\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$m$ & $Z_5\ge$ & $Z_5-Z_1\ge$ & $Z_6\ge$ & $Z_6-Z_1\ge$ & $U'_m$ & $V'_m$\\
\midrule
117 & 448 & 411 & 748 & 709 & 3{,}038 & 29{,}300\\
118 & 467 & 434 & 795 & 738 & 3{,}057 & 29{,}554\\
119 & 508 & 468 & 838 & 771 & 3{,}078 & 29{,}751\\
120 & 552 & 512 & 892 & 814 & 3{,}097 & 29{,}876\\
\bottomrule
\end{tabular}
\end{center}
and the four middle columns are lower bounds that hold for every choice of the designations.
\end{lemma}

\begin{proof}
\emph{The identity.} The proof of Lemma~\ref{u-lem:lineid} uses only that a line is a chain and that the events of a line below (above) an event off the line form an initial (final) segment; so for lines of designated events and $r\in\{5,6\}$, $b\in\{0,1\}$,
\[
 Z_r-Z_b=\sum_{\text{lines}}\ \sum_{k=b+1}^{r}\bigl(p_k+q_k-2k\bigr)+H_r-H_b,
\]
where $p_k$ is the rank of the $k$-th event of the line and $q_k$ the reverse rank of the $k$-th event from the end (all lines have more than $r$ events). We bound the sum of the terms $p_k-k$, with ranks below a threshold $T\le17$, together with the part of $H_r-H_b$ that we can attribute to the events of rank below $T$, from below; by symmetry the same bound holds for the terms $q_k-k$ and reverse ranks, and the two parts of $H_r-H_b$ are distinct (see below). Replacing every rank at least $T$ by $T$ only lowers the sum.

\emph{Regular events.} Work through the events of rank $t<T$. Call such an event \emph{regular} if it is a swap and the preceding event of each of its two men, if any, is a swap. Let $k,l$ be its positions on the two lines and $i,j$ the ranks of the preceding events on these lines ($0$ if there is none). Its strict past is the union of the two preceding inclusive pasts, so $t\le i+j+1$. The case $i=j=t-1>0$ repeats a swap. The case $0<i=j-1$, $j=t-1$ is impossible: the two preceding swaps would be related by a cover and share a third man, and the three swaps on these three men return a partner. Suppose $i>0$ and $t>j+1$, and put $a=t-i$. The event $y$ of rank $i$ on the first line is not below the preceding event on the second line and is off the second line; at most $t-1-i$ earlier events of the second line lie outside $\dn y$, so its event at position $l-a$, if $l>a$, lies below $y$. Choosing the first event of a set of $r+1$ consecutive events of the second line between positions $l-r$ and $l-a$, the event $y$ lies strictly inside at least $\max(0,\min(d-l+1,r-a+1,l-a))$ such sets; for $b=1$ one of them is lost when $a=1$, since then $y$ lies in the last gap. If $a=1$ and $j>0$, the preceding swap on the second line lies strictly below $y$ and is not covered by $y$: otherwise it and $y$ share a third man with no event between them on his line; the earlier swap gives this man the partner of the second man, $y$ gives her to the first man, and the current swap gives her back to the second man, a return. So an event strictly between these two swaps is a second witness in the same gap with the same count. This gives the charge
\[
 h(i,k,j,l)=\bigl(1+\mathbf 1_{a=1,\,j>0}\bigr)\max\bigl(0,\min(d-l+1,r-a+1,l-a)-b\,\mathbf 1_{a=1}\bigr)
\]
(zero outside the stated conditions), and $h(j,l,i,k)$ for the other direction. A pair of a witness and a line is charged at most once, since the current event is the first event of the line strictly above the witness, and the two witnesses of one line are distinct; uncharged pairs contribute nonnegatively since $d>r$.

\emph{Irregular events.} At a longer rotation, and at a swap whose preceding event on one of its lines is a longer rotation designating that line (type~I), nothing is charged. The other irregular events (type~II) are swaps for which the preceding event of one of the men is not on his line. With $G(k)=\max(0,\min(d-k+1,r,k-1)-b)$, a skipped preceding event earns $G(k)$ in the gap before position $k$ ($t>i+1$ then). If both lines have one, charge $G(k)+G(l)$. If only the first has one, call it $u$; if $t=j+1$ the preceding swap of the second line lies strictly above $u$ and in the same gap, and we charge $2G(k)$; if $t>j+1$, then $u$ is a witness on the second line of rank at least $i+1$, and we charge $G(k)+\min\{G(l),\max(0,\min(d-l+1,r-t+i+2,l-t+i+1))\}$; symmetrically for the second line alone. At every event the least of the permitted charges is used. Again the current event is the first event of the line strictly above each witness.

\emph{Both directions.} A witness has rank at most $15$, and it does not also have reverse rank at most $15$: otherwise its link has $z\ge m-29\ge88$ events; thirteen men carry at most $78$ events, so the witness is a swap and its link uses the fourteen other men. Run the strict past, the link, the swap and the strict future in this order, and regard the fourteen link men and their women as a square. Reading the past backwards and the future forwards from the middle, on a side with $q$ new partnerships inside the square at most $2+q$ inside men ever take an outside partner, each of them meets at most two outsiders, so there are at most $4(2+q)$ partnerships across and at most two new partnerships outside, at most $5+5q/2$ events on this side; the two values of $q$ sum to at most $182-2z$ since no partnership returns, so $m\le466-4z\le114$, a contradiction. So the charges of the two directions use distinct pairs. A longer rotation with $s$ men yields at most three events of type~I and $s-2$ of type~II, it is charged in at most one direction (its link has at most $78<m-31$ events), and the excesses $s-2$ sum to at most $240-2m$; so over both directions there are at most $6(120-m)$ events of type~I and $2(120-m)$ of type~II.

\emph{The finite check.} Averaging the two directions, the events of rank below $T$ form a flow on the states $(i,k)$ (rank of an event and its position on a line, $1\le k\le15$, $k\le i+1$, and $k=1$ exactly for $i=0$): each event consumes one unit from $(i,k-1)$ and $(j,l-1)$ and produces one at $(t,k)$ and $(t,l)$, with sixteen units at $(0,0)$; the numbers of events of type~I and~II are at most $3(120-m)$ and $120-m$; and the numbers of events of rank at most $u$ and their cumulative sums satisfy the bounds of Lemma~\ref{u-lem:F} (functions \code{transitions} and \code{cumulative} of \code{reserve.py}). The program \code{sixteen/complete/check.py} prices these constraints by the nonnegative multipliers of \code{prices.json} and bounds, in exact integer arithmetic, the sum over the flow of $2(T-t)(\mathbf 1_{b<k\le r}+\mathbf 1_{b<l\le r})-2h(i,k,j,l)-2h(j,l,i,k)$ (with twice the charge of an irregular event in place of the last two terms); subtracted from $32((r-b)T-r(r+1)/2+b)$ this gives the four reserves of the table for each $m$. The pair cap $U'_m$ follows as in Section~\ref{u-sec:pairs} from these reserves with the line allowances of Lemma~\ref{u-lem:row}, maximized over the line lengths, and the triple cap $V'_m$ from the forms of this section with the new lower bounds for $\frac12(W_{(r,0)}-W_{(b,0)})+7(r-b)W_{(0)}$ in place of the forms \code{main}, by the rational verification of \code{cross.py} with the multipliers of \code{dual.json} (scale $10^{16}$). The multipliers were found by linear programming; only the exact check is used.
\end{proof}

Lemma~\ref{u-lem:complete} needs the whole event order: the witnesses and the bound on the number of men's events use all events of the history, so it does not apply to an order formed by a selection of the events of a larger history. The same holds for Lemmas~\ref{u-lem:rooted} and~\ref{u-lem:windows} below.

\textbf{Rooted pasts at $119$ and $120$ events:} For $m\in\{119,120\}$ the reserves of Lemma~\ref{u-lem:complete} can be raised by listing the whole inclusive past of every event of small rank. Here the two designated men of an event are two consecutive men in the cyclic order of its rotation, the same two in both directions of time, and the notation is that of the proof of Lemma~\ref{u-lem:complete}, with $T=17$; every line has at least $d=15-2(120-m)\ge13$ events.

\begin{lemma}[rooted pasts; computer-assisted, \code{sixteen/rooted/past.cpp} and \code{check.py}]\label{u-lem:rooted}
Let $P$ be the event order of a genuine history on sixteen men (all its events, not a selection) with $m\in\{119,120\}$ events. If $m=119$, then $Z_5\ge518$, $Z_5-Z_1\ge506$, $Z_6\ge845$ and $Z_6-Z_1\ge817$; if $m=120$, then $Z_5\ge608$, $Z_5-Z_1\ge583$, $Z_6\ge944$ and $Z_6-Z_1\ge908$. Hence $a_2\le3{,}076$ if $m=119$ and $a_2\le3{,}084$ if $m=120$.
\end{lemma}

\begin{proof}
We keep the identity and the averaging over the two directions of the proof of Lemma~\ref{u-lem:complete}. A witness for a line, at the event at position $k$ of the line, is an event strictly below this event, off the line and outside the inclusive past of the preceding event of the line; if its inclusive past contains $k-a$ earlier events of the line, it is credited
\[
 g(k,a)=\max\bigl(0,\min(d-k+1,\,r-a+1,\,k-a)-b\,\mathbf 1_{a=1}\bigr),
\]
since the first event of a set of $r+1$ consecutive events containing the witness strictly inside ranges from position $k-r$ to $k-a$ within the line, and only $a=1$ gives a witness of $H_1$ (the bound $d-r$ is not needed as $d\ge13$). A witness is used only by the first event of the line strictly above it, and the two directions use distinct witnesses, each of rank at most $15$ in its direction, by the argument of the proof of Lemma~\ref{u-lem:complete}. The new step concerns the events of rank at most a cutoff $S$, with $S=7$ if $m=119$ and $S=9$ if $m=120$.

\emph{Listing the rooted pasts.} The excess of an event is its number of men minus two; the total excess is at most $240-2m$, so for $m=119$ there is one rotation of four men or two of three men, and for $m=120$ every event is a swap. Reverse the inclusive past of an event of rank $t\le S$; it has a unique minimal event, the root. Every cover relation of the order joins two events with a common man, since the order is generated by the comparisons along the lines; so, sorted by height, every event meets the layer immediately before it, and the events of one layer use disjoint men. The program \code{past.cpp} lists all such reversed pasts up to relabeling. It labels the root in cyclic order starting with the designated pair; it builds each next layer from rotations taken in increasing order of their least man in the preceding layer, each starting at that man and continuing on men already used or on new men (named in order of appearance, and not used by another rotation of the same layer), with one branch for each choice of the designated pair of a rotation of more than two men; after each rotation the past may end or a new layer may start. For each woman it keeps the set of men she has been matched with and rejects a return; this is needed because reversal and restriction to an ideal keep the absence of returns. Read in the original direction, each past gives the inclusive past of every event, the exact designated positions and ranks, and, for every witness, the number of earlier events of the line in its past (at most $S-2$ witnesses occur). With the cutoffs $7$ (excess at most $2$) and $9$ (excess $0$) the program writes $327{,}069$ and $56{,}724$ distinct records.

\emph{Transport between pasts.} As in the proof of Lemma~\ref{u-lem:complete}, an event consumes one unit at $(i,k-1)$ and $(j,l-1)$ and produces one at $(t,k)$ and $(t,l)$, with sixteen units at $(0,0)$. An event of rank $t\le S$ also produces a second state on each of its two lines, the pair $(t,k)$ with the label $20j+l+1000\,\mathbf 1_{\text{its inclusive past contains a longer rotation}}+1000\,\mathbf 1_{\text{it is a longer rotation}}$, where $(j,l)$ refers to the other line; for $m=119$ and $t>6$ the term $20j+l$ is replaced by $1$. Each record produces two such states and consumes the states of the preceding events of its two lines; since its rooted past contains their inclusive pasts, their labels are the labels recorded when they were produced. Each longer rotation of rank below $T$ produces a mark for each of its two output states, which a later event whose immediately preceding event on that line is this rotation may consume. All these constraints are one-sided.

\emph{Larger ranks and exceptional events.} For $S<t<T$ the transitions and charges of the proof of Lemma~\ref{u-lem:complete} are kept: a swap whose preceding events are not longer rotations is regular, has $t\le i+j+1$ and satisfies the two exclusions by no return, and for $i>0$ and $t>j+1$ it earns $g(l,t-i)$ on the second line, doubled if $t=i+1$ and $j>0$; symmetrically on the first line. A longer rotation has rank below $T$ in at most one direction, since otherwise its link has at least $m-31$ events on at most thirteen men, who carry at most $78$ events; the same holds for a longer rotation that precedes a priced event. After averaging over the two directions this gives three budgets: the charged excess is at most $120-m$ (at exact ranks the excess of the root, at larger ranks one unit per longer rotation, which then earns no credit); at most $2(120-m)$ swaps immediately follow, on a line it designates, a longer rotation (each consumes one mark; at exact ranks the marks of a preceding longer rotation may be consumed even if it is not immediate, outside the budget); and at most $120-m$ swaps have a skipped preceding event on a line (a preceding rotation skips at most its excess of lines). At exact ranks the second budget is used before the third. At larger ranks a skipped predecessor without an immediately preceding designated longer rotation uses the type~II charges of Lemma~\ref{u-lem:complete}; an immediately preceding designated longer rotation, with the other line not skipped, allows $t\le i+j+1$ and the ordinary credits without doubling; if the other line is skipped, both budgets are used and nothing is credited; on a skipped line $t>j+1$. This covers every event.

\emph{The finite check.} The program \code{sixteen/rooted/check.py} takes, for each state, consumption minus production, the bounds of Lemma~\ref{u-lem:F} on the numbers of events of rank at most $u$ and on their cumulative sums for every $u<T$, and the three budgets, and prices them by nonnegative integers at scale $10^9$ (files \code{119\_5\_0.json}, \ldots, \code{120\_6\_1.json}, one for each $m$, $r\in\{5,6\}$ and $b\in\{0,1\}$); records with the same coefficient row are merged, keeping the largest objective coefficient. For every transition ($225{,}631$ rows at $m=119$, $35{,}140$ at $m=120$) it computes the shortfall of the priced row from the objective coefficient $2(T-t)(\mathbf 1_{b<k\le r}+\mathbf 1_{b<l\le r})-2h$, where $h$ is the sum of the credits on the two lines; the largest shortfall, at most two units, is multiplied by $m$ and added, since there are at most $m$ events on average over the two directions. Dividing by the scale, rounding down (the window differences are integers) and subtracting from $32((r-b)T-r(r+1)/2+b)$ gives the eight reserves, and the pair caps follow from them as $U'_m$ in Lemma~\ref{u-lem:complete} (output \code{results/sixteen\_rooted.out}). The prices were found by linear programming; only the exact check is used.
\end{proof}

\textbf{Triples from window sizes:} We keep the designations of Lemma~\ref{u-lem:rooted}; an event is \emph{off} a line if it is not designated there, even if it uses that man. The \emph{size} of a window is the number of events of its link. We use the numbers $W_p$, the links on $N$ lines and the numbers $h_{p,d}$ of Section~\ref{u-sec:triples16}, the allowances $L_{n,r}(d)$, and $s=n-r-2$, $C(s)$, $A(s)$ of Lemma~\ref{u-lem:row}.

\begin{lemma}[triple caps from window sizes; computer-assisted, \code{sixteen/windows/check.py}]\label{u-lem:windows}
Let $P$ be the event order of a genuine history on sixteen men (all its events, not a selection) with $117\le m\le120$ events. Then $a_3\le29{,}098$, $29{,}251$, $29{,}301$ and $29{,}267$ for $m=117$, $118$, $119$ and $120$.
\end{lemma}

\begin{proof}
\emph{Raising small sizes.} Fix a line of length $d$ in a history on $n$ lines and $r\ge1$, let $x_i$ be the sizes of its windows of parameter $r$, and let $s\ge3$ and $c=A(s)-C(s)$. Then $\sum_i\max(x_i,c)\le L_{n,r}(d)$. Indeed $c\le C(s)$ and $c+C(s)=A(s)$, so the bounds of Lemma~\ref{u-lem:window}(a) and Corollary~\ref{u-cor:adjacent} hold for the raised sizes, and the grouping of the proof of Lemma~\ref{u-lem:row} gives the claim except in the refined case. There write $U$ for the raised sum; removing a window of even index leaves two lists of even length, paired consecutively, so every raised size of even index is at least $U-qA(s)$. If one of the sizes at the even indices $0,2,4$ was raised, then $U-qA(s)\le c\le\lfloor(15C(s)+10C(s-2)+50)/25\rfloor$, as one checks for $s=5,6,7,8$; otherwise these three sizes are unchanged and Lemma~\ref{u-lem:three} gives $25(U-qA(s))\le15C(s)+10C(s-2)+50$. Integrality finishes the proof.

\emph{Between parameters.} Let $u_{b,z}$ be the number of windows of parameter $b$ and size $z$, $F_b(c)=\sum_z(c-z)_+u_{b,z}$ and $G_b(t)=\sum_{z\ge t}u_{b,z}$. Raising on the sixteen lines gives $F_r(c)\le\sum_dh_{\varnothing,d}L_{16,r}(d)-\frac12W_{(r,0)}$, since $\frac12W_{(r,0)}$ is the sum of the sizes. For $0\le b\le r<15$ put $\lambda=(15-b)/(15-r)$. On a line of length $d>r$ take $v$ uniform in $[0,1)$ and the windows starting at $\lfloor(d-b)v\rfloor$ and $\lfloor(d-r)v\rfloor$; the difference of the starts lies between $0$ and $r-b$, so the window of parameter $r$ contains the other and its link is contained in the link of the other. Both starts are uniform and $(d-b)/(d-r)\ge\lambda$, so, using the trivial bound $c$ on the remaining windows (also when $d\le r$),
\[
 F_b(c)\le\lambda F_r(c)+c\sum_dh_{\varnothing,d}\bigl((d-b)_+-\lambda(d-r)_+\bigr)_+,\qquad G_b(t)\ge\lambda G_r(t).
\]
For $b\ge1$ and $t>A(14-b)/2$, pairing consecutive windows of a line, each window of size at least $t$ is paired with one of size at most $A(14-b)-t$, with at most one unpaired window per line of odd count; and a window of parameter $b+1$ of size at least $A(14-b)-t+1$ consists of two windows of parameter $b$ whose sizes lie between $A(14-b)-t+1$ and $t-1$, and taking the first of them is injective. These give linear inequalities between the $G_b(t)$.

\emph{Classes by link size.} For $0\le b\le6$ split the windows of parameter $b$ by the size $z$ of their links, each a history on $n=14-b$ lines. In one link let $c_i$ be the number of lines of length $i$ and $B_j$ the sum of the sizes of its windows of parameter $j$. Then $\sum_ic_i=n$, $\sum_iic_i=2z$ and $B_0=4a_2$ for the link; $c_i=0$ for $i>z$ and $B_j=0$ for $j\ge z$ or $j\ge n-3$; and $B_0+2\sum_i\binom i2c_i\le4\binom z2$, since two events of one line are comparable. For an event off a line the incomparable positions of the line form an interval of some length $l$, which contributes $(l-j)_+$ to $B_j$; so $B_j$ is convex in $j$, and a line of length $i$ contributes at most $\min\{L_{n,j}(i),(i-j)_+(z-i)\}$ to $B_j$ for $1\le j<n-3$. With three men every size is at most two, since three swaps on three men return a partner. For a line of length $i$ put $R=z-i$, let $\beta_j$ be its contribution to $B_j$ and $\alpha_j$ the bound just given ($\alpha_{n-3}=0$); then $\beta_j\le(a-j)R+\alpha_a$ for $a>j$, $\beta_0-\beta_j\le\min\{\min(i,j)R,\ \min_{1\le l<j}(lR+\alpha_l)\}$, and a block of $k$ consecutive windows of parameter $j$ contributes at most $tR+(k-t)C(n-2-a)$ for $t=a-j<k$, since an event off the line meets the block in an interval of some length $v$ and contributes at most $t+(v-t)_+$, the second term counting the windows of parameter $a$ inside the block with this event in their link. Summed over the links of a class these are linear inequalities in $u_{b,z}$, the sums of the $c_i$ (which give $h_{(b),i}$ after summing over $z$) and of the $B_j$ (which give $\frac12W_{(b,j,0)}$).

\emph{Signed bounds in a class.} In one link put $Z_r=B_r-B_0+r(n-2)z=\sum(r-l)_+$, summed over the pairs of a line and an event off it, and $K_r=\sum_i(r-i)_+c_i$. Then $Z_r\ge\sum_i(r-i)_+(z-i)c_i$, and for every threshold $T$
\[
 Z_r\ge2R_T+(z+r+1-2T)K_r,\qquad R_T=nrT-\tfrac12nr(r+1)-2O_T,
\]
where $O_T$ is the smaller of $z(T-1)$ and the cumulative bound of Lemma~\ref{u-lem:F} (width at most $\lfloor n/2\rfloor$) for the sum over $1\le j<T$ of the number of events whose inclusive past has at most $j$ events, in either direction. Indeed, on a line of length $i$ put $u=(i-r)_+$; an event off the line with $a'$ events of the line below it and $b'$ above it has shortfall at least $(r-i)_++(a'-u)_++(b'-u)_+$; the last two terms, summed over the events off the line, are the sizes of the inclusive pasts and futures at the first and last $\min(r,i)$ positions less their indices; for $i<r$ pad with $T$, which gives the correction $(r-i)(z-i)-2\sum_{k=i+1}^r(T-k)=(r-i)(z+r+1-2T)$; and replacing the actual sizes by $T$ overstates the sum by at most $2O_T$ in each direction, since each event has two designations. For the whole history, the reserves of Lemma~\ref{u-lem:complete} ($m=117,118$) and Lemma~\ref{u-lem:rooted} ($m=119,120$) bound $Z_r$ and $Z_r-Z_1$ from below.

\emph{Exact verification.} The program \code{sixteen/windows/check.py} starts from $\frac1{48}W_{(0,0,0)}=a_3$ and adds integer multiples, at scale $10^{15}$, of the nonnegative quantities above and of the identities (files \code{p117\_7.json}, \ldots, \code{p120\_7.json}, with $1{,}734$ to $1{,}877$ multipliers). It substitutes $W_\varnothing=1$ and $W_{(0)}=2m$, drops negative terms and bounds every positive coefficient times its variable directly: an ordered tuple of $q$ windows has at most $240^q$ choices, a link has at most $16$ lines and a local $B_j$ is at most $240\cdot120$. The upper bounds obtained are below $29{,}098.783$, $29{,}251.138$, $29{,}301.913$ and $29{,}267.470$ for $m=117,\ldots,120$, and $a_3$ is an integer (output \code{results/sixteen\_windows.out}). The multipliers were found by linear programming; only the exact check is used.
\end{proof}

\textbf{Counting both people of a partnership:} The following lemma lowers the triple caps of Lemma~\ref{u-lem:windows} by following, for every window, the lines of men and of women at once.

\begin{lemma}[triple caps with both sides; computer-assisted, \code{sixteen/triples/verify.py}]\label{u-lem:triples21}
Let $P$ be the event order of a genuine history on sixteen men (all its events) with $117\le m\le120$ events. Then $a_3\le28{,}911$, $29{,}036$, $29{,}114$ and $28{,}994$ for $m=117$, $118$, $119$ and $120$.
\end{lemma}
\begin{proof}
\emph{Designations.} We use the windows, links and quantities of the proof of Lemma~\ref{u-lem:windows}, with its four reserve estimates, and change the way lines are read. At each event of arity $a$ choose two consecutive men of its cycle uniformly at random, and designate them and the two women they receive; these women are consecutive in the corresponding cycle of women, so every participant of either side is designated with probability $2/a$, independently at different events. For each coordinate of a tuple of windows choose the side of its line (men or women) independently with probability $\frac12$. A window of parameter $b$ is now a set of $b+1$ consecutive designated events on a line of either side, and $W$ denotes the expectations of the counts of the proof of Lemma~\ref{u-lem:windows}; still $W_{(0)}=2m$ and $W_{(0,0,0)}=48a_3$. The event order is the same when it is read along the lines of the women, since successive changes of a woman share the man she holds in between. The convex hull of a window of parameter $b$ uses at least $b+2$ people on each side, distinct hulls and their common link use disjoint people on both sides, and the positions of a link on a line form an interval; so the identities and the order, containment and capacity arguments of that proof hold for tuples with mixed sides, the local bounds being applied with the same side for a line and for the positions counted on it.

\emph{Nested links.} For a window of parameter $b$ write $Y$ for its link, $n=14-b$, $z=|Y|$, and pad with idle couples to $n$ couples. Extending the window by one event on the left or on the right gives a child link $X$ with $y$ events on at most $n-1$ couples, an ideal or a filter of $Y$. With $C(s)=\binom s2$,
\[
 0\le y\le\min\{z,\ C(n-1),\ 2C(n-1)+1-z\}.
\]
If $X$ uses at most $n-2$ men this follows from $C(n-2)+C(n)=2C(n-1)+1$. Otherwise run $X$ first (reversing time if needed); only one further couple is present, and each of the $z-y$ later events uses a new cell of the $(n-1)$-square of the men and women of $X$, except possibly one swap that moves the further couple apart (an event without a new cell moves only one man of $X$ and gives him the further woman); so $2y+(z-y)-1\le2C(n-1)$. Let $f_{b,z,y}$ be the expected number of extensions from a link of size $z$ to one of size $y$, $e_{b,z}$ the expected number of missing extensions at the ends of lines, and $u_{b,z}$ the number of windows; then $e_{b,z}+\sum_yf_{b,z,y}=2u_{b,z}$ and $\sum_zf_{b,z,y}=2u_{b+1,y}$. The two children of a window are adjacent windows, whose sizes sum to at most $A=A(n-1)=(n-2)(n-3)+2$ (Corollary~\ref{u-cor:adjacent} with $s=n-1$); for $t>A/2$ every child of size at least $t$ has a missing sibling or one of size at most $A-t$.

\emph{Losing a partnership.} Fix an extension and put $g=z-y$; run the child last. Choose a man idle in $X$ and his partner there; both are idle in $X$, and all their changes in $Y$ lie outside $X$. In a swap containing both they enter or leave together, and by no return there is at most one such swap; at a longer event their probabilities of designation add up to at most $\frac43$. So their expected total designated length in $Y$ is at most $g+1+\ell/3$, where $\ell$ is the number of longer events lost on the extension. With $K_j=\sum_i(j-i)_+h_i$ for the histogram of designated line lengths of the window's link (averaged over the two sides), the shortfalls of the two chosen people pay for $(2j-1-g)_+$ up to the error $\ell/3$, at most $4K_j$ with both extensions and $2K_j$ if only children of size above $A/2$ are used. For fixed $b$ the errors add up to at most $64(120-m)/3$: for one longer event and one line, the positions incomparable with it form an interval, only the two extreme windows of the interval can lose it, once in each direction, there are sixteen lines after averaging and at most $240-2m$ longer events. If both children, of sizes $x$ and $y$, are used, let $K$ be their intersection and $G$ the complement of their union in $Y$; these are incomparable, a person chosen for both losses with at least $r$ moves has all of them in $G$, which then uses at least $r+1$ people on each side, so $x+y=z+|K|-|G|\le z+C(n-r-1)-r$; keeping only children of size above half of this, nobody with $r$ or more moves is charged twice, and $4K_j$ may be replaced by $2\sum_i(1+\ind_{i<r})(j-i)_+h_i$.

\emph{Degrees in a link.} The $2z$ designated partnerships formed in a link form a simple bipartite graph between two sides of size $n$, disjoint from the initial matching, with degrees equal to the designated lengths. For a threshold $j$ let $a$ be the number of vertices of degree above $j$ on both sides; their degrees add up to at most $4z$, to at most $(n-1)a$ and to at most $2z+\lfloor a^2/4\rfloor-(a-n)_+$, since the edges counted twice lie in the rectangle on these vertices, which contains at least $(a-n)_+$ initial pairs. Subtracting $ja$ and maximizing over $0\le a\le2n$ bounds $\sum(d-j)_+$, and adding $2nj-4z$ bounds $2K_j$ (the program uses the larger value $\lfloor a(a+1)/4\rfloor$ in the rectangle).

\emph{Full lines.} In a link on at most $s=14-b$ men a line is full if it has $s-1$ designated events. For $1\le k\le b$ and $s\ge2$, $(k+1)h_{(b),s-1}\le h_{(b-k),s-1}+k(k+1)W_b$: a full line of the link $X$ of a window either has exactly $s-1$ designations in the link $Y$ of one of the $k+1$ subwindows of parameter $b-k$ (and this charge is unique), or has a further change in $Y$; restoring the omitted positions on the left only gives a link on at most $s+k-i$ people that contains $X$ and the earlier changes of the line, each line with an earlier change holds one of at most $k-i$ new partners at entry, these partners are distinct, and by reversing time at most $i$ lines have a later change. Reading the parent link $Y$ so that the child $X$ runs last, with $q$ full lines and least designated length $d$ in $Y$, one has $2g\ge2q-1+\min(d,n-3)$ (a man idle in $X$ and his partner $\alpha$ there: every other full line of $Y$ must take $\alpha$ and give her up before $X$, at most one starts with her), hence for even $0\le l\le n-3$, $q\le\min(n,\max(0,g-l/2))+\sum_{j<l}(l/2-\lfloor j/2\rfloor)h_j(Y)$; and the number $Q$ of lines of $X$ with $n-2$ designations satisfies $Q\le\min(n-1,\,n-\lceil\sqrt{\max(0,2g-1)}\rceil)$, since then at most $n-Q+1$ men are active outside $X$ and $2g\le(n-Q)^2+1$.

\emph{Active lines.} For a link with $z$ events on $n$ lines let $a$ be the total excess of the arities over two. The signed bound of the proof of Lemma~\ref{u-lem:windows} for $Z_r-Z_1$ holds with the actual numbers of active men of Lemma~\ref{u-lem:active} (program \code{sixteen/bounds/active.py}, population $n$, width $\lfloor n/2\rfloor$), with the line corrections $c(d)$ for lines of length $d\le r$ and a loss of at most $(T-1)a$, or $2(T-1)a$ if $z\le\binom{n-3}2+2T-3$, from the undesignated incidences of longer events; summed over the links of parameter $b$, the excesses $a$ add up to at most $2(120-m)\cdot13(12-b)$.

\emph{Exact verification.} The program \code{sixteen/triples/verify.py} builds these rows (module \code{model.py}, with \code{saturation.py} and the rows of \code{sixteen/windows/check.py}), starts from $\frac1{48}W_{(0,0,0)}=a_3$, adds integer multiples of the rows given in the files \code{q117.json}, \ldots, \code{q120.json} ($2{,}716$, $2{,}583$, $2{,}821$ and $2{,}601$ multipliers, nonnegative except on identities), substitutes $W_\varnothing=1$ and $W_{(0)}=2m$, and bounds every remaining positive term by the cap of its variable. The bounds obtained are below $28{,}912$, $29{,}037$, $29{,}115$ and $28{,}995$, and $a_3$ is an integer (output \code{results/sixteen\_triples.out}). The program \code{sixteen/triples/samples.py} evaluates all rows on four prefixes of the Irving--Leather history with independent choices of the sides (output \code{results/sixteen\_triples\_samples.out}); this is a test only.
\end{proof}

\textbf{Witnesses:} For each width $w\in\{6,7,8\}$, \code{cross.json} contains $44$, $45$ and $45$ entries for $w=6$, $7$ and $8$ (among them the two forms of Lemma~\ref{u-lem:tail}, with $m_0=120$), each a lower end $m_0$ and positive integer weights for named forms. The program forms $V=\frac1{48}W_{(0,0,0)}$ plus each form times its weight divided by $10^{16}$, so that $V$ is at most the result. Collecting terms gives $c+a\cdot2m$ from $W_\varnothing$ and $W_{(0)}$, and coefficients $a_p$ of the other $W_p$; negative coefficients are dropped since $W_p\ge0$, and positive ones are bounded by $a_p240^{|p|}$, since there are at most $2m\le240$ windows of any given parameter. The program checks that this residual is below $1/100$ and adds it. Hence $V\le\lfloor c'+a'm\rfloor$ for every entry with $m\ge m_0$, and the triple cap $V_m$ is the least of these bounds and $\binom m3$. All arithmetic is exact. The program \code{sixteen/bounds/strengthen.py} computes $U_m$ and $V_m$ for $w=6,7,8$ and $0\le m\le120$ and writes them to the file \code{caps.csv} ($363$ rows); the largest are at $m=120$, with $U_{120}=3{,}118$, $3{,}128$, $3{,}133$ and $V_{120}=29{,}837$, $30{,}069$, $30{,}188$ for $w=6,7,8$; the forms of Lemma~\ref{u-lem:tail} change only the three values $V_{120}$.

\subsection{Triple caps at fifteen couples and fewer}\label{u-sec:triples15}
Here $12\le n\le15$, $w=\lfloor n/2\rfloor$, $t=n-2$, $\Omega$ is basic, and the program is \code{fifteen/bounds/counts.py}.

\textbf{Pairs inside a window of parameter three:} For $z\ge0$ let $\bar U(z)$ be the least of $C(z)$ and the bounds~\eqref{u-eq:pair} for a history on $n-5$ men of width $\min(w-1,\lfloor(n-5)/2\rfloor)$ with $z$ events. A window of parameter $3$ leaves a link of this kind (Lemma~\ref{u-lem:window}(a)). For $12\le n\le14$ put $\omega=\max_{z>0}\bar U(z)/z$, which is $3$, $9/2$, $97/16$; then $D_3\le\omega B_3$. For $n=15$ put $\omega=81/10$; the program checks $\bar U(x)+\bar U(y)\le\omega(x+y)$ for all $x,y\le C(10)$ with $x+y\le A(10)$. Grouping the windows of each line in adjacent pairs, with a single last window paired with an empty one ($C(s)\le A(s)$), Corollary~\ref{u-cor:adjacent} again gives $D_3\le\omega B_3$.

\textbf{Windows through a fixed event:} Let $z_e=|\operatorname{lk}e|$, $s=n-7$ and $f(z)=(A(s)-C(s)-z)_+$. A window of parameter $5$ that contains $e$ has its link inside $\operatorname{lk}e$. So a pair of adjacent such windows, one of which contains $e$, has total at most $z_e+C(s)$, at least $f(z_e)$ below $A(s)$; a single window containing $e$ is at least $C(s)-z_e\ge f(z_e)$ below $C(s)$, since $A(s)\le2C(s)$. On a line of length $d\ge6$ with $g=\lfloor(d-4)/2\rfloor$ groups, assign position $\lfloor du\rfloor$ to group $\lfloor gu\rfloor$ for $u\in[0,1)$. The offset of the position from the start $2\lfloor gu\rfloor$ of the group is at most $5$ if $d=2g+4$ and at most $6$ if $d=2g+5$, and only for $d=2g+4$ the last group is single; so a window of the group contains the position. Averaging as for the fee, the line stays at least $(g/d)\sum f(z_e)$ below its allowance, the sum over the events of the line. At $n=15$ the line of length $14$ (nine windows) has the allowance $200$ instead of the unrefined value $4A(8)+C(8)=204$: if $S$ is its total, removing the window $2$, $4$ or $6$ leaves four adjacent pairs starting at $(0,3,5,7)$, $(0,2,5,7)$ or $(0,2,4,7)$; the assignment with $g=4$ covers each position in all three cases (checked on $28$ subintervals), so each removed window has size at least $S-176+\lceil(4/14)\sum f\rceil$, and Lemma~\ref{u-lem:three} at the positions $2,4,6$ gives $S\le200-\lceil(4/14)\sum f\rceil$. Let $W(d)=qA(s)+eC(s)$, where $(d-5)_+=2q+e$ with $e\in\{0,1\}$, be the allowance for $r=5$ without the refinement of Section~\ref{u-sec:overlap}, replaced by $200$ at $n=15$, $d=14$ (Lemma~\ref{u-lem:row} with $C'(s)=C(s)$). Every line has $d_y\ge2m-(n-1)^2$; let $\alpha$ be the least rate ($g/d$, and $4/14$ for $n=15$, $d=14$) over $2m-(n-1)^2\le d\le n-1$, or $\alpha=0$ if $2m-(n-1)^2<6$. Since every event lies on two lines,
\begin{equation}\label{u-eq:B5}
 B_5\le\sum_yW(d_y)-2\alpha\sum_ef(z_e).
\end{equation}

\textbf{The lower terms:} Put $\chi=\frac34(n-4)+\omega$, $R_i=R(t,w-1,3,i)$ for $0\le i\le t$, and $\rho=\max_iR_i$. For an event $e$ let $\kappa_e=\sum_y(3-d(e,y))_+$ over the $t$ lines not designated by $e$; then $\sum_e\kappa_e=Z_3$. In $\operatorname{lk}e$, a history on $t$ lines of width at most $w-1$ with $z_e$ events whose line lengths are the $d(e,y)$ and sum to $2z_e$, Lemma~\ref{u-lem:pad} gives
\[
 \tfrac12Z_3(\operatorname{lk}e)\ge H(z_e,\kappa_e),\qquad H(z,\kappa)=\max\Bigl(0,\max_{0\le i\le t}\bigl(R_i+\tfrac12(z+4-2i)\kappa\bigr)\Bigr).
\]
Let $\gamma\le\omega$ be the largest number with $H(z,\kappa)+2\alpha\chi f(z)\ge\rho+\gamma\kappa$ for all integers $0\le z\le C(t)$ and $1\le\kappa\le3t$ with $\kappa\ge3t-2z$; for $\kappa=0$ the program checks $H(z,0)+2\alpha\chi f(z)\ge\rho$. Put $c=\frac35(\omega-\gamma)$; the program checks $0\le c\le\chi$.

\begin{lemma}[pair and triple caps for $12\le n\le15$]\label{u-lem:caps15}
Let $T$, $R=R(n,w,5,T)$ and $p$ be chosen for $r=5$ as in Section~\ref{u-sec:pairs}, and $P_d=p(5-d)_+$. Then
\begin{align*}
 4U&\le5tm-2R+\mathcal M_{n,m}\bigl(W(d)-P_d\bigr),\\
 6V&\le5t\chi m-2(\chi-c)R-(3t\omega+\rho)m+\mathcal M_{n,m}\bigl(\chi W(d)-(\chi-c)P_d\bigr).
\end{align*}
\end{lemma}
\begin{proof}
By the triple identity with $r=3$, $D_3\le\omega B_3$ and the pair identity $B_3=4U-3tm+Z_3$,
\[
 6V\le4\chi U-3t\omega m+\omega Z_3-\tfrac12\sum_eZ_3(\operatorname{lk}e)\le4\chi U-(3t\omega+\rho)m+(\omega-\gamma)Z_3+2\alpha\chi\sum_ef(z_e).
\]
Since $(3-d)_+\le\frac35(5-d)_+$ for every integer $d\ge0$ and $\omega\ge\gamma$, $(\omega-\gamma)Z_3\le cZ_5$. Substitute $4U=5tm+B_5-Z_5$ and~\eqref{u-eq:B5}; the terms with $f$ cancel, and
\[
 6V\le5t\chi m+\chi\sum_yW(d_y)-(\chi-c)Z_5-(3t\omega+\rho)m .
\]
Lemma~\ref{u-lem:pad} with $r=5$ and $\chi-c\ge0$ give the second bound; the first follows from the pair identity with $r=5$,~\eqref{u-eq:B5} and Lemma~\ref{u-lem:pad}.
\end{proof}

The caps $U_m$ and $V_m$ are these bounds rounded down and capped at $C(m)$ and $\binom m3$. At $n=15$ and $m=105$ all lines have length $14$, $R=143$, $\rho=36$, $\gamma=1324/455$, $4U\le5\cdot13\cdot105+15\cdot200-286$, so $U\le2{,}384$ and $V\le19{,}983$.

\subsection{Larger antichains}\label{u-sec:charges}
For a history $Q$ let $Q^\circ$ be the set of its events $x$ with $s_Q(x)\le5$; it is an ideal, since past supports increase along the order. For a history with $Q=Q^\circ$ its \emph{signature} is $\sigma(Q)=(|Q|,\ \#\{x:s_Q(x)=2\},\ \#\{x:s_Q(x)=3\})$.

\begin{lemma}[visibility]\label{u-lem:vis}
Let $Q$ be a history, $x\in Q^\circ$, $s=s_Q(x)$ and $K=\operatorname{lk}_Qx$. Then $J_x=\operatorname{lk}_{Q^\circ}x$ is an ideal of $K^\circ$; if $s=2$, then $J_x=K^\circ$; and every $y\in K^\circ\setminus J_x$ satisfies $s+s_K(y)\ge7$.
\end{lemma}
\begin{proof}
$J_x=K\cap Q^\circ$ is an ideal of $K$, and the past of an event in $K$ is contained in its past in $Q$, so $J_x\subseteq K^\circ$. If $s=2$, then $x$ is minimal (two men allow only one event), so every predecessor in $Q$ of an event of $K$ is incomparable with $x$ and lies in $K$, and past supports in $K$ and in $Q$ agree. Otherwise let $y\in K^\circ\setminus J_x$; then $s_Q(y)\ge6$. Some event of $\dn y$ lies outside $K$; it is comparable with $x$ and, as $y$ is not above $x$, it lies below $x$. On a chain of covers from it to $y$ the first cover that enters $K$ shares a man, who is in the support of the past of $x$ in $Q$ and of the past of $y$ in $K$. These two pasts cover the past of $y$ in $Q$, so $6\le s+s_K(y)-1$.
\end{proof}

For an antichain $D$ and $x\in D$, the \emph{private past} of $x$ is its past in $\operatorname{lk}(D\setminus\{x\})$, that is, $\dn x$ minus the pasts of the other events of $D$ (an event below $x$ that is comparable with $z\in D$ lies below $z$); let $s_x$ be its number of men. The private pasts of the events of $D$ are mutually incomparable, so their supports are disjoint and $\sum_{x\in D}s_x\le n$.

\textbf{Charges:} A certificate for width $w$ consists of integers $B_*>0$ and $A_*$, integers $c_{k,s}(q)$ for $4\le k\le w$, $s\in\{2,3,4,5\}$ and signatures $q$, with $c_{k,s}=0$ for $s\ge6$, and integers $g_k(\mu)\le0$ for multisets $\mu$ of elements of $\{2,3,4,5\}$ with $2\le|\mu|\le k-3$, all other values of $g$ being zero; at fifteen couples and fewer $g=0$. For an antichain $D$ of $P$ with $3\le|D|=k<w$ put $P_D=(\operatorname{lk}D)^\circ$, a history on at most $n-2k$ men of width at most $w-k$ (Lemma~\ref{u-lem:link}(c)). It sends
\begin{itemize}
\item to $D\cup\{x\}$, for every $x\in P_D$, the amount $c_{k+1,s_{P_D}(x)}\bigl(\sigma(\operatorname{lk}_{P_D}x)\bigr)$;
\item to $D\cup R$, for every antichain $R\subseteq P_D$ with $|R|\ge2$, the amount $g_{k+|R|}(\mu_R)$, where $\mu_R$ is the multiset of the numbers of men in the pasts of the events $x\in R$ within $\operatorname{lk}_{P_D}(R\setminus\{x\})$.
\end{itemize}
Let $O_k(Q)$ be the total sent by an antichain of size $k$ whose retained history is $Q$; $O_w=0$. For a signature $q$ and a tuple $(s_1,\ldots,s_k)$ put
\[
 I_k(q;s_1,\ldots,s_k)=\sum_{i=1}^kc_{k,s_i}(q)+\sum_{R\subseteq\{1,\ldots,k\},\ 2\le|R|\le k-3}g_k\bigl(\{\!\{s_i:i\in R\}\!\}\bigr),
\]
a group term being zero if one of its $s_i$ exceeds five.

\begin{proposition}[charges]\label{u-prop:charges}
Suppose that
\begin{enumerate}[label=(R\arabic*)]
\item for $4\le k\le w$, if a signature $q'$ arises from $q$ by adding one event of past support $t\le5$ (so the first entry grows by one and the second, respectively third, grows by one if $t=2$, respectively $t=3$), then $c_{k,s}(q)\ge c_{k,s}(q')$ for $\max(3,7-t)\le s\le5$;
\item for $4\le k\le w$ and every history $Q=Q^\circ$ on at most $n-2k$ men of width at most $w-k$, $I_k(\sigma(Q);s_1,\ldots,s_k)\ge B_*+O_k(Q)$ for all integers $2\le s_i\le6$ with $\sum_is_i\le n$;
\item for every history $Q=Q^\circ$ on at most $n-6$ men of width at most $w-3$, $O_3(Q)\le A_*$.
\end{enumerate}
Then $B_*\sum_{k=4}^wa_k\le A_*a_3$ for every history on $n$ men of width at most $w$.
\end{proposition}
\begin{proof}
Let $E$ be an antichain with $k\ge4$ events, and let $s_x$ be the private supports. \emph{Individual receipts.} For $x\in E$ with $s_x\le5$, $x\in P_{E\setminus\{x\}}$ and $s_{P_{E\setminus\{x\}}}(x)=s_x$ (Lemma~\ref{u-lem:link}(d)). Apply Lemma~\ref{u-lem:vis} to $Q=\operatorname{lk}(E\setminus\{x\})$, for which $K=\operatorname{lk}E$ and $K^\circ=P_E$: the history $J_x=\operatorname{lk}_{P_{E\setminus\{x\}}}x$ is an ideal of $P_E$, and the events of $P_E\setminus J_x$, added one at a time in a linear extension, have past supports $t$ with $7-s_x\le t\le5$ in every intermediate ideal, whose earlier past supports do not change. Every intermediate ideal is a history at level $k$, so by (R1) the amount received from $E\setminus\{x\}$ is at least $c_{k,s_x}(\sigma(P_E))$; for $s_x=2$ there is nothing to add. For $s_x\ge6$ nothing is received and the listed charge is zero. \emph{Group receipts.} For $R\subseteq E$ with $2\le|R|\le k-3$ the only possible source is $D=E\setminus R$. The past of $x\in R$ in $P_D$ is its past in $\operatorname{lk}D$, and its part incomparable with $R\setminus\{x\}$ is its past in $\operatorname{lk}(E\setminus\{x\})$, with $s_x$ men. So if $R\subseteq P_D$ the amount received is exactly $g_k(\{\!\{s_x:x\in R\}\!\})$, all $s_x\le5$; otherwise nothing is received, which is at least the listed amount since $g\le0$. So $E$ receives at least $I_k(\sigma(P_E);(\min(s_x,6))_{x\in E})\ge B_*+O_k(P_E)$ by (R2), the tuple being admissible by the disjointness of private pasts.

Every transfer goes from an antichain of size at least three to one of size at least four and at most $w$. Summing the receipts over all antichains $E$ with $4\le|E|\le w$ and the amounts sent over all antichains $D$ with $3\le|D|\le w$, and cancelling the sums over $|D|\ge4$, gives $B_*\sum_{k\ge4}a_k\le\sum_{|D|=3}O_3(P_D)\le A_*a_3$ by (R3).
\end{proof}

The certificates are the files \code{fifteen/prices/n}$n$\code{w}$\lfloor n/2\rfloor$\code{.txt} for $8\le n\le15$ (no group charges); at $n=16$ the certificates with a density entry of Proposition~\ref{w8-prop:charges} are used. For $n=8,\ldots,15$ the ratios $\lambda_n=A_*/B_*$ are $0.25$, $0.333335$, $0.8$, $1.111118$, $2.171444$, $2.962016$, $5.920592$ and $8.34515$.

\subsection{Coverage of the finite tests}\label{u-sec:coverage}
The program \code{verify\_fifteen.cpp} ($n=8,\ldots,15$) checks (R1)--(R3), and \code{verify\_density.cpp} ($n=16$) checks the conditions of Proposition~\ref{w8-prop:charges} with the same enumeration. For each $k$ from $\lfloor n/2\rfloor$ down to $3$ they enumerate histories $Q=Q^\circ$ on $N=n-2k$ labels, extended by idle men. In such a history a man changes partner at most four times, since all his partners were held at the start by men in the support of his last inclusive past; so there are at most $2N\le20$ events.

\textbf{Canonical order:} Order the events by past support size, then by the binary mask of the past support, then by time; this is a linear extension, since comparable events have nested past supports. We show that every history can be relabeled so that this order also introduces the men in increasing order of their labels. Let a man $c$ first appear in an event of past support size $k'$, and let $S$ be any past support of size $k'$ that contains $c$, with first event $g$. Then $c$ takes part in an event $g'\le g$ with past support contained in $S$ and of size at least $k'$, hence equal to $S$, so $g'=g$: the man takes part in the first event of $S$. If another past support $S'$ of size $k'$ contained $c$, its first event would also contain $c$ and be comparable with $g$, so $S'=S$. So every man first appearing at size $k'$ belongs to exactly one past support of that size. At each size, first take the past supports that consist of earlier men, in the order of their masks; then the past supports that introduce new men, one after another, giving the new men of each the next labels in the order in which they appear along the cycle of its first event. Each such support then has a new highest bit, so its mask exceeds all earlier masks of that size, and the two conventions hold together.

\textbf{Generation:} Start with each man holding the woman of his own label (relabel the women). A new event is a cycle written from its least label, with fresh labels assigned in order along the cycle (a cycle of fresh men only may start anywhere); each man receives the partner of his successor on the cycle, and a mask of past partners forbids returns. The strict past of the new event is the union of the inclusive pasts of the last events of its men, since a moved woman's last event is that of the man holding her. Its past support is the union of the past supports of its men. An event is appended only if its past support has at most five men and its (size, mask) is not smaller than that of the previous event. Cycles have at most five men; and if the previous event and the cycle being built both have past support size five with a smaller mask, the cycle is abandoned, since its support cannot change any more.

\textbf{Links and signatures:} An appended event $x$ is incomparable with the earlier events outside its strict past. For each such $y$, $x$ is added to $\operatorname{lk}y$ and $y$ to $\operatorname{lk}x$; by Lemma~\ref{u-lem:link}(d) the past of $y$ in $\operatorname{lk}x$ is $\dn y\cap\operatorname{lk}x$, whose support gives the past support of $y$ there, and the past supports of earlier events in $\operatorname{lk}y$ do not change. So the program has, for every history, $\sigma(Q)$ and, for every event, $s_Q(x)$ and $\sigma(\operatorname{lk}_Qx)$. The width is computed recursively (exclude the latest event, or include it and recurse on the earlier events incomparable with it). At $n=16$ a history is tested at level $k$ only if its width is at most $w-k$; for $n\le15$ every history on $N$ labels has width at most $\lfloor N/2\rfloor\le\lfloor n/2\rfloor-k$. Test (R2) is evaluated as the least value of $I_k$ over sorted tuples, and the program asserts that every row it uses is present; (R1) is tested for every pair of rows present in a table whose signatures differ by one added event of support $t$, which includes all pairs that can occur.

\textbf{Groups:} When an event is appended, the antichains whose chronologically last member it is are enumerated by adding earlier incomparable events in increasing order, keeping only later candidates incomparable with all chosen ones; so every antichain is met once. For a chosen antichain $R$ the events lying in at least two of the pasts are removed from each past, which leaves the parts incomparable with the other members, and their supports are stored as a base-eight code of the numbers of supports equal to $2,3,4,5$; an antichain in a history on at most ten labels has at most five members, so no digit overflows.

\textbf{Ten labels:} At $n=16$ and $k=3$ ($N=10$), suppose an event with past support $S$ of five men is appended, the current past support of every man lies inside $S$ or inside its complement, and the smallest current past supports on the two sides have sizes $u$ and $v$ with $u+v>5$. No earlier event joins the two sides (the past support of its men would meet both), and no later event can, since its past support would contain past supports from both sides, of total size more than five. So every continuation is a disjoint union of two mutually incomparable histories on five labels. The program replaces such branches by all pairs of five-label histories: for each it keeps the width, the sorted list of pairs $(s_H(x),\sigma(\operatorname{lk}_Hx))$, and the codes of all its antichains (at most two members). In a disjoint union $H_1\sqcup H_2$ widths add, $\sigma(\operatorname{lk}x)$ for $x\in H_1$ is $\sigma(\operatorname{lk}_{H_1}x)+\sigma(H_2)$, and an antichain is a union of one antichain from each part, with added codes; a part on five labels has width at most two, so it contributes at most two members. The enumeration visits $154{,}940$ five-label words with $913$ distinct summaries and tests all $417{,}241$ unordered pairs; the ten-label search visits $87{,}682{,}697$ words and sends $197{,}889{,}000$ branches to the pairs. At $n=15$ the largest case has nine labels and $86{,}477{,}213$ words. The other cases have at most eight labels.

\textbf{Arithmetic:} All charges have absolute value at most $3\cdot10^9$ (asserted on reading), the sums use 64-bit integers, and the computations of Sections~\ref{u-sec:pairs}--\ref{u-sec:triples15} use exact integer and rational arithmetic.

\subsection{Assembly}\label{u-sec:assembly}
\textbf{Sixteen couples:} Every history on sixteen men has width at most eight. The bound at sixteen couples uses, besides~\eqref{u-eq:J} and the caps of Sections~\ref{u-sec:pairs} and~\ref{u-sec:triples16} for $w=8$, a bound for the number of antichains of eight events; it is assembled in Section~\ref{u-sec:widtheight}.

\textbf{Twelve to fifteen couples:} By~\eqref{u-eq:J} and Proposition~\ref{u-prop:charges} with the certificate for $n$, $J(P)\le\max_m\bigl(1+m+U_m+V_m+\lfloor\lambda_nV_m\rfloor\bigr)$; with $w=\lfloor n/2\rfloor$ and the caps of Lemma~\ref{u-lem:caps15} for every $m\le C(n)$ this gives the values in Table~\ref{tab:caps}; at $n=15$ the maximum is at $m=105$, $1+105+2{,}384+19{,}983+\lfloor834{,}515\cdot19{,}983/10^5\rfloor=189{,}234$.

\textbf{Eight to eleven couples:} Here the pair cap $U$ is the largest value of the bounds of Section~\ref{u-sec:pairs} over all $m$. The triple identity with $r=2$, dropping the last term, gives $6V\le2(n-4)U+D_2$; a window of parameter $2$ leaves a link on at most $n-4$ men, and there are at most $n(n-3)$ such windows, so $6V\le2(n-4)U+n(n-3)u_{n-4}$, where $u_{n'}$ bounds the number of two-element antichains of a history on $n'$ men: $u_4=3$ and $u_5=7$ by enumeration of all histories on at most five men (\code{small.py} in the folder \code{fifteen}), and $u_6,u_7$ by the pair bound maximized over $m$. Then $J\le1+C(n)+U+V+\lfloor\lambda_nV\rfloor$.

\textbf{Up to seven couples:} For $n\le5$ the width is at most two, so $J\le1+m+U$; this gives $1$, $2$, $3$ (at most two events on three men), $10$ (Section~\ref{sec:history}, \code{order4.py}, or $1+6+u_4$) and $1+10+u_5=18$. For $n=6,7$ the width is at most three. The pair identity with $r=2$, without the shortfall and with every line length replaced by $n-1$, gives $4U\le2(n-2)C(n)+nL_{n,2}(n-1)$, so $U\le34$ and $U\le66$. In a triple the private supports are at least two and sum to at most $n$, so at least $9-n$ of them equal two. For a two-element antichain the link has at most $n-4\le3$ men and is a chain, in which only the first event can have past support two; so $(9-n)V\le U$, and $J\le1+C(n)+U+V$ gives $61$ and $121$.

\begin{table}[ht]
\centering\small
\caption{Caps for the populations used in the assembly. For $n\le7$ there are no antichains of four events. At $n=16$ the caps are those of Lemmas~\ref{u-lem:rooted} and~\ref{u-lem:triples21} at $m=119$, and the cap for $J$ also uses the term for antichains of eight events of Proposition~\ref{w8-prop:retained}.}\label{tab:caps}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$n$ & $w$ & pair cap & triple cap & $\lambda_n$ & cap for $J$\\
\midrule
1--5 & $\le2$ & & & & 1, 2, 3, 10, 18\\
6 & 3 & 34 & 11 & -- & 61\\
7 & 3 & 66 & 33 & -- & 121\\
8 & 4 & 126 & 188 & 0.25 & 390\\
9 & 4 & 216 & 423 & 0.333335 & 817\\
10 & 5 & 364 & 1{,}101 & 0.8 & 2{,}391\\
11 & 5 & 573 & 2{,}261 & 1.111118 & 5{,}402\\
12 & 6 & 903 & 4{,}245 & 2.171444 & 14{,}432\\
13 & 6 & 1{,}270 & 7{,}306 & 2.962016 & 30{,}295\\
14 & 7 & 1{,}755 & 12{,}290 & 5.920592 & 86{,}901\\
15 & 7 & 2{,}384 & 19{,}983 & 8.34515 & 189{,}234\\
16 & 8 & 3{,}076 & 29{,}114 & 12.7102368 & 445{,}299\\
\bottomrule
\end{tabular}
\end{table}

These are bounds on $J$ for every history on $n$ men, hence by Proposition~\ref{prop:cost} on $M_n$; with the bound at sixteen couples of Section~\ref{u-sec:widtheight} this completes the proof of Theorem~\ref{thm:sixteen}.

\begin{proof}[Proof of Corollary~\ref{cor:disconnected}]
Every stable matching uses only stable pairs, so it matches each component of the graph of stable pairs within itself, and each component has as many men as women. Split the components into two nonempty groups with $n_1$ and $16-n_1$ couples. The restriction of a stable matching to a group is a perfect matching of the group, and it is stable for the induced lists, since a pair blocking it would block the whole matching; the two restrictions determine the matching. So $s(I)\le M_{n_1}M_{16-n_1}$, which by Table~\ref{tab:caps} is at most $189{,}234$, $173{,}802$, $90{,}885$, $144{,}320$, $97{,}236$, $145{,}851$, $98{,}857$ and $152{,}100$ for $n_1=1,\ldots,8$. A component with a single couple is a fixed couple; without one every component has at least two couples, $n_1\ge2$, and the largest product is $2\cdot86{,}901=173{,}802$.
\end{proof}

\subsection{Histories of width at most six}\label{u-sec:widthsix}
This subsection proves Theorem~\ref{thm:widthsix}. Here $n=16$, and $P$ is the event order of a genuine history on sixteen men of width at most six, with $m$ events. The caps $U_m$ and $V_m$ of Sections~\ref{u-sec:pairs} and~\ref{u-sec:triples16} are used for $w=6$; they hold for every history on sixteen men of width at most six. In place of the certificate of Section~\ref{u-sec:charges} at sixteen couples the proof uses two charging arguments and a counting argument. The first is a certificate in the sense of Section~\ref{u-sec:charges} in which antichains contained in an antichain of six events receive credits (Proposition~\ref{w6-prop:credits}). The second is used when the width is exactly six; it pays these credits by charges between the antichains of an order of \emph{gates}, the steps by which the antichains of six events change (Proposition~\ref{w6-prop:gates}). The third compares, at width exactly six, the numbers of antichains of four and of three events that lie in no antichain of six events (Proposition~\ref{w6-prop:deficient}). Only the order $P$ is used.

\textbf{Local notation:} A \emph{cut} is an antichain of six events, and $a'_j$ is the number of antichains of $j$ events that are contained in at least one cut; so $a'_j\le a_j$ and $a'_6=a_6$. All further symbols are defined where they first occur. The letters $C_h$, $N$, $X$, $Y_h$, $Z$ and $\delta$ have in this subsection only the meaning given here.

\textbf{Charges with credits:} A \emph{certificate with credits} consists of a certificate for $w=6$ in the sense of Section~\ref{u-sec:charges} (integers $B_*>0$, $A_*$, $c_{k,s}(q)$ for $4\le k\le6$, and $g_k(\mu)\le0$), together with integers $\eta_3,\eta_4,\eta_5$ and an integer $\vartheta(s)$ for every nondecreasing sequence $s=(s_1,\ldots,s_6)$ of integers $s_i\ge2$ with $\sum_is_i\le16$. There are twelve such sequences, and their entries are at most six. For a history $Q$ and $3\le k\le5$ put $\hat\eta_k(Q)=\eta_k$ if $Q$ has width exactly $6-k$, and $\hat\eta_k(Q)=\min(0,\eta_k)$ otherwise. For a cut $D$ let $s(D)$ be the nondecreasing sequence of the numbers $s_x$, $x\in D$, of men in the private pasts (Section~\ref{u-sec:charges}); each is at least two, since the private past of $x$ contains $x$, and they sum to at most sixteen, so $s(D)$ is one of the twelve sequences. The transfers are those of Section~\ref{u-sec:charges} with $w=6$, and $O_k(Q)$ and $I_k$ are as defined there.

\begin{proposition}[charges with credits]\label{w6-prop:credits}
Suppose that
\begin{enumerate}[label=(R\arabic*$'$)]
\item condition (R1) of Proposition~\ref{u-prop:charges} holds for $4\le k\le6$;
\item for $k\in\{4,5\}$ and every history $Q=Q^\circ$ on at most $16-2k$ men of width at most $6-k$, $I_k(\sigma(Q);s_1,\ldots,s_k)\ge B_*+O_k(Q)-\hat\eta_k(Q)$ for all integers $2\le s_i\le6$ with $\sum_is_i\le16$; and $I_6\bigl((0,0,0);s_1,\ldots,s_6\bigr)+\vartheta(s)\ge B_*$ for each of the twelve sequences $s$, where $(0,0,0)$ is the signature of the empty history;
\item for every history $Q=Q^\circ$ on at most ten men of width at most three, $O_3(Q)-\hat\eta_3(Q)\le A_*$.
\end{enumerate}
Then every history on sixteen men of width at most six satisfies
\begin{equation}\label{w6-eq:credits}
 B_*(a_4+a_5+a_6)\le A_*a_3+\sum_{k=3}^5\eta_ka'_k+\sum_{D\ \textup{cut}}\vartheta(s(D)).
\end{equation}
\end{proposition}
\begin{proof}
The first paragraph of the proof of Proposition~\ref{u-prop:charges} uses only (R1) and the definitions. It shows that every antichain $E$ with $4\le|E|=k\le6$ receives at least $I_k\bigl(\sigma(P_E);(\min(s_x,6))_{x\in E}\bigr)$. If $k\in\{4,5\}$, then $P_E$ is a history $Q=Q^\circ$ on at most $16-2k$ men of width at most $6-k$ (Lemma~\ref{u-lem:link}(c)), and by (R2$'$) the receipt is at least $B_*+O_k(P_E)-\hat\eta_k(P_E)$. If $k=6$, then $E$ is a cut and $\operatorname{lk}E$ is empty, since an event of it would extend $E$ to an antichain of seven events; so $P_E$ is empty, the numbers $s_x$ form the sequence $s(E)$, and by (R2$'$) the receipt is at least $B_*-\vartheta(s(E))$.

An antichain of six events sends nothing, so every transfer goes from an antichain with three, four or five events to one with four, five or six events. Summing the receipts over all antichains $E$ with $4\le|E|\le6$ and the amounts sent over all antichains $D$ with $3\le|D|\le5$ gives
\[
 \sum_{4\le|E|\le5}\bigl(B_*+O_{|E|}(P_E)-\hat\eta_{|E|}(P_E)\bigr)+\sum_{|E|=6}\bigl(B_*-\vartheta(s(E))\bigr)\le\sum_{3\le|D|\le5}O_{|D|}(P_D).
\]
The terms $O$ with $|D|\in\{4,5\}$ cancel. For $|D|=3$ the history $P_D$ is on at most ten men and has width at most three, so (R3$'$) gives $O_3(P_D)\le A_*+\hat\eta_3(P_D)$. Hence
\[
 B_*(a_4+a_5+a_6)\le A_*a_3+\sum_{k=3}^5\ \sum_{|D|=k}\hat\eta_k(P_D)+\sum_{D\ \textup{cut}}\vartheta(s(D)).
\]
Let $3\le k\le5$. If $P_D$ has width $6-k$, an antichain $R\subseteq P_D$ with $6-k$ events gives the cut $D\cup R$, so $D$ is contained in a cut. If $\eta_k\ge0$, then $\hat\eta_k(P_D)\le\eta_k$ when $D$ is contained in a cut and $\hat\eta_k(P_D)\le0$ otherwise, so $\sum_{|D|=k}\hat\eta_k(P_D)\le\eta_ka'_k$. If $\eta_k<0$, then $\hat\eta_k(P_D)=\eta_k$ for every $D$, and $\eta_ka_k\le\eta_ka'_k$.
\end{proof}

\textbf{The certificate} is given by the files \code{charges.txt}, \code{groups.txt}, \code{credits.txt} and \code{eta.txt} in the folder \code{sixcuts/main}. The first two give $c_{k,s}$ and the group charges $g_5$, $g_6$; the first line of \code{credits.txt} gives an integer $A_0$ and $\eta_3,\eta_4,\eta_5$, and the other twelve lines give $\vartheta(s)$; \code{eta.txt} gives an integer $\eta\ge0$. Here $B_*=10^9-500$, $A_*=A_0+500=4{,}672{,}405{,}032$, $\eta_3=\eta_5=0$, $\eta_4=238{,}732{,}673$ and $\eta=270{,}676{,}160$. The program \code{sixcuts/verify\_sixcuts.cpp}, run in that folder, checks (R1$'$), (R3$'$) and (R2$'$) with the requirement at level four lowered by $\eta$, that is, $I_4(\sigma(Q);s_1,\ldots,s_4)\ge B_*+O_4(Q)-\hat\eta_4(Q)-\eta$. It is the program of Section~\ref{u-sec:coverage} for $w=6$, with the same canonical order, generation, links, signatures, groups and ten-label splitting: for $k=6,5,4,3$ it enumerates the histories $Q=Q^\circ$ on $16-2k$ labels and tests at level $k$ those of width at most $6-k$. It differs in four points: it subtracts $\hat\eta_k(Q)$, computed from the width of $Q$, from the amount sent; at level four it lowers the requirement by $\eta$; at level six it adds $\vartheta(s)$ to the least value of $I_6$ over the tuples; and at level three it compares with $A_*$. All values read are asserted to have absolute value at most $10^{11}$, and the sums use 64-bit integers. The output (\code{results/sixcuts\_charges.out}) lists $146$ rows, $1{,}049$ tested monotonicity inequalities, $220$, $196{,}032$, $2{,}623{,}400$ and $87{,}682{,}697$ histories on $4$, $6$, $8$ and $10$ labels, $197{,}889{,}000$ branches sent to the $417{,}241$ pairs of the $913$ summaries of five-label histories, and the largest value $4{,}672{,}404{,}539\le A_*$ of $O_3(Q)-\hat\eta_3(Q)$. In the proof of Proposition~\ref{w6-prop:credits} every antichain of four events now receives at least $\eta$ less, so every history on sixteen men of width at most six satisfies
\begin{equation}\label{w6-eq:credits2}
 B_*(a_4+a_5+a_6)\le A_*a_3+\sum_{k=3}^5\eta_ka'_k+\sum_{D\ \textup{cut}}\vartheta(s(D))+\eta\,a_4 ;
\end{equation}
this is computer-assisted.

\textbf{Cuts:} From here up to Proposition~\ref{w6-prop:gates} the width of $P$ is exactly six. By Dilworth's theorem (a finite order whose largest antichain has $w$ elements is the union of $w$ chains) $P$ is the union of six disjoint chains $\Gamma_1,\ldots,\Gamma_6$. A cut meets every chain in exactly one event, since two events of a chain are comparable; this event, $D(i)$, is the \emph{mark} of the cut $D$ on $\Gamma_i$. Write $D\le D'$ if $D(i)\le D'(i)$ for all $i$, and let $D\wedge D'$ and $D\vee D'$ have the marks $\min(D(i),D'(i))$ and $\max(D(i),D'(i))$, taken in the chain $\Gamma_i$.

\begin{lemma}[cuts]\label{w6-lem:cuts}
\begin{enumerate}[label=(\alph*)]
\item For every cut $D$ and every $i$, the events of $\dn D$ on $\Gamma_i$ are those at most $D(i)$. Hence $D\le D'$ if and only if $\dn D\subseteq\dn D'$.
\item $D\wedge D'$ and $D\vee D'$ are cuts, with $\dn(D\wedge D')=\dn D\cap\dn D'$ and $\dn(D\vee D')=\dn D\cup\dn D'$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $e\in\Gamma_i$ with $e\le D(j)$. If $e>D(i)$, then $D(i)<e\le D(j)$, which is impossible for $j\ne i$ since $D$ is an antichain, and for $j=i$. So $e\le D(i)$; the converse is clear. Since every event lies on a chain, $\dn D$ is determined by the marks, which gives the second statement ($D(i)\in\dn D'$ forces $D(i)\le D'(i)$).
(b) Let $x=\min(D(i),D'(i))$ and $y=\min(D(j),D'(j))$ with $i\ne j$; then $x\ne y$. Suppose $x<y$, and by symmetry $x=D(i)$. Since $y\le D(j)$, we get $D(i)<D(j)$, a contradiction; $y<x$ is excluded in the same way. So $D\wedge D'$ is a cut, and dually $D\vee D'$. The formulas follow from (a), chain by chain.
\end{proof}

So the cuts form a distributive lattice. Let $D^{(0)}$ be its least and $D^{(N)}$ its greatest element, and fix a maximal chain $D^{(0)}<D^{(1)}<\cdots<D^{(N)}$ of cuts. For $1\le h\le N$ the step from $D^{(h-1)}$ to $D^{(h)}$ is the \emph{gate} $h$. Its \emph{changing chains} are the $i$ with $D^{(h-1)}(i)\ne D^{(h)}(i)$, then $D^{(h-1)}(i)<D^{(h)}(i)$; they form the set $C_h$, and $\delta(h)=|C_h|\ge1$ is the \emph{size} of the gate. A gate of size one is a \emph{single}, a gate of size two a \emph{double}. The \emph{inputs} and \emph{outputs} of $h$ are the events $D^{(h-1)}(i)$ and $D^{(h)}(i)$, $i\in C_h$. Its \emph{local events} form the set $Y_h=\dn D^{(h)}\setminus\dn D^{(h-1)}$; local events that are not outputs are \emph{intermediate}. Running $\dn D^{(0)}$, then $Y_1,\ldots,Y_N$, then the rest of $P$ is a run order, in which every block $Y_h$ is consecutive. A cut $D$ \emph{passes} the gate $h$ if $D(i)\ge D^{(h)}(i)$ for all $i\in C_h$; $\operatorname{ps}(D)$ is the set of gates it passes.

\begin{lemma}[gates]\label{w6-lem:gates}
\begin{enumerate}[label=(\alph*)]
\item Every event of $Y_h$ lies on a chain $\Gamma_i$ with $i\in C_h$, above $D^{(h-1)}(i)$ and at most $D^{(h)}(i)$. For $j\notin C_h$ the mark $D^{(h-1)}(j)=D^{(h)}(j)$ is incomparable with the inputs and with the events of $Y_h$.
\item For every cut $D$ and gate $h$, either $D(i)\ge D^{(h)}(i)$ for all $i\in C_h$, or $D(i)\le D^{(h-1)}(i)$ for all $i\in C_h$. Hence no intermediate event is the mark of a cut, and a single has no intermediate events.
\item If $h<h'$ both change the chain $i$, then every cut that passes $h'$ passes $h$.
\item Let $D$ be a cut. Then $D(i)$ is the output on $\Gamma_i$ of the last gate of $\operatorname{ps}(D)$ that changes $i$, or $D^{(0)}(i)$ if there is none, and $\dn D=\dn D^{(0)}\cup\bigcup_{h\in\operatorname{ps}(D)}Y_h$. Moreover $D\le D'$ if and only if $\operatorname{ps}(D)\subseteq\operatorname{ps}(D')$; $\operatorname{ps}(D\wedge D')=\operatorname{ps}(D)\cap\operatorname{ps}(D')$, $\operatorname{ps}(D\vee D')=\operatorname{ps}(D)\cup\operatorname{ps}(D')$, and $\operatorname{ps}(D^{(h)})=\{1,\ldots,h\}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) If $e\in Y_h$ lies on $\Gamma_i$, then $e\le D^{(h)}(i)$ and $e\not\le D^{(h-1)}(i)$ by Lemma~\ref{w6-lem:cuts}(a), so $i\in C_h$. Let $x=D^{(h-1)}(j)$ with $j\notin C_h$. It is incomparable with the inputs, which are marks of the same cut. For $e\in Y_h$ on $\Gamma_i$, $e<x$ would put $e$ into $\dn D^{(h-1)}$, and $e>x$ would give $x<e\le D^{(h)}(i)$, two comparable marks of $D^{(h)}$.

(b) The cut $\tilde D=(D\vee D^{(h-1)})\wedge D^{(h)}$ satisfies $D^{(h-1)}\le\tilde D\le D^{(h)}$, so $\tilde D$ is one of these two cuts by maximality of the chain. For $i\in C_h$, $\tilde D(i)=\min\bigl(\max(D(i),D^{(h-1)}(i)),D^{(h)}(i)\bigr)$. If $\tilde D=D^{(h)}$, then $\max(D(i),D^{(h-1)}(i))\ge D^{(h)}(i)>D^{(h-1)}(i)$, so $D(i)\ge D^{(h)}(i)$. If $\tilde D=D^{(h-1)}$, then the minimum equals $D^{(h-1)}(i)<D^{(h)}(i)$, so $\max(D(i),D^{(h-1)}(i))=D^{(h-1)}(i)$. An intermediate event of $h$ on $\Gamma_i$ lies strictly between $D^{(h-1)}(i)$ and $D^{(h)}(i)$ by (a), so it is no mark. If $h$ is a single with $C_h=\{i\}$, an intermediate event together with the five marks $D^{(h)}(j)$, $j\ne i$, would be a cut by (a).

(c) If $D$ passes $h'$, then $D(i)\ge D^{(h')}(i)>D^{(h'-1)}(i)\ge D^{(h)}(i)$, so $D$ passes $h$ by (b).

(d) Fix $i$ and let $h_1<\cdots<h_q$ be the gates that change $i$. By (a) the events of $\Gamma_i$ above $D^{(0)}(i)$ and at most $D^{(N)}(i)$ are partitioned into the sets $Y_{h_k}\cap\Gamma_i$, which consist of the events above $D^{(h_{k-1})}(i)$ and at most $D^{(h_k)}(i)$ (with $h_0=0$), and $Y_h\cap\Gamma_i$ is empty for the other gates. Since $D^{(0)}\le D\le D^{(N)}$, (b) shows that $D(i)$ is one of the events $D^{(h_k)}(i)$ or $D^{(0)}(i)$; by (c) the gates $h_k$ passed by $D$ form an initial segment, and $D(i)$ is the output of the last one. The formula for $\dn D$ follows with Lemma~\ref{w6-lem:cuts}(a). If $\operatorname{ps}(D)\subseteq\operatorname{ps}(D')$, this formula gives $\dn D\subseteq\dn D'$; if $D\le D'$ and $D$ passes $h$, then $D'(i)\ge D(i)\ge D^{(h)}(i)$. The cut $D\wedge D'$ passes $h$ if and only if both pass $h$. The cut $D\vee D'$ passes $h$ if one of them does; if neither does, its marks on the chains of $C_h$ are at most $D^{(h-1)}(i)$ by (b). Finally $D^{(h)}$ passes every $h'\le h$ since $D^{(h)}\ge D^{(h')}$, and no $h'>h$ since $D^{(h)}(i)\le D^{(h'-1)}(i)<D^{(h')}(i)$.
\end{proof}

\textbf{The gate order:} Write $h\preceq h'$ if every cut that passes $h'$ passes $h$. This is a partial order on $\{1,\ldots,N\}$, the \emph{gate order} $\mathcal G$: it is reflexive and transitive, and if $h<h'$, then $D^{(h)}$ passes $h$ but not $h'$, so $h'\not\preceq h$. In particular $h\preceq h'$ implies $h\le h'$.

\begin{lemma}[passed sets]\label{w6-lem:ideals}
The sets $\operatorname{ps}(D)$, for the cuts $D$, are exactly the ideals of $\mathcal G$. So the cuts correspond bijectively to the antichains of $\mathcal G$, the cut $D_T$ of an antichain $T$ being the one with $\operatorname{ps}(D_T)=\dn T$, and $a_6$ is the number of antichains of $\mathcal G$, the empty one included. The gates of an antichain $T$ change pairwise disjoint sets of chains, so $\sum_{g\in T}\delta(g)\le6$, and the outputs of every $g\in T$ are marks of $D_T$.
\end{lemma}
\begin{proof}
Each $\operatorname{ps}(D)$ is an ideal by the definition of $\preceq$. The passed sets are closed under unions and intersections and contain $\varnothing=\operatorname{ps}(D^{(0)})$ (Lemma~\ref{w6-lem:gates}(d)). For a gate $h$, the intersection of all passed sets that contain $h$ is a passed set, and by definition it is $\{h':h'\preceq h\}$. Every nonempty ideal is the union of these sets over its elements, hence a passed set. If two gates of $T$ changed the same chain, they would be comparable by Lemma~\ref{w6-lem:gates}(c). For $g\in T$ and $i\in C_g$, a gate $g'>g$ that changes $i$ satisfies $g\preceq g'$, so $g'\notin\dn T$; hence $g$ is the last gate of $\dn T$ that changes $i$, and $D_T(i)=D^{(g)}(i)$ by Lemma~\ref{w6-lem:gates}(d).
\end{proof}

\begin{lemma}[counting]\label{w6-lem:count}
For an antichain $T$ of $\mathcal G$ let $\mathbf t(T)$ be the multiset of the sizes of its gates and
\[
 \psi_{\mathbf t}(\xi)=(1+\xi)^{6-\sum\mathbf t}\prod_{d\in\mathbf t}\bigl((1+\xi)^d-1\bigr).
\]
Then $a'_j=\sum_T[\xi^j]\psi_{\mathbf t(T)}(\xi)$ for $1\le j\le6$, the sum over all antichains $T$ of $\mathcal G$, the empty one included.
\end{lemma}
\begin{proof}
For $g\in T$ let $O_g\subseteq D_T$ be the set of outputs of $g$; these sets are disjoint and $|O_g|=\delta(g)$ (Lemma~\ref{w6-lem:ideals}). The number of subsets of $D_T$ with $j$ elements that meet every $O_g$ is $[\xi^j]\psi_{\mathbf t(T)}$. So it suffices to show that every set $S$ of events contained in some cut is, for exactly one antichain $T$, a subset of $D_T$ that meets every $O_g$, $g\in T$. The cuts containing $S$ are closed under $\wedge$, so there is a least one, $D^*$; let $T$ be the set of maximal elements of $\operatorname{ps}(D^*)$. If $S$ missed $O_g$ for some $g\in T$, the cut $D'$ with $\operatorname{ps}(D')=\operatorname{ps}(D^*)\setminus\{g\}$ would agree with $D^*$ outside the chains of $C_g$ (Lemma~\ref{w6-lem:gates}(d)), so $S\subseteq D'<D^*$, a contradiction. Conversely, let $S\subseteq D_T$ meet every $O_g$. A cut $D\supseteq S$ passes every $g\in T$: if $s\in S\cap O_g$ lies on $\Gamma_i$, then $D(i)=s=D^{(g)}(i)$, and Lemma~\ref{w6-lem:gates}(b) applies. So $\operatorname{ps}(D)\supseteq\dn T$, $D\ge D_T$, and $D_T$ is the least cut containing $S$; this determines $T$.
\end{proof}

\textbf{Slots:} There are six \emph{mark slots} $\mathsf M_1,\ldots,\mathsf M_6$ and four \emph{spare slots} $\mathsf S_1,\ldots,\mathsf S_4$. At each cut $D^{(h)}$, $0\le h\le N$, every man is in exactly one slot: $\mathsf M_i$ holds two men of the mark $D^{(h)}(i)$ and every spare slot holds one man ($12+4=16$). At $D^{(0)}$ the assignment is chosen arbitrarily; this is possible since the six marks have disjoint supports with at least two men each. The \emph{participants} $\operatorname{pt}(h)$ of a gate $h$ are the men of its inputs and of the events of $Y_h$. The \emph{slots} $\operatorname{sl}(h)$ of $h$ are the mark slots $\mathsf M_i$, $i\in C_h$, and the spare slots whose holder at $D^{(h-1)}$ is a participant. The assignment at $D^{(h)}$ is obtained from that at $D^{(h-1)}$ by changing only the slots of $h$: for $i\in C_h$ two men of the output $D^{(h)}(i)$ are put into $\mathsf M_i$, and the other participants into the spare slots of $h$. For a set $S$ of slots, $\operatorname{sh}(S)=(a,b)$ records its numbers $a$ of mark slots and $b$ of spare slots; shapes are compared coordinatewise.

\begin{lemma}[slots]\label{w6-lem:slots}
\begin{enumerate}[label=(\alph*)]
\item The participants of $h$ are the holders at $D^{(h-1)}$ of the slots of $h$, and also their holders at $D^{(h)}$; so the reassignment above is possible. A single uses a spare slot.
\item Call $h<h'$ \emph{consecutive uses} of a slot if both use it and no gate between them does. Then $h\preceq h'$. If a man participates in gates $h<h'$, there are gates $h=g_0<g_1<\cdots<g_q=h'$ in which he participates, each two neighbours being consecutive uses of a slot.
\item The gate order is the transitive closure $\sqsubseteq$ of the relation of consecutive uses. Hence incomparable gates use disjoint sets of slots, and two gates of which one covers the other in $\mathcal G$ share a slot.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) For $j\notin C_h$ the mark $D^{(h-1)}(j)$ is incomparable with the inputs and the local events of $h$ (Lemma~\ref{w6-lem:gates}(a)), so their supports are disjoint and no holder of $\mathsf M_j$ participates. The holders of $\mathsf M_i$, $i\in C_h$, are men of an input. So the participants are exactly the holders of the slots of $h$, and their number is $2\delta(h)$ plus the number of spare slots of $h$. The outputs are local events with disjoint supports, so two men of each can be put into its mark slot and the rest of the participants fill the spare slots of $h$. Let $h$ be a single on $\Gamma_i$ without a spare slot. Its input and its output are events of the two men of $\mathsf M_i$ only. An event strictly between them would lie in $\dn D^{(h)}$ and outside $\dn D^{(h-1)}$, hence be intermediate, which is excluded by Lemma~\ref{w6-lem:gates}(b). So the two events form an order-convex set on two men, which has at most $C(2)=1$ event (Lemma~\ref{u-lem:link}(a)), a contradiction.

(b) If the slot is $\mathsf M_i$, both gates change $i$, and Lemma~\ref{w6-lem:gates}(c) applies. Let it be a spare slot, held by the same man $y$ from $D^{(h)}$ to $D^{(h'-1)}$; by (a) he participates in $h$ and in $h'$. Let $e$ be the last event of $y$ among the inputs and local events of $h$, and $f$ his first one among those of $h'$. We show $e\le f$. If $f\in Y_{h'}$, then $f$ is run after $\dn D^{(h'-1)}\supseteq\dn D^{(h)}\ni e$, and both are events of $y$, so $e<f$. Otherwise $f=D^{(h'-1)}(i)$ for some $i\in C_{h'}$. If $f$ were the mark $D^{(h-1)}(i)$, then for $i\notin C_h$ it would be an untouched mark of $h$ and $y$ would not participate in $h$, and for $i\in C_h$ the mark on $\Gamma_i$ would have grown beyond $f$ at $D^{(h)}$. So $f>D^{(h-1)}(i)$ and $f\in Y_{h''}$ with $h\le h''<h'$. If $h''>h$, then $e<f$ as before. If $h''=h$, then $f$ is the output $D^{(h)}(i)$, which is maximal in $\dn D^{(h)}$, so no event of $y$ among those of $h$ lies above $f$, and $e=f$.

Now let a cut $D$ pass $h'$ but not $h$. For $i\in C_h$, $D(i)\le D^{(h-1)}(i)$; so every input and local event of $h$ lies on its chain at or above the mark of $D$: it is a mark of $D$ or lies outside $\dn D$. For $i\in C_{h'}$, $D(i)\ge D^{(h')}(i)$; so the inputs of $h'$ lie in $\dn D\setminus D$ and the local events of $h'$ in $\dn D$. If $e=f$, then $f$ is an input of $h'$, so $e\in\dn D\setminus D$, a contradiction. If $e<f$, then $e\in\dn D$, so $e$ is a mark of $D$, and $e<f\le D(j)$ for the chain $\Gamma_j$ of $f$ (Lemma~\ref{w6-lem:cuts}(a)); for $j$ equal to the chain of $e$ this is impossible, and otherwise two marks of $D$ are comparable. So $h\preceq h'$.

For the second statement note that the holders of a slot change only at gates that use it, and they participate in these gates. If $y$ participates in $g<g'$ and in no gate between, he stays in one slot from $D^{(g)}$ to $D^{(g'-1)}$; by (a) it is a slot of $g$ and of $g'$, and no gate between uses it.

(c) By (b), $h\sqsubseteq h'$ implies $h\preceq h'$. We show that every ideal of $\sqsubseteq$ is a passed set. It is then an ideal of $\mathcal G$ by Lemma~\ref{w6-lem:ideals}; so if $h\preceq h'$, the $\sqsubseteq$-ideal of the gates $g\sqsubseteq h'$ contains $h$, that is, $h\sqsubseteq h'$. Every $\sqsubseteq$-ideal is obtained from $\varnothing$ by adding, one at a time, a gate all of whose strict $\sqsubseteq$-predecessors are already present. So let $I$ be a $\sqsubseteq$-ideal with $I=\operatorname{ps}(D)$, and let $h\notin I$ be a gate with $g\in I$ for all $g\sqsubset h$. For $i\in C_h$ the gates changing $i$ before $h$ are in $I$ and those after $h$ are not, so $D(i)=D^{(h-1)}(i)$ (Lemma~\ref{w6-lem:gates}(d)). Put $D'(i)=D^{(h)}(i)$ for $i\in C_h$ and $D'(i)=D(i)$ otherwise, and $Z=\dn D\cup Y_h$.

First, $Z$ is an ideal of $P$. Let $f\in Y_h$ and $e<f$, with $e\notin Y_h$ and $e\notin\dn D^{(0)}$. Then $e\in\dn D^{(h)}$, so $e\in Y_g$ with $g<h$. Take a chain of covers $e=e_0<e_1<\cdots<e_r=f$; its events lie in $\dn D^{(h)}$ and outside $\dn D^{(0)}$, so each lies in some $Y_{g_k}$. Consecutive events share a man, who participates in both gates; and if $g_k\ne g_{k+1}$ then $g_k<g_{k+1}$, since otherwise $e_k$ would lie below an event of $\dn D^{(g_k-1)}$. By (b), $g=g_0\sqsubseteq g_1\sqsubseteq\cdots\sqsubseteq h$, so $g\sqsubset h$, $g\in I$ and $e\in\dn D$.

By Lemma~\ref{w6-lem:cuts}(a) and Lemma~\ref{w6-lem:gates}(a), the events of $Z$ on $\Gamma_i$ are those at most $D'(i)$, so the maximal events of $Z$ are among the six events $D'(i)$. Suppose $D'(i)<D'(j)$. Both cannot be marks of $D$, nor both outputs of $h$ (marks of $D^{(h)}$). If $D'(j)=D(j)$ and $D'(i)\in Y_h$, then $D'(i)\in\dn D$, but $Y_h\cap\dn D=\varnothing$ by Lemma~\ref{w6-lem:gates}(d). Let $D'(i)=D(i)$ with $i\notin C_h$, and $D'(j)\in Y_h$. A chain of covers from $D(i)$ to $D'(j)$ lies in $Z$; its first event after $D(i)$ cannot lie in $\dn D$, since $D(i)$ is maximal there, so it lies in $Y_h$ and shares a man $y$ with $D(i)$, who participates in $h$. As $D(i)<D'(j)\in\dn D^{(h)}$ and $D(i)\notin Y_h$, the mark $D(i)$ is $D^{(0)}(i)$ or the output of a gate before $h$. If a gate $g'<h$ had $D(i)$ as input, then $y$ would participate in $g'$ and $h$, so $g'\sqsubset h$ by (b) and $g'\in I$; but $g'$ changes $i$ after the gate of $I$ whose output is $D(i)$, which is the last gate of $I$ changing $i$ (if $D(i)=D^{(0)}(i)$, no gate of $I$ changes $i$), a contradiction. So $D(i)$ is still a mark of $D^{(h-1)}$, hence of $D^{(h)}$, and $D(i)<D^{(h)}(j)$ compares two marks of $D^{(h)}$, a contradiction. So $D'$ is a cut, $\dn D'=Z$, and $\operatorname{ps}(D')=I\cup\{h\}$ by Lemma~\ref{w6-lem:gates}(d).

Gates that share a slot are $\sqsubseteq$-comparable, since the uses of a slot form a chain of consecutive uses. If $h'$ covers $h$, the chain of consecutive uses from $h$ to $h'$ has no intermediate member, so $h,h'$ are consecutive uses of a slot.
\end{proof}

\begin{lemma}[convex sets of gates]\label{w6-lem:convex}
Let $X$ be an order-convex set of gates, $I_1$ the set of gates outside $X$ below some gate of $X$, and $D_1$, $D_2$ the cuts with $\operatorname{ps}(D_1)=I_1$ and $\operatorname{ps}(D_2)=I_1\cup X$. Let $\operatorname{sl}(X)$ be the union of the slots of the gates of $X$, with $\operatorname{sh}(\operatorname{sl}(X))=(a,b)$, and $\operatorname{pt}(X)$ the union of their participants.
\begin{enumerate}[label=(\alph*)]
\item The mark slots of $X$ are the $\mathsf M_i$ of the chains changed by gates of $X$, and for each such $i$ the mark $D_1(i)$ is the input of the first gate of $X$ that changes $i$. The set $B(X)$ of these $a$ marks and the events of $\bigcup_{h\in X}Y_h=\dn D_2\setminus\dn D_1$ is order-convex.
\item $\operatorname{pt}(X)$ is the set of men of $B(X)$, and it has exactly $2a+b$ men: for each $\sigma\in\operatorname{sl}(X)$, the holders of $\sigma$ at the entry of the first gate of $X$ that uses $\sigma$.
\item If $a\ge1$, then $\sum_{h\in X}\delta(h)\le C(2a+b)-a$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) $I_1$ and $I_1\cup X$ are ideals of $\mathcal G$: if $g'\preceq g\in I_1$ with $g\preceq x\in X$ and $g'\in X$, then $g\in X$ by convexity. The formula of Lemma~\ref{w6-lem:gates}(d) gives $\dn D_2\setminus\dn D_1=\bigcup_{h\in X}Y_h$. Let $x$ be the first gate of $X$ that changes $i$. A gate $g<x$ changing $i$ satisfies $g\preceq x$ and $g\notin X$, so $g\in I_1$; a gate $g>x$ changing $i$ satisfies $x\preceq g$, and $g\in I_1$ would put $g$ into $X$ by convexity. So $D_1(i)=D^{(x-1)}(i)$. Run $\dn D_1$ with the $a$ marks $D_1(i)$ last (they are maximal in $\dn D_1$), then $\dn D_2\setminus\dn D_1$; $B(X)$ is a consecutive block of this run order, hence order-convex.

(b) The inputs of later gates of $X$ on $\Gamma_i$ are outputs of earlier ones, so $\operatorname{pt}(X)$ is the set of men of $B(X)$. For $y\in\operatorname{pt}(X)$ let $x(y)$ be the first gate of $X$ in which he participates and $\sigma(y)$ the slot he holds at its entry; $\sigma(y)\in\operatorname{sl}(x(y))$ by Lemma~\ref{w6-lem:slots}(a). For $\sigma\in\operatorname{sl}(X)$ let $x_\sigma$ be the first gate of $X$ using $\sigma$. Suppose $\sigma(y)=\sigma$ and $x_\sigma<x(y)$, and let $p$ be the last gate before $x(y)$ that uses $\sigma$; then $x_\sigma\sqsubseteq p\sqsubseteq x(y)$, so $p\in X$ by convexity; $y$ holds $\sigma$ at $D^{(p)}$ and participates in $p<x(y)$, a contradiction. Conversely let $y$ hold $\sigma$ at the entry of $x_\sigma$; then $y$ participates in $x_\sigma$. If $x(y)<x_\sigma$, then $\sigma$ is used before $x_\sigma$ (otherwise $y$ would hold $\sigma$ at the entry of $x(y)$, and $x(y)$ would use $\sigma$); the last such use $p$ has $y$ as participant, and $x(y)\sqsubseteq p\sqsubseteq x_\sigma$ by Lemma~\ref{w6-lem:slots}(b), so $p\in X$ uses $\sigma$ before $x_\sigma$, a contradiction. So the men $y$ with $\sigma(y)=\sigma$ are exactly the holders of $\sigma$ at the entry of $x_\sigma$: two for a mark slot and one for a spare slot.

(c) By (a), (b) and Lemma~\ref{u-lem:link}(a), the convex set $B(X)$ on $2a+b$ men has at most $C(2a+b)$ events. It contains $a$ marks and the $\sum_{h\in X}\delta(h)$ outputs of the gates of $X$.
\end{proof}

\textbf{Capacities:} Put $\operatorname{cap}(0,b)=0$, $\operatorname{cap}(1,1)=1$, $\operatorname{cap}(1,2)=4$, $\operatorname{cap}(2,1)=6$, and $\operatorname{cap}(a,b)=C(2a+b)-a$ for the other $a\ge1$. This function is nondecreasing in each argument; for instance $\operatorname{cap}(1,b)=0,1,4,9,14$ and $\operatorname{cap}(2,b)=4,6,13,19,26$ for $b=0,\ldots,4$.

\begin{lemma}[capacities; computer-assisted in (b)--(d)]\label{w6-lem:cap}
Let $X$ be an order-convex set of gates with $\operatorname{sh}(\operatorname{sl}(X))\le(a,b)$.
\begin{enumerate}[label=(\alph*)]
\item $\sum_{h\in X}\delta(h)\le\operatorname{cap}(a,b)$.
\item If $(a,b)=(1,1)$ the sum is at most $1$, and if $(a,b)=(1,2)$ it is at most $4$.
\item Each output of a double lies above both of its inputs. If $(a,b)=(2,1)$, then $X$ contains at most two doubles.
\item If $(a,b)=(2,1)$, the sum is at most $6$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) follows from (b), (d), Lemma~\ref{w6-lem:convex}(c) and monotonicity; a set without mark slots has no gates.

(b) All gates of $X$ use the one mark slot $\mathsf M_i$, so they are singles on $\Gamma_i$, they form a chain in $\mathcal G$, and they have no intermediate events. So $B(X)$ consists of the input and the outputs, which are successive events of $\Gamma_i$; it is a chain of $1+|X|$ events on at most $2+b$ men (Lemma~\ref{w6-lem:convex}). On three men a genuine history has at most two events (Lemma~\ref{u-lem:link}(a)), so $|X|\le1$. The program \code{sixcuts/small.py} enumerates all genuine histories on three and on four men (all cycles, returns forbidden, starting from a fixed matching) and asserts that no history on three men has three events and that no history on four men has six events forming a chain; so $|X|\le4$ for $b=2$ (output \code{results/sixcuts\_small.out}).

(c) Let $h$ be a double with $C_h=\{i,j\}$ and outputs $y_i,y_j$. The output $y_i$ is not below the input $D^{(h-1)}(j)$, since it is not in $\dn D^{(h-1)}$. If it were incomparable with it, then $y_i$, $D^{(h-1)}(j)$ and the four untouched marks would be a cut (Lemma~\ref{w6-lem:gates}(a)) that passes $h$ on one changing chain and not on the other, against Lemma~\ref{w6-lem:gates}(b). So $y_i>D^{(h-1)}(j)$, and $y_i>D^{(h-1)}(i)$ on $\Gamma_i$. Let now $\operatorname{sl}(X)\subseteq\{\mathsf M_i,\mathsf M_j,\sigma\}$ with a spare slot $\sigma$, and suppose that $X$ contains doubles $h_1<h_2<h_3$; they all change $i$ and $j$. The inputs of $h_{k+1}$ are at least the outputs of $h_k$ on their chains, so both outputs of $h_{k+1}$ lie above both outputs of $h_k$, and both outputs of $h_1$ above both marks $D_1(i)$, $D_1(j)$. Run $B(X)$ with these two marks first (they are minimal in $B(X)$) and the outputs of each gate at the end of its block. Relabel the at most five men of $B(X)$ so that the two marks are the cycles $(0,1)$ and $(2,3)$ or $(0,1)$ and $(2,3,4)$, and the women so that man $k$ holds woman $k$ at the start of $B(X)$. Each man changes partner at most four times, so there are at most $20$ changes; the two marks and the six outputs of $h_1,h_2,h_3$ take at least $16$, so at most $4$ changes remain for the extra men of these eight events and for all other events. The program \code{sixcuts/five.py} (function \code{two\_slots(5,3)}) searches all sequences of this kind on five men: after the marks, any cycles without returns within the remaining changes, then a pair of disjoint output cycles, and so on. It records for each man two bits, whether his last event lies above the first, respectively the second, of the two current reference events (the marks, then the outputs of the last double), and it requires that each output cycle contain a man with each bit. It asserts that no sequence reaches three pairs; the numbers of prefixes with zero to three pairs are $2$, $284$, $350$ and $0$ (output \code{results/sixcuts\_five.out}; the two further searches on six men printed there are not used).

(d) Suppose the sum is at least $7$. Then $B(X)$, on at most five men, contains the two input marks and at least seven outputs, which take at least $18$ of the at most $20$ changes. A mark coexisting with another one on five men has at most three men, so the cycles involved have length two or three, and with only two changes left an intermediate event of a double is a single swap and occurs at most once. The program \code{sixcuts/two.py} searches all such sequences starting from the marks $(0,1),(2,3)$ or $(0,1),(2,3,4)$: a single replaces one mark by a cycle disjoint from the other mark (singles have no intermediate events); a double replaces both marks by two disjoint cycles, each containing men descended from both inputs (traced by two bits as in (c)), possibly after one swap when two changes remain. It asserts that the sum of sizes stays below $7$; the numbers of prefixes by sum $0,\ldots,6$ are $2$, $5$, $62$, $154$, $326$, $406$, $64$ (output \code{results/sixcuts\_two.out}).
\end{proof}

\textbf{The credit of a cut:} For an antichain $T$ of $\mathcal G$ and $g\in T$, the \emph{private past} of $g$ is the set of gates below $g$ and below no other gate of $T$; its slots form the \emph{private slot set}, of shape $u_T(g)$, the \emph{private shape}. The private pasts of distinct gates of $T$ are mutually incomparable, so their slot sets are disjoint (Lemma~\ref{w6-lem:slots}(c)); and $u_T(g)\ge(\delta(g),\ind_{\delta(g)=1})$, where $\ind_{\delta(g)=1}$ is $1$ if $g$ is a single and $0$ otherwise, by the own slots of $g$ and Lemma~\ref{w6-lem:slots}(a).

\begin{lemma}[credit of a cut]\label{w6-lem:credit}
Let $T$ be an antichain of $\mathcal G$, $g\in T$ a single on $\Gamma_i$ with $u_T(g)=(a,b)$, and $x=D_T(i)$ its output. Then $3\le s_x\le2+b$, and $s_x=2+b$ if $a=1$.
\end{lemma}
\begin{proof}
Put $D=D_T$. By Lemma~\ref{u-lem:link}(c), $\operatorname{lk}(D\setminus\{x\})$ has width at most one, so it is a chain, and each of its events forms a cut with $D\setminus\{x\}$; that event lies on $\Gamma_i$. The private past of $x$ is the chain $z_1<\cdots<z_q=x$ of the events of this link below $x$. Let $D^{[k]}$ be the cut $(D\setminus\{x\})\cup\{z_k\}$ and $H=\operatorname{ps}(D)\setminus\operatorname{ps}(D^{[1]})$, an order-convex set. A gate $h\in H$ changing $j\ne i$ would satisfy $D(j)\ge D^{(h)}(j)>D^{(h-1)}(j)\ge D^{[1]}(j)$ by Lemma~\ref{w6-lem:gates}(b), although $D(j)=D^{[1]}(j)$; so $H$ consists of singles on $\Gamma_i$, which have no intermediate events. All gates of $\operatorname{ps}(D^{[1]})$ that change $i$ precede those of $H$ (Lemma~\ref{w6-lem:gates}(c)), so $z_1=D^{[1]}(i)$ is the input of the first gate of $H$. For $h\in H$, the set $\operatorname{ps}(D^{[1]})\cup\dn h$ is an ideal of $\mathcal G$; its cut agrees with $D$ off $\Gamma_i$ and has the output of $h$ as mark on $\Gamma_i$, so this output is one of the $z_k$. Conversely, for $k>1$ the last gate of $\operatorname{ps}(D^{[k]})$ changing $i$ lies in $H$. Hence the private past of $x$ is $B(H)=\{z_1\}\cup\bigcup_{h\in H}Y_h$, and by Lemma~\ref{w6-lem:convex}(b) $s_x=2+b_H$, where $b_H$ is the number of spare slots of $H$.

Every $h\in H$ lies in the private past of $g$: $h\preceq g$, since $g$ is the last gate of $\dn T$ changing $i$ (Lemma~\ref{w6-lem:ideals}); and if $h\preceq g'$ for another $g'\in T$, then $g'\notin H$ (it does not change $i$), so $g'\in\operatorname{ps}(D^{[1]})$ and $h\in\operatorname{ps}(D^{[1]})$, a contradiction. So $\operatorname{sl}(H)$ lies in the private slot set of $g$, and $b_H\le b$. Since $g$ is maximal in $\dn T$, the set $\dn T\setminus\{g\}$ is a passed set, whose cut has the input of $g$ on $\Gamma_i$ and agrees with $D$ elsewhere; this input lies in the private past of $x$, so $q\ge2$. An order-convex set with two events has at least three men (Lemma~\ref{u-lem:link}(a)), so $s_x\ge3$.

Let $a=1$. Then every gate of the private past of $g$ uses only the mark slot $\mathsf M_i$, so it is a single on $\Gamma_i$. The private past is a filter of $\dn T$: if $h$ is in it and $h\preceq h'\in\dn T$, then $h'$ is below $g$ only, since $h'\preceq g''\in T$ gives $h\preceq g''$. So $\dn T$ minus the private past is a passed set, whose cut $D^*$ agrees with $D$ off $\Gamma_i$. Its mark $D^*(i)$ lies in $\operatorname{lk}(D\setminus\{x\})$ below $x$, so $D^*=D^{[k]}$ for some $k$, and the private past of $g$ is $\operatorname{ps}(D)\setminus\operatorname{ps}(D^{[k]})\subseteq H$. So it equals $H$, $b_H=b$, and $s_x=2+b$.
\end{proof}

\textbf{Links of gate antichains:} For an antichain $T$ of $\mathcal G$ let $\mathbf t=\mathbf t(T)$, let $F_T$ be the set of gates incomparable with every gate of $T$ (all gates if $T=\varnothing$), and put $\bar a_T=6-\sum\mathbf t$ and $\bar b_T=4-\#\{d\in\mathbf t:d=1\}$. For $g\in F_T$ the \emph{support} $\operatorname{sl}_T(g)$ is the union of the slots of the gates of $F_T$ below or equal to $g$, and $\operatorname{sh}_T(g)$ its shape. The \emph{small} shapes are $(1,1)$, $(1,2)$, $(1,3)$, $(2,0)$, $(2,1)$: the shapes $(a,b)$ with $2a+b\le5$ that a support can have, since a support contains a mark slot and is not of shape $(1,0)$ (Lemma~\ref{w6-lem:slots}(a)).

\begin{lemma}[links of gate antichains]\label{w6-lem:link}
\begin{enumerate}[label=(\alph*)]
\item $F_T$ is order-convex, and its gates use only slots not used by gates of $T$: at most $\bar a_T$ mark slots and at most $\bar b_T$ spare slots. If $h,n\in F_T$ and $n$ covers $h$ in $F_T$, they share a slot.
\item $\operatorname{sh}_T(g)\ge(\delta(g),\ind_{\delta(g)=1})$; if $h\preceq g$ in $F_T$ then $\operatorname{sl}_T(h)\subseteq\operatorname{sl}_T(g)$; and $\operatorname{sl}_T(g)$ is the private slot set of $g$ at the antichain $T\cup\{g\}$.
\item For $\sigma\in\operatorname{sl}(g)$ let $p_\sigma(g)$ be the last gate of $F_T$ before $g$ that uses $\sigma$, if any. Then $\operatorname{sl}_T(g)=\operatorname{sl}(g)\cup\bigcup_\sigma\operatorname{sl}_T(p_\sigma(g))$.
\item For a set $S$ of slots, the gates $g\in F_T$ with $\operatorname{sl}_T(g)\subseteq S$ form an ideal of $F_T$ that is order-convex in $\mathcal G$ and has total size at most $\operatorname{cap}(\operatorname{sh}S)$; the gates with $\operatorname{sl}_T(g)=S$ form an order-convex set.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The proof of Lemma~\ref{u-lem:link}(b) uses only the order, so $F_T$ is order-convex. Gates of $F_T$ are incomparable with those of $T$, so they avoid their slots (Lemma~\ref{w6-lem:slots}(c)); the gates of $T$ use $\sum\mathbf t$ mark slots, and each single of $T$ uses its own spare slot. A cover in $F_T$ is a cover in $\mathcal G$ by convexity, and Lemma~\ref{w6-lem:slots}(c) applies. (b) The first two statements are clear. The private past of $g$ at $T\cup\{g\}$ is the set of gates below $g$ and incomparable with $T$. (c) Let $h\preceq g$, $h\ne g$, in $F_T$, and take a chain of covers of $F_T$ from $h$ to $g$; its last cover $h'$, $g$ shares a slot $\sigma\in\operatorname{sl}(g)$. The last gate $p$ before $g$ using $\sigma$ satisfies $h'\sqsubseteq p\sqsubseteq g$, so $p\in F_T$, $p=p_\sigma(g)$, and $h\preceq p_\sigma(g)$. (d) The first set is an ideal of $F_T$ by (b), hence order-convex in $\mathcal G$, and its gates use only slots of $S$; Lemma~\ref{w6-lem:cap}(a) applies. The second set is convex since supports grow along the order.
\end{proof}

\textbf{States:} For $2\le|T|\le4$ let $\mathbf v(T)=(v_1,v_2)$, where $v_1$ and $v_2$ are the numbers of minimal gates of $F_T$ whose own slots have shape $(1,1)$, respectively $(2,0)$; for the other $T$ put $\mathbf v(T)=(0,0)$.

\begin{lemma}[states]\label{w6-lem:state}
Let $2\le|T|\le4$, $\bar a=\bar a_T$, $\bar b=\bar b_T$.
\begin{enumerate}[label=(\alph*)]
\item $v_1$ is the number of distinct supports of shape $(1,1)$ in $F_T$, and $v_2$ that of shape $(2,0)$. A gate with support of shape $(1,1)$ is the only gate with that support. Moreover $v_1\le\min(\bar a,\bar b)$ and $v_1+2v_2\le\bar a$, and if $F_T$ has a gate with support of shape $(1,1)$, respectively $(2,0)$, then $v_1\ge1$, respectively $v_2\ge1$.
\item Let $|T|\le3$, let $g\in F_T$ have size $\delta$ and $\operatorname{sh}_T(g)=u=(u_1,u_2)$, and let $\mathbf v(T)=(v_1,v_2)$ and $\mathbf v(T\cup\{g\})=(w_1,w_2)$. If $u=(1,1)$ then $(w_1,w_2)=(v_1-1,v_2)$, and if $u=(2,0)$ then $(w_1,w_2)=(v_1,v_2-1)$. In every case there are integers $0\le i\le\min(v_1,w_1)$ and $0\le j\le\min(v_2,w_2)$ with
\[
\begin{gathered}
 i+2j+u_1\le\bar a,\quad i+u_2\le\bar b,\quad(v_1-i)+2(v_2-j)\le u_1,\quad v_1-i\le u_2,\\
 (w_1-i)+(w_2-j)\le u_1+u_2-\delta-\ind_{\delta=1},\quad w_2-j\le u_1-\delta .
\end{gathered}
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(a) A minimal gate $g$ of $F_T$ has $\operatorname{sl}_T(g)=\operatorname{sl}(g)$. Let $S$ have shape $(1,1)$. The gates with support contained in $S$ have total size at most $\operatorname{cap}(1,1)=1$ (Lemma~\ref{w6-lem:link}(d)), so there is at most one, and it is minimal. Let $S=\{\mathsf M_i,\mathsf M_j\}$. The gates with support contained in $S$ are doubles that change $i$ and $j$, since a single needs a spare slot; they form a chain, and its first gate is minimal in $F_T$, with own slots $S$. Conversely a minimal gate with own slots $S$ of shape $(1,1)$ or $(2,0)$ has support $S$. This gives the bijections. Distinct minimal gates are incomparable, so their slots are disjoint, which gives the inequalities.

(b) Let $T'=T\cup\{g\}$; then $F_{T'}$ is the set of gates of $F_T$ incomparable with $g$, and $|T'|\le4$, so $\mathbf v(T')$ is the pair of counts for $F_{T'}$. A minimal gate of $F_T$ incomparable with $g$ (a \emph{survivor}) is minimal in $F_{T'}$; let $i$ and $j$ be the numbers of survivors with own shape $(1,1)$ and $(2,0)$. A survivor is incomparable with every gate of $F_T$ below $g$ (it is not below $g$, and it is minimal), so its slots avoid $\operatorname{sl}_T(g)$; this gives the first two inequalities. The other minimal gates of $F_T$ lie below $g$, so their slots are disjoint subsets of $\operatorname{sl}_T(g)$, which gives the third and fourth. Let $n$ be a minimal gate of $F_{T'}$ that is not minimal in $F_T$, and let $n$ cover $h$ in $F_T$. Then $h\notin F_{T'}$, so $h$ is comparable with $g$; $h\succeq g$ would give $n\succ g$, so $h\preceq g$ and $\operatorname{sl}(h)\subseteq\operatorname{sl}_T(g)$. By Lemma~\ref{w6-lem:link}(a), $h$ and $n$ share a slot, which lies in $\operatorname{sl}_T(g)$ but not in $\operatorname{sl}(g)$, since $n$ and $g$ are incomparable. These new minimal gates are pairwise incomparable, so the shared slots are distinct; there are at most $u_1+u_2-\delta-\ind_{\delta=1}$ of them, since $\operatorname{sl}(g)$ has $\delta$ mark slots and, for a single, a spare slot; and for those of own shape $(2,0)$ the shared slot is a mark slot, at most $u_1-\delta$ of them. This gives the last two inequalities. If $u=(1,1)$, then $g$ is the only gate of $F_T$ below or equal to $g$, the only minimal gate lost is $g$, and no new one appears since $\operatorname{sl}_T(g)=\operatorname{sl}(g)$. If $u=(2,0)$, the gates of $F_T$ below or equal to $g$ form the chain of (a) for $S=\operatorname{sl}(g)$; the only minimal gate lost is its first gate, and again no new one appears.
\end{proof}

\textbf{Rectangular bounds:} For an antichain $T$ and a shape $(h,l)$ let $W_T(h,l)$ be the total size of the gates $g\in F_T$ with $\operatorname{sh}_T(g)\le(h,l)$. Define $\operatorname{rect}(\bar a,\bar b;1,1)=\min(\bar a,\bar b)$, and for $(h,l)\ne(1,1)$ let $\operatorname{rect}(\bar a,\bar b;h,l)$ be the least of $\operatorname{cap}(\bar a,\bar b)$ and the largest value of
\[
 \sum_iz_i+\min\Bigl(\Bigl\lfloor\tfrac12\sum_iH_i\Bigr\rfloor,\ \sum_iH_i-\max_iH_i\Bigr),\qquad z_i=\operatorname{cap}(u_i),\ H_i=\operatorname{cap}(h,l)-z_i,
\]
over all nonempty families of sizes $d_1,\ldots,d_k$ with $k\le5$, $\sum d_i\le\bar a$ and at most $\bar b$ of them equal to one, and shapes $u_i$ with $(d_i,\ind_{d_i=1})\le u_i\le(h,l)$ and $\sum_iu_i\le(\bar a,\bar b)$ (or $0$ if there is no such family).

\begin{lemma}[rectangular bounds]\label{w6-lem:rect}
$W_T(h,l)\le\operatorname{rect}(\bar a_T,\bar b_T;h,l)$.
\end{lemma}
\begin{proof}
The gates in question form an ideal $X$ of $F_T$ (Lemma~\ref{w6-lem:link}(b)). If $(h,l)=(1,1)$, these gates are the gates with support of shape $(1,1)$; by Lemma~\ref{w6-lem:state}(a) (whose proof of this point does not use $|T|$) distinct ones have distinct, hence disjoint, supports with one mark slot and one spare slot, and each has size one. Otherwise let $X$ be nonempty, with maximal gates $g_1,\ldots,g_k$. They form an antichain of $F_T$, so their sizes form a family as above ($k\le5$ since each uses two slots). Their private pasts within $F_T$ (gates of $F_T$ below $g_i$ only) are order-convex, have disjoint slot sets of shapes $u_i\le\operatorname{sh}_T(g_i)\le(h,l)$, and have total sizes $z'_i\le\operatorname{cap}(u_i)$; the gates of $F_T$ below $g_i$ have total size at most $\operatorname{cap}(h,l)$ (Lemma~\ref{w6-lem:link}(d)). A gate of $X$ outside all private pasts is below at least two maxima. So, as in the proof of Lemma~\ref{u-lem:short} with sizes in place of numbers of events, the total size of these shared gates is at most $\lfloor\frac12\sum_iH'_i\rfloor$ and at most $\sum_{i'\ne i}H'_{i'}$ for each $i$, where $H'_i=\operatorname{cap}(h,l)-z'_i$. The resulting bound does not decrease when a $z'_i$ is raised by one, so $z'_i$ may be replaced by $\operatorname{cap}(u_i)\le\operatorname{cap}(h,l)$. The total size of $F_T$ is at most $\operatorname{cap}(\bar a_T,\bar b_T)$ (Lemma~\ref{w6-lem:link}(a),(d)).
\end{proof}

\textbf{Small supports:} Let $T\ne\varnothing$. The gates of $F_T$ with small support form an ideal of $F_T$, since a support contained in a small one is small. Number the available slots, the mark slots first, and order these gates by the number $2a+b$ for the shape of their support, then by the support read as a binary number, then by their numbering. This is a linear extension: if $h\prec g$, then $\operatorname{sl}_T(h)\subseteq\operatorname{sl}_T(g)$, and a proper subset has a smaller value of $2a+b$. In it the gates with a given support $S$ form a consecutive block $X_S$. Its \emph{touched set} $\tau(S)=\operatorname{sl}(X_S)$ is a subset of $S$ containing a mark slot and at least two slots, so it has a small shape. Let $\mathcal O(S)$ be the list of shapes of the supports that occur and are proper subsets of $S$; these shapes are $(1,1)$, $(1,2)$ or $(2,0)$.

\begin{lemma}[small supports; computer-assisted in (d)]\label{w6-lem:small}
Let $T\ne\varnothing$, and let $S$ be a small set of slots that occurs as a support in $F_T$; let $\kappa_S$ be the total size of $X_S$.
\begin{enumerate}[label=(\alph*)]
\item Let $z(\sigma)$ be the support of the last gate before $X_S$ (in the order above) that uses $\sigma$, or $\varnothing$. Then $S=\tau(S)\cup\bigcup_{\sigma\in\tau(S)}z(\sigma)$, and after $X_S$ the support of the last gate using $\sigma$ is $S$ for every $\sigma\in\tau(S)$ and unchanged otherwise.
\item $\kappa_S\le\operatorname{cap}(\operatorname{sh}S)-\sum_{S'}a(S')$, the sum over the occurring supports $S'\subsetneq S$, with $a(S')$ their numbers of mark slots, and $\kappa_S\le\operatorname{cap}(\operatorname{sh}\tau(S))$. If $\operatorname{sh}S=(1,b)$ the gates of $X_S$ are singles, and if $\operatorname{sh}S=(2,0)$ they are doubles. If $\operatorname{sh}S=(2,1)$, $X_S$ consists of $i$ singles and $j\le2$ doubles with $i+2j=\kappa_S$, $j=0$ if $\tau(S)$ has one mark slot, $i=0$ if $\tau(S)$ has no spare slot, and $j\ge1$ if $\mathcal O(S)$ is empty.
\item If $\bar a_T=\bar b_T=2$ and supports of shapes $(1,2)$ and $(2,1)$ both occur, then $\kappa_S\le1$ for each of them.
\item If $\operatorname{sh}S=(1,3)$, then $\kappa_S\le7$. If $\operatorname{sh}S=(2,1)$ and $(1,1)\notin\mathcal O(S)$, then $\kappa_S\le5-2\,\#\{(2,0)\in\mathcal O(S)\}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let the gates of $X_S$ be $g_1,g_2,\ldots$ in this order. By Lemma~\ref{w6-lem:link}(c), applied in this linear extension, $S=\operatorname{sl}_T(g_k)$ is the union of $\operatorname{sl}(g_k)$ and the current supports on its slots, which are $z(\sigma)$ or $S$. So $S\supseteq\tau(S)\cup\bigcup_{\sigma\in\tau(S)}z(\sigma)$ (take for each $\sigma$ the first $g_k$ using it), and $S=\operatorname{sl}_T(g_1)$ is contained in the right side. The last statement is the definition of $p_\sigma$.

(b) The gates with support contained in $S$ have total size at most $\operatorname{cap}(\operatorname{sh}S)$ (Lemma~\ref{w6-lem:link}(d)). They include, for each occurring $S'\subsetneq S$, the gates of $X_{S'}$, whose size is at least $a(S')$: for $S'$ of shape $(1,1)$ or $(1,2)$ at least one gate, for $(2,0)$ at least one double. The set $X_S$ is convex (Lemma~\ref{w6-lem:link}(d)) and uses only the slots of $\tau(S)$, which gives the second bound (Lemma~\ref{w6-lem:cap}(a)). A gate of size $d$ uses $d$ mark slots, and a single a spare slot, which gives the statements on sizes; Lemma~\ref{w6-lem:cap}(c) gives $j\le2$. If $\mathcal O(S)$ is empty, a minimal gate of the ideal of gates with support in $S$ has own slots $S$, with two mark slots, so it is a double of $X_S$.

(c) Let $S_1=\{\mathsf M,\mathsf S,\mathsf S'\}$ of shape $(1,2)$ and $S_2$ of shape $(2,1)$ occur, where $\mathsf M$ is a mark slot and $\mathsf S,\mathsf S'$ are the two spare slots. Neither contains the other, so no gate of $X_{S_1}$ is comparable with one of $X_{S_2}$ (comparable gates have nested supports), and their slots are disjoint. Every gate of $X_{S_1}$ uses $\mathsf M$; so the gates of $X_{S_2}$ avoid $\mathsf M$, are singles on the other mark slot, and use the spare slot of $S_2$, say $\mathsf S$. Then the gates of $X_{S_1}$ avoid $\mathsf S$ and use only $\mathsf M$ and $\mathsf S'$. So each of $X_{S_1}$, $X_{S_2}$ is a convex set using slots of shape $(1,1)$, and has total size at most $\operatorname{cap}(1,1)=1$.

(d) Let $\operatorname{sh}S=(1,3)$ with mark slot $\mathsf M_i$, and let $X$ be the ideal of gates of $F_T$ with support in $S$; it consists of singles $x_1<x_2<\cdots$ on $\Gamma_i$, and $B(X)$ is the chain formed by the input $D_1(i)$ and the outputs. Each of its events covers the previous one in $P$, since $B(X)$ is order-convex, so consecutive events share a man. The support of $x_k$ is $\operatorname{sl}(\{x_1,\ldots,x_k\})$, so by Lemma~\ref{w6-lem:convex}(b) it equals $S$ exactly when all five men of $B(X)$ have appeared in the events up to the output of $x_k$. Suppose eight gates have support $S$. The first nine events of $B(X)$ take at least $18$ of the at most $20$ changes of five men, so their extra men take at most two changes and the input has at most four men. The first test of \code{sixcuts/local.py} starts from an input $(0,\ldots,k-1)$, $2\le k\le4$, and adds cycles without returns, each meeting the previous one, within these two extra changes; it counts the cycles at the end of which all five men have appeared, and asserts that there are at most seven.

Let $\operatorname{sh}S=(2,1)$ with no occurring support of shape $(1,1)$ inside $S$, and let $X$ be as before. A minimal gate of $X$ has its own slots as support, so it is not a single (whose own slots would have shape $(1,1)$); so the minimal gates of $X$ are doubles on the same two mark slots, there is only one, and it is the first gate of $X$. Suppose the total size of $X$ is at least $6$: the two input marks and six outputs take at least $16$ of the $20$ changes. The second test of \code{sixcuts/local.py} starts from the marks $(0,1),(2,3)$ or $(0,1),(2,3,4)$, begins with a double, and then allows singles (a cycle disjoint from the other mark) and doubles (any cycles as intermediate events, then two disjoint output cycles each containing men descended from both inputs, traced by two bits as in Lemma~\ref{w6-lem:cap}(c)), within four extra changes; it asserts that the total size stays below $6$. So $X$ has total size at most $5$. A support of shape $(2,0)$ inside $S$ carries at least one double, which gives the claim. The output is \code{results/sixcuts\_local.out}.
\end{proof}

\textbf{Prices:} The file \code{gates.txt} in the folder \code{sixcuts/main} lists integer prices $\pi(\mathbf t',d,u,\mathbf w)$, nonnegative integers $\varphi(\mathbf t,\mathbf v,h,l)$ and $\nu_1,\nu_2,\nu_3$; prices not listed are zero. Put $\nu_6=0$. Every antichain $T$ of $\mathcal G$ sends to $T\cup\{g\}$, for every $g\in F_T$, the amount $\pi\bigl(\mathbf t(T\cup\{g\}),\delta(g),\operatorname{sh}_T(g),\mathbf v(T\cup\{g\})\bigr)$; let $\mathrm{Out}(T)$ be the total sent and $\mathrm{In}(T)$ the total received. By Lemma~\ref{w6-lem:link}(b), applied at $T\setminus\{g\}$,
\[
 \mathrm{In}(T)=\sum_{g\in T}\pi\bigl(\mathbf t(T),\delta(g),u_T(g),\mathbf v(T)\bigr).
\]
Put $\bar\eta=\lceil559\eta/50\rceil=3{,}026{,}159{,}469$, $\eta'_3=\eta_3-\bar\eta$, $\eta'_4=\eta_4+\eta$ and $\eta'_5=\eta_5$. For a multiset $\mathbf t$ put $Q(\mathbf t)=\sum_{j=3}^5\eta'_j[\xi^j]\psi_{\mathbf t}(\xi)-\sum_{j=1}^3\nu_j[\xi^j]\psi_{\mathbf t}(\xi)$.

\textbf{The bound for the amounts sent:} Fix $\mathbf t$ and an admissible state $\mathbf v$ (one allowed by Lemma~\ref{w6-lem:state}(a) when $2\le|\mathbf t|\le4$, and $(0,0)$ otherwise), and put $\bar a=6-\sum\mathbf t$, $\bar b=4-\#\{d\in\mathbf t:d=1\}$. Let $\mathcal R$ be the set of shapes $(h,l)$ with $1\le h\le\bar a$ and $1\le l\le\bar b$, together with $(h,0)$ for $2\le h\le\bar a$, and $\varphi(z)=\varphi(\mathbf t,\mathbf v,z)$ for $z\in\mathcal R$. For a size $d\le\bar a$ and a shape $u\ge(d,\ind_{d=1})$ with $u\le(\bar a,\bar b)$, let $\mathcal P(d,u)$ be the set of prices $\pi(\mathbf t\cup\{d\},d,u,\mathbf w)$ over the admissible states $\mathbf w$ of $\mathbf t\cup\{d\}$ that are allowed by Lemma~\ref{w6-lem:state}(b) when $2\le|\mathbf t|\le3$: for $u=(1,1)$ the state $(v_1-1,v_2)$; for $u=(2,0)$ the states $(v_1,v_2-1)$ and also $(v_1,v_2)$, which the program admits as well; this only enlarges $\mathcal P(d,u)$; for the other $u$ the states satisfying the inequalities of Lemma~\ref{w6-lem:state}(b) for some $i,j$. If $2\le|\mathbf t|\le4$ and $u=(1,1)$ with $v_1=0$, or $u=(2,0)$ with $v_2=0$, the pair $(d,u)$ is omitted (Lemma~\ref{w6-lem:state}(a)). Put
\[
 \mathrm{res}(d,u)=\max\mathcal P(d,u)-d\sum_{z\in\mathcal R,\ z\ge u}\varphi(z),
\]
and $\mathrm{res}(d,u)=0$ if $\mathcal P(d,u)$ is empty. Let $\mathrm{res}_+$ be the largest of $0$ and the values $\mathrm{res}(d,u)$ with $u$ not small, or with any $u$ if $\mathbf t$ is empty. Define $\mathrm{Out}^*(\mathbf t,\mathbf v)$ as
\[
 \sum_{z\in\mathcal R}\varphi(z)\operatorname{rect}(\bar a,\bar b;z)+\operatorname{cap}(\bar a,\bar b)\,\mathrm{res}_+
\]
plus, if $\mathbf t$ is not empty, the largest value of $\sum_S\mathrm{cost}(S)$ over the records of the procedure \code{profiles} described below whose numbers of entries of shapes $(1,1)$ and $(2,0)$ are $(v_1,v_2)$ when $2\le|\mathbf t|\le4$. A record is a list of entries $S$, each with a small shape $u$, a touched shape $u'$ and a list $\mathcal O$ of shapes; let $\beta(S)$ be the least of $\operatorname{cap}(u)-\sum_{q\in\mathcal O}q_1$ (with $q_1$ the first coordinate of $q$), $\operatorname{cap}(u')$, then $7$ if $u=(1,3)$, then $5-2\#\{(2,0)\in\mathcal O\}$ if $u=(2,1)$ and $(1,1)\notin\mathcal O$, and $1$ if $u\in\{(1,2),(2,1)\}$, $\bar a=\bar b=2$ and the record has entries of both shapes. For $u\ne(2,1)$ let $\mathrm{cost}(S)$ be the largest value of $k\,\mathrm{res}(u_1,u)$ over the integers $1\le k\le\beta(S)/u_1$. For $u=(2,1)$ let it be the largest value of $i\,\mathrm{res}(1,u)+j\,\mathrm{res}(2,u)$ over the integers $i,j\ge0$ with $i+j\ge1$, $i+2j\le\beta(S)$, $j\le2$, $j=0$ if $u'_1=1$, $i=0$ if $u'_2=0$, and $j\ge1$ if $\mathcal O$ is empty. The procedure \code{profiles}$(\bar a,\bar b)$ numbers $\bar a$ mark slots and $\bar b$ spare slots, starts with all current supports empty, and runs through all sequences of distinct small sets $S$ in the order of the previous paragraph together with touched sets $\tau\subseteq S$ of small shape satisfying $S=\tau\cup\bigcup_{\sigma\in\tau}z(\sigma)$, updating the current supports as in Lemma~\ref{w6-lem:small}(a); for every prefix it records, for each $S$ of the prefix, $\operatorname{sh}S$, $\operatorname{sh}\tau$ and the shapes of the sets of the prefix properly contained in $S$.

\begin{lemma}[amounts sent]\label{w6-lem:out}
For every antichain $T$, $\mathrm{Out}(T)\le\mathrm{Out}^*(\mathbf t(T),\mathbf v(T))$.
\end{lemma}
\begin{proof}
The state $\mathbf v(T)$ is admissible by Lemma~\ref{w6-lem:state}(a). A gate $g\in F_T$ with $\operatorname{sh}_T(g)=u$ sends a price in $\mathcal P(\delta(g),u)$, by Lemma~\ref{w6-lem:state}(b), and $(\delta(g),u)$ is not omitted, by Lemma~\ref{w6-lem:state}(a). Write its price as $\delta(g)\sum_{z\ge u}\varphi(z)+\epsilon_g$ with $\epsilon_g\le\mathrm{res}(\delta(g),u)$. Since $\varphi\ge0$, Lemma~\ref{w6-lem:rect} gives
\[
 \sum_{g\in F_T}\delta(g)\sum_{z\ge\operatorname{sh}_T(g)}\varphi(z)=\sum_{z\in\mathcal R}\varphi(z)W_T(z)\le\sum_{z\in\mathcal R}\varphi(z)\operatorname{rect}(\bar a_T,\bar b_T;z).
\]
The number of gates of $F_T$ is at most their total size, hence at most $\operatorname{cap}(\bar a_T,\bar b_T)$, so the gates counted in $\mathrm{res}_+$ contribute at most $\operatorname{cap}(\bar a_T,\bar b_T)\,\mathrm{res}_+$. If $T\ne\varnothing$, group the gates with small support by their support $S$. By Lemma~\ref{w6-lem:small}(a) the occurring supports, in the order used there, with their touched sets, form one of the sequences run through by \code{profiles}, so the triples $(\operatorname{sh}S,\operatorname{sh}\tau(S),\mathcal O(S))$ form one of its records, with $(v_1,v_2)$ entries of shapes $(1,1)$ and $(2,0)$ when $2\le|T|\le4$ (Lemma~\ref{w6-lem:state}(a)). By Lemma~\ref{w6-lem:small}(b)--(d) the gates of $X_S$ have total size at most $\beta(S)$, are at least one, and their sizes satisfy the conditions in the definition of $\mathrm{cost}(S)$; so $\sum_{g\in X_S}\epsilon_g\le\mathrm{cost}(S)$.
\end{proof}

\begin{proposition}[prices on gate antichains; computer-assisted]\label{w6-prop:gates}
Let $P$ have width exactly six, and let $\Theta_+=8$ and $\Theta_\varnothing=-50{,}721{,}829{,}458$. Then
\begin{equation}\label{w6-eq:gates}
 \sum_{j=3}^5\eta'_ja'_j+\sum_{D\ \textup{cut}}\vartheta(s(D))\le\Theta_\varnothing+(\Theta_++\nu_6)a_6+\sum_{j=1}^3\nu_ja'_j,
\end{equation}
where $\nu_1=\nu_2=\nu_3=\nu_6=0$.
\end{proposition}
\begin{proof}
For a multiset $\mathbf t$ of sizes and a list of private shapes of the gates of $T$, let $\vartheta^*$ be the largest $\vartheta(s)$ over the twelve sequences $s$ in which the singles of $T$ can be assigned distinct entries $s_g$ with $3\le s_g\le2+b$, and $s_g=2+b$ if $a=1$, where $(a,b)$ is the private shape of $g$. By Lemma~\ref{w6-lem:credit}, applied to the distinct marks produced by the singles of $T$, $\vartheta(s(D_T))\le\vartheta^*$.

The program \code{sixcuts/refined.py}, run in the folder \code{sixcuts/main} with \code{credits.txt}, \code{eta.txt} and \code{gates.txt}, does the following in exact integer arithmetic. It runs through all multisets $\mathbf t$ of sizes with at most five elements, sum at most six and at most four elements equal to one (by Lemma~\ref{w6-lem:ideals}, Lemma~\ref{w6-lem:slots}(a) and since the at least two slots of the gates of an antichain are disjoint, these include all $\mathbf t(T)$); through all admissible states $\mathbf v$; and through all lists of private shapes $u_g\ge(d_g,\ind_{d_g=1})$ with $\sum_gu_g\le(6,4)$, up to the order of the gates of equal size. For each it computes
\[
 Q(\mathbf t)+\vartheta^*+\mathrm{Out}^*(\mathbf t,\mathbf v)-\sum_{g}\pi(\mathbf t,d_g,u_g,\mathbf v)-\nu_6,
\]
with $\mathrm{Out}^*$ and the rectangular bounds as defined above, and it prints $B_*-\Theta_+=999{,}999{,}492$, where $\Theta_+$ is the largest of $0$ and these values for nonempty $\mathbf t$, and the value $\Theta_\varnothing$ for $\mathbf t=\varnothing$. It also prints $A_*+\bar\eta=7{,}698{,}564{,}501$; the three numbers agree with the file \code{sixcuts/main/stats} (output \code{results/sixcuts\_refined.out}). It asserts that the keys of $\vartheta$ are exactly the twelve sequences, that the prices $\varphi$ are nonnegative and that $\nu_1=\nu_2=\nu_3=0$.

Let $T$ be an antichain of $\mathcal G$. The private shapes of its gates form one of the lists above, and $\mathbf v(T)$ is admissible. By Lemma~\ref{w6-lem:out} and the first paragraph,
\[
 Q(\mathbf t(T))+\vartheta(s(D_T))+\mathrm{Out}(T)-\mathrm{In}(T)-\nu_6\le\begin{cases}\Theta_+,&T\ne\varnothing,\\ \Theta_\varnothing,&T=\varnothing.\end{cases}
\]
Sum over all $a_6$ antichains $T$ (Lemma~\ref{w6-lem:ideals}). Every amount sent is received once, so the terms $\mathrm{Out}$ and $\mathrm{In}$ cancel. By Lemma~\ref{w6-lem:count}, $\sum_TQ(\mathbf t(T))=\sum_{j=3}^5\eta'_ja'_j-\sum_{j=1}^3\nu_ja'_j$, and $T\mapsto D_T$ is a bijection onto the cuts. Since $\Theta_+\ge0$, the right sides sum to at most $\Theta_\varnothing+\Theta_+a_6$.
\end{proof}

\textbf{Deficient antichains:} Let $P$ have width exactly six. An antichain is \emph{deficient} if it lies in no cut; put $\delta_j=a_j-a'_j$. An event is \emph{covered} if it lies in some cut, and two covered events are \emph{compatible} if some cut contains both.

\begin{lemma}[compatibility]\label{w6-lem:helly}
A set of covered events any two of which are compatible lies in a cut.
\end{lemma}
\begin{proof}
Let $x_1,\ldots,x_k$, $k\ge2$, be the events, $x_i$ on the chain $\Gamma_{c(i)}$; compatible events are incomparable, so the $c(i)$ are distinct. For $i\ne j$ let $D_{ij}$ be a cut containing $x_i$ and $x_j$, and $M_i=\bigwedge_{j\ne i}D_{ij}$ (Lemma~\ref{w6-lem:cuts}(b)). Then $M_i(c(i))=x_i$ and $M_i(c(j))\le x_j$ for $j\ne i$. The cut $\bigvee_iM_i$ has the entry $x_i$ on $\Gamma_{c(i)}$ for every $i$.
\end{proof}

\begin{lemma}[pairs in a selection; computer-assisted]\label{w6-lem:selpairs}
Let $Y$ be an order-convex set of events of $P$ with at most $n\in\{10,12\}$ men in its support and of width at most three, and let $H\subseteq Y$ have $m$ events. Then the number of two-element antichains contained in $H$ is at most the number $p_n(m)$ computed by \code{sixcuts/deficits.py}:
\[
 p_n(m)=\min\Bigl(\Bigl\lfloor\tfrac{m^2}3\Bigr\rfloor,\ \Bigl\lfloor\tfrac14\bigl(4(n-2)m+\mathcal M-2R\bigr)\Bigr\rfloor\Bigr),
\]
where, with $s=n-6$, $t=\min(n,\lfloor m/2\rfloor)$ and $\Lambda(j)$ the largest value of $\sum_iz_i+\min(\lfloor\frac12\sum_ih_i\rfloor,\sum_ih_i-\max_ih_i)$ over $1\le\ell\le3$ and integers $n_1,\ldots,n_\ell\ge2$ with $\sum n_i\le n$, $z_i=\min(j,c_i)$, $c_i=2$ if $n_i=3$, $c_i=5$ if $n_i=4$ and $\ell=3$, $c_i=C(n_i)$ otherwise, and $h_i=j-z_i$:
\[
 R=4nt-10n-2\sum_{j<t}\Lambda(j),\qquad \mathcal M=\max\sum_{y}\bigl[W(d_y)-(m+5-2t)(4-d_y)_+\bigr],
\]
the maximum over $n$ integers $0\le d_y\le n-1$ with sum $2m$, and $W(d)=qA(s)+eC(s)$ for $(d-4)_+=2q+e$, $e\in\{0,1\}$.
\end{lemma}
\begin{proof}
By Lemma~\ref{u-lem:link}(a) $Y$ is a genuine history on $n$ men (idle men added); links and hulls below are taken in $Y$. Designate two men of each event of $H$ and call the events of $H$ designating $y$ the \emph{line} of $y$ in $H$, of length $d_y\le n-1$; there is one line for each of the $n$ men, possibly empty, and $\sum_yd_y=2m$. For $e\in H$ and a man $y$ not designated by $e$, the events of the line of $y$ incomparable with $e$ are consecutive on the line, say $\ell(e,y)$ of them (Lemma~\ref{u-lem:window}(b)). As in Lemma~\ref{u-lem:identities}, with windows of five consecutive events of a line of $H$, $B$ the sum over these windows $\omega$ of $|\operatorname{lk}\omega\cap H|$ and $Z=\sum_e\sum_y(4-\ell(e,y))_+$, the number $U_H$ of two-element antichains in $H$ satisfies $4U_H=4(n-2)m+B-Z$. In the hull of a window the man $y$ changes partner at least five times, so (as in Lemma~\ref{u-lem:window}(a)) $\operatorname{lk}\omega$ has at most $s$ men and at most $C(s)$ events; the links of two windows sharing four events are an ideal and a filter of the link of the four shared events (at most $s+1$ men), and they meet in the link of six events (at most $s-1$ men), so Lemma~\ref{u-lem:A} bounds the sum of their sizes by $A(s)$, as in Corollary~\ref{u-cor:adjacent}. Pairing the windows of each line gives $B\le\sum_yW(d_y)$.

Let $\mu_j$ be the number of events of $H$ whose inclusive past within $H$ has at most $j$ events; they form an ideal of $H$ with at most three maximal events $x_i$. The events of this ideal below $x_i$ only form a set $E_i$; the hulls of the sets $E_i$ are mutually incomparable, as in the proof of Lemma~\ref{u-lem:short}, so they have disjoint supports with $n_i\ge2$ men, $|E_i|\le\min(j,C(n_i))$, and $|E_i|\le2$ if $n_i=3$; if $\ell=3$ the hull of $E_i$ is incomparable with the two other maxima, hence a chain, and $|E_i|\le5$ if $n_i=4$ (\code{sixcuts/small.py}). Counting the remaining events as in the proof of Lemma~\ref{u-lem:short} gives $\mu_j\le\Lambda(j)$. The proof of Lemma~\ref{u-lem:pad}, with $r=4$, $T=t$, lines and pasts taken in $H$ and $\Omega=\sum_{j<t}\Lambda(j)$ (also for the reversed history), gives $Z\ge2R+(m+5-2t)\sum_y(4-d_y)_+$. Hence $4U_H\le4(n-2)m+\mathcal M-2R$. Finally a partition of $H$ into three chains gives $U_H\le m^2/3$.
\end{proof}

\begin{proposition}[deficient antichains; computer-assisted]\label{w6-prop:deficient}
If $P$ has width exactly six, then $41\,\delta_4\le458\,\delta_3$.
\end{proposition}
\begin{proof}
Fix an ordering of the events. Every antichain containing an event that is not covered is deficient; assign it to its first such event. Every other deficient antichain consists of covered events, and by Lemma~\ref{w6-lem:helly} it contains an incompatible pair; divide a unit among its incompatible pairs. So $\delta_3$ and $\delta_4$ are the total weights assigned to three- and four-element sets.

\emph{An event $e$ that is not covered.} Let $H$ be $\operatorname{lk}e$ without the earlier uncovered events. The sets assigned to $e$ are $\{e\}\cup S$ for the two- and three-element antichains $S\subseteq H$. The link of $e$ has at most $14$ men and width at most four, since an antichain of five events in it would give a cut through $e$. Partition $H$ into four chains, some possibly empty. For an antichain $\{x_1,x_2,x_3\}\subseteq H$ and $i\in\{1,2,3\}$, let $F_i$ be the set of events $x'\le x_i$ on the chain of $x_i$ such that $\{x'\}\cup\{x_1,x_2,x_3\}\setminus\{x_i\}$ is an antichain, $k_i=|F_i|$, and $s_i$ the number of men in the support of the hull of $F_i$. If $a\in F_i$, $b\in F_j$, $i\ne j$, and $a<b$, then $a<x_j$, which is impossible; so the three hulls are mutually incomparable (Lemma~\ref{u-lem:link}(b)), lie in $\operatorname{lk}e$, and $s_1+s_2+s_3\le14$. Since the hull of $F_i$ contains a chain of $k_i$ events, $s_i\ge\sigma(k_i)$ with $\sigma(1)=2$, $\sigma(2)=3$, $\sigma(k)=4$ for $3\le k\le5$, $\sigma(k)=5$ for $6\le k\le10$ and $\sigma(k)=6$ for $k\ge11$ (Lemma~\ref{u-lem:link}(a) and \code{sixcuts/small.py}). So $\sum_i(6-\sigma(k_i))_+\ge18-14=4$. For a fixed antichain $\{x_2,x_3\}\subseteq H$ and each of the at most two other chains, the events $x_1$ of that chain completing it form consecutive events of the chain, and $x_1$ has $k_1$ equal to its position among them, so these contribute at most $4+3+3\cdot2+5\cdot1=18$. Hence $4t_3\le36t_2$, where $t_j$ is the number of $j$-element antichains in $H$: the weight of four-element sets assigned to $e$ is at most nine times that of three-element sets.

\emph{An incompatible pair.} Let $x,y$ be covered, incomparable and incompatible, and let $H$ be the set of covered events of $\operatorname{lk}\{x,y\}$, $m=|H|$. The link has at most $12$ men and width at most three (four incomparable events in it would give a cut through $x$ and $y$). Give $z\in H$ the colour $i(z)\in\{0,1,2\}$, the number of events among $x,y$ with which it is incompatible, and let $g,h$ be the numbers of events of colours $0$ and $1$. The pair receives $1/(1+i(z))$ from $\{x,y,z\}$, in total $\tau=g+h/2+(m-g-h)/3$, and at most $1/(1+i(z)+i(z'))$ from each $\{x,y,z,z'\}$ with $z,z'$ incomparable. Let $A,B,C,D,E$ be the numbers of two-element antichains in $H$ within all colours, colours $\{0,1\}$, colour $0$, colours $\{1,2\}$, colour $1$. The coefficients of $4A+2B+6C-D-E$ on the colour types $00,01,02,11,12,22$ are $12,6,4,4,3,3\ge12/(1+i+j)$, so twelve times the received weight $\kappa$ of four-element sets satisfies $12\kappa\le4A+2B+6C-D-E$. Moreover $D\ge(A-C-g(m-g))_+$ and $E\ge(B-C-gh)_+$, and after this substitution the right side is nondecreasing in $A$, $B$ and $C$.

We show that the events of colour $0$ lie in an order-convex set on at most ten men contained in $\operatorname{lk}\{x,y\}$. By Lemma~\ref{w6-lem:gates}(d) a covered event $u$ on $\Gamma_i$ is the entry on $\Gamma_i$ of the cut of an ideal $I$ of $\mathcal G$ exactly when its producer $p_u$ (the gate whose output it is, if any) lies in $I$ and its consumer $c_u$ (the gate whose input it is, if any) does not. Hence two covered events $u,u'$ on distinct chains are compatible unless $c_u\preceq p_{u'}$ or $c_{u'}\preceq p_u$. Exchange $x,y$ so that $a=c_x\preceq b=p_y$. For $z$ of colour $0$, $a\not\preceq p_z$ and $c_z\not\preceq b$. Let $x^+$ be the output of $a$ on the chain of $x$ and $y^-$ the input of $b$ on the chain of $y$; then $z$ is compatible with $x^+$ (whose producer is $a$) and with $y^-$ (whose consumer is $b$). If $a\ne b$, then $a<b$ and the cut $D^{(a)}$ has the entry $x^+$ on the chain of $x$ and an entry at most $y^-$ on that of $y$, so $y^-<x^+$ is impossible, and $x^+<y^-$ would give $x<y$; so the hulls of $\{x,x^+\}$ and $\{y^-,y\}$ are mutually incomparable, each has at least three men, and the events of colour $0$ lie in the link of their union, which has at most ten men. If $a=b$, the gate $a$ changes at least three chains, since otherwise $x$, $y$ and the four untouched entries would form a cut (Lemma~\ref{w6-lem:gates}(a)); each of its inputs $u$ is compatible with each $z$ of colour $0$ as for $y^-$, and $z$ is not on the chain of $u$ (otherwise $z$ and $u$ would be two entries on one chain of a common cut), so the events of colour $0$ lie in the link of the at least three inputs, which has at most ten men. In both cases intersect with $\operatorname{lk}\{x,y\}$.

{\sloppy By Lemma~\ref{w6-lem:selpairs}, $A\le p_{12}(m)$, $B\le p_{12}(g+h)$ and $C\le p_{10}(g)$. The program \code{sixcuts/deficits.py} checks, for all $1\le m\le66$, $0\le g\le\min(m,45)$ and $0\le h\le m-g$, that the resulting bound for $12\kappa$ is at most $\frac{458}{41}\cdot12\tau$; the largest ratio is $458/41$, at $(m,g,h)=(66,16,50)$ (output \code{results/sixcuts\_deficits.out}). Since $9<458/41$, summing over uncovered events and incompatible pairs proves the claim.\par}
\end{proof}

\textbf{Combination:} Let $P$ have width exactly six. Since $41\delta_4\le458\delta_3$ and $\delta_3\ge0$, also $50\delta_4\le559\delta_3$, so $\eta a_4=\eta a'_4+\eta\delta_4\le\eta a'_4+\bar\eta(a_3-a'_3)$. Proposition~\ref{w6-prop:gates} gives $(\eta_4+\eta)a'_4-\bar\eta a'_3+\sum_{D\ \textup{cut}}\vartheta(s(D))\le\Theta_\varnothing+8a_6$. Adding these two inequalities to~\eqref{w6-eq:credits2} and using $a_6\le a_4+a_5+a_6$ gives
\[
 999{,}999{,}492\,(a_4+a_5+a_6)\le7{,}698{,}564{,}501\,a_3-50{,}721{,}829{,}458 ,
\]
with $999{,}999{,}492=B_*-\Theta_+$ and $7{,}698{,}564{,}501=A_*+\bar\eta$.

\textbf{Arithmetic:} The program \code{sixcuts/width\_six.py} reads the three numbers of the file \code{sixcuts/main/stats}, $A_0$ and $\eta$, and evaluates, for every $0\le m\le120$, with the caps $U_m$ and $V_m$ for $w=6$ computed by \code{paircap.py} and \code{cross.py} (Sections~\ref{u-sec:pairs} and~\ref{u-sec:triples16}),
\[
 J_6(m)=1+m+U_m+V_m+\max\Bigl(0,\Bigl\lfloor\frac{7{,}698{,}564{,}501\,V_m-50{,}721{,}829{,}458}{999{,}999{,}492}\Bigr\rfloor\Bigr)\quad(m\ge6),
\]
\[
 J_5(m)=1+m+U_m+V_m+\Bigl\lfloor\frac{4{,}672{,}405{,}032\,V_m}{729{,}323{,}340}\Bigr\rfloor ,
\]
where $729{,}323{,}340=B_*-\eta$. {\sloppy It finds $\max_mJ_6(m)=262{,}727$ and $\max_{m\le95}J_6(m)=194{,}644$, and $\max_mJ_5(m)=224{,}226$ and $\max_{m\le95}J_5(m)=166{,}135$ (output \code{results/sixcuts\_width\_six.out}).\par} The maxima of $J_6$ are attained at $m=120$, where $U_{120}=3{,}118$, $V_{120}=29{,}837$ and
\[
 1+120+3{,}118+29{,}837+\Bigl\lfloor\frac{229{,}651{,}347{,}186{,}879}{999{,}999{,}492}\Bigr\rfloor=33{,}076+229{,}651=262{,}727,
\]
and at $m=95$, where $U_{95}=2{,}326$, $V_{95}=22{,}104$ and $24{,}526+170{,}118=194{,}644$.

\begin{proof}[Proof of Theorem~\ref{thm:widthsix}]
Let the profile have a history as in Proposition~\ref{prop:cost} whose event order $P$ has width at most six, with $m$ events; it is a genuine history on sixteen men, and the number of stable matchings is at most $J(P)=1+m+U+V+a_4+a_5+a_6$ by~\eqref{u-eq:J}, with $U\le U_m$ and $V\le V_m$ (Sections~\ref{u-sec:pairs} and~\ref{u-sec:triples16} for $w=6$).

If $P$ has width at most five, there is no cut, so $a'_3=a'_4=a'_5=a_6=0$, and~\eqref{w6-eq:credits2} gives $B_*(a_4+a_5)\le A_*a_3+\eta a_4$, hence $(B_*-\eta)(a_4+a_5)\le A_*a_3$ with $B_*-\eta>0$. So $J(P)\le J_5(m)$, which is at most $224{,}226$, and at most $166{,}135$ if $m\le95$.

If $P$ has width six, then $m\ge6$, and $a_4+a_5+a_6$ is an integer, at most the floor of the right side of the combined inequality divided by $999{,}999{,}492$; the right side increases with $a_3\le V_m$. So $J(P)\le J_6(m)$, which is at most $262{,}727$, and at most $194{,}644$ if $m\le95$.

In both cases the number of stable matchings is at most $262{,}727$, and at most $194{,}644$ if the history has at most $95$ events. Since $194{,}644<195{,}472$, a profile of this kind with at least $195{,}472$ stable matchings has a history with at least $96$ events. The proof uses Proposition~\ref{w6-prop:credits} with the program \code{sixcuts/verify\_sixcuts.cpp}, Lemmas~\ref{w6-lem:cap} and~\ref{w6-lem:small} with \code{sixcuts/small.py}, \code{five.py}, \code{two.py} and \code{local.py}, Proposition~\ref{w6-prop:gates} with \code{sixcuts/refined.py}, Proposition~\ref{w6-prop:deficient} with \code{sixcuts/deficits.py}, and the arithmetic of \code{sixcuts/width\_six.py}; all other steps are proved by hand.
\end{proof}

Histories of width seven and eight are treated in Sections~\ref{u-sec:widthseven} and~\ref{u-sec:widtheight}.

\subsection{Histories of width seven}\label{u-sec:widthseven}
This subsection proves Theorem~\ref{thm:widthseven}. Here $n=16$ and $P$ is the event order of a genuine history on sixteen men of width exactly seven, with $m$ events. A \emph{cut} is now an antichain of seven events, and $a'_j$ is the number of antichains of $j$ events contained in at least one cut. The argument is that of Section~\ref{u-sec:widthsix} with seven chains and seven mark slots, without the parameter $\eta$ and without the bound for deficient antichains; we list the changes, and add two bounds for the prices (Lemmas~\ref{w7-lem:edges} and~\ref{w7-lem:forest}). The caps $U_m$ and $V_m$ are those for $w=7$.

\textbf{Charges with credits:} A certificate with credits for width seven consists of a certificate for $w=7$ in the sense of Section~\ref{u-sec:charges} (integers $B_*>0$, $A_*$, $c_{k,s}(q)$ for $4\le k\le7$, and $g_k(\mu)\le0$), integers $\eta_3,\ldots,\eta_6$ and an integer $\vartheta(s)$ for every nondecreasing sequence $s=(s_1,\ldots,s_7)$ of integers $s_i\ge2$ with $\sum_is_i\le16$; there are four such sequences, $2222222$, $2222223$, $2222224$ and $2222233$. For $3\le k\le6$ put $\hat\eta_k(Q)=\eta_k$ if $Q$ has width exactly $7-k$, and $\hat\eta_k(Q)=\min(0,\eta_k)$ otherwise.

\begin{proposition}[charges with credits, width seven]\label{w7-prop:credits}
Suppose that (R1) of Proposition~\ref{u-prop:charges} holds for $4\le k\le7$; that for $4\le k\le6$ and every history $Q=Q^\circ$ on at most $16-2k$ men of width at most $7-k$, $I_k(\sigma(Q);s_1,\ldots,s_k)\ge B_*+O_k(Q)-\hat\eta_k(Q)$ for all integers $2\le s_i\le6$ with $\sum_is_i\le16$; that $I_7((0,0,0);s)+\vartheta(s)\ge B_*$ for the four sequences $s$; and that $O_3(Q)-\hat\eta_3(Q)\le A_*$ for every history $Q=Q^\circ$ on at most ten men of width at most four. Then every history on sixteen men of width at most seven satisfies
\begin{equation}\label{w7-eq:credits}
 B_*(a_4+a_5+a_6+a_7)\le A_*a_3+\sum_{k=3}^6\eta_ka'_k+\sum_{D\ \textup{cut}}\vartheta(s(D)).
\end{equation}
\end{proposition}
\begin{proof}
The proof of Proposition~\ref{w6-prop:credits} applies word for word with six replaced by seven: an antichain $E$ with $4\le|E|=k\le6$ has $P_E$ on at most $16-2k$ men of width at most $7-k$ (Lemma~\ref{u-lem:link}(c)); for $|E|=7$ the link of $E$ is empty, since the width is at most seven, and the private supports form one of the four sequences; antichains of seven events send nothing; and for $3\le k\le6$ an antichain $D$ whose retained history has width $7-k$ lies in a cut.
\end{proof}

The certificate is given by the files \code{charges.txt}, \code{groups.txt} and \code{credits.txt} in the folder \code{sevencuts}; the first line of \code{credits.txt} gives $A_0$ and $\eta_3,\ldots,\eta_6$. Here $B_*=10^9-500$, $A_*=A_0+500=8{,}932{,}368{,}241$, $\eta_3=\eta_6=0$, $\eta_4=66{,}461{,}673$ and $\eta_5=7{,}764{,}022$. The program \code{sevencuts/verify\_sevencuts.cpp} is the program of Section~\ref{u-sec:widthsix}, without the parameter $\eta$, for width seven: for $k=7,6,5,4,3$ it enumerates the histories $Q=Q^\circ$ on $16-2k$ labels and tests at level $k$ those of width at most $7-k$ (at $k=7$ only the empty history, whose row includes $\vartheta$), with the same canonical order, generation, links, signatures, groups and ten-label splitting (the halves have width at most two, so groups of at most four members are unions of groups of at most two). Its output (\code{results/sevencuts\_charges.out}) lists $235$ rows, $1{,}681$ tested monotonicity inequalities, $2$, $220$, $196{,}032$, $2{,}623{,}400$ and $87{,}682{,}697$ histories on $2$, $4$, $6$, $8$ and $10$ labels, $197{,}889{,}000$ branches sent to the $417{,}241$ pairs of the $913$ summaries, and the largest value $8{,}932{,}367{,}747\le A_*$ of $O_3(Q)-\hat\eta_3(Q)$. So~\eqref{w7-eq:credits} holds; this is computer-assisted.

\textbf{Cuts, gates and slots at width seven:} From now on the width is exactly seven. Partition $P$ into seven chains $\Gamma_1,\ldots,\Gamma_7$ and define marks, the lattice of cuts, a maximal chain $D^{(0)}<\cdots<D^{(N)}$, gates, sizes $\delta(h)$, inputs, outputs, local events, passed sets and the gate order $\mathcal G$ as in Section~\ref{u-sec:widthsix}. Lemmas~\ref{w6-lem:cuts}, \ref{w6-lem:gates} and~\ref{w6-lem:ideals} hold with the same proofs; in Lemma~\ref{w6-lem:gates}(b) an intermediate event of a single forms a cut with the six other marks. Lemma~\ref{w6-lem:count} holds with $\psi_{\mathbf t}(\xi)=(1+\xi)^{7-\sum\mathbf t}\prod_{d\in\mathbf t}((1+\xi)^d-1)$ and $1\le j\le7$. There are seven mark slots $\mathsf M_1,\ldots,\mathsf M_7$ and two spare slots $\mathsf S_1,\mathsf S_2$ ($14+2=16$); at $D^{(0)}$ the seven marks have disjoint supports with at least two men each. Lemmas~\ref{w6-lem:slots} and~\ref{w6-lem:convex} hold with the same proofs. The gates of an antichain $T$ of $\mathcal G$ change disjoint sets of chains and use disjoint slots, so $\sum\mathbf t\le7$, $T$ has at most two singles (each uses its own spare slot) and at most four gates. For $T$ put $\bar a_T=7-\sum\mathbf t$ and $\bar b_T=2-\#\{d\in\mathbf t:d=1\}$. The small shapes are $(1,1)$, $(1,2)$, $(2,0)$ and $(2,1)$; the shape $(1,3)$ does not occur.

\begin{lemma}\label{w7-lem:old}
Lemmas~\ref{w6-lem:cap}, \ref{w6-lem:credit}, \ref{w6-lem:link}, \ref{w6-lem:state}, \ref{w6-lem:rect}, \ref{w6-lem:small} and~\ref{w6-lem:out} hold at width seven, with $\bar a_T,\bar b_T$ as just defined, the twelve sequences replaced by the four sequences above, and the case of shape $(1,3)$ omitted.
\end{lemma}
\begin{proof}
The proofs use the order $P$, the lattice of cuts and the slots only through the statements already transferred, the bound $C(s)$ for order-convex sets on $s$ men (Lemma~\ref{u-lem:link}(a)) and the searches on at most five men, which do not depend on the width. Where a proof forms a cut from one or two new events and the untouched marks (Lemma~\ref{w6-lem:cap}(c)), there are now five or six untouched marks. In Lemma~\ref{w6-lem:credit}, $\operatorname{lk}(D\setminus\{x\})$ has width at most $7-6=1$ by Lemma~\ref{u-lem:link}(c).
\end{proof}

In particular every output of a gate $h$ of size $\delta(h)\ge2$ lies above at least two inputs of $h$: if an output $y_i$ were above no input other than its own, it would be incomparable with the other inputs (it is not in $\dn D^{(h-1)}$), and $y_i$, the other inputs and the untouched marks would form a cut that passes $h$ on one changing chain and not on another, against Lemma~\ref{w6-lem:gates}(b).

\textbf{Multiples and edges:} A gate of size at least two is a \emph{multiple}. For a shape $(a,b)$ put $s=2a+b$, $\operatorname{mul}(a,b)=0$ if $a\le1$, $\operatorname{mul}(a,b)=2$ if $a\ge2$ and $s=5$, $\operatorname{mul}(a,b)=5$ if $a\ge2$ and $s=6$, and $\operatorname{mul}(a,b)=\lfloor s(s-2)/4\rfloor$ otherwise; and $\operatorname{edg}(a,b)=\operatorname{cap}(a,b)$ if $a\le1$, $\operatorname{edg}(a,b)=\min\bigl(s(s-2),\operatorname{cap}(a,b)+2\operatorname{mul}(a,b)\bigr)$ if $a\ge2$. Both functions are nondecreasing in each argument.

\begin{lemma}[multiples and edges; computer-assisted for $s=5,6$]\label{w7-lem:edges}
Let $X$ be an order-convex set of gates with $\operatorname{sh}(\operatorname{sl}(X))\le(a,b)$, containing $\iota$ singles and $\mu$ multiples. Then $\mu\le\operatorname{mul}(a,b)$ and $\iota+4\mu\le\operatorname{edg}(a,b)$.
\end{lemma}
\begin{proof}
By monotonicity we may assume $\operatorname{sh}(\operatorname{sl}(X))=(a,b)$. If $a\le1$ there is no multiple, and $\iota\le\operatorname{cap}(a,b)$ by Lemma~\ref{w6-lem:cap}(a). Let $a\ge2$. By Lemma~\ref{w6-lem:convex} the set $B(X)$ is order-convex on $s=2a+b$ men; run as a block, each of these men changes partner at most $s-1$ times, since the women he holds are held at the beginning of the block by these $s$ men and he never returns. Call a pair of consecutive events of one man in $B(X)$ an \emph{edge}; there are at most $s(s-2)$ edges. Every cover $e<f$ of $P$ with $e,f\in B(X)$ consists of consecutive events of one man, so it gives an edge. For a gate $h$ of $X$, every event of a chain of covers from an input of $h$ to an output of $h$ lies in $Y_h$ or is that input: an event above an input $x=D^{(h-1)}(i)$ and below an output lies in $\dn D^{(h)}$, and not in $\dn D^{(h-1)}$, since it would then lie below a mark $D^{(h-1)}(j)$ and give $x<D^{(h-1)}(j)$. Two inputs are incomparable, so an edge between such events has its upper event in $Y_h$; hence edges assigned to distinct gates are distinct. A single $h$ on $\Gamma_i$ has no intermediate event, so its output covers its input and gives one edge. For a multiple choose two outputs $y_1,y_2$; each lies above two inputs, and chains of covers from these inputs give a graph on events with at least four vertices (two outputs and at least two inputs). It has at least four edges: if it is disconnected, each component contains an output and two inputs, hence at least two edges; if it is connected with at least five vertices, it has at least four edges; if it has exactly four vertices $y_1,y_2,x,x'$, a chain from $x$ to $y_1$ cannot pass through $y_2$ or $x'$ (outputs and inputs are antichains), so the four edges $xy_1,x'y_1,xy_2,x'y_2$ are present. So $\iota+4\mu\le s(s-2)$. The sizes give $\iota+2\mu\le\operatorname{cap}(a,b)$, hence $\iota+4\mu\le\operatorname{cap}(a,b)+2\mu$, and the bound for $\mu$ gives the bound for $\iota+4\mu$. For $s\notin\{5,6\}$, $\mu\le\lfloor s(s-2)/4\rfloor$ follows from $4\mu\le s(s-2)$. For $(a,b)=(2,1)$, $\mu\le2$ is Lemma~\ref{w6-lem:cap}(c). For $(a,b)=(2,2)$ and $(3,0)$ the program \code{sixcuts/five.py} searches the possible blocks on six men: for $(2,2)$, \code{two\_slots(6,6)} starts from the two marks, allows any cycles without returns within the $30-28=2$ changes left over by six multiples (so singles and intermediate events are included) and requires each output cycle to contain men descended from both current marks; for $(3,0)$, \code{three\_slots} uses that three marks and six multiples take all $15$ events on six men, so every event is a swap and every gate replaces two swaps by two crossing swaps; both searches assert that six multiples are not reached (output \code{results/sixcuts\_five.out}, prefixes $[4,198,752,72,0,0,0]$ and $[1,6,30,48,72,0,0]$).
\end{proof}

\begin{lemma}[singles beside two doubles]\label{w7-lem:forest}
Let $N_{\mathbf t}$ be the number of antichains $T$ of $\mathcal G$ with $\mathbf t(T)=\mathbf t$. Then $25N_{(1,1,2,2)}\le24N_{(1,2,2)}$.
\end{lemma}
\begin{proof}
Fix two incomparable gates of size two, forming $T$. The set $F_T$ uses at most three mark slots and two spare slots (Lemma~\ref{w6-lem:link}(a)), so its singles, $z$ in number, satisfy $z\le\operatorname{cap}(3,2)=25$, and they have width at most two, since incomparable singles use distinct spare slots. Let $z\ge1$ and partition the singles of $F_T$ into two chains of lengths $x$ and $y$. There are no $a_1<a_2$ on the first chain and $b_1<b_2$ on the second such that each $a_i$ is incomparable with each $b_j$: otherwise the intervals $[a_1,a_2]$ and $[b_1,b_2]$ of $\mathcal G$ lie in $F_T$, are order-convex and mutually incomparable ($a_1\le g\le g'\le b_2$ would give $a_1\le b_2$), so they use disjoint slots (Lemma~\ref{w6-lem:slots}(c)), one spare slot each; each contains two singles, so by $\operatorname{cap}(1,1)=1$ each uses at least two mark slots, four in all. For a single on the first chain the singles of the second chain incomparable with it are consecutive on that chain, and by what was just shown each pair of consecutive singles of the second chain is incomparable with at most one single of the first. So the number of incomparable pairs of singles in $F_T$ is at most $x+(y-1)=z-1\le\frac{24}{25}z$. Summing over all $T$ gives the claim, since $N_{(1,2,2)}$ is the sum of the numbers $z$ and $N_{(1,1,2,2)}$ the sum of the numbers of incomparable pairs.
\end{proof}

\textbf{Prices at width seven:} The file \code{sevencuts/gates.txt} lists prices $\pi(\mathbf t',d,u,\mathbf w)$, nonnegative prices $\varphi(\mathbf t,\mathbf v,z)$, $\varphi_{\mathrm{mul}}(\mathbf t,\mathbf v,z)$ and $\varphi_{\mathrm{edg}}(\mathbf t,\mathbf v,z)$ (the last two for shapes $z$ with $z_1\ge2$), $\nu_1,\nu_2,\nu_3\ge0$ and $\kappa\ge0$; \code{sevencuts/lambda.txt} gives $\nu_7\ge0$. Transfers, $\mathrm{Out}$, $\mathrm{In}$ and states are as in Section~\ref{u-sec:widthsix}. In $\mathrm{Out}^*$ the term $\sum_z\varphi(z)\operatorname{rect}(\bar a,\bar b;z)$ is increased by $\sum_z\bigl(\varphi_{\mathrm{mul}}(z)\operatorname{rect}_{\mathrm{mul}}(\bar a,\bar b;z)+\varphi_{\mathrm{edg}}(z)\operatorname{rect}_{\mathrm{edg}}(\bar a,\bar b;z)\bigr)$, where $\operatorname{rect}_{\mathrm{mul}}$ and $\operatorname{rect}_{\mathrm{edg}}$ are defined as $\operatorname{rect}$ with $\operatorname{cap}$ replaced by $\operatorname{mul}$, respectively $\operatorname{edg}$, throughout (also in the final minimum); and in $\mathrm{res}(d,u)$ the price is reduced in addition by $\sum_{z\ge u,\,z_1\ge2}\bigl(\ind_{d\ge2}\varphi_{\mathrm{mul}}(z)+(1+3\ind_{d\ge2})\varphi_{\mathrm{edg}}(z)\bigr)$. The proof of Lemma~\ref{w6-lem:rect} uses of the size only that it is a nonnegative additive weight whose total on an order-convex set of slot shape at most $(h,l)$ is at most $\operatorname{cap}(h,l)$, with $\operatorname{cap}$ nondecreasing; by Lemma~\ref{w7-lem:edges} the weights $\ind_{\delta\ge2}$ and $1+3\ind_{\delta\ge2}$ have this property with $\operatorname{mul}$ and $\operatorname{edg}$. So Lemma~\ref{w6-lem:out} holds with the increased $\mathrm{Out}^*$. Put $Q(\mathbf t)=\sum_{j=3}^6\eta_j[\xi^j]\psi_{\mathbf t}-\sum_{j=1}^3\nu_j[\xi^j]\psi_{\mathbf t}+\kappa\bigl(24\,[\mathbf t=(1,2,2)]-25\,[\mathbf t=(1,1,2,2)]\bigr)$.

\begin{proposition}[prices on gate antichains, width seven; computer-assisted]\label{w7-prop:gates}
Let $P$ have width exactly seven, and let $\Theta_+=9$ and $\Theta_\varnothing=-492{,}041{,}619{,}157$. Then
\[
 \sum_{j=3}^6\eta_ja'_j+\sum_{D\ \textup{cut}}\vartheta(s(D))\le\Theta_\varnothing+(\Theta_++\nu_7)a_7+\sum_{j=1}^3\nu_ja'_j,
\]
where $\nu_1=\nu_3=\nu_7=0$ and $\nu_2=23{,}977{,}084{,}109$.
\end{proposition}
\begin{proof}
As for Proposition~\ref{w6-prop:gates}, with the program \code{sevencuts/refined.py}, run in the folder \code{sevencuts}: it runs through all multisets $\mathbf t$ with at most four elements, sum at most seven and at most two elements equal to one, all admissible states and all lists of private shapes $u_g\ge(d_g,\ind_{d_g=1})$ with $\sum_gu_g\le(7,2)$, and prints $B_*-\Theta_+=999{,}999{,}491$, $\Theta_\varnothing$, $A_*$, $\nu_1,\nu_2,\nu_3$ and $\nu_7$, which agree with the file \code{sevencuts/stats} (output \code{results/sevencuts\_refined.out}); it asserts that all prices other than $\pi$ are nonnegative. Summing the local inequality over the $a_7$ antichains of $\mathcal G$, the transfers cancel, $\sum_TQ(\mathbf t(T))=\sum_{j=3}^6\eta_ja'_j-\nu_2a'_2+\kappa(24N_{(1,2,2)}-25N_{(1,1,2,2)})$, and the last term is nonnegative by Lemma~\ref{w7-lem:forest}.
\end{proof}

\textbf{Assembly at width seven:} Adding~\eqref{w7-eq:credits} and Proposition~\ref{w7-prop:gates}, and using $a_7\le a_4+\cdots+a_7$ and $a'_2\le a_2$,
\[
 999{,}999{,}491\,(a_4+a_5+a_6+a_7)\le8{,}932{,}368{,}241\,a_3+23{,}977{,}084{,}109\,a_2-492{,}041{,}619{,}157 .
\]
The right side increases with $a_2\le U_m$ and $a_3\le V_m$. The program \code{sevencuts/width\_seven.py} evaluates
\[
 J_7(m)=1+m+U_m+V_m+\max\Bigl(0,\Bigl\lfloor\frac{8{,}932{,}368{,}241\,V_m+23{,}977{,}084{,}109\,U_m-492{,}041{,}619{,}157}{999{,}999{,}491}\Bigr\rfloor\Bigr)
\]
for $7\le m\le120$ (output \code{results/sevencuts\_width\_seven.out}). Its maximum is at $m=120$, with $U_{120}=3{,}128$ and $V_{120}=30{,}069$: $33{,}318+343{,}095=376{,}413$; and $\max_{m\le74}J_7(m)=J_7(74)=194{,}993$. If a profile with such a history has at least $195{,}472$ stable matchings and $m$ rotations, then $J(P)\ge195{,}472$. The same addition without the step $a'_2\le a_2$ gives $999{,}999{,}491\,(a_4+\cdots+a_7)\le8{,}932{,}368{,}241\,a_3+23{,}977{,}084{,}109\,a'_2-492{,}041{,}619{,}157$, and with $a_2\le U_m$ and $a_3\le V_m$ this gives
\[
 a'_2\ge\Bigl\lceil\frac{999{,}999{,}491\,(195{,}472-1-m-U_m-V_m)+492{,}041{,}619{,}157-8{,}932{,}368{,}241\,V_m}{23{,}977{,}084{,}109}\Bigr\rceil,
\]
which is $1{,}555$ at $m=75$, where $U_{75}=1{,}703$ and $V_{75}=15{,}797$. The events lying in cuts form an order of width at most seven, so by Dilworth's theorem their incomparable pairs number at most the second elementary symmetric function of seven chain lengths with sum equal to their number, which is largest for balanced lengths; it is $1{,}542$ for $60$ events, so at least $61$ events lie in cuts.

\begin{proof}[Proof of Theorem~\ref{thm:widthseven}]
The number of stable matchings is at most $J(P)=1+m+a_2+a_3+\cdots+a_7$ by~\eqref{u-eq:J}, which is at most $J_7(m)$ by the assembly; the rest is the arithmetic above. The proof uses Proposition~\ref{w7-prop:credits} with \code{sevencuts/verify\_sevencuts.cpp}, Lemma~\ref{w7-lem:old} with the programs of Section~\ref{u-sec:widthsix}, Lemma~\ref{w7-lem:edges} with \code{sixcuts/five.py}, Proposition~\ref{w7-prop:gates} with \code{sevencuts/refined.py}, and the arithmetic of \code{sevencuts/width\_seven.py}; all other steps are proved by hand.
\end{proof}

\subsection{Histories of width eight and the bound at sixteen couples}\label{u-sec:widtheight}
This subsection proves the bound at sixteen couples in Theorem~\ref{thm:sixteen} and Theorem~\ref{thm:widtheight}. Here $n=16$ and $P$ is the event order of a genuine history on sixteen men with $m$ events. Incomparable events have disjoint supports, so $P$ has width at most eight, and an antichain of eight events consists of eight swaps covering all men; we call it a \emph{full cut} and write $a_8$ for the number of full cuts.

\textbf{Certificates with a density entry:} In this subsection the signature of a history $Q=Q^\circ$ with $d$ events has a fourth entry: with $n_i(Q)$ the number of its events whose inclusive past uses $i$ men, $p_2(Q)$ the number of its two-element antichains and $C_d=\max(1,\binom d2)$,
\[
 \sigma(Q)=\bigl(d,\ n_2(Q),\ n_3(Q),\ \lfloor6p_2(Q)/C_d\rfloor\bigr).
\]
A \emph{certificate with density entry} consists of integers $B>0$, $A$, $L$ and $\lambda\ge0$, charges $c_{k,s}(q)$ for $4\le k\le8$, $2\le s\le5$ and signatures $q$ ($c_{k,s}=0$ for $s\ge6$), and group charges $g_k(\mu)\le0$ for $5\le k\le7$ and multisets $\mu$ of integers in $[2,5]$ with $2\le|\mu|\le k-3$ ($g_k(\mu)=0$ otherwise). For an antichain $F$ with $|F|\ge3$, $H=\operatorname{lk}F$ and $P_F=H^\circ$, the source $F$ sends $c_{|F|+1,s_H(x)}(\sigma(P_F\cap\operatorname{lk}x))$ to $F\cup\{x\}$ for every $x\in P_F$, and $g_{|F|+|R|}(\mu_{P_F}(R))$ to $F\cup R$ for every antichain $R\subseteq P_F$ with $|R|\ge2$, where $\mu_{P_F}(R)$ is the multiset of the private supports of the members of $R$ in $P_F$; let $O(F)$ be the total sent, and $O_k(Q)$ the total sent by a source of size $k$ whose retained history is $Q$ ($O_8=0$). For an antichain $D$ with $|D|=k\ge4$ and private supports $s_x$ ($x\in D$) put
\[
 I(D)=\sum_{x\in D}c_{k,s_x}(\sigma(P_D))+\sum_{R\subseteq D,\ 2\le|R|\le k-3}g_k\bigl(\{\!\{s_x:x\in R\}\!\}\bigr),
\]
a group term being zero if one of its $s_x$ exceeds five. For $|D|=7$ let $a(D)$ be the number of members with private support three and $b(D)=|P_D|$.

\begin{lemma}[missing points; proved by hand]\label{w8-lem:missing}
Let $F$ be an antichain with $|F|\ge3$, $H=\operatorname{lk}F$, $x\in P_F$, $D=F\cup\{x\}$, $k=|D|$, $s=s_H(x)$ and $K=\operatorname{lk}D=H\cap\operatorname{lk}x$. Then $V=P_F\cap K$ is an ideal of $P_D$. Let $y\in P_D\setminus V$, $t=s_K(y)$, and let $r$ be the number of men of the events $e\le x$ of $H$ with $e\not\le y$, that is, the private support of $x$ in $\{x,y\}$ inside $H$. Then $F\cup\{x,y\}$ is an antichain in which $x$ and $y$ have private supports $r$ and $t$, and
\[
 2\le r<s\le5,\qquad 2\le t\le5,\qquad s+t\ge7,\qquad r+t\le18-2k .
\]
\end{lemma}
\begin{proof}
If $p\in V$ and $q\in K$, $q\le p$, then $q\in P_F$, since $P_F$ is an ideal of $H$; and the past of a point in $K$ uses no more men than its past in $H$; so $V$ is an ideal of $P_D$. As $y\in K\setminus P_F$, $s_H(y)\ge6$, and $t\le5$ since $y\in P_D$; so the inclusive past of $y$ in $H$ has a point outside $K$, which is comparable with $x$ and therefore below $x$ ($y\not\ge x$). A saturated chain of $H$ from it to $y$ enters $K$ through a cover $p<q$ with $p<x$, $q\in K$; since $H$ is order-convex, $p$ and $q$ are consecutive events of a man $u$. Every event $e\le y$ of $H$ lies in $K$ or below $x$, so the past of $y$ in $H$ is covered by the past of $x$ in $H$ and the past of $y$ in $K$, which share $u$; hence $s+t\ge7$. An event $e\le x$ of $H$ containing $u$ is comparable with $p$ and $q$; $e\le p$ or $e\le q$ gives $e\le y$, and $e>q$ gives $q<x$; so $u$ is not counted in $r$, and $r\le s-1$; $r\ge2$ because of $x$ itself, and $s\le5$ because $x\in P_F$. The link of $F\cup\{y\}$ consists of the events of $H$ incomparable with $y$, so the private support of $x$ in $F\cup\{x,y\}$ is $r$, and likewise that of $y$ is $s_K(y)=t$. Private supports of the members of an antichain are disjoint and each member of $F$ has at least two men, so $r+t\le16-2(k-1)$.
\end{proof}

\begin{lemma}[seven-element antichains; proved by hand]\label{w8-lem:seven}
$\sum_{|D|=7}a(D)\le\sum_{|D|=7}\bigl(2-2b(D)\bigr)$.
\end{lemma}
\begin{proof}
For $|D|=7$ the members have disjoint sets of participants, and $\operatorname{lk}D$ uses the at most two remaining men, so it has at most one event, a swap, which lies in $P_D$; so $b(D)\in\{0,1\}$. Choose two participants of each member; call \emph{free} the men that are neither chosen participants of members of $D$ nor participants of the event of $\operatorname{lk}D$; there are $2-2b(D)$ of them. Let $x\in D$ have private support three. If $x$ is a three-cycle, charge its participant that was not chosen; it is a free man of $D$. If $x$ is a swap, its private past is order-convex on three men and contains an event besides $x$. Run it as a block on its three men; each of them changes partner at most twice, six changes in all. Three swaps would put every man in exactly two of them, and in every order the last swap returns a man to his first partner; a three-cycle followed by a swap of two of its men also returns one of them to his first partner; and a three-cycle with two further events needs more than six changes. So the private past is $\{z,x\}$ with $z<x$ swaps sharing one man. The set $J$ obtained from the ideal generated by $D$ by removing $x$ is an ideal whose maximal elements form the antichain $E=(D\setminus\{x\})\cup\{z\}$ of seven events. The man $u$ of $x$ not in $z$ takes part in no member of $E$, and in no event of $\operatorname{lk}E$: an earlier event of $u$ is below $x$, hence in $J$ and below a member of $E$, and a later one is above $x>z$. So $u$ is a free man of $E$ not taking part in $E$; charge it to $E$. For a fixed $E$ the swaps $x$ charging $E$ in this way are minimal outside $J$, the ideal generated by $E$, so they are pairwise incomparable and have disjoint men, and $x$ and $E$ determine $D$ as the maximal elements of $J\cup\{x\}$. The charges of the first kind go to participants of members of $E$, those of the second kind to men outside them, so they are distinct free men of $E$; every $E$ receives at most $2-2b(E)$ charges, one for each member with private support three of each antichain $D$.
\end{proof}

\begin{proposition}[certificates with density entry; proved by hand]\label{w8-prop:charges}
Suppose that (i) $O_3(Q)\le A$ for every history $Q=Q^\circ$ on at most ten men; (ii) for $4\le k\le8$, every history $Q=Q^\circ$ on at most $16-2k$ men of width at most $8-k$ and all integers $2\le s_i\le6$ with $\sum_is_i\le16$, with $I_k(\sigma(Q);s)$ the value of $I(D)$ for $\sigma(P_D)=\sigma(Q)$ and private supports $s$ (entries $6$ standing for supports of at least six),
\[
 I_k(\sigma(Q);s)+\lambda\,[k=7]\,\#\{i:s_i=3\}\ \ge\ B-L[k=8]+O_k(Q)+\lambda[k=7](2-2|Q|);
\]
(iii) for $4\le k\le7$, all signatures $q=\sigma(Q)$ and $q'=\sigma(Q')$ of such histories where $Q'$ arises from $Q$ by appending an event whose inclusive past uses $t$ men ($2\le t\le5$), and all $s,r$ with $2\le r<s\le5$, $s+t\ge7$ and $r+t\le18-2k$,
\[
 c_{k,s}(q')-c_{k,s}(q)\le-g_{k+1}(\{\!\{r,t\}\!\}).
\]
Then every genuine history on sixteen men satisfies $B(a_4+\cdots+a_8)\le Aa_3+La_8$.
\end{proposition}
\begin{proof}
Let $T$ be the total amount sent by all sources. We show $T\ge\sum_{|D|\ge4}I(D)$. A group term $(D',R)$ of these sums comes from the source $D'\setminus R$. If $R\subseteq P_{D'\setminus R}$, the amount sent equals the term, since $P_{D'\setminus R}$ contains the whole past in $\operatorname{lk}(D'\setminus R)$ of each member of $R$; otherwise nothing is sent and the term has the slack $-g\ge0$. For a source $F$ and $x\in P_F$, $D=F\cup\{x\}$, the private support of $x$ in $D$ is $s=s_H(x)$, and the amount sent is $c_{k,s}(\sigma(V))$ with $V=P_F\cap\operatorname{lk}x$. Append the events of $P_D\setminus V$ to $V$ in a linear extension of $P_D$; by Lemma~\ref{w8-lem:missing} each intermediate set is an ideal of $P_D$, hence a history on at most $16-2k$ men with all pasts on at most five men and width at most $8-k$, each step appends an event $y$ whose past uses $t=s_K(y)$ men and raises the number of two-element antichains by at most the number of earlier events, and the numbers $r,s,t$ satisfy the conditions of (iii). So $c_{k,s}(\sigma(P_D))\le c_{k,s}(\sigma(V))-\sum_yg_{k+1}(\{\!\{r_y,t_y\}\!\})$, and $-g_{k+1}(\{\!\{r_y,t_y\}\!\})$ is the slack of the group term $(F\cup\{x,y\},\{x,y\})$, whose source $F$ sends nothing since $y\notin P_F$. This slack is used only here: it can be claimed only by $(F,x)$ with $x\in P_F\not\ni y$ or by $(F,y)$ with $y\in P_F\not\ni x$, and in the chain of $(F,x)$ the event $y$ is appended once. Summing, $T\ge\sum_DI(D)$. By (ii), applied to $Q=P_D$ and the private supports of $D$ (truncated at six), and Lemma~\ref{w8-lem:seven} with $\lambda\ge0$,
\[
 \sum_{|D|\ge4}I(D)\ \ge\ B\sum_{k=4}^8a_k-La_8+\sum_{|D|\ge4}O(D).
\]
With $T=\sum_{|F|=3}O(F)+\sum_{|D|\ge4}O(D)$ and (i) this gives the claim. Only the sums over all antichains are compared; a single antichain may receive less than $I(D)$.
\end{proof}

The folder \code{eightcuts} contains five certificates \code{w}$N$\code{.txt} with group charges \code{groups}$N$\code{.txt} ($N=700$, $1500$, $1790$, $2100$, $2400$; first line $16$, $8$, $4$, $A$, $B$, $L$, $6$, $\lambda$), with $B=10^7$ and
\begin{center}
\small
\begin{tabular}{@{}rrrr@{}}
\toprule
$N$ & $A$ & $L$ & $\lambda$\\
\midrule
700 & 129{,}984{,}586 & 316{,}146{,}723 & 0\\
1500 & 131{,}945{,}118 & 253{,}912{,}853 & 1{,}920{,}658\\
1790 & 132{,}409{,}558 & 245{,}174{,}490 & 2{,}252{,}903\\
2100 & 133{,}762{,}780 & 224{,}173{,}815 & 2{,}194{,}297\\
2400 & 135{,}010{,}796 & 207{,}722{,}607 & 2{,}634{,}545\\
\bottomrule
\end{tabular}
\end{center}
The program \code{eightcuts/verify\_density.cpp} is the program of Section~\ref{u-sec:coverage} for $n=16$ with the fourth signature entry: the number of two-element antichains is kept for every retained history and every link, also in the joins of two five-label halves, where the link of an event gains the other half and all cross pairs. It checks (i)--(iii) for the five certificates in one enumeration. In (iii) the pair count $p$ of $Q$ lies in $[\lceil eC_d/6\rceil,\lfloor((e+1)C_d-1)/6\rfloor]$ for the fourth entry $e$ of $q$ and that of $Q'$ in $[p,p+d]$, so the program tests every pair of entries $e,f$ with $\lceil eC_d/6\rceil\le\lfloor((f+1)C_{d+1}-1)/6\rfloor$ and $\lfloor((e+1)C_d-1)/6\rfloor+d\ge\lceil fC_{d+1}/6\rceil$ for which both rows are present. Pairs with an absent row are skipped; this loses nothing, because every intermediate ideal in the proof is a history on at most $16-2k$ labels with past supports of at most five men and width at most $8-k$, so the enumeration at level $k$ visits it and asserts that its row is present. The output (\code{results/density.out}) reports, for each certificate, $641$ rows and $24{,}136$ inequalities (iii) ($745$, $786$, $789$, $763$ and $1{,}792$ of them with $c_{k,s}(q')>c_{k,s}(q)$), the coverage counts of Section~\ref{u-sec:coverage} ($154{,}940$ five-label words, $913$ summaries with $417{,}241$ unions, $87{,}682{,}697$ words and $197{,}889{,}000$ separated branches at ten labels), and five lines ``verified''.
\textbf{Skipped participants:} Two further certificates use the men that the retained histories leave unused. For an antichain $D$ let $u(P_D)$ be the number of men taking part in $P_D$ and
\[
 b(D)=16-2|D|-u(P_D)\ \ge0;
\]
reserving two men of each member of $D$ and all men of $P_D$, $b(D)$ men remain. For an antichain $F$ with $|F|\ge3$ and $x\in P_F$ let $M_x$ be the set of men of $x$ and
\[
 c_F(x)=|M_x|-2+\sum_{r\in P_F,\ x<r}N(x,r),
\]
where $N(x,r)$ is the number of men $p$ of $r$ whose previous event in $P_F$ is absent or strictly below $x$; put $c_F(x)=0$ for $x\notin P_F$. For incomparable $x,y\in P_F$ let $N(x,y;r)$, for $r\in P_F$ above both, be the number of men of $r$ whose previous event in $P_F$ is absent or strictly below $x$ or $y$, and $p(F)=\sum_{\{x,y\}}\sum_rN(x,y;r)$.

\begin{proposition}[skipped participants; proved by hand]\label{w8-prop:budget}
For every antichain $D$ with $|D|\ge4$,
\[
 \sum_{x\in D}c_{D\setminus\{x\}}(x)+\sum_{\{x,y\}\subseteq D}\ \sum_{r}N(x,y;r)\ \le\ b(D),
\]
where the second sum is taken in $P_{D\setminus\{x,y\}}$ over the pairs $\{x,y\}$ of members of $D$ that lie in $P_{D\setminus\{x,y\}}$.
\end{proposition}
\begin{proof}
Let $H_F$ be the link of $F$. Call a man \emph{unused} if he takes part neither in a member of $D$ nor in an event of $H_D$. For $\emptyset\ne T\subseteq D$ and $F=D\setminus T$ count a man $p$ at an event $r$ of $H_F$ if $x<r$ for every $x\in T$ and the previous event of $p$ in $H_F$ is absent or strictly below a member of $T$. Such a man takes part neither in $F$ (as $r$ is incomparable with $F$) nor in a member of $T$, and every event of his in $H_F$ is below a member of $T$ or above every member of $T$; so he is unused. Conversely, for an unused man with an event above a member of $D$ let $r$ be his first such event and $T=\{x\in D:x<r\}$; then $r$ is incomparable with $F=D\setminus T$, since it is not below a member of the antichain $D$, so $r\in H_F$, and every earlier event of his in $H_F$ is below a member of $T$. If a counted $r$ were not this first event, an earlier event of his above a member of $D$ would be above a member of $T$ and in $H_F$, against the test. So every unused man is counted at most once over all $T$. Restricting to a retained ideal $P_F\subseteq H_F$ only drops counts, and the previous-event test is unchanged for retained $r$, since the earlier events of $r$'s men in $H_F$ below $r$ are retained. With the past support of retained events at most five and members of $T$ below $r$ using disjoint sets of at least two men, only $|T|\le2$ occurs: $|T|=1$ gives the terms $N(x,r)$ of $c_F(x)$, and $|T|=2$ the terms $N(x,y;r)$, which come from events $r$ with past support five whose counted men are not among the four men of $x$ and $y$. Finally, the terms $|M_x|-2$ count the men of the members $x\in D$ beyond the two reserved ones; these are not in $P_D$, so they are among the $b(D)$ remaining men, and distinct from the counted unused men.
\end{proof}

For a source $F$ of size $j$ and coefficients $\mu_k\ge0$ and $\eta_k(q)\ge0$ ($\mu_8=\eta_8=\eta_4=0$) put
\[
 U(F)=\sum_{x\in P_F}c_F(x)\bigl(\mu_{j+1}+\mathbf 1_{s(x)=2}\,\eta_{j+1}(q(P_{F\cup\{x\}}))\bigr)+\mu_{j+2}\,p(F)\,\mathbf 1_{j\le5},
\]
where $s(x)$ is the support of the inclusive past of $x$ in $P_F$ and $q$ is a signature; if $s(x)=2$, then $x$ is minimal in $H_F$ and $\operatorname{lk}_{P_F}x=P_{F\cup\{x\}}$. By Proposition~\ref{w8-prop:budget}, $\sum_FU(F)\le\sum_Db(D)(\mu_{|D|}+\eta_{|D|}(q(P_D)))$.

\begin{proposition}[retained links; computer-assisted, \code{verify\_general.cpp}, \code{verify\_swaps.cpp}, \code{verify\_exact.cpp}, \code{verify\_phi.cpp}]\label{w8-prop:retained}
Every genuine history on sixteen men satisfies
\[
 10^7(a_4+\cdots+a_8)\le127{,}269{,}807\,a_3+264{,}443{,}202\,a_8
\]
and
\[
 10^7(a_4+\cdots+a_8)\le127{,}746{,}416\,a_3+250{,}281{,}882\,a_8
\]
and
\[
 10^7(a_4+\cdots+a_8)\le127{,}102{,}368\,a_3+244{,}971{,}557\,a_8 ,
\]
and if every event is a swap,
\[
 10^7(a_4+\cdots+a_8)\le126{,}407{,}672\,a_3+269{,}678{,}734\,a_8 .
\]
\end{proposition}
\begin{proof}
The proof of Proposition~\ref{w8-prop:charges} is repeated with the signature $q(Q)=(d,n_2,n_3,e,n_4)$, where $n_4$ is the number of events whose inclusive past uses four men and $e=\lfloor6p_2(Q)/C_d\rfloor$ (first certificate, file \code{w1112.txt}) or $e=p_2(Q)$ (second certificate, file \code{w1631.txt}), and with the deduction $U$: the checks are $O(F)-U(F)\le A$ at size three and, for $4\le k\le8$,
\[
 I(D)\ge10^7-L[k=8]+O(D)-U(D)+b(D)\bigl(\mu_k+\eta_k(q(P_D))\bigr),
\]
minimized over the private supports as in (ii), and the insertion inequalities (iii) for the new signature. Summing, $\sum_DI(D)\le\sum_FO(F)$ as before, and $\sum_FU(F)\le\sum_Db(D)(\mu+\eta)$ by Proposition~\ref{w8-prop:budget}, which gives the first and the last inequality. In the first certificate the retained events are rotations with two to five men; a rotation with $a$ men uses $a-2$ men of the budget through $|M_x|-2$; only the singleton terms of $U$ are used ($\mu_{j+2}p(F)$ is dropped). In the second all events are swaps; on appending an event whose inclusive past uses $t$ men and is comparable with $h$ earlier events of the ideal, $t-2\le h\le\binom t2-1$ (the $h+1$ swaps of its inclusive past connect its $t$ men, and run as an ideal on $t$ men they make at most $t-1$ changes per man), and the number of two-element antichains grows from $p$ to $p+d-h$; the program tests every such value. When two independent halves with $d_1,d_2$ events and $p_1,p_2$ two-element antichains are joined, the count is $p_1+p_2+d_1d_2$, and the counts $p(F)$ of the halves add. The programs check the conditions on $1{,}765$ and $879$ signatures with $58{,}719$ and $21{,}614$ insertion inequalities, with the coverage of Section~\ref{u-sec:coverage} (output \code{results/eightcuts\_general.out} and \code{eightcuts\_swaps.out}). The arithmetic uses signed 64-bit integers: the coefficients are below $3\cdot10^9$, a retained history has at most $20$ events and $190$ two-element antichains, and every count $c_F(x)$ is at most $16$.

The second inequality for all histories (third certificate, file \code{w1722.txt} with \code{groups1722.txt}) uses the signature $(d,n_2,n_3,p_2(Q),n_4)$, with the exact number of two-element antichains, for retained rotations of two to five men, and the deduction of the first certificate (singleton terms only, a rotation with $a$ men using $a-2$ men of the budget). On appending an event whose inclusive past uses $t$ men and which has $h$ strict predecessors in the ideal, these predecessors use at most $t$ men and run together with the new event as a history on $t$ men, in which every man changes partner at most $t-1$ times; so
\[
 0\le h\le\min\Bigl(\binom t2-1,\ \sum_{j=2}^tn_j\Bigr),
\]
where $n_5=d-n_2-n_3-n_4$; the value $h=0$ is possible since a rotation on $t$ men can produce its $t$ men alone. The number of two-element antichains grows from $p$ to $p+d-h$, and the program \code{verify\_exact.cpp} tests every such value; the other entries change as in the first certificate, and the rule for joining two halves is the one above. It checks the conditions on $3{,}604$ signatures with $142{,}115$ insertion inequalities, $88$ of them with an increase covered by the transfer on a missing pair (output \code{results/eightcuts\_exact.out}).

\textbf{The third inequality:} We use the signed inequality of Appendix~\ref{app:expansion} in the chronological order. For a destination antichain $D$ the count $a$ of Appendix~\ref{app:expansion} equals $n_2(P_D)$ in the notation below. The count $u$ is the number of twos in the tuple of private support sizes.

Repeat the third certificate with the following changes. For an antichain $F$ of size at least three, let $H_F$ be the order on the points incomparable with every member of $F$. Let $P_F$ consist of the points whose inclusive past in this link uses at most five men. This is an ideal in the link. Write $q(P_F)=(d,n_2,n_3,p,n_4)$, with $d$ its size, $n_i$ the number of points with past support size $i$, and $p$ the number of incomparable pairs. Write $u(P_F)$ for the number of men it uses.

Use the signed singleton and group transfers of Proposition~\ref{w8-prop:charges} with this signature. A private past of a member of $D$ consists of its inclusive past with the pasts of all other members of $D$ removed. The private supports are pairwise disjoint. Write $s_x$ for their sizes. For $x\in P_F$ and $D=F\cup\{x\}$, the private past of $x$ in $D$ is exactly its past in $P_F$. Send the singleton amount indexed by $|D|,s_x$ and the signature of the elements of $P_F$ incomparable with $x$. Also send the nonpositive group amounts for each antichain of at least two points in $P_F$, indexed by destination size and the private sizes of the added points. Denote total outgoing amounts by $O(F)$. At $D$ form a receipt $I(D)$ with the same singleton amounts using the common signature $q(P_D)$, and all group amounts of sizes two through $|D|-3$ including those absent at their sources. Amounts involving a support larger than five are zero. The compensation for missing pairs of Proposition~\ref{w8-prop:charges} gives $\sum_D I(D)\le\sum_F O(F)$ using the insertion checks below.

\emph{Testing insertion by deleting a maximal element.} The formal receipt uses the full destination signature for every singleton payment, whereas the source can see only a subideal. Complete that subideal to $P_D$ one point at a time, as in the proof of Proposition~\ref{w8-prop:charges}. At an insertion let $y$ be the added point, $q$ the old signature, $q'$ the new one and $t$ the support size of its inclusive past in the new ideal. As before a missing point can affect a payment at support $s$ only with $s\ge3$, $s+t\ge7$. For every $2\le r<s$ with $r+t\le18-2k$, require
\[
c_{k,s}(q')-c_{k,s}(q)\le-g_{k+1}(r,t),
\]
where $c_{k,s}$ denotes the singleton price and $g$ the signed group payment. Here $r$ covers the private support of the old member in the pair. The missing pair compensates any increase and it has a unique retained member in the source, so it is used at most once.

The insertion itself admits a stronger test. Every intermediate ideal runs as a no-return history with at most $16-2k$ men, since its full link is convex and the ideal may be placed first in that link. Past supports stay within five. In the enlarged ideal the last appended point is maximal. Thus one may take every enumerated retained history at size $k$ and delete each maximal point in turn to obtain all the required transitions. These transitions can be fewer than the abstract signature transitions of the third certificate. In particular a putative predecessor count must be realizable at the same time as the recorded pair count and all five coordinates.

The program \code{eightcuts/verify\_phi.cpp} recognizes maximality by requiring the strict past, the incomparable points and the point itself to cover the entire retained history. Deletion subtracts one from the size and subtracts the number of incomparable neighbors from the pair count. Surviving pasts do not change, so the remaining coordinates follow by decrementing the count corresponding to $t$, if recorded. Every insertion is thereby checked in its actual surrounding ideal. Repetitions do not affect the argument.

\emph{When the charge is needed.} For $D=F\cup\{x\}$ and $x\in P_F$, let $c_F(x)$ count the arity of $x$ minus two, plus the following occurrences. At every $r>x$ in $P_F$ count each man whose previous occurrence there is absent or strictly before $x$. The disjointness argument of Proposition~\ref{w8-prop:budget} gives
\[
\sum_{x\in D,\ x\in P_{D\setminus\{x\}}} c_{D\setminus\{x\}}(x)
 \le b(D)=16-2|D|-u(P_D).
\]
In particular a man counted at $r$ skips $x$ and lies outside the entire link of $D$. The first use of his line strictly above a member of $D$ determines the charge.

For a source $F$ with $k=|F|+1$ deduct
\[
U(F)=\sum_{x\in P_F} c_F(x)
 \left(\mu_k+\mathbf1_{s_x=2}\eta_k(q(P_F\cap H_{F\cup\{x\}}))\right).
\]
Use zero at $|F|=8$. The signatures have nonnegative multipliers, now also at $k=4$. Crucially, when $s_x=2$, $x$ is a minimal swap in the link of $F$. A second event restricted to the same two men would repeat a partner. All predecessors of a point incomparable with this minimal swap are themselves incomparable with it. Consequently $P_F\cap H_D=P_D$. Let $\delta(D)=1$ if any private support has size two and zero otherwise. The preceding disjointness now gives
\[
\sum_F U(F)\le\sum_D b(D)\big(\mu_{|D|}+\delta(D)\eta_{|D|}(q(P_D))\big).
\]
When no private size equals two, this removes the signature-dependent part of the required debit. For each signature minimize formal receipts separately on the two classes of tuples. Truncate every size above six to six and enumerate the sorted tuples of sum at most sixteen. The larger sizes have zero price and do not affect $\delta(D)$. An empty class imposes no requirement.

\emph{Verification.} At $F$ of size three require
\[
O(F)-U(F)\le 127{,}102{,}368+\phi(3,a,0).
\]
At $D$ of size $k\ge4$ require
\[
I(D)+\phi(k,a,u)\ge 10^7-244{,}971{,}557\,\mathbf1_{k=8}+O(D)-U(D)
                 + b(D)\big(\mu_k+\delta(D)\eta_k(q(P_D))\big).
\]
The second test minimizes $I+\phi$ separately in the two classes of private support tuples. Truncating supports at six preserves $u$. Summing both tests proves the third inequality by the aggregate inequalities for $I,O$, the disjoint participant charges and the nonpositive sum of $\phi$.

The enumeration is that of the third certificate. For the shortcut that joins two separated five-line halves at size three, discard the signature-dependent part of $U$ entirely. This only increases the quantity tested, so the smallest total skipped count at a common summary is still sufficient. Add the two $n_2$ counts before applying $\phi$. Outside this shortcut all terms of $U$ are evaluated. The added signed value has magnitude at most $3\cdot 10^9$ and the earlier signed 64-bit arithmetic bounds still suffice. The programs \code{verify\_phi.cpp} and \code{fibers.py} read the same signed table \code{fees21.txt}; the certificate is in the files \code{w21.txt} and \code{groups21.txt}.

The program checks $3{,}604$ signatures, $34{,}509{,}341$ insertion comparisons with repetitions ($490$ of them with an increase covered by the transfer on a missing pair), $417{,}241$ pairs of summaries and $87{,}682{,}697$ prefixes on ten men outside the separated branches (output \code{results/eightcuts\_phi.out}).
\end{proof}

\textbf{Gates at width eight:} Let $P$ have width eight. Partition $P$ into eight chains and define the lattice of full cuts, a maximal chain $D^{(0)}<\cdots<D^{(N)}$, gates, sizes $\delta(h)$, inputs, outputs, local events, passed sets and the gate order $\mathcal G$ exactly as in Section~\ref{u-sec:widthsix}, with eight chains. Lemmas~\ref{w6-lem:cuts}, \ref{w6-lem:gates}, \ref{w6-lem:ideals} and~\ref{w6-lem:count} hold with the same proofs; in particular full cuts correspond bijectively to ideals of $\mathcal G$, so $a_8$ is the number of antichains of $\mathcal G$, the empty one included. The eight marks of $D^{(0)}$ are swaps on disjoint pairs of men; they give eight mark slots of two men each and no spare slot. Lemmas~\ref{w6-lem:slots}, \ref{w6-lem:convex} and~\ref{w6-lem:cap} hold. A gate of size one would need a spare slot, so $\delta(h)\ge2$ for every gate; for an order-convex set $X$ of gates using $r$ slots, $2|X|\le\sum_{h\in X}\delta(h)\le\operatorname{cap}(r,0)=2r(r-1)$, so $|X|\le r(r-1)$. Write $z=|\mathcal G|$; then $z\le56$. The marks of the cuts $D^{(0)},\ldots,D^{(N)}$ are $8+\sum_h\delta(h)$ distinct events, so
\begin{equation}\label{w8-eq:marks}
 8+2z\le8+\sum_h\delta(h)\le m .
\end{equation}
For a gate $g$ of an order-convex set $X$ of gates, its \emph{support} in $X$ is the set of slots used by its inclusive past in $X$. The lemmas below are stated for an arbitrary order-convex set $X$ of gates, since they are applied to links and after deleting minimal gates.

\begin{lemma}[small gate sets; computer-assisted]\label{w8-lem:small}
Let $X$ be an order-convex set of gates. (a) If $X$ uses three slots, $|X|\le5$. (b) If $X$ uses four slots, the numbers of its gates with supports of two, three and four slots are none of $(2,4,5)$, $(1,4,7)$, $(2,3,7)$, $(0,5,7)$, nor at least one of these in every coordinate.
\end{lemma}
\begin{proof}
Run $X$ as a block (Lemma~\ref{w6-lem:convex}); each man of the $r$ slots begins holding a woman he has met, so at most $2r(2r-2)$ partner changes are available, and a gate of size $d$ uses at least $2d$ of them for its replacement swaps. The function \code{possible} of \code{eightcuts/gates.py} runs through the gates in an order of nondecreasing support size, allowing at each step any set of $d\ge2$ slots whose current supports have the prescribed union, any cycles without returns among the $2d$ men within the remaining budget (four changes reserved for each later gate, $2(d-2)$ debited for the extra replacements), and every pairing of the new swaps; it finds none of the targets (output \code{results/eightcuts\_gates.out}).
\end{proof}

\begin{lemma}[rows]\label{w8-lem:rows}
Let $X$ be an order-convex set of gates and $f_i$ the number of its gates whose support in $X$ has $i$ slots. If $X$ uses at most six slots, $2f_2+2f_3+f_4\le20$; at most four slots, $2f_2+f_3\le8$; at most two slots, $f_2\le2$.
\end{lemma}
\begin{proof}
The gates with support of at most four slots form an ideal of $X$; order them by support size, then by support, then chronologically. Gates with equal support are consecutive in this order; call them a group, with touched slots $Q\subseteq S$ and multiplicity $b$. The union of the current supports of the slots in $Q$ before the group is $S$, and after it all slots of $Q$ carry the support $S$. The gates with support inside $S$ form an order-convex set on $|S|$ slots, so their number with the group is at most $c(|S|)$, with $c(2)=2$, $c(3)=5$ (Lemma~\ref{w8-lem:small}(a)) and $c(4)=12$; and the earlier groups kept by the backward scan with live set $Q$ (a group is kept if its touched slots are live, otherwise its slots are removed from the live set) can be run immediately before the group, so their multiplicity plus $b$ is at most $c(|Q|)$. The function \code{price} of \code{eightcuts/gates.py} runs through all sequences of groups satisfying these conditions (and, for six slots, the exclusions of Lemma~\ref{w8-lem:small}(b) on each four-slot ideal when the score exceeds $20$) and asserts the maxima $20$, $8$ and $2$.
\end{proof}

For an antichain $T$ of $\mathcal G$ and $g\in T$, the \emph{private support} of $g$ is its support in $\operatorname{lk}(T\setminus\{g\})$. Private supports of the members of $T$ are disjoint, and $\operatorname{lk}T$ uses at most $8-2|T|$ slots. For an order-convex set $X$ of gates let $z_1=|X|$ and let $z_2,z_3,z_4$ be the numbers of antichains of $X$ with two, three and four gates; there is none larger.

\begin{lemma}\label{w8-lem:41}
For every order-convex set $X$ of gates, $z_2\le10z_1$, $z_3\le2z_2$ and $z_4\le z_3/2$. Hence $a_8\le1+41z\le2{,}297$.
\end{lemma}
\begin{proof}
Sum the first inequality of Lemma~\ref{w8-lem:rows} over the links in $X$ of the gates: a pair receives $2$ from the inequality of each of its members if the private supports have two or three slots, and $1$ if four; the two sizes are at least two and sum to at most eight, so the pair receives at least two units. Likewise the second inequality, summed over the links of the pairs, gives at least four units to each triple (sorted private supports are at most $(2,2,4)$ or $(2,3,3)$), and the third, summed over the links of the triples, gives four units to each quadruple. The links in $X$ are order-convex, so the lemma applies to them. With $X=\mathcal G$, $a_8=1+z_1+z_2+z_3+z_4$ and $z_1=z\le56$.
\end{proof}

\textbf{Blocks and frames:} A gate of size two is \emph{binary}; let $h$ be the number of binary gates. Only binary gates lie in antichains of four gates. Two binary gates on the same two slots that are consecutive on both slots form, with all such neighbours, a \emph{block}; by Lemma~\ref{w8-lem:rows} (two slots) a block has one or two gates, and every gate outside it is comparable with all of its gates in the same direction or with none, since comparabilities run along slots. Contract every block to one element of weight equal to its length; the contracted order $\bar{\mathcal G}$ has the same incomparabilities, and the antichains of four elements of $\bar{\mathcal G}$, \emph{frames}, carry the product of the four weights; the total weight of frames is $z_4$. Two distinct frames share at most two elements: if they shared three, the remaining two blocks would use the same two slots, hence be comparable, and every gate of the interval between them is incomparable with the three common blocks, so uses only those two slots, and the two blocks would form one block.

\begin{lemma}\label{w8-lem:frames}
$z_4\le q(h)$, where $q(h)=0$ for $h<4$ and $q(h)=1+8(h-4)$ for $h\ge4$.
\end{lemma}
\begin{proof}
Assume a frame exists. The frames are the antichains of four elements of the order $\bar{\mathcal G}$ restricted to the elements lying in frames, which has width four; apply the construction of Section~\ref{u-sec:widthsix} to it (four chains, the lattice of frames, a maximal chain of frames from the least to the greatest, steps, and the step order, whose ideals correspond to frames). A step changes $d\ge2$ chains, since a step on one chain would put two blocks on the same slots consecutively. For a step $e$ let $B_e$ be the product of the weights of its $d$ new blocks. In the ideal of a frame every maximal step has its new blocks in the frame, and maximal steps change disjoint sets of chains; so a frame has at most two maximal steps. If $d=2$, the frames for which $e$ is maximal contain the two new blocks of $e$, and the two other blocks of distinct such frames form disjoint pairs (three common elements are excluded); all their gates lie in the common link of the two fixed blocks, an order-convex set on four slots with at most $12$ gates, and a pair of weights $a,b\in\{1,2\}$ has $ab\le a+b$; so these frames weigh at most $12B_e$, and the frame of the principal ideal of $e$ at most $4B_e$. Every frame other than the least is given in equal parts to its at most two maximal steps; the frame of the principal ideal of $e$ has $e$ as its only maximal step and pays $e$ in full. If $W$ and $W_0$ are the weights of all frames with maximal step $e$ and of the principal one, $e$ receives at most $W_0+\frac12(W-W_0)=\frac12(W+W_0)\le\frac12(12+4)B_e=8B_e$, which is at most eight times the sum of the two new weights. If $d\ge3$, only the principal frame has $e$ as a maximal step, of weight at most $2^{4-d}B_e$, which is at most eight times the sum of the $d$ new weights. The weights $a_1,\ldots,a_4$ of the least frame and the new weights of all steps sum to at most $h$, since no block is introduced twice. So $z_4\le\prod_ia_i+8(h-\sum_ia_i)\le1+8(h-4)$, because raising one $a_i$ from $1$ to $2$ raises the product by at most eight.
\end{proof}

\textbf{Short pasts of gates:} For $j\ge1$ let $L^{\mathcal G}_j$ be the largest value of $\sum_ia_i+\min\bigl(\lfloor\frac12\sum_ib_i\rfloor,\ \sum_ib_i-\max_ib_i\bigr)$ over $1\le l\le4$ and integers $r_1,\ldots,r_l\ge2$ with $\sum r_i\le8$, where $a_i=\min\bigl(j,\ r_i(r_i-1)-[r_i=3]\bigr)$ and $b_i=j-a_i$.

\begin{lemma}\label{w8-lem:short}
In an order-convex set $X$ of gates, at most $L^{\mathcal G}_j$ gates have an inclusive past (in $X$) of at most $j$ gates. Hence $z_2\le\binom{z_1}2-\sum_{j=1}^{z_1-1}(z_1-L^{\mathcal G}_j)_+$.
\end{lemma}
\begin{proof}
These gates form an ideal $I$ with $l\le4$ maximal gates $g_1,\ldots,g_l$ (an antichain). The gates of $I$ below $g_i$ only form an order-convex set $E_i$ with greatest element $g_i$; the sets $E_i$ are mutually incomparable, so they use disjoint sets of $r_i\ge2$ slots, and $|E_i|\le\min(j,\,r_i(r_i-1))$, $|E_i|\le5$ if $r_i=3$ (Lemma~\ref{w8-lem:small}(a)). Every other gate of $I$ lies below at least two maxima; counting as in the proof of Lemma~\ref{u-lem:short}, the number of these gates is at most $\min(\lfloor\frac12\sum_ib_i\rfloor,\sum_ib_i-\max_ib_i)$ with $b_i=j-|E_i|$, the past of $g_i$ having at most $j$ gates. Raising $|E_i|$ by one lowers this by at most one, so the caps $a_i$ may be used. For the second statement count the comparable pairs by their upper element: for each $j$ at least $(z_1-L^{\mathcal G}_j)_+$ gates have an inclusive past of more than $j$ gates, that is, a strict past of at least $j$ gates.
\end{proof}

\textbf{Cuts through sibling blocks:} Let $X$ be an order-convex set of gates (for instance $\mathcal G$, or what remains after deleting minimal gates), with $z$ gates and $P,T,Q$ antichains of two, three and four gates, so that $X$ has $F=1+z+P+T+Q$ antichains. Blocks and frames of $X$ are as in Lemma~\ref{w8-lem:frames}; fix a maximal chain of frames and its steps; a step $e$ replacing $d_e$ blocks has new blocks with product of lengths $B_e$. The two new blocks of a step with $d_e=2$ are \emph{siblings}; $B$ is the sum of $B_e$ over the steps with $d_e=2$.

\begin{lemma}[siblings; proved by hand]\label{w8-lem:siblings}
Siblings have the same strict predecessors in the contracted order. If $x$ and $y$ are gates of two sibling blocks, the support of $y$ in $\operatorname{lk}x$ has two slots, and the supports of $x$ and $y$ in $X$ have at least four slots. No antichain of three gates contains two such pairs. There are exactly $B$ such pairs.
\end{lemma}
\begin{proof}
Let the step replace $X_0,Y_0$ by $X_1,Y_1$, with unchanged blocks $U,V$. Gates below $X_1$ or $Y_1$ and not below the old frame use only the four slots of $X_0,Y_0$ (a slot of $U$ would make them comparable with $U$, hence below $U$ or above it), and so do $X_1,Y_1$. Let $p$ be covered by $X_1$; $p$ shares a slot with $X_1$, and every next use of a slot of $p$ lies below $X_1$ or $Y_1$. If $p$ were not below $Y_1$, every next use of a slot of $p$ would be $X_1$ itself (another one would lie strictly between $p$ and $X_1$), so $p$ would use exactly the two slots of $X_1$ and be consecutive with it on both, and they would form one block. So the covers, hence all strict predecessors, of $X_1$ lie below $Y_1$, and conversely. A predecessor of $y$ outside its block is below $x$, which gives the second statement; $X_0<X_1$ and $Y_0<Y_1$ give the third. Two such pairs in one antichain $\{a,b,c\}$ share a gate $a$; then $b,c$ lie in the sibling block of the block of $a$, which is a chain. The pairs of a step $e$ number $B_e$, and distinct steps produce distinct blocks.
\end{proof}

Fix a set $A$ of $k$ gates of $X$ whose supports in $X$ have at most three slots; let $P_A,T_A$ be the numbers of antichains of two and three gates of $A$, and $I$ the number of pairs consisting of an antichain $\{x,y\}\subseteq A$ and a member of it with support of three slots.

\begin{proposition}[sibling blocks; proved by hand, arithmetic in \code{eightcuts/bound.py}]\label{w8-prop:siblings}
If $Q>0$, then
\begin{align}
 Q&\le\textstyle\prod_ia_i+8B+\sum_{e:\,d_e\ge3}2^{4-d_e}B_e,\qquad Q-5B\le3z-8,\label{w8-eq:Q}\\
 P&\le10(z-k)+P_A-B-E/2,\label{w8-eq:P}\\
 T&\le2(P-P_A-B)+T_A+5I/4-R/4,\label{w8-eq:T}
\end{align}
where $a_1,\ldots,a_4$ are the lengths of the blocks of the least frame, $E\ge0$ is the total excess over two units of the receipts of the pairs not inside $A$ in the rows of Lemma~\ref{w8-lem:rows} based at gates outside $A$, plus the unused amounts of these rows, and $R\ge0$ is defined in the same way for the triples and the pair rows used below. Hence $F\le1+34z-8-30k+P_A+T_A+5I/4$.
\end{proposition}
\begin{proof}
\eqref{w8-eq:Q}: by the proof of Lemma~\ref{w8-lem:frames}, $Q\le\prod_ia_i+\sum_e\kappa_e$ with $\kappa_e\le8B_e$ if $d_e=2$ and $\kappa_e\le2^{4-d_e}B_e$ otherwise. Then $\kappa_e-5B_e[d_e=2]$ is at most three times the sum of the new lengths of $e$ (lengths in $\{1,2\}$), $\prod_ia_i-3\sum_ia_i\le-8$, and all block lengths together are at most $z$.
\eqref{w8-eq:P}: sum the first row of Lemma~\ref{w8-lem:rows} (prices $2,2,1$ for supports of $2,3,4$ slots, total at most $20$) over the links of the gates outside $A$. A pair inside neither $A$ nor a sibling pair receives at least two units, as in Lemma~\ref{w8-lem:41}; if one member lies in $A$, the row of the other pays two units, the support of the member in $A$ having at most three slots; a sibling pair receives $2+2$ by Lemma~\ref{w8-lem:siblings}, and its members lie outside $A$. So $2(P-P_A)+2B+E\le20(z-k)$.
\eqref{w8-eq:T}: sum the second row (prices $2,1$ for supports of $2,3$ slots, total at most $8$) over the links of the antichains $\{x,y\}$ that are neither inside $A$ nor sibling pairs. A triple with a sibling pair $\{x,y\}$ has no other omitted row and receives $2+2$ from the rows of $\{x,u\}$ and $\{y,u\}$. A triple with exactly two members $x,y$ in $A$ receives from the rows of $\{x,u\}$ and $\{y,u\}$ two units for each of $x,y$ whose private support has two slots and one unit otherwise. Other triples not inside $A$ receive at least four units. If $x\in A$ has support of three slots and private support of three slots in $\{x,y,u\}$, then for each slot $\sigma$ of the support of $x$ the last use $l_\sigma$ of $\sigma$ in the inclusive past of $x$ is incomparable with $y$ and $u$; so $u$ lies in the common link of $y$ and the gates $l_\sigma$, which is order-convex, avoids at least five slots and so contains at most five gates (Lemma~\ref{w8-lem:small}(a)). So $4(T-T_A)-5I+R\le8(P-P_A-B)$.
Adding $1+z+P+T+Q$ with~\eqref{w8-eq:T}, the second inequality of~\eqref{w8-eq:Q} and then $3P\le30(z-k)+3P_A-3B$ cancels $B$ and gives the last bound ($E,R\ge0$).
\end{proof}

\begin{proposition}[proved by hand; values computed by \code{eightcuts/combine.py}]\label{w8-prop:cut}
Let $P$ have width eight, with $z\le55$ gates. Then $a_8\le\operatorname{cut}(z)$, where $\operatorname{cut}(z)$ is the largest over $z'\le z$ of the smaller of
\[
 1+z'+3p+\min(p,q(z')),\qquad p=\min\Bigl(10z',\ \tbinom{z'}2-\sum_{j<z'}(z'-L^{\mathcal G}_j)_+\Bigr),
\]
and $\max(1+31z',\ 1+34z'-118)$. In particular $\operatorname{cut}(23)=687$, $\operatorname{cut}(25)=776$, $\operatorname{cut}(27)=838$ and $\operatorname{cut}(55)=1{,}753$.
\end{proposition}
\begin{proof}
With $X=\mathcal G$, $a_8=1+z+z_2+z_3+z_4\le1+z+3z_2+z_4$, since $z_3\le2z_2$, and $z_4\le\min(z_3/2,q(h))\le\min(z_2,q(z))$ by Lemmas~\ref{w8-lem:41} and~\ref{w8-lem:frames}; the first expression follows with Lemma~\ref{w8-lem:short}.

For the second, apply the notation above to an order-convex set $X$ of gates; we show $F\le\max(1+31z,1+34z-118)$ for $X$ with $z$ gates. If $Q=0$, $F\le1+z+P+T\le1+31z$ by Lemma~\ref{w8-lem:41}. Otherwise delete, as long as $Q>0$, a minimal gate $g$ whose link uses at most four slots or contains at most five gates. The antichains lost are those containing $g$, as many as the antichains of $\operatorname{lk}g$: in the first case at most $1+12+12=25$ (at most twelve gates; the gates of the link incomparable with a given one lie in an order-convex set on at most two slots, so there are at most two, and there is no antichain of three), in the second at most $1+5+10+10=26$ (the link uses at most six slots, so its width is at most three). The rest is order-convex. If $t$ gates remain and $Q=0$ for them, they have at most $1+31t$ antichains. Otherwise every minimal gate uses at most three slots (its link uses at least five) and there are at least three minimal gates: one would have an empty link, and for two minimal gates $g_1,g_2$ the links (the gates above $g_2$ and not above $g_1$, and conversely) are mutually incomparable, so one uses at most four slots. If there are four minimal gates, they are binary with supports of two slots; take them as $A$: $k=4$, $P_A=6$, $T_A=4$, $I=0$, and Proposition~\ref{w8-prop:siblings} gives $1+34t-118$. If there are three, $1,2,3$, let $G_i$ be the gates above exactly the minimum $i$ and $H_{ij}$ those above exactly $i,j$. The link of the minimum $k$ is $G_i\cup G_j\cup H_{ij}$, and $G_k$ is incomparable with it; so $G_k$ uses at most three slots, is a chain, and its gates have supports of at most three slots. The sets $H_{12},H_{13},H_{23}$ are mutually incomparable, so one of them, say $H_{ij}$, uses at most two slots and has at most two gates; since the link of the minimum $k$ has more than five gates, $|G_i|+|G_j|\ge4$, and $|G_k|\ge1$. Take five gates of $G_1\cup G_2\cup G_3$ as $A$: on three chains, $P_A\le8$, $T_A\le4$, $I\le16$, and Proposition~\ref{w8-prop:siblings} gives at most $1+34t-8-150+8+4+20=1+34t-126$. Restoring at most $26\le31$ antichains per deleted gate gives the claim. Since both expressions are bounds for the actual $z$, the maximum over $z'\le z$ makes $\operatorname{cut}$ nondecreasing. The program \code{eightcuts/bound.py} checks the local inequalities and the value $1{,}753$, and \code{eightcuts/combine.py} evaluates $\operatorname{cut}(z)$ for $z\le55$ and asserts the four values.
\end{proof}

If $z=56$, then $m=120$ by~\eqref{w8-eq:marks}, every event is a mark and every gate is binary ($\sum_h\delta(h)\le112$); this case is treated next.

\textbf{Histories covered by full cuts:} Suppose now that every event of $P$ lies in a full cut and every gate has size two. Gate sizes are those of the join-irreducible elements of the lattice of full cuts, so the second condition does not depend on the maximal chain, and blocks have length one or two (Lemma~\ref{w8-lem:rows}).

\begin{theorem}[computer-assisted, \code{covered/check.py}, \code{covered/short\_binary.py}]\label{thm:covered}
If every event of $P$ lies in a full cut and every gate has size two, then, with $z$ gates,
\[
 J(P)\le\max(256+3360z,\ 3864z-13055)\le203{,}329 .
\]
\end{theorem}

Abdul-Hadi (2026k, Theorem~1.1) proves the sharper bound $195{,}472$ for a larger class of histories (described in Section~\ref{sec:sixteen}), which contains the histories of Theorem~\ref{thm:covered}; the proof below is independent of it, and the weaker bound $203{,}329$ suffices for the bound at sixteen couples.

\begin{lemma}[proved by hand]\label{cov-lem:J}
Every event of $P$ is a mark, so $m=8+2z$. A gate replaces two swaps $\{a,b\},\{c,d\}$ by $\{a,c\},\{b,d\}$ or $\{a,d\},\{b,c\}$, both inputs lie below both outputs, and every antichain of $P$ lies in a full cut. With $P_{\mathcal G},T_{\mathcal G},Q_{\mathcal G}$ the numbers of antichains of $\mathcal G$ of sizes two, three and four,
\[
 J(P)=256+192z+144P_{\mathcal G}+108T_{\mathcal G}+81Q_{\mathcal G}.
\]
\end{lemma}
\begin{proof}
An event lying in a full cut is a mark of the maximal chain (Lemma~\ref{w6-lem:gates}(d)), so the events are the eight marks of $D^{(0)}$ and the two outputs of each gate. The four men of a gate have no events between its inputs and outputs, so a repeated pair would return both men to earlier partners; hence the outputs cross the inputs, and each output shares one man with each input. For a mark $x$ let $p_x$ and $c_x$ be the gates producing and consuming it (if any). A set $S$ of marks lies in the full cut of an ideal $I$ of $\mathcal G$ if and only if $p_x\in I$ and $c_x\notin I$ for $x\in S$ (Lemma~\ref{w6-lem:gates}(d)); take $I$ generated by the $p_x$. If this fails, $c_y\preceq p_x$ for some $x,y\in S$; along a chain of consecutive slot uses from $c_y$ to $p_x$ each gate sends its inputs below its outputs, so $y<x$ (and $x\ne y$, since $c_x\not\preceq p_x$). So antichains lie in full cuts. Count an antichain $S$ at the least ideal $I$ whose cut contains it, the ideal generated by the producers. If $I$ has the maximal gates $g_1,\ldots,g_j$, the antichains counted at $I$ contain a nonempty subset of the two outputs of each $g_i$ and an arbitrary subset of the other $8-2j$ marks of the cut; this gives $3^j2^{8-2j}$ antichains for each antichain of $j$ gates.
\end{proof}

For an order-convex set $X$ of gates let $W(X)=256+192|X|+144P_X+108T_X+81Q_X$, with the antichain counts of $X$; so $W(\mathcal G)=J(P)$. Every order-convex $X$ runs as a block, so the rows, Lemma~\ref{w8-lem:small}, the blocks, the frames and the estimates \eqref{w8-eq:Q}--\eqref{w8-eq:T} apply to $X$. In addition, the program \code{covered/short\_binary.py} shows: (S1) an order-convex set of binary gates on three slots has at most four gates. (It runs all direct binary gates from three marks, forbidding repeated partnerships among the six men.)

\begin{lemma}[weighted bound at four minimal blocks; proved by hand]\label{cov-lem:frame}
Let $X$ be order-convex with $u$ gates and four minimal blocks of lengths $a_1,\ldots,a_4$; put $k=\sum a_i$, $p_A=e_2(a)$ and $t_A=e_3(a)$. Then
\[
 W(X)\le\Phi(a,u)-180E-27R-72\,\Bigl(u-k-\sum_e\lambda_e\Bigr)+\sum_e\kappa_e,
\]
where $\Phi(a,u)=256+192u+360(10(u-k)+p_A)-216p_A+108t_A+81\prod a_i+72(u-k)$, the sums run over the steps $e$ of a maximal chain of frames, $\lambda_e$ is the sum of the new lengths of $e$, and $\kappa_e=72B_e-72\lambda_e$ for $d_e=2$, $\kappa_e=81\cdot2^{4-d_e}B_e-72\lambda_e$ for $d_e\ge3$. Moreover $\sum_e\lambda_e\le u-k$.
\end{lemma}
\begin{proof}
Take as $A$ the gates of the four minimal blocks: their supports have two slots, $P_A=p_A$, $T_A=t_A$, $I=0$, and the least frame consists of these blocks, of weight $\prod a_i$. Insert~\eqref{w8-eq:P}, \eqref{w8-eq:T} and the first inequality of~\eqref{w8-eq:Q} into $W$; the coefficients of $P$ and $T$ are positive, and the coefficient of $B$ is $-360-216+648=72$. No block is produced twice, so the initial and new lengths sum to at most $u$.
\end{proof}

\begin{lemma}[three-block steps; proved by hand]\label{cov-lem:three}
For a step $e$ on three blocks, savings counted in $E$ and $R$ and attributable to $e$ give $\kappa_e\le180E_e+27R_e$.
\end{lemma}
\begin{proof}
Let $X',Y',Z'$ be the new blocks, of lengths $a,b,c$, and $U$ the unchanged block; $X',Y',Z'$ use six slots, $U$ two. \emph{Every strict predecessor of $X'$, $Y'$ or $Z'$ (in the contracted order) lies below at least two of them}: a maximal element $M$ of the union of their strict pasts is below a new block on each of its slots (it is comparable with the new block on that slot and cannot be above it), and its next use on each slot is that block, by maximality; if both were the same block, $M$ and it would be consecutive on the same two slots, one block. Hence for $x\in X'$, $y\in Y'$, $w\in Z'$ the private supports in $\{x,y,w\}$ are $(2,2,2)$: the three pair rows pay $6\ge4+2$, so $R_e\ge2abc$, worth $54abc$. The frame charge is $162abc$, leaving $108abc$ against the allowance $72(a+b+c)$.

Let $W_{XY}$ be the strict predecessors below $X'$ and $Y'$ but not $Z'$, and so on. These sets are mutually incomparable, so they use disjoint slots; a slot used by $W_{XY}$ ends (at the next frame) at $X'$, $Y'$ or $U$; a nonempty $W_{XY}$ uses a slot ending at $X'$ and one ending at $Y'$ (follow covers from it to $X'$: the points passed lie in $W_{XY}$). For $x\in X'$, $y\in Y'$, the private past of $x$ in the link of $y$ lies in the block of $x$ and in $W_{XZ}$, so its support has at most $2+n_{XZ}+e_{XZ}$ slots, where $n_{XZ}$ is the number of slots of $W_{XZ}$ ending at $Z'$ and $e_{XZ}$ the number of slots of $U$ it uses; the two bounds for the pair sum to at most $6+e_{XZ}+e_{YZ}$. Private supports do not depend on the gates chosen inside the blocks. If some pair of new blocks, say $X',Y'$, has receipt above two in the first rows, all $ab$ such pairs do: $E_e\ge ab$, and $108abc-180ab\le36ab<72(a+b+c)$. Otherwise each pair has support sum seven or more, so at least two of $e_{XY},e_{XZ},e_{YZ}$ are positive, and $\sum e\le2$; say $e_{XY}=e_{YZ}=1$, $e_{XZ}=0$. The pairs $X',Y'$ and $Y',Z'$ then have sizes $\{2,5\}$; the bound for $y$ is at least $4$ ($W_{YZ}$ is nonempty and uses a slot at $Z'$ and one of $U$), so $y$ has five, $W_{YZ}$ uses both slots of $Z'$, and $W_{XZ}=\varnothing$; symmetrically $W_{XY}$ uses both slots of $X'$, and each of $W_{XY},W_{YZ}$ uses one slot of $Y'$. Every maximal block of $W_{XY}$ is covered by $X'$ and by $Y'$ (its next uses are new blocks, and not both the same), so, $W_{XY}$ having one slot at $Y'$, it has a unique maximal block $M$. The link of $\{M,Z'\}$ contains no strict predecessor of a new block (it would lie in $W_{XY}$, below $M$) and no later use of a changing slot (it would lie above $X'$, $Y'$ or $Z'$); so it lies on the two slots of $U$, has at most two gates, and each of the at least $c$ pair rows of $\{M,Z'\}$ leaves four units unused. With the maximal block of $W_{YZ}$ and $X'$ this gives $R_e\ge4(a+c)$ more, worth $108(a+c)$, and $108abc-108(a+c)\le72(a+b+c)$. The rows used are pair rows whose later member is a new block of $e$, and the earlier member lies between the frames of $e$; so no row is used by two steps.
\end{proof}

\begin{lemma}[four-block steps; proved by hand]\label{cov-lem:four}
For a step $e$ on four blocks, $\kappa_e<180E_e+27R_e$ with savings attributable to $e$.
\end{lemma}
\begin{proof}
$\kappa_e=81\prod a_i-72\sum a_i$ is $720$ if all $a_i=2$, $144$ if three are $2$, and at most $0$ otherwise. As above, every strict predecessor of the new blocks lies below at least two of them. Let $W_{ij}$ be those below exactly the new blocks $i,j$; they are mutually incomparable, use disjoint slots, each slot of $W_{ij}$ ends at $i$ or $j$, a nonempty $W_{ij}$ uses one of each, and a later use of a slot of $W_{ij}$ before its new block lies in $W_{ij}$. In the graph with an edge $ij$ when $W_{ij}\ne\varnothing$, every degree is at most two. Let $r$ be the number of slots used by no $W_{ij}$.

\emph{Triples.} In a triple of gates from the new blocks other than $i$, the private past of the gate from $j$ outside its block lies in $W_{ij}$, so its support has at most $2+n$ slots, $n$ the number of slots of $i$ used by $W_{ij}$; with pair-row prices $2,1,0$ the triple receives at least $4$ plus the number of slots of $i$ used by no group. Summing, $R_e\ge r\min_i\prod_{j\ne i}a_j$, worth at least $216r$ (all lengths two) or $108r$ (three lengths two).

\emph{An edge on four slots.} Then the two new blocks have the same strict predecessors, their pairs have private supports $(2,2)$ and receive $4$ in the first rows, $E_e\ge2a_ia_j$, worth $360a_ia_j>\kappa_e$. From now on every edge uses at most three slots, so $W_{ij}$ has a unique maximal block $M_{ij}$, covered by both new blocks.

\emph{Mixed pairs.} Let $ij$ be an edge, $k,l$ the other new blocks, and suppose that the other neighbour of $i$ is $k$, or that $W_{ij}$ uses both slots of $i$. Every strict predecessor in the link of $\{M_{ij},k\}$ lies in $W_{jl}$: it is below at least two new blocks, not $k$, and not $i$, since each slot of $i$ passes through $M_{ij}$ or through $W_{ik}$ (below $k$). No gate of the link lies above a new block other than $l$ (it would be comparable with $M_{ij}$ or $k$); and no gate lies above $l$ only: for a minimal such gate both previous uses on its slots are above the new blocks on these slots, hence both slots end at $l$ and both previous uses are $l$ itself, so it would belong to the block $l$. So the link lies on the two slots of $l$ and at most one slot of $j$ (the other slot of $j$ belongs to $W_{ij}$), has at most five gates (S1), at most two of support two; each of its at least $a_k$ pair rows leaves at least one unit unused, four if $W_{jl}=\varnothing$ (only the block $l$), two if $W_{jl}$ uses two slots (then $W_{jl}$ is one block). Each unit is worth $27a_k$, at least $54$ or $27$.

\emph{Graphs.} At a vertex $i$ of degree two with neighbours $j,k$ use $(M_{ij},k)$ and $(M_{ik},j)$; outside a triangle these choices are distinct. Four-cycle: every edge uses two slots, eight choices lose $16$ units: $16\cdot54>720$, $16\cdot27>144$. Path $ABCD$: at $B$ and $C$ one choice each has $W_{jl}=\varnothing$ and one loses at least one unit, ten in all; if $r\ge1$, $216+540>720$, $108+270>144$; if $r=0$, the end edges use three slots and $W_{BC}$ two, and $(M_{AB},D)$, $(M_{CD},A)$ (second condition) add two units each: $14\cdot54>720$. Triangle or two-edge path with an isolated vertex: $r\ge2$ and the two choices at a vertex of degree two have $W_{jl}=\varnothing$: $2\cdot216+8\cdot54>720$, $2\cdot108>144$. Degrees at most one: $r\ge2$; if $r\ge4$, $4\cdot216>720$, $4\cdot108>144$; otherwise an edge uses three slots, and its end $i$ with two slots and either outside vertex $k$ give $W_{jl}=\varnothing$, eight units: as before. Rows used have a new block of $e$ as later member, so they are not used by other steps.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:covered}]
By Lemma~\ref{cov-lem:J}, $J(P)=W(\mathcal G)$. \emph{Deletion.} Starting with $X=\mathcal G$, delete a minimal gate $g$ while $X$ is nonempty and has fewer than four minimal gates; this lowers $W$ by $192+144d+108p+81t$, where $d,p,t$ count the gates, pairs and triples of the link of $g$ in $X$. A link on at most four slots has $d\le12$, $p\le12$ (a gate of it has at most two incomparable gates in it, one block on the other two slots) and $t=0$: at most $3216$. One minimum: empty link. Two minima: their links are incomparable, so one uses at most four slots. Three minima: group the gates by the set of minima below them ($G_i$, $H_{ij}$); the $G_i$ are mutually incomparable on $s_i\ge2$ slots, so are the $H_{ij}$, and the link of the minimum $k$ is $G_i\cup G_j\cup H_{ij}$. If some $s_i\ge4$, the link of $i$ uses at most four slots. Otherwise each $G_i$ is a chain of at most four gates (S1), and there are $i\ne j$ with $s_i=2$ and $H_{ij}$ on at most three slots, unless $(s_i)=(2,3,3)$ and $H_{jk}=\varnothing$, when the link of $i$ is two chains: $d\le8$, $p\le16$, $t=0$, cost $3072$. For the chosen $i,j$, delete $k$: every gate of $H_{ij}$ lies above all of $G_i$ (a path from $i$ leaves $G_i$ on one of its two slots after its last gate), so $t=0$; for a gate of $H_{ij}$ the incomparable gates of $G_j$ avoid the slot through which a path leaves $G_j$, so they are one block of at most two gates; $d\le10$, $p\le2\cdot4+4\cdot2=16$, cost at most $192+1440+1728=3360$.

\emph{Remainder.} If $X$ ends empty, $W(\mathcal G)\le256+3360z$. Otherwise $X$ has $u$ gates and four minimal blocks. In Lemma~\ref{cov-lem:frame} the term $72(u-k-\sum_e\lambda_e)$ is nonnegative, $\kappa_e=72(B_e-\lambda_e)\le0$ for two-block steps ($ab\le a+b$), and Lemmas~\ref{cov-lem:three} and~\ref{cov-lem:four} cover the other steps, whose savings are disjoint; so $W(X)\le\Phi(a,u)$. The function $\Phi(a,u)$ has slope $3864$ in $u$ for each $a$, and its five values at $u=56$, by the number of blocks of length one, are $195{,}472$, $196{,}336$, $198{,}100$, $200{,}494$ and $203{,}329$; so $W(X)\le3864u-13055$. Restoring the $z-u$ deleted gates at cost at most $3360$ each gives $J(P)\le3864z-13055$, at most $203{,}329$ as $z\le56$. The program \code{covered/check.py} checks the arithmetic of Lemmas~\ref{cov-lem:three} and~\ref{cov-lem:four}, the five values and $3360$, and that the Irving--Leather history satisfies the hypotheses with $(1,56,456,800,400)$ antichains of gates and $195{,}472$ ideals; \code{covered/short\_binary.py} checks (S1).
\end{proof}

\textbf{Assembly at sixteen couples:} By Proposition~\ref{w8-prop:charges} with each of the five certificates and by the first three inequalities of Proposition~\ref{w8-prop:retained}, for every genuine history on sixteen men with $m$ events,
\[
 J(P)\le1+m+a_2+a_3+\Bigl\lfloor\frac{A\,a_3+L\,a_8}{10^7}\Bigr\rfloor
\]
for each of these eight pairs $(A,L)$, and for the pair of the last inequality if every event is a swap; this is the case if $m=120$, since sixteen men make at most $16\cdot15=240$ changes of partner and every event makes at least two. Here $a_2\le U_m$ and $a_3\le V_m$ (the caps of Sections~\ref{u-sec:pairs} and~\ref{u-sec:triples16} for $w=8$, valid for every width), and, since $P$ is the whole event order of the history, for $117\le m\le120$ also $a_2\le3{,}038$, $3{,}057$, $3{,}076$, $3{,}084$ (Lemma~\ref{u-lem:complete} for $m=117,118$, Lemma~\ref{u-lem:rooted} for $m=119,120$) and $a_3\le28{,}911$, $29{,}036$, $29{,}114$, $28{,}994$ (Lemma~\ref{u-lem:triples21}, which improves Lemma~\ref{u-lem:windows}); $a_8=0$ if the width is below eight, and, if the width is eight and $z\le55$, $a_8\le\operatorname{cut}(\min(55,\lfloor(m-8)/2\rfloor))$ by Proposition~\ref{w8-prop:cut} and~\eqref{w8-eq:marks}. The program \code{eightcuts/combine.py} evaluates the least of these bounds for every $m\le120$ (output \code{results/eightcuts\_combine.out}). The largest value is at $m=119$, with the third inequality of Proposition~\ref{w8-prop:retained}, $a_2\le3{,}076$, $a_3\le29{,}114$ and $\operatorname{cut}(55)=1{,}753$:
\[
 1+119+3{,}076+29{,}114+\Bigl\lfloor\frac{127{,}102{,}368\cdot29{,}114+244{,}971{,}557\cdot1{,}753}{10^7}\Bigr\rfloor=32{,}310+412{,}989=445{,}299 ;
\]
at $m=117$, $118$ and $120$ the bounds are $441{,}643$, $444{,}209$ and $443{,}663$, and below $117$ events they are at most $443{,}968$. Every number in this paragraph is recomputed in exact integer arithmetic by \code{eightcuts/combine.py} from the certificates, the caps and the function $\operatorname{cut}$; version~1.6 of this paper had $450{,}681$, without the third inequality of Proposition~\ref{w8-prop:retained} and Lemma~\ref{u-lem:triples21}. If $z=56$, Theorem~\ref{thm:covered} gives $J(P)\le203{,}329$. With Proposition~\ref{prop:cost} this proves the bound at sixteen couples in Theorem~\ref{thm:sixteen}.

\begin{proof}[Proof of Theorem~\ref{thm:widtheight}]
Let the history have width eight and $m$ events. For $m\le64$, $z\le28$ by~\eqref{w8-eq:marks}, and the largest value of the bound above is at $m=64$, with the third inequality of Proposition~\ref{w8-prop:retained}, $U_{64}=1{,}357$, $V_{64}=12{,}275$ and $\operatorname{cut}(28)=869$:
\[
 1+64+1{,}357+12{,}275+\Bigl\lfloor\frac{127{,}102{,}368\cdot12{,}275+244{,}971{,}557\cdot869}{10^7}\Bigr\rfloor=13{,}697+177{,}306=191{,}003,
\]
which is less than $195{,}472$. At $m=65$, with $U_{65}=1{,}389$ and $V_{65}=12{,}602$, all eight bounds are at least $195{,}472$ only if $a_8\ge868$. Since $\operatorname{cut}(27)=838<868$ and $\operatorname{cut}$ is nondecreasing, the gate order then has at least $28$ gates, and by~\eqref{w8-eq:marks} at least $8+2\cdot28=64$ events are marks of full cuts. The proof uses Propositions~\ref{w8-prop:charges} and~\ref{w8-prop:retained} with \code{eightcuts/verify\_density.cpp}, \code{verify\_general.cpp}, \code{verify\_exact.cpp} and \code{verify\_phi.cpp}, Lemmas~\ref{w8-lem:small} and~\ref{w8-lem:rows} with \code{eightcuts/gates.py}, the caps of \code{sixteen/bounds} and the arithmetic of \code{eightcuts/bound.py} and \code{eightcuts/combine.py}; all other steps are proved by hand.
\end{proof}

\section{Antichains of an event order}\label{app:expansion}
This appendix proves Theorem~\ref{thm:expansion} and the signed inequality used for the third inequality of Proposition~\ref{w8-prop:retained}. Throughout, a history is a genuine history of exchanges on $n$ men, its \emph{chronological order} is the event order of Section~\ref{sec:history} (the transitive closure of precedence along the lines of the men), and $v_k$ is the number of antichains with $k$ events (written $a_k$ in Section~\ref{sec:sixteen}). For an antichain $A$ let $X$ be the ideal generated by $A$.

\textbf{Two counts at an antichain:}
Write $H_A$ for the order on all events incomparable with every member of $A$. For $x\in A$ take the inclusive past of $x$ in $H_{A\setminus\{x\}}$. It comprises $x$ and the strict predecessors of $x$ not lying below another member of $A$. Its support size is the number of men involved in these events. Define
\[
k=|A|,\qquad a=\#\{\text{minimal swaps in }H_A\},\qquad
 u=\#\{x\in A:\text{its support size above equals two}\}.
\]
Here a minimal swap is a minimal element that is a swap. An inclusive past with support size two consists of one swap, since a second exchange on just two men would repeat a partnership. Thus $u$ counts swaps with no private strict predecessor.

Put $Y=X\setminus A$ and let $B$ be the minimal elements of the complement of $Y$. Then $A\subseteq B$. Holding $Y$ fixed, the choices of $A$ giving this $Y$ are precisely the subsets of $B$ lying above every maximal element of $Y$, in the sense that each such maximal element lies below at least one selected event. Indeed $Y\cup A$ is an ideal for each subset, and it has exactly these selected events as maxima if and only if the covering condition holds.

The minimal events of $H_A$ are exactly $B\setminus A$. An event of $B\setminus A$ is incomparable with $A$ and has its strict past in $Y$. Conversely a minimal event of $H_A$ has every strict predecessor below some member of $A$, since a predecessor above a member of $A$ would create a comparison. Also, a selected swap $x$ can be removed from $A$ while retaining coverage exactly when it contributes to $u$. In fact any private strict predecessor extends to a maximal element of $Y$ covered only by $x$.

\textbf{The family of omission sets:}

Within this group of ideals fix also the subset of nonswaps in $B$ that are selected. Let $L$ be its size plus the number of swaps in $B$. The remaining decision is which swaps to omit. For every maximal element $r$ of $Y$ still requiring coverage, forbid the omission of the entire set of swaps in $B$ above $r$. An empty forbidden set makes the group infeasible. Singleton forbidden sets mean the corresponding swaps must be selected. Remove these compulsory swaps from the variables and discard all constraints they satisfy. Keep only distinct inclusion-minimal forbidden sets.

These sets are the edges of a hypergraph on $f\le L$ variables. Each edge has at least two vertices, and \emph{each vertex lies in at most two edges}. Indeed a maximal event $r$ of $Y$ below a member of $B$ is an immediate predecessor of it. Every cover in the chronological order must come from consecutive occurrences on some man's line. A swap has only two lines and hence at most two immediate predecessors.

Let $S$ range over the independent sets of this hypergraph, meaning the subsets containing no edge. The three counts in the entire group are given exactly by
\[
k=L-|S|,\quad a=|S|,\quad
 u=|\{i\notin S:S\cup\{i\}\text{ is independent}\}|.
\]
In particular $k+a$ is fixed, even though $k$ varies. No choice of independent set is lost in passing back to an ideal. For example, two selected swaps can each have private support two while their simultaneous removal would leave a common predecessor uncovered. The forbidden sets retain precisely this distinction.

\textbf{A nonnegative integer expansion at every population size:}

Let $n$ be arbitrary, $r=\lfloor n/2\rfloor$ and $d=3r-n$. For this result allow \emph{any partial order extending the chronological order}, for instance the rotation order of a profile. Let $v_k$ count its antichains of size $k$. Define $P=1+3x$ and
\[
\begin{aligned}
 Q_j&=1\quad(j\le0),\qquad Q_1=1+x,\quad Q_2=1+2x,\quad Q_3=P,\\
 Q_4&=1+4x+2x^2,\qquad Q_5=1+5x+5x^2,\qquad
 Q_j=P Q_{j-3}\quad(j\ge6).
\end{aligned}
\]

We prove Theorem~\ref{thm:expansion}. Uniqueness and integrality follow at once by reading ascending powers of $x$, since $Q_j(0)=1$. We prove nonnegativity.

\textbf{Polynomial identities used in the proof:}

For integer $a$ write $\mathcal C_a$ for finite sums of $x^iQ_{a-3i}$ with nonnegative coefficients and $i\ge0$. Shifting a member of $\mathcal C_b$ by the factor $x^h$ puts it in $\mathcal C_{b+3h}$. For $a\le0$ the class consists of all polynomials with nonnegative coefficients.

First, $\mathcal C_{a+1}\subseteq\mathcal C_a$. It suffices to prove $Q_{a+1}\in\mathcal C_a$ by induction on $a$. For $0\le a\le2$ the difference $Q_{a+1}-Q_a$ is $x$. The remaining differences are
\[
\begin{aligned}
 Q_{3k+1}-Q_{3k}&=(x+2x^2)P^{k-1} &&(k\ge1),\\
 Q_{3k+2}-Q_{3k+1}&=x P^k &&(k\ge1),\\
 Q_{3k}-Q_{3k-1}&=xP^{k-1}+x^2 P^{k-2} &&(k\ge2).
\end{aligned}
\]
For a term $x^iP^j$ on the right, $a-3i\le3j\le a$. Since $P^j=Q_{3j}$, the already proved inclusions up to index $a$ give $P^j\in\mathcal C_{a-3i}$. This proves the claim including its shifts.

Next $P\mathcal C_a\subseteq\mathcal C_{a+3}$. Indeed $P Q_j=Q_{j+3}$ for $j\ge3$, and at $j=1,2$ the difference is $x^2$. For $j\le0$ use nesting. Finally
\[
\mathcal C_a\mathcal C_b\subseteq\mathcal C_{a+b}.
\]
It suffices by shifting to treat $Q_i Q_j$. For a nonpositive index use nesting. Remove factors $P$ by the recurrence until both indices are in $1,\ldots,5$. The upper triangle below gives $Q_i Q_j-Q_{i+j}$ in order of the two indices.
\[
\begin{array}{c|ccccc}
 &1&2&3&4&5\\\hline
1&x^2&2x^2&x^2&x^2+2x^3&x^2+5x^3\\
2&&2x^2&x^2&x^2+4x^3&x^2+4x^3\\
3&&&0&0&0\\
4&&&&x^3+4x^4&3x^3+10x^4\\
5&&&&&2x^3+7x^4
\end{array}
\]
Each entry belongs to $\mathcal C_{i+j}$. After removing the lowest power of $x$ the required index is at most zero except at $(2,5)$ and $(5,5)$, where it is one and the remaining polynomial is a nonnegative combination of $Q_1$ and $x$.

For a graph $G$ of maximum degree two on $f$ vertices its independence polynomial $I_G(x)=\sum_{S\ {\rm independent}} x^{|S|}$ lies in $\mathcal C_f$. By multiplication it suffices to take one component. For a cycle of length $j$ write $D_j$ for its polynomial, extending by $D_0=2,D_1=1,D_2=1+2x$. The cycle recurrence $D_j=D_{j-1}+xD_{j-2}$ follows by taking the trace of the $j$th power of the matrix with rows $(1,x),(1,0)$, which counts cyclic binary strings with no adjacent ones. It gives
\[
D_j=P D_{j-3}+x^3D_{j-6}\qquad (j\ge6)
\]
by applying the two-term recurrence three times or the characteristic equation of the cubed matrix. The initial cycles $D_3,D_4,D_5$ are $Q_3,Q_4,Q_5$. Induction works since $j-6\ge j-9$ and the terms involving $D_0,D_1,D_2$ need only nonpositive indices. For clarity, at $j=7$ the second summand needs only $D_1\in\mathcal C_{-2}$, which is immediate. Paths on one and two vertices have polynomials $Q_1,Q_2$. On a path of length $j$ in vertices, $j\ge3$, closing the path gives the cycle. The additional independent sets of the path contain both endpoints and contribute $x^2$ times the path polynomial on $\max(0,j-4)$ vertices. The empty path has polynomial one. This proves the graph claim by induction and nesting.

\textbf{Accounting for additional precedences:}

Use the same grouping, now in the stronger order. The coverage rule uses only the ideal property. For each remaining forbidden set $E$, mark at most two distinct vertices in $E$. A vertex may be marked in at most two edges, but may occur unmarked without restriction. The deficit of $E$ is two minus its number of marks. We show there is a marking whose total deficit is at most
\[
p=n-3L+f.
\]

Take all $L$ events selected in the group before omissions. For each compulsory swap choose a maximal event of $Y$ witnessing its singleton constraint. For each remaining forbidden edge choose a maximal event of $Y$ witnessing that edge. The witnesses are distinct, hence disjoint in participants. A witness that touches a selected event on a man's line must be below it. A witness cannot itself be a swap on the identical two men as a selected swap. There can be no intervening use on either line by maximality in $Y$ and minimality outside $Y$, so this would repeat a partnership.

Consequently a singleton witness uses at least one man outside the $L$ selected events. For each remaining witness mark up to two distinct swaps it touches on men's lines, taking as many as possible. It cannot touch a selected nonswap or compulsory swap, since that would already cover it. If it touches no variable swap it needs at least two outside men. If it touches just one it needs at least one outside man, by the identical-swap exclusion. Each variable swap can receive at most two marks by disjointness of the witnesses. The $f$ variable swaps use $2f$ men. Each of the other $L-f$ selected events accounts for at least three, including its outside witness man if compulsory. This leaves at most $p$ men for the deficits, as claimed.

\emph{Marked hypergraph lemma.} Let $H$ have $f$ vertices, edges of size at least two and a marking as above, with any nonnegative integer $p$ bounding total deficit. Then $I_H\in\mathcal C_{f-p}$, where an independent set contains no entire edge.

Remove duplicate and redundant edges. Induct first on the number of vertices, then on the sum of edge sizes. Suppose a branch requires $A$ selected and $B$ absent in the independent set. Discard edges meeting $B$ and remove $A$ from the others. An empty edge makes the branch impossible. Singleton edges force a set $C$ of further absent vertices. Discard those vertices and all edges meeting them. The branch contributes $x^{|A|}I_{H'}$ with $f'=f-|A|-|B|-|C|$ remaining vertices. By shifting and nesting it suffices to have a remaining deficit budget $p'$ satisfying
\[
f'-p'\ge f-p-3|A|.
\]

If $|E|\ge3$, choose a vertex $z$ unmarked in this edge. First impose the shorter forbidden set $E\setminus\{z\}$, retaining the marks. Induction applies. The additional independent sets have $A=E\setminus\{z\}$ selected and $B=\{z\}$ absent. Each mark lost on removing $A$ costs one unit, at most $2|A|$ in all. The discarded edge $E$ saves two units, counting its original deficit and its marks on $A$. Every singleton now has deficit at least one and is discarded with its forced absent vertex. Thus $p'=p+2|A|-2-|C|$ suffices and the required inequality has one unit to spare.

Only graphs remain. If a vertex has degree $h\ge3$, at least $h-2$ units of deficit lie on its incident edges. Branch on its absence or presence. Either way remove those edges and use $p'=p-(h-2)$. In the first case remove just the vertex. In the second case include it and force its $h$ neighbors absent. The required inequality has slack $h-3$ and zero respectively. A graph of maximum degree two was treated above, since $\mathcal C_f\subseteq\mathcal C_{f-p}$.

Each group of ideals therefore contributes
\[
x^{r-L} I_H(x)\in\mathcal C_{f-p+3(r-L)}
                           =\mathcal C_{3r-n}.
\]
Summing gives the assertion. Terms starting above degree $r$ cannot appear by nonnegativity. This proves Theorem~\ref{thm:expansion}.

\textbf{Sixteen men:} At $n=16$ we have $r=8$, $d=8$, $Q_8=PQ_5=1+8x+20x^2+15x^3$, and the first terms of the expansion are
\[
v_8(1+8x+20x^2+15x^3)+g_1 x(1+5x+5x^2)+g_2 x^2(1+2x)+g_3 x^3 .
\]
Comparing the coefficients of $x$, $x^2$ and $x^3$ gives $g_1=v_7-8v_8$, $g_2=v_6-5v_7+20v_8$ and $g_3=v_5-2v_6+5v_7-15v_8$, and $g_1,g_2,g_3\ge0$ are the three inequalities of Theorem~\ref{thm:expansion}. The Irving--Leather history has $(g_0,\ldots,g_8)=(1{,}713,0,8{,}736,22{,}953,50{,}646,17{,}592,2{,}580,120,1)$, so the first inequality is an equality there (program \code{eightcuts/basis.py}, which also checks the products $Q_iQ_j$, the nesting and the cycle polynomials through $120$ vertices, and all simple graphs on at most six vertices).

\textbf{A signed inequality:}

Return here to the chronological order, where the original degree-two condition holds.

Use a table $\phi(k,a,u)$, set to zero at $k<3$, and constant in $u$ at $k=3$. For each $0\le f\le L\le8$ and each hypergraph above, require the sum of $\phi$ over its independent sets to be nonpositive. Since every ideal belongs to exactly one of the groups just described, summing gives
\[
\sum_A \phi(k,a,u)\le0 .
\]
The bound $L\le8$ follows from the disjointness of $B$. At any other population size the same assertion uses the corresponding half-population bound.

The program \code{eightcuts/fibers.py} verifies the required sums in integers for the table $\phi$ of the file \code{eightcuts/fees21.txt}. Generate edges in nondecreasing size, without containing any earlier edge. Partition the vertices into classes according to membership in earlier edges. Within each class the vertices are interchangeable. The search takes the first $j$ eligible vertices for all choices of $j$, omitting vertices already of degree two. Each appended edge refines these classes. Relabeling within classes proves completeness inductively. For a fixed hypergraph the checker enumerates subsets, marks supersets of all edges, and collects the histogram of $a,u$ over unmarked subsets. Only equal histograms are merged. The numbers of distinct histograms for $f=0,\ldots,8$ are
\[
1,\ 1,\ 2,\ 5,\ 13,\ 36,\ 112,\ 354,\ 1214 .
\]

\subsection{Separation by full layers and covering blocks}\label{app:separation}
This subsection proves Theorem~\ref{thm:separation}. The history $LCR$ is a genuine history on sixteen men, a \emph{full layer} is a block of consecutive disjoint events whose cycles cover all men, and a \emph{covering block} is a block of consecutive events in which every man changes partner at least once. We first treat full layers.

\textbf{Counting visits on reached lines:}

Suppose $e$ in $L$ and $f$ in $R$ are incomparable. Use $m$ designated layers between them. Let $R_i$ consist of the men at the events reachable from $e$ in layer $i$, including all men at each such event, and let $r_i=|R_i|$. The sets increase weakly, since reach persists along a line. The analogous sizes $s_i$ are recorded from $f$ in reverse time. For $1\le i\le m$,
\[
i+2\le r_i,\qquad r_i+s_{m+1-i}\le16 .
\]
For the first inequality follow a woman involved in $e$. She has distinct holders before and after $e$ and after each of the first $i$ layers, all on reached lines by layer $i$. For the second inequality an overlap gives a path through a common event.

A stronger necessary inequality, valid also for any population size, is
\[
|e|+\sum_{j=1}^i r_j +\sum_{j=i+1}^m \max(0,2r_i-r_j)
                            \le r_i(r_i-1).
\]
To prove it, take the prefix through layer $i$. Move its events reachable from $e$, including $e$, to the end while preserving their relative order. This is possible because they form an upward closed set. All these events involve only men in $R_i$ by persistence, so the same $r_i$ women remain on those lines during this last segment. Moving incomparable events past each other preserves every visit on a line. The partner square has $r_i^2$ cells. Its starting matching uses $r_i$ cells. The event $e$ and the reached events of the first $i$ layers use at least the next $|e|+\sum_{j\le i}r_j$ cells. Extra reached events in that prefix increase this charge by their full arity.

After layer $i$, every one of those women stays on reached lines. At the end of layer $j>i$ at most $r_j-r_i$ of them can be outside $R_i$. Every one still inside has changed in layer $j$, which gives the last sum. All these cells are distinct by no return. This proves the inequality and the same proof applies backwards.

\textbf{Finite test and the swap obstruction:}

Use $|e|,|f|\ge2$. Enumerate weakly increasing integer vectors with $i+2\le r_i\le16-(m+3-i)$, imposing the square inequality for each prefix as it grows. Later terms in the last sum are nonnegative. Pair survivors with reversed survivors, checking the coordinate sums against 16. At ten layers no single vector survives. At nine, 745 single vectors survive and just one ordered pair survives, both vectors equal to
\[
(4,4,6,8,8,8,10,12,12).
\]
The inequalities at positions one and three are tight with $|e|=2$. Thus $e$ is a swap and there is no extra reached event through layer three. Even in a general history it suffices for the first three designated layers to be swaps, or for the last three to be swaps by reversal.

Indeed label $e=(0,1)$. The first reached pairs must be $(0,2),(1,3)$, up to names. The second ones must be $(0,1),(2,3)$ because repeating pairs is forbidden and $(0,3),(1,2)$ returns partners. Men 0 and 1 have now used all four partners. In layer three they must swap with the two new men. This leaves 2 and 3 repeating their immediately preceding swap, a contradiction.

\textbf{Witnesses to sharpness:}

Here is an explicit nine-layer example. Use labels 0 through 15. Each tuple sends its holders' partners forward cyclically. Let $W_t$ for $t=0,\ldots,10$ be the following partial layers.
\[
\begin{array}{rl}
0&(1,0)\\
1&(2,0,3,1)\\
2&(1,0)(3,2)\\
3&(4,0,2,5,1,3)\\
4&(1,0)(6,2,7,3)(5,4)\\
5&(2,0,3,1)(6,4,7,5)\\
6&(1,0)(3,2)(5,4)(7,6)\\
7&(8,0,2,4,6,9,1,3,5,7)\\
8&(1,0)(10,2,5,6,11,3,4,7)(9,8)\\
9&(2,0,3,1)(5,4)(7,6)(10,8,11,9)\\
10&\varnothing
\end{array}
\]
At time $t$ use $W_t$ together with the inverse cycles of $W_{10-t}$ relabeled by $i\mapsto15-i$. Start from the identity matching. Times 0 and 10 are single incomparable swaps. The nine intervening layers cover all lines. The four counts for $LCR,LC,CR,C$ are $2628,2542,2542,2457$.

For swaps alone take $(0,1)$, the following eight rows of pairs, and $(12,13)$. For compactness use hexadecimal digits for 0 through 15. Each two-digit entry is a swap.
\[
\begin{array}{cccccccc}
02&13&CD&E9&F8&A4&B5&76\\
01&23&C5&D4&EA&FB&87&96\\
04&15&26&37&CD&EB&FA&89\\
01&23&45&67&CE&DF&8A&9B\\
02&13&46&57&CD&EF&89&AB\\
01&27&36&45&C8&D9&EA&FB\\
08&19&26&37&4A&5B&CD&EF\\
01&25&34&69&78&AB&CE&DF
\end{array}
\]
The counts are $39416,38728,38728,38041$. In each witness the correction is exactly one, the antichain containing both endpoint swaps.

The program \code{separation/check20.py} verifies the vectors, partners, reach and counts. It uses Python integer arithmetic and branches on whether the last event belongs to an antichain, removing its entire past when it is chosen.

\textbf{A bounded correction at nine layers, including arbitrary cycles:}

There is more information in the unique surviving pair. Let $P_X(y)$ be the antichain polynomial of the chronological order on $X$. For just nine full layers, with arbitrary intervening events, put
\[
D(y)=P_{LCR}(y)-P_{LC}(y)-P_{CR}(y)+P_C(y).
\]
Then coefficientwise
\[
0\le D(y)\le 8y^2(1+y)^2 .
\]
The uniqueness of the incomparable pair proved below then gives the bound $y^2(1+y)^2$ of Theorem~\ref{thm:separation}.

To see this, fix an incomparable pair $e,f$ as above. By tightness at position three, $e$ is a maximal event in $L$, and dually $f$ is minimal in $R$. Each of the nine layers is partitioned by the forward and backward reach sets since their sizes add to sixteen. Thus an event $g$ incomparable with both must be outside these layers.

Consider first events after $e$ and before $f$. In the gap after layer $i$ and before $i+1$, the men of $g$ are disjoint from $R_i$ and from the backward set at $i+1$. Thus they must lie in $R_{i+1}\setminus R_i$. Here we use $R_0$ equal to the participants of $e$ and $R_{10}$ equal to the complement of the participants of $f$. The gap has at most two available men. If an event is possible it is a swap, and two such events in the same gap cannot be in the same antichain.

There cannot be an event incomparable to both earlier than the third designated layer, including an event before $e$. Indeed take the prefix through layer three and consider the upward closed set generated by $e$ and $g$. Every participant of $g$ reaches layer three and all its descendants there avoid the backward set because $g$ does not precede $f$. Thus this enlarged set uses only $R_3$. Moving it last adds at least the arity of $g$ to the charge on the same six-line square, contradicting tightness. Reversing time excludes everything after layer seven. The remaining positive gaps are exactly those after layers three and six.

It follows also that the incomparable pairs between the ends form a matching. Two choices of $e$ for one $f$ would be distinct maximal elements in $L$ and hence incomparable with each other, which was just excluded. The reverse applies as well. There are at most eight such pairs since the left endpoints are incomparable swaps on sixteen men.

For each pair the only possible extra members of a mixed antichain are in the two indicated gaps. In fact each gap has at most one event incomparable to both. If two used the same two men, every event on either line between them would also be incomparable to both by transitivity, hence confined to those same two men. Consecutive swaps on those men are forbidden. This proves the claimed polynomial bound by counting the mixed antichains. In the consecutive case there are no gaps inside $C$.

The per-pair bound is sharp. Insert $(6,7)$ after layer three and $(8,9)$ after layer six in the nine-layer witness above. Both extra swaps are incomparable to both ends and to one another. The program \code{separation/check20.py} checks all visits and recomputes the correction polynomial exactly.

\textbf{Covering blocks, reach at a boundary:}

Suppose $e\in L$ and $f\in R$ are incomparable. First take $m$ covering blocks, absorbing all other events of $C$ into adjacent blocks. Just after block $i$ let $A_i$ be the set of men reached from $e$, meaning that some event on their line so far is $e$ or a successor of $e$. Define $W_i$ for the women and $r_i=|A_i|$. Both sets grow by inclusion and are paired with one another since any event following a reached event on any participant's line is itself reached. In reverse time start from $f$ and let $s_j$ be the corresponding size after $j$ reversed blocks. For $1\le i<m$,
\[
i+2\le r_i,\qquad r_i+s_{m-i}\le16 .
\]
For the first inequality follow one woman in $e$ through the blocks, counting her different holders. For the second, a shared line gives a path from $e$ to $f$.

The square inequality above holds in this setting too. Through any block $h\le m$,
\[
|e|+\sum_{j=1}^i r_j+\sum_{j=i+1}^{h}(2r_i-r_j)_+
                                      \le r_i(r_i-1),\qquad 1\le i\le h .
\]
Move the reached events of the prefix through block $i$ to its end, preserving their order. They form a filter and use only $A_i$ and $W_i$. Their initial matching accounts for $r_i$ cells of that square. In block $j\le i$ every man reached by the end takes part in a reached event of that block. This is immediate for a newcomer and follows from coverage for a previously reached man. Each later block $j$ changes the partner of every woman of $W_i$. At least $(2r_i-r_j)_+$ of them end on $A_i$, giving new cells. This proves the claim. Equality forces every reached man in each of the first $i$ blocks to have participated in exactly one reached event in that block. It also excludes reached events strictly after $e$ in $L$.

With eleven blocks take $h=10$. With ten blocks take $h=9$. These are precisely the vector constraints for ten and nine layers of the finite test above. In the first case no vector survives. In the second case the two vectors in their respective directions must both be
\[
(4,4,6,8,8,8,10,12,12).
\]
At each of the nine cuts the two reach sets therefore partition the men, and likewise the women. The bounds through $h=9$ at $i=1,2,3$ are equalities with $|e|=2$. At $i=6$ they use 54 of the 56 available cells beyond the matching. Now include the tenth block. Since the two men of $f$ cannot be reached by the end of $C$, $r_{10}\le14$. The last term costs at least two more cells. Thus $r_{10}=14$ and equality at $i=6$ is necessary. The octet $A_6\times W_6$ exhausts all 64 cells. The corresponding backward octet at the cut after block four does too.

In the nine-full-layer setting use $A_i,W_i$ immediately after the designated layer $i$. They consist precisely of the men and women of the reached events of that layer. The finite test above gives the same nine-entry vector and tightness through layer three. In both settings the reached events inside each of the first six designated blocks or layers form a partition of $A_i$ into cycles, and the corresponding women are $W_i$. These events are the last uses of their men in that block or layer. Through stage three there are no extra reached events, including any intervening exchanges and any events after $e$ in $L$.

\textbf{The first three stages:}

The two men of $e$ have met all four women of $W_1=W_2$ by the second stage, since they change in $e$ and in both stages on those four lines. The two women of $e$ have likewise met all four men of $A_1=A_2$. These statements include the matching just before $e$. The two original women must now be held by the two men who joined at stage one, since each originally met both original men in the swap $e$.

At stage three the original men therefore receive the two newly entering women. The two original women must move from their present holders to the two newly entering men. In the directed cycles of this stage, each new man hands his incoming partner to an original man, and each man who joined at stage one hands his partner to a new man. The original men must hand their partners to the men who joined at stage one. Every cycle thus uses two men in $A_1$ for every one outside $A_1$. This already excludes swaps. The reverse argument applies at the opposite end.

\textbf{Uniqueness in both settings:}

First, the incomparable pairs between the ends form a matching. Each left endpoint is maximal in $L$ and each right endpoint minimal in $R$ by tightness. If a second left endpoint were incomparable to the same $f$, enlarge the reached filter in the prefix through stage three by also taking all events reached from this second endpoint. All lines of the enlarged filter are in $A_3$, since the added events cannot reach $f$ and the two directions partition the lines there. In the full-layer case the partition is at the events of that layer. Moving the enlarged filter last adds at least the new endpoint to the same tight six-by-six count. This is impossible. Reverse for the other end.

Suppose now there are two different incomparable pairs $(e,f)$ and $(e',f')$. Use primes for the second pair's sets. If $A_i$ and $A'_i$ overlap at a stage $i\le6$, the intersection is closed under that stage's reached cycles. Indeed the last event on a shared line belongs to both sets of reached events, so its entire cycle is shared. The corresponding intersection of women is paired with this intersection at entry to these cycles and at their exit. This uses only the last uses within the block, even when earlier unreached events occur in it.

The first two stages on $A_1=A_2$ are connected together. Otherwise they would repeat the same two swaps. Thus $A_1,A'_1$ are disjoint or equal. Equality is impossible. Every path from $e'$ to $f$ must start through the first reached stage of $e'$, by maximality and tightness. With equal sets all those events are reached from $e$, contradicting incomparability of $e$ and $f$. Yet $e'<f$ by the matching property. The first quartets are therefore disjoint. The two-to-one proportions at stage three now imply $A_3$ and $A'_3$ disjoint, since any shared cycle would need more than half its men in each of the disjoint first quartets.

Set $A=A_4=A_5=A_6$, and likewise $A'$ for the second pair. Each added only two men to its six-line set, so $|A\cap A'|\le4$. A nonempty intersection is closed in three successive reached stages and must have size at least four, by no return. In this argument intervening exchanges touching the intersection remain in it because reach persists and neither set grows. The same reasoning applies to the paired women.

If the intersection has size four, it contains exactly two men of $A_3$ and two of $A'_3$. Its women include exactly two of $W_3$ and two of $W'_3$ by the same argument. The complementary quartet in $A$ uses four old men and four old women from stage three. During stages four through six each quartet exhausts its four-by-four square, counting its entry matching. Indeed the four lines each change in three stages on precisely these four partners, leaving no room for intervening changes on them. Thus the complementary quartet contributes twelve new visits inside $A_3\times W_3$. The intersection contributes at least two more there, as at most two of its four old-to-old cells can be entry assignments. But tightness at stage three allows exactly $4+4+4=12$ such new visits through stage six. This rules out the intersection.

It remains that $A$ and $A'$ partition the sixteen men after stage six. At that point each of the two men and two women of $e$ has already met every partner in the first octet, counting the initial matching, $e$ and six reached stages. The two men now hold two women different from the two in $e$. During stage seven, including any preceding gap, each of these four original participants must change. At the first change each must get a partner of the opposite octet. Hence the entire event is reached from both $e$ and $e'$. Both the two women originally in $e$ and the two women held by its men at stage six consequently lie in $W_7\cap W'_7$. Yet this intersection contains only two women from $W_6$, since $W'_7$ added only two women to its complementary octet. This is a contradiction. There is at most one incomparable pair.

\textbf{Counting the correction:}

With ten covering blocks, any event incomparable to both $e$ and $f$ through block six could be added to the tight reached filter as in the matching argument. Reversal excludes such events from block five onwards and in $R$. The incomparable pair alone is therefore the only possible mixed antichain. With nine full layers, the bounded correction above gives the factor $(1+y)^2$ per incomparable pair, with no factor needed for consecutive layers; its two examples attain both bounds now that uniqueness has been proved.

For sharpness without simultaneity, the program \code{separation/check.py} gives two explicit words on labels 0 through 15. Each cycle moves partners forward in the listed order. Within each block the cycles run in order. The first and last blocks are single swaps. The program tests all visits, coverage, chronological comparabilities and antichain polynomials. For ten covering blocks of even cycles it gives $J(LCR),J(LC),J(CR),J(C)$ equal to $4068,3838,3838,3609$. For nine covering blocks of swaps it gives $41649,40204,40204,38760$. Both corrections equal one.

\section{Width five and few swaps at sixteen couples}\label{app:widthfive}
In this appendix a history is a genuine history on sixteen men with event order $P$ and $m$ events, and $J$ is the number of its ideals, counted by their antichains of maximal events. Incomparable events have disjoint sets of people, and an order-convex set of events is itself a history: the omitted past can be commuted before it and the omitted future after it. By no return a history on $j$ men has at most $\binom j2$ events (cost at most $j(j-1)$).

\subsection{Proof of Theorem~\ref{thm:widthfive}}
\begin{proof}[Proof of Theorem~\ref{thm:widthfive}]
\emph{Gaps.} By Dilworth's theorem partition the events into five chains, some possibly empty. A \emph{gap} is a set of three consecutive elements of one chain, of which only the two outer ones are marked as its endpoints. Two gaps are \emph{compatible} if each endpoint of one is incomparable with each endpoint of the other. Let $b_j$ be the number of sets of $j$ pairwise compatible gaps, $b_0=1$. The interval between the endpoints of a gap is order-convex and uses at least four men, since three events on three men would be swaps and after two swaps on different pairs the third returns a partner; the intervals of compatible gaps are elementwise incomparable, so $b_j=0$ for $j>4$.

\emph{Transversals.} For each subset of the chains choose one parity of ranks on each chosen chain. Over all these choices every antichain occurs exactly once as a transversal of the chosen chains using only events of the chosen parities. Fix the choice. The family $L$ of these transversals, as tuples, is closed under coordinatewise maximum and minimum: if a coordinate of the maximum were below another coordinate in $P$, the tuple providing the second coordinate would not be an antichain; the minimum follows by reversal. If $L\ne\varnothing$, consider for consecutive allowed ranks on a chain the predicate ``the coordinate is at or above the upper rank''; each predicate corresponds to a gap. Discard constant predicates, identify predicates that agree on $L$, and order the classes by implication. A tuple is determined by its set of true predicates, which is an ideal of this order; minimum and maximum give intersection and union, the empty ideal is the intersection of all, and a principal ideal is the intersection of all ideals containing its generator, so all ideals occur. Count these ideals by antichains of classes and, for such an antichain, choose a gap representing each class, sharing one unit of count equally among all choices. Incomparable classes give compatible gaps (if a lower endpoint of one gap were below the upper endpoint of another, the truth of the latter predicate would force the former, as the tuple is an antichain; the other comparisons reduce to this or its reverse), and a set of gaps in a fixed parity choice determines its classes, so it receives at most one unit. A gap fixes the parity of its chain, and a chain without a gap can be absent or have either parity, so
\[
 J\le\sum_{j=0}^43^{5-j}b_j .
\]

\emph{Charges of large sets.} For fixed representative gaps let $T$ be the set of events incomparable with all their endpoints; it is order-convex, incomparable with the whole intervals of the gaps, and meets each remaining chain in a contiguous segment. If a choice of further chains and parities receives more than one half of a unit, then $T$ contains an antichain on exactly these chains with these parities: above one half every represented class has a single predicate, the ideals generated by the strict predecessors of the represented classes together with any subset of these classes are all realized, the further coordinates stay fixed, and each representative coordinate can be made at most its lower or at least its upper endpoint, so every further coordinate is incomparable with both endpoints of every representative. For four gaps $T$ is empty, and the set receives at most $1+2/2=2$ units. For three gaps, $T$ uses at most four men and two chains remain; let $n_i$ be the number of parities present on chain $i$ in $T$, $e$ the number of pairs of parities realized by incomparable pairs in $T$ and $d$ the number of gaps in $T$. The triple receives at most $1+\frac12(2+n_1+2+n_2+4+e)=5+\frac12(n_1+n_2+e)$ units. Each set of four gaps contains four triples, so adding $2d/4$ to each triple covers the sets of four. The check on four men below gives $n_1+n_2+e+d\le8$ and $d\le3$, hence
\[
 J\le243+81b_1+27b_2+9b_3 .
\]

\emph{Counting compatible gaps.} Fix $j-1$ gaps, $j\in\{2,3\}$; in their region $T$ count a further gap by the number $s\ge4$ of men in the principal ideal of its upper endpoint. In a set of $j$ compatible gaps, the $j$ ideals obtained by taking each gap in turn as the further one have pairwise disjoint sets of men: an event of the ideal of the first gap is incomparable with the upper endpoint of the second, so it is below no event of the ideal of the second, and conversely. For $j=2$ the region uses at most twelve men, for $j=3$ at most eight men and three chains, and the checks below give
\[
 \sum_{\text{gaps}}(14-s)\le332,\qquad \sum_{\text{gaps}}(7-s)_+\le18 .
\]
By double counting with the disjointness, $12b_2\le332b_1$ and $5b_3\le18b_2$; also $4b_4\le3b_3$ by the check on four men. If every chain has at least two events, $b_1=m-10\le110$, so $b_2\le3{,}043$, $b_3\le10{,}954$ and $J\le189{,}900$; with $m\le119$ these become $109$, $3{,}015$, $10{,}854$ and $188{,}163$. If some chain has at most one event, it has no gap and at most two effective choices; the preliminary bound with coefficients $2\cdot3^{4-j}$ and $b_1\le118$ gives at most $153{,}410$.

\emph{Four men} (\code{widthfive/four.py}). The program lists every history on four men (each cycle rotated to start at its least man; it keeps the current matching, the partners already seen and the past of each event on each chain) and at every node checks every partition into two chains (the width is at most two). Its $1{,}859$ words and $18{,}781$ ordered colorings give the maxima $5$ for the size of a chain, $3$ for $d$ and $8$ for $n_1+n_2+e+d$. A chain of six events would use all the capacity of four men and be a one-color word, so the bound $5$ holds for every chain.

\emph{Eight men} (\code{widthfive/score8.cpp}). The program restricts to the ideal of the events whose support (the set of men of the principal ideal) has at most six men and lists them by nondecreasing support size (the \emph{stage}), padding with inactive men; all predecessors of a listed event are listed. The support of a cycle is the union of the current supports of its men; a new pair must be unseen; there are at most twenty such events, since each man changes at most five times. New men are labeled in order of first appearance, each cycle starts at its least man, and a cycle is rejected if it could commute to the left, through disjoint cycles of the same stage, past a larger minimum; the lexicographically least word over relabelings and linear extensions within stages satisfies both rules. For pruning, an optimistic score credits every event that ends a chain of length at least three with $7-s$; above $18$ a recursion tests every coloring with three chains, counting exactly the gaps, and aborts on a violation. For each later stage threshold $p$, at most $8(p-1)$ changes of men are possible through that stage; subtracting the changes made and halving bounds the future events, and a stronger rule caps, for every man, the possible future partners through stage $p$ (unseen, and with supports whose union with his has at most $p$ men). The search visits $23{,}785{,}544$ nodes and finds no violation of the bound $18$.

\emph{Twelve men} (\code{widthfive/score12.py}). Here we use the meeting-time inequality of Abdul-Hadi (2026e) (Lemma~\ref{g-lem:meeting}): give every initial couple a label, let the support of an event be the set of labels of its principal ideal, and for a person at its $i$-th change let $s_i$ be the support size of the event, $s_0=1$; supports are nested and $s_i\ge i+1$. For a new pair formed at an event of support size $s$, if $u,v$ are the first changes at which the two people acquired the other's initial label, then $u+v\le s$. The nonnegative variables count, pooled over both sides: $I_{i,s}$, people at change $i$ with $s_i=s$, and $P_{i,s,t}$, consecutive changes with $s_i=s$, $s_{i+1}=t$ ($1\le i\le11$, $i+1\le s\le t\le12$; at most $24$ first changes, outflow at most the count, inflow equal to it beyond the first change); $Y_{i,u,s}$, the split of $I_{i,s}$ by the acquisition index $u\le i$ of the new partner, and $R_{u,v,s}$, new couples with indices $u\le v$, $u+v\le s$, with equal multiplicities of each index in $R$ and $Y$; for each $u$ and $u+1\le r\le12$, the sum of $Y_{i,u,s}$ over $s\le r$ is at most the sum of $s_u-s_{u-1}$ over people reaching change $u$ with $s_u\le r$ (a newly acquired label yields at most one meeting, and acquisition precedes meeting); $C_s$, events of support size $s$, and $G_s$, those ending gaps, with $4C_s\le\sum_iI_{i,s}$, $G_s\le C_s$, $G_2=G_3=0$, and, for $4\le r\le12$ with $a_4=5$ and $a_r=\binom r2$ otherwise, $a_r\sum_{s\le r}G_s\le(a_r-2)\sum_{s\le r}C_s$, because the events of a chain with $s\le r$ form a prefix of at most $a_r$ events (the four-man check at $r=4$). The program checks that the $284$ nonzero entries of \code{dual12.txt} give a feasible dual solution in exact fractions with value $3660/11<333$ for the objective $\sum_s(14-s)G_s$; since the score is an integer, it is at most $332$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:fewswaps}}
\begin{proof}[Proof of Theorem~\ref{thm:fewswaps}]
Let $S$ be the number of swaps and $T$ the number of other events (\emph{long} events). The cost gives $2S+3T\le240$. Let $a_{pq}$ be the number of antichains of $p$ swaps and $q$ long events; $a_{pq}=0$ if $2p+3q>16$, and $J=\sum a_{pq}$.

\emph{Three restrictions on pairs.} First, $a_{20}\le\binom S2-(2S-16)_+$: the $4S$ incidences of swaps with people give at least $4S-32$ repeated incidences, two swaps share at most two people (the first swap uses all four pairs between its two men and two women, so a third common person would force a repeated pair), and summing over persons the pairs of incident swaps gives the bound. Second, $2a_{20}+a_{11}\le S(184-T)/2$. Fix a swap $e$; its two men and two women are the \emph{seeds}. Place the events incomparable with $e$ as one interval beside $e$, between its strict past and strict future; if it has $u$ swaps and $v$ long events, it uses at least $14+2u+3v$ distinct pairs between people other than seeds, the fourteen entering pairs included. Reading outwards from this central region in both directions (with inverse exchanges on the earlier side), each long event creates at least one further such pair, with at most one exception in each direction. Indeed, all four seed pairs were used at $e$; if a long event produced only pairs between a seed and a non-seed, each of its positions after the exchange would contain exactly one seed, hence as many seeds as positions, and the same would hold before the exchange unless an intact seed couple is used; without such a couple the seed men and the non-seed men holding seed women would be permuted separately, which is impossible for a single cycle of length at least three as each class has at most two members; and using one of two intact seed couples involves only two seeds, too few. So such an event leaves no intact seed couple. The pairs counted in the two directions are distinct by no return, so $14+2u+3v+(T-v)-2\le14^2$, that is $u+v\le(184-T)/2$; sum over the swaps.

Third, a weighted inequality. Let $H$ be the number of pairs that never occur, $b_e$ the number of men of the event $e$, $D=\sum_e(b_e-3)_+$, $h=240-2S-3T=H+D$, $c_e=\min(1,3/b_e)$, $d=(2S+3T)/16$, $G(u)=6u^2-(u^3-u)/3$, $\bar G(u)=82u/3$ for $u\le9$ and $\bar G=G$ above (a concave majorant, tangent at $9$), and
\[
 X=\min_{z\in\{0,h\}}\Bigl[(14-h+z)S+(39-2(h-z))T-3(h-z)-15\tbinom z2\Bigr].
\]
Then $a_{20}+\frac32a_{11}+\frac94a_{02}\le16d^2+2\bar G(d)-X_+/8$. For a person let $u_v$ be the sum of $c_e$ over its events (average $d$ on each side); for a pair that occurs, let $L_v,R_v$ be the sums of these weights strictly before its formation and strictly after its dissolution. Fix an event $e$ and a woman $v$, and let $z_v$ be the weight of her events incomparable with $e$. For a man $i$ of $e$ put $A_i=u_v$ if $i,v$ never meet, $A_i=L_v$ if $e$ precedes their formation, $A_i=R_v$ if it follows their dissolution, and $A_i=0$ otherwise; then $z_v\le A_i$. Summing $b_ec_ez_v$ over $e$ and $v$ gives eight times the weighted count of antichains of two events. Replacing $b_ez_v$ by $\sum_iA_i$ gives one product $u_iu_v$ for each pair that never occurs and $L_iL_v+R_iR_v$ for each pair that occurs. With $xy=\frac12(x^2+y^2-(x-y)^2)$ and Cauchy's inequality this is at most the half-sum of squares less $(u_i-u_v)^2/4$; for a person with $l$ events and partial sums $s_j$ of their weights the sum of squares is $(15-l)u^2+\sum(L^2+R^2)=14u^2-2\sum_{j<l}s_j(u-s_j)\le14u^2-(u^3-u)/3$, by comparison with $\int_0^u2t(u-t)\,dt$ (the correction is $\sum c_j^3/3\le u/3$). With $\sum_{i,v}(u_i-u_v)^2=16\sum_v(u_v-d)^2$ over all $32$ people, the total is at most $128d^2+16\bar G(d)$. The saving $X$: for $v$ outside $e$ let $\delta_v=\sum_{f\ni v}(1-c_f)$ and $k$ the number of men of $e$ never meeting $v$; for any two men of $e$ the sum of $A_i-z_v$ is at least $1-\delta_v-\binom k2$, and for any three at least $3-2\delta_v-\binom k2$ (the $A_i$ are nested prefix or suffix lengths of event weights, the met lengths at distinct positions, each event used at most twice; in a mixed case the last past separation precedes the first future formation, with $e$ strictly between). Averaging over triples of men of a long event (multiplying by $c_e=3/b_e$) and summing over women outside the event, the unit terms give $14S+39T-3D$, the weight deficits cost at most $(S+2T)D$ and the pairs that never occur at most $15\binom H2$; the result is concave in $H$ for fixed $h$, which gives $X$ at the endpoints, and it is nonnegative. Dividing by eight gives the inequality.

\emph{Extensions.} For an antichain $B$ of type $(p,q)$ the events incomparable with all its members form an order-convex region on at most $g=16-2p-3q$ men. For an event $e$ of the region let $j$ be the number of men of its principal ideal in the region, and let $U_{pqj}$ and $V_{pqj}$ count the pairs $(B,e)$ with $e$ a swap or a long event ($2\le j\le g$, respectively $3\le j\le g$). Then $\sum_jU_{p-1,q,j}=p\,a_{pq}$, $\sum_jV_{p,q-1,j}=q\,a_{pq}$ and $\sum_jj(U_{p-1,q,j}+V_{p,q-1,j})\le16a_{pq}$, since removing different members of an antichain gives principal ideals with disjoint men. At a fixed type, $\sum_jU_j\le(13-p)a_{pq}$, $\sum_jV_j\le(80-q)a_{pq}$, $\sum_{j\le z}(2U_j+3V_j)\le g(z-1)a_{pq}$ for $2\le z\le g$ (each man has at most $z-1$ changes in the selected ideal), $2U_2+U_3+V_3\le g\,a_{pq}$ (on three men at most two events; a minimal swap with successors on three men uses one further man per successor, and these groups are disjoint), and $\sum_{j\le5}(6-j)(U_j+V_j)\le36a_{pq}$ for $g=10$, which the program \code{swaps/local\_score.cpp} checks by listing the ideals of events with supports of at most five men on ten men in order of support size, with the same normalization and pruning as above ($25{,}501{,}176$ visits, largest score $36$).

\emph{Exact verification.} The program \code{swaps/check.py} builds the three pair restrictions and the extension constraints with $a_{00}=1$, $a_{10}\le S$, $a_{01}\le T$, multiplies $133$ of the $279$ rows by the integers of \code{multipliers.json} (nonnegative on inequalities), and checks that the left side has coefficients at least $999{,}999{,}945$ on every $a_{pq}$ and at least $-11$ on every extension count; as an antichain has at most $120$ extensions, the left side is at least $999{,}998{,}625\,J$. The right side divided by this number is largest over $0\le S\le13$, $0\le T\le\lfloor(240-2S)/3\rfloor$ at $(S,T)=(13,67)$, where it is $129{,}314{,}890{,}305{,}748{,}111/682{,}665{,}728{,}000<189{,}427$. All arithmetic is exact; the multipliers were found by linear programming, and only the exact check is used.
\end{proof}

\section{Proofs for changes of many lists}\label{app:toplists}
This appendix proves Theorems~\ref{thm:topbudget} and~\ref{thm:top8}, Lemmas~\ref{lem:split} and~\ref{lem:latin} and Corollary~\ref{cor:cellcounts}, and Theorem~\ref{thm:firstrigidity} of Section~\ref{sec:manylists}. Throughout, $n=2^k$, both sides are labeled $0,\ldots,n-1$, and changes are made in the XOR profile: man $i$ ranks the women by increasing $i\oplus j$, and woman $j$ ranks the men by decreasing $i\oplus j$.

\subsection{Interchanging the first two entries}\label{sec:topbudget}

\begin{proof}[Proof of Theorem~\ref{thm:topbudget}]
\emph{Which matchings survive.} An interchange on the list of man $i$ changes only his comparison of the women $i$ and $i\oplus1$ (ranks $0$ and $1$); an interchange on the list of woman $j$ changes only her comparison of the men of ranks $n-1$ and $n-2$ for her. A pair that blocks a matching in the XOR profile and does not block it after the changes must therefore have rank $0$ (the pair $(i,i)$ after a change by man $i$) or rank $n-1$ (after a change by a woman). Neither can block in the XOR profile: the woman $i$ ranks the man $i$ last, and a man ranks the woman of rank $n-1$ last; since $n\ge4$, these last places are not touched by any change. Hence every stable matching after the changes is stable in the XOR profile. Conversely a matching that is stable in the XOR profile becomes unstable only through a pair whose comparison changed. If man $i$ has an interchanged list, the new blocking pair can only be $(i,i\oplus1)$, and it blocks exactly when $i$ holds the woman $i$ (his rank $0$) and the woman $i\oplus1$ prefers $i$ to her partner. When $i$ holds rank $0$, the first swap of the XOR history, which exchanges the partners of $i$ and $i\oplus1$, is not in the corresponding ideal, so $i\oplus1$ also holds his rank $0$, the woman $i\oplus1$; she ranks him last and prefers $i$. So the matchings removed by a change of man $i$ are exactly those in which the adjacent pair $\{i,i\oplus1\}$ omits its first swap, and this set does not depend on which members of the pair change their lists. By reversal of time (Lemma~\ref{lem:bridge} and the symmetry $\delta_{n-2-t}=\delta_t$), a change by a woman removes exactly the matchings in which a certain swap of the last round is taken: the women $2i$ and $2i+1$ both hold their first choices exactly when the last swap of the men holding them at the end is in the ideal. In particular the pairs of rank $0$ (respectively $n-1$) of an affected pair become missing.

\emph{One side.} For a set $S$ of adjacent pairs on the men's side let $N_n(S)$ be the number of ideals of the XOR history that contain the first swap of every pair of $S$. Let $n=2m$ and consider the bridge round. If the ideal contains a bridge swap, it contains the last leading event of both of its men, hence by backward closure (proof of Lemma~\ref{lem:bridge}) the first event of every man of both halves; there are $I_n-I_m^2$ such ideals. Otherwise the two leading halves are independent and the trailing halves are empty. Hence
\begin{equation}\label{eq:topsplit}
 N_n(S)=I_n-I_m^2+N_m(S_0)N_m(S_1),\qquad N_2(\varnothing)=2,\quad N_2(\{\text{pair}\})=1,
\end{equation}
where $S_0,S_1$ are the restrictions of $S$ to the two halves, relabeled inside each half. The same recursion holds on the women's side by reversal.

\emph{Both sides.} A matching removed by a change of a man omits a first swap, so its ideal contains no bridge swap; a matching removed by a change of a woman contains a swap of the last round, so its ideal contains every bridge swap. These two sets are disjoint. With $S$ and $S'$ the sets of affected pairs on the two sides, the number of stable matchings is therefore exactly
\begin{equation}\label{eq:topexact}
 N_n(S)+N_n(S')-I_n .
\end{equation}

\emph{Concentration.} By induction $\phi_n$ is positive and strictly decreasing on $[0,n/2]$, since $I_n-I_m^2>0$ and one argument of the product grows with $q$. For $0\le x,y\le n/2$ put $u'=\min(x+y,n/2)$ and $v'=x+y-u'$. We show
\begin{equation}\label{eq:concentrate}
 \phi_n(x)\phi_n(y)\le\phi_n(u')\phi_n(v'),\qquad \phi_n(x)+\phi_n(y)\le\phi_n(u')+\phi_n(v'),
\end{equation}
both strict when $0<x,y<n/2$. For $n=2$ all arguments are $0$ or $1$ and $\{x,y\}=\{u',v'\}$. Let $n=2m\ge4$, $p=m/2$, $C=I_n-I_m^2>0$, and write $\phi_n(x)=C+\beta(x)$ with $\beta(x)=\phi_m(\min(x,p))\phi_m(\max(0,x-p))$. The product $\beta(x)\beta(y)$ has four factors $\phi_m(z)$ with arguments in $[0,p]$ and total $x+y$. Replace two arguments strictly between $0$ and $p$ by their concentrated pair; by the induction hypothesis this does not decrease the product, and it reduces the number of such arguments. At the end at most one argument lies strictly between $0$ and $p$, and a multiset of four numbers in $[0,p]$ with this property is determined by its sum; it is the multiset of $\beta(u')\beta(v')$. So $\beta(x)\beta(y)\le\beta(u')\beta(v')$. Next $v'\le\min(x,y)$ and $\beta$ is decreasing, so
\[
 \beta(v')\bigl(\beta(u')+\beta(v')-\beta(x)-\beta(y)\bigr)
  =\bigl(\beta(v')-\beta(x)\bigr)\bigl(\beta(v')-\beta(y)\bigr)+\beta(u')\beta(v')-\beta(x)\beta(y)\ge0,
\]
and the first product is positive when $0<x,y<m$, because then $v'<\min(x,y)$. Hence $\beta(x)+\beta(y)\le\beta(u')+\beta(v')$, strictly in that case. Adding $C$ to every factor gives both inequalities of~\eqref{eq:concentrate}: the sum directly, and the product because $\phi_n(x)\phi_n(y)=C^2+C(\beta(x)+\beta(y))+\beta(x)\beta(y)$.

\emph{The maxima.} By~\eqref{eq:topsplit}, induction and the product inequality at size $m$, $N_n(S)\le C+\phi_m(|S_0|)\phi_m(|S_1|)\le\phi_n(|S|)$, with equality if and only if $S_0$ and $S_1$ are packed and one of $|S_0|,|S_1|$ is $0$ or $p$, that is, if and only if $S$ is packed. With~\eqref{eq:topexact} this proves (a), and the sum inequality in~\eqref{eq:concentrate} at size $n$ proves (b). For (c), $c$ changed lists lie in at least $\lceil c/2\rceil$ affected pairs, the maximum in (b) is strictly decreasing in $w$, and $\lceil c/2\rceil$ pairs, all with both members changed except one when $c$ is odd, can be placed in a packed arrangement as in (b).
\end{proof}

\subsection{Splitting a market and Latin arrays}\label{sec:split}

\begin{proof}[Proof of Lemma~\ref{lem:split}]
\emph{Crossing men.} Let $M$ be stable, $S$ the set of men matched to a woman of the other class and $T$ the set of women matched to a man of the other class. Let $i\in S$. The woman $\sigma(i)$ is in the class of $i$; if she were matched inside her class, she would prefer $i$, her first choice among the men of her class, and $i$ would prefer her to his partner in the other class, so they would block. The woman $\tau(i)$ is in the other class; if she were matched inside her class, she would prefer $i$ (a man of the other class), and $i$ would prefer her, his first choice in his trailing cell, unless she is his partner. So $\sigma(S)\subseteq T$ and $\tau(S)\subseteq T$, and since $|S|=|T|$, $\sigma(S)=\tau(S)=T$. Hence $\pi(S)=S$, so $S$ is a union of cycles of $\pi$, and in particular a union of the pairs $\{i,\pi(i)\}$ with $i$ in class $0$ (these pairs form a perfect matching between the classes even when $\pi$ has cycles longer than two).

\emph{Global pairs are cell pairs.} In each leading cell match every $i\in S$ of the cell with $\sigma(i)$ and keep the other pairs of $M$ in the cell; this is a perfect matching of the cell, since $\sigma$ maps $S$ onto the women of $T$ in the cell. A pair blocking it in the cell does not contain a newly matched woman, who holds her first choice; if it contains a newly matched man, he holds in $M$ a woman of the other class, worse for him than any woman of the cell, so the pair blocks $M$; otherwise both members keep their partners of $M$ and the pair blocks $M$. In each trailing cell match every man $i\notin S$ of the cell with $\tau(i)$ and keep the pairs of $M$ in the cell; the newly matched men hold their first choices, and a newly matched woman held in $M$ a man of her own class, worse for her than any man of the cell, so again a blocking pair would block $M$. The four matchings are stable in their cells, and every pair of $M$ lies in one of them.

\emph{Cell pairs are global pairs.} Two stable matchings of the two leading cells together form a matching of the whole market that is stable: a man never prefers a woman of the other class to a woman of his own, and pairs inside a cell do not block. Two stable matchings of the trailing cells together form a stable matching: a woman never prefers a man of her own class to one of the other. Every stable pair of a cell occurs in such a combination.

\emph{The reduction.} The woman-optimal matching of a leading cell gives every woman her first choice in the cell, so man $i$ holds $\sigma(i)$ in it; this is his worst stable partner in that cell. The man-optimal matching of a trailing cell gives every man his first choice $\tau(i)$, his best stable partner there. The stable partners of man $i$ are those of his leading cell followed, in his preference order, by those of his trailing cell. The word $W$ of the statement is the word of a genuine history: run the two leading histories, then exchange the current partners along the swaps (each man now holds a woman of the other class), and run the two trailing histories with their initial partners renamed to the women now held, by any bijection inside each trailing cell. No man returns to a woman, since he holds women of his own class before the layer and of the other class after it. (The renamed partners need not be the true partners; only the word and the counting below are used.) Given a stable $M$ with crossing set $S$, select in each cell the ideal that the reduction of the cell assigns to the completed matching above, and the swaps of the layer on the pairs contained in $S$. For $i\in S$ the leading chain is complete (his partner $\sigma(i)$ in the completion has the last index), the swap is selected, and the trailing chain contributes the index of $M(i)$ in the trailing cell; for $i\notin S$ the swap is not selected and the trailing chain is empty, because $\tau(i)$ has index $0$. These choices are initial segments of every chain, and a selected swap has both its men in $S$ with complete leading chains, so the selected events form an ideal of $W$. The number of selected events of every man is the index of $M(i)$ among all his stable partners, so the map is injective, and the sum of the chain lengths is $b(I)-2m$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:latin}]
For a fixed man the ranks of him in the $n$ women's lists are distinct, by the Latin property, so the order in the statement is a strict order. \emph{Sufficiency.} For each $q$ the women's rank-$q$ men form a perfect matching $M_q$. If a woman $j$ prefers a man $i$ to her partner in $M_q$, she ranks $i$ above $q$; $i$ holds a woman who ranks him $q$, so he prefers her to $j$. So $M_q$ is stable, and every pair occurs in some $M_q$. \emph{Necessity.} Take the history of Proposition~\ref{prop:cost} and read it in reverse, from the woman-optimal to the man-optimal matching; now every woman meets the men in order of increasing rank. With all pairs stable, each woman meets all $n$ men, so her current rank increases by exactly one at each of her events. Give every man the value of the rank that his current partner gives him; at the start all values are $0$. Suppose that up to some event every man has taken the values $0,1,\ldots$ in turn. In the event a man of current value $b$ receives a woman who was at rank $a$, and his new value is $a+1$. If $a+1\le b$, he held before a woman who ranks him $a+1$, which by the Latin property is the same woman, and the history would not be genuine; so $b\le a$. The values $b$ of the men of the event are the ranks $a$ of the women they hold, as multisets, so $b=a$ for every man of the event, and every value increases by one. Hence man $i$ holds, in turn, the women ranking him $0,1,\ldots,n-1$; in the reversed history men improve, so he prefers women who rank him worse.
\end{proof}

\subsection{Outer blocks at XOR bridges}

For a word $W$ on a set of men and a set $T$ of men write $f_W(T)$ for the number of ideals of $W$ that contain every event of every man in $T$; thus $f_W(\varnothing)=J(W)$, and $F_m=f_W$ for the XOR history of size $m$. The proof of the bridge formula in Lemma~\ref{lem:bridge} uses only that the bridge round is a perfect matching of swaps between the two halves and that every man has one bridge swap. Hence, for any word $W$ on $2m$ men that consists of words $A,B$ on the two halves, a layer of $m$ swaps matching the halves, and words $C,D$ on the two halves, with the men of both halves labeled by the index of their bridge swap,
\begin{equation}\label{eq:genbridge}
 J(W)=\sum_{T\subseteq[m]}f_A(T)f_B(T)\,\bar f_C([m]\setminus T)\,\bar f_D([m]\setminus T),
\end{equation}
where $\bar f_C(U)$ is the number of filters of $C$ containing every event of every man of $U$, that is, $f$ of the reversed word.

In the XOR history of size $n=2^k\ge16$, call the events of rounds $1,\ldots,7$ on an aligned set of eight men an \emph{initial block}, and the events of rounds $n-7,\ldots,n-1$ on such a set a \emph{final block}; these are the initial and final blocks of the XOR history regarded as a recursive history. The function $\Theta_n$ of Section~\ref{sec:manylists} is applied to sets of aligned sets of eight men.

\begin{lemma}[outer blocks; computer-assisted, \code{split16.cpp}]\label{lem:outer}
Let $n\ge16$. Replace every initial block and every final block of the XOR history by the word of an arbitrary genuine history on the same eight men, and let $S$ and $S'$ be the sets of initial and of final blocks whose replacement has cost below $56$. The resulting word $W$ satisfies
\[
 J(W)\le\Theta_n(S)+\Theta_n(S')-I_n .
\]
In particular $J(W)\le I_n-D_n$ if some replacement has cost below $56$.
\end{lemma}

\begin{proof}
At $n=16$ the word is a split history, and the proof of Theorem~\ref{thm:split16} gives $J(W)\le51{,}824+a_Aa_B+a_Ca_D$, which is the claim. Let $n=2m\ge32$ and apply~\eqref{eq:genbridge} to the XOR bridge. The leading half $A$ contains only initial blocks of $W$, and its two trailing halves are XOR histories of size $m/2\ge8$. If $T\ne\varnothing$ contains a man of one of them, an ideal counted by $f_A(T)$ contains his last event, hence by backward closure inside that trailing half the first event of every man of it, hence every bridge swap of $A$ and everything before them; so $f_A(T)=F_{m/2}(T_0)F_{m/2}(T_1)=F_m(T)$ as in the product rule of Lemma~\ref{lem:bridge}. The same holds for $B$ and, after reversal, for $C$ and $D$. By~\eqref{eq:xbridge}
\[
 J(W)=J(A)J(B)+J(C)J(D)+I_n-2I_m^2 .
\]
The word $A$ is of the same form at size $m$ with only initial blocks replaced, so by induction $J(A)\le\Theta_m(S_0)$, and similarly for $B$, and for $C,D$ after reversal. Since $\Theta_m>0$, this gives the bound. If some replacement has cost below $56$, then, by induction, the corresponding factor is at most $I_m-D_m$ while all factors are at most $I_m$, so $J(W)\le I_n-I_mD_m=I_n-D_n$.
\end{proof}

\subsection{Permuting the first eight entries}\label{sec:top8}

\begin{proof}[Proof of Theorem~\ref{thm:top8} and Corollary~\ref{cor:cellcounts}]
\emph{Splitting.} At the top split take as classes the two halves of the labels (the highest bit). The first eight entries of a man's list are the women of his own eight-cell, which lie in his class, and the first eight entries of a woman's list are men of the other class; since $n/2\ge8$, every man still prefers his own class and every woman the other class. In a leading cell the women's restricted lists are unchanged (their changes concern men of the other class), so their first choices in the cell are those of the XOR profile and distinct; in a trailing cell the men's restricted lists are unchanged and their first choices are distinct. So Lemma~\ref{lem:split} applies, with $\sigma(i)=i\oplus(n/2-1)$, $\tau(i)=i\oplus n/2$ and $\pi(i)=i\oplus(n-1)$, the XOR bridge. After relabeling by the lower bits, a leading cell is the XOR profile of size $n/2$ with the men's changes only, and a trailing cell is the XOR profile of size $n/2$ with the women's changes only. Repeat the split inside each cell, with the next bit, down to size eight; at each step the changes concern the first eight entries, which lie in the preferred half of the cell, so the conditions of Lemma~\ref{lem:split} hold. The resulting index-preserving reduction is the XOR word in which every initial block is replaced by the word of the reduction of the corresponding cell of eight men and eight women in which only men changed lists, every final block by that of a cell in which only women changed lists, and every other block by a linear extension of the XOR block (a cell without changes is the XOR profile of order eight). Its cost is $b(I)-n$.

\emph{Changed cells lose a pair.} In a cell of order eight in which only men changed lists, the women's lists are the XOR lists of order eight, which form a Latin array. By Lemma~\ref{lem:latin} the cell has all $64$ pairs stable only if every man's list is the XOR list; so a changed cell has a missing pair, its history has cost below $56$, and by Lemma~\ref{lem:split} the whole profile has a missing pair. The same holds for cells changed by women.

\emph{Bounds.} By Proposition~\ref{prop:cost} and Lemma~\ref{lem:outer}, the number of stable matchings is at most $\Theta_n(S)+\Theta_n(S')-I_n$, and at most $I_n-D_n$ if a list changed. Interchanging the first two entries of one list attains $I_n-D_n$ (Corollary~\ref{cor:onemax}).

\emph{Attainment in the corollary.} In each changed cell interchange the first two entries of one list. This is the situation of Theorem~\ref{thm:topbudget} with exactly one affected adjacent pair in each changed cell. At order eight, by~\eqref{eq:topsplit}, a cell with one affected pair keeps $268-100+8\cdot10=248$ of its matchings, and the recursion~\eqref{eq:topsplit} above the eight-cells is the recursion of $\Theta_n$. So~\eqref{eq:topexact} gives exactly $\Theta_n(S)+\Theta_n(S')-I_n$.

\emph{Placement.} The concentration argument in the proof of Theorem~\ref{thm:topbudget} uses only that the base values are positive and decrease with the number of affected units and that the additive constant $I_n-I_m^2$ is positive. With eight-cells as units and base values $268>248$ it gives the packing statements. Two changed cells in the same aligned pair of eight-cells on one side lose $268^2-248^2=10{,}320$ at order sixteen, and this loss is multiplied by $I_m$ at every doubling from $m$ to $2m$, as is $D_{16}=20\cdot268$; so the loss is $\tfrac{10{,}320}{5{,}360}D_n=(2-\tfrac{20}{268})D_n$, which is less than the loss $2D_n$ of two cells on different sides. More cells lose more, since the maxima decrease strictly.
\end{proof}

At order sixteen there are two eight-cells on each side, and the maximum depends only on the numbers $c$ and $c'$ of changed cells: it equals $248^c268^{2-c}+248^{c'}268^{2-c'}+51{,}824$.
\begin{center}
\small
\begin{tabular}{@{}lrrr@{}}
\toprule
 & $c'=0$ & $c'=1$ & $c'=2$\\
\midrule
$c=0$ & $195{,}472$ & $190{,}112$ & $185{,}152$\\
$c=1$ & $190{,}112$ & $184{,}752$ & $179{,}792$\\
$c=2$ & $185{,}152$ & $179{,}792$ & $174{,}832$\\
\bottomrule
\end{tabular}
\end{center}
Two changed cells on one side lose $400=20\cdot20$ fewer matchings than one changed cell on each side. At order thirty-two, two changed cells in the same aligned pair on one side leave at most $102{,}293{,}263{,}360$ stable matchings.

\subsection{Rigidity for the first eight entries}\label{sec:firstrigidity}
\emph{The cell computation.} Fix the women's XOR lists at order eight and let the men change their lists. The matching that gives every woman her first choice is stable, so the eight pairs of value $7$ are never missing. Let $P$ be the history of Proposition~\ref{prop:cost} (men's orientation) and $v=J(P)$. By Table~\ref{tab:values}, $v\le224$ at every cost up to $51$, so $v\ge230$ forces between one and four missing pairs (at least one by Lemma~\ref{lem:latin}). With $E_H(R)$ as in Lemma~\ref{lem:weighted16} and the XOR history $X$ on eight men put
\[
 L(P)=\sum_{\varnothing\ne R\subsetneq[8]}E_P(R)E_X(R)E_X([8]\setminus R)^2 ,
\]
the mixed term at sixteen when $P$ is the only changed cell (Lemma~\ref{lem:outer}). For every set of one to four missing pairs ($56$, $1{,}540$, $27{,}720$ and $367{,}290$ sets) the program \code{top\_rigidity.py} reconstructs the history from the women's walks by Lemma~\ref{lem:arrows} with the sides exchanged, counts its ideals, and computes $L(P)$. In every completed case with $v\ge230$ the men visit their remaining partners in XOR order, and these cases are:
\begin{center}
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Men & missing value & sets & $v$ & $L(P)$\\
\midrule
an adjacent pair & 0 & 4 & 248 & 51{,}824\\
one man & 1 & 8 & 238 & 51{,}824\\
one man & 6 & 8 & 238 & 43{,}568\\
an aligned four & 0 & 2 & 238 & 51{,}824\\
an aligned four & 1 & 2 & 238 & 51{,}824\\
an aligned four & 6 & 2 & 238 & 43{,}032\\
one adjacent pair in each half & 0 & 4 & 232 & 51{,}824\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}[Proof of Theorem~\ref{thm:firstrigidity}]
\emph{Maximizers.} In the proof of Theorem~\ref{thm:split16} every squared deficit $a^2-v^2$ enters the endpoint loss with coefficient at least $\frac{31}{67}$ and the mixed excess with coefficient at most $\frac14$, so equality at sixteen in Corollary~\ref{cor:cellcounts} forces $v=248$ in every changed cell; by the exact identity of Lemma~\ref{lem:outer} the same holds at every larger order. A changed leading cell has the women's XOR lists, so by the table its missing pairs are the two pairs of value $0$ of one adjacent pair and the men visit the other partners in XOR order: each changed list only demotes its first entry. A changed trailing cell is treated by exchanging the sides. Conversely, demoting the first entry of man $i$ removes no original blocking pair (the woman $i$ ranks him last) and creates exactly the blocking pair $(i,i\oplus1)$ for the XOR matchings in which the first swap of $\{i,i\oplus1\}$ is omitted, as in the proof of Theorem~\ref{thm:topbudget}; with both members of the pair the lost matchings are the same. So these changes attain the maximum, and there are $8\cdot8-1=63$ choices per adjacent pair and $252$ per cell; one changed cell can be placed in $n/4$ ways.

\emph{The third value.} Two changed cells cost more than $\frac32D_n$ by Corollary~\ref{cor:cellcounts}. With one changed cell, orient it as leading (exchange the sides and complement the labels of one side if necessary). By Lemma~\ref{lem:outer} a loss at order $m\ge16$ is multiplied by $I_m$ at each doubling, so it suffices to work at sixteen, where the count is $268v+268^2+L(P)$. If $v\le229$, then by $2xy\le x^2+y^2$ and Lemma~\ref{lem:weighted16} (with $a_P=248$, the cell having a missing pair),
\[
 L(P)\le51{,}824+\tfrac14(248^2-v^2)<51{,}824+268(238-v),
\]
the last inequality being tightest at $v=229$, with slack $585/4$; so the count is below $187{,}432=I_{16}-\frac32D_{16}$. By the table, equality outside the maximizing family needs one of the three rows with $v=238$ and $L(P)=51{,}824$, and then every ideal of $P$ must be a stable matching of the cell (otherwise the injection of Lemma~\ref{lem:split} would be strict).
\emph{Value $0$ on an aligned four:} only first-entry demotions are possible, at least one in each adjacent pair, since an unchanged pair would keep its two first choices in the matching that takes only the other pair's first swap; conversely these changes give $I_n-\frac32D_n$ by the first-entry argument and Theorem~\ref{thm:topbudget}. \emph{Value $1$ on one man:} the matching of value $0$ is stable, so the missing entry cannot be promoted ahead of value $0$ (it would block that matching, the woman of value $1$ holding her worst partner); so the second entry moves down, and every XOR stable matching avoiding that pair survives. The loss is $\nu_n(1)=\frac32D_n$ (Lemma~\ref{lem:freq}). \emph{Value $1$ on an aligned four:} the first two swaps on the cell exchange $i$ with $i\oplus2$ (values $0$ to $2$) and are forced as independent events by Lemma~\ref{lem:arrows}; in the ideal taking only the swap of $i$, woman $i\oplus1$ still holds value $0$ and would prefer $i$ unless $i$ places his second entry after the third; so all four demote the second entry. Conversely, replace the initial four-wire history on that cell by the two rounds of masks $2,1$: the men pass through values $0,2,3$, every ideal stays stable for the edited lists (a pair of value $1$ cannot block while the man is at value $0$ or $2$; once he is at $3$ or more both first swaps were taken and the woman is at least at $2$), the four-wire word has $7$ ideals, and its boundary counts for nonempty demands are the ordinary ones, so the loss $3$ is multiplied by $I_m$ at each doubling from $m=4$ and equals $\frac32D_n$.

\emph{Counting.} The three types give $2n\cdot6=12n$, $\frac n2\cdot63^2$ and $\frac n2\cdot6^4$ profiles, in total $\frac{5289}2n$; the middle value has $\frac n4\cdot252=63n$.
\end{proof}

The program \code{rigid\_tests.py}, with \code{cell\_tests.py} and \code{blocking.cpp}, counts the stable matchings of all local equality examples of the table at order eight and of examples at order sixteen from the definition of stability; these tests illustrate the statement, and the proof does not use them.

\textbf{Checks:} The program \code{cell\_tests.py} passes complete preference lists to \code{blocking.cpp}, which counts stable matchings and missing pairs from the definition of stability. It checks Theorem~\ref{thm:topbudget} for all patterns of affected pairs at orders four and eight, the attaining examples for all $16$ sets of changed cells at order sixteen, and $60$ further profiles of Theorem~\ref{thm:top8} with random permutations, comparing the missing pairs with the union of the missing pairs of the four cells. These tests illustrate the statements; the proofs do not use them.

\section{Markets of four-person groups}\label{app:groups}
This appendix proves Theorems~\ref{thm:fourblocks} and~\ref{thm:fourexact}. Here $Q$ is a complete strict profile of order $m$, every person of $Q$ is a \emph{group} of four people, and a \emph{cell} $(i,j)$ is the set of the sixteen pairs between the group of the man $i$ and the group of the woman $j$ of $Q$. Stable matchings of $Q$ form a distributive lattice under the order $A\le B$ (men weakly prefer $A$), with the coordinatewise better and worse partner as operations (Gusfield and Irving, 1989).

\subsection{Group patterns}
\begin{lemma}[group patterns; proved by hand]\label{gr-lem:patterns}
Let $\mu$ be a stable matching of the market of groups, and let $p_{ij}$ be the fraction of the men of group $i$ matched to women of group $j$. Then the cells with $p_{ij}>0$ are cells with $p_{ij}=1$ and alternating cycles in which every group of the cycle meets exactly two cells. Taking for the men the better cell of each cycle, and the cells with $p_{ij}=1$, gives a stable matching $A$ of $Q$; taking the worse cells gives a stable matching $B$; $(A,B)\in\mathcal C$, every choice of one of the two cells for each cycle gives a stable matching of $Q$, and $(A,B)$ is determined by $\mu$.
\end{lemma}
\begin{proof}
Every row and column of $(p_{ij})$ sums to one. At a cell $(i,j)$ let $b,\ell$ be the fractions of the men of group $i$ matched to a group better, respectively worse, than $j$, and $b',\ell'$ the same for the women of group $j$. Then $\ell\ell'=0$: a man of $i$ matched below $j$ and a woman of $j$ matched below $i$ would block. Hence $b+p_{ij}+b'\ge1$ whenever $p_{ij}>0$ ($b+p+\ell=1$ and $b'+p+\ell'=1$). Summing $p_{ij}b$ over a row counts each unordered pair of distinct entries of the row once, so $\sum_{ij}p_{ij}b=\frac12(m-\sum_{ij}p_{ij}^2)$, and likewise for $b'$ over the columns. Therefore $\sum_{ij}p_{ij}(b+b'+p_{ij})=m=\sum_{ij}p_{ij}$, so $b+b'+p_{ij}=1$ at every positive cell; then $b'=\ell$ and $b=\ell'$, and $bb'=0$ since $\ell\ell'=0$. So at a positive cell one of its two groups has no better and the other no worse cell. A third positive entry in a row or column would violate this at the middle entry. Hence the support consists of full cells and alternating cycles, on which the better cell for men is the worse one for women. Taking the better cells gives $A$, the worse cells $B$. If $j\succ_iB(i)$ and $i\succ_jA^{-1}(j)$, a man of group $i$ in his worse cell and a woman of group $j$ in her worse cell would block $\mu$; so~\eqref{eq:groupcompat} holds, which also shows that every choice of one cell per cycle is stable in $Q$, since a blocking pair would be such a pair. The cycles and the cells of $\mu$ determine $(A,B)$.
\end{proof}

Conversely, a matching of the market of groups whose cells follow a pair $(A,B)\in\mathcal C$ in this way is stable if and only if it is stable inside every used cell, in the sense below: by~\eqref{eq:groupcompat}, two people in cells of different groups cannot block, and inside a cell of a cycle, people of one side who are matched elsewhere are in their worse cell, those of the other side in their better cell. So the number of stable matchings is the sum over $(A,B)\in\mathcal C$ of the products of the numbers of local assignments, one factor for each full cell and one for each cycle.

\subsection{Rectangular cells}
On a cycle with $a$ groups per side, exactly $k$ men of each group take their $B$ cell, for a common $k\in\{1,2,3\}$, by the row and column sums. In an $A$ cell the $4-k$ women of the cell who stay there are matched with $4-k$ of its four men, and the local matching must be stable between these women and all four men, being unmatched counting as worst: men who go to their $B$ cell prefer any woman of their $A$ cell, and the women who move are in their better cell. In a $B$ cell the short side consists of the $k$ men and the long side of the four women. Call the short subset $T$ the \emph{input} and the set of long-side people matched to it the \emph{output} $f(T)$. The output is unique: if a long-side person is matched in one local stable matching and not in another, the alternating path from that person reaches a long-side person who is unmatched in the first, which contradicts the comparisons forced along the path. Let $h(T)$ be the number of local stable assignments with input $T$. Restricting to $T\times f(T)$ gives a stable matching of the square market on $|T|$ people per side, so $h(T)\le1,2,3$ for $|T|=1,2,3$ (on three couples at most three stable matchings, Section~\ref{u-sec:assembly}). Around the cycle the next input is the complement of the preceding output; a closed sequence of inputs contributes the product of its $2a$ counts, and for fixed $k$ distinct closed sequences have distinct inputs and distinct outputs in every cell, since one set determines the others by going around the cycle.

Fix an oriented cell with short side the women. Let $U$ be the number of distinct outputs of size two with count two, and
\[
 V_a=\sum_{|R|=3}\ \max_{T:\,f(T)=R}h(T)^a\qquad(\max\varnothing=0).
\]
Both women of an input with count two rank the two matched men as their first two (each can receive either of them and would block with a preferred man outside); so distinct outputs of count two have disjoint inputs, and $U\le2$. In an input of size three with count three every woman has at least two partners, since fixing one leaves at most two assignments, so her first two choices are matched. Three outputs of count three are impossible: their inputs share a woman whose first two men would lie in all three outputs, which share only one man. Suppose two outputs $R_1,R_2$ have count three; they share two men $c_1,c_2$, and their inputs share the two women who have $c_1,c_2$ as their first two. If both remaining outputs had count at least two, each remaining input would contain exactly one of these two common women (two of them would both need the common man missing from the output, as both have the two common men as their first two), she would receive the other common man in every assignment, and so the two outside women would receive both outside men across the assignments of each remaining input; then they rank both outside men above $c_1$ and $c_2$, and the outside woman of the input of $R_1$ would not have her first two in $R_1$. Hence for $a\ge2$
\begin{equation}\label{gr-eq:V}
 V_a\le2\cdot3^a+2^a+1,
\end{equation}
which also holds with at most one triple of count three, since $3^a+3\cdot2^a\le2\cdot3^a+2^a+1$.

\begin{lemma}[cycle estimate; proved by hand]\label{gr-lem:cycle}
The number of local assignments on one cycle with $a\ge2$ groups per side, summed over $k=1,2,3$, is at most $C_a$.
\end{lemma}
\begin{proof}
Index the $2a$ cells cyclically by $r$. For $k=1$ and $k=3$ exactly $a$ cells have inputs of size three and the other factors are one; by the inequality of arithmetic and geometric means on the $a$ nontrivial factors raised to the power $a$, and summing over closed sequences with distinct outputs, the two values of $k$ contribute at most $(2a)^{-1}\sum_r2V_a(r)$. For $k=2$ let $b_{sr}$ be the count in cell $r$ of the closed sequence $s$ (at most six sequences) and $u_r=\#\{s:b_{sr}=2\}\le U(r)$. For each $s$, $\prod_rb_{sr}$ is the geometric mean of $(b_{sr}b_{s,r+1})^a$ over the $2a$ adjacencies; bound it by the arithmetic mean and use $2xy=x^2+y^2-(x-y)^2$ and $\sum_sb_{sr}^{2a}\le6+(4^a-1)u_r$. The total over $k$ is at most the average over $r$ of
\[
 2V_a(r)+6+(4^a-1)u_r-\tfrac12\sum_s\bigl(b_{sr}^a-b_{s,r+1}^a\bigr)^2 .
\]
(i) If $u_r\le1$, use~\eqref{gr-eq:V} and drop the last term; the margin below $C_a$ is at least $4^a+6\cdot2^a-4\cdot3^a-3$, which is $1,1,25,241$ for $a=2,3,4,5$ and positive for $a\ge5$ since $(4/3)^5>4$. (ii) If $u_r=2$ and the two outputs of count two are disjoint, their inputs are two pairs of women with disjoint sets of first two men, every triple of women contains women of both pairs, and no triple has count three; so $V_a\le4\cdot2^a$ and the expression equals at most $C_a$. (iii) Otherwise the two outputs are $\{x,y\}$ and $\{x,z\}$; every woman of their inputs prefers $x$ to the fourth man $w$, so no triple without $x$ occurs, only $\{x,y,z\}$ can have count three, and $V_a\le3^a+2\cdot2^a$, an excess of at most $2(3^a-2\cdot2^a)$. The complements $\{z,w\}$ and $\{y,w\}$ of the two outputs intersect, so at most one of them has count two in the next cell, and the last term saves at least $(2^a-1)^2/2$: $4.5$, $24.5$, $112.5$, $480.5$ against excesses $2$, $22$, $98$, $358$ for $a=2,\ldots,5$, and $(2^a-1)^2/2\ge2\cdot3^a$ for $a\ge6$ (at $a=6$, $1984.5\ge1458$, and the ratio increases). The saving in (iii) uses only the adjacency from $r$ to $r+1$, so the savings of different cells are not counted twice.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:fourexact}}
\begin{proof}[Proof of Theorem~\ref{thm:fourexact}]
A full cell is a market on four couples and has at most ten stable matchings, at most eight of which avoid a given pair (below). By Lemma~\ref{gr-lem:patterns} every stable matching determines a unique pair $(A,B)\in\mathcal C$ (the decomposition is unique since $0<k<4$ on every cycle), so the number of stable matchings is at most the sum over $\mathcal C$ of $10^p\prod_eC_{a_e}$ by Lemma~\ref{gr-lem:cycle}, and a family missing a pair in the cell $(i,j)$ loses at least $2/10$ of every term with $A(i)=B(i)=j$; this gives both upper bounds.

\emph{Consecutive partners.} If $(A,B)\in\mathcal C$, no person has a stable partner group strictly between the two partners in $A$ and $B$: a stable matching $Z$ using such a group can be projected into $[A,B]$ as $A\vee(B\wedge Z)$, the intermediate pair survives by the coordinatewise rule, and both its people would prefer it to their worse partner in $[A,B]$, contrary to~\eqref{eq:groupcompat}.

\emph{Labels attaining the sum.} Number the four people of every group $0,1,2,3$. Men use these labels. For a group of women list its stable partner groups from worst to best, at positions $0,1,\ldots$; in the cell at position $t$ a woman uses her own label if $t$ is even and her label $\oplus3$ if $t$ is odd. Inside every cell both sides use XOR preferences on these labels (other cells are arbitrary). In a local XOR cell the output of a set of short men is their own set of labels and that of a set of short women is their set $\oplus3$ (give the short side its first choices and use the uniqueness of outputs), and in either orientation the counts are $1$ for a singleton, $2$ for the pairs $\{0,1\},\{2,3\}$, $1$ for the other pairs, $2$ for a triple and $10$ for the full cell (with men $0,1,2$ the stable assignments are $012$ and $102$, by testing the six permutations; the other cases follow by XOR translation and by exchanging the sides). By consecutiveness the $A$ and $B$ cells of a group in a cycle are adjacent on its list, so a set $T$ of moving men keeps its labels from group to group, and every $T$ closes on every cycle. So a cycle contributes $2\cdot4^a$ from the two special pairs, $8\cdot2^a$ from the singletons and triples and $4$ from the other pairs, which is $C_a$, and full cells contribute ten; all these assignments are stable by the local criterion and~\eqref{eq:groupcompat}. Hence the maximum is $W(Q)$.

\emph{Eight on four couples.} On four men a genuine history has at most six events (no return), and the events incomparable with one event use the two other men, so there is at most one of them; hence at most $1+6+3=10$ ideals, and at most $1+5+2=8$ if a pair is missing (the cost is then at most $11$, so at most five events). For a family avoiding one pair, move that pair to the last place of both lists; every member stays stable, and no stable matching of the new profile contains the pair, since two stable matchings give opposite preferences on their differing pairs. If no stable matching remains, there is nothing to prove.
\end{proof}

\subsection{Comparison with a history of the groups}
Let $P$ be the event order of a history of $Q$ (Proposition~\ref{prop:cost}, applied to $Q$). For an event $e$ let $a_e$ be its number of men and $x_a=1+C_a/10^a$, so that $x_2=1.68$ and $1<x_a\le x_2$. Let $Z_P(\mathbf x)$ be the sum over the antichains $F$ of $P$, the empty one included, of $\prod_{e\in F}x_{a_e}$. A pair $(A,B)\in\mathcal C$ gives the ideal $L$ of $A$ and the set $S$ of events between $A$ and $B$: by consecutiveness every changing man moves exactly once, so these events are the cycles of $A^{-1}B$; every subset of them gives a stable matching, so they are minimal events of $P\setminus L$ and pairwise incomparable. Since $p+\sum_{e\in S}a_e=m$,
\begin{equation}\label{gr-eq:pattern}
 W(Q)\le10^m\sum_L\ \sum_{S\subseteq\min(P\setminus L)}\ \prod_{e\in S}(x_{a_e}-1)=10^mZ_P(\mathbf x),
\end{equation}
since the minimal events outside an ideal correspond bijectively to the antichains. For a pair $v=(i,j)$ of $Q$ that occurs in stable matchings, mark its visit on the chain of the man $i$. A pattern $(L,S)$ uses the cell $v$ in full exactly when $L$ contains the events below the visit and $L\cup S$ none above it; the remaining choices form the same sum over the order $P_{\parallel v}$ of the events incomparable with the visit. So, for every internal orders and every family $\mathcal F$ missing a pair in the cell $v$,
\begin{equation}\label{gr-eq:marked}
 |\mathcal F|\le10^m\Bigl(Z_P(\mathbf x)-\tfrac15Z_{P_{\parallel v}}(\mathbf x)\Bigr).
\end{equation}
This discounts every term of the enlarged sum, all of which are nonnegative; subtracting an upper bound for $W_v$ from an upper bound for $W$ would not be valid. The right side is nondecreasing in each $x_a$, since $Z_P-cZ_{P_{\parallel v}}$ is the sum over the antichains $F$ of $\prod_{e\in F}x_{a_e}$ times $1-c\,[F\subseteq P_{\parallel v}]\ge0$ for $0\le c\le1$; so the weights may be replaced by larger ones, for instance all by $1.68$.

\subsection{Proof of Theorem~\ref{thm:fourblocks}}
\begin{proof}[Proof of Theorem~\ref{thm:fourblocks}]
By the remark before Theorem~\ref{thm:fourblocks} the profiles are the markets of four-person groups over the XOR profile $Q$ of order $m=n/4$. For $m=1$ this is a market on four couples (ten and eight above). Let $m\ge2$. The matchings $i\mapsto i\oplus t$ are stable in $Q$, consecutive values of $t$ differ by disjoint swaps, and the chronological order of these swaps is the XOR history $P_m$ (Section~\ref{sec:xor}); it visits every pair. Let $X_m(x)$ be its antichain polynomial with common weight $x$; all events are swaps, so $Z_{P_m}(\mathbf x)=X_m(1.68)$.

\emph{Exact evaluation.} Each ideal of $P_m$ gives a stable matching of $Q$, and for every pattern $(L,S)$ the matchings at $L$ and $L\cup S$ satisfy~\eqref{eq:groupcompat}: no visit lies strictly between these two cuts on any chain, since $S$ consists of exposed disjoint swaps, and a pair violating~\eqref{eq:groupcompat} would be past at the later cut and future at the earlier one. Refining each round of $P_m$ into single swaps gives a maximal chain. So~\eqref{gr-eq:pattern} is an equality for $Q$. Using ordinary XOR preferences inside every cell attains $W(Q)$: if the women keep their labels, the set of moving men is translated by $\oplus3$ from cell to cell, so on the men's side each cycle has length two and closes, and all counts of the table above are kept. These lists are the XOR profile on $4m$ people per side (the last two bits are the internal labels), so
\[
 10^mX_m(1.68)=I_{4m},
\]
which is the first bound and its attainment.

\emph{A full visit.} Put $R_m(v)=\frac15\,10^m\,Z_{(P_m)_{\parallel v}}(1.68)$; $R_1=2=D_4$. For $m=2s$ the history $P_m$ consists of two independent leading halves, a round of swaps between the halves and two independent trailing halves (Section~\ref{sec:xor}). If $v$ lies in a leading half, count only the patterns in which the middle round and everything after it are empty; in the other leading half every pattern is allowed. If $v$ lies in a trailing half, take the middle round and everything before it full. With $v'$ the corresponding visit in the half,
\[
 R_m(v)\ge10^sX_s(1.68)\,R_s(v')\ge I_{4s}D_{4s}=D_{4m}.
\]
Every pair of $Q$ is stable in $Q$, so~\eqref{gr-eq:marked} gives at most $I_{4m}-D_{4m}$ for every family missing a pair.

\emph{Attainment.} At the last visit of one man, in its local XOR cell, exchange the first two local choices of the women $0$ and $1$. The full cell then has eight stable assignments and misses the pairs $(3,0)$ and $(2,1)$, every input of short men keeps its output and its count, and neither missing pair occurs in them (checked by \code{groups/verify.py}). This cell is never the $A$ cell of a cycle. At the last visit of a man the middle round and everything before it are full: following the visit backwards through its trailing half reaches every input, since the masks $1,3,\ldots,s-1$ span the labels and the trace may take either branch at each swap (the backward closure of Section~\ref{sec:xor}). So the inequality for $R_m$ is an equality at a last visit, recursively, and the loss is exactly $D_{4m}$. For $n=16$ the program \code{groups/direct.py} counts $195{,}472$ and $190{,}112$ stable matchings directly.
\end{proof}

\section{Proofs for recursive histories}\label{app:recursive}

This appendix proves Theorem~\ref{thm:recspectrum}, with the definitions of recursive histories, blocks, initial and final blocks and end-to-end reach given in Section~\ref{sec:manylists}. In this appendix the letters $A,B,C,D$ denote histories, as in Section~\ref{sec:split16}, never the number $D_n$.

\subsection{Boundary counts, trees and reach}

\textbf{Boundary counts:} At a bridge label the men of both halves by the index in $[m]$ of their bridge swap, and \emph{orient} the four parts towards the bridge: $A,B$ forwards and $C,D$ backwards. For an oriented part $X$ and $T\subseteq[m]$ let $f_X(T)$ be the number of ideals of $X$ (of the reversed word for $C,D$) that contain every event of every man of $T$. As in~\eqref{eq:genbridge},
\begin{equation}\label{eq:recbridge}
 J(P)=\sum_{T\subseteq[m]}f_A(T)f_B(T)f_C([m]\setminus T)f_D([m]\setminus T).
\end{equation}
An oriented part $X$ of size $s\ge16$ has two \emph{trailing parts} in its own orientation (its $C$ and $D$ when $X$ is forwards, its $A$ and $B$ when it is backwards); its \emph{terminal blocks} are the blocks reached from $X$ through trailing parts only.

\textbf{Trees:} An \emph{ordinary tree} $H$ on a set $\Lambda$ of $s=2^j$ labels is a family of blocks of labels obtained by splitting $\Lambda$ into two halves, each half again into two halves, and so on down to single labels. Put $r_t=I_t/I_{t/2}^2$ and
\[
 F_H(T)=\prod_{B\in H,\ |B|\ge2,\ B\cap T=\varnothing}r_{|B|}\qquad(T\subseteq\Lambda).
\]
The product telescopes, so $F_H(\varnothing)=I_s$, and $F_H(\Lambda)=1$. For $T\ne\varnothing$ the factor of $\Lambda$ is absent and $F_H(T)=F_{H_1}(T\cap\Lambda_1)F_{H_2}(T\cap\Lambda_2)$, with $H_1,H_2$ the trees on the two halves. A bijection of $\Lambda$ onto $[s]$ mapping the blocks of $H$ to aligned intervals carries $F_H$ to $F_s$, by the product rule of Lemma~\ref{lem:bridge}; so~\eqref{eq:xbridge} gives
\begin{equation}\label{eq:sametree}
 \sum_{T\subseteq\Lambda}F_H(T)^2F_H(\Lambda\setminus T)^2=I_{2s}.
\end{equation}
By~\eqref{eq:recurrence}, $r_{2t}=3-2/r_t^2$, so $r_4=2.5$, $r_8=2.68$, $r_{16}=2.7215\ldots$, and $r_t$ increases to a limit below $3$; $d_t=D_t/I_t$ satisfies $d_{2t}=d_t/r_{2t}$, so $d_8=20/268$ and $d_t$ decreases.

\begin{lemma}[reach; proved by hand]\label{lem:reach}
(a) A block of cost at least $55$ has end-to-end reach.
(b) Let $X$ be an oriented part of size $s\ge16$ whose terminal blocks have end-to-end reach. If $T\ne\varnothing$, every ideal counted by $f_X(T)$ contains all events of $X$ before and in its bridge, and
\[
 f_X(T)=f_{X_1}(T\cap\Lambda_1)\,f_{X_2}(T\cap\Lambda_2),
\]
where $X_1,X_2$ are the trailing parts of $X$ on the halves $\Lambda_1,\Lambda_2$ of its men.
\end{lemma}

\begin{proof}
(a) Cost at least $55$ leaves at most one missing pair, so every man has an event. Suppose no event of $j$ lies below the last event of $i\ne j$. If $i$ ever held the initial partner $w$ of $j$, follow $w$ backwards from that time: each change of her partner is an event containing her old and her new partner, so these events form a chain below an event of $i$ ending at an event of $j$, a contradiction. Similarly $j$ never holds the final partner of $i$. These are two different missing pairs, while cost $55$ leaves at most one. (b) Let $a\in T$ lie in $\Lambda_1$. In $X_1$ the last event of $a$ lies above some event of every man of $\Lambda_1$: for $X_1$ a block this is reach, and for larger $X_1$ it follows by induction from the first statement of (b) applied to $X_1$. Each of these events lies above the bridge swap of its man in $X$, and every bridge swap has a man in $\Lambda_1$; so the ideal contains every bridge swap of $X$, and every earlier event lies below one of them. What remains are ideals of $X_1$ and $X_2$ with the demands on $T\cap\Lambda_1$ and $T\cap\Lambda_2$.
\end{proof}

\subsection{Comparing trees}

\begin{lemma}[alignment; proved by hand]\label{lem:align}
For any two ordinary trees $H$ and $Z$ on the same set $\Lambda$ of $s$ labels,
\[
 \sum_{T\subseteq\Lambda}F_H(T)^2F_Z(\Lambda\setminus T)^2\le I_{2s}.
\]
\end{lemma}

\begin{proof}
Write each factor $r_{|B|}^2$ of $F_H(T)^2$ as $1+(r_{|B|}^2-1)\mathbf1[B\cap T=\varnothing]$, and each factor of $F_Z(\Lambda\setminus T)^2$ as $1+(r_{|B|}^2-1)\mathbf1[B\subseteq T]$. Expanding, the sum becomes a sum over selections of blocks of $H$ and of $Z$ with nonnegative coefficients; a selected block of $H$ \emph{forces} its labels out of $T$, a selected block of $Z$ forces them into $T$, and the term of a selection is its coefficient times $0$ if a label is forced both ways and times $2^{e}$ otherwise, where $e$ is the number of unforced labels. We change $Z$ in $\log_2s$ steps into $H$ without decreasing the sum.

Suppose $H$ and $Z$ have the same blocks of size less than $t$ ($t=2$ at the first step), and call these blocks of size $t/2$ \emph{cells}. Form the bipartite multigraph whose vertices are the blocks of size $t$ of $H$ and of $Z$ and whose edges are the cells, a cell joining the two blocks containing it. It is $2$-regular, so each component is an even cycle, and its edges split into two perfect matchings $M_1,M_2$. Replace $Z$ by the tree $Z'$ obtained by giving each block of size $t$ of $Z$ the two cells of the $H$-block matched to it by $M_1$; the larger blocks of $Z'$ are the corresponding unions, so $Z'$ is again an ordinary tree, and $Z'$ agrees with $H$ on blocks of size at most $t$. Expand only the factors of blocks of size at least $t$. For a cell the factors of its smaller blocks are the same in $H$ and $Z$; summing over the labels inside a cell gives a weight $I_{t/2}^2$ if the cell is forced (either way) and $W_t=I_t$ if it is free, by~\eqref{eq:sametree} at size $t/2$; for $t=2$ these are $1$ and $2$. Call a vertex forced if its block is selected or lies in a selected larger block. In a cycle with no edge between two forced vertices, the forced cells are exactly the edges at forced vertices, $2f$ of them if $f$ vertices are forced. In the new graph each $H$-vertex and its $M_1$-partner share two edges; a conflict occurs only along an edge of $M_1$, which was already an edge, and without conflict there are again $2f$ forced cells. So every term is unchanged or increases from $0$. After the last step $Z=H$ and the sum is $I_{2s}$ by~\eqref{eq:sametree}.
\end{proof}

For four ordinary trees $H_1,\ldots,H_4$ on $\Lambda$ put
\[
 L(H_1,H_2,H_3,H_4)=\sum_{T\subseteq\Lambda}F_{H_1}(T)F_{H_2}(T)F_{H_3}(\Lambda\setminus T)F_{H_4}(\Lambda\setminus T),
\]
and $g_t=\tfrac7{10}D_t$ for $t\ge8$, so that $g_8=14$ and $g_{2t}=I_tg_t$.

\begin{lemma}[four trees; proved by hand]\label{lem:fourtrees}
Let $s\ge4$. Then $L\le I_{2s}$, with equality exactly when the four trees coincide. Every value of $L$ above $I_{2s}-D_{2s}$ is one of $I_{2s}$, $I_{2s}-\tfrac7{10}D_{2s}$, $I_{2s}-\tfrac9{10}D_{2s}$; the value $I_{2s}-g_{2s}$ occurs exactly when the trees agree on all blocks of size at least four and on the pairs of all blocks of size four but one, in which three of them agree.
\end{lemma}

\begin{proof}
\emph{Size four.} A tree on four labels is one of the three pairings. For $T\ne\varnothing,\Lambda$, $F(T)=2$ if $T$ lies in a pair and $1$ otherwise. The sets $\varnothing,\Lambda$ contribute $2\cdot100$, the eight sets of size one or three contribute $32$, and a set of size two that is a pair of the pairing $i$ contributes $2^{c_i}$, where $c_i$ is the number of the four trees equal to $i$. So $L=232+2\sum_i2^{c_i}$, which is $268,254,250,248$ for the multiplicities $(4),(3,1),(2,2),(2,1,1)$. Here $268-254=14=\tfrac7{10}D_8$ and $268-250=18=\tfrac9{10}D_8$.

\emph{Different top splits.} Let $s=2h\ge8$, and suppose a tree among $H_1,H_2$ and a tree among $H_3,H_4$, say $H$ and $Z$, split $\Lambda$ differently; then each half of $H$ meets each half of $Z$. Run the proof of Lemma~\ref{lem:align} for $F_H^2F_Z^2$ up to the alignment of the halves, and look at the four selections consisting of one half of $H$ and one half of $Z$ together with no other block of size at least $h$ (the terms of $\varnothing$ and $\Lambda$, which carry the root factors, do not depend on the trees). They conflict before the last step; after it two of them are compatible, each with term $(r_h^2-1)^2I_{h/2}^8=(I_h^2-I_{h/2}^4)^2$. Since no term decreases, $\sum_TF_H^2F_Z^2\le I_{2s}-2(I_h^2-I_{h/2}^4)^2$. Applying $2xy\le x^2+y^2$ to the products $F_H(T)F_Z(\Lambda\setminus T)$ and those of the other two trees, and Lemma~\ref{lem:align} to the second pair,
\[
 L\le I_{2s}-(I_h^2-I_{h/2}^4)^2 .
\]
With $5/2\le r_h,r_s\le3$, $(I_h^2-I_{h/2}^4)^2/I_s^2=(1-r_h^{-2})^2/r_s^2\ge(21/25)^2/9>20/268\ge d_s$, so the loss exceeds $I_sD_s=D_{2s}$. If the four top splits differ at all, such a pair $H,Z$ exists.

\emph{Equal top splits.} Then for $T\ne\varnothing,\Lambda$ every factor splits over the halves, and correcting the two extreme terms, $L=L_0L_1+2(I_s^2-I_h^4)$, where $L_0,L_1$ are the sums of the restricted trees on the halves. With~\eqref{eq:recurrence}, $I_{2s}-L=I_s^2-L_0L_1$. By induction each $L_i$ is $I_s$, $I_s-\frac7{10}D_s$, $I_s-\frac9{10}D_s$ or at most $I_s-D_s$. If one $L_i$ is at most $I_s-D_s$, the loss is at least $I_sD_s=D_{2s}$. If both are below $I_s$, each is at most $I_s-g_s$ and the loss is at least $2I_sg_s-g_s^2>I_sD_s$, since $g_s=\frac7{10}D_s$ and $g_s/I_s\le14/268$. Otherwise one $L_i$ equals $I_s$, the loss is $I_s(I_s-L_{1-i})$, and the remaining claims follow by induction, since $I_s\cdot\frac7{10}D_s=g_{2s}$ and $I_sD_s=D_{2s}$.
\end{proof}

\subsection{Deficient blocks at every depth}

\textbf{Envelopes:} For a block $H$ in a given orientation let $a_H=268$ if $H$ has cost $56$ and $a_H=248$ otherwise, and put
\[
 \Phi_H(T)=f_H(T)^2\ (T\ne\varnothing),\qquad \Phi_H(\varnothing)=I_8^2-\tfrac12\bigl(a_H^2-J(H)^2\bigr).
\]
By Lemma~\ref{lem:weighted16}, $J(H)\le a_H$, so $\Phi_H(\varnothing)\ge J(H)^2$; and $\Phi_H$ of the full label set is $1$. Lemma~\ref{lem:weighted16} says exactly that
\begin{equation}\label{eq:basecompare}
 \sum_{T\subseteq\Lambda}\Phi_H(T)\Phi_G(\Lambda\setminus T)\le I_{16}
\end{equation}
for any two blocks $H,G$ in any orientations and any identification of their men, since the left side is $2I_8^2-\frac12(a_H^2-J(H)^2+a_G^2-J(G)^2)+Z(H,G)$ (here $E_H(D)=f_H(\Lambda\setminus D)$). For an oriented part $X$ of size $s\ge16$ with trailing parts $X_1,X_2$ put
\begin{equation}\label{eq:envelope}
 \Phi_X(T)=\Phi_{X_1}(T\cap\Lambda_1)\Phi_{X_2}(T\cap\Lambda_2)+(I_s^2-I_{s/2}^4)\mathbf1[T=\varnothing].
\end{equation}
For the XOR tree, $F_s^2$ satisfies the same recursion, by the product rule.

\textbf{The local test:} Let $g$ be a function on the subsets of the eight men of a block (later $g=\Phi_H$). Choose $d$ of the men as \emph{free} and put the other $8-d$ into $T$ (\emph{pinning}); for $U$ a set of free men write $g_d(U)$ for the value at the union of $U$ and the pinned men, and
\[
 \mathcal A(U)=4^{|U|-d/2}g_d(U).
\]
Put $L_0=195{,}472$. The function $g$ \emph{passes the local test} if for every choice of free men:
\begin{enumerate}
\item[(T1)] if $d<8$, $\sum_U\mathcal A(U)^2\le L_0^{d/8}$;
\item[(T2)] for every choice of $k$ of the free men as \emph{row} men, $1\le k\le\min(d,7)$, writing $\mathcal A(x,y)$ with $x$ the part of $U$ in the row men and $y$ the rest,
\[
 \sum_{x,x'}w(x)w(x')\Bigl(\sum_y\mathcal A(x,y)\mathcal A(x',y)\Bigr)^2\le L_0^{d/4},
\]
where $w=1$, except for $k=4$, where $w(x)=2$ if $|x|=1$, $w(x)=\tfrac12$ if $|x|=3$ and $w(x)=1$ otherwise.
\end{enumerate}
In all cases $w(x)w(\bar x)=1$, where $\bar x$ is the complement in the row men.

\begin{lemma}[comparison for arbitrary bridges; proved by hand]\label{lem:tilt}
Let $P$ and $Q$ be oriented parts of the same size $s\ge8$ on the same set $\Lambda$ of men, and let $\Phi_P,\Phi_Q$ be defined by~\eqref{eq:envelope} from any functions on their terminal blocks that satisfy~\eqref{eq:basecompare} pairwise and pass the local test. Then
\[
 \sum_{T\subseteq\Lambda}\Phi_P(T)\Phi_Q(\Lambda\setminus T)\le I_{2s}.
\]
\end{lemma}

\begin{proof}
\emph{Expansion.} Expand~\eqref{eq:envelope} on both sides: at each part of size at least $16$ choose either the product term or the term $c_t\mathbf1[T\cap B=\varnothing]$ with $c_t=I_t^2-I_{t/2}^4\ge0$ (for $P$; for $Q$ the term is $c_t\mathbf1[B\subseteq T]$), and stop below a chosen second term. A selection is a set of disjoint parts of $P$ and of $Q$; its weight is the product of the $c_t$, and its men are \emph{pinned} out of $T$ (by $P$) or into $T$ (by $Q$). If some man is pinned both ways the term vanishes. Otherwise every man that is not pinned (a \emph{free} man) lies in one unselected terminal block of $P$ and in one of $Q$, and the term is the weight times
\[
 \Sigma=\sum_{T}\prod_{H}\Phi_H(T\cap H)\prod_{G}\Phi_G(\bar T\cap G),
\]
over the unselected terminal blocks $H$ of $P$ and $G$ of $Q$, where $T$ runs over the sets containing the men pinned by $Q$ and avoiding those pinned by $P$, and $\bar T=\Lambda\setminus T$. For a terminal block $H$ of $P$ the men of $H$ pinned by $Q$ are in $T$: this is the pinning of the local test. Let $b$ be the number of free men. We show $\Sigma\le L_0^{b/8}$.

\emph{Common blocks.} If a terminal block of $P$ and one of $Q$ have the same eight men, then, since selected parts are unions of terminal blocks, either one of them is pinned completely, and its partner contributes its value at the full set, which is $1$, or both are free and form an isolated pair contributing at most $I_{16}=L_0^{8/8}$ by~\eqref{eq:basecompare}.

\emph{Tilting.} Remove the common blocks. On the remaining free men form the bipartite multigraph whose vertices are the terminal blocks of $P$ and of $Q$ with free men and whose edges are the free men; a vertex of degree $d\le8$ is a block with $d$ free men. Replace each $\Phi_H(T\cap H)$ by $\mathcal A_H(U)=4^{|U|-d/2}\Phi_H(T\cap H)$ with $U=T\cap(\text{free men of }H)$, and each $\Phi_G(\bar T\cap G)$ by $\mathcal A_G(U')=4^{|U'|-d/2}\Phi_G(\bar T\cap G)$ with $U'=\bar T\cap(\text{free men of }G)$. A free man contributes $4^{\pm1/2}$ at its two ends with opposite signs, so $\Sigma$ is unchanged.

\emph{Matching.} A bipartite multigraph of maximum degree at most eight has a matching covering every vertex of degree eight: add vertices and edges, none at a vertex of degree eight, to obtain an eight-regular bipartite multigraph, which has a perfect matching by Hall's theorem, and keep its original edges at vertices of degree eight. For a matched pair $H,G$ sharing $k$ free men ($1\le k\le7$, since common blocks were removed) sum over these men: the contracted array $\mathcal C(y,z)=\sum_x\mathcal A_H(x,y)\mathcal A_G(\bar x,z)$ satisfies
\begin{align*}
 \sum_{y,z}\mathcal C(y,z)^2&=\sum_{x,x'}\Gamma_H(x,x')\Gamma_G(\bar x,\bar x')\\
 &\le\Bigl(\sum w(x)w(x')\Gamma_H(x,x')^2\Bigr)^{1/2}\Bigl(\sum w(\bar x)w(\bar x')\Gamma_G(\bar x,\bar x')^2\Bigr)^{1/2}
 \le L_0^{(d_H+d_G)/8},
\end{align*}
where $\Gamma_H(x,x')=\sum_y\mathcal A_H(x,y)\mathcal A_H(x',y)$, by the Cauchy--Schwarz inequality with the weights $w(x)w(x')$ and $1/(w(x)w(x'))=w(\bar x)w(\bar x')$, and by (T2) for $H$ and for $G$ with the shared men as row men. An unmatched vertex has degree below eight, and (T1) bounds the squared sum of its array by $L_0^{d/8}$.

\emph{Contraction.} Now every free man that was not summed occurs in exactly two of the arrays (contracted or not), and all arrays are nonnegative. Summing over one such man $x$ shared by arrays $\mathcal X(x,\cdot)$ and $\mathcal Y(x,\cdot)$, the Cauchy--Schwarz inequality gives $\sum_x\mathcal X(x,\cdot)\mathcal Y(x,\cdot)\le\tilde{\mathcal X}(\cdot)\tilde{\mathcal Y}(\cdot)$ with $\tilde{\mathcal X}=(\sum_x\mathcal X(x,\cdot)^2)^{1/2}$, which has the same squared sum as $\mathcal X$. Repeating this for all men bounds $\Sigma$ by the product of the square roots of the squared sums of the arrays, at most $\prod_vL_0^{d_v/16}=L_0^{2b'/16}$, where $b'$ is the number of free men outside common blocks. With the common blocks, $\Sigma\le L_0^{b/8}$.

\emph{Summing the selections.} We show by induction on $t=8,16,\ldots,s$: for every set $Y$ of men that is a union of terminal blocks of $P$ and of $Q$, the sum over selections of parts of size at most $t$ inside $Y$ of the weight times $L_0^{(\text{free men of }Y)/8}$ is at most $I_{2t}^{|Y|/t}$. For $t=8$ there is no selection and the value is $L_0^{|Y|/8}=I_{16}^{|Y|/8}$. For $t\ge16$ fix a set $R$ of selected parts of size $t$ inside $Y$ (parts of $P$ and of $Q$, pairwise disjoint); by induction the rest contributes at most $I_t^{2(|Y|-t|R|)/t}$, so the total is at most $I_t^{2|Y|/t}\sum_Rx^{|R|}$ with $x=c_t/I_t^2$. Give each eligible part a variable in $\{0,1\}$ and each man of $Y$ the factor $0$ if both parts containing him are selected and $x^{j/t}$ if $j\in\{0,1\}$ of them are selected; then $\sum_Rx^{|R|}$ is the sum over the variables of the product of these factors. Each variable occurs in the factors of its $t$ men. By H\"older's inequality with $t$ exponents $1/t$, summing out one variable replaces its $t$ factors $\psi$ by $(\sum\psi^t)^{1/t}$, which preserves the $t$-th power sums of the factors; at the end every man contributes at most $(1+2x)^{1/t}$. So $\sum_Rx^{|R|}\le(1+2x)^{|Y|/t}$, and the total is at most $(I_t^2+2c_t)^{|Y|/t}=I_{2t}^{|Y|/t}$ by~\eqref{eq:recurrence}. For $Y=\Lambda$ and $t=s$ this is the claim.
\end{proof}

\begin{lemma}[local test for all blocks; computer-assisted, \code{gram.cpp}]\label{lem:gram}
For every genuine history $H$ on eight men, in either orientation, $\Phi_H$ passes the local test.
\end{lemma}

\begin{proof}
Reversal maps genuine histories to genuine histories, so one orientation suffices. Let $d<8$ and let $R$ be the free men. The union of the filters of $H$ supported in $R$ is a filter; move it to the end and call it $H_R$, a genuine history on $R$. Then $g_d(U)=f_H(\text{pins}\cup U)^2=E_{H_R}(R\setminus U)^2$. The largest numbers of filters supported in $0,1,2,3,4$ men are $1,1,2,3,10$: two men carry at most one event, three men at most two events, which share a man, and on four men an event is incomparable with at most one other event (the events incomparable with it are supported in the two other men), so a history on four men has at most six events and three incomparable pairs and at most $1+6+3$ ideals. Hence, with $N_d=\sum_U\mathcal A(U)^2$, $N_0=1$, $N_1=\tfrac14+4$, $N_2\le1+2+16$, $N_3\le\tfrac{81}{64}+12+12+64$, and, since at most two pairs of men support a maximal swap, $N_4\le\tfrac{10^4}{256}+4\cdot\tfrac{81}{16}+(2\cdot16+4)+4\cdot16+256<415.4$; these are below $L_0^{d/8}$ ($4.58$, $21.0$, $96.4$, $442.1$). For $d\le4$ (T2) follows from $\sum\Gamma(x,x')^2\le N_d^2$, and in the weighted case $k=d=4$ from $\sum_xw(x)\mathcal A(x)^2\le\tfrac{10^4}{256}+2\cdot\tfrac{324}{16}+36+\tfrac12\cdot64+256<442$. For $5\le d\le8$ the program \code{gram.cpp} checks (T1) and (T2) over all histories, using the forward tables of upper bounds built as in \code{split16.cpp} (Section~\ref{sec:split16}), with subdivision of inconclusive records by their last transition and lists of covering vectors; every coordinate of a test enters with a nonnegative coefficient, so upper bounds suffice. It uses the integers $2^{d+1}\mathcal A(U)=2\cdot4^{|U|}g_d(U)$ and $C_d=\lfloor L_0^{d/8}\rfloor=2027,9296,42628,195472$ for $d=5,\ldots,8$, and 128-bit arithmetic for the Gram sums. Its final line is \code{tensor bounds verified}.
\end{proof}

\begin{theorem}[eight-man blocks at every depth; computer-assisted, \code{split16.cpp}, \code{gram.cpp}]\label{thm:blocks}
Let $P$ be a recursive history on $n=2^k\ge8$ men. If $n\ge32$, assume that every block that is neither initial nor final has end-to-end reach. Then $J(P)\le I_n$, and $J(P)\le I_n-D_n$ if some block has cost below $56$. Both bounds are attained.
\end{theorem}

\begin{proof}
For a part $X$ of size $s$ let $\alpha_X=I_s$ if all its blocks have cost $56$ and $\alpha_X=I_s-D_s$ otherwise, and put $x_X=J(X)/I_s$, $\beta_X=\alpha_X/I_s$ and $\epsilon_X=\beta_X^2-x_X^2$. We prove $x_X\le\beta_X$ for all parts, and, for every part $X$ of size $s\ge16$ that occurs oriented as a part at a bridge of size at least $32$, the envelope inequalities
\begin{equation}\label{eq:propagate}
 f_X(T)^2\le\Phi_X(T)\ (T\ne\varnothing),\qquad I_s^2\bigl(1-\tfrac12\epsilon_X\bigr)\le\Phi_X(\varnothing)\le I_s^2 .
\end{equation}
For blocks, $x\le\beta$ is Lemma~\ref{lem:weighted16}, and $\Phi_H(\varnothing)=I_8^2(1-\frac12\epsilon_H)$. The terminal blocks of such a part are neither initial nor final, so they have reach, and Lemma~\ref{lem:reach} gives, for $T\ne\varnothing$, $f_X(T)^2=f_{X_1}(T_1)^2f_{X_2}(T_2)^2\le\Phi_{X_1}(T_1)\Phi_{X_2}(T_2)$, using $J(X_i)^2\le(1-\epsilon_{X_i})I_{s/2}^2\le\Phi_{X_i}(\varnothing)$ for an empty restriction.

\emph{The count.} Let $P$ have size $s=2m\ge16$, parts $A,B,C,D$ oriented towards its bridge, and $r=r_s=I_s/I_m^2$. In~\eqref{eq:recbridge} the terms $T=\varnothing,[m]$ give $J(A)J(B)+J(C)J(D)$. For the others apply $2uv\le u^2+v^2$ to $u=f_A(T)f_C(T^c)$, $v=f_B(T)f_D(T^c)$, then $f^2\le\Phi$, and Lemma~\ref{lem:tilt} (or~\eqref{eq:basecompare} at $s=16$) with Lemma~\ref{lem:gram} to the pairs $A,C$ and $B,D$, subtracting the two extreme terms $\Phi_A(\varnothing)+\Phi_C(\varnothing)\ge I_m^2(2-\frac12\epsilon_A-\frac12\epsilon_C)$. This gives
\[
 rx_P\le r-2+x_Ax_B+x_Cx_D+\tfrac14(\epsilon_A+\epsilon_B+\epsilon_C+\epsilon_D).
\]
For $\beta,\beta'\in[\tfrac{62}{67},1]$ with $\beta'/\beta\ge\frac{62}{67}$ and any $x,x'\ge0$, $(\beta'x-\beta x')^2\ge0$ gives $\beta\beta'-xx'\ge\tfrac12(\tfrac{\beta'}{\beta}(\beta^2-x^2)+\tfrac{\beta}{\beta'}(\beta'^2-x'^2))\ge\frac{31}{67}(\epsilon+\epsilon')$; all $\beta_X$ lie in $[\frac{62}{67},1]$ since $1-d_s\ge248/268$. Also $r-2+\beta_A\beta_B+\beta_C\beta_D\le r\beta_P$: with full cost both sides equal $r$, and otherwise some part is deficient and $r\beta_P=r-d_m$. Hence
\begin{equation}\label{eq:surplus}
 r(\beta_P-x_P)\ge\bigl(\tfrac{31}{67}-\tfrac14\bigr)\textstyle\sum_X\epsilon_X\ge0.21\sum_X\epsilon_X\ge0 .
\end{equation}

\emph{The envelope.} Let $P$ have size $s\ge16$ and let $v$ be the sum of $\epsilon$ over its two trailing parts. By~\eqref{eq:envelope} and $(1-\frac a2)(1-\frac b2)\ge1-\frac{a+b}2$, $\Phi_P(\varnothing)\ge I_s^2-\frac12I_m^4v$, so~\eqref{eq:propagate} follows from $r^2\epsilon_P\ge v$. Put $z=r(\beta_P-x_P)\in[0,r\beta_P]$; then $r^2\epsilon_P=z(2r\beta_P-z)$ is increasing in $z$, and $z\ge0.21v$ by~\eqref{eq:surplus}. With $r\ge2.72$, $\beta_P\ge0.97$ and $v\le2$, $r^2\epsilon_P\ge0.21v(2\cdot2.72\cdot0.97-0.21\cdot2)>v$ if $v>0$. The upper bound $\Phi_P(\varnothing)\le I_s^2$ is clear.

\emph{Attainment.} The XOR history gives $I_n$; deleting its last swap gives $I_n-D_n$ (Proposition~\ref{prop:witness}), and the shortened final block keeps end-to-end reach.
\end{proof}

\textbf{Equality by deletion:} The next theorem describes the histories of the recursive class that attain the two bounds of Theorem~\ref{thm:blocks}.

\begin{theorem}[equality by deletion; computer-assisted, \code{halves/shapes.cpp} with \code{split16.cpp}, and the programs of Theorem~\ref{thm:blocks}]\label{thm:equalitydeletion}
Let $P$ be a recursive history on $n=2^k\ge8$ men; if $n\ge32$, assume that every block that is neither initial nor final has end-to-end reach.
\begin{enumerate}[label=(\alph*)]
\item If $J(P)=I_n$, the event order of $P$ is isomorphic to the event order of the XOR history.
\item If $P$ has deficient cost and $J(P)=I_n-D_n$, then $P$ becomes a history with $I_n$ ideals in the same class by prepending or appending one swap, up to commutations and the choice of the initial partners; its event order is that of the XOR history with one outer swap removed, and exactly two pairs are absent from its chronological realization.
\end{enumerate}
For a profile whose maximal-chain history lies in this class, if the profile has $I_n$ stable matchings, or the history has deficient cost and the profile has $I_n-D_n$ stable matchings, then its stable matchings are all the ideal matchings of that history. At $n=8$ the statement holds for every genuine history.
\end{theorem}
\begin{proof}
\emph{The finite equality check.}
The full calculation is in \code{halves/shapes.cpp} with
\code{halves/split16.cpp} (output \code{results/halves\_shapes.out}). It extends the high-count
enumeration of Theorem~\ref{thm:spectrum8}. The forward bounds of that
calculation at order eight are at most 238 for all costs below 54.
In addition to the search above 248 at cost 56, retain every
backward branch whose bound is at least 248 at cost 54 or 55.
As before, every retained path to the root yields a canonical word of
event supports. Heights are longest chain lengths ending at the event.
The following table gives counts of paths, before testing realizability
for costs 54 and 55. In the full-cost rows count the paths surviving
the no-return test.
\[
\begin{array}{c|c|rr|rr}
 \text{cost}&J&\text{short first}&\text{short last}&
 \text{full, split}&\text{full, unsplit}\\\hline
 54&248&12&24&-&-\\
 55&248&4&48&-&-\\
 56&250&-&-&27&24\\
 56&254&-&-&24&0\\
 56&268&-&-&12&0
\end{array}
\]
In every row there are seven layers. A full layer consists of four
swaps. A short end has three events, with either three swaps at cost
54 or two swaps and a triple at cost 55. All other layers are full.
Except in the unsplit column, both the first three layers and the last
three layers each break into two connected components on four wires.
This means that, within the three layers in question, joining wires
participating in the same event yields two components of size four.
The program checks this in both directions.

These tests are invariant under rerouting inside latest-event blocks.
One can view each personal trajectory as a succession of links from
an event to the next event on that trajectory. Permuting outputs
of a vertex can change which input is followed by which output, but it
does not change the link endpoints. In a three-layer window with at
least one full layer the components are therefore intrinsic, and their
wire sizes are measured by the numbers of participants in a full
layer. No boundary grouping of identities is being assumed.

At cost 55 reverse if necessary to put the short layer last. Its
triple lies in a four-wire component after two full swap rounds.
Those two rounds have different pairings by no return. Relabel them
as $(01)(23)$ and $(02)(13)$. Among the four women present at the
start of this component each man has exactly one unseen woman left.
These missing choices require the permutation $(01)(23)$ applied
to the current assignment. A triple is impossible.

At cost 54 orient the short layer last. In its affected four-wire
component the same calculation allows only the terminal swap from
one pair of $(01)(23)$, and the other pair can be added. To check
that none of the four women was seen earlier by someone in this
component, observe that the first three layers were full on their
own two components. Their two groups of four men saw disjoint sets
of four women, each man seeing the entire set. In a trailing
component each man sees at least three of its four women. If men of
both earlier groups were present there, the trailing set would have
to contain at least three women from each of two disjoint sets.
This is impossible. Hence the male partitions coincide. At least
one member of each trailing component sees all four trailing women,
so the two female sets are exchanged wholesale. This proves that
the added swap is genuine. The same reasoning in the full split rows
gives two leading and two trailing groups of four linked by a bridge.

Each of the four completed four-wire words is an ordinary three-round
XOR word up to labels. The four boundary pairings at the eight-wire
bridge must agree. Indeed, if they differ the count of the completed
word is at most 254 by the four-tree calculation. Its loss on deleting
one terminal swap is 20. To see the latter, selecting that swap forces
the whole internal bridge of four, hence both leading words. On the
affected trailing four, two ideals contain the specified final swap,
and the opposite four permits ten ideals. Thus the completion counts
$248+20=268$ and all pairings agree.

\emph{Propagation of equality.}
Write $a_m=I_m$ at full cost and $a_m=I_m-D_m$ at deficient cost,
evaluated separately for each child. Use $x=J/I_m$, $b=a_m/I_m$,
$\epsilon=b^2-x^2$. The four inward-oriented children have normalized
counts $x_A,x_B,x_C,x_D$. In the proof of Theorem~\ref{thm:blocks}, the mixed contribution to the parent
divided by $I_m^2$ is bounded by
\[
 r_{2m}-2+\tfrac14\sum_{X=A,B,C,D}\epsilon_X,
 \qquad r_{2m}=I_{2m}/I_m^2.
\]
The endpoint products are at most $b_A b_B+b_C b_D$ less
$(31/67)\sum_X\epsilon_X$, and the difference of the coefficients is~\eqref{eq:surplus}. The coefficient difference is positive.
Thus equality with the parent's cap forces every child to attain
its own cap. A deficient parent then has exactly one deficient child,
because two or more strict cap reductions reduce the sum of the
two endpoint products by more than $D_m/I_m$.

For any child $X$ write $f_X(T)$ for the number of ideals requiring all
events incident with the wires of $T$, in its inward orientation.
At equality the mixed bound is attained for both opposite pairings.
Indeed the squared two-function estimates of the lift apply to either
pairing with arbitrary bridge bijections. Their endpoint corrections
are zero when all $\epsilon_X=0$. Equality in the two applications of
the arithmetic--geometric mean inequality therefore gives, for every
proper nonempty $T$ and with $A,B$ evaluated at $T$ and $C,D$ at $T^c$,
\[
                     f_A f_C=f_B f_D,\qquad
                     f_A f_D=f_B f_C.
\]
All factors are positive, so $f_A=f_B$ and $f_C=f_D$.

At full cost the children are optimal. Their inward boundary functions
are those of ordinary balanced binary trees by induction. The equality
condition in the four-tree inequality (Lemma~\ref{lem:fourtrees}) forces the four label trees to
agree. This proves recursively the full alignment claim, including
the boundary assertion at the next scale by the usual factorization
on nonempty demands.

In the deficient case reverse time and exchange the two halves if
needed so that $A$ alone is deficient. The induction hypothesis gives
a completion at one of its ends. A final deletion in the inward direction
would contradict $f_A=f_B$. On a wire $i$ of the deleted swap the
singleton demand is then $3/2$ times the ordinary singleton count.
At the affected four this is $3$ instead of $2$, by requiring the
preceding middle swap. The other middle swap can be left out, or
included with either choice of the remaining final swap. This factor
persists up the trailing branch. The required wire reaches every input
of its trailing half, since the first two rounds of the affected four
already reach all its inputs. Thus the bridge is forced and the
opposite half contributes its unrestricted count at every step.
The optimal child $B$ has the ordinary singleton value at every wire.

The completion must consequently insert an initial swap in $A$.
This leaves every nonempty demand count unchanged. Indeed in the
completed optimal word even one required output forces every initial
swap by full backward reach. Only the empty demand changes, adding
$D_m$. The parent gains exactly $I_mD_m=D_{2m}$ from the corresponding
endpoint product, and hence is optimal. The insertion is at the parent
boundary as well. Choosing initial partners so the new swap ends in
the original initial matching preserves all later personal histories.
The two partner sets in each recursive split are disjoint, so the
completion does not introduce a return.

\emph{Identifying the event order.}
For a fully aligned optimal word remember the events and the
incidence links between successive events, with initial and terminal
half-edges. Forget the routing through individual swaps. This network
determines the event order by transitive closure. We claim that an
isomorphism to the ordinary XOR network can prescribe independently
any tree isomorphisms of the initial and terminal boundary hierarchies.
For one swap this is immediate. At a larger component choose one
common isomorphism at the aligned bridge. For each child use this
choice on its inward boundary and the prescribed outer choice on its
other boundary, by induction. The leading and trailing halves may be
permuted independently because at a bridge event the two incoming
links and the two outgoing links are each unordered. The four maps
therefore glue. Deleting a first or last vertex changes no
comparability between the remaining vertices, proving the event-order
claim.

A profile at equality injects into the ideals of its chain history.
The cap bound and equality of cardinalities make this injection
surjective. This establishes the stated conclusion for profiles.
\end{proof}

\subsection{Blocks with many ideals}

\begin{lemma}[boundaries at order eight; computer-assisted, \code{high.cpp}]\label{lem:boundary8}
Let $H$ be a genuine history on eight men with $J(H)>248$. Then $J(H)\in\{250,254,268\}$, $H$ has cost $56$ and consists of $28$ swaps, and in each orientation there is an ordinary tree $Z$ on its men with
\[
 f_H(T)\le F_Z(T)\qquad(\varnothing\ne T\subseteq\Lambda),
\]
with equality for all these $T$ if $J(H)\in\{254,268\}$. If $J(H)=250$, $Z$ can be chosen so that either equality holds for all $T\ne\varnothing$, or
\begin{equation}\label{eq:highloss}
 \sum_{\varnothing\ne T\subsetneq\Lambda}\bigl(F_Z(T)-f_H(T)\bigr)F_Z(T)F_Z(\Lambda\setminus T)^2\ge5{,}040 .
\end{equation}
\end{lemma}

\begin{proof}
The search of Theorem~\ref{thm:spectrum8} (program \code{high.cpp}) finds every genuine history of cost $56$ with more than $248$ ideals, up to the choice of a word for the same order; histories of lower cost have at most $248$ ideals by Lemma~\ref{lem:weighted16}. For each of the $87$ surviving words it computes all boundary counts exactly and tries the $315$ ordinary trees: all $36$ words with $254$ or $268$ ideals and $27$ of the $51$ with $250$ have a tree with equality, and for the other $24$ the first tree giving the upper bound satisfies~\eqref{eq:highloss}. The set of genuine histories with more than $248$ ideals is closed under reversal of time, so the statement holds in both orientations.
\end{proof}

\begin{lemma}[small full-cost blocks; computer-assisted, \code{discount.cpp}]\label{lem:discount}
For $0\le j\le268$ put $\mu=\min(j,248)$ and $\delta(j)=\min\{268^2-\mu^2,\ 603(248-\mu)\}$. For a block $H$ of cost $56$ in either orientation let $\Psi_H(T)=f_H(T)^2$ for $T\ne\varnothing$ and $\Psi_H(\varnothing)=268^2-\frac12\delta(J(H))$. Then $\sum_T\Psi_H(T)\Psi_G(\Lambda\setminus T)\le I_{16}$ for any two such blocks and any identification of their men, and $\Psi_H$ passes the local test.
\end{lemma}

\begin{proof}
$\delta$ is nonincreasing, $0\le\delta(j)\le268^2-j^2$ for $j\le248$, $\delta(j)=0$ for $j\ge248$, and $\delta(j)=268^2-j^2$ for $j\le186$; so $\Psi_H\ge f_H^2$ everywhere. With $Z(H,G)$ as in Lemma~\ref{lem:weighted16} the first claim is $2(Z(H,G)-51{,}824)\le\delta(J(H))+\delta(J(G))$. For $J(H)\le186$ the local test is that of Lemma~\ref{lem:gram}; otherwise only the entry at $\varnothing$ changes. The program \code{discount.cpp} checks both claims with the forward tables and the subdivision of \code{gram.cpp}, clipping the count at $248$ (which does not change $\delta$) and keeping a list of vectors that is checked pairwise at the end; the largest value of the left side minus the right side is $0$, and its final line is \code{discounted inequalities verified}.
\end{proof}

\begin{proposition}[one small block; computer-assisted, \code{discount.cpp}, \code{spectrum.py}]\label{prop:small}
Let $P$ be a recursive history as in Theorem~\ref{thm:blocks} in which every block has cost $56$. If some block has at most $248$ ideals, then $J(P)\le I_n-D_n$.
\end{proposition}

\begin{proof}
Call a block \emph{small} if it has at most $248$ ideals. Repeat the proof of Theorem~\ref{thm:blocks} with $\alpha_X=I_s-D_s$ if $X$ contains a small block and $\alpha_X=I_s$ otherwise, using $\Psi$ in place of $\Phi$ for blocks and Lemma~\ref{lem:discount} in place of~\eqref{eq:basecompare} and Lemma~\ref{lem:gram}; for a block that is not small use the number $268$ in place of its count. Only the step at size sixteen changes. Let $P$ have size $16$ and parts $A,B,C,D$ (blocks). As before the terms $T\ne\varnothing,[8]$ of~\eqref{eq:recbridge} contribute at most $51{,}824+\frac14\sum_X\delta_X$, with $\delta_X=\delta(J(X))$. On a side of the bridge with no small block the extreme term is at most $268^2$. On a side with a small block, say $J(A)=j\le248$ and $k=J(B)$ (or $268$ if $B$ is not small), put $\delta_A=d$, $\delta_B=e$, $K=190{,}112$ and
\[
 z=4(268\cdot248-jk)-d-e .
\]
For all $0\le j\le248$ and $k\in\{0,\ldots,248,268\}$ one checks
\begin{equation}\label{eq:sidecharge}
 0\le z\le4K,\qquad z(8K-z)\ge16\cdot268^2(d+e)-8de
\end{equation}
(program \code{spectrum.py}; also in \code{discount.cpp}). The side then contributes $jk+\frac14(d+e)=268\cdot248-\frac z4$, so $J(P)\le51{,}824+268^2+268\cdot248-\frac z4=K-\frac z4$, which is at most $I_{16}-D_{16}$. For the envelope of $P$ in an orientation whose trailing blocks are $C,D$, the loss of $\Phi_P(\varnothing)$ against $I_{16}^2$ is $268^2\frac{d+e}2-\frac{de}4$ with $d=\delta_C$, $e=\delta_D$; it is $0$ if neither is small, and otherwise, using~\eqref{eq:sidecharge} for that side,
\[
 268^2\tfrac{d+e}2-\tfrac{de}4\le\tfrac{z(8K-z)}{32}=\tfrac12\bigl(K^2-(K-\tfrac z4)^2\bigr)\le\tfrac12\bigl(K^2-J(P)^2\bigr)=\tfrac12I_{16}^2\epsilon_P,
\]
which is~\eqref{eq:propagate}. From size $32$ on the proof of Theorem~\ref{thm:blocks} applies unchanged.
\end{proof}

\subsection{The three values}

\begin{proposition}[the second value; proved by hand]\label{prop:seventenths}
Let $n\ge8$. In the XOR schedule interchange the positions $1$ and $2$ for the men $0,1,2,3$ only, so that they hold $i\oplus0,i\oplus2,i\oplus1,i\oplus3$ and then $i\oplus4,\ldots,i\oplus(n-1)$. The profile given by Proposition~\ref{prop:real} has all $n^2$ pairs stable and $I_n-\frac7{10}D_n$ stable matchings.
\end{proposition}

\begin{proof}
The proof of Proposition~\ref{prop:second} applies with the men $0,\ldots,3$ in place of $0,\ldots,7$: the changed positions hold women of $\{0,1,2,3\}$, the history is genuine and has full cost, and for $n\ge16$ the loss is multiplied by $I_m$ at each doubling. At $n=8$ the changed leading half has the three rounds $\{02,13\},\{03,12\},\{02,13\}$, so its boundary counts are those of the pairing $\{0,2\},\{1,3\}$, while the other three parts have the pairing $\{0,1\},\{2,3\}$; by the computation in the proof of Lemma~\ref{lem:fourtrees} the count is $254=268-\frac7{10}D_8$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:recspectrum}]
If some block has cost below $56$, Theorem~\ref{thm:blocks} gives $J(P)\le I_n-D_n$; if all have cost $56$ and one has at most $248$ ideals, Proposition~\ref{prop:small} does. So assume all blocks have cost $56$ (hence end-to-end reach, by Lemma~\ref{lem:reach}) and more than $248$ ideals, so $J\in\{250,254,268\}$ for every block. Then $P$ has full cost.

\emph{Trees for the parts.} For an oriented part $X$ choose an ordinary tree $Z_X$ on its men: for a block, the tree of Lemma~\ref{lem:boundary8} in that orientation; for larger $X$, the tree whose top split is the split of $X$ and whose halves carry $Z_{X_1},Z_{X_2}$ of the trailing parts. By Lemma~\ref{lem:reach}(b), Theorem~\ref{thm:blocks} ($J(X_i)\le I_{s/2}$) and induction, $f_X(T)\le F_{Z_X}(T)$ for $T\ne\varnothing$. Call $X$ \emph{maximal} if $J(X)=I_s$ and \emph{exact} if equality holds for all $T\ne\varnothing$; by Lemma~\ref{lem:reach}(b), $X$ is exact if its two trailing parts are maximal and exact.

\emph{Three losses.} Let $P$ have size $n=2m$ and parts $A,B,C,D$ oriented towards its bridge, with trees transported to $[m]$. By~\eqref{eq:recbridge},
\begin{align*}
 I_n-J(P)={}&\underbrace{2I_m^2-J(A)J(B)-J(C)J(D)}_{\text{endpoints}}
 +\underbrace{I_n-2I_m^2-\textstyle\sum_{T\ne\varnothing,[m]}F_AF_BF_CF_D}_{\text{trees}}\\
 &+\underbrace{\textstyle\sum_{T\ne\varnothing,[m]}(F_AF_BF_CF_D-f_Af_Bf_Cf_D)}_{\text{domination}},
\end{align*}
where $F_X$ stands for $F_{Z_X}$ at $T$ for $A,B$ and at $[m]\setminus T$ for $C,D$. All three are nonnegative: the first since $J(X)\le I_m$, the second since the tree term equals $I_n-L(Z_A,Z_B,Z_C,Z_D)$ and $L\le I_n$ by Lemma~\ref{lem:fourtrees}, the third by domination. Every maximal part is exact: its own endpoint loss vanishes, so its parts are maximal, and so on down to blocks with $268$ ideals, which are exact by Lemma~\ref{lem:boundary8}.

\emph{Endpoints.} By induction (for $m=8$ by Lemma~\ref{lem:boundary8}), each $J(X)$ is $I_m$, $I_m-\frac7{10}D_m$, $I_m-\frac9{10}D_m$, or at most $I_m-D_m$. In the last case the endpoint loss is at least $I_m^2-I_m(I_m-D_m)=D_n$. If two parts are not maximal, the endpoint loss is at least $\min\{2I_mg_m,\ I_m^2-(I_m-g_m)^2\}=2I_mg_m-g_m^2>D_n$, since $g_m/I_m\le14/268$. So for $J(P)>I_n-D_n$ at most one part $Y$ is not maximal, and the endpoint loss is $I_m(I_m-J(Y))\in\{\frac7{10}D_n,\frac9{10}D_n\}$ or $0$.

\emph{All parts maximal.} Then all parts are exact, the domination loss is $0$, and $J(P)=L(Z_A,Z_B,Z_C,Z_D)$, which is one of the three values by Lemma~\ref{lem:fourtrees}, or at most $I_n-D_n$.

\emph{One part $Y$ not maximal.} The tree loss is $0$ or at least $g_n=\frac7{10}D_n$ by Lemma~\ref{lem:fourtrees}; with the endpoint loss of at least $\frac7{10}D_n$ it must be $0$, so the four trees coincide, say with $Z$. The other three parts are exact. It remains to show that $Y$ is exact; then $J(P)=I_n-I_m(I_m-J(Y))$ is $I_n-\frac7{10}D_n$ or $I_n-\frac9{10}D_n$. If $m=8$ and $Y$ is not exact, then $J(Y)=250$ by Lemma~\ref{lem:boundary8}, the endpoint loss is $18\cdot268=4{,}824$, and the domination loss is the sum~\eqref{eq:highloss} for $Y$ and $Z$, at least $5{,}040$; the total exceeds $D_{16}=5{,}360$. If $m=2h\ge16$ and a trailing part $Y_1$ of $Y$ is not maximal, then for $\varnothing\ne T$ contained in the other half $\Lambda_2$, $f_Y(T)=J(Y_1)f_{Y_2}(T)\le(I_h-g_h)F_{Z_2}(T)$ (for $h=8$, $g_8=14$ is the smallest loss of a block), so the domination loss is at least
\[
 g_hI_h\sum_{\varnothing\ne T\subseteq\Lambda_2}F_{Z_2}(T)^2F_{Z_2}(\Lambda_2\setminus T)^2=g_mI_m\Bigl(1-\frac{I_h^2}{I_m}\Bigr)\ge\tfrac12g_mI_m ,
\]
using~\eqref{eq:sametree} and $I_m\ge2I_h^2$; with the endpoint loss of at least $g_mI_m=\frac7{10}D_n$ the total exceeds $D_n$. So both trailing parts of $Y$ are maximal, hence exact, and $Y$ is exact.

\emph{Attainment and profiles.} The XOR history, Proposition~\ref{prop:seventenths} and Proposition~\ref{prop:second} give the three values; they are recursive histories with all blocks of cost $56$. If $s(I)>I_n-D_n$ for a profile with such a reduction $W$, then $J(W)\ge s(I)$, so $W$ has full cost, every man meets every woman in his order of preference, and Proposition~\ref{prop:real} gives $s(I)=J(W)$.
\end{proof}

\textbf{Checks:} The program \code{spectrum.py} checks~\eqref{eq:sidecharge} for all $62{,}250$ pairs $(j,k)$ and prints the three values and the threshold $I_n-D_n$ for $n\le64$. The program \code{third.py} recomputes the four-tree values $268$, $254$, $250$, $248$ of the proof of Lemma~\ref{lem:fourtrees} at size four and counts the ideals of the history of Proposition~\ref{prop:seventenths} at $n=8$ and $16$ ($254$ and $191{,}720$); \code{second.py} counts the ideals of the XOR history and of the history of Proposition~\ref{prop:second} ($250$ and $190{,}648$) at $n=8$ and $16$ and checks, for both, that the men reached backwards from any man through any interval of rounds form a set of power-of-two size that is closed under the swaps of that interval.

\textbf{Scope and credits:} The recursive family with arbitrary splits and bridge bijections, and the bound $J\le I_n$ for its histories of full cost, are due to Abdul-Hadi (2026l). The bound for histories with a block of cost below $56$, the local test, which places no condition on the bridges, and the classification above $I_n-D_n$ go beyond that note. The history with $250$ ideals is one of the alignment examples of Abdul-Hadi (2026f, Section~6). The reach assumption for $n\ge32$ matters only for blocks of cost below $55$ (Lemma~\ref{lem:reach}). The theorem says nothing about the counts of profiles without such a reduction.

\section{Proofs for opposite half orders at sixteen}\label{app:halves}
This appendix proves Theorem~\ref{thm:halves} and Corollary~\ref{cor:bits}, and the two theorems on doubling with omissions stated at the end of it. We use the following words. A \emph{wire} is a man carrying his current partner; an \emph{event} cyclically permutes the partners of two or more wires; a history is \emph{genuine} if no partner returns after leaving; its \emph{cost} is the sum of the event sizes, and it is \emph{deficient} if its cost is below $n(n-1)$. The order of the events is the order of Section~\ref{sec:history}, an ideal is a downward closed set and a filter an upward closed set, and $J$ is the number of ideals. The XOR word on $n$ wires has $n-1$ rounds, the round at time $i=0,\ldots,n-2$ pairing $j$ with $j\oplus(i\oplus(i+1))$; its first and last rounds are \emph{outer}. With chronological lists for the men and reverse chronological lists for the women, unvisited partners last, the stable matchings of a genuine history are its ideal matchings (Proposition~\ref{prop:real}); conversely the stable matchings of a profile inject into the ideals of the genuine history of a maximal chain, whose cost is the number of stable pairs minus $n$ (Proposition~\ref{prop:cost}).

The two pure endpoints can account for $2\cdot268^2$ matchings, and the remaining allowance is $51{,}824$. The proof assigns a share of this allowance to each cell; a cell can spend more if its pure endpoint loses enough matchings. The final obstruction is a large set of local changes interleaved with departures. Compressing them gives a tractable enumeration but can create an impossible return of partners; we restore just those participations that any genuine history needs in order to resolve a local contradiction. The first two subsections treat cells with few additional pairs or few stable matchings, the next two the remaining cells, and the fifth the cases of equality.

\textbf{Other class orders:} Exchanging the names of the two classes of women turns the market with men preferring the other class and women their own class into the market of Theorem~\ref{thm:halves}. Suppose now that both sides prefer their own class. If a stable matching paired a man $m_0$ of class $0$ with a woman $w_1$ of class $1$, then, since both classes of each side have eight members, it would also pair a man $m_1$ of class $1$ with a woman $w_0$ of class $0$; then $m_0$ and $w_0$ prefer each other to their partners, a contradiction. So every stable matching is a union of stable matchings of the two markets of equal classes, and there are at most $268^2$ of them (Theorem~\ref{thm:main}, $M_8=268$). If both sides prefer the other class, the same argument shows that every stable matching pairs each person with the other class, and again there are at most $268^2$.

\subsection{Opposite half orders at sixteen with additional stable pairs}
\label{oh-sec:shortbridge}
Partition each side into two groups of eight with the same two class labels.
Men prefer all women of their own class to all those of the other class.
Women prefer all men of the other class to all those of their own.
Call the same-class cells leading and the other two trailing.
There are no restrictions on preferences inside the cells.
A pair is \emph{additional} if globally stable but absent from the stable
pairs of the restricted eight-by-eight cell.

\begin{proposition}[computer-assisted, \code{halves/seven.cpp}]\label{oh-th:shortbridge}
Suppose each of the four cells has at most seven additional pairs.
More generally it suffices that in each cell the internal cycles
with a nontrivial departure predecessor number at most two, or
there are exactly three such cycles and those three with all nontrivial
departures together cost seven. It suffices for these conditions to
hold for a maximal chain through $Y,Z$ as specified below.
The number of stable matchings is at most $195{,}472$, and with any
missing pair at most $190{,}112$. Both bounds are attained.
\end{proposition}

\textbf{Departure labels:}
Stable matchings are ordered from best to worst for men. Coordinatewise
meet and join on men's ranks give the reverse operations on women's
ranks. Indeed the better choices of men assign each woman her worse
partner, since otherwise the chosen edge would block one matching.
This gives a bijection, and any block would persist in the original
matching giving the woman her worse partner. Interchanging sides
proves the other operation.

Each combination of stable leading cells is stable, since no man
wants to cross. Likewise each combination of stable trailing cells
is stable, since no woman wants to return. Take a maximal chain
through the two women-optimal leading matchings combined and then
the two men-optimal trailing matchings combined. Call these points
$Y,Z$ respectively. Decompose each step into disjoint cycles of
partner changes. Every changing man worsens and every changing woman improves, so
partners do not recur.

For a stable matching $M$ and a chain step $A<B$ the projection
$A\vee(B\wedge M)$ equals $A$ or $B$, as the step is a cover.
It clips each rank to its interval between these endpoints. Take
the step's cycles exactly when the projection equals $B$. Each
person thereby takes a prefix of incident changes, ending with the
chosen partner. In particular all globally stable pairs occur on
the chain. Order events along each man's wire and take transitive
closure. The selections are ideals of this order, and also respect
every woman's chronology.

Read each leading cell forwards from the start and each trailing
cell backwards from the end, complementing the chosen events on
reversal. In either reading the people still in the cell can leave
and cannot return. Each global cycle changing no one's cell is
internal to one cell. A crossing cycle induces, in each cell,
disjoint departure paths. To see this, follow the transfers of old
partners, cutting the cycle each time it leaves the cell. A path on
men $b_1,\ldots,b_p$ retires $b_1$ and the old partner of $b_p$.
For $j<p$ it gives the old partner of $b_j$ to $b_{j+1}$.
Call this departure nontrivial if $p\ge2$. The number of men
changing from their leading cell to their trailing cell is the
same in the two classes, since cross assignments balance before
and after the cycle. There are equally many changes by women in
each class. Consequently each cell has the same number of paths
in that crossing. Label these paths by common distinct labels
within each crossing, so each cell has the same eight labels
$X$ overall. Assign a man and a woman the same label if retired
by the same path. Each person retires exactly once.

In a global matching encoded as above, those present locally are
a common label set $D$ on both sides, namely the departures
omitted in the local reading. The two leading sets agree, and
the two trailing sets equal their complement. If a crossing uses
several paths, its labels must have identical decisions.
Call a set feasible if attained in this way.

\textbf{Small domains and a scalar bound:}
The short side consists of women in a leading cell and men in a
trailing cell. For feasible $D$, take all eight participants on
the long side and just $D$ on the short side. Let $h(D)$ be the
number of stable rectangular assignments, with being unmatched
last. For infeasible sets put $h(D)=0$. In the rectangle the
matched long labels are exactly $D$. Indeed one such solution is
given by the global matching, and the long-side matched set is
unique. If two solutions differ on that set, follow the
alternating path from a person matched only in the first.
Stability requires the first short person to prefer the second
assignment, the next long person to prefer the first, and so on,
contradicting the unmatched end. All short people are matched.

For fixed feasible sets all rectangular choices combine freely.
Short-side absentees prefer their assigned group, and long-side
absentees prefer this cell, exactly as in the rectangular block
test. Thus every local choice extends globally. Its count is
bounded by the number of ideals in the local event order with
these departure decisions. Indeed every global ideal restricts
to a local ideal, since the paths in a crossing are disjoint.
The chosen local prefix on each man's wire determines his partner
when he remains, so distinct local assignments require distinct
local ideals.

Fix one cell. For each short label $i$ choose $d(i)\ne i$ among
the labels of its first two choices. If a short participant has
two possible partners in a rectangle, both first choices must
be matched, since an unmatched preferred person would block.
Thus each pair with $h=2$ is a two-cycle of $d$. A triple with
$h\ge2$ has at least two internal arcs of $d$, and one with
$h=3$ has all three. In the latter case fixing any one person's
partner would leave at most two assignments. The upper bounds
at sizes one, two and three are $1,2,3$. For size three the
chain has at most two events, since three would have to be
swaps and after two distinct swaps a third forces a return (as in the proof of Lemma~\ref{lem:gram}).

Write $u,s,t$ for the numbers of pairs with $h=2$, triples with
$h\ge2$ and triples with $h=3$. They are jointly bounded by one
of the rows
\[
 \mathcal T=\{(4,24,0),(3,19,2),(2,18,4),(1,21,6)\}.
\]
Indeed let $q$ be the number of two-cycles of $d$. For $q\ge1$
there are at most $8-2q$ closed triples. Each is a three-cycle
or consists of a two-cycle and a feeder, charged injectively to
an outside label. There are at most $6q+\binom{8-2q}{2}$ triples
with two internal arcs. A triple containing no two-cycle needs two
origins outside all two-cycles, and their arcs determine that
triple. Instead of finishing this case analysis, the claim is checked exhaustively for all maps $d$ together: the program \code{halves/triples.py} runs through all $7^8$ maps $d$ without fixed points on eight labels and finds every triple (number of two-cycles, triples with at least two internal arcs, triples with three) dominated by a row of $\mathcal T$; for $q=0$ the largest pairs are $(21,1)$ and $(7,2)$.

For a nonnegative table $Q$ on subsets of $X$ let $C_k$ sum $Q(D)^2$
at size $k$, and $P(k,j)$ sum the $j$ largest such squares. Let
$M(u)$ be the largest sum of $Q(D)^2$ over $u$ six-sets whose
omitted pairs are disjoint. Define
\[
 \begin{split}
 \Phi(Q)={}&\tfrac12\sum_{|D|=4}Q(D)^4+C_5+C_6+C_7\\
 &+\max_{(u,s,t)\in\mathcal T}
       \{3M(u)+3P(5,s)+5P(5,t)\}.
 \end{split}
\]
For any two cells with opposite presence sets and counts
$h\le Q$, $g\le R$ we obtain
\[
 \sum_{\varnothing\ne D\subsetneq X} h(D)^2g(D^c)^2
      \le\Phi(Q)+\Phi(R).
\]
Use the small-domain bounds opposite sets of sizes five through
seven, and the arithmetic mean of fourth powers at size four.
The common path labels preserve disjointness of omitted pairs.
Replacing $M(u)$ by $P(6,u)$ can only increase the bound.

\textbf{Reduction to seven short suffixes:}
In the order on the men of a cell move all internal cycles without
a nontrivial departure predecessor into an ordinary prefix $H$.
They form an ideal since a singleton departure has no successors.
Incomparable events use disjoint active couples, so commutation
preserves each personal history. In particular $H$ is genuine,
meaning that partners never return. The cost of an internal cycle
is its size, and a departure path of size $p$ introduces $p-1$
local pairs. Thus the total cost is at most $56$, or at most $55$
in a cell containing a missing pair, by counting the eight initial
pairs too. Between $Y$ and $Z$ every new local pair is additional.
In a leading cell the man has gone below his worst locally stable
partner. In a trailing cell the reversed reading takes him above
his best. All nontrivial departures lie in this interval, as do
all internal cycles with such a predecessor. Three such cycles and
a nontrivial departure require at least seven additional pairs.
At equality they are three swaps and a single path on two men.
Four cycles and a nontrivial departure would require nine.

Let $E(D)$ count filters of $H$ supported inside $D$. In the rest
of the word track filters with their active supports contained in
$D$ and with retired labels present exactly when in $D$. An internal
cycle on $B$ updates the current table by
\[
 E'(D)=E(D\setminus B)+\mathbf1[B\subseteq D]E(D).
\]
A departure retiring $x$ on $B$ adds the factor
$\mathbf1[x\notin D]$ to the first term alone. These two terms
omit or take the new event. Omission forbids any prior filter
touching its support. Singleton departures leave the table unchanged.

If there is no remaining internal cycle, replace every departure
by a singleton. Keeping all decisions gives an injection as event
supports only shrink. This gives the bound $Q=E$ on the rectangular
counts. Otherwise, we
may shrink any retained support, keeping each departure's retired
label and at least two men per internal event. Keep all decisions
and discard all constraints removed by shrinking. This is an
injection, since each event remains, and no wire constraint is
added. Drop unneeded departures to singletons. This argument is
purely about ideals and requires no realization of the shortened
operations as actual transfers.

Write $P(x,y)$ for a departure on $\{x,y\}$ retiring $x$, and
$P(x,y,w)$ for one on $\{x,y,w\}$ retiring $x$. Write $S(y,z)$
for a cycle on $\{y,z\}$. In each row below different letters
denote distinct labels. Except in a repeated-swap case handled separately, one row applied
to the prefix table produces a majorant $Q$. The right column bounds
the cost of $H$.
\[
\begin{array}{@{}llr@{}}
\text{One cycle}&P(x,y),S(y,z)&53\\
\text{Linked}&P(x,y),S(y,z),S(z,w)&51\\
\text{Shared}&P(x,y,w),S(y,z),S(w,v)&50\\
\text{Separate}&P(x,y),P(u,w),S(y,z),S(w,v)&50\\
\text{Relay}&P(x,y),S(y,z),P(y,w),S(w,v)&50\\
\text{Chain}&P(x,y),S(y,z),S(z,w),S(w,v)&49\\
\text{Fork}&P(x,y),S(y,z),S(z,w),S(y,v)&49
\end{array}
\]
For one cycle take a preceding path sharing a man $y$ with that
cycle, which exists by taking the last predecessor on a dependence
path. Let $x$ be its retired man. Shrink that path and the cycle
as in the first row.

For two remaining cycles, take $x,y$ as above for the first cycle.
If their supports meet, choose two men for each cycle, including
$y$ in the first, so the two chosen pairs meet in exactly one man.
This is possible unless the two supports are the same two-set.
In fact, if $y$ is in the second support, choose $y$ as common
and distinct other participants. Otherwise take as common any
member of the intersection. Exchanging the roles of $y,z$ in
the second swap has the same effect up to permutation of the
output labels. Indeed after the first swap the active table is
symmetric in $y,z$ by the cycle update. Thus the linked row
suffices.

If both supports are the same two-set, both men must change
partners between the two swaps, or one returns. This uses at least
two further additional pairs besides the two swaps and the first
triggering path, hence at least seven additional pairs in total.
We handle repetitions below.

For disjoint supports a departure must meet the second cycle
directly as well. Choose such a departure, sharing $w$ with the
second cycle. If it is the first chosen path, retain just the
retired man, $y$ and $w$, giving the shared row. Otherwise its
retired man $u$ differs from $x$. If $u$ is outside the first
cycle, shrink to $P(u,w)$ which commutes with the first path
and first swap, giving the separate row. If $u$ belongs to the
first cycle, this path must be after the first cycle. Keep
$u$ in the first swap with $y$, or take any other participant
if $u=y$. The same symmetry after the swap gives the relay row.

With three cycles only the single triggering path $P(x,y)$ is
nontrivial. The first swap must use $y$, say $S(y,z)$. The second
must touch that pair and cannot use the same pair, by no return.
Up to the symmetry in $y,z$ it is $S(z,w)$. The third must meet
$\{y,z,w\}$ and cannot lie inside that triple, since three swaps
on three men force a return. Its second participant $v$ is new.
The symmetry in $z,w$ after the second swap gives the chain or
fork row.

Each prefix cost bound follows by subtracting the retained path
and cycle costs from 56. In all rows $Q(X)=E(X)$, since the
condition that all departures be included in the filter forces
all retained cycles too.

\textbf{Repeated swaps:}
Between repeated swaps on $y,z$ there is a departure touching one
of these men, since no other internal cycle remains and both must
change. Retain its retired man $w$ and one participant of the
swap, taken as $y$ by symmetry of the table after the first swap.
This gives the operations $P(x,y),S(y,z),P(w,y),S(y,z)$ and a
prefix of cost at most $49$. Let $Q$ denote this table and $L$
the linked row with the same $x,y,z,w$. For each $D$ outside these
four labels write $e_B=E(D\cup B)$ and abbreviate subsets by their
letters. Direct application of the updates gives
\[
\begin{array}{@{}l|cccccc@{}}
 B&\varnothing & y&z&yz&yzw&xyzw\\ \hline
 Q(D\cup B)&e_\varnothing&e_\varnothing&e_\varnothing&
 2e_\varnothing&e_{zw}+e_w&e_{xyzw}
\end{array}
\]
with zero elsewhere. The linked row is at least as large in every
displayed position except $yz$. There it suffices to compare
$Q(D\cup yz)$ to $L(D\cup zw)=e_\varnothing+e_w\ge2e_\varnothing$,
using monotonicity of the prefix filter count. This injective
replacement preserves cardinality, so all sorted power sums are
dominated. It also preserves the matching bound at size six.
The only replaced six-set omits $x,w$ and now omits $x,y$.
Any other positive entry in a matching containing that omitted
pair must have both omissions outside the four labels, by the
display. Zero-weight edges may be removed and the matching padded
again. Thus $\Phi(Q)\le\Phi(L)$, with identical full entries.

\textbf{Numerical comparison and conclusion:}
Write $a=268$ at cost 56 of $H$ and $a=248$ below, and
$V=E(X)$. The program \code{halves/seven.cpp} verifies
\[
 V\le a,\qquad
 \Phi(E)\le25912+\tfrac{37}{40}(a^2-V^2),\qquad
 \Phi(Q)\le25912+248^2-V^2
\]
where the last assertion concerns each displayed suffix at its
stated prefix cost limit and all choices of its distinct labels. Thus in either case
$\Phi(Q)\le25912+\alpha_a(a^2-V^2)$ with $\alpha_{248}=1$ and
$\alpha_{268}=37/40$. Also $Q(X)=V$.

For the four cells the total mixed count is at most half the
sum of their $\Phi$ values, by $2uv\le u^2+v^2$ on the products
formed by pairing each leading cell with a trailing one.
For two pure endpoint cells with counts bounded by $V,W$ and
caps $a,b$ the available loss satisfies
\[
 2(ab-VW)\ge(b/a)(a^2-V^2)+(a/b)(b^2-W^2).
\]
Each ratio is at least the corresponding $\alpha$. This pays
all corrections. The result is at most $51{,}824$ plus the two
products of endpoint caps. A missing pair forces some cap to be
$248$. Ordinary XOR and the terminal edit attain the two bounds,
with no additional pairs. This proves Proposition~\ref{oh-th:shortbridge}.

\textbf{Replaying the finite verification:}
The program is self-contained and uses the layer calculation of
Theorem~\ref{thm:split16} (Lemma~\ref{lem:weighted16} and its proof), with a new acceptance
test. For clarity we specify the coverage argument. Order events
by height, with nonempty layers of disjoint blocks of size at least
two. Each later block meets the preceding layer. At each cost
store the groups by latest incident event, unused positions together,
the latest layer marking and, for exact supports $S$ of size at most
four, filter multiplicity and maximum cost. A support is a union
of these groups. Start with one empty filter of cost zero.

Generate all layers up to permutations within groups, by sorting
the blocks by the numbers used from each group and taking the
first available members. Within-group permutations preserve all
support rows, and later labels can be permuted consistently.
For an old support choose every new block meeting it and any
subset of the others. Add multiplicities and maximize cost
on the new unions. Larger supports never shrink. Reject any
small filter of cost above $p(p-1)$ on $p$ wires, and apply
the same test after adding just the new blocks contained in
an old support. Forbid cost four on three wires followed by
a contained swap. These tests are necessary since a filter can
be placed last, followed by the contained blocks, giving a
consecutive genuine history on those wires.

For upper vectors use the internal update above for disjoint
blocks, merging by coordinatewise maxima when keys coincide.
Reduce each domain to its largest union of groups and use the
exact small rows at sizes through four. On a proper union of
$p\ge5$ wires the union of all supported filters is a filter.
If it misses a group, delete that group. Otherwise the union
can be placed last and treated as a genuine history on $p$
wires with the same restricted groups and small rows. The
program takes the maximum of the group-deletion bounds and
the lookup from the earlier order-$p$ run, then the minimum
with the existing upper entry. The lookup uses the multiset
of group sizes and triples of support size, multiplicity and
cost. Hash collisions can only weaken this upper bound.

Every numerical test increases in the entries within a fixed
cap. If an envelope fails, enumerate all predecessor keys
and layers giving the terminal key, replay the fixed suffix
taking minima with the stored bounds at each step, and
test again. This covers every genuine path. Any unresolved
root or depth limit aborts the program.

To test one suffix let $J$ be its union of labels. Generate its
update on formal entries $E(B)$ for $B\subseteq J$ by the two
formulas above. For $C\subseteq J$ this gives a list $\mathcal B_C$
of source masks, with multiplicities. For every outside set $D$,
\[
          Q(C\cup D)=\sum_{B\in\mathcal B_C}E(B\cup D).
\]
The program first sorts $E$ within each size. For fixed $C$ and
$|D|=r$, use the largest $\binom{8-|J|}r$ entries of size $|B|+r$
for each $B$ in the list, pairing these lists in decreasing order
before summing. The resulting sums weakly majorize the actual
values, since each top-$j$ sum is at most the sum of the separate
top-$j$ sums. Concatenation over all $C,r$ of the same total size
preserves weak majorization. Increasing convex powers likewise
preserve it, since top-$j$ sums can be recovered from sums of
positive parts by minimizing over a threshold. The shortcut is
thus safe for the sorted test using $P(6,u)$.

If it fails, test every placement of the touched labels, discarding
duplicates only when their lists of sources at each destination
coincide after relabeling. To compute $M(u)$ either leave the lowest
remaining bit unmatched if the size permits, or match it to each
other bit in turn. Entries through size four in the original
envelopes are at most $2^6$ by the support cost limit. For sizes
five through eight the full-domain bounds are $20,48,96,268$
respectively, with smaller-domain lookups or group deletion
bounding all other entries. Each transformed coordinate sums
at most five such entries. Thus the square sums with their
multipliers fit in signed 32-bit integers, and the scaled final
test including fourth powers fits in signed 64-bit integers.
The code compiles under C++20 with assertions enabled. No input
files are needed.

\subsection{Cells with at most 120 restricted stable matchings}
\label{oh-sec:low}

\begin{proposition}[computer-assisted, \code{halves/low.py}]\label{oh-th:low}
In Proposition~\ref{oh-th:shortbridge}, each cell may independently satisfy
either the condition on internal cycles or the condition that its
restricted eight-by-eight profile has at most $120$ stable matchings.
If any cell satisfies the latter condition, the total is strictly
less than $190{,}112$, even without assuming a missing pair.
\end{proposition}

Use the same departure labels and rectangular counts. Suppose
$V=h(X)\le120$ in one cell. For an opposite cell with table $g$ we
bound the part charged to $h$ in the paired square sum by
\[
 B(h,g)=\tfrac12\sum_{|D|=4}h(D)^4+
          \sum_{5\le |D|\le7}h(D)^2g(D^c)^2
 \le \frac{2167303}{30}<25912+248^2-120^2 .
\]
Here $g$ is the actual table, so the estimates can use the location
of its large entries. For the other cell one uses either $B(g,h)$
or its upper bound $\Phi(R)$ from the previous argument.
The endpoint calculation then applies with cap $248$ and coefficient
one in this cell. We prove the displayed estimate below. The exact
integer and rational checks are in \code{halves/low.py}, taking the
width five through seven lines of the output of \code{halves/seven.cpp} as input.

\textbf{Two restrictions on the rectangular counts:}
First,
\[
 h(A)h(B)\le h(A\cup B)h(A\cap B).
\]
Project the global stable lattice to the partners in this cell,
replacing each outside partner by a common symbol per participant.
The symbol is an extreme rank by the group orders. Hence the image
is closed under coordinatewise minimum and maximum, taking men's
and women's ranks in opposite directions. The image elements of
presence set $D$ are precisely the $h(D)$ rectangular assignments,
by free combination. Orient all coordinates so presence is increasing.
Encode each chain by nested sets of threshold bits. The resulting
families are closed under union and intersection across fibers,
with presence sets also combined by union and intersection.

For completeness, let $a,b,c,d$ be the indicator functions of the
fibers at $A,B,A\cup B,A\cap B$ on these bits. The inequality
$a(U)b(W)\le c(U\cup W)d(U\cap W)$ persists on summing out one bit.
Indeed for fixed remaining arguments the diagonal terms are bounded by
$c_0d_0,c_1d_1$, and the two cross terms by $c_1d_0$ each. Their
product is at most $c_1d_0 c_0d_1$, by the diagonal bounds. Thus
their sum is at most $c_1d_0+c_0d_1$, by multiplying their two
nonnegative differences from $c_1d_0$ (the zero case is immediate).
Summing out all bits proves the inequality; this is the four functions theorem of Ahlswede and Daykin (1978). In particular, if
$D_1,\ldots,D_j$ omit disjoint sets, then
\begin{equation}\label{oh-eq:lowprod}
 \prod_{i=1}^j h(D_i)\le V^{j-1}h\left(\bigcap_{i=1}^jD_i\right).
\end{equation}

Second, for $i\in D$ let $c_i(D)$ count the consecutive choices,
starting at the top of short participant $i$'s list, that lie in $D$.
All partners must come from this prefix, by the unmatched long
participants' blocking test. Write $M_k(t)$ for the bound on ideals
at cost at most $t$ on $k$ wires, using the running maximum of the
envelopes at widths five through seven and direct checks below that.
The unrestricted bounds for $k=0,\ldots,7$ are
\[
                      m_k=1,1,2,3,10,20,48,96 .
\]
For $k=2,3$ use $\min(m_k,1+\lfloor t/2\rfloor)$, and for $k=4$
the bounds indexed by $\lfloor t/2\rfloor$ are $1,2,4,5,7,8,10$.

For a positive rectangle of size $k$, its assignments form a
sublattice on the matched participants. A maximal chain gives a
genuine history on the short positions by the same clipping
argument as before. It has cost at most $\sum_i(c_i-1)$, since all
partners occur on the chain. Whenever a prefix length is one,
discard this fixed pair, capping the remaining lengths by the new
size. Projection still gives a sublattice of the same cardinality.
Repeat and apply $M$ at the remaining size and cost bound.
Denote the result by $H(c)$ for the original sorted length vector.

\textbf{Four present labels:}
Direct enumeration on four positions starts with the identity,
appends every single partner cycle avoiding returns, and counts
filters by the internal update. With at least four ideals each
position visits at least two partners. With at least six, either
all visit at least three or two visit four. With at least seven
all visit at least three. With at least nine all visit four, and
at most two ideals retain a specified terminal edge.

Thus any quartet with $h\ge4$ is closed under the map $d$ of
Section~\ref{oh-sec:shortbridge}. There are at most $15$ such quartets.
Indeed for $q,r,s$ cycles of lengths two, three and four, put
$w=8-2q-3r-4s$. Classifying by the cycles included gives the bound
$\binom q2+q\binom w2+rw+s\le15$.

Among quartets with $h\ge6$ and all $c_i\ge3$, any intersecting
two share a core of three, exactly the first three choices of each
core participant. Any further such quartet must meet this core and
contain it, as distinct intersecting quartets share three labels and
the union of the first two has size five. Each outside long label
in one of these quartets has at least two partners, by applying the
four-ideal test on the other side. At least one is a core participant,
who must rank that label fourth. There are only three fourth choices,
so there are at most three such quartets, including the disjoint case.
For $h\ge7$ each outside label would need at least two of the three
fourth choices. Thus these quartets are disjoint and number at most
two. The other quartets with $h\ge6$ each consume two complete
four-choice prefixes and number at most four. If all counts are at
most eight, the contribution is therefore at most
\[
              (2\cdot8^4+5\cdot6^4+8\cdot5^4+55\cdot3^4)/2
              =24127/2 .
\]

If $h(A)\ge9$ on a quartet $A$, each short participant there lists
$A$ first. The four first choices are distinct, by the short-optimal
end of the complete history. In any mixed quartet the active short
participants of $A$ must match inside $A$ because some long label
there is unmatched. The rectangular counts are therefore bounded
by products of the counts on the two parts separately. Within each
part, for present short labels $S$ count only assignments stable
against all long labels of that part and with matched long labels
exactly $S$. Use zero if there is no such assignment. Indeed the
whole rectangle has matching label sets and neither part sends
any participant to the other. On $A$ the
retained shorts can all receive their first choices, so precisely
these long partners are matched, by uniqueness of the matched set.
Any such stable assignment extends to the whole of $A$ by giving
the omitted shorts their first choices. No retained short prefers
an added partner, by rectangular stability. This extension is
counted by $h(A)$ since all outside long labels come later.
Thus at size three the count on this part is at most two, by the
terminal-edge test with the short-optimal end last. On the other
part the triple bound is $e=2$ if $h(A^c)\ge9$, and $e=3$ otherwise.
On each part the sum of fourth powers at size two is at most
$2\cdot2^4+4=36$ by the two-cycle test applied to the first two choices restricted to the part. Consequently twice the
contribution is bounded by
\[
 \max_{(b,e)\in\{(10,2),(8,3)\}}
        (10^4+b^4+16\cdot2^4+16e^4+36^2)=21808<24127 .
\]

\textbf{Five and six present labels:}
Use the following rows of nonnegative charges, indexed by prefix
position $r$ from the left. The first three rows have denominator
ten, the last has denominator six.
\[
\begin{array}{c|rrrrrr}
 &1&2&3&4&5&6\\\hline
 a_1&2&38&160&240&3240&\\
 a_2&6&112&490&710&0&\\
 a_3&10&192&790&1210&0&\\
 b&1&63&260&460&660&860
\end{array}
\]
Use the rows with their denominators included. For every sorted
positive length vector $c$ of size five, each entry at most five,
and $j=1,2,3$, the finite test gives
\[
 j^2H(c)^2\le\sum_i\sum_{r\le c_i}\sum_{t=1}^j a_t(r).
\]
At size six the analogous test gives
$H(c)^2\le\sum_i\sum_{r\le c_i}b(r)$.

Use $j=g(D^c)$ at size five, ignoring zero terms. For given $i,r$,
the omitted triple is drawn from the $w=8-r$ labels outside the
first $r$ choices. The three rows then occur at most
$\binom w3,\lfloor w/2\rfloor(w-2),w-2$ times, respectively.
For the last two bounds, triples need at least two or three internal
arcs of the opposite map $d$. Restrict that map to these $w$ labels
and complete any missing arcs arbitrarily without loops. Testing the
$(w-1)^w$ maps for $3\le w\le7$ gives the stated bounds. If the
opposite cell has four rich pairs then $d$ consists of two-cycles,
so the third row is absent. Summing over eight positions gives
$5304,28856/5,22432/5$ from the three rows. At size six there are
at most $\binom{8-r}2$ occurrences per $i,r$, giving $36664/3$
before the bonus for rich pairs.

For $u$ rich opposite pairs, order the corresponding six-set counts
$y_i$ decreasingly. By \eqref{oh-eq:lowprod},
$\prod_{i=1}^j y_i\le120^{j-1}m_{8-2j}$. Enumerating integers
satisfying these bounds gives $3\sum y_i^2\le10515$ for $u\le3$,
and $12243$ for $u=4$, when the third five-set row is absent.

\textbf{Seven present labels:}
Order the eight counts $z_i$ decreasingly and write $t(z)$ for the
least cost with $M_7(t)\ge z$. For each positive prefix of length
$j$ use
\[
 \prod_{i=1}^j z_i\le120^{j-1}m_{8-j},\qquad
 \sum_{i=1}^j t(z_i)\le42j-3j(j-1).
\]
For the second bound, at each position $r=2,\ldots,7$ count
occurrences in the first $j$ rectangles. A given short label
occurs at most $\min(j,8-r)$ times with that prefix length,
or $\min(j-1,8-r)$ times for the $j$ labels omitted once.
Summing gives the displayed bound. Enumerate the next value from
the preceding one downwards, using the two restrictions. Stop a
branch when even filling the remaining slots with this value cannot
improve the best sum of squares. The resulting bound is $21882$.
Combining the four sizes gives
\[
 \frac{24127}{2}+\frac{36664}{3}+21882+5304+
 \frac{28856}{5}+\max\left(10515+\frac{22432}{5},12243\right)
 =\frac{2167303}{30}.
\]
This proves Proposition~\ref{oh-th:low}.

\begin{corollary}\label{oh-cor:lowcell}
If the opposite half orders hold and the missing-pair inequality fails, some cell has between $40$ and $56$ locally stable pairs, between $121$ and $217$ locally stable matchings and at least eight additional pairs.
\end{corollary}
\begin{proof}
A single cell must fail both tests, so it has at least $121$ local matchings and at least eight additional pairs. Its local support has size at most $64-8=56$. The local cost is therefore at most $48$. By the order-eight bounds in the output of \code{halves/seven.cpp}, costs through $31$ give fewer than $121$ ideals and costs through $48$ give at most $217$. Hence the cost is at least $32$, giving the other support bound.
\end{proof}

\subsection{A reduction using the whole suffix}
\label{oh-sec:genuine}

Continue with the notation of Sections~\ref{oh-sec:shortbridge} and
\ref{oh-sec:low}. After the ordinary prefix $H$, remove singleton
departures and all departures after the last internal cycle. A
removed departure is treated as a singleton when counting filters.
Call this remaining sequence the suffix. Each internal cycle there
is reached from some nontrivial departure in the order on the
men's wires. Equivalently, each internal cycle meets a wire that
has already occurred in the suffix. This follows by induction in
the reading order. The first use of a wire may occur in an
internal cycle provided another wire in that cycle has been used.

We may shrink event supports as before, keeping each retired man and
at least two men on every internal cycle. Suppress any singleton
departures so formed. Require that every internal cycle still meets
a previously used wire. Also require that the resulting suffix
\emph{on its own} admits a choice of directed cycles and paths with
no return of partners, starting with distinct partners arbitrarily
named. The unmodified suffix satisfies both requirements.
The second requirement concerns only the verification. The order on
the men's wires defines the upper bound, so the directed transfers
need not agree with the original ones. Write $c$ for the cost of
the resulting sequence, each internal cycle contributing its size
and each path its size minus one.

\begin{proposition}[computer-assisted, \code{halves/prefix.cpp}, \code{small.cpp}]\label{oh-th:genuine}
The bounds in Proposition~\ref{oh-th:shortbridge} hold if each cell
independently satisfies one of the earlier sufficient conditions
or admits such a reduction to $c\le15$. In particular, it suffices
that every cell have at most fifteen additional pairs.
\end{proposition}

\begin{proof}
It remains to treat a cell with at least three internal cycles in
its suffix and $h(X)>120$. Let $t$ be the cost of $H$ and
$V=E(X)$. We have $V\ge h(X)$, since the full-domain condition
forces all departures into the filter and hence every remaining
internal cycle. This remains true after the reduction. If
$t\ge49$, the original suffix costs at most seven, already covered
by Proposition~\ref{oh-th:shortbridge}. Also $t\ge32$ by the ordinary
prefix calculation. Hence
\[
  32\le t\le48,\qquad 7\le c\le\min(15,56-t).
\]
Shrinking gives a majorant $Q$ by the same injection of filter
decisions as before. In particular $Q(X)=V$. Put
$R(D)=\min(Q(D),m_{|D|})$, using $m_8=268$ and the smaller
bounds in Section~\ref{oh-sec:low}. This is a cap on the true
rectangular counts, which need not be attained by the majorant.
Then $h\le R$ and $R(X)=V$. Write $\Phi^*$ for $\Phi$ with
$P(6,u)$ in place of $M(u)$. The finite calculation below gives
\[
                    \Phi^*(R)+V^2\le87{,}416.
\]
This is exactly the sufficient test with cap $248$ and coefficient
one. Every unit of unreduced suffix cost counts a different additional
pair. The assertions follow by the endpoint calculation.
\end{proof}

\textbf{Coverage of directed suffixes:}
We specify the finite argument in detail. Choose a reduction of
minimum cost and fix a witnessing directed sequence. It suffices
to test sequences in which deleting any one nonretiring participation
fails to preserve the two requirements above, retaining at least
two men per cycle. For this rejection test simply skip the deleted
man in the directed order. This need not detect every reducible
sequence, since every detected reduction suffices to certify
nonminimality.

The routine \code{original} in \code{halves/small.cpp} chooses a
subset of previously used unretired wires, a number of fresh wires,
and a retiring wire for a path. For a cycle it fixes the least
participant first, and for a path it starts at the retiring man.
It permutes the other participants, naming fresh wires consecutively
in their order of appearance. Any directed sequence can be renamed
this way. In particular, the first man of a cycle is already used
since every cycle meets an earlier support and all fresh names are
larger. No cyclic starting point is lost. The empty prefix starts
with the identity assignment. Carry the old partner of each man to
the next, closing the cycle for an internal event and discarding
the final partner on a path. The entry written to the retired
man is unused. Reject a repeated partner. The search ends on an
internal cycle, with enough cost reserved to accommodate the
required minimum of three such events. All paths after that
cycle were already suppressed.

\textbf{Following the single deletions:}
At each step maintain every alternative obtained by one permitted
deletion so far. Advance each old alternative with the same new
event and also try each permitted deletion in that event. Discard
an alternative if it incurs a return or an internal cycle misses
all wires used earlier in that alternative. Initial names are the
same in both histories. A path reduced to a singleton still retires
the same man, without adding any used wire. At every stopping
point the existence of even one surviving alternative certifies
nonminimality. The number of alternatives is at most the cost, as
a path offers at most its size minus one deletions and an internal
event offers at most its size.

There is also an early rejection rule. The unretired wires in the
two histories are identical, including wires never used. Index
the current partners in either history by their current holders.
For an unretired man $i$ and an unretired holder $j$, let $L_{ij}$
record whether $i$ has ever visited the woman currently held by $j$.
If $L'$ for an alternative is entrywise at most $L$ for the
candidate, every continuation avoiding returns in the candidate
avoids returns in the alternative. Indeed identify the current
women by their holders. The same future transfers move or discard
corresponding women together, and the old forbidden pairs of
the alternative form a subset under this identification.
This is the test in \code{continuation}.

If the same unretired wires have already been used in both histories,
this alternative also preserves all future activation requirements,
so the branch is discarded. Otherwise, when just one used wire
$y$ is missing from the alternative, its next occurrence must be
an internal cycle with $y$ as its only previously used member in
the candidate. If it never occurs, the deletion works. If the next
use is a departure or a cycle with another previously used member,
activation holds in the alternative and the discrepancy disappears.
The program records this obligation in a bit mask. Distinct
outstanding wires require distinct future cycles, each costing
at least two. When less than two cost units remain the only
possible completion is to stop, so any surviving alternative
already excludes a minimal word. These rules discard no minimum
reduction.

As a check, every enumerated suffix uses at least five wires. On
$a$ wires the first path retires one man and one woman, each
incident to just one of the initial or subsequently introduced
pairs, leaving at most $(a-1)^2$ other pairs. Thus
$a+c\le (a-1)^2+2$. For $a\le4$ the only remaining possibility
is $a=4,c=7$, which would entail a path followed by three swaps
on the three remaining wires. That forces a return.

\textbf{Ordinary prefix envelopes:}
The program \code{halves/prefix.cpp} generates the file \code{w8}. It uses the same
ordinary layer calculation and subdomain bounds as
Section~\ref{oh-sec:shortbridge}. It retains all $381{,}647$ keys
with cost at most $48$ and upper full entry greater than $120$.
Each binary record consists of a byte for cost, two group code
bytes, a zero high byte for the full entry, then the $256$ upper
entries in mask order. They fit in bytes by the bounds on proper
domains and the maximum $217$ at these costs. An envelope may cover
several genuine prefixes, each after a relabeling. Sorting per
cardinality is invariant under this relabeling, and the direct
test below includes all placements. All subsequent tests use only
records with $t\le56-c$.

\textbf{Majorization with caps:}
For the $a$ touched labels, compute the source lists
$\mathcal B_C$ as in Section~\ref{oh-sec:shortbridge}, retaining only
the cardinality of each source, with multiplicity. For each
nonzero list retain also $|C|$. Sort the list of these rows to
obtain the signature. The largest destination size is $a$ since
the full row is nonzero. For one such row and outside cardinality
$r$, pair in decreasing order the first $\binom{8-a}r$ entries
of the sorted prefix vector at each indicated source size
plus $r$, and sum. Let the resulting decreasing list be
$z_1,\ldots,z_l$, with partial sums $Z_j$ and $Z_0=0$.
At destination size $k=|C|+r$ use the successive differences of
\[
                        \min(Z_j,jm_k),\qquad 0\le j\le l.
\]
Indeed the $j$ largest true capped entries sum to at most both
arguments. These differences decrease, by concavity. The code
uses an equivalent running carry. Any excess above $m_k$ is
carried to the next slot before taking its minimum with $m_k$.
Concatenate the lists at each destination size, pad by zeros and
sort. The resulting vector weakly majorizes $R$ separately at
each size. Thus the test with increasing convex powers and
top sums remains valid. In particular, clipping individual
entries of an uncapped sorted majorant without the carry would
not be justified by this argument.

The program first tests a coordinatewise maximum of the sorted
eligible prefix vectors. For unsuccessful tests it descends a
binary partition of the records at each cost. Every internal node
uses the coordinatewise maximum among its descendants. The split
coordinate and threshold affect speed only. Each leaf represents
equal sorted vectors and saves the entire list of original records.
The signature permits reuse of this sorted test and of the
resulting list of unresolved leaves.

\textbf{Exact placements:}
For every unresolved leaf, every underlying record and every
directed word with that signature, iterate all ordered injections
of the $a$ touched labels into the eight prefix positions.
For each injection apply the filter recurrences directly to
the unsorted envelope, then cap the resulting entries and test
$\Phi^*(R)+V^2$. The word and placement are fixed at this point,
so entrywise caps are valid. The assertion is checked as
$2\Phi^*(R)+2V^2-174832\le0$. There are at most seven internal
cycles and at most one choice per path at a prescribed terminal
mask. Hence each row has at most $128$ sources with multiplicity.
The sums, carries and capped scores fit in signed $32$-bit integers.
Assertions must remain enabled in both C++20 programs.

\subsection{Arbitrary interaction between the four cells}
\label{oh-sec:lift}

This subsection and the next prove parts (a) to (c) of Theorem~\ref{thm:halves}.

The difficulty with applying the two preceding cell arguments to long
histories is that deleting participations makes a return of partners
possible. Testing all extensions of every small history would also
require recovering a chronology that the reduced history has forgotten.
We use a directed multigraph to retain the necessary information. When
its bound is too large, an obstruction to realizing that graph specifies
where at least one deleted participation has to go.

\textbf{The remaining range:}

Work in one cell. The previous tests suffice for at most two internal
cycles after $H$, for $h(X)\le120$, and for the original suffix of cost
at most fifteen. Here and below the suffix omits trivial paths and
paths after the last internal cycle, as in Section~\ref{oh-sec:genuine}.
Write $C$ for the cost of this original suffix. In the remaining range
\[
              16\le C\le24,\qquad 32\le t\le56-C,
              \qquad 120<h(X)\le V=E(X).
\]
The upper bound on $C$ follows from the ordinary calculation, since
$t<32$ gives $V\le120$. Retain all eight departure decisions, including
the suppressed paths as singleton retirements. A suppressed path
after the last cycle only relaxes the conditions. It is enough to
control the original suffix with these terminal singletons.

Delete nonretiring participations subject to two requirements.
Each internal cycle retains at least two participants, and at its
occurrence it uses at least one wire touched earlier in the reduced
suffix. Keep every retiring participation. In this section there is
\emph{no} test of genuineness when making these deletions.
Choose a reduction of minimum cost $c$ under these rules. We call
it a kernel. It retains the internal cycles, at least three, and
needs a nontrivial path, so $7\le c\le24$. For this kernel and
every intermediate restoration of cost $s$ we may use the prefix
envelopes with
\begin{equation}\label{oh-eq:reserve}
              t\le56-\max(16,s).
\end{equation}
In particular, the lower bound sixteen concerns the original word.
The argument never charges sixteen pairs to a seven-cost kernel.

\textbf{A graph for the boundary table:}
Use one vertex per internal cycle and one per retirement, including
singletons. Use one source per input man, with one edge to his first
vertex. All further edges link consecutive uses of a man. A cycle
of size $p$ has $p$ incoming and $p$ outgoing edges. A retirement of
size $p$ has $p$ incoming and $p-1$ outgoing edges. The graph is
acyclic and may have parallel edges. Its cost is the sum of the
outdegrees of its event vertices.

For a filter $F$ of event vertices let $R(F)$ be its retirement
vertices and $B(F)$ the sources whose first vertex belongs to it.
The associated table is
\begin{equation}\label{oh-eq:port}
            Q(D)=\sum_{F:\,R(F)=D} E(B(F)).
\end{equation}
To see this, fix the decisions after $H$. A prefix filter may use
a wire precisely when its first event in the suffix is in $F$.
The remaining choices are exactly its filters supported on these
wires. Every original assignment gives a choice counted here.
Even after shrinking, each decision is still recorded at its original
vertex. The original supports reconstruct the local assignment
from those decisions, including decisions now recorded at singleton
paths. Deleting a participation shortcuts a wire, so it preserves all
old filters and can only enlarge their allowed source sets.
Conversely, restoring a participation can only decrease this bound.
Each cycle is reached from a retirement. Thus $Q(X)=V$.

The correspondence between incoming and outgoing edges of a vertex
is immaterial in \eqref{oh-eq:port}. We may even rename the sources and
the retirement vertices independently when computing the sorted
majorant, since we range over all incoming placements and only use
output cardinalities. This observation justifies the symmetries
in the enumeration. It makes no assertion about preserving actual
partner transfers under those symmetries.

\textbf{Enumerating kernels:}

Immediately before an event, call its active wires old if previously
used in the reduced suffix and fresh otherwise. Minimality gives the
following rules.
\begin{enumerate}
\item A nontrivial path has only fresh participants apart from
possibly the retiree. Any other old participant could be dropped
without changing which wires have been used afterwards.
\item A cycle contains at least one old wire. If its size exceeds
two, it has exactly one old wire, since any second old wire could
be dropped. A swap has one or two old wires.
\item Each fresh nonretiring wire of a path, and each fresh wire
of a cycle of size above two, must next occur in a cycle where it
is the only old wire. Otherwise removing it at its first occurrence
preserves every requirement. A path left with only its retiree
becomes a singleton. An unused wire with this obligation also
contradicts minimality. Distinct outstanding obligations require
distinct future cycles, each of cost at least two.
\end{enumerate}

The program \code{halves/kernels.cpp} ignores singleton retirements until
the end. Use layers of increasing height in the graph of the remaining
events. Within a layer the events are disjoint. Each event after
the first layer touches the preceding layer. These conditions are
necessary for a height order and commuting disjoint events into it
does not change the tests above. At the start of each layer group
the available old wires by their last vertex and whether the third
rule applies to them. These wires are free outgoing edges at the
same vertex with the same obligation. Permuting their continuations
leaves the directed multigraph unchanged up to vertex names.
Sort the layer by the ternary code for the numbers taken from these
groups, then by the number of fresh wires, then by the path flag.
Use the first available members in each group. Name fresh wires
consecutively, a fresh retiree first. This constructs a representative
of every required graph by induction over the layers. The program
branches both on ending a layer and continuing it. When a new event
is still needed it reserves at least two cost units, since a path
of cost one would itself require a later cycle.

\textbf{First numerical test:}
A source list for each output mask, as in Section~\ref{oh-sec:genuine},
can be stored as a polynomial whose coefficient at $z^j$ counts
the input masks of size $j$ with multiplicity. Start with $1$ on
the empty set of wires. When an event on $B$ introduces $j$ fresh
wires, its inclusion in the filter is possible only for $B\subseteq D$.
It adds $j$ sources to the old list for $D$ restricted to the old
wires. Exclusion contributes the old list at $D\setminus B$ unless
the retiring label is in $D$. This is exactly the earlier recurrence.
All mask sizes through eight fit in nine fields of seven bits.
Indeed there are at most eleven cycles. On the seven wires remaining
after the first path their width is at most three. A partition
into three chains, allowing empty chains, gives at most
$5\cdot5\cdot4=100$ choices for their decisions, since the sum of
the chain lengths is at most eleven. The decisions on paths are
fixed by the mask. The same bound holds during the calculation.

Apply the sorted majorization with carry of
Section~\ref{oh-sec:genuine} to the coordinatewise maximum over
the allowed prefixes in \eqref{oh-eq:reserve}. Test
\[
                 2\Phi^*(R)+2V^2\le174832 .
\]
Here $R$ denotes the capped table in that section and the test
uses its majorant. If inconclusive, output the word for the next
calculation. A positive excess at this stage is only an upper
estimate.

\textbf{Local obstructions and restoration:}

Two types of vertex sets $W$ are used as witnesses that more
participations are needed.
\begin{enumerate}
\item Two cycles sharing at least two direct edges, with total
size at most five. One is a swap. After a swap both men have met
both women. If those two wires run directly to the next cycle,
both men need distinct outside partners, impossible in a cycle
of size at most three. Reverse time for a swap at the other end.
\item Three cycle vertices with at most three entering edges,
counting sources and all edges from outside the set. For efficiency
the checker only looks for such triples that are intervals between
two comparable vertices in the current graph.
\end{enumerate}

For the second obstruction, cut the wires at the boundary of $W$.
Treat each entering segment as a separate man and give each a
distinct initial partner. Follow the actual transfers at the three
vertices on these segments. If a segment leaves the set, keep its
last assignment and leave it idle. Even when a physical wire or a
partner reenters, a new identity on reentry only removes equalities.
A repeated partner on one uninterrupted segment would be a genuine
return in the original word. We would therefore have a genuine word
of three cycles on at most three men, which is impossible. This
argument does not require the triple to remain an interval when
other edges are restored.

\begin{lemma}\label{oh-lem:restore}
If such a graph comes from a genuine suffix, a witness can be
addressed by restoring one incidence of one of the following forms.
Subdivide an edge $a\to z$ by a vertex $u$, where either $u\in W$
or both $a,z\in W$. Reject a subdivision that would create a cycle
in the directed graph.
\end{lemma}
\begin{proof}
Fix the genuine suffix and the implicit continuation of each wire.
Every current edge represents a segment of that wire in the
original, possibly with deleted incidences. Unless some participation
at a vertex of $W$ was deleted, or some edge internal to $W$ conceals
a deletion, the same local obstruction persists in the original.
Restore any one such participation. Its vertex is $u$, and the
current edge along that wire is $a\to z$, where $a$ may be an input
source. This yields precisely the indicated subdivision. Acyclicity
holds by the original order. The restored participation need not
alone remove the obstruction. The argument can be repeated.
\end{proof}

The existence of this restoration is invariant under isomorphism
of the directed graph. For parallel edges the resulting multiplicities
are the same whichever copy is used. Thus no enumeration of hidden
wire continuations or of all possible chronological interleavings
is required.

\textbf{Completing the calculation:}

The program \code{halves/lift.cpp} takes each forwarded word, constructs
its multigraph and appends the singleton retirements. At a graph
of cost $24$ with a witness it stops, since no further participation
can be added. Otherwise it evaluates \eqref{oh-eq:port} by enumerating
upper sets in topological order. Including a vertex forces all its
successors. Record the number of entering source edges in the set
and the mask of its retirements. The former is at most the size
of the latter by summing indegree minus outdegree over the upper
set. In fact $|R(F)|$ equals $|B(F)|$ plus the number of edges
entering $F$ from event vertices outside $F$. Isolated source--singleton pairs are set aside and handled
as outside labels. This yields exactly the source cardinalities
needed by the sorted test. Even the crude bound of $2^{11}$ choices
per fixed retirement mask gives carry at most
$70\cdot 2^{11}\cdot217<32\,000\,000$.

An independent count by layer multisets in \code{halves/count\_layers.py}
reproduces the kernel totals at each cost. It keeps group sizes,
obligations and membership in the preceding layer, with no wire
names. Before each layer, groups with identical data are individually
indexed. Forgetting their order between layers preserves counts
because reindexing bijects the available multisets of new events.
This count omits the early test for the cost of outstanding obligations.

If necessary the program descends the prefix tree of
Section~\ref{oh-sec:genuine}, with reserve \eqref{oh-eq:reserve}.
A passing bound finishes the graph. If the test is still
inconclusive at a leaf of that tree and the graph has no witness,
the program reports an unresolved case. Otherwise it chooses one
witness and visits every subdivision in Lemma~\ref{oh-lem:restore}.
When an edge starts at $a$ and ends at $z$, exclude $u$ equal to
or reachable from $z$ and $u$ equal to or preceding $a$. These are
exactly the directed cycle tests. An edge starting at a source
needs just the first test.

\begin{center}\small
\begin{tabular}{@{}lr@{}}
\toprule
Stage & Records or visits\\\midrule
Kernel tests, including possible extra cases & 74,231,872\\
Forwarded to the graph calculation & 163,209\\
Graph visits including roots and repeated visits & 1,256,272\\
Visits requiring subdivision & 66,013\\
Impossible at the cost limit & 374,249\\
Unresolved cases & 0\\\bottomrule
\end{tabular}
\end{center}
The outputs are \code{results/halves\_kernels.out} and \code{results/halves\_lift.out}.
We verified the forwarded scores with a second program,
\code{halves/compare\_kernel\_scores.cpp}. This uses explicit upper sets
and clipped cumulative sums. It reproduced the scores of all
$163209$ forwarded words using $10467199$ upper sets. This second
calculation checks their scores. Coverage of the search relies on
the generation and restoration arguments above.

\begin{proof}[Proof of Theorem~\ref{thm:halves}, parts (a) to (c)]
Suppose a cell in the remaining range failed the required bound.
One minimum reduction appears in the kernel test up to graph
isomorphism. It must be forwarded since the sorted test is an
upper bound. Fix this cell's genuine suffix throughout. At every
stage a passing score would bound its rectangular counts. If a
witness remains, Lemma~\ref{oh-lem:restore} supplies a child still
obtained by deletions from that suffix. The cost increases by one
and cannot exceed $24$. It follows that an unresolved case would
have been reported. There were none.

Each such cell thus satisfies $\Phi(h)+V^2\le87416$ with cap
$248$. Together with the preceding cell bounds this gives the
mixed-term estimate and both endpoint comparisons of
Subsection~\ref{oh-sec:shortbridge}. In particular the two limits are
\[
 51824+2\cdot268^2=195472,\qquad
 51824+268^2+268\cdot248=190112 .
\]
The examples in that subsection attain them. With exactly one missing pair the count is below $190{,}112$ by part (d), proved in Subsection~\ref{oh-sec:equality}.
\end{proof}

\textbf{A test on visited partners alone:}

The result also applies to many profiles that do not specify the two
orders on their complete lists. Label each side by two classes.
On a visited pair put bit zero for equal classes and one otherwise.

\begin{proof}[Proof of Corollary~\ref{cor:bits}]
The first matching implies equal numbers of men and women of each
class. The last implies that each class has size eight on either
side. Give men their chronological and women their reverse
chronological orders on visited names. Complete each list by
putting the unvisited names of each class at the bottom of that
class and ranking the classes in the prescribed opposite orders.
All ideal matchings remain stable. A visited pair cannot block by
the history representation, and an unvisited pair is always last
among the two classes at one endpoint and below all visited partners
there.

Every unvisited pair remains absent from the stable family. At the
endpoint that gives its class priority, the first visited name
in preference order is preferred to this pair. Take the initial
ideal matching if this endpoint is a man and the final one if a
woman. Both endpoints strictly prefer that matching to the
unvisited pair. This rules out a second stable matching containing
the pair, by opposition on alternating cycles. Now apply
Theorem~\ref{thm:halves} and the maximal-chain injection (Proposition~\ref{prop:cost}).
\end{proof}

One can test the hypothesis by giving each initial couple a bit.
The terminal permutation must join opposite bits, so it must have
only even cycles. Try the two alternating colorings on each cycle
and check monotonicity along every personal history. The two
orientations of the entire coloring are equivalent. Even cycle
lengths alone do not verify monotonicity.

\subsection{Equality forces a single round of crossing swaps}\label{oh-sec:equality}
One can now recover the exact structure at the upper bounds, even
though the hypothesis in Theorem~\ref{thm:halves} permits crossings
to be interspersed with internal changes. We prove parts (d) and (e) of that theorem.

\begin{proof}[Proof of Theorem~\ref{thm:halves}, parts (d) and (e)]
The endpoint comparison assigns each cell a cap $a=268$ if the
prefix cost is $56$ and $248$ otherwise. A cell treated by
Section~\ref{oh-sec:low} has strict slack, so it cannot occur.
Ordinary equality requires all four caps to be $268$. Deficient
equality requires exactly one cap of $248$, since a second such
cap strictly reduces the sum of endpoint products.

For each cell with cap $268$ the other cap at its endpoint gives
a ratio at least $248/268=62/67>37/40$. A cell with cap $248$
has ratio $268/248>1$. These ratios strictly exceed the
corresponding coefficients in the mixed bound. Consequently
$V=a$ in every cell, and the actual endpoint counts must exhaust
these values too. The order-eight prefix bounds through cost
$53$ are at most $238$ (output of \code{halves/seven.cpp}). Hence each prefix has
cost at least $54$. With at most two units left, no internal
cycle can have a nontrivial departure predecessor. It would
require at least one unit for a path and two for a cycle.

Now $h\le E$ entrywise in each cell. If a path retiring $x$
also uses $y\ne x$, every feasible set containing $x$ must contain
$y$ since the retirement of $y$ follows on that wire. In particular
$X\setminus\{y\}$ is infeasible. The same exclusion holds for
two labels of the same crossing cycle. Either exclusion forces
$\Phi(h)<\Phi(E)$, since every seven-set occurs with coefficient
one in $C_7$ and $E$ is positive everywhere. This contradicts
equality. Each crossing therefore has exactly one path per cell,
all singletons. It exchanges the partners of one man from each
side, and every man crosses exactly once.

In the leading cells any internal change is before the crossings
on the men it involves. The reverse holds in the trailing cells.
The chain history can thus be reordered as stated. Its support
is the original support. Since $h(X)=V$, every ideal of the local prefix occurs in the
full-domain projection. Thus each pair visited there is locally
stable. Singleton crossings add no other pairs inside the cells
beyond those at the prefix endpoints. The order-sixteen split bound
(Theorem~\ref{thm:split16}) and the injection into ideals imply equality of the
families. Apply Theorem~\ref{thm:equalitydeletion}, which at sixteen allows
four arbitrary genuine children of order eight. This gives the
remaining conclusions. Every step of a maximal chain of stable matchings moves the partners along a single rotation, every rotation occurs once on every maximal chain, and each man meets his stable partners in the same order on every maximal chain (Section~\ref{sec:sixteen}). So the events of the history and its event order do not depend on the maximal chain, and parts (d) and (e) hold for every maximal chain.
\end{proof}

\subsection{Two-wire slots with missing internal swaps}\label{oh-sec:blank}

Take a genuine projected history $P$ on eight slots. Replace each
slot by two wires. Each projected event sends the pair of partners
held in each participating slot to the next slot of its cycle,
allowing an arbitrary bijection at each transfer. This gives two
copies of the cycle, or one cycle twice as long. At each visit
of a slot, including its first and last visits, optionally swap the
partners of its two wires. The resulting history is genuine. A
given partner group visits a slot only once, and each of its
members changes wires there at most once.

Draw an edge between consecutive projected events on each slot.
Call it blank if the intervening visit has no internal swap.
Use ordinary undirected connectivity on just the blank edges.

\begin{theorem}[two-wire slots; computer-assisted, \code{halves/gaps.cpp}]\label{oh-th:blank}
Suppose that every component containing a blank edge consists of
at most 10 projected events, all of them swaps. The doubled
history has at most $195472$ ideals, and at most $190112$ if a
pair is missing. These bounds are attained. There is no restriction
on the number of omitted initial and final swaps, or on the number
of separate components. If $J(P)<268$, the stronger bound $190096$
holds even at full cost.
\end{theorem}

\textbf{Two projected ideals:}

Label the decisions at a projected event by a two-bit state.
Use $11$ for both copies taken, $00$ for neither, and a single
one for a partial decision. A single longer cycle only permits
$11$ and $00$. Write $F,E$ for $11,00$. At a visit the incoming
state must dominate the outgoing state bit by bit in the local
wire labels. At a blank visit this is the only constraint. At
an intact visit, both states cannot be partial. Indeed a selected
outgoing copy requires the internal swap, which in turn requires
both incoming copies. The swap decision is unique except at
$F\to E$, which has two choices. Use an incoming $F$ at the
start and outgoing $E$ at the end.

For an upper bound take two untwisted copies at every event.
To justify this, first fix the full, empty and partial statuses.
Adjacent partial statuses on a blank edge impose a bijection
between their two possible choices. At most two choices remain
in each connected component of partial events, including isolated
events. Untwisted copies realize both choices in every component
by giving the same bit to all members. All other constraints and
factors depend only on the statuses. In the untwisted case each
bit gives an ideal of $P$. Sum over ordered pairs of ideals,
forbidding adjacent partial events on intact edges and inserting a
factor two for every intact $F\to E$ visit.

\textbf{Filling a component:}

We show that the untwisted sum cannot decrease on filling all
omissions. First restore any missing initial and final swaps.
This is monotone directly from the endpoint weights.

Consider one connected component of blank edges. Fix every event
state outside the component. Each boundary edge is intact. An
incoming state other than $F$ forces the inside endpoint empty,
and an outgoing state other than $E$ forces it full. Propagate a
forced full state backwards and a forced empty state forwards.
If these conflict the old contribution is zero. Otherwise the
remaining free vertices form a convex subword. Indeed a path
between free vertices cannot meet a forced vertex. Nor can it
leave and reenter through fixed outside states, since the exit
requires $E$ outside and the reentry requires $F$ outside.
The free subword is therefore a genuine history on at most eight
slots. Every entering link carries $F$ from outside it and every
exiting link carries $E$ to the outside.

Filling edges between forced vertices can only increase their
weight, as can filling edges at the ends of the free subword.
It remains to compare two sums on this subword with intact ends,
one with the remaining blanks and one without. If the subword
is smaller, apply induction on the number of vertices in the
component, treating its blank components successively. If no
vertex was forced, the blank set is connected and spans the whole
subword. The finite calculation below proves the comparison for
exactly that case. Single vertices require only the endpoint rule.

\textbf{Finite comparison for connected omissions:}

The input for the local sum is an acyclic directed graph on $v$
swaps, with edges the successive incidences on each slot. Each
vertex has two incoming and two outgoing links counting the
endpoints. Parallel internal edges are impossible since two swaps
consecutive on both slots would return a partner. An induced
interval of $k$ vertices with $e$ internal edges uses $2k-e$
slots, because each slot's occurrences there are consecutive.
On $p$ slots there are at most $\binom p2$ swaps, and at most
two when $p=3$ by no return.

The program \code{halves/gaps.cpp} generates graphs by increasing
height, sorting predecessor masks within each height. This
includes a labeling of every graph since the masks at a height
use only vertices of smaller heights. A predecessor set has at
most two vertices and takes only available outgoing links.
The bound of eight slots applies to every prefix, as the number
$2k-e$ cannot decrease when adding a vertex. The program applies
the preceding event limits to principal ideals and to every
interval between two comparable vertices, and discards graphs
with fewer than $v-1$ edges. The remaining graphs may include
unrealizable ones.

For each graph test every connected spanning set $B$ of blank
edges. For an ordered pair of ideals the vertices in their
intersection are full, those outside their union empty, and all
others partial. The set of edges joining two partial vertices
must lie in $B$. For a surviving term the exponent of two counts
the incoming free ends at empty vertices, the outgoing free ends
at full vertices, and the internal full-to-empty edges outside
$B$. Compare the sum with the same sum at $B=\varnothing$.
All comparisons pass. The output \code{results/halves\_gaps.out} gives
the graph counts, numbers of connected sets, failures and
largest ratios rounded down to millionths. There are at most
$4^{10}$ ordered pairs, and each term has weight at most
$2^8$ since a full-to-empty transition occurs at most once on
each slot. Thus the sums fit in signed 32-bit integers. Ratios use
64-bit integers.

\textbf{Conclusion:}

With every visit intact the partial events are an antichain
among the minimal events outside the ideal of full events.
Selecting such an event of arity $a$ replaces $a$ pure factors
of two by two choices, a relative factor $2^{1-a}\le1/2$.
Thus the sum is at most $2^8 A_P(3/2)$, where $A_P$ counts
antichains by size. The minimal sets outside ideals range over
all antichains. The order-eight tail bounds (computer-assisted, program \code{halves/tails.cpp}, output \code{results/halves\_tails.out}; they imply the bound $A_P(x)\le1+28x+114x^2+100x^3+25x^4$ for $x\ge1$, which is the main theorem of Abdul-Hadi (2026b) and is also in his note \code{weighted-proof.md} of 15 December 2026)
are $(268,267,239,125,25)$ for sizes at least zero through
four, attained simultaneously by XOR. The first two tails each
lose $268-J(P)$, and their coefficients in $A_P(3/2)$ are
$1,1/2$. Since $J(P)<268$ implies $J(P)\le254$, this gives
\[
 J\le195472-2^8(3/2)14=190096.
\]

When $J(P)=268$ the order-eight case of Theorem~\ref{thm:equalitydeletion} and its proof give
the XOR incidence diagram. In detail each of the four size-four
parts has the three-round diagram of XOR, and its terminal
pairing in common crossing labels is the same in all four.
This determines all successive-event links up to permutation,
including the end links. The untwisted sum is therefore the
count for a doubled XOR word with the corresponding optional
swaps. Use Theorem~\ref{thm:doubled} with the original omissions. A missing
pair in this case is equivalent to an omitted swap by the cost
identity. Ordinary XOR and its first-swap deletion give equality
in the two bounds of Theorem~\ref{oh-th:blank}.

\subsection{Successive doublings with omissions at every scale}
\label{oh-sec:weighted}
Continue the construction of Section~\ref{oh-sec:blank}. Start with
any genuine eight-slot history and double repeatedly. Take arbitrary
bijections at the transfers. There is no requirement that the two
copies of an event remain separate.

\begin{theorem}[repeated doubling; computer-assisted, \code{halves/weighted.cpp}]\label{oh-th:weighted}
At each doubling suppose each component containing a blank
internal edge consists of at most 8 projected events, all swaps.
The final genuine history on $n=8\cdot 2^k$ wires satisfies
$J\le I_n$, and $J\le I_n-D_n$ when any pair is missing.
Both bounds are sharp. At the last doubling the component size
limit may instead be ten if each component uses at most eight slots.
\end{theorem}

The number of omissions can grow with the order. The proof keeps
a discount from one omission while passing through any number
of further doublings.

\textbf{A weighted comparison:}
Write $A_P(x)$ for the antichain polynomial and $X_m(x)$ for its
XOR value at order $m$. Set $x=1+t$ with $t\ge0$ and $r=1+x$.
Compute $A_P(x)$ by assigning each event a full, marked or empty
state, of weight $1,t,1$ respectively. A nonempty event requires
every predecessor full. For a fixed ideal of full events, the
marked events can be any subset of the minimal events outside,
giving the formula.

Consider this calculation on the doubled history $W$ of a projected
word $P$ on $m$ slots. At a projected vertex call the two copies
full if both are full, empty if both are empty and partial otherwise.
A joined cycle in a marked state counts as partial. Use $F,E$
for the full and empty statuses. On intact visits partial statuses
cannot be adjacent, and the $F\to E$ factor is now $r$.
Indeed the internal swap may be full, marked or empty in that
case. On blank visits every nonempty outgoing coordinate needs a
full incoming coordinate.

Sum first over projected statuses. Full vertices form an ideal,
as do full and partial vertices together. A partial vertex
without a partial neighbor contributes at most
$L=r^2-2=2+4t+t^2$, the sum over the seven possible partial states
of its two copies. A single joined cycle contributes only $t$. In a marked state
it requires both incoming coordinates full and cannot supply a
nonempty outgoing coordinate, so it has no partial neighbor.
In a connected component of at least two partial vertices, an
edge between partial vertices forces exactly one coordinate full
at its source and exactly one nonempty at its target, identified
by the transfer labels. At an intermediate vertex these coordinates
coincide. Thus there are at most two coherent orientations in the
component. Its sources may choose the other coordinate empty or
marked, its sinks may choose the nonempty coordinate full or
marked, and intermediate vertices are determined. Its factor
is at most $2x^c$, where $c$ counts sources and sinks.
Untwisted copies attain all these bounds together.

In the untwisted sum select at most one visit for a discount:
if intact, multiply its pure $F\to E$ term by $4/5$, and if
blank leave it unchanged. We claim that filling all blanks cannot
decrease this discounted sum. For end visits the new pure factor
is at least $4r/5\ge1$. For internal components apply the
conditioning argument of Section~\ref{oh-sec:blank}, fixing also
the individual copy states outside. An intact boundary with
a nonfull incoming vertex forces the inside one empty, and
likewise for the reverse requirement. A discount on a visit
involving a forced vertex is either constant or becomes an
end discount in the free subword. Thus it suffices to test
connected spanning blank sets with the discount in every
possible location, including on an intact link and at an end.

The program \code{halves/weighted.cpp} generates the directed graphs
as in Section~\ref{oh-sec:blank}. A connected component on $v$
vertices uses at most $v+1$ slots, so the checks through eight
vertices suffice at every market size. Enumerate nested ideals
of full and nonempty projected events. Using the partial-component
factors above, compute the sum $Z_B$ for blank set $B$ without
discount. For each link $e$ compute also its pure contribution
$M_B(e)$, defined as zero when $e$ is blank. Test coefficientwise
in $t$ that
\[
 5(Z_\varnothing-Z_B)\ \ge\
 \max\{0,\ M_\varnothing(e)-M_B(e)\}
\]
where the maximum is taken separately in each coefficient.
The checks pass. The polynomials use degrees through 24.
Indeed there are at most eight vertices contributing degree
two each and at most nine pure transitions. If any vertex is
partial it uses a slot with no pure transition, leaving at most
eight such transitions. Without partial vertices the degree is
at most nine. The sums at $t=1$ are bounded by
$3^8 7^8 3^9$, so the tested integer arithmetic fits in
signed 64 bits. The diagnostic ratios alone use a wider product.

After filling, the partial vertices form an antichain among
the minimal events outside the ideal of full events. Each
partial vertex of arity $a$ changes the weight by a relative
factor $L/r^a\le L/r^2$. It follows that
\begin{equation}\label{oh-eq:weighteddouble}
 A_W(x)\le r^m A_P(2-2/r^2).
\end{equation}
If the selected visit was blank, retain the $1/5$ loss on all
terms pure at that visit. This applies to a full or partial
set of omissions, since selecting a blank leaves the starting
sum unchanged.

For a final doubling with a component of nine or ten vertices
on at most eight slots, only $x=1$ without a discount is needed.
The unweighted comparison of Section~\ref{oh-sec:blank} applies on
the slots of that component. The discount is used only before
a subsequent doubling.

\textbf{Transmission:}

For XOR the inequality \eqref{oh-eq:weighteddouble} is an equality
without omissions. Indeed every arity is two, and intact visits
make all choices at partial vertices independent. With
$r_b=I_b/I_{b/2}^2$ for $b\ge2$ we have
$r_{2b}=3-2/r_b^2$ for $b\ge2$ and $r_2=2$.
Consequently $I_b^m X_m(r_{2b}-1)=I_{bm}$ for dyadic $m,b$,
by repeated doubling or induction on $m$.

If $b=2^k\ge2$ and the initial count is below $268$, applying
\eqref{oh-eq:weighteddouble} from the last doubling backwards gives
$J\le I_b^8 A_P(r_{2b}-1)$ for the initial word $P$.
The tail argument above gives a loss of at least
$14(r_{2b}-1)I_b^8$. This suffices since
\[
 D_{8b}/I_b^8=(D_b/I_b)r_{2b}^3 r_{4b}.
\]
At $b=2$ the right side is $20.9375<21$, and at $b=4$
it is below $11$. For $b\ge8$ it is bounded by
$(20/268)3^4<7$.

Suppose the initial count is maximal. Until the first omission
the projected incidence diagram is the XOR diagram, possibly
with disjoint sets of simultaneous swaps identified into single
vertices. Each joint vertex of arity $2c$ represents $c$ XOR
swaps. The incidence links, including the two kinds of end links,
remain individually identified. This holds at eight by the
order-eight case of Theorem~\ref{thm:equalitydeletion} and its proof. In an intact doubling each old link
gets its own new swap. At an old vertex each copy attaches
once to each incoming and outgoing link's new swap. Hence a
copy of a joint vertex represents the corresponding copies of
its constituent swaps. If both copies join, take their union.
This proves the description inductively. In particular the
diagram before any omission has full cost.

At the first omission let the projected order be $m$, and let
$b$ be the multiplier from all subsequent doublings. If $b=1$,
split the joint projected vertices into their XOR constituents
in the untwisted two-ideal sum of Section~\ref{oh-sec:blank}.
Each constituent receives the same two-bit state as its old
vertex. This injects the assignments with all visit weights
unchanged into the doubled XOR calculation with the same
omissions. Theorem~\ref{thm:doubled} gives the desired bound.

If $b\ge2$, the later doublings give the upper bound
$I_b^{2m} A_W(r_{2b}-1)$ where $W$ is the first word with an
omission. In its weighted comparison mark one omission and fill
all blanks. Split any joint projected vertex into its XOR
constituents, giving each the same projected status. All pure
factors and the discount are preserved, and $L^c\ge L$ for
partial vertices. Hence with $d=2b$ the upper bound becomes
\[
 I_d^m\left(X_m(r_{2d}-1)
       -\tfrac15 X_{m,\parallel v}(r_{2d}-1)\right),
\]
where $v$ is the selected XOR visit. Here $X_{m,\parallel v}$
counts antichains in the region incomparable with a marker
inserted at $v$. Indeed a pure visit forces all predecessors of
the marker full and successors empty, leaving just that region.
All partial groups there have their usual weight.

Finally
\[
 I_d^m (D_d/I_d) X_{m,\parallel v}(r_{2d}-1)\ge D_{dm}.
\]
For $m=1$ this is equality. For $m=2h$ and a visit in a leading
half, restrict to patterns with the middle crossing and all later
events empty. The other leading half contributes
$X_h(r_{2d}-1)=I_{dh}/I_d^h$. Induct in the affected half and
use $D_{2dh}=I_{dh}D_{dh}$. Reverse for a trailing visit.
Since $d\ge4$ gives $D_d/I_d\le1/5$, the retained loss suffices.
The no-doubling case is the order-eight bound. XOR and deletion
of one first swap at the final step give the stated sharpness.

\subsection{Arbitrary omissions at every scale of a doubling}\label{oh-sec:iterate}
This subsection proves Theorem~\ref{thm:iterate}.

The restriction in this subsection is on the starting word alone.
We use Theorems~\ref{thm:treereflect} and~\ref{thm:roundloss}. A routing permutes the continuations at
each event among its participating wires. The incident links
between events, as a multiset, are unchanged, so the ideal count
is invariant. A routing need not preserve physical genuineness.

Give the routed wires a balanced binary tree. At each event on a
wire record the set of depths at which the event meets both
children of the node on the path to that wire. A record passes if
every interval of $a$ entries involving $s$ distinct depths has
$a+1\le 2^s$. Say the seed passes if some routing and some tree
make all records pass.

A doubling replaces each slot by two wires. At each projected
event transfer the partners of each participating slot, as a pair,
to the next slot of the cycle, by an arbitrary bijection. The
transfers give either two disjoint cycles or a single longer one.
At each visit of a slot, including the first and last, independently
insert one swap of the pair or none. As in Subsection~\ref{oh-sec:blank},
genuineness is preserved. A partner group visits a slot only once
and inside a visit each member changes wires at most once.

In particular this applies to the entire iterated class starting
with XOR. On its ordinary binary tree the depths are the ruler
sequence. The running sums of the successive coordinate flips in
this sequence are distinct, proving the interval test. Equivalently
one can start from a single wire, since passing is preserved in
each doubling. The latter formulation allows arbitrary omissions
and arbitrary transfer bijections also through order eight.
No hypothesis about the connected components of blanks occurs
in the theorem.

\textbf{Inheritance of records:}
A routed original wire gives two routed descendants. In each of
the two disjoint copies the wire can follow the chosen original
continuation because the copy contains one wire from each
participating slot. If the two copies join, choose the same
continuations in the longer cycle. Inside a pair visit follow
either bijection. Extend the tree by replacing each leaf by a
pair. The two records above each old wire retain every old entry
on the old depths, and between entries and at the ends they
may insert a new deepest entry. A joined cycle can also include
the deepest depth at an old entry. In an interval containing $a$
old entries on $s$ old depths the new length plus one is at most
$a+1$ if the new depth is absent, and otherwise at most
$2(a+1)$. This proves inheritance, including intervals with
$a=0$.

Let the deficit of a record at order $m$ be $d=m-1$ minus its
number of entries. It is nonnegative by the test. Each descendant
has deficit $2d+e$, where $e$ is the number of omitted visits on
the routed parent trajectory. In particular all deficits increase
under further doubling when positive. The sum of the deficits
is exactly the missing-pair count of the physical history, since
the cost is the total number of incidences.

\textbf{A quantitative consequence of tree reflection:}
For $n\ge8$, let $N_1$ count records of deficit exactly one and
$N_2$ those of deficit at least two. We use
\begin{equation}\label{oh-eq:shortiterate}
       J\le I_n-D_n\bigl(0.22 N_1+0.313 N_2\bigr).
\end{equation}
Indeed tree reflection bounds $J$ by the geometric mean of the
counts of $n$ uniform words, one per record. In a uniform word
an entry means a simultaneous event on each coset of the span
of the listed coordinate vectors. The sharp prefix comparison
bounds the count by $I_n$ and, for a deficit at least $q=1,2$,
by $I_n-L_n(q)$, where
\[
 L_8(1)=51,\quad L_8(2)=84,\qquad
 L_{2m}(q)=I_m^2-(I_m-L_m(q))^2\quad(m\ge8).
\]
These are the losses of the final $q$ positions in the XOR prefix
formula. Below half length the participation bound suffices,
since the half-length prefix has $I_{n/2}^2$ ideals and the
upper-half prefix bound is increasing.

For either loss put $x_m=L_m/I_m$ and $y_m=L_m/(mD_m)$.
Then $x_{2m}\le3x_m/4$ since $I_{2m}/I_m^2\ge8/3$, and
$y_{2m}=y_m(1-x_m/2)$. Thus $y_{128}(1-2x_{128})$ is a lower
bound for every $y_m$, by bounding the product loss in the
tail by $\sum_{j\ge0}(3/4)^jx_{128}/2$. For $q=1,2$ the
two rational lower bounds exceed $0.2289,0.3135$ respectively,
as checked by \code{halves/iterate.py} (output \code{results/halves\_iterate.out}). Taking the arithmetic mean
gives \eqref{oh-eq:shortiterate}.

\textbf{Reduction to sparse final omissions:}
The upper bound without deficiency is immediate. An omission
strictly before the last doubling gives two positive deficits
when made and therefore at least four final deficits of size at
least two. This gives the stronger claim by
\eqref{oh-eq:shortiterate}. The case without doublings is the
order-eight bound ($M_8=268$ and Theorem~\ref{thm:main}). Hence suppose there is at least one
doubling and all omissions occur in the last one. A visit with
an omission contributes two short records on its routed
trajectory. Three affected parent trajectories suffice by
\eqref{oh-eq:shortiterate}. Two also suffice if one has at least
two omissions, since $2(0.22+0.313)>1$. The only remaining
possibilities are no omissions, all omissions on a single
routed trajectory, or two omissions in total.

\textbf{An unweighted filling argument:}
Here we show directly that in all these remaining cases the
ordinary, undiscounted filling inequality holds. It is valid
on routed trajectories as well as physical slots.

At order $2m$ give the projected vertices the statuses full,
empty and partial according as both, neither or just one of
their copies is taken. A joined cycle cannot be partial.
For an upper bound allow both copies everywhere. Statuses
are nonincreasing along links, in the order full, partial,
empty. An intact visit forbids partial statuses at both ends
and gives two choices at a full-to-empty transition, one
otherwise. An omitted visit, called blank, allows neighboring
partial statuses but ties their two choices by a bijection.
So each connected partial component has at most two choices.
Use a full predecessor at every initial end and an empty
successor at every final end. Restore blank end visits first,
which only increases the upper sum.

Normalize by $2^m$. A pure crossing (full to empty) costs
$1/2$ on a blank link and one on an intact link. Each partial
component contributes $2^{1-h}$, where $h$ is the sum of its
arities less its number of internal links. In fact partial
statuses on each routed trajectory form an interval, using
one of its normalization factors, and each internal link
counts one repeated incidence. These rules depend only on
link endpoints.

If all blanks are on one trajectory, each nonsingleton
partial component is a directed segment of $k\ge2$ vertices
there, with weight at most $2^{-k}$. Replace its first
vertex by full and all its remaining vertices by empty.
External predecessors were full and external successors
empty. This is admissible after filling, and the first link
is the only newly pure blank crossing. At such a resulting
crossing one can have either an original pure crossing,
contributing $1/2$, or for each $k\ge2$ at most one such
segment. Their total factor is at most
$1/2+\sum_{k\ge2}2^{-k}=1$. This proves the comparison
by summing over preimages. The same argument works for two
vertex-disjoint blank links or two consecutive blank links
on a directed path, since no other blank link is incident
to an interior vertex in these cases.

Two parallel blank links allow one nonsingleton component,
of mass at most $1/2$ compared to the unit mass after
replacing its vertices by full and empty respectively.
The unchanged preimage costs $1/4$. For two links with a
common tail replace any nonsingleton component by a full
tail and empty heads. A head outside that component is
already empty, since it follows the partial tail. Thus both
links are pure crossings afterwards. The possible preimages
have total factor at most
$1/4+2(1/4)+1/8=7/8$, from the unchanged statuses, the two
possible pairs, or a triple. A common head follows by reversal.
This proves the unweighted comparison in every remaining case.

\textbf{Conclusion:}
When the seed has $J<268$, use the preceding comparison on
the last doubling. With all visits intact only isolated partial
vertices can occur. Each such vertex has relative weight at
most $1/2$ and the possible partial vertices are the minimal
vertices outside the full ideal. Thus the upper bound at
order $2m$ is $2^m A_P(3/2)$ for the projected word $P$.
At all earlier intact doublings use the weighted comparison
\eqref{oh-eq:weighteddouble}, which requires no test of blank
components when all visits are present. With $b=n/8$ and
$r_d=I_d/I_{d/2}^2$ this gives
$J\le I_b^8 A_{\rm seed}(r_{2b}-1)$. The order-eight tail
bounds of Subsection~\ref{oh-sec:blank} and $J(\mathrm{seed})\le254$ (Theorem~\ref{thm:spectrum8}) give a loss from $I_n$
of at least $14(r_{2b}-1)I_b^8$. This exceeds $D_n$, since
\[
 D_{8b}/I_b^8=(D_b/I_b)r_{2b}^3r_{4b}
\]
is $20.9375$ at $b=2$, below $11$ at $b=4$ and below $7$
thereafter.

When the seed has $268$ ideals, use instead the original
omissions. Theorem~\ref{thm:equalitydeletion} at order eight identifies
the seed incidence diagram with that of XOR. In each intact
doubling a visit creates one swap on the corresponding link,
and at each copy of an old event there is one attachment to
each incoming and outgoing link's swap. Consequently the
projected diagram before the last doubling is XOR with
possible identifications of simultaneous vertices, retaining
every separate link. This also follows by the argument in the proof of
Theorem~\ref{oh-th:weighted}. Prior to the first omission the
cost is full. In the final unweighted comparison allow
untwisted copies, and split any identified vertices into
their XOR constituents, all receiving the same pair of bits.
This injects the upper sum into the doubled-XOR calculation
with exactly the original omissions, preserving every visit
factor. Theorem~\ref{thm:doubled} gives the
sharp deficient bound when any omission occurs. Ordinary
XOR and deleting one initial swap in the final doubling
attain the two bounds.

\section{Proofs for families near an aligned family}\label{app:overlap}
This appendix proves Theorems~\ref{thm:overlap}, \ref{thm:nextcount}, \ref{thm:near16} and~\ref{thm:subfamily} and Corollary~\ref{cor:gap16}.

\subsection{Robustness of the aligned families}\label{ov-sec:stableoverlap}

Let $\mathcal A$ be an aligned family of order $n$ (Section~\ref{sec:manylists}): the ideal matchings of a genuine history whose event order is that of the XOR history. Since its event order is that of the XOR history (by Theorem~\ref{thm:equalitydeletion} every recursive history with $I_n$ ideals is of this kind), its four child histories, oriented inwards at the bridge, have the same binary tree on the bridge labels, and each consists of aligned swaps recursively down to size two. Write $\mathcal F$ for the ideals after one initial or terminal swap is deleted. Fix the labels, including the initial assignment; the statements allow arbitrary reroutings realizing the indicated genuine histories.

A cover $e<f$ of swaps means that no event lies strictly between
the two. Call two ideals an exposing pair for $e$ if the second
adds just $e$ to the first. For a cover it adds just $e,f$.
For any fixed swap or cover, the exposing pairs are disjoint as
pairs of ideals. Their number is the ideal count in the region
incomparable to the specified event or both events. Indeed all
strict predecessors outside the specified set must be taken and
all strict successors must be omitted. No predecessor can be
a successor since the specified set is convex.

\begin{lemma}[exposures; proved by hand, base case checked by \code{overlap/overlap.py}]\label{ov-lem:exposures}
Every swap and every cover in the full history has at least
$D_n$ and $D_n/2$ exposing pairs respectively. After one outer
deletion the respective lower bounds for $n\ge8$ are $D_n/2$
and $2D_n/5$.
\end{lemma}
\begin{proof}
Use the induction at a bridge of order $2m$. The inward boundary
$f_m(T)$ counts ideals in an aligned child taking all events
incident to the wires of $T$. It is $I_m$ on the empty demand.
For nonempty $T$ it is the product of the two child functions on
the two halves by complete reach. In particular if $x\in T$, the
membership of its sibling $y$ is immaterial. Requiring either
forces their common last swap.

First consider the full history. For a swap or cover wholly
inside a child, take all crossing swaps omitted for a leading
child and all taken for a trailing one. The other child on that
side contributes $I_m$ choices. The induction starts with one
swap at two. A bridge swap at label $x$ has
\[
 q_m=\sum_{T\subseteq[m]\setminus\{x\}}
             f_m(T\cup\{x\})^2 f_m(T^c)^2
\]
exposing pairs. The set $T$ specifies the other selected crossing
swaps. Both demands contain $x$. Factoring the two child functions
into halves therefore gives $q_m=q_{m/2}I_m$ since in the other
half the sum is the ordinary aligned count at order $m$.
Thus $q_1=1$ gives $q_m=D_{2m}$.

Every cover linking the bridge to a leading child uses the last
swap at $x$ in that child. Its other wire has the sibling label
$y$. The exposing pairs for the cover correspond exactly to
the terms with $y\notin T$ in $q_m$. In the smaller ideal of
an exposing pair for the bridge, remove that last child swap too.
This is permitted precisely when $y$ is omitted, since its only
outgoing links are to the two bridge swaps. Conversely insert it
back. Neither factor in the sum changes on toggling $y$, giving
$q_m/2$. Reverse for a trailing child. There are no other covers.

Now put the deletion at the initial end. An initial deletion
inside a leading child changes only its empty demand, since any
nonempty demand forces the deleted event in the completed child.
This leaves the bridge exposure formulas unchanged for $m\ge4$.
The terminal swap in the leading child used for a link to the
bridge is distinct from the deletion. Deleting a minimal vertex
creates no new cover among the others. For internal exposures in
the affected child use its deleted-case bound and $I_m$ choices
in the other child. On the other leading side use the full bound
and $I_m-D_m$ choices in the affected child. Since
$D_m/I_m\le20/268$ for $m\ge8$, these estimates suffice. In a
trailing child the full estimate applies directly. For the
deleted base at eight the minimum numbers are $10$ for a swap
and $8$ for a cover, checked in \code{overlap/overlap.py} by counting
ideals in the indicated incomparable regions. All aligned histories have the event
order of the XOR history, which is transitive on the initial swaps, so one representative suffices.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:overlap}]
In either case fewer ideals are absent than the lower bound for
every single-swap exposure. For each swap a retained exposing pair gives the
same comparison sign to the two men, and the opposite sign to
the women, by stability on its alternating four-cycle. The four
personal edges in this comparison are independent of the exposing
ideal. Whenever a cover has a retained exposing pair, its signs agree. These
two swaps share a man, and only one man, since otherwise they
would force a return. Their net change is a single cycle on three
men. The two men changing just once must prefer the same endpoint.

Each adjacent pair of full layers decomposes into squares.
In a square the two lower swaps $P,Q$ have as their only immediate
successors the two upper swaps $R,S$, which have just these two
immediate predecessors. This follows for the XOR representative
because any two consecutive masks are distinct nonzero masks.
Adding them separately and together to any wire gives the other
three wires in the square. The isomorphism of the event orders transports
this property to every aligned history.

Consider an exposing pair for $P<R$. Its smaller ideal contains
$Q$, and its larger ideal omits $S$. Thus both contain all outside
predecessors of both lower events and neither contains any outside
successor of either upper event. Keeping the outside fixed gives
all seven ideal choices
\[
 \varnothing,\quad P,\quad Q,\quad PQ,\quad PQR,\quad PQS,\quad PQRS.
\]
For instance $Q$ can be removed from the smaller ideal since its
two immediate successors are absent. Similarly $S$ can be added
to the larger one. Distinct exposing pairs give disjoint sets of
seven ideals because their outside choices differ.

If six or more of these choices are retained, all four signs agree.
Indeed the cover comparisons use the four pairs from $P,Q$ to
$PQR,PQS$. If a choice $P$ or $Q$ is missing, the other connects
one lower event to both upper events. Should the lower signs
disagree, the coordinatewise better and worse choices of men between
the assignments for $\varnothing$ and $PQ$ would yield both $P,Q$,
stable by lattice closure. The comparisons using the recovered
matching force agreement, a contradiction. Here the two lower
swaps are disjoint so their better and worse choices are independent.
The same argument with $PQ,PQRS$ works if $PQR$ or $PQS$ is
missing. The loss of any other one choice leaves all four
comparisons intact.

In the full case the number of lost matchings is less than
$D_n$, and in the deleted case less than $D_n/2$. These bounds
are strictly below twice the number of square contexts once the strict
inequality on losses is applied, by
Lemma~\ref{ov-lem:exposures}. Thus each intact square has a context
with at least six choices retained. An outer deletion damages
one square. If it removes $Q$, each of its two surviving covers
has at least $D_n/2$ exposures, since all old exposing pairs
already contained $Q$ and project to exposing pairs after
deleting it. Reverse for deletion of an upper event. This proves
agreement along every cover.

The cover graph is connected since the
leading halves are linked by the bridge and every trailing swap
connects back to it. This holds after deleting an outer swap as
well, since the next full layer still meets every wire and the
bridge joins the two leading components. Consequently the visited
lists are forced up to simultaneous reversal. Each visited pair
appears in the retained matchings by the single-swap exposures.
With full support this recovers the entire profile up to reversal,
which preserves the ideal family by reversing the history.

In the deleted case orient time so that men prefer their earlier
visited partners. Consider an absent pair of the deletion family
that occurs in $\mathcal S$. In every retained matching exactly one
endpoint wants this pair, by opposition on the alternating cycle
through it. Its two endpoints cannot participate in one swap,
since they would have been matched before or after that swap.
If the new partner is inserted at an internal position of a visited
list, the retained exposing pair at that transition changes the
preference test at one endpoint alone, a contradiction. Hence one
endpoint ranks the pair first and the other last.

The retained matchings jointly realize all visited partners. Their
coordinatewise best and worst assignments for men are therefore
the two old endpoint matchings, both stable by lattice closure.
If a new edge is first for its man, take the men's better matching
of a stable matching using it and the old initial matching. Every
changed man must receive a new edge. If last for its man, take the
worse matching with the terminal matching instead. At least two
men must change. Only the two missing pairs are available, so both
must appear, with identical orientation. They exchange their women
at the deleted end only, since at the opposite end neither man has
either of those two women. This last assertion follows from the
full swap at the deleted end, where the men encounter both women
and cannot encounter them earlier or later. Thus the new lists are
exactly those restoring the outer swap, and chronological
realization gives the completed family. If neither edge occurs in
$\mathcal S$, demote both to last at both ends. This retains all of
$\mathcal S$ and gives precisely the deletion family.
\end{proof}

Both strict thresholds are necessary. An outer deletion gives an
overlap of $I_n-D_n$ with the full family. For two different
initial swaps in the same initial quartet, the two deletion families
have intersection $I_n-3D_n/2$. Indeed deleting a minimal event
amounts to retaining the ideals containing it, with the initial
assignment adjusted. Omitting either initial swap forces that
quartet to remain before its second layer, leaving just the other
initial swap optional there. Exactly half of the $D_n$ ideals
omitting one therefore omit both. The families have different
missing pairs and equal size, so neither is contained in the other.

\subsection{The next attainable count near an aligned family}
\label{ov-sec:gap}

First observe that every non-endpoint pair in $\mathcal A$
belongs to at least $3D_n/2$ matchings. Indeed the two successive
swaps of its man bracketing that pair form a cover. Consecutive
layers in an aligned history form squares as in the preceding
proof. For the cover $P<R$, each of the at least $D_n/2$ disjoint
square contexts contributes the three ideals $P,PQ,PQS$ using
this pair. Thus any pair missing from $\mathcal S$ must be an
endpoint pair in $\mathcal A$. The common matchings must take
its initial swap or omit its terminal swap. They therefore belong
to the corresponding deletion family $\mathcal F$. By
Theorem~\ref{thm:overlap}, $\mathcal S\subseteq\mathcal F$.
The proof there also forces all orders of visited names up to
simultaneous reversal.

\begin{lemma}\label{ov-lem:twoends}
In an aligned family of order $2m\ge4$ with one initial deletion,
fix one of the two pairs missing after deletion. On the trajectories
of its two endpoints choose one event $i$ on either trajectory
and one event $j$ on the other. If any ideal takes $i$ and omits
$j$, at least $D_m^2$ do.
\end{lemma}
\begin{proof}
At four the assertion is integrality. For $2m\ge8$ write
$A,B$ for the leading children, with the deletion in $A$.
Both endpoints start in $A$, and after the bridge one endpoint
is in each trailing child $C,D$. At any event of a full aligned
block of order $s$, at least $D_s$ ideals take it and at least
$D_s$ omit it by Lemma~\ref{ov-lem:exposures}. In a deleted block the
corresponding bound is $D_s/2$ for $s\ge8$ and also for $s=4$,
where $D_4/2=1$.

If both events are in $A$, omit the bridge, apply induction and
use all $I_m$ choices in $B$. This gives
$I_mD_{m/2}^2\ge D_m^2$. If both are trailing, take the whole
bridge and use the two independent full children. If $i$ is
leading and $j$ is at the bridge or later, omit the bridge and
use $I_mD_m/2\ge D_m^2$ choices. If $i$ is a bridge event and $j$
is trailing, take the whole bridge, again with enough choices.

It remains that $i$ is at the bridge or later and $j$ is at the
bridge or earlier. Let $S$ be the bridge labels forced taken by
$i$, and $U$ those forced omitted by omitting $j$. They are
nonempty and disjoint. Each is a node of the common binary tree,
possibly a singleton. To see this, in a full oriented child the
output cone of an event at or before its middle layer is the
whole child. Such an event reaches a middle swap, then both
trailing children, each of complete reach. For a later event
recurse in its trailing child. The same assertion holds after
deleting a minimal event in $A$, since this changes no comparisons
among the remaining events. Reverse for input cones.

Consider the smallest tree node containing both $S$ and $U$.
Its two children have size $a$. Select all labels on the
$S$ side and none on the $U$ side. One may carry out the count
by repeatedly using nonempty demand factorization. Indeed every
ancestor down to and including this node contains a selected and
an unselected label, so all four inward demands are nonempty
there. Each factorization forces the earlier part in its inward
orientation and leaves the two terminal children independent.
The constrained events, unless at the bridge itself, descend into
the indicated sides by their cones. The deletion lies outside
these terminal pieces, since the first factorization in $A$
already forces its entire leading part.

On the $S$ side both leading pieces are forced and the two
trailing pieces are free except for requiring $i$. On the $U$
side both trailing pieces are omitted, and the two leading
pieces are free except for omitting $j$. There are at least
$I_aD_a$ choices on each side, also valid for $a=1$ when
the bridge decisions suffice. This gives $D_{2a}^2$.
Moving up one level from a node of size $k$, the independent
sibling of size $k$ contributes $I_{2k}$ by the full aligned
comparison identity, summing over all its bridge choices.
Since $I_{2k}\ge I_k^2$, induction up the tree gives $D_m^2$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:nextcount}]
Read the history from the deleted end, without changing the profile. Either sex may prefer earlier partners.
Every visited pair occurs in $\mathcal S$. With the forced orders
on visited names, the only possible blocks of a matching in
$\mathcal F\setminus\mathcal S$ are the two unvisited pairs.
For either pair to block, one endpoint must have passed a
transition $i$ and the other must not yet have passed a transition
$j$. A threshold making one endpoint never interested gives no
blocks. If it is always interested, the other must be never
interested since every visited partner of that other endpoint
occurs in $\mathcal S$. The endpoint preferring earlier partners supplies the inclusion threshold. Thus a nonempty blocking set has two
internal thresholds. Lemma~\ref{ov-lem:twoends} gives at least $D_m^2$
excluded matchings, as required.

For attainment use a deletion of an initial swap in XOR and start
with chronological preferences on the deletion family. Insert
one missing pair so its man prefers it just to his final visited
partner, and its woman prefers it precisely to her visited
partners up to but excluding the partner received at her first
change strictly after the bridge. Keep the other missing pair
last at both ends. The man wants the new pair exactly when his
last event is taken. This forces all bridge swaps by complete
reach. The woman then wants the pair exactly when her first
change in the other trailing child is omitted. Those two extreme
events each have exactly $D_m$ choices on the specified side, by
the outer deletion count. Thus exactly $D_m^2$ old matchings
are blocked. Since $D_m^2<D_{2m}/2$, Theorem~\ref{thm:overlap}
applies even before deficiency is known. A full aligned completion
is impossible since the inserted pair has internal ranks and the
other missing pair is last on both lists. Hence there are no
new stable matchings. This proves attainment.
\end{proof}

\subsection{A robust opposite-order theorem at sixteen}\label{ov-sec:near}

\textbf{Estimates at the four cells:}

We first establish the following assertion for the representing
profile itself.

\begin{lemma}[computer-assisted, \code{overlap/export.cpp}, \code{upper.cpp}, \code{overlap.py}, \code{beyond.cpp}, \code{exceptions.py}]\label{ov-lem:near}
If an opposite profile at order sixteen has more than $187432$
stable matchings, every restricted cell has more than $120$
stable matchings. If the profile also has a missing pair, its
stable family is contained in one of the two families of
Theorem~\ref{thm:near16}.
\end{lemma}

\begin{proof}
We use the cell estimates of Appendix~\ref{app:halves}
(Propositions~\ref{oh-th:shortbridge} and~\ref{oh-th:low}), the weighted comparison of
Lemma~\ref{lem:weighted16}, and Theorem~\ref{thm:equalitydeletion} at order eight. Here are the exact inputs and the conventions on
their boundaries.

Take the maximal chain through the pure leading and trailing points
as in the proof of Theorem~\ref{thm:halves}. Read the leading cells forwards
and the trailing cells backwards. Index the departures by a common
eight-set $X$. In each cell let $h(S)$ be its rectangular count
on the labels still present, zero for infeasible sets. Thus $h(X)$
is the restricted stable count and $h(\varnothing)=1$. Write
$A,B$ for the leading cells and $C,D$ for the trailing ones. The
stable count $N$ is
\[
 \sum_{S\subseteq X}h_A(S)h_B(S)h_C(S^c)h_D(S^c).
\]
The two endpoint contributions are bounded by $VW+YT$ where these
letters are upper bounds for the full-set cell counts, in order.
For each cell let $H$ be the genuine internal prefix consisting
of internal cycles with no nontrivial departure predecessor.
Its cost $t$ counts all its participating men with multiplicity.
Write $E(S)$ for its filter count supported inside $S$.

Use the following rule for the cap $a$ and value $V$ of cell $A$,
and likewise for the other cells. If $h(X)\le120$, use
$(a,V)=(248,h(X))$. Otherwise use $V=E(X)$, with $a=268$ when
$t=56$ and $a=248$ when $t<56$. In each case $h(X)\le V\le a$.
A cell containing a globally missing pair has cap $248$.
Write
\[
 Z(f,g)=\sum_{\varnothing\ne S\subsetneq X}f(S)^2g(S^c)^2.
\]
For cells with opposite presence sets the estimates of
Appendix~\ref{app:halves} give
\[
 Z(h_A,h_C)\le51824+\alpha_a(a^2-V^2)+\alpha_c(c^2-Y^2),
 \qquad\alpha_{248}=1,\quad\alpha_{268}=37/40.
\]
Here $c$ is the cap of $C$. For a low restricted count this uses
the one-cell bound $2167303/30 < 25912+248^2-120^2$ with the actual
opposite table. The other case uses the prefix and suffix bounds.
If both cells have no internal cycle after the prefix, $h\le E$
entrywise, by replacing the departures by singletons. For two such
prefix tables the weighted comparison gives the same estimate with
both coefficients $1/2$ and caps assigned by cost alone.
In particular a cap-$268$ cell has $t=56$, so uses only singleton
departures and admits the ordinary estimate. No cost remains for
a nontrivial path or an extra cycle.

The mixed contribution is at most
$\tfrac12[Z(h_A,h_C)+Z(h_B,h_D)]$. With caps $a,b,c,d$ we get
$N\le51824+ab+cd$ from the first estimate, since
\[
 2(ab-VW)\ge (b/a)(a^2-V^2)+(a/b)(b^2-W^2)
\]
and each coefficient dominates the one required. With two or more
caps at $248$ this gives at most $185152$. If all caps are $268$,
the first assertion is immediate and there is no missing pair.

Thus assume just one cap $248$, in cell $A$ after exchanging the
two directions and relabelling if necessary. Use the ordinary
comparison on $B,D$ and the estimate of Appendix~\ref{app:halves} on $A,C$.
Put $\delta=190112-N$. Direct expansion gives
\[
 \begin{split}
 \delta\ge{}&
 \tfrac12(V-W)^2+\tfrac14(268^2-W^2)-200\\
 &+\tfrac12(Y-T)^2+\tfrac3{80}(268^2-Y^2)
                         +\tfrac14(268^2-T^2).
 \end{split}
\]
Here $200=(268-248)^2/2$. The threshold requires $\delta<2680$.
Exchanging $C,D$ freely, if any of $W,Y,T$ is at most $245$, the
right side can be made at least $(268^2-245^2)/4-200>2680$. Also
$V>120$, since the first line alone is at least
$268^2/4-V^2/2-200$ by completing the square in $W$.
This proves the first assertion.

Consider the full-cost sorted upper vectors of the finite weighted
comparison. Only $20$ of the undominated vectors have full entry
at least $246$. Among these, every pair gives an upper bound of
$51824$ for $Z$ or less, by sorting each cardinality in decreasing
order and matching it against the complementary cardinality in
the same order. Thus $Z(h_B,h_D)\le51824$ since both are bounded
by ordinary prefixes with full entries at least $246$.
This improves both $1/4$ coefficients in the display to $1/2$.
Exchanging $C,D$ as necessary shows $W,Y,T>254$, since
$(268^2-254^2)/2-200>2680$.

By Theorem~\ref{thm:spectrum8}, each of $W,Y,T$ is
$268$, since the only other full-cost counts above $248$ are
$250$ and $254$. The prefixes are individually aligned. Write
their ordinary boundary tables in the presence-set convention,
the complement of the demand used in the proof of Theorem~\ref{thm:equalitydeletion}.
Such a table is $268$ on $X$. On proper subsets
it is the product of the two quartet values, each $10$ for a full
quartet, $2$ for a proper subset containing a sibling pair, and
$1$ otherwise. There are $\binom73\cdot3^2=315$ such tables.

Suppose cell $A$ has an internal cycle after its prefix. Some
nontrivial path retiring $x$ is a predecessor of this cycle.
The cycle precedes the retirements of two different men $y,z$
on its wires. Neither is $x$. Thus feasibility of $S$ implies
$x\in S\Rightarrow y,z\in S$, since presence means the retirement
was omitted. For the $B,D$ sum we may restrict to these same sets.
Maximizing over both dominating trees gives $Z(h_B,h_D)\le43784$.
This saves a further
$(51824-43784)/2=4020$, impossible. Hence $h_A\le E_A$.

If the three trees of $B,C,D$ differ, choose the name $D$ so
that $B,D$ differ. The largest $Z$ of distinct trees is $47000$.
Use the ordinary comparison on $A,C$ to obtain
\[
 \delta\ge\tfrac12(268-V)^2+\tfrac14(248^2-V^2)
                -200+(51824-47000)/2.
\]
At $V\le246$ the right side is at least $2701$. Thus in this
case $V\ge247$. The finite check below excludes $247$ altogether.

\textbf{A linear test on the remaining prefix:}

Suppose first the three trees agree, with common table $p$.
Including endpoints, we have
\[
 N\le L(E_A)=\sum_{S\subseteq X}E_A(S)\,p(S)p(S^c)^2 .
\]
Sort the two vectors $E_A(S)$ and $p(S)p(S^c)^2$ separately in
decreasing order within each cardinality, then take their inner
product. This upper bound by rearrangement is independent of the
choice of $p$. For $V\le238$ it is at most $187432$, verified on
all $2129$ undominated sorted upper vectors for deficient ordinary
eight-wire prefixes from the weighted comparison. Only the full
entry is clipped at $238$. Prefix costs through $53$ give at most
$238$ for $V$, by the bounds of \code{halves/seven.cpp}.

For $t=54,55$ the interval $239\le V\le247$ needs a new finite
check. Lower the retention threshold in the order-eight shape
calculation from $248$ to $239$. Every genuine history is covered
by the forward upper vectors and a reverse path through the keys.
Specifically, on extending a path backwards, apply all its fixed
layer updates to the predecessor upper vector, intersecting with
the recorded upper bounds at later keys. All updates are monotone,
so a branch with full entry below $239$ can be dropped. At a path
to the root, reconstruct the event supports and evaluate their
exact table, starting at one everywhere and updating at a block $U$
by
\[
 E'(S)=E(S\setminus U)+\mathbf1[U\subseteq S]E(S).
\]
The path counts above $238$, before testing realizability,
are $600$ at $240$, $164$ at $241$, $1056$ at $242$ and $88$
at $248$. In particular there is no record at $247$. Among the
$1820$ records below $248$ exactly $316$ survive the sorted
linear test. These are the counts before and after testing for
at least one genuine routing.
\[
\begin{array}{c|rrr|rrr}
 &\multicolumn{3}{c|}{\text{before routing}}&
   \multicolumn{3}{c}{\text{after routing}}\\
 t&240&241&242&240&241&242\\ \hline
 54&120&12&96&24&0&0\\
 55&48&8&32&0&0&0
\end{array}
\]

For coverage, the canonical layer construction permutes wires with
the same latest event. This leaves the directed links between
events unchanged, and can relabel the final free ports. A filter
uses a wire precisely when it contains its last event. Thus the
sorted table and the sorted linear test are invariant under these
choices. To test existence of genuine transfers, start with a
distinct partner on each input. On each wire carry the current
partner and the set of all partners seen by its man. Every surviving
record uses only swaps and triples. Test the unique swap or both
orientations of a triple, rejecting an already seen partner. Then
permute the updated records arbitrarily among that event's outgoing
ports before continuing. This covers all hidden permutations along
each path. The search visits $34258852$ nodes.

The $24$ surviving records at $V=240$ are the exceptional case.
Every such record consists of seven layers of swaps, with just
the third layer short by one swap. Its ordinary table coincides
on every proper subset with a unique tree table. We check these
properties in \code{overlap/exceptions.py}. Since the other three trees
agree in this branch, the same tree is required here as well.
An outsider would give a mixed term at most $48072$ by direct
enumeration, insufficient even at $V=248$.

For $V=248$ Theorem~\ref{thm:equalitydeletion} at order eight
gives an aligned history with one initial or terminal swap deleted
in the direction of the prefix. For a terminal deletion the sorted
bound on $Z(E_A,E_C)$ is $44376$ by deleting a terminal swap of XOR.
The XOR event order is transitive on terminal swaps, so this
one calculation suffices. Together with $Z(E_B,E_D)\le51824$ it
gives a loss of at least $3724$.

An initial deletion leaves every proper entry unchanged since even
one demanded output forces the deleted event. If the four completed
trees differ and can be paired into two opposite mismatches, each
paired square sum is at most $47000$, enough for a contradiction.
Otherwise three are the same and the fourth is an outsider. Indeed
each of the two opposite pairings must have a matching pair of trees,
and these two matches share a cell. By enumeration the largest mixed
term for one outsider is $48072$, giving at most $186360$ in total.
All four completed trees thus agree.

In both surviving cases a nontrivial path retiring $x$ and touching $y$ requires
$x\in S\Rightarrow y\in S$ in the appropriate reading. The same
implication holds for labels in one crossing. This excludes terms
of total weight at least $2680$ from the aligned mixed sum, for
any distinct $x,y$. In the opposite reading the excluded weights
are the same by complementation. Thus every crossing has one
singleton path in each cell. It is a swap between the two groups.
The leading prefixes may be ordered before all these swaps and
the reversed trailing prefixes after them, by commuting disjoint
events. This gives either the aligned history with one outer
deletion, or the exceptional split history with the three
aligned children and one of the $24$ records. The stable family
injects into its ideals by the chain construction, with each
matching equal to the corresponding ideal assignment. In the
exceptional case the ideal count is
$240\cdot268+268^2+51824=187968$.
This proves the lemma.
\end{proof}

\textbf{Stability of the exceptional case under erasures:}

For each exceptional record, attach the three aligned children
given by its unique tree and form the split history. The program
\code{overlap/exceptions.py} verifies that the cover graph is connected
and that the minimum numbers of exposing pairs for a swap and
a cover are respectively $4288$ and $1608$. These checks use the
event links alone, since the alignment identifies the terminal
ports through the tree. Rerouting the exceptional record merely
permutes those labels and the corresponding tree. By the proof of Theorem~\ref{thm:equalitydeletion}, the event orders of the other three aligned children admit any
boundary tree isomorphism, so one attachment suffices.

Suppose a profile shares more than $187432$ members with this
ideal family. Fewer than $536$ members are lost. Thus a retained
exposing pair exists at every swap and every cover. As in the proof
of Theorem~\ref{thm:overlap}, the visited lists are forced up to
reversal, and every visited edge occurs. Only two pairs are missing
from the history. If either occurred in the profile's stable family,
both would have to occur together at an end, exchanging their two
women from the corresponding old endpoint matching.

This exchange is impossible. Orient the history so the short layer
is third from the start. Its first two layers inside the exceptional
child consist of two independent quartets, and the third has both
its unused men in one quartet, as checked on the $24$ records.
These are the only men who miss a woman, since every other man
takes part in all fifteen layers. Within their quartet the first
two full pairings differ and hence the second swaps are across
the first pairs. The one third-layer swap must join men from the
same first pair. Otherwise a man's new partner would come from
his own first pair's two women, both already seen. Consequently
the two unused men are the other first pair and have already met
each other's initial women. Their terminal women are in the
opposite half, disjoint from the women of the two missing pairs,
which belong to the leading cell. These arguments depend only on
the first two layers' incidence and the location of the short
layer, so they hold under any genuine routing. Neither end can
supply the exchange. Demoting both absent pairs therefore shows
that the entire stable family lies in the exceptional ideal family.

\begin{proof}[Proof of Theorem~\ref{thm:near16}]
Let $e$ be a missing pair of $\mathcal S$. In the representing
opposite profile the cell containing $e$ has more than $120$
restricted stable matchings by Lemma~\ref{ov-lem:near}. They cannot
all use $e$, since removing a fixed pair gives an injection into
the stable family on seven couples, of size at most $85$ (Jo, 2026b). Choose a restricted stable matching omitting $e$
and extend it by the other cell at the same endpoint to a pure
stable matching. This is stable since either no man or no woman
wants to cross.

Move $e$ to last within its class on both lists. This preserves
the chosen pure matching and every member of $\mathcal T$, since
none uses $e$. Both endpoints strictly prefer their partners in
the pure matching to each other. A stable matching using $e$
is impossible by opposition on its alternating cycle with that
pure matching. We now have a deficient opposite profile still
representing $\mathcal T$. Lemma~\ref{ov-lem:near} places its
stable family inside one of the two indicated families $\mathcal F$.
Since $|\mathcal S\cap\mathcal F|\ge|\mathcal T|>187432
=I_{16}-3D_{16}/2$, Theorem~\ref{thm:overlap} in the outer deletion
case and the preceding argument in the exceptional case give
$\mathcal S\subseteq\mathcal F$, as claimed.
\end{proof}

The finite checks for the new estimates are in \code{overlap/overlap.py},
\code{upper.cpp}, \code{beyond.cpp} and \code{exceptions.py}, with the vectors of \code{export.cpp}; their outputs are in \code{results/overlap\_*.out}. The first program
enumerates the balanced trees by choosing the quartet containing
the first label and the two sibling partitions. It checks both
ordered-tree maxima above by a direct double loop, fixing three
distinct labels for the implication test by permutation symmetry.
For the final comparisons it fixes one tree and ranges over all
others or all possible second labels, using transitivity on leaves.
\begin{proof}[Proof of Corollary~\ref{cor:gap16}]
The exceptional family is already below the second bound.
In the other case the entire family is contained in the aligned
completion, so apply Theorem~\ref{thm:nextcount}. For attainment,
its constructions are both subfamilies of the full XOR family.
The full XOR profile represents them and has opposite orders.
\end{proof}

\subsection{Monotonicity on the pairs actually used}\label{ov-sec:subfamily}

We use Theorem~\ref{thm:halves} and the notation of its proof (Appendix~\ref{app:halves}).
A family below need only be a subset of the stable matchings of
one strict complete market.

\begin{lemma}[contraction; proved by hand]\label{ov-lem:contract}
Given a genuine history and a visited pair $e$ that is neither initial
nor final, there is a genuine history on the same people with the same
two endpoint matchings, omitting $e$, whose ideal matchings include
every original ideal matching avoiding $e$. Personal trajectories
in the new history are subsequences of the old ones.
\end{lemma}
\begin{proof}
Let $a,b$ be the onset and termination events of $e$ on the man's wire.
An ideal avoiding $e$ takes both or neither. Its decision is therefore
constant on the interval $[a,b]$. Commute this convex interval into
a consecutive segment. This is possible by first placing its strict
outside predecessors, an ideal disjoint from the interval.
Every participant in the segment has different partners at the
two ends of the segment, by no return. Replace the segment by the
disjoint cycles of the net change. Each affected person now moves
directly between the partners at its ends. Thus no return is
introduced and $e$ disappears. Copy the constant decision to all
the new cycles. On each wire the selected events still form a prefix,
and the resulting matching is unchanged.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:subfamily}]
If any of the four ordinary cell prefixes of Appendix~\ref{app:halves} has cost below $56$,
the endpoint calculation of the proof of Theorem~\ref{thm:halves} already bounds the entire
market by $51824+268^2+268\cdot248$. Thus suppose all four prefixes
have cost $56$. In particular every pair occurs on the chosen
maximal chain, and there is no cost left for a nontrivial departure
or for an internal cycle with a departure predecessor. In the genuine
history from this chain, all crossings consist solely of switches
from own to opposite class. The internal changes can be commuted
before or after the crossings on the people they involve. The
class-disagreement bits on every personal trajectory are nondecreasing,
starting at zero and ending at one.

Fix the omitted pair $e$. If it is interior, apply
Lemma~\ref{ov-lem:contract}. If it is initial, every retained ideal
contains the event ending it. Execute that event and its full
predecessor ideal first and remove that prefix, starting instead at
its end matching. These events are all in the leading cells, since the
man visits all eight leading partners there before crossing. So the
new starting matching still has only equal-class pairs. Every retained
matching remains an ideal matching. Reverse time for a terminal $e$.
In each case Corollary~\ref{cor:bits} applies to the resulting deficient
history, proving the bound. Sharpness follows from the outer deletion
example. It can also be realized as a subfamily of the full XOR market
by retaining the ideals that take one specified first-round swap.
\end{proof}

\begin{proof}[Proof of the second part of Theorem~\ref{thm:subfamily}]
Preserve the within-class orders on used names, append unused names
at the bottom of their respective classes, and order the classes as
specified. Every old matching remains stable. Comparisons within the
used lists are unchanged. Each unused pair belongs to the less
preferred class at one endpoint and lies below all used partners
there. Now apply Theorem~\ref{thm:halves} and the first part of Theorem~\ref{thm:subfamily}.
For histories use chronological preferences for men and reverse
chronological preferences for women.
\end{proof}

\section{Proofs for reflection, doubled words and holes}\label{app:reflect}
This appendix proves Theorems~\ref{thm:roundloss}, \ref{thm:cubereflect}, \ref{thm:treereflect}, \ref{thm:doubled}, \ref{thm:spacing}, \ref{thm:supportfixed}, \ref{thm:holes3} and~\ref{thm:separatedholes} and Corollaries~\ref{cor:arbitrarylayers} and~\ref{cor:onehole} of Section~\ref{sec:reflect}. In this appendix $d$ and $e$ denote masks, as in the proof of Theorem~\ref{thm:many}, never the number $D_n$.

\subsection{Reach hypotheses and the participation estimate}\label{sec:participation}
This subsection gives an estimate of Abdul-Hadi (2026m; for histories without idle men see Abdul-Hadi, 2026j, Theorem~4.1), with its proof, in the form used below. Here a \emph{layer} is a set of events with pairwise disjoint supports, a history is a sequence of layers, and its \emph{positions} are the matchings before, between and after the layers. On an interval of positions join the men of each event of the layers inside it; the connected sets so obtained (including singletons) are the \emph{components} of the interval. Starting from one man, scan the interval backwards and, at each layer, add the men of every event that meets the set already reached. The history satisfies the \emph{reach hypotheses} if on every interval (1) the reached set is the whole component of the starting man, and (2) every component has a power of two as its size. Both pass to intervals and to restrictions to unions of components, and (1) is invariant under reversal of time. Empty layers are suppressed. For a genuine history $P$ on $n$ men let $w(P)$ be its cost and $\ell(P)=1+w(P)/n$, the average number of partners held; in a restriction the denominator is its own number of men.

Call an interval \emph{short} if it is disconnected or contains at most one layer. A proper prefix $Q$ of a history is \emph{admissible} if it has no events or every component of $Q$ grows when the next layer is added; suffixes are defined by reversal.

\begin{theorem}[participation estimate; Abdul-Hadi, 2026m; proved by hand]\label{thm:participation}
Let $n=2^k$ and let $P$ be a genuine history on $n$ men satisfying the reach hypotheses. Then
\begin{equation}\label{eq:part1}
 J(P)\le I_n\,\ell(P)/n ,
\end{equation}
and for every admissible prefix or suffix $Q$ of $P$
\begin{equation}\label{eq:part2}
 J(P)-J(Q)\le d_n\bigl(\ell(P)-\ell(Q)\bigr),\qquad d_n=\frac{2(I_n-I_{n/2}^2)}{n}.
\end{equation}
\end{theorem}

\begin{proof}
For $n\le2$ both claims are immediate (at most one swap). Let $n=2m\ge4$ and put $B=I_m$, $\rho=I_{m/2}^2/B$, $c=2(1-\rho)$, $H=c(1+\rho)=2(1-\rho^2)$ and $K=I_n/B^2=1+H$, so that $d_n=HB^2/m$. By~\eqref{eq:recurrence}, $1/3<\rho\le1/2$, $1\le c<4/3$ and $B\ge m$.

\emph{Windows.} Let $W_1,\ldots,W_s$ be the maximal short intervals (\emph{windows}) in increasing order; their left and right endpoints increase, consecutive windows overlap, and we put $Q_i=W_i\cap W_{i+1}$. Then
\begin{equation}\label{eq:windowsum}
 J(P)=\sum_iJ(W_i)-\sum_iJ(Q_i),
\end{equation}
and the same identity holds for $\ell$. Indeed, count antichains, which correspond to ideals through their maximal elements. If an antichain has events in two different layers, the interval from the first to the last of its layers is disconnected: otherwise, by (1), scanning backwards from a man of an event in the last layer reaches every man, and at the first layer the event of the antichain there contains a reached man (either reached before, or added through that very event), so the two events would be comparable. Hence every antichain lies in a short interval, the windows containing it form a nonempty consecutive set, and an overlap $Q_i$ contains it exactly when $W_i$ and $W_{i+1}$ do. Every overlap is an admissible suffix of $W_i$ and prefix of $W_{i+1}$: if $W_i$ is disconnected, the layer just after it connects $W_i$ together with that layer, by maximality, and by (1) each event of this layer meets every component of $W_i$ that its component contains, so every component of the overlap grows; a connected window has one layer, and then the overlap has no events.

\emph{Windows on $n$ men.} For a window $W$ put $\alpha=\ell(W)/m$ and, for an admissible prefix or suffix $Q$ of $W$, $\delta=(\ell(W)-\ell(Q))/m$. We show
\begin{equation}\label{eq:windowinc}
 J(W)\le\alpha^2B^2,\qquad J(W)-J(Q)\le c\bigl(\rho+\max(\rho,\alpha)\bigr)\delta B^2 .
\end{equation}
If $W$ is disconnected, group its components, whose sizes are powers of two, into two halves of $m$ men (combine equal sizes repeatedly). The count is the product of the two half counts $fB$ and $gB$. By induction~\eqref{eq:part1}, $f\le\ell_0/m$ and $g\le\ell_1/m$, where $\ell_0,\ell_1$ are the values of $\ell$ on the halves; since $(\ell_0+\ell_1)/2=\ell(W)$, we get $f,g\le1$, $f+g\le2\alpha$ and $fg\le\alpha^2$. Each half of $Q$ is disconnected or empty (its components grow inside the half when the next layer is added), so grouping it into quarters gives counts $pB,qB$ with $p,q\le\rho$; the halves of $Q$ are admissible in the halves of $W$, so by induction~\eqref{eq:part2}, $(f-p)+(g-q)\le2c\delta$, with $f\ge p$ and $g\ge q$. If $g\le\rho$, then $fg-pq=(f-p)g+p(g-q)\le\rho(f-p+g-q)$; if $f,g>\rho$, then $fg-pq=\rho(f-p+g-q)+(f-\rho)(g-\rho)-(\rho-p)(\rho-q)$ and $(f-\rho)(g-\rho)\le(\tfrac{f+g}2-\rho)^2\le(\alpha-\rho)\tfrac{f-p+g-q}2$, so $fg-pq\le\tfrac{\rho+\alpha}2(f-p+g-q)$. In both cases $fg-pq\le\tfrac12(\rho+\max(\rho,\alpha))(f-p+g-q)\le c(\rho+\max(\rho,\alpha))\delta$; as $J(W)=fgB^2$ and $J(Q)=pqB^2$, this is~\eqref{eq:windowinc}. If $W$ is connected, it is a single $n$-cycle: $J(W)=2$, $\alpha=2/m$, and the only admissible prefix or suffix is empty, with $\delta=1/m$; the claims follow from $B\ge m$ and $2c\rho\ge2/3$. Since $\alpha\le1$, the slope in~\eqref{eq:windowinc} is at most $H$.

\emph{The increment estimate.} An admissible prefix $Q$ of $P$ is short, so it lies in $W_1$. By~\eqref{eq:windowsum} for $J$ and $\ell$, $J(P)-J(Q)$ is the sum of $J(W_1)-J(Q)$ and of the increments $J(W_{i+1})-J(Q_i)$, each at most $HB^2/m=d_n$ times the corresponding increment of $\ell$. This proves~\eqref{eq:part2}; suffixes follow by reversal.

\emph{The participation bound.} Choose a window of largest $\alpha=a$ and apply~\eqref{eq:windowsum} starting from it in both directions; with $\beta=\ell(P)/m\in[a,2]$,
\begin{equation}\label{eq:partanchor}
 J(P)/B^2\le a^2+c\bigl(\rho+\max(\rho,a)\bigr)(\beta-a).
\end{equation}
The right side is affine in $\beta$, and we compare it with $K\beta/2$ at $\beta=a$ and $\beta=2$. At $\beta=a$ we need $a\le K/2$, true as $K\ge2.5$. At $\beta=2$: for $a\le\rho$ the value $a^2+2c\rho(2-a)$ is convex in $a$ and is $4c\rho\le2$ at $a=0$; for $\rho\le a\le1$ the value $a^2+c(\rho+a)(2-a)$ has derivative $2(1-c)a+c(2-\rho)\ge2-c\rho\ge3/2$ and equals $1+H=K$ at $a=1$. So $J(P)\le KB^2\beta/2=I_n\ell(P)/n$.
\end{proof}

\subsection{Sharp counts for full layers}\label{sec:roundloss}

\begin{proof}[Proof of Theorem~\ref{thm:roundloss}]
\emph{Lengths in place of cost.} For a word with full layers let $\ell(P)$ be its length; for a genuine word with full layers this agrees with $1+w(P)/n$, since every man holds one partner at each position. In the proof of Theorem~\ref{thm:participation} genuineness entered only through two facts: the length of an interval is at most the size of each of its components (at two wires, in windows, in halves and in quarters), and a connected window is one event on all $n$ wires. The capacity inequality gives the first, which passes to intervals and to restrictions to unions of components, and full layers give the second. So~\eqref{eq:part1}, \eqref{eq:part2}, \eqref{eq:windowsum}, \eqref{eq:windowinc} and~\eqref{eq:partanchor} hold for the words of the theorem. We use $n=2m$, $B=I_m$, $\rho$, $c$ and $H$ as there, and put $M=m/2$ and $b=I_M^2$, so that $\rho=b/B$.

\emph{Periodic increments.} Put $A_2(u)=u$ for integers $u\ge0$. For $n=2m\ge4$ define
\begin{equation}\label{eq:periodinc}
 A_n(u)=(b+A_m(u))^2-b^2\quad(0\le u\le M),\qquad A_n(u+M)=A_n(u)+B^2-b^2 .
\end{equation}
The two definitions agree at $u=M$, since $A_m(M)=B-b$ by induction and~\eqref{eq:recurrence}. The functions $A_n$ are increasing and superadditive. To see this, remove whole periods from both arguments. For remainders $v,w$ with $v+w\le M$ use superadditivity at order $m$ and the nonnegative cross term of the square. If $v+w>M$, then
\[
 A_m(v)+A_m(w)\le A_m(v+w)=A_m(M)+A_m(v+w-M);
\]
the larger term on the right dominates both terms on the left, so the inequality persists after applying $x\mapsto(b+x)^2-b^2$ to each term, by convexity and monotonicity.

The XOR prefixes satisfy
\begin{equation}\label{eq:prefixperiod}
 X_n(m+u)=B^2+A_n(u)\qquad(0\le u\le m).
\end{equation}
Indeed the maximal short intervals of the XOR word on $n$ wires run over the positions $1$ to $m$, $M+1$ to $M+m$ and $m+1$ to $2m$. Each consists of two copies of the XOR word on $m$ wires; in the middle one its largest mask is replaced by the mask of the bridge round of order $n$. A short interval that omits the largest mask lies in a half, and one that crosses the bridge round must avoid the next largest mask on both sides to remain disconnected; extending the middle interval by one layer on either side reaches that mask and, between it and the bridge round, all smaller ones. Truncate these intervals at position $m+u$ and apply~\eqref{eq:windowsum}, dropping contained intervals. The first $M$ further positions contribute $X_m(M+u)^2-b^2$ for $0\le u\le M$, and then the same increments repeat. This proves~\eqref{eq:prefixperiod} by induction from $n=2$.

\emph{Increments.} Together with the theorem we show by induction that $J(P)-J(Q)\le A_n(u)$ for every admissible prefix $Q$ of $P$ that has $u$ positions fewer; by reversal the same holds for suffixes. Both assertions hold on two wires by capacity. For $n=2m$ let $W$ be a short window of length $r$ and $Q$ an admissible prefix of $W$ of length $q$, with $u=r-q$. A connected short window has gain one, so let $W$ be disconnected and split it into two halves of $m$ wires as in the proof of~\eqref{eq:windowinc}. Both halves have length $r$, the restrictions of $Q$ are admissible, and $q\le M$ by admissibility and capacity. Let $f,g$ be the counts of the halves of $W$. By induction the halves of $Q$ have counts at least $f-A_m(u)$ and $g-A_m(u)$, so for every $z\ge\max(f,g)$ the gain is at most
\[
 fg-\max(0,f-A_m(u))\max(0,g-A_m(u))\le z^2-\max(0,z-A_m(u))^2 ,
\]
by monotonicity in both arguments. For $u\le M$ take $z=b+A_m(u)$: since $r\le M+u$, the theorem at order $m$ bounds both counts by this quantity, and the right side is $A_n(u)$. For $u>M$ take $z=B$ and put $v=A_m(u-M)$; the right side is
\[
 B^2-\max(0,b-v)^2\le B^2-b^2+2bv+v^2=A_n(u).
\]
Starting from the prefix in the first window and adding the increments over the successive overlaps of~\eqref{eq:windowsum} proves the assertion, by superadditivity.

\emph{The whole count.} If $t\le m$, then $J(P)\le B^2$ by~\eqref{eq:partanchor} with $\beta=t/m\le1$: the right side increases with $\beta$, and at $\beta=1$ it is convex in $a$ for $a\le\rho$, with values at most $4\rho(1-\rho)\le1$ at $a=0$ and at most the value at $a=\rho$ of the second range, while for $\rho\le a\le1$ it increases, with derivative at least $2-H>0$, to the value $1$ at $a=1$.

Now let $t=m+u$ with $0<u\le m$, and choose a window of largest length $r$. If $r\ge M$, its count is at most $(b+A_m(r-M))^2$ by the theorem at order $m$ on its halves, and this also bounds a connected short window, whose count is $2$. Adding the other gains away from this window in both directions, by superadditivity,
\[
 J(P)\le b^2+A_n(r-M)+A_n(t-r)\le b^2+A_n(M+u)=B^2+A_n(u)=X_n(t).
\]
It remains to treat $r<M$, which requires $m\ge8$. Put $x=u/m$ and $a=r/m<1/2$. For $a\ge\rho$ the bound~\eqref{eq:partanchor} increases up to $a=1/2$. For $a<\rho$ the slope $2ca$ may replace $2c\rho$ in that estimate: each half count normalized by $B$ is at most $a$ by~\eqref{eq:part1}, the two normalized gains sum to at most $2c\delta$ as in the proof of~\eqref{eq:windowinc}, and for a connected short window $1/B^2\le2ca/m$ suffices. The resulting expression $a^2+2ca(1+x-a)$ increases up to $\rho$, since $2c-(4c-2)\rho>0$. Consequently
\[
 J(P)/B^2\le\tfrac14+C\bigl(\tfrac12+x\bigr),\qquad C=c\bigl(\rho+\tfrac12\bigr)\le\tfrac{10}9 .
\]
To compare this with $X_n(t)/B^2=1+A_n(u)/B^2$ it suffices to take $0\le x\le1/2$, since increasing $x$ by $1/2$ increases $A_n(u)/B^2$ by $1-\rho^2\ge3/4>C/2$. At $x=1/4$ the normalized increment is $(1+2\rho-3\rho^2)/4\ge5/16$, by~\eqref{eq:periodinc} and the period of $A_m$. The same calculation one order lower gives $A_m(m/8)\ge\frac5{16}b$, so at $x=1/8$ the normalized increment is at least $\rho^2((21/16)^2-1)>1/12$, using $\rho\ge0.36$ for $m\ge8$. At $x=3/8$ it is at least $\frac1{12}+\frac5{16}$ by superadditivity. These three bounds and the value $0$ at $x=0$ suffice by monotonicity, comparing on each successive eighth the increment at the left end with the linear bound at the right end. This finishes the induction.

\emph{The loss.} Since $X_n$ increases with the length, the maximum at lengths $t<n$ is $X_n(n-1)$. By the symmetry of the XOR word under reversal of time, deleting its last round loses as many ideals as deleting its first. Every swap of the bridge round lies above every swap of the first round, by reach hypothesis~(1) in each half; and every later event lies above a bridge swap on its wire. So the ideals containing a bridge swap correspond to each other in the two words, and the ideals without one are pairs of ideals of the two XOR words on $m$ wires, with or without their first rounds. The loss is therefore $I_m^2-(I_m-L_m)^2=L_m(2I_m-L_m)=L_n$ by induction, and $X_n(n-1)=I_n-L_n$. The XOR prefixes have full layers and satisfy both hypotheses, so the bounds for $n/2\le t\le n$ are attained. The program \code{round\_check.py} recomputes, for $n\le256$, the best gains and counts allowed by the window estimates and confirms~\eqref{eq:periodinc}, \eqref{eq:prefixperiod}, the values $I_n-L_n$ and the numerical bounds used in the proof of Theorem~\ref{thm:treereflect}.
\end{proof}

\subsection{Reflection on a cube and along a tree}

\begin{proof}[Proof of Theorem~\ref{thm:cubereflect}]
The coordinates on a cut are the decisions on individual swaps, and the intermediate words need not come from preferences. Cut the cube along one coordinate into halves $X_0,X_1$. For every external operation across the cut record which of its $b$ swaps an ideal selects, indexed by the wire labels at the $X_0$ end; call this vector of bits $\sigma$. An ideal is a set whose intersection with every wire's chain is an initial segment, and a crossing swap belongs to a wire of each half; so, once $\sigma$ is fixed, the conditions on the two halves are independent. Hence $J(P)=\sum_\sigma v_0(\sigma)v_1(\pi\sigma)$, where $v_h(\sigma)$ counts the compatible choices in $X_h$ and $\pi$ is the relabeling given by the crossing bijections. By the Cauchy--Schwarz inequality $J(P)^2\le\|v_0\|^2\|v_1\|^2$. Now $\|v_0\|^2$ is the ideal count of the word $P_0$ obtained by keeping the events inside $X_0$, adding a mirror copy of them in $X_1$, and replacing every crossing operation by $b$ swaps between each slot and its mirror image with the identity bijection, at the same times: its ideals with crossing bits $\sigma$ are pairs of compatible choices in $X_0$ and in its copy. The records of the slots of $X_0$ are unchanged in $P_0$ and the mirror slots have the same records. Similarly for $\|v_1\|^2$ and $P_1$. Repeat with the next coordinate in each of $P_0,P_1$: a coordinate already treated keeps identity bijections, since the mirror copies are made inside each half. After $c$ steps, $c$ the dimension of the cube, there are $2^c$ words, one for each slot $i$, in which every slot has the record $R_i$ and all bijections are the identity. The order of events on each wire and the pairing of external swaps are then those of $U(R_i)$, so the word has the same order of events as $U(R_i)$ and the same ideal count. Multiplying the $c$ levels of inequalities gives $J(P)\le\prod_iJ(U(R_i))^{2^{-c}}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:treereflect}]
\emph{Rerouting.} Permuting the continuations of the wires at an event leaves unchanged, as a multiset, the links from the event to the next event on each of its outgoing wires; so the order of events and the ideal count do not change.

\emph{The product inequality.} At $c=0$ the word $P_B$ is $P$. Let $B$ be a node at depth $c<k$ with children $B_0,B_1$, and cut $P_B$ between $B_0\times\{0,1\}^c$ and $B_1\times\{0,1\}^c$. An ideal selects or omits each event that meets both sides; once these decisions $\sigma$ are fixed, the conditions that the selected events form initial segments of the wires are independent on the two sides. So $J(P_B)=\sum_\sigma v_0(\sigma)v_1(\sigma)$ and, by the Cauchy--Schwarz inequality, $J(P_B)^2\le\|v_0\|^2\|v_1\|^2$. The number $\|v_h\|^2$ counts pairs of compatible choices on two copies of $B_h\times\{0,1\}^c$ with the same decisions, so it is the ideal count of the word on $B_h\times\{0,1\}^{c+1}$ in which an event $(E\cap B)\times C$ meeting both sides becomes the single event $(E\cap B_h)\times(C\times\{0,1\})$, an event inside $B_h\times\{0,1\}^c$ becomes its two copies, with the cosets $C\times\{0\}$ and $C\times\{1\}$, and the events inside the other side disappear. This word is $P_{B_h}$, the coordinate $c$ entering the span exactly when $E$ meets both children of $B$. Multiplying these inequalities over the nodes at depth $c$ gives the claim at depth $c+1$, and at $c=k$ the words are the $U_i$, as in the proof of Theorem~\ref{thm:cubereflect}.

\emph{The second inequality.} In $U_i$ every layer moves every wire, and the components of an interval are the cosets of the span of the union of the entries used there; scanning backwards one may add any vector of each successive span, so the whole coset is reached. So $U_i$ satisfies the reach hypotheses, its length is $t_i$, and the record test is exactly the capacity inequality. By~\eqref{eq:part1} in the form of the proof of Theorem~\ref{thm:roundloss}, $J(U_i)\le I_nt_i/n$, and by Theorem~\ref{thm:roundloss}, $J(U_i)\le I_n-L_n$ if $t_i<n$. With the first part this gives the second inequality and $J(P)\le I_n$.

\emph{The threshold.} Put $y_n=L_n/(nD_n)$ and $\lambda_n=L_n/I_n$. From the recursion for $L_n$ and $D_{2n}=I_nD_n$, $y_{2n}=y_n(1-\lambda_n/2)$, so $y_n$ decreases. Exact computation (\code{round\_check.py}) gives $y_{128}>1/4$, $y_{256}>0.24$ and $\lambda_{256}<1/32$; from then on $\lambda_{2n}\le2\lambda_nI_n^2/I_{2n}\le\frac34\lambda_n$, since $I_{2n}\ge\frac83I_n^2$ (proof of Lemma~\ref{lem:slotloss}). The product of the factors $1-\lambda_n/2$ beyond $256$ is therefore at least $1-\lambda_{256}\sum_{j\ge0}(\frac34)^j/2>15/16$, and $y_n>1/5$ for every $n$. If $s$ records have $t_i<n$, the inequality of arithmetic and geometric means gives $J(P)/I_n\le1-s\lambda_n/n=1-sy_nD_n/I_n$, which is at most $1-D_n/I_n$ when $sy_n\ge1$: for $s\ge5$ always, and for $s\ge4$ if $n\le128$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:arbitrarylayers}]
Every record consists of the singletons of the depths of the successive layers, so the record test is the hypothesis, and all records have the length $t$ of the word. By Theorem~\ref{thm:treereflect}, $J(P)^n\le\prod_iJ(U_i)$, and by Theorem~\ref{thm:roundloss} every $U_i$ has count at most $X_n(t)$ if $t\ge n/2$ and at most $I_{n/2}^2=X_n(n/2)$ otherwise; as $X_n$ increases, $J(P)\le I_n-L_n$ for $t<n$. For attainment use the tree that splits the labels by their bits from the highest down. The swap of $i$ and $i\oplus\delta_t$ in the XOR word joins the two children at the depth of the highest bit of $\delta_t$, and the masks $\delta_t$ are the basis vectors $1,3,\ldots,n-1$. In $r$ successive rounds that use $s$ depths, the $r+1$ partial sums of the masks are distinct, since the XOR word is genuine, and lie in a space with $2^s$ elements; so the XOR prefixes satisfy the hypothesis and attain the bounds.
\end{proof}

\subsection{Doubled words}\label{sec:doubled}
Write $d_s(p)\in\{0,1\}$ for the choice of the optional swap of slot $s$ at position $p$ and call $d_s$ the \emph{row} of slot $s$.

\textbf{Uniform rows:} For a row $d$ let $Z(d)$ be the ideal count of the doubled word in which every slot has the row $d$ and all bijections preserve the wire index ($2s+\varepsilon\leftrightarrow2s'+\varepsilon$). In it every event is part of a full round of translations of the $n$ labels: the optional round at a position is translation by $1$, and round $t$ of the slots is translation by $2\delta_t$. The linear map of $\mathbb F_2^{k}$ fixing $1$ and sending $2\delta$ to $2\delta+1$ for the basis $\delta\in\{1,3,7,\ldots,m-1\}$ maps these masks to those of the XOR word on $n$ wires, so $Z(d)$ is the ideal count of the XOR word on $n$ wires with the translation rounds by $1$ at the positions $p$ with $d(p)=0$ deleted. In particular $Z(\mathbf1)=I_n$. Define
\[
 L_4=3,\quad L_4'=6,\qquad L_{2s}=I_s^2-(I_s-L_s)^2,\quad L'_{2s}=I_s^2-(I_s-L'_s)^2\quad(s\ge4).
\]

\begin{lemma}[uniform rows; proved by hand, using Theorems~\ref{thm:participation} and~\ref{thm:roundloss}]\label{lem:uniform}
For every row $d$ on $m=n/2\ge2$ positions, $Z(d)\le I_n$; if $d$ has a zero, $Z(d)\le I_n-L_n$; if $d(2j)=d(2j+1)=0$ for some $j$, $Z(d)\le I_n-L'_n$.
\end{lemma}

\begin{proof}
The words of $Z(d)$ have full layers. On an interval the components are the cosets of the span of the masks used, and scanning backwards one may take or skip each round, so the whole coset is reached; so the reach hypotheses hold. On an interval with $s$ rounds of the slots and $j$ optional rounds, the masks of the rounds of the slots are those of $s$ consecutive rounds of the XOR word on $m$ slots, doubled; since that word is genuine, their $s+1$ partial sums are distinct, and their span has at least $s+1$ elements. If $j\ge1$, the mask $1$ doubles the span, and $j\le s+1$; so the length $s+j+1$ is at most the size of each component, which is the capacity inequality. The full word has length $n$, and a deleted optional round shortens it. So Theorem~\ref{thm:roundloss} gives the first two claims.

For the third claim, at $n=4$ the word consists of the optional rounds at positions $0,1$ around one full round of two swaps; with one of them deleted the count is $7$ and with both deleted it is $4$, which gives $L'_4=6$ (and $L_4=3$, as in Theorem~\ref{thm:roundloss}). Let $n=2m\ge8$, put $h=m/2$, and consider the half of the row (positions $<h$ or $\ge h$) that contains the aligned pair of zeros. Positions $<h$ belong to the part of the word before the middle round of the slots (the round of mask $m-1$), which consists of two independent uniform words on $m$ wires with the first half of the row; call this prefix $Q$. Its components lie in the two halves, and the middle round joins every component with one in the other half, so $Q$ is admissible. The rest of the word consists of at most $h+(h-1)+1=m$ full rounds, each of cost $n$, so $\ell(P)-\ell(Q)\le m$ and~\eqref{eq:part2} gives $Z(d)-J(Q)\le d_nm=I_n-I_m^2$. By induction $J(Q)\le(I_m-L'_m)^2$. Positions $\ge h$ are treated with the suffix after the middle round.
\end{proof}

\begin{lemma}[the two losses; proved by hand]\label{lem:slotloss}
For every power of two $n=2m\ge4$, $L_n+L'_n>mD_n$.
\end{lemma}

\begin{proof}
For either sequence put $x_s=L_s/I_s$ and $y_s=L_s/(\frac s2D_s)$. The definition and $D_{2s}=I_sD_s$ give $x_{2s}=(2x_s-x_s^2)/r_{2s}$ and $y_{2s}=y_s(1-x_s/2)$, with $r_{2s}=I_{2s}/I_s^2\ge8/3$ for $s\ge4$; so both $y$ sequences decrease and $x_{2s}\le\frac34x_s$. Exact computation gives $L_n+L'_n>mD_n$ for $n\le64$, and at $n=64$ $y_{64}>0.51$, $y'_{64}>0.74$, $x_{64}\le x'_{64}<0.09$. For $s\ge64$ the remaining product of the factors $1-x_s/2$ is at least $1-\frac{0.09}2\sum_{j\ge0}(\frac34)^j=0.82$, and $(0.51+0.74)\cdot0.82>1$.
\end{proof}

\begin{lemma}[reach in eight-wire blocks; computer-assisted, \code{reach8.py}]\label{lem:reach8}
Consider the doubled words on $8$ wires (four slots). Group the optional swaps into the four \emph{four-wire blocks}: the slots $\{0,1\}$ or $\{2,3\}$ with the positions $\{0,1\}$ or $\{2,3\}$. If every four-wire block keeps at least two of its four optional swaps, the word has end-to-end reach in the sense of Section~\ref{sec:manylists}.
\end{lemma}

\begin{proof}
For each of the $64$ choices of bijections and $2^{16}$ choices of optional swaps the program \code{reach8.py} computes, along the word, for every wire the set of wires having an event below its current last event, in both directions of time. All $937{,}024$ words with at most two missing optional swaps in each four-wire block have end-to-end reach.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:doubled}]
\emph{Genuineness.} The two partners carried by a slot move together through the XOR schedule of the slots, which visits every slot once; during a visit there is at most one optional swap. So no partnership recurs. Each absent optional swap lowers the cost by $2$.

\emph{Small orders.} For $n=4$ the $2\cdot16$ words are checked directly (\code{doubled4.py}): the full ones have $10$ ideals and all others at most $8$. For $n=8$ the claims follow from Lemma~\ref{lem:weighted16}, since a doubled word with an absent optional swap has cost below $56$.

\emph{Reflection.} Let $n\ge16$. Label the slots in the basis $1,3,\ldots,m-1$ of $\mathbb F_2^{k-1}$; then every swap of slots is along one coordinate of a cube, and the doubled word is a word of the kind in Theorem~\ref{thm:cubereflect} with $b=2$. The record of slot $s$ is its row $d_s$ together with the coordinates of the rounds, so $U(R_s)$ has ideal count $Z(d_s)$ and
\begin{equation}\label{eq:slotreflect}
 J(P)\le\prod_sZ(d_s)^{1/m}\le\frac1m\sum_sZ(d_s).
\end{equation}

\emph{Two cases.} The optional swaps of the word fall into four-wire blocks: two slots $\{2u,2u+1\}$ that are paired by round $0$ of the slots, with the two positions $\{2j,2j+1\}$ on either side of a round of mask $1$ of the slots. Suppose some four-wire block misses at least three of its four optional swaps. Then one of its two slots has a row with an aligned pair of zeros and the other a row with a zero, and~\eqref{eq:slotreflect} with Lemmas~\ref{lem:uniform} and~\ref{lem:slotloss} gives
\[
 J(P)\le I_n-\frac{L_n+L'_n}m<I_n-D_n .
\]
Otherwise every four-wire block keeps at least two of its optional swaps. The doubled word is then a recursive history in the sense of Section~\ref{sec:manylists}: its parts before and after the middle round of the slots are doubled words on the two halves of the wires, and that round is a layer of $m$ disjoint swaps matching the halves. Its blocks are doubled words on eight wires whose four-wire blocks keep at least two optional swaps each, so by Lemma~\ref{lem:reach8} every block has end-to-end reach. Theorem~\ref{thm:blocks} gives $J(P)\le I_n$, and $J(P)\le I_n-D_n$ if an optional swap is absent, because the block containing it has cost below $56$.

\emph{Attainment.} The XOR word on $n$ wires and its terminal deletion (Proposition~\ref{prop:witness}) are doubled words.
\end{proof}

\subsection{Demotions on both sides}

\begin{proof}[Proof of Theorem~\ref{thm:spacing}]
Use the notation $A_t,C_t,\Delta_t$ of the proof of Theorem~\ref{thm:many}, with the original values on both sides, for a matching that is stable after the changes. A positive entry of $\Delta_t$ at $i$ means that the pair $(i,i\oplus t)$ blocked in the original profile; now one of its members must prefer the partner, which was originally worse for that member, so the pair is marked. The entries of each $\Delta_t$ sum to zero, and $\Delta_0=\Delta_{n-1}=0$.

\emph{Discrepancies near a mark.} For $q<n-1$ put $e=\delta_q$. Removing the pairs of value $q$ from both sets and translating the women's indices by $e$ preserves the sum on every $e$-pair, so
\[
 \Delta_q(i)+\Delta_q(i\oplus e)=\Delta_{q+1}(i)+\Delta_{q+1}(i\oplus e).
\]
The pairs of value $q+1$ at $i$ and at $i\oplus e$ share the man $i$, respectively the woman $i\oplus q$, with the pair $(i,i\oplus q)$. If $\Delta_q(i)=1$, this pair is marked, so neither pair of value $q+1$ is marked and both terms on the right are at most $0$; the left side is at least $0$, so $\Delta_q(i\oplus e)=-1$ and both terms on the right vanish. The same argument runs from $q+1$ to $q$. As every value has as many positive as negative entries, translation by $e$ exchanges the positive and the negative entries at either value. Consequently, for every marked pair $(i,i\oplus q)$, also one with $\Delta_q(i)=0$, the entries of $\Delta_{q+1}$ at $i$ and $i\oplus e$ vanish: a positive one would mark a pair of value $q+1$ that shares a person with $(i,i\oplus q)$, and a negative one would require a positive one at the other end of its $e$-pair. With $d=\delta_{q-1}$ the same argument shows that the entries of $\Delta_{q-1}$ at $i$ and $i\oplus d$ vanish.

\emph{Marked pairs are missing.} Let man $i$ mark the pair of value $q$ (then $q\le n-2$). The entry of value $q+1$ precedes it on his list: otherwise an originally worse entry that now precedes the pair of value $q$ also precedes the pair of value $q+1$, which would be marked and share the man $i$. If man $i$ is matched at value $q$, then $i\notin A_{q+1}$, and as $\Delta_{q+1}(i)=0$ the woman $i\oplus(q+1)$ is matched below value $q+1$. She originally preferred $i$, and the pair has an unmarked value, so she still prefers $i$; he prefers her too, and they block. A mark by a woman is treated in the same way with the sides exchanged and the values reversed.

\emph{Selected cosets.} Let $q$ be interior, $d=\delta_{q-1}$, $e=\delta_q$. By the exchanges of signs under $d$ and $e$, every coset $Q$ of the span of $d,e$ on which $\Delta_q$ does not vanish has two positive entries on one diagonal $\{x,x\oplus d\oplus e\}$ and two negative entries on the other, and $A_q\cap Q=A_{q+1}\cap Q$ is the positive diagonal; its two pairs of value $q$ are marked. Call $Q$ \emph{selected} at $q$ if it contains two men on a diagonal whose pairs of value $q$ are both marked; this does not depend on the matching. Every $d$-pair and every $e$-pair of a selected coset contains a man with a marked pair of value $q$, and $\Delta_{q-1}$ and $\Delta_{q+1}$ vanish on the coset. Two cosets selected at consecutive values $q$ and $q+1$ have no common wire: otherwise they share an $e$-pair, and the marks of values $q$ and $q+1$ on it share a man or a woman. If $\Delta_q$ vanishes on a selected coset, then $A_q\cap Q$ is a union of $d$-pairs and $A_{q+1}\cap Q\subseteq A_q\cap Q$ a union of $e$-pairs, and no man with a marked pair of value $q$ lies in the difference, so both sets are empty or both are $Q$. On a coset that is not selected, $\Delta_q$ vanishes. So every pair of a round that lies in no selected coset has vanishing discrepancies at both ends and obeys the ordinary rule of the proof of Theorem~\ref{thm:many}.

\emph{An enlarged count.} Replace, for every selected coset, its two swaps of round $q-1$ and its two swaps of round $q$ by the two swaps of its $(d\oplus e)$-pairs at the place of the round whose mask exceeds one; these replacements use disjoint events. The sequences $(A_t)$ of stable matchings are ideals of the resulting word $W'$: on a selected coset the common set $A_q\cap Q=A_{q+1}\cap Q$ is empty, $Q$, or one of the two diagonals, that is, a union of $(d\oplus e)$-pairs, and a man of the coset is in it exactly when his merged swap is taken, which requires his earlier swaps and is required by his later ones. So the number of stable matchings is at most $J(W')$.

\emph{Conclusion.} One of $d,e$ equals $1$, and the other is $2\delta+1$ for the corresponding round of the slots $\{2s,2s+1\}$. A replacement removes the two optional swaps of one position on the two slots of $Q$ and replaces the crossing bijection of their swap of slots by the straight one, since $(2\delta+1)\oplus1=2\delta$. Cosets selected at consecutive values have no common wire, so every swap of slots is straightened at most once and the removed optional swaps are distinct. So $W'$ is a doubled word, and if a coset is selected, it misses an optional swap and $J(W')\le I_n-D_n$ by Theorem~\ref{thm:doubled}. If no coset is selected, every discrepancy vanishes and every stable matching is an XOR stable matching avoiding the marked pairs; conversely every such matching stays stable, since neither member of an assigned pair now ranks an originally worse entry above it, so a blocking pair would have blocked in the XOR profile. A changed list marks at least one pair (a nonidentity permutation of a list inverts some pair of entries), so by Lemma~\ref{lem:freq} at least $D_n$ matchings are lost. An interchange of the first two entries of one list attains $I_n-D_n$ (Corollary~\ref{cor:onemax}).
\end{proof}

\subsection{Prescribed support with one side fixed}\label{sec:supportfixed}
In a history of Proposition~\ref{prop:cost} every man visits all his stable partners, in his order of preference, starting from the man-optimal stable matching.

\begin{lemma}[recovering a history from the walks of one side; proved by hand]\label{lem:arrows}
Given the walks of the men, the history of Proposition~\ref{prop:cost} is determined up to commuting events with disjoint supports.
\end{lemma}

\begin{proof}
At a matching let every man with a next woman on his walk point to the man who currently holds her. An event of the history gives each of its men his next woman, held by another man of the event, so it is a directed cycle of arrows. A directed cycle stays a cycle until it is executed, because no event outside it moves one of its men or one of the women they point at; its men must eventually receive their next women, and only this cycle gives them. So in any history it can be moved to the front by commuting disjoint events. Repeating, every history executes the same events, and the process that executes any available cycle reaches the end exactly when a history exists.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:supportfixed}]
\emph{Necessity and the upper bound.} Suppose a profile with the given men's lists has exactly the stable pairs $S$. Its man-optimal stable matching gives every man his favourite stable partner, so it is $P_0$, and the walks of the men are their partners in $S$ in their order of preference. By Lemma~\ref{lem:arrows} the walk test passes and the history of Proposition~\ref{prop:cost} is $W$ up to commuting disjoint events; every stable matching is the matching of an ideal of this history, hence an ideal matching of $W$. For the graph test, keep at every woman with an outgoing arc only the arc to $P_0(i)$ for her favourite applicant $i$. If these arcs had a directed cycle, let each woman on it take her favourite applicant and keep the other pairs of $P_0$. This is a matching in which every changed man improves. An unchanged woman does not block, because $P_0$ is stable and the changed men improved; a man who prefers a changed woman to his new partner is one of her applicants, and she holds her favourite applicant. So the new matching is stable and better for the men than $P_0$, which is impossible. Hence the kept arcs have no cycle, and every woman reaches a woman without outgoing arcs.

\emph{Sufficiency.} Let both tests pass. Choose at every woman with an outgoing arc one arc along a shortest path to a woman without outgoing arcs. Let every woman rank the men she meets in $W$ first, in the reverse order of meeting, and then the other men, with the applicant of her chosen arc first among her applicants (an applicant at $j$ prefers $j$ to his favourite partner in $S$, so the pair is not in $S$). Every ideal matching of $W$ is stable, by the argument of Proposition~\ref{prop:real}: a pair outside $S$ does not block, because its woman holds a man she has met and ranks him above all men outside her walk, and a pair of $S$ that is not in the matching does not block, because the men's walks follow their preferences and the women meet their partners in increasing preference.

No stable matching $M$ gives a man a woman he prefers to his partner in $P_0$. Otherwise the stable matching that gives every man the better of his partners in $M$ and $P_0$ improves $P_0$ for the men; call it $M'$. Every woman whose partner changes from $P_0$ to $M'$ receives an applicant, and her favourite applicant has changed too, since otherwise he and she would block $M'$. So the nonempty set of changed women is closed under the chosen arcs, although none of them is a woman without outgoing arcs (she receives an applicant), and the chosen arcs lead to such women: a contradiction. Now let $M$ be stable and suppose a woman $j$ is matched in $M$ to a man outside $S$. Her partner $i_0$ in $P_0$ holds in $M$ a woman he likes at most as much as $j$, and not $j$ herself; $j$ ranks $i_0$ above every man outside $S$, so $(i_0,j)$ blocks $M$. Hence the stable pairs lie in $S$, the ideal matchings of $W$ use every pair of $S$, and by the first part the stable matchings are exactly the ideal matchings of $W$.

\emph{Polynomial time.} The walk test makes at most $n(n-1)$ moves, and the graph test, the choice of arcs and the lists take polynomial time.
\end{proof}

\subsection{Holes opposite a fixed XOR side}
In this subsection the men keep their XOR lists. The man-optimal matching gives every man his first choice (value $0$), and it is stable, so no pair of value $0$ is a hole. By Section~\ref{sec:supportfixed} the walk of man $i$ along a maximal chain consists of the women $i\oplus v$ for the values $v$ in increasing order, the holes omitted.

\begin{proof}[Proof of Theorem~\ref{thm:holes3}]
\emph{The women's walks.} We first show that every woman meets her stable partners in increasing value, as in the XOR profile. For $n=2$ this is clear; let $n\ge4$. Call a value \emph{complete} if no hole has this value; $0$ is complete. Group the incomplete values into maximal runs; for a run $a+1,\ldots,a+r$ ($r\le3$) let its \emph{window} be the values $a,\ldots,a+r+1$, or $a,\ldots,n-1$ if $a+r=n-1$. By Lemma~\ref{lem:arrows} the history is obtained by executing directed cycles in any order, and the same holds backwards from the final matching. Between two consecutive complete values the round of mask $\delta$ is executed as $n/2$ two-cycles in either direction, synchronizing all men at the complete values. A window is processed with the requests restricted to it; a cycle found in this way is a cycle of the full requests. If all windows but at most one are known to complete, execute the preceding ones forwards and the following ones backwards; then the history passes through the two synchronized matchings at the ends of the remaining window, and its events there form a complete execution of that window. Since $|H|\le3$, at most one window contains two or more holes; a terminal window cannot contain a single hole (the last partners of the men would not be distinct: a man missing value $n-1$ ends at value $n-2$, the last partner of his neighbour $i\oplus1$), and every interior window with a single hole completes (checked below). So every window is either known to complete or is the remaining one, and in all cases the women's walks are those of complete executions of the windows.

\emph{Finite check.} Translate the women's labels so that the window starts at value $a$; the successive matchings have masks $a\oplus(a+j)$. A window has at most four transitions, among the masks $\delta_a,\ldots$ at most one exceeds $3$, and a linear change of labels fixing $1$ and $3$ sends it to $7$; it preserves the order of the values in the window. So an interior window is represented by $a\in\{0,1,2,3\}$ on $8$ labels and a terminal window by $a=3-r$ on $4$ labels, and the requests split into the cosets of the span of the masks, which are checked separately (holes in other cosets only make values incomplete). The program \code{holes3.py} runs the arrow process for every placement of at most three holes at the incomplete values of each representative window: of $12{,}107$ cases, $8{,}701$ complete, all with increasing values on the women's side, and every interior case with a single hole completes. (It also records that four holes can produce an inversion.)

\emph{All stable matchings are XOR matchings.} Let $M$ be stable. If a pair $(i,j)$ of value $t$ is a stable pair not in $M$, exactly one of $i,j$ prefers the other to the partner in $M$ (compare $M$ with a stable matching containing the pair). A positive entry of $\Delta_t$ at $i$ means that man $i$ has value above $t$, so he prefers $j=i\oplus t$, while $j$ has a partner of value below $t$; if $(i,j)$ were a stable pair, $j$ would compare $i$ with her partner by value (first step) and prefer $i$ as well, which is impossible. So $(i,j)$ is a hole. A negative entry at $i$ means that $i$ has value below $t$ and $j=i\oplus t$ value above $t$ (not $t$, as $j$ is not matched to $i$), so neither prefers the other and again $(i,j)$ is a hole. Each nonzero $\Delta_t$ has a positive and a negative entry, so it uses two holes of value $t$; with $|H|\le3$ at most one $t$ has $\Delta_t\ne0$, and it is interior. Then $\Delta_{t\pm1}=0$, and by the coset rule in the proof of Theorem~\ref{thm:many} a nonzero $\Delta_t$ is $\pm1$ on two diagonals of a coset, which gives four holes. So every $\Delta_t$ vanishes and $M$ is an XOR stable matching avoiding $H$.

\emph{The converse.} Let $M$ be an XOR stable matching avoiding $H$. A pair $(i,j)$ that is not a hole compares, for both members, two stable partners, so by the first step both compare as in the XOR profile, and it does not block. Let $(i,j)$ be a hole of value $t$. If man $i$ has value below $t$ he prefers his partner. Otherwise his value is above $t$, and $\Delta_t=0$ gives $j$ a value above $t$ as well. Take a stable matching $M'$ containing the pair of $j$ in $M$ (it is a stable pair). In $M'$ all discrepancies vanish, so $i$ has a value above $t$ there and prefers $j$; as $M'$ is stable, $j$ prefers her partner, which is her partner in $M$. So no hole blocks $M$.

\emph{The bounds.} By the first part the loss is the number of XOR stable matchings that use a pair of $H$, at least $\nu_n(t)$ for a hole of value $t$; by Lemma~\ref{lem:freq} this is at least $D_n$, and at least $\frac32D_n$ for an interior value. If all holes have value $n-1$, the last partners still form a bijection, so each affected man ends at value $n-2$ and the affected men form adjacent pairs; with at most three holes this is one pair $\{i,i\oplus1\}$ with both of its pairs of value $n-1$ missing. Its two exclusions coincide (both mean that the last swap of the pair is omitted), so the loss is exactly $D_n$, and the profile of Proposition~\ref{prop:witness} realizes it with the men's lists unchanged. For an interior hole take value $n-2$ on one man: in the XOR word merge the swap entering that assignment and the swap leaving it into one three-cycle (they share only that man and can be made consecutive by commuting within their rounds). The ideals of the new word are the old ideals that take both swaps or neither, that is, those avoiding the pair. Realize it by Proposition~\ref{prop:real}, and let the man restore the woman of value $n-2$ to her XOR position; she ranks him below the first man she holds, who ranks her first, so no new stable matching uses the pair and no retained one is lost. The loss is $\nu_n(n-2)=\nu_n(1)=\frac32D_n$, as computed in the proof of Lemma~\ref{lem:freq}. The statement for exchanged sides follows by exchanging the sides and reversing the values.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:separatedholes}]
\emph{The holes determine the lists.} Suppose $H$ is the set of holes. By Lemma~\ref{lem:arrows} the history is determined by the men's walks, and it can be written down: each incomplete value lies between two complete values, and on every coset $Q$ at value $q$ the two rounds of masks $d,e$ are ordinary swaps; a single hole on $Q$ is realized by merging its two incident swaps into a three-cycle, and two holes on the same $d$-pair by first executing the other $d$-swap and then merging the marked $d$-swap with both $e$-swaps into one four-cycle (symmetrically for an $e$-pair). The windows use disjoint rounds. In this history every woman meets her stable partners in increasing value, so the surviving entries of her list are in XOR order. As in the proof of Theorem~\ref{thm:holes3}, every nonzero discrepancy lies on holes and requires four holes in one coset, so all discrepancies vanish and the stable matchings are the XOR ones avoiding $H$; that proof also shows that a woman prefers every surviving larger value to each of her holes. Let $(i,j)$ be a hole of value $q$ and suppose $j$ preferred $i$ to her entry of value $q-1$. Take the XOR matching at value $q-1$ and execute only the $d$-swap of $i$ if the $d$-pair of $i$ has no other hole at value $q$; otherwise take the matching at value $q+1$ and undo only the $e$-swap of $i$. This XOR stable matching contains $(i,j)$ and no other pair of $H$. In it $j$ prefers every larger value to $i$ and $i$ to every smaller value (for smaller holes through her surviving entry of value $q-1$), and the other women hold surviving partners, so no pair blocks; this contradicts that $(i,j)$ is a hole.

\emph{The lists give the holes.} Conversely, in such a profile only the pairs of $H$ are demoted, so by the first part of the proof of Theorem~\ref{thm:spacing} they are holes, and every XOR stable matching avoiding them survives, because the comparison of an assigned surviving entry with an originally worse entry is unchanged. These matchings cover every other pair: at a complete value use the constant matching, and at an incomplete value one of the two constructions above, since at least one of the two pairs of labels through a pair has no hole at that value (two holes on a diagonal are excluded). So the holes are exactly $H$, and the first part applies.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:onehole}]
A single hole has a value $q\notin\{0,n-1\}$ by Theorem~\ref{thm:holes3}. By Theorem~\ref{thm:separatedholes} the woman can place it in exactly $q$ positions; summing $nq$ over $q=1,\ldots,n-2$ gives the count, and Theorem~\ref{thm:holes3} gives the maximum.
\end{proof}

\textbf{Checks:} The program \code{check\_profiles10.cpp} tests all $331{,}776$ profiles of order four with the men fixed ($1$, $12$, $66$ and $264$ profiles with zero to three missing pairs; the prescription of Theorem~\ref{thm:separatedholes} in both directions for the $33$ profiles to which it applies) and all $728{,}576$ two-sided profiles of order four whose distinct marked values differ by at least two, by testing every matching for blocking pairs. The program \code{incident.cpp} tests these and the further $606{,}050$ two-sided profiles of order four allowed in Theorem~\ref{thm:spacing}, $45{,}000$ of them with marks at all four values: marked pairs are never stable, the maximum is at most $I_4-D_4=8$ when a list changes, and the stable matchings are the XOR ones avoiding the marks when no diagonal is marked. The program \code{support.py} compares the tests and the word $W$ of Theorem~\ref{thm:supportfixed} with direct blocking tests for all $46{,}656$ profiles of order three and all $331{,}776$ profiles of order four with the men fixed at XOR lists ($2{,}028$ and $224$ feasible prescribed supports). These tests illustrate the statements; the proofs do not use them.

\section{Profiles at order eight and balanced splits at sixteen}\label{app:census}

This appendix proves Theorem~\ref{thm:census8}, Proposition~\ref{prop:completions} and Theorem~\ref{thm:balanced16}. The programs are in the folder \code{code/census}, and their outputs are the files \code{results/census\_*.out}. The catalogue of Theorem~\ref{thm:census8} is the file \code{code/census/profiles.txt}, with one profile of each class (its number, its number of stable matchings, the eight men's lists and the eight women's lists), and the table \code{code/census/catalogue.csv}, with one row per class. A \emph{round} of a history on eight men is a set of events of the same height, and a round is \emph{perfect} if it consists of four disjoint swaps. A \emph{normalized} profile is one whose man-optimal matching is the identity; a class under separate relabeling of men and women whose profiles have $\sigma$ relabelings of the men fixing a normalized member contains $8!/\sigma$ normalized and $(8!)^2/\sigma$ labeled profiles.

\subsection{The histories with at least 248 ideals at order eight}\label{sec:census-hist}

\textbf{Reduction:} Let $I$ be a profile with eight men and eight women and $s(I)\ge248$. By Proposition~\ref{prop:cost} it has a genuine history $W$ of cost $t=b(I)-8$ with $J(W)\ge248$. By Lemma~\ref{lem:finite} (Table~\ref{tab:values}: $U_t\le238$ for $t\le53$) the cost is $54$, $55$ or $56$, and by Corollary~\ref{cor:onemissing} it is not $55$. If $t=56$, then $s(I)=J(W)$ and $I$ is the profile that Proposition~\ref{prop:real} builds from $W$, as in the proof of Theorem~\ref{thm:spectrum8}. If $t=54$, then $J(W)=248$, since $U_{54}=248$.

\textbf{The histories at costs 54 to 56:} The program \code{layers.cpp} enumerates the words of genuine histories on eight men with at least $248$ ideals and cost $54$, $55$ or $56$, by height layers. A forward pass builds the records of all prefixes (the number of filters, the multiplicities of the filter supports with at most six men and the largest costs on sets of at most four men) with the local tests of Section~\ref{sec:local}, and replaces a record by another only under a comparison that cannot lose a completion with at least $248$ ideals; a backward pass bounds the number of ideals of every completion; a replay from the root recomputes the exact record of every prefix without replacements and writes every word of cost $54$, $55$ or $56$ with at least $248$ ideals. The program \code{replay.cpp} recounts the ideals of each written word and decides whether it is the word of a genuine history, trying before each layer every permutation of the men with the same latest event and every cyclic order of every event. Of the $2{,}637$ words, the genuine ones are:
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
ideals, cost & words & genuine & genuine, all rounds perfect & genuine, a round not perfect\\
\midrule
$248$, cost $54$ & $36$ & $36$ & $0$ & $36$\\
$248$, cost $55$ & $52$ & $0$ & $0$ & $0$\\
$248$, cost $56$ & $742$ & $90$ & $18$ & $72$\\
$250$, cost $56$ & $1{,}483$ & $51$ & $51$ & $0$\\
$252$, cost $56$ & $96$ & $0$ & $0$ & $0$\\
$254$, cost $56$ & $216$ & $24$ & $24$ & $0$\\
$268$, cost $56$ & $12$ & $12$ & $12$ & $0$\\
\bottomrule
\end{tabular}
\end{center}
Above $248$ the numbers of words and of genuine words are those found by \code{high.cpp} in the proof of Theorem~\ref{thm:spectrum8}, and every genuine word above $248$ consists of seven perfect rounds. The program \code{structure.py} recounts the ideals of the genuine words and records the shapes of their rounds:
\begin{enumerate}[label=(\roman*)]
\item at cost $54$ every round is perfect except the first or the last, which has three swaps, and adding the swap of the two men idle in that round gives an order with $268$ ideals;
\item at cost $56$ with $248$ ideals and a round that is not perfect, that round is round $2$, $4$ or $6$ and consists of two swaps and one four-cycle; the men of the four-cycle are the men of two swaps of the round before and of two swaps of the round after; before the four-cycle the two women of each of these earlier swaps have been held by the same men (over all permutations of men with the same latest event); and exactly ten antichains contain the four-cycle;
\item for each genuine word with $268$ ideals, deleting any swap of the first or the last round leaves $248$ ideals, and in each of the rounds $2$, $4$ and $6$ the four swaps fall into two pairs, each covering the men of two swaps of the round before and of two swaps of the round after, and replacing such a pair by a four-cycle leaves $248$ ideals.
\end{enumerate}

\textbf{Four-cycles:} In case~(ii) let $\{p,p'\}$ and $\{q,q'\}$ be the two earlier swaps. Each woman held by $p$ or $p'$ has been held by both, and the same holds for $q,q'$, so the four-cycle alternates between the two pairs, and replacing it by either of the two pairs of disjoint swaps between $\{p,p'\}$ and $\{q,q'\}$ that give each of the four men the woman the four-cycle gives him keeps the history genuine: each woman arrives at a man with the same earlier men as before. The two swaps have the predecessors and successors of the four-cycle and are incomparable, so each antichain containing the four-cycle is replaced by three antichains and the count becomes $248+2\cdot10=268$. Conversely, by~(iii) every history with $268$ ideals gives such four-cycles. So the genuine histories of cost $56$ with $248$ ideals and a round that is not perfect are exactly the histories obtained from a history with $268$ ideals by replacing two swaps of round $2$, $4$ or $6$ by a four-cycle.

\textbf{Deleted swaps:} In case~(i) suppose that the last round has three swaps, let $x,y$ be the idle men of this round and $X,Y$ the women they hold at the end. Every round before is perfect, so every man other than $x,y$ changes partner seven times and meets all eight women, while $x$ and $y$ meet seven women each; every woman other than $X,Y$ changes partner in all seven rounds and meets all eight men, while $X$ and $Y$ meet seven men each. The two pairs that do not occur are therefore $(x,Y)$ and $(y,X)$, and adding the swap $\{x,y\}$ at the end gives a genuine history $G$ of cost $56$; by~(i) it has $268$ ideals. If the first round has three swaps, the same count shows that $x$ never holds the initial partner of $y$ and $y$ never holds that of $x$, and $G$ starts with the partners of $x$ and $y$ interchanged and the swap $\{x,y\}$ before the first round. Hence every genuine history of cost $54$ with $248$ ideals is a history $G$ with $268$ ideals from which one swap $e$ of the first or of the last round is deleted, with the initial matching of $H$ equal to the matching of $G$ after $e$ if $e$ is in the first round. Conversely, by~(iii) every such deletion has $248$ ideals.

\textbf{Orbits:} The program \code{orbits8.py} builds the histories with $268$ ideals from the first six profiles of the catalogue, forms all their deletions of a swap of round $1$ or $7$ and all their four-cycles in rounds $2$, $4$ and $6$ (in both orientations), checks that every history is genuine and counts its ideals, and identifies two histories when a common relabeling of men and women that keeps the initial matching fixed maps one to the other. It finds $8$ orbits ($161{,}280$ histories) for the deletions in each of the rounds $1$ and $7$, $4$ orbits ($80{,}640$ histories) for the four-cycles in each of the rounds $2$, $4$ and $6$, and $6$ orbits ($40{,}320$ histories) with $268$ ideals.

\subsection{Proof of Theorem~\ref{thm:census8}}\label{sec:census-proof}

\textbf{Above 248:} Part~(a) and the first statement of~(b) are Theorem~\ref{thm:spectrum8}. By the table above, every genuine history with more than $248$ ideals consists of seven perfect rounds. In such a history every man changes partner in every round and every woman as well, so a pair that meets after $t$ rounds is ranked $t+1$ by the man and $8-t$ by the woman: the two ranks of every pair sum to nine.

\textbf{Perfect rounds:} The program \code{perfect8.cpp} enumerates all sequences of seven perfect rounds, starting from the identity matching, in which no man receives a woman twice ($2{,}580{,}480$ histories) and counts their ideals. A history of full cost determines its normalized profile (each man's list consists of his partners in order) and conversely, so these histories are the normalized profiles whose histories have seven perfect rounds. The counts at least $248$ occur $40{,}320$ times ($268$), $322{,}560$ times ($254$), $262{,}080$ times ($250$) and $483{,}840$ times ($248$); the next count is $240$.

\textbf{The catalogue:} The program \code{catalogue.cpp} reads the $4{,}920$ profiles of the catalogue, checks that the lists are permutations, counts the stable matchings of each profile from the definition of stability, forms the set of stable pairs and a canonical form under separate relabeling of men and women (the minimum over the $8!$ relabelings of the men, the man-optimal matching fixing the relabeling of the women; the number of relabelings attaining the minimum is $\sigma$), checks that the $4{,}920$ canonical forms are distinct and that the counts, numbers of stable pairs and class sizes agree with \code{catalogue.csv}. The classes with $268$, $254$ and $250$ stable matchings number $6$, $32$ and $34$ and contain $40{,}320$, $322{,}560$ and $262{,}080$ normalized profiles. These are the numbers of the perfect census, so the catalogue contains every class with more than $248$ stable matchings; this proves part~(c) above $248$ (the labeled numbers are $8!$ times the normalized ones).

\textbf{248 with all pairs:} A profile with $248$ stable matchings and $64$ stable pairs has a genuine history of cost $56$ with $248$ ideals, either with seven perfect rounds ($483{,}840$ normalized profiles) or, by Section~\ref{sec:census-hist}, with a four-cycle in round $2$, $4$ or $6$ ($3\cdot80{,}640=241{,}920$ normalized profiles in $12$ orbits). The catalogue has $64$ classes with $248$ stable matchings and $64$ stable pairs, with $725{,}760=483{,}840+241{,}920$ normalized profiles; so it contains all of them, $12$ classes with a four-cycle and $52$ with seven perfect rounds.

\textbf{248 with 62 pairs:} A profile $I$ with $248$ stable matchings and fewer than $64$ stable pairs has $62$, and its history $H$ is one of the deletions of Section~\ref{sec:census-hist}. By the proof of Proposition~\ref{prop:cost}, each man ranks the women he meets in $H$ in the order in which he meets them and each woman ranks the men in the reverse order. Every person except the two men $x,y$ and the two women $X,Y$ of the two missing pairs meets all eight partners, so $I$ is determined by $H$ and by the positions of the missing partner in the lists of $x$, $y$, $X$ and $Y$: $8^4=4{,}096$ possibilities. The program \code{completions.cpp} takes one history from each of the $16$ orbits of deletions (each has a stabilizer of order $2$), counts the stable matchings of all $4{,}096$ profiles and keeps those with exactly $248$ stable matchings and exactly the $62$ pairs of $H$ as stable pairs: $575$ for each history, in $299$ classes for each orbit. This gives $16\cdot299=4{,}784$ classes and $2\cdot161{,}280\cdot575=185{,}472{,}000$ normalized profiles, and the set of their canonical forms equals the set of the $4{,}784$ catalogue classes with $248$ stable matchings and $62$ stable pairs. Proposition~\ref{prop:completions} with $n=8$ gives the same number $575$ and shows that in these profiles the stable matchings are exactly the matchings of the ideals of $H$.

\textbf{Totals:} At $248$ there are $64+4{,}784=4{,}848$ classes and $725{,}760+185{,}472{,}000=186{,}197{,}760$ normalized profiles, that is $7{,}507{,}493{,}683{,}200$ labeled ones, and $4{,}920$ classes with at least $248$ stable matchings. This proves parts~(c) and~(d). \qed

\subsection{Proof of Proposition~\ref{prop:completions}}\label{sec:completions-proof}

\textbf{Aligned histories:} We use three properties of an aligned history $P$ on $n=2m$ men, which follow from the definition by induction on $n$. Its parts are aligned histories. Every man has $n-1$ events and meets all $n$ women, and every woman meets all $n$ men. For a part $X$ (of size at least two) and a man $i$ of $X$, the down-set of the last event of $i$ in $X$ contains every event of $X$ in or before the bridge of $X$, and the first event in $X$ of every man of $X$: if the trailing parts of $X$ have no events ($X$ has two men), the last event of $i$ is the bridge swap; otherwise it lies in the trailing part on the half of $i$, and by induction its down-set contains the first event there of every man of that half, which lies above his bridge swap; every bridge swap of $X$ has a man in each half, so all bridge swaps of $X$ are below, and every earlier event of $X$ lies below the bridge swap of one of its men.

\textbf{The rank test:} Let $H$ arise from $P$ by deleting a swap $\{a,b\}$ of the last round, and let $X$ and $Y$ be the women held by $a$ and $b$ at the end of $H$; in $P$, $a$ receives $Y$ and $b$ receives $X$ in the deleted swap. Every person other than $a,b,X,Y$ meets all $n$ partners in $H$, while $(a,Y)$ and $(b,X)$ do not occur, so a profile as in the proposition is given by four positions: $Y$ has $h$ women above it in the list of $a$ and $a$ has $w$ men above it in the list of $Y$ ($0\le h,w\le n-1$), and similarly $h',w'$ for $(b,X)$. Let $p_K$ denote the matching of an ideal $K$ of $H$. A pair that occurs in $H$ does not block $p_K$, by the proof of Proposition~\ref{prop:real}, since the inserted partners do not change the order of the partners met in $H$. After $c$ changes, $a$ prefers $Y$ to his partner if and only if $c\ge h$; after $d$ changes, $Y$ prefers $a$ to her partner if and only if $d\le n-2-w$. Since $a$ has $n-2$ events, $(a,Y)$ never blocks if $h=n-1$. For $h\le n-2$ let $s(h)$ be the number of events of $Y$ below the $h$-th event of $a$ ($s(0)=0$); it is the least number of changes of $Y$ in an ideal containing the first $h$ events of $a$, and it does not decrease with $h$. Hence $(a,Y)$ blocks no $p_K$ if and only if
\[
 h=n-1\qquad\text{or}\qquad w\ge n-1-s(h).
\]

\textbf{The recurrence:} We show $s=s_n$ with $s_2(0)=0$ and, for $0\le h\le n-2$,
\[
 s_n(h)=\begin{cases}0,&h<m,\\ m/2,&m\le h<3m/2,\\ m+s_m(h-m),&3m/2\le h\le n-2.\end{cases}
\]
Let $a$ lie in the half $M_2$ with trailing part $D$, let $M_1$ be the other half with leading part $A$, and let $Q_a\ni a$ and $Q'$ be the halves of $D$. The first $m-1$ events of $a$ lie in his leading part, the $m$-th is his bridge swap, and the others lie in $D$. The women held by $M_2$ after the bridge are those held by $M_1$ before it, and every bridge exchanges the sets of women held by the two halves of its part. In $P$ the woman $Y$ ends at $a\in Q_a$, so she enters $D$ at a man of $Q'$, and she reaches $M_2$ from a man of $M_1$ who is bridged to $Q'$. By alignment, the trees of $A$ and of $D$ (oriented towards the bridge) coincide, and their top splits are the splits of $A$ and of $D$; so the men of $M_1$ bridged to $Q_a$ form one half $R$ of $A$, those bridged to $Q'$ form the other half $R'$, and $Y$ is held by a man of $R'$ at the end of $A$. In $A$, $Y$ has $m/2-1$ events in a leading part of $A$, one at the bridge of $A$ and $m/2-1$ in the trailing part of $A$ on $R'$.

For $h<m$ the $h$-th event of $a$ lies in his leading part, which has no event below it outside $M_2$; so $s(h)=0$. For $m\le h<3m/2$ the event is the bridge swap of $a$ (with a man of $R$) or an event of the leading part of $D$ on $Q_a$; the events below it are events of $M_2$ before the bridge, bridge swaps of men of $Q_a$, events of the leading part of $D$ on $Q_a$, and events of $A$ below the last events of men of $R$. By the third property, these contain every event of $A$ in or before its bridge, and they contain no event of the trailing part of $A$ on $R'$ and no event of $Y$ in $D$ (she is in $Q'$ before the bridge of $D$). So $s(h)=m/2$, already for $h=m$. For $h\ge3m/2$ the event is the bridge swap of $a$ in $D$, with a man of $Q'$, or a later event of $a$. By the third property applied to the leading part of $D$ on $Q'$, the first events there of all men of $Q'$ lie below it, hence their bridge swaps, hence the last events in $A$ of all men of $R'$; among them is the event at which $Y$ arrived at her last holder in $A$. So all $m-1$ events of $Y$ in $A$ and her bridge swap lie below, and the events of $Y$ in $D$ below the event are counted within $D$, since all relations between events of $D$ come from $D$. In $D$, an aligned history on $m$ men, $Y$ is the woman that $a$ receives in the last swap, so this number is $s_m(h-m)$. This proves the recurrence. For $n=4$ the third range is empty.

\textbf{The count:} Summing, $B_n=\sum_{h=0}^{n-2}s_n(h)=m^2/4+m(m/2-1)+B_m$, so $B_n=(n/2-1)^2$ by induction from $B_2=0$. The number of pairs $(h,w)$ that pass the test is $n+\sum_{h=0}^{n-2}(s_n(h)+1)=n+(n-1)+B_n=n+n^2/4$. The deleted swap is symmetric in $a$ and $b$, so the test for $(b,X)$ is the same, and $(n+n^2/4)^2$ profiles make every $p_K$ stable.

\textbf{The extreme matchings:} Let the profile pass both tests. Every man other than $a,b$ has his initial partner first. In the meet (for the men) of $p_\varnothing$ with any stable matching, these men keep their initial partners, so $a$ and $b$ share the initial partners of $a$ and $b$; the initial partner of $b$ is not $Y$ (the man $b$ has events), so $a$ ranks it below his own initial partner, and $p_\varnothing$ is man-optimal. Similarly every woman other than $X,Y$ ranks her final partner first, so if $p_H$ (the final matching) is not woman-optimal, the matching that gives $X$ to $b$ and $Y$ to $a$ and agrees with $p_H$ elsewhere is stable and preferred by both $X$ and $Y$, which means $w=w'=0$. Since $s_n(h)\le n-2$, the test then forces $h=h'=n-1$: the profile is the profile of $P$, with $I_n$ stable matchings and all $n^2$ pairs. In every other profile that passes both tests, the matchings $p_K$ along a linear extension of $H$ form a chain from the man-optimal to the woman-optimal stable matching in which consecutive matchings differ by one swap; no matching lies strictly between two such matchings, so the chain is maximal, and the proof of Proposition~\ref{prop:cost} gives $s(I)\le J(H)$ with the stable pairs those of $H$. Since every $p_K$ is stable, the stable matchings are exactly the $p_K$. Conversely, a profile whose stable matchings are the $p_K$ passes both tests and is not the profile of $P$. This gives $(n+n^2/4)^2-1$ profiles.

\textbf{The first round:} Exchange the roles of men and women and reverse time. Each person then ranks the partners of the other side in the order of the new history, the deleted first swap becomes a deleted last swap, and ideals correspond to complements, so it suffices that the new history $P^*$ is aligned. Its parts are the duals of the parts of $P$, in reversed order: the women held by the half $M_1$ before the bridge form a half of $P^*$, whose leading part is the dual of the trailing part on $M_2$, and the bridge swaps of $P$ exchange the women of the two halves. In a part oriented towards a boundary, the women held by a set of its men at that boundary are the women of the corresponding part of the dual; by induction, the tree of an oriented part on its men is carried to the tree of the dual part on its women by the matching at that boundary. At a bridge a man and the woman he receives have the same label, so the four trees at each bridge of $P^*$ are those of $P$ and coincide. \qed

\textbf{Checks:} The program \code{ranks.py} computes $s(h)$ from the down-sets for all $48$ deletions of a first-round or last-round swap of the six histories with $268$ ideals and for the XOR history and its dual at $n=4,8,\ldots,128$, checks the recurrence, $B_n=(n/2-1)^2$ and the number $n+n^2/4$ of passing pairs, and prints $(n+n^2/4)^2-1$: $63$, $575$, $6{,}399$, $82{,}943$, $1{,}183{,}743$, $17{,}842{,}175$. At $n=8$ the number $575$ is also the number of profiles kept by \code{completions.cpp} in the proof of Theorem~\ref{thm:census8}.

\subsection{Proof of Theorem~\ref{thm:balanced16}}\label{sec:balanced-proof}

Throughout, $A,B$ and $C,D$ are the four histories on eight men before and after the transfer, oriented towards it as in Appendix~\ref{app:recursive}, and $f_X$ are their boundary counts. When the transfer consists of swaps, $P$ is a recursive history on sixteen men with these four blocks, and~\eqref{eq:recbridge} holds.

\textbf{Step 1, longer cycles:} Suppose the transfer contains a cycle of length $2r\ge4$. Each man of such a cycle receives the woman of the next man, and the men alternate between the groups: $x_1,y_1,\ldots,x_r,y_r$ with $x_i$ in the first group. Replace it by the $r$ swaps $\{x_i,y_i\}$. Then $x_i$ receives the same woman as before and $y_i$ the woman of $x_i$ instead of that of $x_{i+1}$; after the transfer the second group holds the same set of women as before, and we keep all later events, which permutes the names of these women in the later history of the second group. Doing this for every cycle of length at least four gives a balanced split history $P'$ (genuine, since after the transfer each group holds only women it has not held before) with the same cost and a transfer of eight swaps. Map each event of $P'$ to the event of $P$ it comes from. Consecutive events of a man in $P'$ map to consecutive events of the same man in $P$, so $u<v$ in $P'$ implies that the image of $u$ is at most that of $v$, with equality only if $u$ and $v$ come from the same cycle; two swaps from the same cycle are incomparable, since a chain between them would give a cycle in $P$. Choose one swap of each cycle as its representative. Replacing each cycle in an antichain of $P$ by its representative maps the antichains of $P$ injectively to antichains of $P'$, and no image contains a swap $s$ that is not a representative:
\[
 J(P)\le J(P')-N_s,
\]
where $N_u$ is the number of antichains of $P'$ that contain the event $u$.

If $J(P')\le190{,}112$, then $J(P)<190{,}112$. Otherwise, by Theorem~\ref{thm:recspectrum}, all blocks of $P'$ have cost $56$ and more than $248$ ideals, $P'$ has full cost, and by its proof all four blocks are exact: $f_X(T)=F_{Z_X}(T)$ for $T\ne\varnothing$, with the trees $Z_X$ of Lemma~\ref{lem:boundary8}. With $L=L(Z_A,Z_B,Z_C,Z_D)$ of Lemma~\ref{lem:fourtrees},
\[
 J(P')=L-(268^2-J(A)J(B))-(268^2-J(C)J(D))\le L .
\]
If two of the trees had different top splits, the proof of Lemma~\ref{lem:fourtrees} would give $L\le195{,}472-(10^2-2^4)^2=188{,}416$; so the four trees have a common top split, which we take to be $\{0,1,2,3\},\{4,5,6,7\}$. An antichain contains the transfer swap $u$ if and only if its ideal contains $u$ and no later event of the men of $u$, so
\[
 N_u=\sum_{T\subseteq[8]\setminus\{u\}}F_{Z_A}(T\cup\{u\})F_{Z_B}(T\cup\{u\})F_{Z_C}([8]\setminus T)F_{Z_D}([8]\setminus T).
\]
The program \code{split16\_bounds.py} evaluates $L$ and all $N_u$ for the $9^4$ choices of four trees with this top split: $L>190{,}112$ for $261$ choices, and then $N_u\ge L-190{,}112$ for every $u$, with equality only for the nine choices of four equal trees ($L=195{,}472$, $N_u=5{,}360$); for $L=191{,}720$ the least $N_u$ is $5{,}080$, and for $L=190{,}648$ it is $5{,}000$ or $4{,}824$. Hence $J(P)\le L-N_s\le190{,}112$, and equality forces $J(P')=L=195{,}472$, so $P'$, and with it $P$, has full cost. So a balanced split history with a cycle longer than a swap in its transfer has at most $190{,}112$ ideals, and fewer if a pair is missing.

\textbf{Step 2, above 190,112:} If $J(P)>190{,}112$, the transfer consists of swaps by Step~1, and Theorem~\ref{thm:recspectrum} gives full cost, blocks of cost $56$ with $250$, $254$ or $268$ ideals, and the three values. In both cases of its proof (all parts maximal, or one part not maximal) all four blocks are exact. The program \code{blocks72.py} reads the $72$ histories with more than $248$ ideals from the catalogue (seven perfect rounds, by Theorem~\ref{thm:census8}) and tests all $315$ ordinary trees in both orientations: $68$ of the $72$ have a tree with equal boundary counts in both orientations, and each of them splits into two groups of four men with rounds $1$--$3$ and $5$--$7$ inside the groups and round $4$ across them; the other $4$ have $250$ ideals, no such tree in either orientation, and do not split. So an exact block splits. Within a group, three rounds of two swaps in which every man meets four women have the pairings $\pi,\pi',\pi$ with $\pi'\ne\pi$ (the third pairing in the third round would return a woman), so each group history is a recursive history on four men, and the block is recursive. For a split block the program also records how the four histories on four men pair the four crossing swaps, and checks that the count is $232+2\sum_i2^{c_i}$, where $c_i$ is the number of these histories with the pairing $i$, as in the proof of Lemma~\ref{lem:fourtrees}: the multiplicities are $(4)$ for $268$, $(3,1)$ for $254$ and $(2,2)$ for $250$. Attainment of the values $195{,}472$, $191{,}720$ and $190{,}648$ is part of Theorem~\ref{thm:recspectrum}.

\textbf{Step 3, the value 190,112:} The program \code{fourcycle16.py} builds the aligned history on sixteen men from the XOR history on each group (with the transfer $\{i,i+8\}$) and replaces the swaps $\{0,8\},\{1,9\}$ by the four-cycle in which $0,8,1,9$ receive the partners of $9,0,8,1$. It checks that the result is genuine and meets all $256$ pairs, and counts $195{,}472$ ideals for the aligned history, $5{,}360$ antichains containing $\{1,9\}$, and $190{,}112$ ideals for the four-cycle history, in agreement with Step~1. The program \code{count16.cpp} counts directly the stable matchings and stable pairs of the five profiles in \code{code/census/sixteen.txt}: $195{,}472$, $191{,}720$, $190{,}648$ and $190{,}112$ with all $256$ pairs (the fourth is the profile of the four-cycle history), and $190{,}112$ with $254$ pairs. With Steps~1 and~2 this proves~(a) and~(b).

\textbf{Step 4, a missing pair:} Let $P$ have cost below $240$ and $J(P)\ge190{,}112$. By Step~1 the transfer consists of swaps, and by Theorem~\ref{thm:split16} $J(P)=190{,}112$. Its proof gives
\[
 J(P)\le J(A)J(B)+J(C)J(D)+\tfrac12\bigl(Z(A,C)+Z(B,D)\bigr),
\]
and with Lemma~\ref{lem:weighted16} and $ab-xy\ge\frac{31}{67}(a^2-x^2+b^2-y^2)$ for $x\le a$, $y\le b$, $a,b\in\{248,268\}$,
\[
 J(P)\le a_Aa_B+a_Ca_D+51{,}824-\bigl(\tfrac{31}{67}-\tfrac14\bigr)\textstyle\sum_X\bigl(a_X^2-J(X)^2\bigr).
\]
Some block has cost below $56$. If two or more had, the right side would be at most $248\cdot268+248\cdot268+51{,}824=184{,}752$ or $248^2+268^2+51{,}824=185{,}152$. So exactly one block $H$ has cost below $56$, $J(H)=248$, and the other three have $268$ ideals and cost $56$. By the reduction in Section~\ref{sec:census-hist} the block $H$ has cost $54$, and $H=G-e$ for a genuine history $G$ with $268$ ideals and a swap $e$ of its first or last round.

If $e$ is in the round of $G$ next to the transfer (the last round in the orientation of $H$), the partner of $H$ in the pairs $(A,C)$, $(B,D)$ is a block with $268$ ideals, exact for a tree $Z$ by Lemma~\ref{lem:boundary8}. The program \code{split16\_bounds.py} computes $Z(H,Z)=\sum_{\varnothing\ne T\subsetneq[8]}f_H(T)^2F_Z([8]\setminus T)^2$ for the $48$ histories obtained from the six histories with $268$ ideals by deleting a swap of the last round, in both orientations, and all $315$ trees: the largest value is $43{,}632$. With $Z\le51{,}824$ for the other pair,
\[
 J(P)\le248\cdot268+268^2+\tfrac12(43{,}632+51{,}824)=186{,}016<190{,}112,
\]
a contradiction. So $e$ is at the far end of $H$: in the first round of $P$ if $H$ is $A$ or $B$, in the last round if $H$ is $C$ or $D$. Replace $H$ by $G$; the result $P_G$ is a split history with the same groups. In the orientation of $H$ the swap $e$ is a minimal event of $G$, so adding $e$ maps the ideals of $H$ injectively to ideals of $G$ with the same demands, and $f_G(T)\ge f_H(T)$ for all $T$, with $f_G(\varnothing)-f_H(\varnothing)=20$. In~\eqref{eq:recbridge} the term of the empty set for the side of $H$ (or of the full set, if $H$ is $C$ or $D$) is the product of the two counts on that side, so
\[
 J(P_G)\ge J(P)+20\cdot268=195{,}472 .
\]
By Theorem~\ref{thm:split16}, $J(P_G)=195{,}472$, and by the proof of Theorem~\ref{thm:recspectrum} all four blocks of $P_G$ have $268$ ideals and are exact, and their four trees coincide. By \code{blocks72.py}, each block with $268$ ideals is recursive with the pairing multiplicities $(4)$, and the tree giving equality is the tree of its split: forwards the two groups with the pairs of round $7$, backwards the two groups with the pairs of round $1$. So $P_G$ is aligned, and $P$ arises from it by deleting a swap of its first or last round.

Conversely, let $P$ be aligned and delete a swap $e$ of its first round, in the block $A$ say. The ideals of the shortened history correspond to the ideals of $P$ that contain $e$. An ideal of $P$ avoiding $e$ contains no event of the men of $e$ in $A$ and, by Lemma~\ref{lem:reach}(a) ($A$ has end-to-end reach), no crossing swap; so it is an ideal of $A$ avoiding $e$ ($268-248=20$ of them) together with an ideal of $B$, and there are $20\cdot268=5{,}360$ of them. The deletion has $195{,}472-5{,}360=190{,}112$ ideals and cost $238$; deletions in the last round follow by reversing time. This proves~(c).

\textbf{Profiles:} If a profile has a reduction to a balanced split history $W$ and $s(I)>190{,}112$, then $J(W)>190{,}112$, so $W$ has full cost and $s(I)=J(W)$ as in the proof of Theorem~\ref{thm:recspectrum}. If $I$ has a missing stable pair, $W$ has cost below $240$ and $s(I)\le J(W)\le190{,}112$; if equality holds, $W$ is an aligned history with one swap of its first or last round deleted, and by Proposition~\ref{prop:completions} with $n=16$ exactly $6{,}399$ profiles with the stable pairs of $W$ have the matchings of the ideals of $W$ as their stable matchings. \qed

\section{Programs}\label{app:audit}
All programs and their saved outputs are in the folders \code{code} and \code{results} of the repository named in the last section; \code{code/README.md} gives for each program the command, the run time and the statement it supports. The Python programs use the standard library only; they test their claims with assertions. Table~\ref{tab:programs} lists them.

\begin{table}[p]
\centering\footnotesize\renewcommand{\arraystretch}{1.05}
\caption{Programs and the statements they support.}\label{tab:programs}
\begin{tabular}{@{}p{.30\linewidth}p{.66\linewidth}@{}}
\toprule
Program & What it computes\\
\midrule
\code{all.cpp}, \code{verify.cpp} & the table $U_0,\ldots,U_{56}$ (Lemma~\ref{lem:finite}) with the comparison rules of Lemma~\ref{lem:dom} and Appendix~\ref{app:verify}\\
\code{check\_layers.cpp} & the layer generator of \code{all.cpp} against all labeled layers (Lemma~\ref{lem:layers})\\
\code{UpperBound.cs} & the same table by a separate C\# program (Section~\ref{sec:results})\\
\code{witnesses.py}, \code{additional.py}, \code{ideals.py} & the profiles with 268 and 248 stable matchings, the one-list example and the counts $J(W_k)$, from the definitions\\
\code{check\_tables.py}, \code{compare.py} & the saved tables against each other and against Table~\ref{tab:values}\\
\code{order4.py} & $H_4=8$ and $M_4=10$ from all histories on four men (Section~\ref{sec:history})\\
\code{xor\_family.py} & Lemma~\ref{lem:freq} and Proposition~\ref{prop:witness} at $n=2,4,8,16$ from the definition of stability\\
\code{full250.py} & the full-support profiles with 250 and 190,648 stable matchings (Section~\ref{sec:250})\\
\code{high.cpp}, \code{spectrum\_check.cpp}, \code{verify\_profiles.py} & Theorem~\ref{thm:spectrum8} and Lemma~\ref{lem:boundary8}: the counts above 248 at cost 56, the separate check, the three profiles; Corollary~\ref{cor:onemissing} (\code{spectrum\_check.cpp} at cost 55)\\
\code{onelist\_check.py} & Corollary~\ref{cor:onemax} for all single changed lists at orders four and eight\\
\code{window\_base.py}, \code{window\_check.py} & the base of Theorem~\ref{thm:onelist} (Appendix~\ref{app:window}) and the relations of Section~\ref{sec:onelist} at $n=4,8,16$\\
\code{width\_check.py}, \code{width16.py} & the arithmetic of Corollary~\ref{cor:width} and the values $C(5)=8$, $C(7)=27$ of Proposition~\ref{prop:width16}\\
\code{separated\_check.py} & random tests of Theorem~\ref{thm:many} at orders four and eight\\
\code{split16.cpp} & Lemma~\ref{lem:weighted16} (used in Lemma~\ref{lem:outer}, Theorem~\ref{thm:blocks})\\
\code{ends.cpp}, \code{check\_ends.py} & the table in the proof of Theorem~\ref{thm:fullend}\\
\code{gap.cpp} & the table in the proof of Theorem~\ref{thm:gap}\\
\code{bound/verify.py}, \code{account.py}, \code{envelope.py}, \code{linkcheck.py}, \code{checkfive.py}, \code{checkdeep.py}, \code{checkcash.py}, \code{chaincheck.py}, \code{checkplus.py}, \code{payments.py}, \code{grants.py}, \code{earn.py}, \code{exactfee.py}, \code{rank.py} & the finite comparisons of Section~\ref{sec:general} for its tables, Proposition~\ref{g-prop:links}, Lemmas~\ref{g-lem:second5}, \ref{g-lem:cffp}, \ref{g-lem:sixpay} and~\ref{g-lem:six}, Section~\ref{g-sec:grants}, and the comparisons in Lemmas~\ref{g-lem:donor}, \ref{g-lem:chain4} and~\ref{g-lem:common}\\
\code{bound/sixteen/run.py} & the auxiliary table at sixteen couples ($M_{16}\le451{,}347$, weaker than Theorem~\ref{thm:sixteen})\\
\code{bound/few16.py} & Corollary~\ref{g-cor:few}: the bound by the number of stable pairs at sixteen couples\\
\code{bound/histories.py}, \code{special5.py}, \code{checkshort.py}, \code{testplus.py}, \code{testgrants.py}, \code{testfee.py}, \code{testtail.py} & tests of the lemmas, the payments and the five-label structure of Section~\ref{sec:general} (illustration only)\\
\code{bound/dual/dual.py} & the lower end $2.475842378$ of the fixed search of Section~\ref{sec:general}\\
\code{round\_check.py} & Theorem~\ref{thm:roundloss}: the window bounds, \eqref{eq:periodinc}, \eqref{eq:prefixperiod} and $I_n-L_n$ for $n\le256$, and the numbers in the proof of Theorem~\ref{thm:treereflect}\\
\code{incident.cpp} & tests of Theorem~\ref{thm:spacing} on all eligible two-sided profiles of order four (illustration only)\\
\code{support.py} & tests of Theorem~\ref{thm:supportfixed} at orders three and four (illustration only)\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[p]
\centering\footnotesize\renewcommand{\arraystretch}{1.05}
Table~\ref{tab:programs} (continued).\par\medskip
\begin{tabular}{@{}p{.30\linewidth}p{.66\linewidth}@{}}
\toprule
Program & What it computes\\
\midrule
\code{sixteen/complete/check.py} & Lemma~\ref{u-lem:complete}: the caps for complete histories with $117$ to $120$ events\\
\code{sixteen/rooted/past.cpp}, \code{check.py} & Lemma~\ref{u-lem:rooted}: the reserves and pair caps at $119$ and $120$ events from the rooted pasts\\
\code{sixteen/windows/check.py} & Lemma~\ref{u-lem:windows}: the triple caps at $117$ to $120$ events from window sizes\\
\code{eightcuts/verify\_general.cpp}, \code{verify\_swaps.cpp}, \code{verify\_exact.cpp} & the first three certificates of Proposition~\ref{w8-prop:retained}\\
\code{sixteen/bounds/strengthen.py} & the pair and triple caps at sixteen couples (file \code{caps.csv}, with Lemma~\ref{u-lem:tail} from \code{active.py}) and the check on four men of Lemma~\ref{u-lem:short}\\
\code{verify\_density.cpp} (folder \code{eightcuts}) & the five certificates with a density entry at sixteen couples (Proposition~\ref{w8-prop:charges})\\
\code{eightcuts/gates.py}, \code{bound.py}, \code{combine.py} & Lemmas~\ref{w8-lem:small} and~\ref{w8-lem:rows}, Propositions~\ref{w8-prop:siblings} and~\ref{w8-prop:cut}, the bound $445{,}299$ of Theorem~\ref{thm:sixteen} and the arithmetic of Theorem~\ref{thm:widtheight}\\
\code{groups/verify.py}, \code{groups/direct.py} & the local XOR cells, the modified cell and the cycle inequalities for $2\le a\le100$ in the proofs of Theorems~\ref{thm:fourexact} and~\ref{thm:fourblocks}, and direct counts of the block profiles at orders $4$, $8$, $16$\\
\code{widthfive/four.py}, \code{score8.cpp}, \code{score12.py} & the checks on four, eight and twelve men in the proof of Theorem~\ref{thm:widthfive}\\
\code{swaps/check.py}, \code{local\_score.cpp} & Theorem~\ref{thm:fewswaps}: the exact certificate and the score on ten men\\
\code{covered/check.py}, \code{short\_binary.py} & Theorem~\ref{thm:covered} (histories with $56$ gates)\\
\code{fifteen/verify\_fifteen.cpp} & the charge certificates for $8\le n\le15$ (Appendix~\ref{app:upper})\\
\code{fifteen/bounds/counts.py} & the caps of Table~\ref{tab:caps}, the bound $189{,}234$ and the products of Corollary~\ref{cor:disconnected}\\
\code{sixcuts/verify\_sixcuts.cpp} & the charges with credits of Proposition~\ref{w6-prop:credits}, in the form~\eqref{w6-eq:credits2}\\
\code{sixcuts/refined.py} & the prices on gate antichains of Proposition~\ref{w6-prop:gates}\\
\code{sixcuts/deficits.py} & Proposition~\ref{w6-prop:deficient}\\
\code{sixcuts/small.py}, \code{five.py}, \code{two.py}, \code{local.py} & the capacities of Lemmas~\ref{w6-lem:cap}, \ref{w6-lem:small} and~\ref{w7-lem:edges}\\
\code{sixcuts/width\_six.py} & the arithmetic of Theorem~\ref{thm:widthsix}\\
\code{verify\_sevencuts.cpp}, \code{refined.py} (folder \code{sevencuts}) & Propositions~\ref{w7-prop:credits} and~\ref{w7-prop:gates}\\
\code{sevencuts/width\_seven.py} & the arithmetic of Theorem~\ref{thm:widthseven}\\
\code{sixcuts/examples/verify.py} & the two histories of width six with $77{,}120$ and $64{,}624$ stable matchings\\
\code{flexend.cpp}, \code{scan\_transfer.py} & the table of Theorem~\ref{thm:flexend}\\
\code{audit\_flex.cpp} & the local tables of \code{flexend.cpp}, recomputed separately\\
\code{squares.cpp}, \code{zero.cpp}, \code{windows.cpp}, \code{five\_windows.py} & Proposition~\ref{o-prop:one} and Lemma~\ref{o-lem:five}\\
\code{runs.cpp}, \code{run\_audit.cpp} & Theorem~\ref{thm:runs}\\
\code{two\_transfers.py}, \code{run\_example.py} & Examples~\ref{o-ex:two} and~\ref{o-ex:run}\\
\code{thin.py}, \code{deficits.py} & the histories of Proposition~\ref{prop:deficits} at small orders and the limit interval\\
\code{count\_stable.py} & the five recounted lower bounds of Table~\ref{tab:upper}, from the published preference lists\\
\code{cell\_tests.py}, \code{rigid\_tests.py}, \code{blocking.cpp} & tests of Theorems~\ref{thm:topbudget}, \ref{thm:top8}, \ref{thm:firstrigidity} and Corollary~\ref{cor:cellcounts} (illustration only)\\
\code{top\_rigidity.py} & the table of Theorem~\ref{thm:firstrigidity}\\
\code{reach8.py}, \code{doubled4.py} & Lemma~\ref{lem:reach8} and Theorem~\ref{thm:doubled} at $n=4$\\
\code{holes3.py} & the window check of Theorem~\ref{thm:holes3}\\
\code{check\_profiles10.cpp} & tests of Theorems~\ref{thm:spacing}, \ref{thm:holes3} and~\ref{thm:separatedholes} at order four (illustration only)\\
\code{gram.cpp}, \code{discount.cpp} & Lemmas~\ref{lem:gram} and~\ref{lem:discount}, and~\eqref{eq:sidecharge}\\
\code{spectrum.py}, \code{third.py}, \code{second.py} & \eqref{eq:sidecharge}, the values of Theorem~\ref{thm:recspectrum}, Lemma~\ref{lem:fourtrees} at size four, Propositions~\ref{prop:second} and~\ref{prop:seventenths}\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[p]
\centering\footnotesize\renewcommand{\arraystretch}{1.05}
Table~\ref{tab:programs} (continued).\par\medskip
\begin{tabular}{@{}p{.30\linewidth}p{.66\linewidth}@{}}
\toprule
Program & What it computes\\
\midrule
\code{census/catalogue.cpp} & the catalogue of Theorem~\ref{thm:census8}: stable matchings, stable pairs, classes and class sizes of its $4{,}920$ profiles\\
\code{census/perfect8.cpp} & the histories of seven rounds of four disjoint swaps at order eight and their numbers of ideals\\
\code{census/layers.cpp}, \code{replay.cpp} & the histories with at least $248$ ideals at costs $54$--$56$ and which of them are genuine\\
\code{census/structure.py}, \code{orbits8.py} & the shapes of these histories, the four-cycles and deleted swaps at $248$, and their orbits\\
\code{census/completions.cpp} & the $575$ completions and the $4{,}784$ classes with $62$ stable pairs (Theorem~\ref{thm:census8})\\
\code{census/blocks72.py} & the splits of the blocks with more than $248$ ideals (Theorem~\ref{thm:balanced16})\\
\code{census/split16\_bounds.py} & the bound $43{,}632$ and the antichains through a transfer swap in Theorem~\ref{thm:balanced16}\\
\code{census/fourcycle16.py}, \code{count16.cpp} & the histories and profiles at sixteen couples of Theorem~\ref{thm:balanced16}\\
\code{census/ranks.py} & the recurrence of Proposition~\ref{prop:completions} for $n\le128$\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[p]
\centering\footnotesize\renewcommand{\arraystretch}{1.05}
Table~\ref{tab:programs} (continued; programs added in version 1.7).\par\medskip
\begin{tabular}{@{}p{.30\linewidth}p{.66\linewidth}@{}}
\toprule
Program & What it computes\\
\midrule
\code{halves/seven.cpp}, \code{low.py}, \code{triples.py} & Propositions~\ref{oh-th:shortbridge} and~\ref{oh-th:low} and Corollary~\ref{oh-cor:lowcell} (cells of Theorem~\ref{thm:halves})\\
\code{halves/prefix.cpp}, \code{small.cpp} & Proposition~\ref{oh-th:genuine}: prefix envelopes and reductions to cost at most $15$\\
\code{halves/kernels.cpp}, \code{lift.cpp}, \code{compare\_kernel\_scores.cpp}, \code{count\_layers.py}, \code{operators.py} & Theorem~\ref{thm:halves}: the kernel tests ($74{,}231{,}872$ records, $163{,}209$ forwarded), the graph refinement with no unresolved case, and two independent recomputations\\
\code{halves/shapes.cpp} (with \code{split16.cpp}) & Theorem~\ref{thm:equalitydeletion}: the order-eight paths at costs $54$, $55$ and $56$\\
\code{halves/gaps.cpp}, \code{weighted.cpp}, \code{tails.cpp}, \code{iterate.py} & Theorems~\ref{oh-th:blank}, \ref{oh-th:weighted} and~\ref{thm:iterate}: comparisons for connected omissions, the order-eight tail bounds, the constants $0.2289$ and $0.3135$\\
\code{overlap/export.cpp}, \code{upper.cpp}, \code{overlap.py}, \code{beyond.cpp}, \code{exceptions.py}, \code{gap.py} & Lemma~\ref{ov-lem:exposures} at order eight, Lemma~\ref{ov-lem:twoends} at orders $4$, $8$, $16$, Lemma~\ref{ov-lem:near} and Theorem~\ref{thm:near16}\\
\code{separation/check20.py}, \code{check.py} & Theorem~\ref{thm:separation}: the vector tests and the sharpness words\\
\code{sixteen/triples/verify.py}, \code{model.py}, \code{saturation.py}, \code{samples.py} & Lemma~\ref{u-lem:triples21}: the triple caps at $117$ to $120$ events (\code{samples.py} is a test only)\\
\code{eightcuts/verify\_phi.cpp}, \code{fibers.py}, \code{basis.py} & Proposition~\ref{w8-prop:retained}, third inequality; the signed table on independent sets; the polynomial identities of Theorem~\ref{thm:expansion}\\
\bottomrule
\end{tabular}
\end{table}

\textbf{The order-eight table:} In \code{all.cpp}, the routine \code{init} generates the layers, \code{expand} applies~\eqref{eq:aup}--\eqref{eq:total}, and \code{insert\_state} compares records with the same key using \code{loss}. The second program stores the forced masks, the optional events and the thresholds for each partition and marking, runs through the subsets of optional events, and applies the rule of Appendix~\ref{app:verify}. In both programs the capacity of a row of size five or six never affects acceptance. Over the 57 costs, \code{all.cpp} stores 2,737,183 records and tries 795,223,765 transitions, and \code{verify.cpp} stores 577,739 records and tries 181,195,418 transitions; these numbers depend on the order of comparisons, and only the bounds are compared. The program \code{check\_layers.cpp} generates all unordered labeled layers directly: for each ordered composition of eight and each nonempty initial segment of its groups as marked set, it compares the classes of layers under permutations inside groups with the layers produced by \code{init}, and it checks the new partition and the permutation of all 256 sets of men; the 576 cases give 1,617,728 labeled layers in 386,134 classes. The program \code{UpperBound.cs} enumerates all labeled layers, keeps one representative for each multiset of group histograms, and uses the rule of Lemma~\ref{lem:dom}; it reproduces all 57 values, also without the special three-man test.

\textbf{Arithmetic:} A word on eight men has at most 28 events, so the number of filters is at most $2^{28}$. All additions to a total are nonnegative, and in \code{all.cpp} the charge~\eqref{eq:loss} is at most $2\cdot2^{28}$, so signed 32-bit integers suffice. Each row multiplicity is checked to be at most 255 before it is stored in one byte, and costs never exceed 56. In \code{verify.cpp} the charges are subtracted one row at a time from a nonnegative slack, and the comparison fails as soon as the slack is negative. The bounds on the sizes of the numbers in the programs for order sixteen are given with their proofs in Appendix~\ref{app:sixteen} and Appendix~\ref{u-sec:coverage}.

\textbf{Compilers:} The C++ programs use the GNU header \code{bits/stdc++.h} and GCC built-in functions. They were run with g++ on Linux and, through a two-line compatibility header, with Microsoft C++ (Visual Studio 2022 Build Tools) on Windows; the outputs agree. The programs \code{verify\_density.cpp}, \code{verify\_general.cpp}, \code{verify\_swaps.cpp}, \code{verify\_fifteen.cpp}, \code{verify\_sixcuts.cpp} and \code{verify\_sevencuts.cpp} use only the standard library and GCC built-in functions, mapped by the same header; they were run with Microsoft C++ on Windows. The program \code{high.cpp} was run with g++ on Linux and with Microsoft C++ on Windows, with the same output; \code{spectrum\_check.cpp} uses Microsoft intrinsics and was run with Microsoft C++ only. The programs \code{gram.cpp} and \code{discount.cpp} use the GCC type \code{\_\_int128}, and with Microsoft C++ the small unsigned 128-bit type of \code{u128.h}; they, \code{blocking.cpp}, \code{check\_profiles10.cpp} and \code{incident.cpp} were run with Microsoft C++ on Windows. The counters printed in the backward phases of \code{gram.cpp} and \code{discount.cpp} depend on the iteration order of hash tables and may differ between compilers; their final lines do not. The C++ programs in the folder \code{census} (\code{catalogue.cpp}, \code{perfect8.cpp}, \code{layers.cpp}, \code{replay.cpp}, \code{completions.cpp} and \code{count16.cpp}) were run with Microsoft C++ on Windows.

\section*{How this work was carried out}

{\sloppy The modeling work in this paper was carried out by the author with the use of two AI systems, Astra~6.3 (OpenAI) and Claude Fable~5.2 (Anthropic), along with his own AI modeling tool, Economic Modeling Studio (``The Studio''), \url{https://github.com/tatashbar/Economic-Modeling-Studio}, under the author's direction and step-by-step guidance. The author chose the problem, directed the work at each stage, decided which results to pursue and set the standards of verification. Under that direction the AI systems were used to derive and check the proofs, to write the programs, to run the computations and to draft the text. The author has read the statements of the results and followed the overall structure of the proofs, but has not checked every argument line by line. The line-by-line verification was delegated to a second AI system, Claude Fable 5.2, which checked the arguments separately and corrected them where needed. The author is responsible for the content and for any errors. The results have not yet been peer reviewed.\par}

\textbf{Status of the claims:} \emph{Proved by hand:} Theorems~\ref{thm:fourblocks} and~\ref{thm:fourexact} (with the elementary checks of \code{groups/verify.py}), Propositions~\ref{prop:cost}, \ref{prop:real}, \ref{prop:witness}, \ref{prop:second}, \ref{prop:growth} and~\ref{prop:HM}, Lemmas~\ref{lem:bridge} and~\ref{lem:freq}, the reduction lemmas of Sections~\ref{sec:local}--\ref{sec:coverage}, Theorem~\ref{thm:coverage}, Theorem~\ref{thm:width} with Lemma~\ref{lem:bothmarks} and Corollary~\ref{cor:width}, Theorem~\ref{thm:many}, Theorem~\ref{thm:topbudget} with Lemmas~\ref{lem:split} and~\ref{lem:latin}, Lemmas~\ref{lem:reach}, \ref{lem:align}, \ref{lem:fourtrees} and~\ref{lem:tilt}, Proposition~\ref{prop:seventenths}, Theorems~\ref{thm:participation}, \ref{thm:roundloss} (its arithmetic checked by \code{round\_check.py}), \ref{thm:cubereflect}, \ref{thm:treereflect} and~\ref{thm:supportfixed}, Corollary~\ref{cor:arbitrarylayers}, Lemmas~\ref{lem:uniform}, \ref{lem:slotloss} and~\ref{lem:arrows}, Proposition~\ref{w8-prop:budget}, Proposition~\ref{prop:deficits} (its limit interval evaluated exactly by \code{thin.py}), and Proposition~\ref{prop:completions} (checked by \code{census/ranks.py}), Theorems~\ref{thm:overlap}, \ref{thm:nextcount}, \ref{thm:expansion} and~\ref{thm:separation} (with the finite checks of \code{overlap/overlap.py}, \code{gap.py}, \code{eightcuts/basis.py} and \code{separation/check20.py}, \code{check.py}), and Theorem~\ref{thm:iterate} (from computer-assisted Theorems~\ref{thm:doubled}, \ref{thm:spectrum8} and~\ref{thm:equalitydeletion}, with \code{halves/iterate.py} and \code{tails.cpp}). \emph{Computer-assisted:} Theorem~\ref{thm:halves} with Corollary~\ref{cor:bits} (Appendix~\ref{app:halves}, programs in \code{halves}), Theorem~\ref{thm:equalitydeletion} (\code{halves/shapes.cpp}), Theorems~\ref{oh-th:blank} and~\ref{oh-th:weighted} (\code{halves/gaps.cpp}, \code{weighted.cpp}, \code{tails.cpp}), Theorems~\ref{thm:near16} and~\ref{thm:subfamily} with Corollary~\ref{cor:gap16} (\code{overlap}); Theorem~\ref{thm:main} (Lemma~\ref{lem:finite}, three programs that agree at every cost); Theorem~\ref{thm:widthfive} (proved by hand from the finite checks of \code{widthfive/four.py}, \code{score8.cpp} and \code{score12.py}); Theorem~\ref{thm:fewswaps} (\code{swaps/check.py}, \code{local\_score.cpp}); Corollary~\ref{cor:necessary16} (with \code{bound/few16.py}); Theorem~\ref{thm:spectrum8} (\code{high.cpp}, with the separate check \code{spectrum\_check.cpp}, and \code{verify\_profiles.py} for the three profiles); Corollary~\ref{cor:onemissing} (\code{spectrum\_check.cpp}); Theorem~\ref{thm:onelist} (proved by hand for $n\ge32$ from a base at $n\le16$ computed by \code{window\_base.py}); Proposition~\ref{prop:width16}; Theorems~\ref{thm:split16}, \ref{thm:fullend} and~\ref{thm:gap}, each resting on one C++ program; Theorem~\ref{thm:sixteen} and Corollary~\ref{cor:disconnected} (Appendix~\ref{app:upper}; at each order one C++ program for the charges and one Python program for the pair and triple caps, and at sixteen couples Lemma~\ref{u-lem:complete} by \code{sixteen/complete/check.py}, Lemma~\ref{u-lem:rooted} by \code{sixteen/rooted/past.cpp} and \code{check.py}, Lemma~\ref{u-lem:windows} by \code{sixteen/windows/check.py}, Lemma~\ref{u-lem:triples21} by \code{sixteen/triples/verify.py}, Proposition~\ref{w8-prop:retained} by \code{eightcuts/verify\_phi.cpp} with \code{fibers.py} and by \code{eightcuts/verify\_general.cpp}, \code{verify\_swaps.cpp} and \code{verify\_exact.cpp}, and \code{eightcuts/gates.py}, \code{bound.py} and \code{combine.py}, with Theorem~\ref{thm:covered} by \code{covered/check.py} and \code{short\_binary.py}); Theorems~\ref{thm:widthsix}, \ref{thm:widthseven} and~\ref{thm:widtheight} and Corollary~\ref{cor:rotations16} (one C++ program and Python programs in each of the folders \code{sixcuts}, \code{sevencuts} and \code{eightcuts}, with the caps of \code{sixteen/bounds}); Theorems~\ref{thm:flexend} and~\ref{thm:runs} and Corollary~\ref{cor:flexend} (\code{flexend.cpp} and \code{runs.cpp}, with the programs of Proposition~\ref{o-prop:one}); Theorem~\ref{thm:top8} and Corollary~\ref{cor:cellcounts} (by hand from Theorem~\ref{thm:split16} through Lemma~\ref{lem:outer}); Theorem~\ref{thm:firstrigidity} (\code{top\_rigidity.py}); Theorems~\ref{thm:doubled} and~\ref{thm:spacing} (by hand from Theorem~\ref{thm:blocks}, Lemma~\ref{lem:weighted16} and Lemma~\ref{lem:reach8}, with \code{reach8.py} and \code{doubled4.py}); Theorems~\ref{thm:holes3} and~\ref{thm:separatedholes} and Corollary~\ref{cor:onehole} (\code{holes3.py}); Theorems~\ref{thm:blocks} and~\ref{thm:recspectrum}, Lemmas~\ref{lem:gram}, \ref{lem:boundary8} and~\ref{lem:discount} and Proposition~\ref{prop:small} (\code{split16.cpp}, \code{gram.cpp}, \code{discount.cpp}, \code{high.cpp} and \code{spectrum.py}); Theorem~\ref{thm:general}, proved by hand (Lemmas~\ref{g-lem:reduction}--\ref{g-lem:assignment}, \ref{g-lem:list}, \ref{g-lem:extend}, \ref{g-lem:opposite}, \ref{g-lem:donor}, \ref{g-lem:chain4}, \ref{g-lem:extra5}, \ref{g-lem:cffp}, \ref{g-lem:assignedextra}, \ref{g-lem:common}, \ref{g-lem:sixpay} and~\ref{g-accounts}, Theorem~\ref{g-induct}) from tables of weights and further amounts whose finite comparisons are checked in exact rational arithmetic by \code{bound/verify.py}, with Proposition~\ref{g-prop:links} (\code{bound/linkcheck.py}), Lemma~\ref{g-lem:second5} (\code{bound/checkfive.py}) and Lemma~\ref{g-lem:six} (\code{bound/checkdeep.py}); Corollary~\ref{g-cor:few} (\code{bound/few16.py}); Theorem~\ref{thm:census8} (\code{census/catalogue.cpp}, \code{perfect8.cpp}, \code{layers.cpp}, \code{replay.cpp}, \code{completions.cpp}, \code{structure.py} and \code{orbits8.py}, with Theorem~\ref{thm:spectrum8} and Corollary~\ref{cor:onemissing}); Theorem~\ref{thm:balanced16} (\code{census/split16\_bounds.py} and \code{blocks72.py}, with Theorems~\ref{thm:split16}, \ref{thm:recspectrum} and~\ref{thm:census8}, and \code{fourcycle16.py} and \code{count16.cpp} for the examples). \emph{Checked by direct enumeration:} the numbers of stable matchings and of stable pairs of all the profiles given, at orders up to sixteen. \emph{Taken from the literature:} the existence of stable matchings (Gale and Shapley, 1962), the recurrence for $I_n$ (Irving and Leather, 1986), the normalization of exchange histories (Ghorbani and Mnich, 2026; proofs are included), the value $M_8=268$ (Johnson, 2026a; Abdul-Hadi, 2026a, 2026b, 2026d), for which this paper gives another proof, the recursive family of histories and the bound $I_n$ for its histories of full cost (Abdul-Hadi, 2026l), for which Theorem~\ref{thm:blocks} gives another proof, the bound $M_n<2.614^n$ (Abdul-Hadi, 2026e), the branching on initial swaps and the bound $M_n<2.575^n$ (Abdul-Hadi, 2026p), the weighting of the antichains of a history of groups (Abdul-Hadi, 2026q), used in Appendix~\ref{app:groups}, and the participation estimate (Abdul-Hadi, 2026j, 2026m), for which Theorem~\ref{thm:participation} gives the proof.

This is work in progress; the latest version is kept at \url{https://github.com/tatashbar/cost-of-a-missing-stable-pair} and on Zenodo.

\textbf{Limits:} They are listed in Section~\ref{sec:limits}. In short: Conjecture~\ref{conj} is proved only at orders two, four and eight and for the classes of profiles and histories named above; with exactly 63 stable pairs at most 247 stable matchings are possible, and whether 247 is attained, and which counts below 248 occur, is not determined; the upper bounds at fifteen and sixteen couples are far above the known lower bounds; the computer-assisted proofs have not been formalized in a proof assistant.

{\sloppy\textbf{Programs and saved outputs:} The programs and their saved outputs are at \url{https://github.com/tatashbar/cost-of-a-missing-stable-pair}; Appendix~\ref{app:audit} lists them, and the file \code{code/README.md} gives the command, the run time and the supported statement of each.\par}

\end{document}